\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,english]{babel}
\usepackage[leqno]{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{enumitem}
\usepackage{multicol}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\newunicodechar{§}{\S{}}
\newunicodechar{“}{``}
\newunicodechar{”}{''}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Paul Gordan, Lectures on Invariant Theory, edited by Georg Kerschensteiner. Volume II: Binary Forms (1887). AI-transcribed German text and English AI translation},
pdfsubject={Vorlesungen über Invariantentheorie, Zweiter Band: Binäre Formen. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Paul Gordan, edited by Georg Kerschensteiner},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\newcommand{\BookName}{Gordan-Invariantentheorie-II-bi-}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}\makebox[.099\linewidth][l]{}TITLE\hfill\makebox[.109\linewidth][r]{GERMAN}\makebox[.109\linewidth][r]{ENGLISH}}\par\vskip 6pt\Rule}
\newcommand{\TRow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.099\linewidth\raggedright\leavevmode\sffamily\color{Ochre}\bfseries\strut #2\par\vskip 1pt{\normalfont\sffamily\footnotesize\leavevmode\color{Ink}\strut #3\par}}%
\parbox[t]{.678\linewidth}{\raggedright\Go{de-#1}{\strut\foreignlanguage{ngerman}{#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5}}%
\hfill\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{de-#1}{\PageFor{de-#1}}}\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{en-#1}{\PageFor{en-#1}}}}\par\vfil\Rule}
\newcommand{\ARow}[3]{\par\vfil\noindent\hbox to\linewidth{\makebox[.099\linewidth][l]{}\Go{#1}{#2}\hfil{\sffamily\bfseries\Go{#1}{\PageFor{#1}}}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{First Part}\quad\Go{list-2}{Second Part}\quad\Go{list-3}{Third Part}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newmarks\PlaceMarks
\newmarks\FolioMarks
\newcommand{\OtherName}{English}
\newcommand{\HereName}{German}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\TopFolio{\firstmarks\FolioMarks}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Gordan, Invariant Theory II}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\firstmarks\PlaceMarks%
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad
 \Go{\Other-f-\TopFolio}{\OtherName\enspace\(\rightarrow\)}}\kern4pt\Rule}\endgroup}
\makeatletter
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Gordan, Invariant Theory II}\quad\textcolor{Ink}{Editorial appendix}\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newcommand{\PlacePrint}[4]{\csgappto{GorSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname GorSide@\number\c@page\endcsname}
\newcommand{\WriteFolio}[1]{\AtKey{\Here-f-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\newcommand{\Folio}[1]{\leavevmode\marks\FolioMarks{#1}\WriteFolio{#1}\ignorespaces}
\newcommand{\FolioM}[1]{\ifmeasuring@\else\marks\FolioMarks{#1}\hbox to 0pt{\WriteFolio{#1}\hss}\fi}
\newcommand{\PendingFolio}{}
\newcommand{\NextFolio}[1]{\gdef\PendingFolio{\Folio{#1}}}
\newcommand{\TakeFolio}{\PendingFolio\gdef\PendingFolio{}}
\makeatother
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcounter{GorPart}
\newcommand{\GTheil}[2]{\par\addvspace{30pt plus 4pt}\Needspace{14\baselineskip}\stepcounter{GorPart}%
 {\centering\TakeFolio\Drop{\Here-part-\arabic{GorPart}}{1}{#1 #2}\Go{\Other-part-\arabic{GorPart}}{\large\gesperrt{#1}}\par\nobreak\vskip 6pt{\large\bfseries #2\par}}\nobreak\vskip 8pt\relax}
\newcommand{\GSec}[3][]{\par\addvspace{22pt plus 4pt}\Needspace{7\baselineskip}\marks\PlaceMarks{\S\,#2}%
 {\centering\TakeFolio\Drop{\Here-s-#2}{2}{§ #2. \SecMarkText}\Go{\Other-s-#2}{\S\,#2.}\enspace\textbf{#3}\par\ifstrempty{#1}{}{\nobreak\vskip 2pt #1\par}}\nobreak\vskip 9pt\relax}
\newcommand{\SecMarkText}{}\newcommand{\SecMark}[1]{\gdef\SecMarkText{#1}}
\newcommand{\Art}[3]{\par\Needspace*{3\baselineskip}\marks\PlaceMarks{no.\,#2}\leavevmode\TakeFolio\Drop{\Here-#1}{3}{#3}\Go{\Other-#1}{#2.}\enspace\ignorespaces}
\newcommand{\XR}[1]{\Go{\Here-#1}{#1}}
\newcommand{\FrontTitle}[1]{\thispagestyle{reading}\marks\PlaceMarks{Title page}\Folio{I}\AtKey{\Here-title}\begin{center}#1\end{center}\clearpage}

\newcommand{\FrontHeading}[3]{\par\addvspace{24pt}\Needspace{8\baselineskip}\marks\PlaceMarks{\csname Name@\Here @#1\endcsname}%
 {\centering\Folio{#2}\Drop{\Here-#1}{1}{\csname Name@\Here @#1\endcsname}\Go{\Other-#1}{\large\gesperrt{#3}}\par\nobreak\vskip 5pt\rule{2.5em}{0.4pt}\par}\nobreak\vskip 8pt\relax}
\makeatletter\expandafter\def\csname Name@de@preface\endcsname{Vorwort}\expandafter\def\csname Name@en@preface\endcsname{Preface}%
\expandafter\def\csname Name@de@contents\endcsname{Inhaltsverzeichniss}\expandafter\def\csname Name@en@contents\endcsname{Contents of the volume}\makeatother
\newcommand{\InhKopf}[2]{\par\noindent{\scriptsize #1\hfill #2}\par}
\newcommand{\InhTheil}[2]{\par\addvspace{12pt}\Needspace{6\baselineskip}{\centering\TakeFolio{\large\gesperrt{#1}}\par\nobreak\vskip 4pt{\bfseries #2\par}}\nobreak\vskip 3pt}
\newcommand{\InhPar}[3][]{\par\addvspace{8pt}\Needspace{3\baselineskip}{\centering\TakeFolio\Go{\Here-s-#2}{\S\,#2.}\ \gesperrt{#3}\par\ifstrempty{#1}{}{\nobreak #1\par}}\nobreak\vskip 2pt}
\newcommand{\Inh}[4]{{\leftskip=4.6em\rightskip=2.6em\parfillskip=-2.6em\parindent=0pt\leavevmode\TakeFolio\llap{\makebox[4.1em][r]{\Go{\Here-#1}{#2.}}\hspace{0.5em}}#3\nobreak\dotfill\nobreak\makebox[2.6em][r]{\Go{\Here-#1}{#4}}\par}}
\newcommand{\InhSub}[2]{{\leftskip=4.6em\rightskip=2.6em\parfillskip=-2.6em\parindent=0pt\leavevmode\TakeFolio #1\nobreak\dotfill\nobreak\makebox[2.6em][r]{\Go{\Here-142b}{#2}}\par}}
\newcommand{\InhEnd}{\par\addvspace{16pt}}
\renewcommand{\thefootnote}{\arabic{footnote})}
\setlist[enumerate]{topsep=2pt,itemsep=0pt,parsep=0pt,partopsep=0pt}
\newcommand{\GInd}[2]{\begin{subarray}{l}#1\\#2\end{subarray}}
\newcommand{\gesperrt}[1]{\textls[130]{#1}}
\newcommand{\weq}[2]{\begin{equation}\tag{#1}#2\end{equation}}
\newcommand{\GTag}[2]{\begin{equation}\tag*{#1}#2\end{equation}}
\newcommand{\GNote}[1]{\begingroup\renewcommand{\thefootnote}{*)}\footnote{#1}\addtocounter{footnote}{-1}\endgroup}
\newcommand{\GMark}{\hbox{\textsuperscript{\normalfont *)}}}\newcommand{\GNoteText}[1]{\begingroup\renewcommand{\thefootnote}{*)}\footnotetext{#1}\endgroup}
\newcommand{\GDots}{\mskip\medmuskip\xleaders\hbox to 0.8em{\hss.\hss}\hskip 3.2em plus 1fill\mskip\medmuskip}

\newcommand{\GOrnament}{\par\begin{center}\begin{tikzpicture}\draw[line width=0.4pt](-1.6,0)--(1.6,0);\fill(-0.11,0)--(0,0.075)--(0.11,0)--(0,-0.075)--cycle;\foreach\x in{-0.2,0.2}{\fill(\x-0.08,0)--(\x,0.05)--(\x+0.08,0)--(\x,-0.05)--cycle;}\end{tikzpicture}\end{center}}
\let\Gamma\varGamma \let\Delta\varDelta \let\Theta\varTheta \let\Lambda\varLambda \let\Xi\varXi \let\Pi\varPi
\let\Sigma\varSigma \let\Upsilon\varUpsilon \let\Phi\varPhi \let\Psi\varPsi \let\Omega\varOmega \let\rho\varrho
\DeclareTextSymbol{\textlongs}{TS1}{115}\DeclareTextSymbolDefault{\textlongs}{TS1}
\DeclareUnicodeCharacter{017F}{\textlongs}
\makeatletter\renewenvironment{vmatrix}{\left|\mkern4mu\env@matrix}{\endmatrix\mkern4mu\right|}\makeatother
\makeatletter\def\hdots@for#1#2{\multicolumn{#2}c{\m@th\dotsspace@1.5mu\mkern-#1\dotsspace@
 \xleaders\hbox{$\m@th\mkern#1\dotsspace@.\mkern#1\dotsspace@$}\hskip 2.1em plus 1fill\mkern-#1\dotsspace@}}\makeatother
\allowdisplaybreaks[1]
\AtBeginDocument{\mathchardef\GorMathComma=\mathcode`\,\relax\mathcode`\,="8000\relax}
{\catcode`\,=\active\gdef,{\GorMathComma\penalty\relpenalty}}
\begin{document}
\Drop{cover}{0}{Paul Gordan, Lectures on Invariant Theory II}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}1887}\par
\vspace*{15mm}
\noindent{\LARGE\color{Ink}Paul Gordan}\par
\vskip 6mm
\noindent{\fontsize{31}{36}\selectfont\color{Ink}Lectures on Invariant Theory\par}
\vskip 5mm
\noindent{\Large\color{Ink}Volume II: Binary Forms\par}
\vskip 3mm
\noindent{\large\color{Ink}Edited by Georg Kerschensteiner\par}
\vskip 7mm\Rule\vskip 6mm
\noindent{\large Symbolic calculus, polars and transvectants, Gordan's proof that the system of invariants and covariants of a binary form is finite, and the systems of the forms up to the sixth order, with the equations of the fourth, fifth and sixth degrees.\par}
\vskip 12mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 12pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{de-title}{AI-transcribed German text}{\foreignlanguage{ngerman}{Vorlesungen über Invariantentheorie, Zweiter Band: Binäre Formen}}
\ReadingChoice{en-title}{English translation}{AI translation of the whole volume}
\endgroup
\vskip 11mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{First Part: Processes for invariant formations}\par\smallskip
\Go{list-2}{Second Part: Forms of the second, third and fourth orders}\par\smallskip
\Go{list-3}{Third Part: Forms of higher order}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Texts, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The numbers in the margin are the pages of the print of 1887. A page number, an article number or the language name at the head of a page opens the same place in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents: First Part}
\Banner{CONTENTS\quad / \quad 1}{First Part. Processes for Invariant Formations}
\THead
\TRow{preface}{}{S.~III}{Vorwort}{Preface}
\TRow{contents}{}{S.~V}{Inhaltsverzeichniss}{Contents of the volume, with all articles}
\TRow{s-1}{§ 1}{S.~1}{Lineare Transformation und Faltungsprocess}{Linear transformation and the process of convolution}
\TRow{s-2}{§ 2}{S.~17}{Process der Polarenbildung}{Process of polarization}
\TRow{s-3}{§ 3}{S.~33}{Ueberschiebungsprocess}{The process of transvection}
\TRow{s-4}{§ 4}{S.~50}{Die einfachsten Ueberschiebungen}{The simplest transvectants}
\TRow{s-5}{§ 5}{S.~60}{Der Aronhold'sche Process}{Aronhold's process}
\TRow{s-6}{§ 6}{S.~70}{Die Combinanten}{The combinants}
\TRow{s-7}{§ 7}{S.~78}{Binäre Formen mit zwei und mehr Reihen cogredienter Variabler. (Process der Reihenentwicklung.)}{Binary forms with two or more sets of cogredient variables. (Process of series expansion.)}
\TRow{s-8}{§ 8}{S.~90}{Anwendungen des Processes der Reihenentwicklung}{Applications of the process of series expansion}
\TRow{s-9}{§ 9}{S.~110}{Beweis, dass jede In- und Covariante durch ein symbolisches Product darstellbar ist}{Proof that every invariant and covariant can be represented by a symbolic product}
\TRow{s-10}{§ 10}{S.~119}{Partielle Differentialgleichungen für Co- und Invarianten}{Partial differential equations for covariants and invariants}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Contents: Second Part}
\Banner{CONTENTS\quad / \quad 2}{Second Part. Forms of the Second, Third and Fourth Orders}
\THead
\TRow{s-11}{§ 11}{S.~135}{Die Form zweiten Grades: System einer und zweier simultaner Formen}{The form of the second order: system of one form and of two simultaneous forms}
\TRow{s-12}{§ 12}{S.~147}{Die Form zweiten Grades: System dreier und mehr simultaner Formen}{The form of the second order: system of three or more simultaneous forms}
\TRow{s-13}{§ 13}{S.~156}{Specielle quadratische Formen}{Special quadratic forms}
\TRow{s-14}{§ 14}{S.~167}{Die Form dritten Grades}{The form of the third order}
\TRow{s-15}{§ 15}{S.~178}{Das Formensystem der Form vierten Grades}{The system of forms of the quartic}
\TRow{s-16}{§ 16}{S.~186}{Anwendung des Aronhold'schen Processes auf das Formensystem der Form vierten Grades}{Application of Aronhold's process to the system of forms of the quartic}
\TRow{s-17}{§ 17}{S.~191}{Die Gleichung vierten Grades}{The quartic equation}
\TRow{s-18}{§ 18}{S.~198}{Normalform von $f=a_x^4$; Transformation in die Normalform}{Normal form of $f=a_x^4$; transformation to the normal form}
\TRow{s-19}{§ 19}{S.~204}{Ueber die Formen, für welche $(f,f)^4=0$}{On the forms for which $(f,f)^4=0$}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Contents: Third Part}
\Banner{CONTENTS\quad / \quad 3}{Third Part. Systems of Single and Simultaneous Forms of Higher Order}
\THead
\TRow{s-20}{§ 20}{S.~221}{Ueberschiebung von Systemen}{Transvection of systems}
\TRow{s-21}{§ 21}{S.~231}{Beweis für die Endlichkeit des Formensystems einer binären Form}{Proof of the finiteness of the system of forms of a binary form}
\TRow{s-22}{§ 22}{S.~236}{Das Formensystem der Form fünfter Ordnung}{The system of forms of the quintic}
\TRow{s-23}{§ 23}{S.~247}{Relationen zwischen den In- und Covarianten der Form fünften Grades}{Relations between the invariants and covariants of the quintic}
\TRow{s-24}{§ 24}{S.~253}{Typische Darstellung der Form fünften Grades}{Typical representation of the quintic}
\TRow{s-25}{§ 25}{S.~266}{Die Discriminante und die Auflösung der Gleichung fünften Grades}{The discriminant and the solution of the quintic equation}
\TRow{s-26}{§ 26}{S.~275}{Das Formensystem der Form sechsten Grades $f=a_x^6$}{The system of forms of the sextic $f=a_x^6$}
\TRow{s-27}{§ 27}{S.~283}{Relationen zwischen den Formen des Systemes von $f=a_x^6$}{Relations between the forms of the system of $f=a_x^6$}
\TRow{s-28}{§ 28}{S.~291}{Die Discriminante der Form sechsten Grades und irrationale Relationen}{The discriminant of the sextic and irrational relations}
\TRow{s-29}{§ 29}{S.~302}{Typische Darstellung der Form sechsten Grades}{Typical representation of the sextic}
\TRow{s-30}{§ 30}{S.~306}{Auflösung specieller Gleichungen sechsten Grades}{Solution of special equations of the sixth degree}
\TRow{s-31}{§ 31}{S.~320}{Simultanes System einer quadratischen und cubischen Form}{Simultaneous system of a quadratic and a cubic form}
\TRow{s-32}{§ 32}{S.~330}{Das simultane System zweier cubischer Formen}{The simultaneous system of two cubic forms}
\TRow{s-33}{§ 33}{S.~346}{Anwendungen des simultanen Formensystems zweier cubischer Formen}{Applications of the simultaneous system of forms of two cubic forms}
\TRow{s-34}{§ 34}{S.~354}{Die Schwesterformen}{The associated forms}
\ARow{glossary}{German–English glossary}{}
\ARow{symbols}{Notation}{}
\ARow{misprints}{Misprints of the print}{}
\ARow{edition}{Texts, sources and credits}{}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\renewcommand{\Here}{de}\renewcommand{\Other}{en}\renewcommand{\HereName}{German}\renewcommand{\OtherName}{English}
\bookmark[dest=\BookName de-title,level=0]{AI-transcribed German text}
\selectlanguage{ngerman}\setcounter{footnote}{0}\setcounter{GorPart}{0}\FrontTitle{\vspace*{1.5\baselineskip}
{\large D\textsc{r}. PAUL GORDAN'S VORLESUNGEN}\\[1.1em]
{\scriptsize ÜBER}\\[1.1em]
{\LARGE INVARIANTENTHEORIE.}\\[1.5em]
\rule{3em}{0.4pt}\\[1.5em]
{\small HERAUSGEGEBEN}\\[0.9em]
{\scriptsize\bfseries VON}\\[0.9em]
{\bfseries D{\footnotesize R}. GEORG KERSCHENSTEINER.}\\[1.5em]
\rule{3em}{0.4pt}\\[1.5em]
{\small ZWEITER BAND:}\\[0.7em]
\gesperrt{BINÄRE FORMEN.}
\vfill
\vfill
\gesperrt{LEIPZIG,}\\[0.5em]
{\scriptsize\bfseries\gesperrt{DRUCK UND VERLAG VON B. G. TEUBNER.}}\\[0.5em]
1887.}
\FrontHeading{preface}{III}{Vorwort.}
Ueber die Stellung dieser Vorlesungen zu den bisher in deutscher Sprache erschienenen Invariantenwerken, sowie über den Inhalt und die Ziele der vorliegenden Bearbeitung, habe ich mich bereits im ersten Bande ausgesprochen. Doch dürfte ich vielleicht das Eine nochmals betonen, dass es der Gordan'sche Satz von der Endlichkeit des Formensystemes ist, auf dem das ganze Werk seine Grundlage findet. Diese einheitliche Basis habe ich stets beizubehalten gesucht, wenn ich auch in der Bearbeitung mir grundsätzliche Aenderungen in der Anordnung, Systematisirung und Gliederung des Stoffes erlaubte, wozu mich mancherlei Gründe veranlassten.

Wer es je unternommen hat, in ein so abstractes Gebiet wie die Theorie der Invarianten tiefer einzudringen, ein Gebiet, das manchmal durch die Sprödigkeit seiner Materie einer anziehenden Darstellung nicht unwesentliche Schwierigkeiten bereitet, der hat vielleicht lebhafter als sonst das Bedürfniss empfunden, die wesentlichen Methoden und deren Tragweite und innern Zusammenhang rasch zu erkennen. Und wer bereits auf dem Gebiete heimisch war, der mochte von einem neuen Werke insbesondere Klarheit über das Wachsthum der einzelnen Theile und über die Gestaltung der Grenzen fordern, bis zu welchen die Forschung in diesen Theilen neuerdings gedrungen ist. Beiden Bedürfnissen suchte ich gerecht zu werden.

Dementsprechend fasste ich die Processe für invariante Bildungen zu einer ersten in sich abgeschlossenen Gruppe, die Untersuchungen über die Formen zweiter, dritter und vierter Ordnung zu einer zweiten, und die, insbesondere auf Grund des oben erwähnten Fundamentalsatzes sich entwickelnden Theorien, zu einer dritten Gruppe zusammen.

Ich leugne nicht, dass hiebei vielleicht der erste Theil stellenweise grössere Schwierigkeiten dem Studium bieten mag als der zweite, oder selbst der dritte, und gebe zu, dass der lebendige Vortrag des Lehrers vielleicht mit den quadratischen Formen beginnen und, in concentrischen Kreisen sich ausbreitend, an den geeigneten Stellen
\Folio{IV}allmählich die allgemeinen Theorien entwickeln wird. Allein das Lehrbuch gestattet, verwandte Theile ein und desselben Gebietes nicht bloss \gesperrt{nach einander}, sondern auch \gesperrt{neben einander} zu durchforschen, und insbesondere kann hier das Studium des zweiten Theiles Hand in Hand gehen mit dem des ersten, sobald nur für die einfacheren Fälle die Grundprocesse verstanden sind. Uebrigens habe ich in mannigfachen Beispielen und Anwendungen an jeder Stelle die Theorie vorzubereiten oder doch wenigstens nachträglich zu erläutern gesucht.

Für mich aber war die enge Verwandtschaft, welche zwischen den Processen der Invariantenbildung besteht, zu wichtig, als dass ich unter Zerstörung des Bildes von ihrem innern Zusammenhange sie räumlich trennen durfte. Denn nur dadurch wird die jeder Theorie und jeder Methode zukommende Bedeutung weder über- noch unterschätzt, dass sie den verwandten Theorien und Methoden entgegengestellt ist. So erscheint hier alsdann der \gesperrt{Faltungsprocess} als die Fundamentaloperation, aus der sowohl der Ueberschiebungs- als der Omegaprocess, den ich als Ueberschiebungsprocess für Formen \gesperrt{mehrerer} Reihen Variabler bezeichnen möchte, sich zusammensetzen; so zeigt sich der Aronhold'sche Process als ein Polarenprocess, nur dass Coefficienten und Variable ihre Bedeutung als solche im Momente der Anwendung des Processes vertauscht haben.

Indem ich aber so die Processe für invariante Bildungen im Zusammenhange darstellte, gewannen auch die andern Theile an innerer Einheit, so dass ich, um nur einige Beispiele hervorzuheben, die vollständige Theorie der quadratischen Formen, soweit sie gegenwärtig bekannt ist, in einem Zuge erledigen konnte, und der Beweis von der Endlichkeit des Formensystemes nunmehr ohne fremdartige Zwischensätze in knapper und prägnanter Weise sich darstellen liess. Bei aller Freiheit der Darstellung habe ich mich indess stets auf den von Gordan selbst gebotenen Inhalt beschränkt mit wenigen Ausnahmen, die sich auf die allerneuesten Arbeiten anderer Forscher beziehen. So möge denn diese Arbeit als ein getreues Spiegelbild seiner Vorlesungen und einschlägigen Arbeiten vor die mathematische Welt treten. Möge sie im Gegensatze zu dem Zuge nach \gesperrt{Verallgemeinerung}, der sie gegenwärtig zu durchziehen scheint, durch die hier gebotenen mannigfachen neuen Resultate auf bekanntem Gebiete auch die Lust zur \gesperrt{Vertiefung} einer Disciplin wieder stärker beleben.

\gesperrt{Nürnberg} im Juli 1887.

\noindent\hspace*{\fill}\textbf{Georg Kerschensteiner.}

\FrontHeading{contents}{V}{Inhaltsverzeichniss.}
\InhKopf{Absatz}{Seite}
\InhTheil{Erster Theil.}{Processe für invariante Bildungen.}
\InhPar{1}{Lineare Transformation und Faltungsprocess.}
\Inh{1}{1—2}{Einführung der Symbolik}{1}
\Inh{3}{3}{Lineare Transformation}{3}
\Inh{4}{4}{Cogredienz und Contragredienz}{4}
\Inh{5}{5}{Definition der Invarianten}{5}
\Inh{6}{6}{Definition der Covarianten}{6}
\Inh{7}{7}{Beispiele simultaner Invarianten und Covarianten}{7}
\Inh{8}{8}{Eigenschaften der In- und Covarianten, die sich aus dem symbolischen Producte direct erkennen lassen}{8}
\Inh{9}{9}{Definition des Faltungsprocesses}{10}
\Inh{10}{10}{Zusammenhang der durch Faltung entstehenden Producte}{11}
\Inh{11}{11}{Identitäts- und Productsatz}{12}
\Inh{12}{12}{Ein Beispiel symbolischer Rechnung}{14}
\InhPar{2}{Process der Polarenbildung.}
\Inh{13}{13}{Definition der Polare einfacher Formen}{17}
\Inh{14}{14—19}{Unsymbolische Methoden für den Polarenprocess}{18}
\Inh{20}{20}{Der Omegaprocess}{22}
\Inh{21}{21—23}{Polaren eines Productes von Formen}{24}
\Inh{24}{24—25}{Benachbarte Glieder von Polaren eines Productes von zwei Formen}{25}
\Inh{26}{26—27}{Beispiele}{27}
\Inh{28}{28}{Unsymbolische Methode für den Polarenprocess bei mehr als zwei Formen}{30}
\Inh{29}{29}{Beispiele}{30}
\Inh{30}{30}{Benachbarte Glieder von Polaren eines Productes von mehr als zwei Formen}{31}
\Inh{31}{31}{Polaren mit mehr als zwei Reihen cogredienter Variabler}{32}
\InhPar{3}{Ueberschiebungsprocess.}
\Inh{32}{32}{Definition}{33}
\Inh{33}{33}{Der Omegaprocess und die Ueberschiebung}{34}
\Inh{34}{34}{Ueberschiebung der Polaren zweier Formen}{35}
\Inh{35}{35}{Unsymbolische Darstellung der Ueberschiebung zweier Formen}{35}
\Inh{36}{36—37}{Beispiele}{37}
\NextFolio{VI}\Inh{38}{38}{Ueberschiebung von Producten}{39}
\Inh{39}{39}{Beispiele}{40}
\Inh{40}{40—41}{Ueberschiebung der Polaren von Producten von Formen}{41}
\Inh{42}{42—43}{Benachbarte Glieder}{43}
\Inh{44}{44}{Differenz der Ueberschiebung und eines Gliedes}{47}
\Inh{45}{45—46}{Darstellung eines symbolischen Productes als Summe von Ueberschiebungen}{48}
\InhPar{4}{Die einfachsten Ueberschiebungen.}
\Inh{47}{47—48}{Die Functionaldeterminante zweier Formen}{50}
\Inh{49}{49}{Die Functionaldeterminante der zweiten Polaren dreier Formen}{53}
\Inh{50}{50}{Relation zwischen drei und vier binären Formen}{54}
\Inh{51}{51}{Die Functionaldeterminante $(f, \varphi)$ und die erste Polare $(f\cdot\varphi)_y$}{55}
\Inh{52}{52—53}{Functionaldeterminanten von Functionaldeterminanten}{56}
\Inh{54}{54—55}{Die Hesse'sche Covariante}{58}
\InhPar{5}{Der Aronhold'sche Process.}
\Inh{56}{56—57}{Definition des Aronhold'schen Processes bei unabhängigen Formen}{60}
\Inh{58}{58—59}{Beispiele}{62}
\Inh{60}{60—61}{Darstellung des A. Processes an einem symbolischen Product}{64}
\Inh{62}{62}{Aronhold'scher Process, wenn $f$ und $\varphi$ covariant sind}{66}
\Inh{63}{63—64}{Beispiel}{68}
\InhPar{6}{Combinanten.}
\Inh{65}{65}{Definition der Combinante}{70}
\Inh{66}{66}{Combinanten eines Systemes unabhängiger Formen}{70}
\Inh{67}{67}{Beispiel}{71}
\Inh{68}{68}{Ueber eine formale Eigenschaft der Combinanten}{72}
\Inh{69}{69}{Combinanten abhängiger Formen}{73}
\Inh{70}{70—73}{Beweise für deren Combinanteneigenschaft $J_{f+\lambda\varphi} = u\,i$}{75}
\InhPar{7}{Process der Reihenentwicklung.}
\Inh{74}{74}{Symbolische Darstellung von Formen $F$ mit zwei Reihen Variabler}{78}
\Inh{75}{75}{Die Elementarcovarianten von $F$.}{80}
\Inh{76}{76}{Zusammenhang von $F$ mit den Elementarcovarianten}{81}
\Inh{77}{77—81}{Reihenentwicklung von $F$ nach Potenzen von $(xy)$}{81}
\Inh{82}{82}{Beispiele}{86}
\Inh{83}{83—84}{Verallgemeinerung der Reihenentwicklung}{87}
\Inh{85}{85}{Alternirende und symmetrische Formen}{88}
\Inh{86}{86—87}{Umkehrung der Reihe}{89}
\InhPar{8}{Anwendungen des Processes der Reihenentwicklung.}
\Inh{88}{88}{Zweck der Reihenentwicklung}{90}
\Inh{89}{89}{Ueberschiebungen der Form $f = a_x^4$ über ihre Covariante $\Delta = (ab)^2\,a_x^2\,b_x^2$}{91}
\Inh{90}{90—92}{Die aszygetischen Covarianten dritten Grades in den Coefficienten von $f = a_x^5$}{93}
\Inh{93}{93}{Reciprocitätssatz von Hermite}{97}
\Inh{94}{94—97}{Darstellung einer in den Wurzeln von $\varphi = A_x^m$ ausgedrückten Covariante durch ein symbolisches Product}{98}
\NextFolio{VII}\Inh{98}{98}{Ueber eine Eigenschaft gewisser Covarianten dritten Grades in den Coefficienten von $f = a_x^m$}{105}
\Inh{99}{99}{Ueber die Cayley'sche resp. Bézout'sche Methode der Discriminantenbildung}{108}
\InhPar{9}{Beweis, dass jede In- und Covariante durch ein symbolisches Product darstellbar ist.}
\Inh{100}{100}{Formulirung der Aufgabe für binäre Formen}{110}
\Inh{101}{101}{Umformung der Definitionsgleichung einer Invariante}{111}
\Inh{102}{102}{Erster Beweis.}{112}
\Inh{103}{103}{Zweiter Beweis}{113}
\Inh{104}{104—106}{Verallgemeinerung des zweiten Beweises}{114}
\InhPar{10}{Partielle Differentialgleichungen für In- und Covarianten.}
\Inh{107}{107}{Aufstellung der Differentialgleichungen, denen die Invariante $i$ einer einzigen Form genügt}{119}
\Inh{108}{108}{Das System von Differentialgleichungen ist vollständig}{122}
\Inh{109}{109—110}{Differentialgleichungen für simultane Co- und Invarianten}{123}
\Inh{111}{111}{Begriff der Evectante}{127}
\Inh{112}{112}{Beispiel}{127}
\Inh{113}{113}{Symbolische Darstellung des Evectantenprocesses}{128}
\Inh{114}{114}{Umformung der Differentialgleichungen}{128}
\Inh{115}{115}{Evectanten von Combinanten}{129}
\Inh{116}{116}{Zweite Methode zur Aufstellung der Differentialgleichungen}{130}
\Inh{117}{117}{Ueber eine Anwendung des Evectantenprocesses}{132}
\InhTheil{Zweiter Theil.}{Die Formen zweiten, dritten und vierten Grades.}
\InhPar{11}{Die Form zweiten Grades: System einer und zweier simultaner Formen.}
\Inh{118}{118}{Ueberblick über die folgenden Untersuchungen}{135}
\Inh{119}{119}{System einer quadratischen Form}{136}
\Inh{120}{120}{Auflösung der quadratischen Gleichung}{137}
\Inh{121}{121}{Discriminante der quadratischen Form}{138}
\Inh{122}{122—126}{Aufstellung des simultanen Systemes zweier quadratischer Formen}{138}
\Inh{127}{127}{Tabelle der Relationen zwischen den Formen dieses Systemes}{143}
\Inh{128}{128}{Bedingung, dass zwei quadratische Formen einander proportional}{143}
\Inh{129}{129}{Bedingung, dass zwei quadratische Formen einen gemeinsamen linearen Factor haben}{144}
\Inh{130}{130}{Kanonische Form zweier simultaner quadratischer Formen}{145}
\InhPar{12}{Die Formen zweiten Grades: System dreier und mehr simultaner Formen.}
\Inh{131}{131—133}{Das simultane System dreier quadratischer Formen}{147}
\Inh{134}{134—135}{Relationen zwischen den Formen des Systemes}{151}
\Inh{136}{136}{Das simultane System von $n$ quadratischen Formen}{155}
\NextFolio{VIII}\InhPar{13}{Specielle quadratische Formen.}
\Inh{137}{137}{Conjugirte quadratische Formen}{156}
\Inh{138}{138}{Kanonische Form dreier conjugirter Formen (Octaeder)}{156}
\Inh{139}{139—141}{Die vier quadratischen Formen des Würfels}{158}
\Inh{142}{142}{a) Relationen zwischen den vier Formen}{161}
\InhSub{b) Die sechs quadratischen Formen des Ikosaeders}{163}
\InhPar{14}{Die Form dritten Grades.}
\Inh{143}{143}{Einleitende Bemerkungen}{167}
\Inh{144}{144—147}{Die Reducenten dieses Systemes}{168}
\Inh{148}{148}{Tabelle der Formen des Systemes und der Werthe ihrer Ueberschiebungen}{172}
\Inh{149}{149}{Das Formensystem von $Q + \lambda f$}{173}
\Inh{150}{150}{Beispiele}{173}
\Inh{151}{151}{Die Discriminante}{174}
\Inh{152}{152—154}{Auflösung cubischer Gleichungen}{175}
\InhPar{15}{Das Formensystem der Form vierten Grades.}
\Inh{155}{155}{Die fundamentalen In- und Covarianten}{178}
\Inh{156}{156—161}{Beweis der Endlichkeit dieses Systemes von Covarianten}{179}
\Inh{162}{162}{Die Fundamentalrelation zwischen den fünf Formen des Systemes}{182}
\Inh{163}{163—168}{Die Ueberschiebungen von $t$ über sich selbst und über $f$ und $\Delta$}{183}
\InhPar{16}{Anwendung des Aronhold'schen Processes auf das Formensystem der Form vierten Grades.}
\Inh{169}{169}{Wirkung des Processes auf die Grundformen}{186}
\Inh{170}{170}{Die Combinanten von $\varphi = kf + \lambda\Delta$}{188}
\Inh{171}{171}{Berechnung von $\Delta_\varphi$}{188}
\Inh{172}{172}{Berechnung von $i_\varphi$ und $j_\varphi$}{189}
\InhPar{17}{Die Gleichung vierten Grades.}
\Inh{173}{173}{Die Discriminante}{191}
\Inh{174}{174—175}{Die Cayley'sche Auflösung der Gleichung vierten Grades}{192}
\Inh{176}{176}{Bedingung, dass $f = a_x^4 = 0$ drei gleiche Wurzeln hat}{195}
\Inh{177}{177}{Bedingung, dass $f = a_x^4 = 0$ ein vollständiges Quadrat ist}{196}
\InhPar{18}{Normalform von $f = a_x^4$; Transformation in die Normalform.}
\Inh{178}{178}{Formensystem der Normalform}{198}
\Inh{179}{179}{Transformation in die Normalform $x_1^4 + 6\,m\,x_1^2x_2^2 + x_2^2$}{199}
\Inh{180}{180}{Berechnung des Parameters $m$ der Normalform}{200}
\Inh{181}{181}{Berechnung des Moduls der Transformation aus dem Parameter $m$}{201}
\Inh{182}{182}{Rationale Transformation der biquadratischen Form}{202}
\Inh{183}{183}{Das Doppelverhältniss der vier Wurzeln von $a_x^4 = 0$}{203}
\InhPar{19}{Ueber die Formen, für welche $(f, f)^4 = 0$.}
\Inh{184}{184}{Einleitende Bemerkungen}{204}
\Inh{185}{185}{Die Coefficientenrelationen, die aus $(f, f)^4 = 0$ hervorgehen}{204}
\Inh{186}{186—187}{Die Formen mit mehrfachen Wurzeln}{206}
\NextFolio{IX}\Inh{188}{188}{Die Formen $f$ ohne mehrfache Wurzeln}{209}
\Inh{189}{189}{Die Formen des Tetraeders und Octaeders}{210}
\Inh{190}{190}{Die Ikosaederform}{212}
\Inh{191}{191}{Allgemeine Betrachtungen über reguläre Körper}{213}
\Inh{192}{192}{Octaederirrationalität}{214}
\Inh{193}{193}{Tetraederirrationalität}{215}
\Inh{194}{194}{Auflösung der Octaedergleichung}{216}
\Inh{195}{195}{Auflösung der Gleichung vierten Grades}{217}
\InhTheil{Dritter Theil.}{Systeme einzelner und simultaner Formen höheren Grades.}
\InhPar{20}{Ueberschiebung von Systemen.}
\Inh{196}{196}{Begriff des Systemes im Allgemeinen}{221}
\Inh{197}{197—198}{Ueberschiebung zweier Systeme}{221}
\Inh{199}{199}{Lehrsatz über das System, welches durch Ueberschiebung zweier \gesperrt{endlichen} Systeme entsteht}{223}
\Inh{200}{200}{Begriff des vollständigen Systemes}{224}
\Inh{201}{201}{Lehrsatz über das System, welches durch Ueberschiebung zweier \gesperrt{vollständiger} Systeme entsteht}{225}
\Inh{202}{202}{Begriff des relativ vollständigen Systemes}{227}
\Inh{203}{203—204}{Zwei Lehrsätze über \gesperrt{relativ vollständige} Systeme}{227}
\InhPar{21}{Beweis für die Endlichkeit des Formensystemes einer binären Form.}
\Inh{205}{205}{Gedankengang des Beweises}{231}
\Inh{206}{206}{Aufstellung der Hilfssysteme $(B^{(k)})$}{232}
\Inh{207}{207}{Eigenschaft derselben}{233}
\Inh{208}{208}{Zusammenfassung der Begriffe}{235}
\Inh{209}{209}{Beweis der Endlichkeit}{235}
\InhPar{22}{Das Formensystem der Form fünfter Ordnung.}
\Inh{210}{210}{Aufstellung der Systeme $(A^{(k)})$ und $(B^{(k)})$}{236}
\Inh{211}{211—212}{Ueberschiebung derselben}{237}
\Inh{213}{213}{Tabelle der 23 Formen des Systemes}{240}
\Inh{214}{214}{Uebernommene Formen}{241}
\Inh{215}{215}{Definition der Form $j$}{242}
\Inh{216}{216—220}{Ersetzung der Formen des Systemes durch eines ihrer Glieder}{243}
\Inh{221}{221}{Tabelle der nunmehr für gewisse Formen des Systemes eingeführten symbolischen Producte}{247}
\InhPar{23}{Relationen zwischen den Formen des Systemes.}
\Inh{222}{222}{Die Quadrate der vier linearen Covarianten $\alpha$, $\beta$, $\gamma$, $\delta$}{247}
\Inh{223}{223}{Die sechs simultanen Invarianten $M$, $N$, $P$, $R$ etc.\ derselben}{248}
\Inh{224}{224}{Berechnung von $N$}{249}
\NextFolio{X}\Inh{225}{225}{Beweis der Relation $(f, \tau)^2 = -\left\{\frac{2}{3}\,Aj + i\alpha\right\}$}{249}
\Inh{226}{226}{Berechnung von $M$}{250}
\Inh{227}{227}{Die Ueberschiebungen der quadratischen Formen $i$, $\tau$, $\vartheta$ übereinander}{251}
\Inh{228}{228}{Die Ueberschiebnngen von $\vartheta$ über $\alpha$, $\beta$, $\gamma$, $\delta$}{252}
\InhPar{24}{Typische Darstellung der Form fünften Grades.}
\Inh{229}{229}{Begriff der typischen Darstellung}{253}
\Inh{230}{230}{Die Ueberschiebungen $(f, \alpha^\varrho)^\varrho$}{254}
\Inh{231}{231}{Berechnung der typischen Coefficienten}{255}
\Inh{232}{232}{Typische Darstellung der Form $j$}{256}
\Inh{233}{233}{Darstellung von $f = a_x^5$ durch drei fünfte Potenzen}{257}
\Inh{234}{234—235}{Typische Darstellung der Form $f$, wenn $C = 0$}{258}
\Inh{236}{236—237}{Die Invariante $C$ ist gleich der Resultante von $j$ und $i$}{260}
\Inh{238}{238}{Typische Darstellung von $f$, wenn $B = 0$}{263}
\Inh{239}{239}{Beweis des Hilfssatzes hiezu: $(f, \gamma) = \frac{3}{2}\,\tau^2 + B\cdot(f, j)^2$}{263}
\Inh{240}{240}{Berechnung der typischen Coefficienten, wenn $B = 0$}{265}
\InhPar{25}{Die Discriminante und Auflösung der Gleichung fünften Grades.}
\Inh{241}{241—242}{Zwei Methoden zur Berechnung der Discriminante}{266}
\Inh{243}{243}{Auflösung specieller Gleichungen fünften Grades}{269}
\Inh{244}{244}{Erster Fall: $R = 0$, $M \gtrless 0$, $N \gtrless 0$}{270}
\Inh{245}{245—246}{Zweiter Fall: $R = 0$, $M = 0$, $N = 0$, also auch $\alpha = 0$}{270}
\Inh{247}{247}{Dritter Fall: $A = 0$, $B = 0$, $C = 0$, $\alpha = 0$, $j \gtrless 0$}{273}
\Inh{248}{248}{Vierter Fall: $B = 0$, $C = 0$, $\alpha = 0$, $j = 0$, $A \gtrless 0$}{273}
\Inh{249}{249}{Fünfter Fall: $A = 0$, $B = 0$, $C = 0$, $\alpha = 0$, $j = 0$}{274}
\InhPar{26}{Das Formensystem der Form sechsten Grades.}
\Inh{250}{250}{Aufstellung der Systeme $(A^{(i)})$ und $(B^{(i)})$}{275}
\Inh{251}{251}{Methode der Ueberschiebung derselben}{275}
\Inh{252}{252—257}{Die Reducenten}{276}
\Inh{258}{258}{Rückblick}{279}
\Inh{259}{259—260}{Ermittelung der Formen des vollständigen Systemes}{280}
\Inh{261}{261}{Tabelle der Formen des Systemes}{283}
\InhPar{27}{Relationen zwischen Formen des Systemes.}
\Inh{262}{262}{Einführung von Ueberschiebungsgliedern an Stelle der Ueberschiebungen}{283}
\Inh{263}{263}{Die sechs quadratischen Formen des Systemes}{284}
\Inh{264}{264}{Die fünf Invarianten des Systemes}{286}
\Inh{265}{265}{Die zweiten Ueberschiebungen von $\Delta$ und $k$ über die quadratischen Formen $l$, $m$, $n$}{286}
\Inh{266}{266}{Die Ueberschiebungen von $f$ über Producte von $l$, $m$, $n$}{287}
\Inh{267}{267}{Die Invarianten des simultanen Systemes $l$, $m$, $n$}{290}
\Inh{268}{268}{Die Relation für die schiefe Invariante}{291}
\NextFolio{XI}\InhPar{28}{Die Discriminante der Form sechsten Grades und irrationale Relationen.}
\Inh{269}{269—271}{Berechnung der Discriminante}{291}
\Inh{272}{272}{Irrationale Relationen bei Combinanten}{295}
\Inh{273}{273—276}{Als Beispiel die Functionaldeterminante sechsten Grades zweier biquadratischer Formen $f$ und $\varphi$}{296}
\Inh{277}{277}{Schlussbemerkungen}{301}
\InhPar{29}{Typische Darstellung der Form sechsten Grades.}
\Inh{278}{278—280}{Typische Darstellung im allgemeinen Falle}{302}
\Inh{281}{281}{Der specielle Fall $R = 0$}{304}
\InhPar{30}{Auflösung specieller Gleichungen sechsten Grades.}
\Inh{282}{282}{Ueberblick}{306}
\Inh{283}{283}{Erster Fall: $R = 0$, $A_{\nu\nu} \gtrless 0$}{307}
\Inh{284}{284—292}{Zweiter Fall: $R = 0$, $A_{\nu\nu} = 0$}{308}
\Inh{293}{293}{Dritter Fall: $A = 0$, $C = 0$}{318}
\Inh{294}{294}{Vierter Fall: $B = \frac{7}{50}\,A^2$, $C = -\frac{9}{500}\,A^3$}{319}
\InhPar{31}{Simultanes System einer quadratischen und cubischen Form.}
\Inh{295}{295}{Allgemeine Betrachtungen}{320}
\Inh{296}{296—299}{Aufstellung des simultanen Systemes von $f = a_x^2$ und $\varphi = \alpha_x^3$}{321}
\Inh{300}{300}{Einführung von Ueberschiebungsgliedern für die Formen des Systemes}{323}
\Inh{301}{301—303}{Relationen zwischen den Formen des Systemes}{324}
\Inh{304}{304}{Typische Darstellung: Allgemeiner Fall}{327}
\Inh{305}{305}{Typische Darstellung: Ausnahmefälle}{328}
\Inh{306}{306}{Resultante von $f$ und $\varphi$}{329}
\InhPar{32}{Simultanes System zweier cubischer Formen.}
\Inh{307}{307—309}{Aufstellung des Systemes}{330}
\Inh{310}{310—314}{Die linearen Formen $p$ und $\pi$ des Systemes}{334}
\Inh{315}{315}{Die biquadratische Covariante $\vartheta$}{338}
\Inh{316}{316}{Die cubischen und quadratischen Covarianten}{339}
\Inh{317}{317}{Die vier linearen Formen $(\Delta, p)$, $(\Delta, \pi)$, $(\nabla, p)$, $(\nabla, \pi)$}{340}
\Inh{318}{318}{Anderweitige lineare Formen}{340}
\Inh{319}{319}{Die Invarianten}{342}
\Inh{320}{320—321}{Die Invariantenrelation für $2\,\Omega^2$ und $\Omega\cdot J$}{344}
\Inh{322}{322}{Zusammenfassung}{345}
\InhPar{33}{Anwendungen des simultanen Systemes zweier cubischer Formen.}
\Inh{323}{323}{Typische Darstellung der quadratischen Covarianten $\Delta$, $\Theta$, $\nabla$}{346}
\Inh{324}{324}{Die typischen Coefficienten von $f$ und $\varphi$}{347}
\Inh{325}{325—326}{Die typischen Darstellungen von $f$ und $\varphi$ sind gegeben durch die partiellen Differentialquotienten von $F = -8\,\Omega^3(f\pi + \varphi p)$}{348}
\NextFolio{XII}\Inh{327}{327}{Die Resultante von $f$ und $\varphi$}{350}
\Inh{328}{328—331}{Fälle, in denen die typische Darstellung unmöglich ist}{350}
\InhPar{34}{Die Schwesterformen.}
\Inh{332}{332}{Einleitende Bemerkungen}{354}
\Inh{333}{333}{Jedes symbolische Product ist gleich einer rationalen Function von Covarianten, deren Nenner eine Potenz von $f$ ist}{355}
\Inh{334}{334}{Die Formen $\Psi_k = a_x^{n-k}(af)$ haben $f$ als Factor}{356}
\Inh{335}{335}{Definition der Schwesterformen $u_k$}{357}
\Inh{336}{336—337}{Stellung der Schwesterformen zum vollen System}{358}
\begin{center}
\rule{4em}{0.4pt}
\end{center}
\InhEnd

\NextFolio{1}\GTheil{Erster Theil.}{Processe für invariante Bildungen.}
\SecMark{Lineare Transformation und Faltungsprocess}\GSec{1}{Lineare Transformation und Faltungsprocess.}
\Art{1}{1}{1. Einführung der Symbolik}\textit{Einführung der Symbolik.} Jeder homogene algebraische Ausdruck $n^{\text{ten}}$ Grades zwischen zwei Variabeln $x_1$ und $x_2$ wird als \glqq \Example{8}binäre Form\grqq{} bezeichnet. Eine solche binäre Form ist allgemein dargestellt durch:
\weq{1}{f(x) = ax_1{}^n + bx_1{}^{n-1}x_2 + cx_1{}^{n-2}x_2{}^2 + \cdots + qx_2{}^n.}
Viele Untersuchungen lassen es bequemer erscheinen, an Stelle der einfachen Coefficienten $a$, $b$, $c \ldots$ etc. Grössen mit Binomialcoefficienten multiplicirt einzuführen, also $f(x)$ in der Form zu schreiben:
\weq{2}{f(x) = a_0x_1{}^n + \binom{n}{1}\bar a_1x_1{}^{n-1}x_2 + \binom{n}{2}\bar a_2x_1{}^{n-2}x_2{}^2 + \cdots \bar a_nx_2{}^n.}
Man kann noch einen Schritt weiter gehen. Der algebraische Ausdruck rechts erinnert in mehr als einer Beziehung an die binomische Entwicklung
\weq{3}{(a_1x_1+a_2x_2)^n = a_1{}^nx_1{}^n + \binom{n}{1}a_1{}^{n-1}a_2x_1{}^{n-1}x_2 + \binom{n}{2}a_1{}^{n-2}a_2{}^2x_1{}^{n-2}x_2{}^2 + \ldots a_2{}^nx_2{}^n,}
welche mit der Darstellung (2) die Homogeneität in $x_1$ und $x_2$, die Zahl und Dimension der Glieder und die Binomialcoefficienten gemein hat. Fügen wir hinzu, dass die $(n+1)$ Constanten der Form $f(x)$ durch die $(n+1)$ Producte $a_1{}^n$, $a_1{}^{n-1}a_2$, $a_1{}^{n-2}a_2{}^2\ldots a_2{}^n$ charakterisirt sein mögen, so ist die binäre Form $f(x)$ auch vollständig definirt durch den \Example{80}symbolischen Ausdruck:
\[
f(x) = (a_1x_1 + a_2x_2)^n = a_x{}^n,
\]
vermöge welchen
\[
\begin{array}{lcccl}
a_1{}^n & \text{als} & \text{Symbol} & \text{für} & \bar a_0 \\
a_1{}^{n-1}a_2 & \text{\quotedblbase } & \text{\quotedblbase } & \text{\quotedblbase } & \bar a_1 \\
a_1{}^{n-2}a_2{}^2 & \text{\quotedblbase } & \text{\quotedblbase } & \text{\quotedblbase } & \bar a_2 \\
\hdotsfor{5} \\
a_2{}^n & \text{als} & \text{Symbol} & \text{für} & \bar a_n
\end{array}
\]
zu gelten hat.

\NextFolio{2}\Art{2}{2}{2. Mehrere Symbole für ein- und dieselbe Form f}\textit{Mehrere Symbole für ein- und dieselbe Form $f$.} Diese eine Symbolreihe
\[
a_1{}^{n-k}a_2{}^k = \bar a_k
\]
genügt indess nicht, um jedes beliebige Aggregat aus den Coefficienten von $f$ in der Weise symbolisch darzustellen, dass man auch rückwärts aus dem symbolischen Ausdruck den wirklichen eindeutig zu bilden vermöchte. So wäre beispielsweise das Product $\bar a_2\cdot\bar a_3$ durch
\[
\bar a_2\cdot\bar a_3 = a_1{}^{n-2}a_2{}^2\cdot a_1{}^{n-3}a_2{}^3 = a_1{}^{2n-5}a_2{}^5
\]
symbolisch darzustellen. Aus dem Ausdrucke $a_1{}^{2n-5}a_2{}^5$ lässt sich aber umgekehrt das Product der wirklichen Coefficienten nicht mehr eindeutig bestimmen. Derselbe kann auch noch als Symbol für $\bar a_0\cdot\bar a_5$ und $\bar a_1\cdot\bar a_4$ gelten. Diese Undeutlichkeit lässt sich aber vermeiden, wenn man neben der einen Symbolreihe $a_1{}^{n-k}a_2{}^k$ noch so viel weitere Symbolreihen $b_1{}^{n-k}b_2{}^k$, $c_1{}^{n-k}c_2{}^k$, \ldots etc. einführt, als das betreffende Glied des Coefficientenaggregates unsymbolische Factoren $\bar a_k$ besitzt. In diesem Falle sind die symbolischen Ausdrücke
\[
\begin{aligned}
\bar a_2\cdot\bar a_3 &= a_1{}^{n-2}a_2{}^2\cdot b_1{}^{n-3}b_3 = c_1{}^{n-2}c_2\cdot d_1{}^{n-3}d_2{}^3 = \text{etc.}\\
\bar a_4{}^3 &= a_1{}^{n-4}a_2{}^4\cdot b_1{}^{n-4}b_2{}^4\ c_1{}^{n-4}c_2{}^4 = \text{etc.}\,,
\end{aligned}
\]
hin und zurück nur auf eine Weise zu deuten, in welcher Vertauschung auch die symbolischen Factoren rechts auftreten. Die Form $f$ selbst ist alsdann durch jedes der symbolischen Producte
\[
f = a_x^n = b_x^n = c_x^n = d_x^n = \text{etc.}
\]
in gleich berechtigter Weise repräsentirt.

Diese Symbolik, von der wir nunmehr in den meisten Untersuchungen Gebrauch machen werden, wurde zuerst von Aronhold (Crelle's Journ. Bd. 39 und 55) eingeführt, und von Clebsch (Crelle's Journ. Bd. 59) systematisch ausgebildet. Etwas früher als diese Beiden hatte Cayley eine andere symbolische Methode entwickelt, die im 30. Band von Crelle's Journ. 1846 niedergelegt ist. Beide Methoden erweisen sich in gleicher Weise fruchtbringend für die Untersuchungen der Invariantentheorie.

\textit{Beispiel.} Die quadratische binäre Form
\[
f(x) = \bar a_0x_1{}^2 + 2\bar a_1x_1x_2 + \bar a_2x_2{}^2
\]
ist symbolisch dargestellt durch
\[
f = a_1{}^2x_1{}^2 + 2a_1a_2x_1x_2 + a_2{}^2x_2{}^2 = a_x{}^2 = b_x{}^2 = c_x{}^2 = \text{etc.}
\]
Ihre Discriminante ist bekanntlich (vgl. auch Bd. I Nr.~182)
\[
\Delta_f = \bar a_0\,\bar a_2 - \bar a_1{}^2.
\]
\Folio{3}Dieses Coefficientenaggregat geht unter Einführung der symbolischen Coefficienten über in
\[
\Delta_f = a_1{}^2b_2{}^2 - a_1a_2b_1b_2,
\]
oder auch in
\[
\Delta_f = b_1{}^2a_2{}^2 - b_1b_2a_1a_2.
\]
Durch Addition dieser beiden Ausdrücke erhält man
\[
2\Delta_f = (a_1b_2 - b_1a_2)^2 = (ab)^2 \quad \text{(vgl. auch Bd. I Nr.~18)}
\]
als einfache symbolische Darstellung der Discriminante von $f$.

\Art{3}{3}{3. Lineare Transformation}\textit{\Example{50}Lineare Transformation.} Wir wollen nun zunächst untersuchen, in welcher Weise eine lineare Transformation den symbolischen Ausdruck einer binären Form ändert, und zu dem Zwecke uns auf ein einfaches Beispiel beschränken. Die quadratische Form
\weq{1}{f(x) = a_x{}^2 = \bar a_0x_1{}^2 + 2\bar a_1x_1x_2 + \bar a_2x_2{}^2}
unterwerfen wir der linearen Transformation:
\weq{I}{\left.\begin{aligned}
x_1 &= \xi_1y_1 + \eta_1y_2 \\
x_2 &= \xi_2y_1 + \eta_2y_2.
\end{aligned}\right\}}
Die Determinante
\[
\Delta = \begin{vmatrix} \xi_1 & \eta_1 \\ \xi_2 & \eta_2 \end{vmatrix} = (\xi\eta)
\]
der Substitutionscoefficienten nennen wir den \glqq Modul\grqq{} der Transformation. Das Resultat der Substitution (I) in (1) liefert:
\[
\begin{aligned}
\varphi(y) &= \bar a_0(\xi_1y_1+\eta_1y_2)^2 + 2a_1(\xi_1y_1+\eta_1y_2)(\xi_2y_1+\eta_2y_2)
\\
&\quad + \bar a_2(\xi_2y_1+\eta_2y_2)^2 \\
&= y_1{}^2(\bar a_0\xi_1{}^2 + 2\bar a_1\xi_1\xi_2 + \bar a_2\xi_2{}^2) \\
&\quad + 2y_1y_2(\bar a_0\xi_1\eta_1 + \bar a_1(\xi_2\eta_1+\xi_1\eta_2) + \bar a_2\xi_2\eta_2) \\
&\quad + y_2{}^2(\bar a_0\eta_1{}^2 + 2\bar a_1\eta_1\eta_2 + \bar a_2\eta_2{}^2).
\end{aligned}
\]
Setzt man hierin:
\weq{II}{\left.\begin{aligned}
\bar a_0\xi_1{}^2 + 2\bar a_1\xi_1\xi_2 + \bar a_2\xi_2{}^2 &= \bar A_0 \\
\bar a_0\xi_1y_1 + \bar a_1(\xi_2\eta_1+\xi_1\eta_2) + \bar a_2\xi_2\eta_2 &= \bar A_1
\\
\bar a_0\eta_1{}^2 + 2\bar a_1\eta_1\eta_2 + \bar a_2\eta_2{}^2 &= \bar A_2
\end{aligned}\right\}}
so wird durch die Transformation (I) aus $f(x)$
\weq{2}{\varphi(y) = \bar A_0y_1{}^2 + 2\bar A_1y_1y_2 + \bar A_2y_2{}^2.}
Führt man nun einestheils in $f(x)$ für die \Example{87}unsymbolischen Coefficienten $\bar a_0$, $\bar a_1$, $\bar a_2$ die Symbole $a_1{}^2$, $a_1a_2$, $a_2{}^2$ und ebenso für die Coefficienten $\bar A_0$, $\bar A_1$, $\bar A_2$ der transformirten Form $\varphi(y)$ die Symbole $A_1{}^2$, $A_1A_2$, $A_2{}^2$ ein, so erhalten die Relationen (II) die Form:
\[
\FolioM{4}\begin{aligned}
(a_1\xi_1+a_2\xi_2)^2 &= a_\xi{}^2 = A_1{}^2 = \bar A_0 \\
(a_1\xi_1+a_2\xi_2)(a_1\eta_1+a_2\eta_2) &= a_\xi a_\eta = A_1A_2 = \bar A_1 \\
(a_1\eta_1+a_2\eta_2)^2 &= a_\eta{}^2 = A_2{}^2 = \bar A_2.
\end{aligned}
\]
In derselben Weise ergeben sich für die Coefficienten $\bar A_2$ der transformirten $\varphi = A_y^n$ einer Form $f = a_x^n$ die Relationen:
\[
\bar A_k = A_1{}^{n-k}A_2{}^k = (a_1\xi_1+a_2\xi_2)^{n-k}(a_1\eta_1+a_2\eta_2)^k = a_\xi{}^{n-k}a_\eta^k.
\]
Man erkennt daraus folgendes Gesetz:
\begin{quote}
\glqq Bezeichnet man die ursprüngliche Form mit $f = a_x^n$, die transformirte mit $\varphi = A_y^n$, so gehen die symbolischen Coefficienten $A_1$, $A_2$ aus den symbolischen $a_1$, $a_2$ durch die Transformation:
\weq{III}{\left.\begin{aligned}
A_1 &= \xi_1a_1+\xi_2a_2 = a_\xi \\
A_2 &= \eta_1a_1+\eta_2a_2 = a_\eta
\end{aligned}\right\}}
hervor, eine Transformation, die den gleichen Modul $\Delta$ wie (I) besitzt, und sich von der ursprünglichen (I) nur dadurch unterscheidet, dass in den Coefficienten derselben die Horizontal- mit den Verticalreihen vertauscht sind.\grqq{}
\end{quote}

\Art{4}{4}{4. Cogredienz und Contragredienz}\textit{Cogredienz und \Example{14}Contragredienz.} Die Grössen $a_i$ einestheils und die Grössen $x_i$ anderntheils treten durch die Transformation in eine gewisse Beziehung, die man mit \gesperrt{Contragredienz} bezeichnet hat. Während nämlich die Grössen $x_i$ durch die Substitution (I) in die neuen Variabeln $y_i$ übergehen, transformiren sich die Grössen $a_i$ durch die Substitution (III) in die neuen Grössen $A_i$. Man nennt die Substitutionen (I) und (III) contragrediente Substitutionen, und ebendeshalb die Grössen $a_i$ und $x_i$ \gesperrt{contragrediente} Grössen.

Grössen, die denselben Substitutionen unterworfen sind, nennt man \gesperrt{\Example{11}cogrediente} Grössen. So werden wir im nächsten § Formen mit zwei Reihen Variabler $x$ und $y$ kennen lernen, welche wir als cogredient bezeichnen müssen.

Bei den \gesperrt{binären} Formen sind übrigens cogrediente und contragrediente Grössen nicht wesentlich verschieden. Denn lösen wir Substitutionen (III) nach $a_1$ und $a_2$ auf, so finden wir
\[
\begin{aligned}
(-a_2)\cdot\Delta &= \xi_1(-A_2) + \eta_1A_1 \\
a_1\cdot\Delta &= \xi_2(-A_2) + \eta_2A_1.
\end{aligned}
\]
Für $-a_2$ und $a_1$ ist also die Transformation genau die nämliche, wie für $x_1$ und $x_2$; oder mit anderen Worten: $x_1$ und $x_2$ sind mit $-a_2$ und $a_1$ cogredient. — Wir werden später von dieser Eigenschaft öfter Gebrauch machen, wenn wir in symbolischen Producten gemäss dieser Cogredienz $x_1$ durch $-a_2$, und $x_2$ durch $a_1$ ersetzen.

\NextFolio{5}\Art{5}{5}{5. Definition der Invarianten}\textit{Definition der \Example{43}Invarianten.} Betrachtet man nun zwei Reihen
symbolischer Coefficienten $A$ und $B$, nämlich
\[
\begin{array}{ll}
A_1 = a_1\xi_1 + a_2\xi_2 & B_1 = b_1\xi_1+b_2\xi_2\\
A_2 = a_1\eta_1+a_2\eta_2, & B_2 = b_1\eta_1+b_2\eta_2
\end{array}
\]
und bildet aus ihnen die Determinante
\[
\begin{vmatrix} A_1 & A_2\\ B_1 & B_2 \end{vmatrix} = (AB),
\]
so ist nach dem Multiplicationsgesetze für Determinanten (Bd.\,I Nr.~70)
\weq{1}{(AB) = \Delta\,.\,(ab),}
wobei $\Delta$ der Modul der Transformation (I) Nr.~\XR{3} ist.

Liegt daher ein beliebiges Product solcher Determinanten $(AB)$
vor, etwa $(AB)^\mu(AC)^\nu(BC)^\varrho$, so besteht immer die Beziehung
\weq{2}{(AB)^\mu(AC)^\nu(BC)^\varrho = \Delta^{\mu+\nu+\varrho}\cdot(ab)^\mu(ac)^\nu(bc)^\varrho.}
Dieselbe lehrt:
\begin{quote}
\glqq Irgend ein Product von Determinanten $(ab)\ldots$ aus symbolischen
Coefficienten $a, b, c\ldots$ ändert sich nicht [bis auf den
Factor $\Delta^\lambda$ des Substitutionsmoduls], sobald die Form
\[
f = a_x^n = b_x^n = c_x^n = \text{etc.}
\]
linear transformirt wird. Denn das von den Coefficienten der
transformirten Form
\[
\varphi = A_y^n = B_y^n = C_y^n = \text{etc.}
\]
gebildete gleiche Product unterscheidet sich seinem Werte nach
von dem ersteren nur um eine bekannte Potenz des Moduls, wie die
Beziehung (1) lehrt.\grqq{}
\end{quote}
Man sieht, solche symbolische Determinantenproducte sind linearen
Transformationen gegenüber unveränderliche algebraische Ausdrücke.
Nun stellen dieselben aber stets Aggregate der wirklichen
Coefficienten von $f$ dar, wenn nur jedes Symbol $a, b, c$ in
einer Potenz auftritt, welche gleich ist dem Grade der Form $f$
in $x$. Es existiren also für jede Form $f$ gewisse weitere
algebraische Formen ihrer Coefficienten, die bei linearer
Transformation unverändert bleiben.

Wir nennen dieselben \glqq Invarianten\grqq{} von $f$ und jedes symbolische
Product
\weq{3}{i = (ab)^\mu(ac)^\nu(bc)^\varrho\ldots}
stellt eine solche Invariante dar, vorausgesetzt, dass die Summe
aller Exponenten von $a$ sowohl, als von $b, c$ etc. gleich $n$
ist, wenn $n$ den Grad von $f$ in $x$ angiebt.

\Folio{6}Die Gleichung:
\weq{4}{(AB)^\mu(AC)^\nu(BC)^\varrho\ldots = \Delta^{\mu+\nu+\varrho}\cdot\cdot(ab)^\mu(ac)^\nu(bc)^\varrho\ldots}
ist also Definitionsgleichung für Invarianten. Sie sagt:
\begin{quote}
\glqq Eine Invariante ist eine solche Verbindung der Coefficienten von
$f$, welche die Eigenschaft hat, bis auf einen bekannten Factor
$\Delta^\lambda$ in ihrem Werthe unverändert zu bleiben, sei es,
dass man sie aus den Coefficienten der ursprünglichen, sei es,
dass man sie aus denen der transformirten Form bildet.\grqq{}
\end{quote}

\textit{Anmerkung.} Wir haben in Nr.~\XR{3} gesehen, dass durch lineare
Transformation das Symbol $a_1$ übergeht in $a_\xi$ und das
Symbol $a_2$ in $a_\eta$. Ersetzen wir also in dem
nicht\Example{66}symbolischen Ausdruck der Invariante $i$ den Coefficienten
$\bar a_0=a_1{}^n$ durch $a_\xi{}^n$,
$\bar a_1=a_1{}^{n-1}a_2$ durch $a_\xi{}^{n-1}a_\eta$ etc.,
so erhalten wir die entsprechende Invariante $I$ der
transformirten Form. Da nun aber nach Definitionsgleichung (4)
die Beziehung
\[
I = \Delta^\lambda\,.\,i
\]
bestehen muss, so folgt daraus durch dieselben Schlüsse, die wir
schon in Bd.\,I Nr.~141 bei Untersuchung der Resultante zweier
Formen gezogen haben, dass jede Invariante \gesperrt{\Example{40}homogen} und \gesperrt{\Example{47}isobar}
vom \Example{33}Gewichte $\lambda$ ist.

\Art{6}{6}{6. Definition der Covarianten}\textit{Definition der \Example{15}Covarianten.} Das symbolische Product $i$
(Nr.~\XR{5}, (3)) behält aber diese Invarianteneigenschaft noch bei,
wenn wir es mit symbolischen Factoren $a_x, b_x, c_x\ldots$
multipliciren. Denn ein solcher linearer Factor geht durch die
lineare Transformation nur wieder in einen linearen Factor über.
Multiplicirt man nämlich die erste der Relationen (III):
\[
\begin{aligned}
A_1 &= \xi_1 a_1 + \xi_2 a_2\\
A_2 &= \eta_1 a_1 + \eta_2 a_2
\end{aligned}
\]
mit $y_1$, die zweite mit $y_2$ und addirt, so erhält man:
\[
A_1y_1 + A_2y_2 = a_1(\xi_1y_1+\eta_1y_2) + a_2(\xi_2y_1+\eta_2y_2)
\]
oder
\[
A_y = a_x.
\]
Wir nennen ein solches symbolisches Product, das ausser den
Determinanten $(ab), (bc), \ldots$ etc.\ldots, — die wir in
Zukunft Factoren zweiter Art oder \gesperrt{\Example{49}Klammerfactoren} nennen
wollen, — auch noch Factoren $a_x, b_x, c_x, \ldots$ etc., d.\,i.
\gesperrt{Factoren \Example{24}erster Art} enthält, eine \gesperrt{Covariante}.

Die Definitionsgleichung für Covarianten ist sonach:
\weq{5}{(AB)^\mu(AC)^\nu(BC)^\varrho\ldots A_y^\sigma B_y^\tau C_y^\varkappa\ldots = \Delta^{\mu+\nu+\varrho\cdot\cdot}\cdot(ab)^\mu(ac)^\nu(bc)^\varrho\ldots a_x^\sigma b_x^\tau c_x^\varkappa\ldots}
\Folio{7}Sie sagt: \glqq Eine Covariante ist eine solche Verbindung der
Coefficienten und Variabeln von $f$, welche die Eigenschaft hat,
bei linearer Transformation von $f$ sich nur um einen Factor
$\Delta^\lambda$ zu ändern.\grqq{}

Auch hier muss — soll das symbolische Product eine wirkliche
Covariante der Form $n^{\text{ten}}$ Grades $f=a_x^n$ sein —
jedes Symbol in einer Potenz auftreten, die gleich $n$ ist,
d.\,h. es muss sein:
\weq{6}{\left.\begin{aligned}
\mu+\nu+\sigma\ldots &= n\\
\mu+\varrho+\tau\ldots &= n\\
\nu+\varrho+\varkappa\ldots &= n
\end{aligned}\right\}.}

\Art{7}{7}{7. Beispiele von simultanen Invarianten}\textit{Beispiele von \Example{78}simultanen Invarianten.} Ein symbolisches
Product wie (4) oder (5) kann auch eine Coefficientenverbindung
verschiedener Formen
\[
f = a_x^n, \quad \varphi = b_x^m, \quad \psi = c_x^r\ldots
\]
darstellen, und wir nennen es alsdann \glqq \gesperrt{simultane} Invariante,
bezw. Covariante\grqq{} dieser Formen. In diesem Falle muss
natürlich sein:
\weq{7}{\left.\begin{aligned}
\mu+\nu+\sigma\ldots &= n\\
\mu+\varrho+\tau\ldots &= m\\
\nu+\varrho+\varkappa\ldots &= r
\end{aligned}\right\}.}
Eine solche simultane Invariante ist z.\,B. die \Example{76}Resultante zweier
Formen. (Vgl. Bd.\,I Nr.~147.) So kann auch der Klammerfactor
$(a\alpha)$ als simultane Invariante der beiden linearen Formen
\[
\begin{aligned}
f &= a_1x_1 + a_2x_2\\
\varphi &= \alpha_1x_1 + \alpha_2x_2
\end{aligned}
\]
aufgefasst werden.

Ebenso ist die Determinante der Coefficienten dreier
quadratischer Formen
\[
\begin{aligned}
f &= \bar a_0x_1{}^2+2\bar a_1x_1x_2+\bar a_2x_2{}^2\\
\varphi &= \bar b_0x_1{}^2+2\bar b_1x_1x_2+\bar b_2x_2{}^2\\
\psi &= \bar c_0x_1{}^2+2\bar c_1x_1x_2+\bar c_2x_2{}^2
\end{aligned}
\]
eine simultane Invariante. Denn führt man in diese Determinante
\[
R = \begin{vmatrix}
\bar a_0 & \bar a_1 & \bar a_2\\
\bar b_0 & \bar b_1 & \bar b_2\\
\bar c_0 & \bar c_1 & \bar c_2
\end{vmatrix}
\]
die symbolischen Coefficienten ein, so wird sie
\[
R = \begin{vmatrix}
a_1{}^2 & a_1a_2 & a_2{}^2\\
b_1{}^2 & b_1b_2 & b_2{}^2\\
c_1{}^2 & c_1c_2 & c_2{}^2
\end{vmatrix}.
\]
\Folio{8}Diese Determinante hat den Werth (vgl. Bd.\,I Nr.~40, Anmerk.)
\[
R = (ab)(bc)(ac).
\]
Die Function $R$ lässt sich also durch ein symbolisches Product
darstellen und ist folglich Invariante.

\textit{Beispiele von In- und Covarianten einzelner Formen.} Die
cubische Form
\[
f(x) = a_x{}^3 = b_x{}^3 = c_x{}^3 = d_x{}^3 = \ldots =
\bar a_0x_1{}^3+3\bar a_1x_1{}^2x_2+3\bar a_2x_1x_2{}^2+\bar a_3x_2{}^3
\]
hat eine Covariante $(ab)^2a_xb_x$. Ihre nichtsymbolische Form
erhält man, indem man die symbolischen Coefficienten in dem
Producte
\[
\begin{aligned}
\Pi &= (a_1b_2-b_1a_2)^2(a_1x_1+a_2x_2)(b_1x_1+b_2x_2)\\
&= (a_1{}^2b_2{}^2-2a_1a_2b_1b_2+b_1{}^2a_2{}^2)(a_1b_1x_1{}^2+(a_1b_2+b_1a_2)x_1x_2+a_2b_2x_2)\\
&= (a_1{}^3b_1b_2{}^2-2a_1{}^2a_2b_1{}^2b_2+a_1a_2{}^2b_1{}^3)x_1{}^2\\
&\quad + (a_1{}^3b_2{}^3-2a_1{}^2a^2b_1b_2{}^2+a_1a_2{}^2b_1{}^2b_2+\cdots)x_1x_2\\
&\quad + (a_2a_1{}^2b_2{}^3-2a_1a_2{}^2b_1b_2{}^2+a_1{}^2a_2b_1{}^2b_2)x_2{}^2
\end{aligned}
\]
durch die nichtsymbolischen Coefficienten ersetzt.

Man erhält:
\[
\tfrac{1}{2}\Pi = (a_0a_2-a_1{}^2)x_1{}^2+(a_0a_3-a_1a_2)x_1x_2+(a_1a_3-a_2{}^2)x_2{}^2.
\]
Für die biquadratische Form
\[
f = a_x{}^4 = b_x{}^4 = \text{etc.} =
a_0x^4+4a_1x_1{}^3x_2+6a_2x_1{}^2x_2{}^2+4a_3x_1x_2{}^3+a_4
\]
existirt eine Invariante $(ab)^4$. Ihre nichtsymbolische Gestalt
geht aus der binomischen Entwicklung
\[
\begin{aligned}
\Pi_1 = (a_1b_2-b_1a_2)^4 &= a_1{}^4b_2{}^4-4a_1{}^3a_2b_1b_2{}^3\\
&\quad + 6a_1{}^2a_2{}^2b_1{}^2b_2{}^2-4a_1a_2{}^3b_1{}^3b_2+a_2b_1{}^4
\end{aligned}
\]
hervor, wenn man wieder die symbolischen Coefficienten durch
die wirklichen ersetzt. Man erhält:
\[
\Pi = a_0a_4-4a_1a_3+6a_2{}^2-4a_3a_1+a_4a_0,
\]
oder
\[
\Pi = (ab)^4 = 2(a_0a_4-4a_1a_3+3a_2{}^2).
\]

\Art{8}{8}{8. Eigenschaften der In- und Covarianten, die aus dem symbolischen Producte direct erkennbar sind}\textit{Eigenschaften der In- und Covarianten, die aus dem
symbolischen Producte direct erkennbar sind.} Aus den bisherigen
Entwicklungen ist klar, dass alle symbolischen Producte, wenn sie
nur die Symbole in der geeigneten Anzahl enthalten, Invarianten
oder Covarianten von binären Formen repräsentiren. Daraus geht
hervor, dass diese In- und Covarianten, soweit sie sich durch
solche Producte darstellen lassen, \gesperrt{\Example{31}ganze} und \gesperrt{rationale} Functionen
der Coefficienten der ursprünglichen Formen sind. Sie sind
überdies \gesperrt{homogen} in den Variabeln
\Folio{9}wie in den Coefficienten; den \Example{36}Grad in den Variabeln erkennt man aus
der Anzahl der Factoren erster Art, den Grad in den Coefficienten
aus der Anzahl der verschiedenen Symbole, welche in dem Producte
auftreten. Da die Factoren erster Art bei Transformation in sich
selbst übergehen, so ist der Exponent des Moduls $\Delta$, den die
Covariante nach der Transformation als Factor erhält, gleich der Zahl
der Klammerfactoren überhaupt.

Nun lehrt die Definitionsgleichung für Invarianten $I = \Delta^\varrho \cdot i$
auch, dass die Invariante \gesperrt{isobar} ist vom Gewichte $\varrho$, wie wir in
Nr.~\XR{5} gesehen haben. Da aber der Modulexponent gleich der Zahl der
Klammerfactoren ist, so giebt sonach diese Zahl stets auch das Gewicht
der Invariante an, während das Gewicht der Covariante sich
zusammensetzt aus der Zahl $\varrho$ der Klammerfactoren plus dem Grade
$m$ der Covariante in den Variabeln $x$. Ist $\varrho$ eine gerade Zahl, so
nennen wir die betreffende Form auch eine Form \Example{26}geraden
Charakters (forme droite); so die in Nr.~\XR{7} berechnete
Invariante $(ab)^4$ und die Covariante $(ab)^2 a_x b_x$. Ist dagegen
$\varrho$ ungerade, so heissen wir die Form eine Form ungeraden
Charakters (forme gauche) oder auch \Example{44}schiefe Invariante,
resp. Covariante; so die in Nr.~\XR{7} berechnete simultane Invariante
$(ab)(bc)(ac)$. Wir werden später sehen: Die Quadrate von schiefen
Formen lassen sich durch Formen geraden Charakters darstellen.

Ein symbolisches Product $\Pi$ kann indessen auch, wenn die
symbolischen Coefficienten durch die wirklichen ersetzt werden, auf
einen Ausdruck führen, der identisch verschwindet. Dies tritt unter
anderm immer dann ein, sobald es bei Vertauschung zweier
gleichwerthiger Symbole \gesperrt{nur} sein Zeichen ändert. Denn durch
Vertauschung zweier Symbole, welche dieselbe Form darstellen, kann
sich die wirkliche Covariante $C$ nicht ändern, da es ja gleichgiltig
ist, ob ich beispielsweise $\bar a_3\cdot\bar a_5$ durch
$a_1^{n-3}a_2^3 \cdot b_1^{n-5}b_2^5$ oder durch
$b_1^{n-3}b_2^3 \cdot a_1^{n-5}a_2^5$ repräsentire. Nun ist also vor
der Vertauschung
\[
C = \Pi,
\]
nach derselben
\[
C = -\Pi,
\]
demnach:
\[
2C = 0, \quad \text{also} \quad C = 0.
\]
So ist z.\,B. für die quadratische Form $f = a_x^2 = b_x^2$ die
Covariante $(ab) a_x b_x$ identisch Null; so verschwindet für die
cubische Form $\varphi = a_x^3 = b_x^3$ die Invariante $(ab)^3$. Der
Umstand, dass die Co- und Invarianten ganze rationale und homogene
Functionen in den Coefficienten einer Form $f = a_x^n$ sind, lehrt
uns auch, dass sie symmetrische Functionen der Wurzeln $a_i$ von
$f = 0$ sein müssen. Bezeichnen wir mit $\alpha_{ix}$ die
\Folio{10}$n$ \gesperrt{linearen} Factoren von $f = 0$, so können wir auch sagen: Jede
Covariante oder Invariante von $f$ ist eine \gesperrt{simultane} Covariante\GNote{Vgl. auch Nr.~\XR{39} und Nr.~\XR{94}.} oder Invariante der $n$ linearen Formen $\alpha_{ix}$,
welche symmetrisch ist in den Symbolen $\alpha_i$, und umgekehrt:
Jede simultane und in $\alpha_i$ symmetrische Covariante der $n$
linearen Formen $\alpha_{ix}$ ist eine Covariante von
\[
f = \alpha_{1x} \,.\, \alpha_{2x} \,.\, \alpha_{3x} \dots \alpha_{nx} = a_x^n.
\]
Es tritt nun die Frage auf: Wie ist eine in symbolischen
Coefficienten von $f = a_x^n = b_x^n = $ etc. gegebene Covariante
darstellbar durch die Wurzeln von $f = 0$, und umgekehrt: wie kann man
eine simultane symmetrische Covariante der $\alpha_{ix}$ zurückführen
auf ein symbolisches Product in den Coefficienten von $f$. Wenn es
nun auch nicht unser Zweck ist mit Wurzeln zu rechnen, so werden wir
doch an geeigneter Stelle (vergl. Nr.~\XR{39} und Nr.~\XR{94}) wenigstens eine
allgemeine Methode zur Beantwortung beider Fragen geben.

Den Beweis, dass \gesperrt{jede} Covariante oder Invariante sich überhaupt durch
ein symbolisches Product, oder durch eine Summe solcher, darstellen
lässt, werden wir später kennen lernen. (\S\,9). Ich werde indess bis
dahin von diesem Satze auch keinen Gebrauch machen.

\Art{9}{9}{9. Definition des Faltungsprocesses}\textit{Definition des \Example{25}Faltungsprocesses.} Aus einem symbolischen
Producte
\[
P = (ab)^\mu (ac)^\nu (bc)^\varrho \, \dots\dots \, a_x^\sigma b_x^\tau c_x^\varkappa
\]
lassen sich eine Reihe anderer ableiten durch eine sehr einfache
Operation. Man greift zwei Factoren erster Art mit \gesperrt{verschiedenen}
Symbolen heraus, etwa $a_x$ und $b_x$ und setzt an ihre Stelle den
Klammerfactor $(ab)$. Dieses Verfahren nennt Gordan
\gesperrt{falten}, und den Process selbst \glqq Faltungsprocess\grqq{}.
Man kann auch umgekehrt das Product \gesperrt{entfalten}, indem man
einen Klammerfactor $(ab)$ in $P$ durch $a_x b_x$ ersetzt. Der
Faltungsprocess ist ein rein symbolischer Process. Es kann ihm keine
Bedeutung unterlegt werden, die durch eine wirklich rechnerische
Operation ihren Ausdruck findet. Die Faltung kann gleichzeitig mehr
als einmal vorgenommen werden, nämlich gerade so oft, als sich
verschiedene Factorenpaare erster Art im Producte gleichzeitig
gruppiren lassen.

Ich will hier durch Faltung einige In- und Covarianten der cubischen
Form herleiten. Es sei
\[
f = a_x^3 = b_x^3 = c_x^3 = d_x^3 = \text{etc.}
\]

\Folio{11}1) Durch zweimalige Faltung des Productes
\[
\Pi = a_x^3 \,.\, b_x^3
\]
erhält man die Covariante
\[
\Delta = (ab)^2 a_x b_x.
\]
Die Formen $(ab) a_x^2 b_x^2$, $(ab)^3$, welche durch einmalige bezw.
dreimalige Faltung daraus erhalten werden, sind identisch null nach
den Bemerkungen am Schlusse von Nr.~\XR{8}.

2) Aus dem Producte
\[
\Delta^2 = (ab)^2 a_x b_x \,.\, (cd)^2 c_x d_x
\]
erhält man durch zweimalige Faltung entweder:
\[
R = (ab)^2 (cd)^2 (ac) (bd)
\]
oder:
\[
R_1 = (ab)^2 (cd)^2 (bc) (ad) .
\]
Beide Producte stellen offenbar dieselbe Invariante dar; denn das
zweite geht aus dem ersten durch die berechtigte Vertauschung von $b$
mit $a$ hervor.

3) Aus dem Producte
\[
\Delta \,.\, f = (ab)^2 a_x b_x \,.\, c_x^3
\]
erhält man durch einmalige Faltung entweder
\[
Q = (ab)^2 (ac) b_x c_x^2
\]
oder:
\[
Q_1 = (ab)^2 (bc) a_x c_x^2 ,
\]
und auch hier ist wieder $Q_1 = Q$, wie man erkennt, wenn $a$ mit $b$
vertauscht wird.

\Art{10}{10}{10. Zusammenhang der durch Faltung entstehenden Producte}\textit{Zusammenhang der durch Faltung entstehenden Producte.}
Für alle späteren Untersuchungen, insbesondere für die
Systembildung, ist der Faltungsprocess von einschneidender Bedeutung
geworden. (Vergl. auch Camille Jordan, Liouville Journ.
sér. 3, Bd. 2 und 5.) Alle durch ihn aus einem Producte $A$ — wir
wollen es \gesperrt{Stammproduct} nennen — hervorgehenden neuen
Producte haben symbolisch wenigstens einen engen Zusammenhang. Sie
haben von vornherein einen gemeinsamen symbolischen Factor, nämlich
die Klammerfactoren, welche bereits das Stammproduct besass und auf
welche ja der Faltungsprocess keinen Einfluss hat. Diese
Klammerfactoren werden unter Umständen von Wichtigkeit, insofern sie
eine ganze Gruppe von symbolischen Producten charakterisiren können,
die aus gewissen Betrachtungen ausgeschlossen werden dürfen. (Vergl.
auch \glqq Reducenten\grqq{} Nr.~\XR{123}.)

\Folio{12}Eine bestimmte Zahl von Faltungen kann natürlich, wie schon an den
letzten Beispielen Nr.~\XR{9} ersichtlich war, an einem Producte auf
verschiedene Arten vorgenommen werden. Sind insbesondere $A_1$ und
$A_2$ zwei solche durch $\mu$ Faltungen aus $A$ entstandene Producte,
dass $A_1$ durch \gesperrt{einmalige in zwei Symbolfactoren vorgenommene}
Vertauschung gleichberechtigter Symbole $a$ und $b$, oder $a$ und $c$,
$b$ und $c$ etc. in $A_2$ übergeht, so heissen $A_1$ und $A_2$
\gesperrt{\Example{7}benachbarte} symbolische Producte. So sind:
\[
\left.\begin{aligned}
A_1 &= (ac)\, b_x \,.\, Q \\
A_2 &= (ab)\, c_x \,.\, Q
\end{aligned}\right\}
\]
einestheils, und
\[
\left.\begin{aligned}
A_1 &= (ad)\, (bc) \,.\, Q \\
A_2 &= (cd)\, (ba) \,.\, Q
\end{aligned}\right\}
\]
anderntheils Nachbarproducte, wobei mit $Q$ die den
Producten $A_1$ und $A_2$ gemeinschaftlichen Factoren bezeichnet sein
mögen. Es ist klar, dass alle durch $\mu$-malige Faltung aus $A$
entstehenden symbolischen Producte sich stets so ordnen lassen, dass
immer das vorausgehende mit dem nachfolgenden benachbart ist. Hat man
eine Reihe symbolischer Producte
\[
A_1, \ A_2, \ A_3 \dots A_m,
\]
welche alle homogen in den Coefficienten der nämlichen Formen $f$,
$\varphi$, $\psi \dots$, also auch deren Symbolen $a$, $b$, $c \dots$,
$\alpha$, $\beta$, $\gamma \dots$ und homogen in den Variabeln $x_1$,
$x_2$ sind, so kann man sie stets aus ein und demselben Stammproduct
durch $\mu$-malige Faltung entstanden denken, und demnach ist es immer
möglich, wenn sie nicht benachbart sein sollten, zwischen je zwei
$A_i$ und $A_k$ eine Reihe von Producten
\[
M_1 M_2 \dots M_r; \ N_1, N_2 \dots N_s; \ \dots.
\]
einzuschalten, so dass $A_1$ mit $A_m$ durch eine Kette von
Nachbargliedern zusammenhängt. Dies wird bei manchen grundlegenden
Untersuchungen von Wichtigkeit und ich werde daher die ebengemachten
Bemerkungen am Schlusse dieses \S{} durch ein Beispiel erläutern.

\Art{11}{11}{11. Der Identitäts- und Productsatz}\textit{Der Identitäts- und \Example{67}Productsatz.} Sehr häufig erwächst die
Aufgabe, symbolische Producte, die durch Faltung aus einem
Stammproduct entstehen, in andere umzuformen. Hierzu wird unter andern
Hilfsmitteln in sehr fruchtbringender Weise die Identität\GNoteText{Die Richtigkeit dieser Identität haben wir in Bd.\,I
Nr.~34 gezeigt; man kann sie übrigens leicht verificiren, wenn man in
der Determinante
\[
\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_x & b_x & c_x \end{vmatrix} ,
\]
die mit $x_1$ multiplicirt gedachte erste und die mit $x_2$ multiplicirt gedachte zweite Zeile von der dritten subtrahirt.}
\weq{I}{a_x(bc) + b_x(ca) + c_x(ab) = 0\GMark }
\Folio{13}verwendet, welche wir auch, indem wir $x_1$ durch $d_2$ und $x_2$ durch
$-d_1$ ersetzen, in der Form schreiben können
\weq{II}{(ad)(bc) + (bd)(ca) + (cd)(ab) = 0,}
oder auch, wenn wir in (I)
für $c_1$ schreiben $y_2$, für $c_2$ dagegen $-y_1$,
in der Form
\weq{III}{a_xb_y - b_xa_y = (ab)(xy).}
Mit Hilfe dieser dritten Form des \Example{41}Identitätssatzes können wir z.\,B.
direct zeigen, dass sich ein symbolisches Product, welches nicht identisch
verschwindet, und dessen \gesperrt{zumeist} auftretender Klammerfactor mit
\gesperrt{gleichberechtigten} Symbolen in ungerader Potenz vorhanden ist, immer
in andere verwandeln lässt, die diesen Klammerfactor in \gesperrt{gerader} Potenz
besitzen. Denn nehmen wir an, die im Producte $P$ zu höchst vorkommende
Potenz eines Klammerfactors sei $(ab)^{2\mu+1}$, dann hat $P$ die Form
\[ P = (ab)^{2\mu+1}\cdot Q \]
und $Q$ enthält im Allgemeinen die Symbole $a$ und $b$ — mindestens
einmal, wenn $P\gtrless 0$ — noch in beliebigen andern Verbindungen,
die wir, wenn $\xi, \eta, \zeta, \tau \ldots$ \gesperrt{beliebige} Grössen, mit
$a_\xi, b_\eta, a_\zeta, b_\tau \ldots$ etc. bezeichnen können. Es ist dann
\[ P = (ab)^{2\mu+1} a_\xi b_\eta a_\zeta b_\tau \ldots \times \overline{Q}, \]
wo nun $\overline{Q}$ weder ein Symbol $a$ noch ein Symbol $b$ enthält.
Für jedes Factorenpaar $a_\xi b_\eta, a_\zeta b_\tau \ldots$ können wir
schreiben:
\[ \tfrac{1}{2}\{(a_\xi b_\eta + b_\xi a_\eta) + (a_\xi b_\eta - b_\xi a_\eta)\}, \ldots \]
oder nach (III):
\[ \tfrac{1}{2} (a_\xi b_\eta + b_\xi a_\eta) + \tfrac{1}{2} (ab)(\xi\eta), \text{ etc.,} \]
so dass, wenn $\varrho$ solche Factorenpaare vorhanden sind, $P$ übergeht in
\[
P = \frac{(ab)^{2\mu+1}}{2^\varrho}\{a_\xi b_\eta + b_\xi a_\eta\}\cdot
\{a_\zeta b_\tau + b_\zeta a_\tau\}\ldots \times \overline{Q}
+ \frac{(ab)^{2\mu+1}}{2^\varrho}\sum \bar Q_i.
\]
Der erste Term rechts ist Null, da er durch Vertauschung von $a$ mit
$b$ nur sein Zeichen ändert. Jedes Glied $\bar Q_i$ in der Summe des zweiten
\Folio{14}Termes enthält aber mindestens \gesperrt{Einen} Factor $(ab)$, und es wird
sonach in der That:
\[ P = \frac{1}{2^\varrho}\cdot (ab)^{2\mu+2}\sum \overline{\overline{Q}}_i. \]

Wir werden jede der drei obigen Relationen (I), (II), (III) stets
kurz als \glqq \gesperrt{Identitätssatz}\grqq{} bezeichnen. Aus der ersten von ihnen
leiten wir eine weitere ebenfalls häufig zu benutzende Identität ab,
indem wir $c_x (ab)$ auf die rechte Seite schaffen und dann quadriren.
Es kommt nach einer einfachen Umstellung:
\weq{IV}{a_xb_x(ac)(bc) = \tfrac{1}{2}\{(bc)^2a_x^2 + (ac)^2b_x^2 - (ab)^2c_x^2\}}
oder für $x_1 = -d_2$, $x_2 = d_1$
\weq{V}{(ad)(bd)(ac)(bc) = \tfrac{1}{2}\{(bc)^2(ad)^2 + (ac)^2(bd)^2 - (ab)^2(cd)^2\}.}
Diese beiden Identitäten belegen wir mit dem Namen \glqq \gesperrt{Productsatz}\grqq{}.

\Art{12}{12}{12. Ein Beispiel symbolischer Rechnung}\textit{Ein Beispiel symbolischer Rechnung.} Ich will die allgemeinen
Betrachtungen dieses § über Symbolik schliessen, indem ich an einem
Beispiel einen Theil der bisher entwickelten Begriffe zusammenfassend
erläutere. Wir stellen uns nämlich die Aufgabe, irgend eine Relation
zwischen symbolischen Producten $A_i$, also eine ganze rationale Function
\[ F(A_i) = 0, \]
welche homogen in den Coefficienten und Variabeln ist, und deren
einzelne Glieder $G_i$ weder identisch verschwinden noch sich gegenseitig
aufheben, so umzuformen, dass sie die Gestalt
\weq{VI}{F(A_i) = \sum_1^\lambda \{(bc)a_x + (ca)b_x + (ab)c_x\}\varphi_\lambda = 0}
annimmt, aus welcher das identische Verschwinden der Function $F(A_i)$
direct ersichtlich ist. Die Möglichkeit dieser Umformung liegt in der
Beziehung, welche vermöge des Identitätssatzes zwischen zwei Nachbargliedern
der Function $F(A_i)$ besteht\GNote{Einen strengen Beweis der Relation (VI) wollen wir später bringen. (\S~10.)}. Sind nämlich $G_\lambda$ und $G_\mu$
zwei Nachbarglieder
\[
\begin{aligned}
G_\lambda &{}= (ac)b_x\cdot Q &&\text{oder} &&{}= (ad)(bc)Q\\
G_\mu &{}= (ab)c_x\cdot Q &&\text{oder} &&{}= (cd)(ba)Q,
\end{aligned}
\]
so ist ihre Differenz unter Anwendung des Identitätssatzes durch
\weq{1}{\left.\begin{aligned}
G_\mu - G_\lambda &{}= \{(ab)c_x + (bc)a_x + (ca)b_x\}Q - a_x(bc)\cdot Q\\
\text{resp.}\quad G_\mu - G_\lambda &{}= \{(\alpha d)(bc) + (bd)(ca) + (cd)(ab)\}Q - (ca)(bd)Q
\end{aligned}\right\}}
\Folio{15}darstellbar, wobei $Q$ immer die gemeinschaftlichen Symbolfactoren von
$G_\mu$ und $G_\lambda$ bedeutet.

Sind aber $G_\varkappa$ und $G_\varrho$ keine benachbarten Glieder, so können wir
gleichwohl noch ihre Differenz in der Form darstellen
\weq{2}{\left.\begin{aligned}
G_\varkappa - G_\varrho &{}= \sum_1^\lambda \{(bc)a_x + b_x(ca) + (ab)c_x\}Q_\lambda + \sum_1^\lambda r_x(pq)\cdot Q_\lambda\\
&{}+ \sum_1^\lambda \{(ad)(bc)+(bd)(ca)+(cd)(ab)\}Q'_\lambda+\sum_1^\lambda (rs)(pq)\cdot Q'_\lambda
\end{aligned}\right\}}
wobei $p, q, r, s$ für irgend welche Combination der Symbole $a, b, c, d$
stehen. Denn wegen der vorausgesetzten Homogeneität in Coefficienten
und Variabeln, können wir zwischen $G_\varkappa$ und $G_\varrho$ eine Reihe von
Gliedern
\[ M_1, \ M_2, \ M_3 \ldots M_s \]
einschalten, so dass in der Reihe
\[ G_\varkappa \ M_1 \ M_2 \ M_3 \ldots G_\varrho \]
jedes vorausgehende mit dem nachfolgenden Gliede benachbart ist.
Dann ist aber
\[ G_\varkappa - G_\varrho = (G_\varkappa - M_1) + (M_1 - M_2) + (M_2 - M_3) + \ldots (M_s - G_\varrho) \]
und für jede Differenz rechts lässt sich nun aus Formel (1) ein Werth
einführen, wodurch wir zu Formel (2) gelangen.

In welcher Weise nun diese beiden Identitäten (1) und (2) verwendet
werden, um irgend eine Relation $F(A_i) = 0$ in die Form
\[ \sum \{(bc)a_x + (ca)b_x + (ab)c_x\}\varphi_\lambda = 0 \]
zu bringen, will ich an folgendem Beispiel zeigen. In der allgemeinen
Darstellung § 10 werde ich darauf zurückkommen.

Es seien $f = a_x^3 = b_x^3$ und $\varphi = \alpha_x^3 = \beta_x^3$ zwei cubische Formen,
dann besteht zwischen den beiden simultanen Covarianten
\[
\begin{aligned}
G_1 &{}= (\alpha\beta)^2 (ab)(a\alpha)(a\beta)b_x^2\\
G_2 &{}= (ab)^2 (\alpha\beta)(\alpha a)(\alpha b)\beta_x^2
\end{aligned}
\]
die Relation
\[ F(G_i) = G_1 + G_2 = 0. \quad \text{(Vergl. auch Nr.~\XR{312}, \XR{5}.)} \]

Es handelt sich nun darum, $F(G_i)$ durch eine Summe darzustellen, deren
einzelne Summanden Differenzen von Nachbargliedern sind. Zu dem
Zwecke genügt ist hier in $G_1$: $a$ mit $b$, in $G_2$: $\alpha$ mit $\beta$ zu vertauschen.
Die Summe der so entstehenden zwei Glieder, die wir mit
\[
\FolioM{16}\begin{aligned}
-G_1' &{}= (\alpha\beta)^2 (ba)(b\alpha)(b\beta)a_x^2\\
-G_2' &{}= (ab)^2 (\beta\alpha)(\beta a)(\beta b)a_x^2
\end{aligned}
\]
bezeichnen wollen, ist dann wiederum gleich $F(G_i)$ und demnach:
\weq{3}{2F(G_i) = G_1 - G_1' + G_2 - G_2'.}
Nun sind aber anderntheils die symbolischen Producte
\[
\begin{aligned}
M_1 &{}= (\alpha\beta)^2 (ab)(a\alpha)(b\beta)a_xb_x\\
M_2 &{}= (ab)^2 (\alpha\beta)(\alpha a)(\beta b)\alpha_x\beta_x
\end{aligned}
\]
zu $G_1$ und $+G_1'$, resp. $G_2$ und $+G_2'$ benachbart; wenn wir daher
Gleichung (3) in die Form
\weq{4}{2F(G_i) = (G_1 - M_1) + (M_1 - G_1') + (G_2 - M_2) + (M_2 - G_2')}
bringen, so sind die einzelnen Differenzen rechts Differenzen von
Nachbargliedern.

Unter Benutzung der Gleichung (1) geht demnach die Relation (4)
über in:
\[
\begin{aligned}
2F(G_i) &{}= \{(b\beta)a_x + (\beta a)b_x + (ab)\beta_x\}(\alpha\beta)^2(ab)(a\alpha)b_x\\
&{}\quad - (\alpha\beta)^2(ab)^2(a\alpha)b_x\beta_x\\
&{}\quad + \{(b\alpha)a_x + (\alpha a)b_x + (ab)\alpha_x\}(\alpha\beta)^2(ab)(b\beta)a_x\\
&{}\quad - (\alpha\beta)^2(ab)^2(b\beta)a_x\alpha_x\\
&{}\quad - \{(b\beta)\alpha_x + (\beta\alpha)b_x + (\alpha b)\beta_x\}(ab)^2(\alpha\beta)(\alpha a)\beta_x
\\
&{}\quad + (\alpha\beta)^2(ab)^2(a\alpha)b_x\beta_x\\
&{}\quad - \{(a\beta)\alpha_x + (\beta\alpha)a_x + (\alpha a)\beta_x\}(ab)^2(\alpha\beta)(\beta b)\alpha_x\\
&{}\quad + (\alpha\beta)^2(ab)^2(b\beta)a_x\alpha_x.
\end{aligned}
\]
Die letzten Terme der vier Zeilen heben sich gegenseitig auf; die
ersten Terme aber sind paarweise gleich, indem der erste Term der
zweiten Zeile durch Vertauschung der gleichberechtigten Symbole $\alpha$
und $\beta$ und der erste Term der dritten aus dem ersten der vierten
Zeile durch Vertauschung von $a$ mit $b$ hervorgeht. Also ist in der
That
\[
\begin{aligned}
F(G_i) &{}= \{(b\beta)a_x + (\beta a)b_x + (ab)\beta_x\}(\alpha\beta)^2(ab)(a\alpha)b_x\\
&{}\quad - \{(b\beta)\alpha_x + (\beta\alpha)b_x + (\alpha b)\beta_x\}(ab)^2(\alpha\beta)(\alpha a)\beta_x = 0
\end{aligned}
\]
oder
\weq{I}{F(G_i) = \sum \{(rs)p_x + (sp)r_x + (pr)s_x\}\varphi_\lambda = 0.}
In ähnlicher Weise kann man jede Relation in die Form (I) bringen.
(Siehe Evectantenprocess).

\NextFolio{17}\SecMark{Process der Polarenbildung}\GSec{2}{Process der \Example{63}\Example{65}Polarenbildung.}

\Art{13}{13}{13. Definition der Polare einfacher Formen}\textit{Definition der Polare einfacher Formen.} An der binären Form $f=a_x^n$ können wir folgende symbolische Operation vornehmen. Wir sondern $\mu$ Factoren $a_x$ von $a_x^n$ ab und ersetzen sie durch gleich viel Factoren $a_y$. Die so entstehende Form
\weq{1}{f_{y^\mu} = a_x^{n-\mu}a_y^\mu}
nennen wir $\mu^{\text{te}}$ \gesperrt{Polare} der Form $a_x^n$, und den eben geschilderten einfachen Process: \gesperrt{Polarenprocess}. Man erkennt, dass jede Form $n^{\text{ten}}$ Grades $n+1$ Polaren besitzt, indem wir der Zahl $\mu$ alle Werthe von 0 bis $n$ beilegen. Eine höhere Polare von $f$ als die $n^{\text{te}}$ ist stets identisch null. Die $(n-\mu)^{\text{te}}$ Polare ist:
\weq{2}{f_{y^{n-\mu}} = a_x^\mu a_y^{n-\mu}.}
Man sieht, dass beide Polaren (1) und (2) durch Vertauschung von $x$ mit $y$ aus einander hervorgehen. Diese Thatsache, dass alle Polaren, deren Grad $>\tfrac{n}{2}$ ist, aus den vorhergehenden durch Vertauschung von $x$ mit $y$ erhalten werden, wird später bei Berechnung von Polaren complicirter Formen von Wichtigkeit.

Ich will diesen sehr einfachen Process im Interesse späterer Betrachtungen etwas umständlicher formuliren. Um $f_{y^\mu}$ zu bilden, kann man sich nämlich die $n$ Factoren $a_x$ von $f$ momentan durch $n$ lineare Factoren
\[ r_{1x},\ r_{2x},\ r_{3x}\ldots r_{nx} \]
ersetzt denken. Das entstehende Product wird nun $\mu$ mal polarisirt, indem man in allen Combinationen je $\mu$ Factoren $r_{kx}$ durch die $\mu!$ Permutationen gleichviel entsprechender Factoren $r_{ky}$ ersetzt. Dadurch entstehen $\binom{n}{\mu}\mu! = n(n-1)(n-2)\ldots(n-\mu+1)$ Glieder, nämlich gerade so viel, als die Anzahl aller Variationen von $n$ Elementen zur $k^{\text{ten}}$ Klasse beträgt. Bildet man deren Summe, dividirt dieselbe durch diese Anzahl, und ersetzt hierauf wieder alle Symbole $r_k$ durch $a$, so entsteht gerade wieder das Product $a_x^{n-\mu}a_\mu^y$. Es ist also:
\[
\begin{aligned}
f_{y^{n-\mu}} &= a_x^{n-\mu}a_y^\mu\\
&= \binom{n}{\mu}\mu!\cdot\sum r_{i_1y}r_{i_2y}\ldots r_{i_\mu y}\cdot\frac{f}{r_{i_1x}r_{i_2x}\ldots r_{i_\mu x}}.
\end{aligned}
\]

Der Polarenprocess ist nun aber nicht, wie der Faltungsprocess rein symbolischer Natur, vielmehr lässt er sich in mehrfacher Weise
\Folio{18}durch rechnerische Operationen ersetzen, die wir im Folgenden kennen lernen wollen.

\Art{14}{14}{14. Differentiationsmethode}\textit{Differentiationsmethode.} Bilden wir von $f=a_x^n$ die beiden ersten Differentialquotienten nach $x_1$ und $x_2$, so erhalten wir:
\begin{gather*}
\frac{\partial f}{\partial x_1} = na_1a_x^{n-1} = nf_1 \tag{1}\\
\frac{\partial f}{\partial x_2} = na_2a_x^{n-1} = nf_2. \tag{2}
\end{gather*}
Multiplicirt man die erste der beiden Gleichungen mit $y_1$, die zweite mit $y_2$ und addirt die entstehenden Producte, so kommt:
\[ y_1f_1+y_2f_2 = (a_1y_1+a_2y_2)a_x^{n-1} = a_ya_x^{n-1} = f_y. \]

Die erste Polare von $f=a_x^n$ ist also auch durch die Gleichung definirt:
\weq{3}{f_y = y_1f_1+y_2f_2 = \frac{1}{n}\left(y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}\right).}
Bilden wir ebenso die zweiten Differentialquotienten
\begin{gather*}
\frac{\partial^2 f}{\partial x_1^2} = n(n-1)a_1^2a_x^{n-2} = n(n-1)f_{11} \tag{4}\\
\frac{\partial^2 f}{\partial x_1\partial x_2} = n(n-1)a_1a_2a_x^{n-2} = n(n-1)f_{12} \tag{5}\\
\frac{\partial^2 f}{\partial x_2^2} = n(n-1)a_2^2a_x^{n-2} = n(n-1)f_{22}, \tag{6}
\end{gather*}
multipliciren sodann die erste Gleichung mit $y_1^2$, die zweite mit $2y_1y_2$, die dritte mit $y_2^2$ und addiren, so kommt:
\[
\begin{aligned}
y_1^2f_{11}+2y_1y_2f_{12}+y_2^2f_{22} &= (a_1^2y_1^2+2a_1a_2y_1y_2+a_2^2y_2^2)a_x^{n-2}\\
&= a_y^2a_x^{n-2} = f_{y^2}.
\end{aligned}
\]
Die zweite Polare ist also durch die Gleichung definirt:
\[ f_{y^2} = y_1^2f_{11}+2y_1y_2f_{12}+y_2^2f_{22} \]
oder
\weq{7}{f_{y^2} = \frac{1}{n(n-1)}\left\{y_1^2\frac{\partial^2 f}{\partial x_1^2}+2y_1y_2\frac{\partial^2 f}{\partial x_1\partial x_2}+y_2^2\frac{\partial^2 f}{\partial x_2^2}\right\}.}
Fährt man auf diese Weise fort, so kommt man der Reihe nach zu allen Polaren. Die rechten Seiten dieser Gleichungen (3) und (7) sind aber nichts anderes als die totalen Differentiale von $f=a_x^n$, wobei nur die Incremente $dx_1$, $dx_2$ und durch $y_1$ resp. $y_2$ ersetzt sind. Daher der Satz:

\glqq Die $\mu^{\text{te}}$ Polare $a_x^{n-\mu}a_y^\mu$ wird erhalten, indem man $a_x^n$ $\mu$ mal total differentiirt, die Incremente durch $y_1$ bezw. $y_2$ ersetzt und endlich mit
\Folio{19}$\dfrac{1}{n(n-1)\ldots(n-\mu+1)}$ multiplicirt\grqq{}; also in leicht verständlicher Form:
\weq{8}{f_{y^k} = \frac{(m-k)!}{k!}\left\{\frac{\partial f}{\partial x_1}y_1+\frac{\partial f}{\partial x_2}y_2\right\}^k.}

Durch diese Methode bestätigt man leicht folgende Sätze:

1) Die Polare einer Summe von Formen ist gleich der Summe der Polaren dieser Formen, also
\[ \left\{\sum f^{(i)}\right\}_{y^k} = \sum f^{(i)}{}_{y^k}. \]

2) Die Polare eines Productes von zwei Factoren, deren einer eine Constante $c$ ist, ist gleich dem Producte dieser Constanten in die Polare des andern Factors, also
\[ \{c\cdot f\}_{y^k} = c\cdot f_{y^k}. \]

3) Die $\nu^{\text{te}}$ Polare einer Form $n^{\text{ten}}$ Grades ist identisch Null, wenn $\nu>n$.

Es ist gleichgiltig, ob man das $\nu^{\text{te}}$ totale Differential nach $x$ von der $\mu^{\text{ten}}$ Polare, oder das $\mu+\nu^{\text{te}}$ totale Differential der nullten Polare, also der Form $f$ selbst bildet, ferner ob man die Originalform $k$ mal total nach $x$ differentiirt und die Incremente durch $y$ ersetzt oder die $(\varrho+k)^{\text{te}}$ Polare von $f$ $\varrho$ mal nach $y$ differentiirt und an Stelle der Incremente wieder die Variable $x$ einführt. Man bestätigt dies leicht durch Rechnung und überzeugt sich so von der Richtigkeit des Satzes:

4) \gesperrt{Polaren von Polaren sind selbst wieder Polaren der Originalform}.

\Art{15}{15}{15. Beispiel}\textit{Beispiel.} Wir bilden die erste Polare der quadratischen Form
\[ f = a_x^2 = \bar a_0x_1^2+2\bar a_1x_1x_2+\bar a_2x_2^2 \]
zuerst nach der ursprünglichen symbolischen Methode, sodann nach der Differentiationsmethode und erhalten:
\[
\begin{aligned}
f_y = a_xa_y &= (a_1x_1+a_2x_2)(a_1y_1+a_2y_2)\\
&= (a_1^2x_1+a_1a_2x_2)y_1+(a_1a_2x_1+a_2^2x_2)y_2\\
&= (\bar a_0x_1+\bar a_1x_2)y_1+(\bar a_1x_1+\bar a_2x_2)y_2.
\end{aligned}
\]

Ebenso findet man
\[
\begin{aligned}
f_y &= \frac{1}{2}\left(y_1\frac{\partial f}{\partial x_2}+y_2\frac{\partial f}{\partial x_2}\right) = \frac{1}{2}\left\{y_1(2\bar a_0x_1+2\bar a_1x_2)+y_2(2\bar a_1x_1+2\bar a_2x_2)\right\}\\
&= (\bar a_0x_1+\bar a_1x_2)y_1+(\bar a_1x_1+\bar a_2x_2)y_2.
\end{aligned}
\]

\Art{16}{16}{16. Methode der binomischen Entwicklung}\textit{Methode der binomischen Entwicklung.} Die zweite rechnerische Operation, welche auf Polaren führt, stützt sich auf den binomischen Lehrsatz. Ersetzt man nämlich in dem Symbol $a_x$ die Variable
\[
\begin{aligned}
x_1 &\ \text{durch}\ x_1+\lambda y_1\\
x_2 &\ \text{durch}\ x_2+\lambda y_2,
\end{aligned}
\]
\Folio{20}so geht dieser lineare Factor über in: $a_x+\lambda a_y$ und sonach $a_x^n$ in:
\[ (a_x+\lambda a_y)^n = a_x^n+\binom{n}{1}\lambda a_x^{n-1}a_y+\binom{n}{2}\lambda^2a_x^{n-2}a_y^2+\cdots+a_y^n = f(x+\lambda y). \]

Hieraus erkennt man:
\begin{quote}
\glqq Die $\mu^{\text{te}}$ Polare von $a_x^n$ wird erhalten, wenn man in der binomischen Entwicklung von $(a_x+\lambda a_y)^n$ den Coefficienten von $\lambda^\mu$ nimmt, und denselben durch $\binom{n}{\mu}$ dividirt.
\end{quote}

\textit{Beispiel.} Um die zweite Polare der Form $f=a_x^3$ zu erhalten, berechnen wir demnach in:
\[
\begin{aligned}
f(x+\lambda y) &= \bar a_0(x_1+\lambda y_1)^3+3\bar a_1(x_1+\lambda y_1)^2(x_2+\lambda y_2)\\
&\quad+3\bar a_2(x_1+\lambda y_1)(x_2+\lambda y_2)^2+\bar a_3(x_2+\lambda y_2)^3
\end{aligned}
\]
das in $\lambda^2$ multiplicirte Glied. Wir erhalten
\[
\begin{aligned}
\binom{3}{2}\lambda^2f_{y^2} &= 3\lambda^2\bar a_0x_1y_1^2+3\bar a_1\lambda^2y_1^2x_2+6\bar a_1\lambda^2x_1y_1y_2+6\bar a_2\lambda^2x_2y_2y_1\\
&\quad+3\bar a_2\lambda^2x_1y_2^2+3\bar a_3x_2y_2^2\lambda^2\\
&= 3\lambda^2\left\{(\bar a_0x_1+\bar a_1x_2)y_1^2+2y_1y_2(\bar a_1x_1+\bar a_2x_2)+y_2^2(\bar a_2x_1+\bar a_3x_2)\right\}.
\end{aligned}
\]
Dividiren wir diese Gleichung mit $\binom{3}{2}\lambda^2$, so folgt:
\[ f_{y^2} = (\bar a_0x_1+\bar a_1x_2)y_1^2+2y_1y_2(\bar a_1x_1+\bar a_2x_2)+y_2^2(\bar a_2x_1+\bar a_3x_2). \]

\Art{17}{17}{17. Methode der Transformation}\textit{Methode der Transformation.} Wir sahen bereits in Nr.~\XR{3}, dass durch die Transformation
\weq{I}{x_1 = \xi_1y_1+\eta_1y_2,\quad x_2 = \xi_2y_1+\eta_2y_2}
mit dem Modul $\Delta=(\xi\eta)$ die Form $f=a_x^n$ übergeht in die Form
\[ F = A_y^n = (a_\xi y_1+a_\eta y_2)^n, \]
dass also die Beziehungen bestehen:
\[ \bar A_k = A_1^{n-k}A_2^k = a_\xi^{n-k}a_\eta^k. \]

Die $\bar A_k$ sind die wirklichen Coefficienten der transformirten Form; $a_\xi^{n-k}a_\eta^k$ ist aber eine Polare von $f$, nur geschrieben in den Transformationscoefficienten. Daher der Satz:
\begin{quote}
\glqq Die Coefficienten von $y$ der transformirten Form sind die Polaren der ursprünglichen Form, nur geschrieben in den Substitutionscoefficienten $\xi$ und $\eta$.\grqq{}
\end{quote}

Wir können diesen Satz auch noch in anderer Weise formuliren. Multipliciren wir nämlich die Transformationsgleichungen (I) mit $a_1$ resp. $a_2$ und addiren die Resultate, so kommt:
\weq{1}{a_x = a_\xi y_1+a_\eta y_2.}

\Folio{21}Anderntheils ist nach dem Identitätssatze:
\weq{2}{a_x = a_\xi\,\frac{(x\eta)}{(\xi\eta)} + a_\eta\,\frac{(\xi x)}{(\xi\eta)}.}
Durch Comparation dieser beiden Gleichungen erhält man
\weq{3}{y_1 = \frac{(x\eta)}{(\xi\eta)}, \quad y_2 = \frac{(\xi x)}{(\xi\eta)}.}
Erhebt man aber die Identität (2) auf die $n^{\text{te}}$ Potenz, so kommt:
\[
a_x^n \cdot (\xi\eta)^n = \{a_\xi(x\eta) + a_\eta(\xi x)\}^n
\]
und diese Gleichung lehrt in Verbindung mit (3):
\begin{quote}
\glqq Multiplicirt man die Form $f = a_x^n$ mit der $n^{\text{ten}}$ Potenz des Transformationsmoduls, so sind die Coefficienten von $(x\eta)^{n-k}(\xi x)^k = (\xi\eta)^n y_1^{n-k} y_2^k$, dividirt durch den betreffenden Binomialcoefficienten, die $k^{\text{ten}}$ Polaren der Originalform.\grqq{}
\end{quote}

\Art{18}{18}{18. Erweiterung des Polarenbegriffes}\textit{Erweiterung des Polarenbegriffes.} Im weiteren Sinne nennt man auch Formen, die mehr als zwei Reihen Veränderlicher enthalten, also Formen wie
\[
a_x^{n-k-\lambda}a_y^k a_z^\lambda, \quad a_x^{n-k-\lambda-\mu}a_y^k a_z^\lambda a_u^\mu, \text{ etc.,}
\]
Polaren der Form $f$. Ihr Bildungsprocess ist folgendermassen definirt. Man sondere vom Producte $a_x^n$ zunächst $\varkappa+\lambda+\mu$ Factoren ab, ersetze $\varkappa$ derselben durch $a_y$, $\lambda$ Factoren durch $a_z$, $\mu$ Factoren durch $a_u$; oder: Man nehme zuerst $\varkappa+\lambda+\mu$ Factoren $a_x$ hinweg und ersetze sie durch Factoren $a_y$; von diesen trenne man wieder $\lambda+\mu$ Factoren ab und ersetze sie durch Grössen $a_z$, hierauf bringe man an Stelle von $\mu$ Factoren $a_z$ wiederum $\mu$ Factoren $a_u$.

Man kann auch die so definirten Polaren durch rechnerische Processe erhalten. So würde die Differentiationsmethode folgende Operationen verlangen: Die Form $f$ differentiire man $k+\lambda+\mu$ mal total nach $x$, ersetze die Incremente durch $y$.
Hierauf differentiire man $\lambda+\mu$ mal nach $y$, ersetze die neuen Incremente durch $z$, endlich differentiire man $\mu$ mal total nach $z$, und ersetze die Incremente durch $u$.

\Art{19}{19}{19. Differentialgleichung der Polaren}\textit{Differentialgleichung der Polaren.} Die Polaren sind also Formen mit mehreren Reihen \gesperrt{cogredienter} Variabler. Doch lässt sich aus ihrer Bildung erkennen, dass sie sehr specielle Formen dieser Art sind. In der That genügen sie auch einer bestimmten Differentialgleichung, die sich leicht aufstellen lässt. Bezeichnet man die Polare mit $U$, so dass also
\[
U = a_x^{n-\lambda}a_y^\lambda,
\]
dann ist:
\[
\begin{aligned}
\frac{\partial U}{\partial x_1} &= (n-\lambda)\,a_x^{n-\lambda-1}a_y^\lambda a_1\\
\frac{\partial U}{\partial x_2} &= (n-\lambda)\,a_x^{n-\lambda-1}a_ya_2,
\end{aligned}
\]
\Folio{22}und daher:
\[
\left.\begin{aligned}
\frac{\partial^2 U}{\partial x_1\partial y_2} &= (n-\lambda)\,a_x^{n-\lambda-1}a_y^{\lambda-1}a_1a_2 \\
\frac{\partial^2 U}{\partial x_2\partial y_1} &= (n-\lambda)\,a_x^{n-\lambda-1}a_y^{\lambda-1}a_2a_1
\end{aligned}\right\}
\]
also:
\weq{I}{\frac{\partial^2 U}{\partial x_1\partial y_2} - \frac{\partial^2 U}{\partial x_2\partial y_1} = 0.}

Das ist die partielle Differentialgleichung, welcher jede Polare genügt; wir werden später umgekehrt sehen, dass jede rationale ganze Function von $x$ und $y$, welche diese Gleichung befriedigt, in der That eine Polare ist.

Besitzt die Polare mehr als zwei Reihen Veränderlicher, dann treten zu dieser Gleichung (I) noch weitere analog gebildete, so dass bei $n$ Reihen von Variabeln die Anzahl derselben auf $N$ anwächst, wo $N$ die Anzahl der Combinationen ohne Wiederholung von $n$ Elementen zu je zweien bedeutet. Dieselben sind natürlich nicht durchwegs selbstständige Gleichungen.

\Art{20}{20}{20. Der Omegaprocess}\textit{Der \Example{60}Omegaprocess.} Durch die Differentialgleichung (I) ist gleichzeitig ein Process definirt, der wie jener der Faltung und Polarenbildung ein Invariantenprocess ist. Wir schreiben denselben, wenn wir ihn auf eine Form $f$, die in $x$ vom Grade $m$, in $y$ vom Grade $n$ ist, angewendet wissen wollen, gewöhnlich in der Gestalt:
\[
\Omega(f) = \frac{1}{m\cdot n}\left\{\frac{\partial^2 f}{\partial x_1\partial y_2} - \frac{\partial^2 f}{\partial x_2\partial y_1}\right\}
\]
und nennen ihn demgemäss Omegaprocess. Man kann ihn durch
\[
\Omega(f) = \begin{vmatrix} x_1 & x_2 \\ y_1 & y_2 \end{vmatrix}
\]
repräsentiren.

Dass durch ihn die Invarianteneigenschaft eines symbolischen Productes nicht aufgehoben wird, erkennt man daraus, weil durch diese Operation aus demselben wieder nur symbolische Producte entstehen.

Wenden wir nämlich den Omegaprocess zunächst auf das symbolische Product
\[
P = a_x^m b_y^n
\]
an; wir erhalten:
\[
\begin{aligned}
\frac{\partial P}{\partial x_1\partial y_2} &= n\cdot m\cdot a_1\,a_x^{m-1}b_2b_y^{n-1}\\
\frac{\partial P}{\partial x_2\partial y_1} &= n\cdot m\cdot a_2\,a_x^{m-1}b_1b_y^{n-1}.
\end{aligned}
\]
\Folio{23}Durch Subtraction folgt aus beiden Gleichungen:
\[
\frac{\partial P}{\partial x_1\partial y_2} - \frac{\partial P}{\partial x_2\partial y_1} = n\cdot m\cdot a_x^{m-1}b_y^{n-1}\{a_1b_2 - b_1a_2\} = n\cdot m\cdot(ab)\,a_x^{m-1}b_y^{n-1},
\]
also:
\weq{I}{\Omega(P) = (ab)\,a_x^{m-1}b_y^{n-1}.}
Unterwerfen wir diese Relation abermals demselben Process
\[
\Omega^2(P) = \Omega(\Omega(P)) = \frac{1}{m-1\cdot n-1}\left\{\frac{\partial\Omega(P)}{\partial x_1\partial y_2} - \frac{\partial\Omega(P)}{\partial y_1\partial x_2}\right\},
\]
so erhalten wir:
\[
\Omega^2(P) = (ab)^2 a_x^{m-2}b_y^{n-2}\,, \text{ u.\,s.\,w.}
\]
Aus symbolischen Producten entstehen also durch diese Operation immer wieder symbolische Producte, und man erkennt aus dem Beispiel die enge Beziehung, die zwischen Omega- und Faltungsprocess besteht. Alle symbolischen Producte, welche aus einem Stammproducte $P_x\cdot Q_x$ dadurch abgeleitet werden, dass man immer je einen linearen Factor von $P_x$ mit einem von $Q_x$ faltet, entstehen auch aus $P_x\cdot Q_y$, oder $Q_x\cdot P_y$ durch den Omegaprocess.

Seine Invarianteneigenschaft wird übrigens auch noch durch eine gewisse Relation bestätigt, die ihn mit Polarenbildung in Verbindung bringt.

Polarisirt man nämlich das Product
\[
P = a_x^m b_y^n
\]
nach $x$ in Bezug auf $y$, so erhält man
\[
P_y = a_x^{m-1}a_y b_y^n.
\]
Bildet man aber hiervon wieder die erste Polare nach $y$ in Bezug auf $x$, so kommt unter Anwendung der Differentiationsmethode:
\[
(n+1)\sum\frac{\partial P_y}{\partial y_i}x_i = a_x^m b_y^n + n\,a_x^{m-1}a_y b_x b_y^{n-1}.
\]
Hievon auf beiden Seiten
\[
(n+1)P = a_x^m b_y + n\,a_x^m b_y^n
\]
subtrahirt, liefert die Relation:
\[
(n+1)\left\{P - \sum\frac{\partial P_y}{\partial y_i}x_i\right\} = n(ab)(xy)\,a_x^{m-1}b_y^{n-1} = n\,(xy)\cdot\Omega(P),
\]
oder:
\weq{II}{P = (P_y)_x + \frac{n}{n+1}(xy)\,\Omega(P).}
Clebsch hat diese Relation benutzt, um die Form $P$ in eine Reihe zu entwickeln, die nach Potenzen von $(xy)$ fortschreitet, und deren Coefficienten Polaren gewisser Formen sind (Clebsch, Theorie der binären Formen, § 7. — Vgl. auch Nr.~\XR{25} und \XR{28} dieses §).

\NextFolio{24}\Art{21}{21}{21. Polaren eines Productes mehrerer Formen}\textit{Polaren eines Productes mehrerer Formen.} In den meisten Fällen hat man nicht die Polare einer einzigen Form zu bilden, sondern eines Productes von Formen. Um dieselbe aufzustellen, benutze ich zunächst die am Schlusse von Nr.~\XR{13} entwickelte Methode. Es sei das symbolische Product, dessen Polare zu berechnen ist:
\[
\Pi = (ab)(ac)(bc)\dots a_x^\varrho b_x^\sigma c_x^\tau \dots.
\]
Die Klammerfactoren bleiben als Constante $C$ von dem Polarenprocess unberührt. Die Factoren erster Art, — es seien $\lambda$ an der Zahl — ersetzen wir wieder durch $\lambda$ lineare Factoren $r_{ix}$ und bilden sonach die Polare von
\[
F = C\,r_{1x}r_{2x}r_{3x}\dots r_{\lambda x}.
\]
Dann erhalte ich hieraus die $k^{\text{te}}$ Polare, indem ich in allen möglichen Combinationen ohne Wiederholung von $\lambda$ Elementen je $k$ Elemente $r_{ix}$ herausgreife und jedesmal durch die $k!$ Permutationen der entsprechenden Elemente $r_{iy}$ ersetze. Die Summe aller dieser Glieder, dividirt durch ihre Anzahl $\binom{\lambda}{k}k!$ liefert die Polare von $F$. Wir können sie also schreiben:
\weq{I}{F_{y^k} = \frac{C}{k!\binom{\lambda}{k}}\sum_{i_1i_2\dots i_k} r_{i_1y}r_{i_2y}\dots r_{i_ky}\,\frac{F}{r_{i_1x}\dots r_{i_kx}}.}
Ersetzen wir hierin wieder die Symbole
\[
\begin{gathered}
r_{1y}, r_{2y}\dots r_{\varrho y} \text{ durch } a_x\\
r_{\varrho+1,\,y}\dots r_{\sigma y} \text{ durch } b_x\\
r_{\sigma+1,\,y},\, r_{\sigma+2,\,y}\dots r_{\tau y} \text{ durch } c_x \text{ etc.,}
\end{gathered}
\]
so stellt das Resultat die $k^{\text{te}}$ Polare von $\Pi$ dar.

\Art{22}{22}{22. Darstellung dieses Polarenprocesses durch binomische Entwicklung}\textit{Darstellung dieses Polarenprocesses durch binomische Entwicklung.} Wir können nun wieder diese symbolische Methode durch Rechnung ersetzen und wählen zu dem Zwecke die binomische Entwicklung. Ich will mit einem Producte von zwei Formen beginnen. Es sei
\[
F = a_x^m\cdot b_x^n = p_x^{m+n}.
\]
Die Polare von $F$
\[
F_{y^k} = p_x^{m+n-k}p_y^k
\]
entsteht alsdann, wenn wir in $F$ die Variable $x_i$ durch $x_i+\lambda y_i$ ersetzen und den Coefficienten von $\binom{m+n}{k}\lambda^k$ in der Entwicklung von $p(x+\lambda y)^{m+n}$ nehmen.

Diesen Coefficienten erhalten wir auf folgende Weise. Es ist:
\[
\FolioM{25}\begin{aligned}
(a_x+\lambda a_y)^m &= \binom{m}{0}a_x^m+\binom{m}{1}\lambda a_x^{m-1}a_y+\binom{m}{2}\lambda^2 a_x^{m-2}a_y^2+\binom{m}{3}\lambda^3 a_x^{m-3}a_y^3+\cdots\\
(b_x+\lambda b_y)^n &= \binom{n}{0}b_x^n+\binom{n}{1}\lambda a_x^{n-1}a_y+\binom{n}{2}\lambda^2 a_x^{n-2}a_y^2+\binom{n}{3}\lambda^3 a_x^{n-3}a_y^3+\cdots
\end{aligned}
\]

Durch Multiplication der beiden Entwicklungen bekommt man als Coefficienten von $\lambda^k$:
\[
\begin{aligned}
\binom{m+n}{k}F_{y^k} &= \binom{m+n}{k}p_x^{m+n-k}p_y^k\\
&= \binom{m}{0}\binom{n}{k}a_x^m b_x^{n-k}b_y^k+\binom{m}{1}\binom{n}{k-1}a_x^{m-1}a_y b_x^{n-k+1}b_y^{k-1}\\
&\quad+\binom{m}{2}\binom{n}{k-2}a_x^{m-2}a_y^2 b_x^{n-k+2}b_y^{k-2}+\cdots\\
&\quad\cdots+\binom{m}{k}\binom{n}{0}a_x^{m-k}a_y^k b_x^m.
\end{aligned}
\]
Die rechte Seite dieser Gleichung, dividirt durch $\binom{m+n}{k}$, stellt also die $k^{\text{te}}$ Polare von $a_x^m\cdot b_x^n$ dar.

\Art{23}{23}{23. Relation zwischen den Coefficienten der Polare}\textit{Relation zwischen den Coefficienten der Polare.} In die zuletzt erhaltene Entwicklung führen wir folgende Abkürzungen ein. Wir setzen:
\[
c_0=\frac{\binom{m}{0}\binom{n}{k}}{\binom{m+n}{k}},\quad c_1=\frac{\binom{m}{1}\binom{n}{k-1}}{\binom{m+n}{k}},\quad\cdots,\quad c_\varrho=\frac{\binom{m}{\varrho}\binom{n}{k-\varrho}}{\binom{m+n}{k}},
\]
ferner:
\[
G_0=a_x^m b_x^{n-k}b_y^k,\ G_1=a_x^{m-1}a_y b_y^{n-k-1},\ \cdots,\ G_\varrho=a_x^{m-\varrho}a_y^\varrho b_x^{n-k+\varrho}b_y^{k-\varrho},
\]
dann ist:
\begin{gather*}
F_{y^k}=c_0G_0+c_1G_1+c_2G_2+\cdots c_\varrho G_\varrho\cdots c_kG_k\\
F_{y^k}=\sum_0^k c_\varrho G_\varrho. \tag{I}
\end{gather*}
Die Grössen $G_\varrho$ bezeichnen wir kurz als \glqq \Example{34}Glieder\grqq{} der Polare, das Glied $G_0$ führt den Namen \glqq Anfangsglied\grqq{}. Jedes Glied hat, wie man unmittelbar ersieht, die Eigenschaft, direct in $F$ überzugehen, sobald man $y$ durch $x$ ersetzt. Da anderntheils $F_{y^k}$ selbst in $F$ übergeht durch diese Substitution, so folgt aus (I) die Identität:
\[
F=c_0F+c_1F+c_2F+\cdots c_kF
\]
oder nach Division mit $F$
\weq{II}{1=c_0+c_1+c_2+\cdots c_k,}
d.\,h. \glqq die Summe der Coefficienten in der Polare $F_{yk}$ ist immer gleich Eins.\grqq{}

\Art{24}{24}{24. Benachbarte Glieder}\textit{Benachbarte Glieder.} Jedes Glied $G_\varrho$ kann man sich auf folgende Art symbolisch entstanden denken: Man schreibt $m$ Factoren $a_x$ und $n$ Factoren $b_x$ an, nimmt beliebig $\varrho$ ($\varrho\leqq k$) Factoren hinweg und
\Folio{26}ersetzt sie entsprechend durch Factoren $a_y$ resp. $b_y$. Dabei giebt der Zähler des zugehörigen Coefficienten $c_\varrho$ immer an, wie oft durch Herbeiführung immer anderer und anderer Factoren diese Operation vorgenommen werden kann, nämlich $\binom{m}{\varrho}\binom{n}{k-\varrho}$ mal. Zwei aufeinanderfolgende Glieder $G_\varrho$ und $G_{\varrho+1}$
\[
\begin{aligned}
G_\varrho &= a_x^{m-\varrho}a_y^\varrho b_x^{n-k+\varrho}b_y^{k-\varrho}\\
G_{\varrho+1} &= a_x^{m-\varrho-1}a_y^{\varrho+1}b_x^{n-k+\varrho+1}b_y^{k-\varrho-1}
\end{aligned}
\]
unterscheiden sich nur dadurch, dass an Stelle des Factorenpaares $a_xb_y$, das Product $a_yb_x$ getreten ist, d.\,h. ein vorhergehendes Glied hat einen Factor $a_x$ und einen Factor $b_y$ mehr, als ein nachfolgendes. Zwei Glieder, die sich nur um zwei solche linearen Factoren unterscheiden, nennen wir \glqq\gesperrt{benachbarte Glieder}\grqq{}. (Vgl. auch Nr.~\XR{10}.) Ihre Differenz liefert:
\[
G_\varrho-G_{\varrho+1}=a_x^{m-\varrho-1}a_y^\varrho b_x^{n-k+\varrho}b_y^{k-\varrho-1}(a_xb_y-b_xa_y).
\]
Nun ist aber nach dem Identitätssatze Nr.~\XR{11}, (III):
\[
(a_xb_y-b_xa_y)=(ab)(xy).
\]
Daher wird:
\[
G_\varrho-G_{\varrho+1}=(ab)(xy)\cdot a_x^{m-\varrho-1}a_y^\varrho\cdot b_x^{n-k+\varrho}b_y^{k-\varrho-1},\ \text{d.\,h.}
\]
\begin{quote}
\glqq Die Differenz je zweier benachbarter Glieder einer Polare enthält immer den Factor $(ab)(xy)$.\grqq{}
\end{quote}

\Art{25}{25}{25. Verallgemeinerung dieses Satzes}\textit{Verallgemeinerung dieses Satzes.} Dieser Satz gilt aber auch für die Differenz zweier beliebiger Glieder
\[
G_\varrho-G_\sigma.
\]
Denn es ist:
\[
G_\varrho-G_\sigma=G_\varrho-G_{\varrho+1}+G_{\varrho+1}-G_{\varrho+2}+G_{\varrho+2}-\cdots+G_{\sigma-1}-G_\sigma,
\]
wo nun rechts immer je zwei Glieder benachbart sind. Er gilt endlich aber auch für die Differenz
\[
F_{y^k}-G_\varrho.
\]
Denn multipliciren wir die Gleichung (II) Nr.~\XR{23} mit $G_\varrho$ und subtrahiren sie von Gleichung (I), dann erhalten wir
\[
F_{y^k}-G_\varrho=c_0(G_0-G_\varrho)+c_1(G_1-G_\varrho)+\cdots+c_k(G_k-G_\varrho).
\]
Daher der Satz:
\begin{quote}
\glqq \gesperrt{Die Differenz zwischen Polare und einem ihrer Glieder enthält immer den Factor} $(ab)(xy)$.\grqq{}
\end{quote}

Wir wollen diesen fundamentalen Satz noch etwas weiter verfolgen. Der andere Factor, der mit $(ab)(xy)$ zusammen die Differenz $F_{y^k}-G_\varrho$ darstellt, besteht aus einer Summe von Gliedern $H_\sigma$, die in
\Folio{27}$x$ wie in $y$ um je einen Grad niedriger sind. Multipliciren wir mit dem einen Factor $(ab)$ in diese Summe hinein, so lässt sich jedes Glied
\[
(ab)\,H_\sigma
\]
als Glied einer gewissen Polare auffassen, die um einen Grad niedriger ist als die ursprüngliche Polare. Ueberdies ist diese $(k-1)^{\text{te}}$ Polare nicht wie $F_{y^k}$ von dem Producte
\[
f\cdot\varphi=a_x^m b_x^n
\]
der beiden ursprünglichen Formen gebildet, sondern — eben wegen des Klammerfactors $(ab)$ — von einer Form, die aus ihm durch einmalige Faltung entstanden ist. Bezeichnen wir diese Form mit
\[
(f,\varphi)^1,
\]
ihre Polare mit:
\[
(f,\varphi)_{y^{k-1}}
\]
und ein Glied derselben mit
\[
G_{(f,\varphi)_{y^{k-1}}},
\]
so kann man den eben erhaltenen Satz in die algebraische Form bringen
\weq{I}{G_\varrho=F_{y^k}+(xy)\sum c_iG_{(f,\varphi)_{y^{k-1}}}.}
Die Iteration liegt nahe. Ich ersetze die einzelnen Glieder der Summe in (I) gerade nach diesem Gesetze wieder durch die ihnen zugehörigen $(k-1)^{\text{ten}}$ Polaren und eine Summe anderer Glieder $K$, die neuerdings den Factor $(ab)(xy)$ erhalten, also $(k-2)^{\text{ten}}$ Polaren angehören von Formen, die durch zweimalige Faltung aus $f\cdot\varphi$ entstanden sind. Der Ausdruck (I) wird dann:
\[
G_\varrho=F_{y^k}+(xy)\sum c_i(f,\varphi)_{y^{k-1}}+(xy)^2\sum c_i^{(1)}K_{(f,\varphi)^2_{y^{k-1}}}
\]
Wiederholt man diesen Process so lange, bis man schliesslich auf nullte Polaren kommt, von Formen, die aus $f\cdot\varphi$ durch $k$malige Faltung hervorgingen, so gelangt man endlich zu dem Resultat:
\weq{II}{G_\varrho=F_{y^k}+(xy)\sum c_i(f,\varphi)_{y^{k-1}}+(xy)^2\sum c_i^{(1)}(f,\varphi)^2_{y^{k-2}}+\cdots+(xy)^k\sum c_i^{k-1}(f,\varphi)^k_{y^0}\,,\ \text{d.\,h.}}
\begin{quote}
\glqq \gesperrt{Jedes Glied einer Polare lässt sich entwickeln in eine Summe von Polaren, multiplicirt mit Potenzen von} $(xy)$. \gesperrt{Das erste Glied dieser Summe ist die ursprüngliche Polare selbst und hat den Coefficienten Eins}.\grqq{}
\end{quote}

Für den hier betrachteten einfachen Fall werden wir später ($\S~8$) die Reihenentwicklung mit Angabe der Coefficienten geben.

\Art{26}{26}{26. Beispiel}\textit{Beispiel.} Ich will die bisher gewonnenen Resultate an einem Beispiele verificiren. Es sei gegeben das Product
\[
F=f\cdot\varphi=a_x^3\cdot b_x^3=r_{1x}r_{2x}r_{3x}\cdot r_{4x}r_{5x}r_{6x}.
\]

\Folio{28}Die zweite Polare dieses Products ist nach der ursprünglichen Definition (Nr.~\XR{21}) dargestellt durch:
\[
\begin{aligned}
F_{y^2}&=\frac{1}{2!\binom{6}{2}}\sum r_{i_1y}r_{i_2y}\cdot\frac{F}{r_{i_1x}r_{i_2x}}\\
&=\begin{aligned}[t]\frac{2!\,1}{2!\,15}\Big\{
&r_{1y}r_{2y}\,r_{3x}r_{4x}r_{5x}r_{6x}+r_{1y}r_{3y}\,r_{2x}r_{4x}r_{5x}r_{6x}+r_{1y}r_{4y}\,r_{2x}r_{3x}r_{5x}r_{6x}\\
&+r_{1y}r_{5y}\,r_{2x}r_{3x}r_{4x}r_{6x}+r_{1y}r_{6y}\,r_{2x}r_{3x}r_{4x}r_{5x}+r_{2y}r_{3y}\,r_{1x}r_{4x}r_{5x}r_{6x}\\
&+r_{2y}r_{4y}\,r_{1x}r_{3x}r_{5x}r_{6x}+r_{2y}r_{5y}\,r_{1x}r_{3x}r_{4x}r_{6x}+r_{2y}r_{6y}\,r_{1x}r_{3x}r_{4x}r_{5x}\\
&+r_{3y}r_{4y}\,r_{1x}r_{2x}r_{5x}r_{6x}+r_{3y}r_{5y}\,r_{1x}r_{2x}r_{4x}r_{6x}+r_{3y}r_{6y}\,r_{1x}r_{2x}r_{4x}r_{5x}\\
&+r_{4y}r_{5y}\,r_{1x}r_{2x}r_{3x}r_{6x}+r_{4y}r_{6y}\,r_{1x}r_{2x}r_{3x}r_{5x}+r_{5y}r_{6y}\,r_{1x}r_{2x}r_{3x}r_{4x}
\Big\}.
\end{aligned}
\end{aligned}
\]
Ersetzen wir hierin $r_1r_2r_3$ durch $a$, $r_4r_5r_6$ durch $b$, so erhalten wir:
\[
\begin{aligned}
F_{y^2}=\frac{1}{15}\Big\{
&a_y^2a_xb_x^3+a_y^2a_xb_x^3+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2+a_y^2b_ya_x^2b_x^2\\
&+a_y^2a_xb_x^3+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2\\
&+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2+b_y^2a_x^3b_x+b_y^2a_x^3b_x+b_y^2a_x^3b_x
\Big\}.
\end{aligned}
\]
Fassen wir alle gleichen Glieder zusammen, so kommt:
\[
F_{y^2}=\frac{1}{5}\Big\{a_y^2a_xb_x^3+3a_yb_ya_x^2b_x^2+b_y^2a_x^3b_x\Big\}.
\]
In dem nämlichen Resultate gelangen wir nach Nr.~\XR{22} durch die binomische Entwicklung. Darnach ist:
\[
\begin{aligned}
F_{y^2}&=\frac{1}{\binom{6}{2}}\Big\{\binom{3}{2}a_x^3b_xb_y^2+\binom{3}{1}\binom{3}{1}a_x^2a_yb_x^2b_y+\binom{3}{2}a_xa_y^2b_x^3\Big\}\\
&=\frac{1}{5}\Big\{a_x^3b_xb_y^2+3a_x^2a_yb_x^2b_y+a_xa_y^2b_x^3\Big\}.
\end{aligned}
\]
Bilden wir nun die Differenz der Polare und des zweiten Gliedes. Man erhält:
\[
\begin{aligned}
F_{y^2}-\frac{5}{5}a_x^2a_yb_x^2b_y &=\frac{1}{5}(a_x^3b_xb_y^2-a_x^2a_yb_x^2b_y)+\frac{1}{5}(a_xa_y^2b_x^3-a_x^2a_yb_x^2b_y)\\
&=\frac{1}{5}(ab)a_x^2b_xb_y(xy)+\frac{1}{5}(ab)a_xa_yb_x^2(xy)
\end{aligned}
\]
oder
\[
F_{y^2}-a_x^2a_yb_x^2b_y=\frac{(xy)}{5}\Big\{(ab)a_x^2b_xb_y+(ab)a_xa_yb_x^2\Big\}.
\]
Jeder der beiden Terme im zweiten Factor rechts stellt ein Glied der ersten Polare einer Form dar, die aus $a_x^3b_x^3$ durch Faltung hervorgeht, nämlich der Form:
\[
\Phi=(ab)a_x^2b_x^2.
\]
Die erste Polare dieser Form ist aber gerade
\[
\Phi_y=\frac{1}{2}\Big\{(ab)a_x^2b_xb_y+(ab)a_xa_yb_x^2\Big\}.
\]
\Folio{29}Folglich ist
\[
a_x^2 b_x^2 a_y b_y = F_{y^2} - \frac{2}{5} (xy)\, \Phi_y.
\]

\Art{27}{27}{27. Beispiel}\textit{Beispiel.} Berechnen wir ebenso die vierte Polare von
\[
P = a_x^6 b_x^4 .
\]
Sie ist, wenn wir uns wieder lineare Factoren $r_{ix}$ eingeführt denken, dargestellt durch
\[
\binom{10}{4} P_{y^4} = \sum r_{1y} r_{2y} r_{3y} r_{4y} \cdot \frac{P}{r_{1x} r_{2x} r_{3x} r_{4x}} .
\]
Die 6 Factoren $a_x$ lassen sich $\binom{6}{4}$ mal zu je 4 Factoren $r_{ix}$ gruppiren.
Also ist das Anfangsglied sammt Coefficienten
\[
c_0 G_0 = \binom{6}{4} \binom{4}{0} a_y^4 a_x^2 b_x^4 .
\]
Sie lassen sich ferner $\binom{6}{3}$ mal zu je 3 Factoren $r_{ix}$ verbinden. Jede dieser Complexionen kann mit je einem Factor $b_x$ multiplicirt auftreten; folglich ist
\[
c_1 G_1 = \binom{6}{3} \binom{4}{1} a_y^3 b_y a_x^3 b_x^3 .
\]
Auf gleiche Weise findet man die drei anderen Glieder und erhält so
\[ \binom{10}{4} P_{y^4} = \binom{6}{4} \binom{4}{0} a_y^4 a_x^2 b_x^4 + \binom{6}{3} \binom{4}{1} a_y^3 b_y a_x^3 b_x^3 + \binom{6}{2} \binom{4}{2} a_y^2 b_y^2 a_x^4 b_x^2 + \binom{6}{1} \binom{4}{3} a_y b_y^3 a_x^5 b_x + \binom{6}{0} \binom{4}{4} b_x^4 a_x^6 \]
oder:
\[
P_{y^4} = \frac{1}{210} \left\{ 15 a_y^4 a_x^2 b_x^4 + 80 a_y^3 b_y a_x^3 b_x^3 + 90 a_y^2 b_y^2 a_x^4 b_x^2 + 24 a_y b_y^3 a_x^5 b_x + b_y^4 a_x^6 \right\} .
\]
Zunächst erkennt man: die Summe aller Coefficienten ist Eins. Subtrahiren wir nun von $P_{y^4}$ das Glied
\[
G_2 = \frac{1}{210} \left\{ 15 a_y^2 b_y^2 a_x^4 b_x^2 + 80 a_y^2 b_y^2 a_x^4 b_x^2 + 90 a_y^2 b_y^2 a_x^4 b_x^2 + 24 a_y^2 b_y^2 a_x^4 b_x^2 + a_y^2 b_y^2 a_x^4 b_x^2 \right\} ,
\]
so erhalten wir:
\[
P_{y^4} - G_2 = \frac{1}{210} \left\{ 15 (G_0 - G_2) + 80 (G_1 - G_2) + 24 (G_3 - G_2) + G_4 - G_2 \right\} .
\]
Nun ist
\[
\begin{aligned}
G_1 - G_2 &= (ab)(yx)\, a_y^2 b_y a_x^3 b_x^2\\
G_3 - G_2 &= (ab)(xy)\, a_y b_y^2 a_x^4 b_x
\end{aligned}
\]
und folglich:
\[
\begin{aligned}
G_0 - G_2 &= G_0 - G_1 + G_1 - G_2 = (ab)(yx)\, a_y^3 a_x^2 b_x^3 + (ab)(yx)\, a_y^2 b_y a_x^3 b_x^2\\
G_4 - G_2 &= G_4 - G_3 + G_3 - G_2 = (ab)(xy)\, b_y^3 a_x^5 b_x + (ab)(xy)\, a_y b_y^2 a_x^2 b_x.
\end{aligned}
\]
\Folio{30}Folglich ist:
\[
\begin{aligned}
P_{y^4} - G_2 &= \frac{(ab)(xy)}{210} \left\{ -15 \left( a_y^2 b_y a_x^3 b_x^2 + a_y^3 a_x^2 b_x \right) - 80 a_y^2 b_y a_x^3 b_x^2 + 24 a_y b_y^2 a_x^4 b_x + b_y^3 a_x^5 + a_y b_y^2 a_x^4 b_x \right\}\\
&= \frac{(ab)(xy)}{210} \left\{ -15 a_y^3 a_x^2 b_x^3 - 95 a_y^2 b_y a_x^3 b_x^2 + 25 a_y b_y^2 a_x^4 b_x + b_y^3 a_x^5 \right\} .
\end{aligned}
\]
Demnach wird:
\[
G_2 = P_{y^4} + (xy) \left\{ \frac{1}{14} (ab)\, a_y^3 a_x^2 b_x^3 + \frac{19}{42} (ab)\, a_y^2 b_y a_x^3 b_x^2 - \frac{5}{42} (ab)\, a_y b_y^2 a_x^4 b_x - \frac{1}{210} (ab)\, b_y^3 a_x^5 \right\} .
\]
Die Glieder, welche sich rechts innerhalb der Klammer befinden, sind durchwegs Glieder der dritten Polare von
\[
Q = (ab)\, a_x^5 b_x^3 .
\]
Man könnte sie also wieder ersetzen durch $Q_{y^3}$ plus einer Summe von Gliedern zweiter Polaren u.\,s.\,w.

\Art{28}{28}{28. Polaren eines beliebigen Productes von Formen}\textit{Polaren eines beliebigen Productes von Formen.} Wir haben bereits in Nr.~\XR{21} den Process definirt, durch welchen die Polare eines Productes von mehr als zwei Formen erhalten wird. Es erübrigt noch, rechnerische Operationen anzugeben, durch welche dieser symbolische Process ersetzt werden kann. Am einfachsten bedienen wir uns wieder der binomischen Entwicklung. Sei nunmehr $F$ das Product von $\tau$ Formen
\[
f = a_x^m, \quad \varphi = b_x^n, \quad \psi = c_x^p, \quad \ldots \ \text{etc.}
\]
Dann ist die $k^{\text{te}}$ Polare von $F$ durch folgende Grösse definirt. Wir ersetzen in $F$ $x_i$ durch $x_i + \lambda y_i$, bilden die binomischen Entwicklungen der Formen
\[
(a_x + \lambda a_y)^m, \quad (b_x + \lambda b_y)^n, \quad (c_x + \lambda c_y)^n, \quad \ldots \ \text{etc.}
\]
und multipliciren die so erhaltenen Summen. Der Coefficient von $\lambda^k$ dividirt durch
\[
\binom{m+n+p+\cdots s}{k} ,
\]
liefert die $k^{\text{te}}$ Polare von $F$. Die Coefficienten dieser Polare haben demnach die Form
\[
\frac{\binom{m}{i_1}\binom{n}{i_2}\binom{p}{i_3}\cdots\binom{s}{i_k}}{\binom{m+n+p+\cdots s}{s}}
\]
und ihre Summe ist wiederum gleich Eins, wie aus der ursprünglichen Definition Nr.~\XR{21} unmittelbar ersichtlich ist.

\Art{29}{29}{29. Beispiele}\textit{Beispiele.} Wir berechnen die dritte Polare des Productes:
\[
F = a_x^3 b_x^2 c_x.
\]

\Folio{31}Es ist:
\[
\begin{aligned}
(a_x + \lambda a_y)^3 &= \binom{3}{0} a_x^3 + \binom{3}{1} \lambda a_x^2 a_y + \binom{3}{2} \lambda^2 a_x a_y^2 + \binom{3}{3} \lambda^3 a_y^3\\
(b_x + \lambda b_y)^2 &= \binom{2}{0} b_x^2 + \binom{2}{1} \lambda b_x^2 b_y + \binom{2}{2} \lambda^2 b_y^2\\
c_x + \lambda c_y &= \binom{1}{0} c_x + \binom{1}{1} \lambda c_y.
\end{aligned}
\]
Die dritte Polare ist somit:
\[
\begin{aligned}
F_{y^3} &= \frac{1}{\binom{6}{3}} \Big\{ \binom{1}{0}\binom{2}{0}\binom{3}{3}\, a_y^3 b_x^2 c_x + \binom{1}{0}\binom{2}{1}\binom{3}{2}\, a_x^2 a_x b_y b_x c_x\\
&\quad {}+ \binom{1}{0}\binom{2}{2}\binom{3}{1}\, a_y b_y^2 a_x^2 c_x + \binom{1}{1}\binom{2}{1}\binom{3}{1}\, a_y b_y c_y a_x^2 b_x\\
&\quad {}+ \binom{1}{1}\binom{2}{2}\binom{3}{0}\, a_x^3 b_y^2 c_x \Big\} .
\end{aligned}
\]
Ich möchte hierbei noch aufmerksam machen auf die Zahl der Glieder dieser Polare. Sie ist nämlich gleich der Zahl der Variationen mit Wiederholungen von 4 Elementen $(0, 1, 2, 3)$ zur Summe 3. Dies lässt sich an diesem einfachen Beispiel direct ersehen; denn in den Coefficienten der einzelnen Glieder:
\[
\binom{1}{0}\binom{2}{0}\binom{3}{3}, \quad \binom{1}{0}\binom{2}{1}\binom{3}{2}, \quad \binom{1}{0}\binom{2}{2}\binom{3}{1}, \quad \binom{1}{1}\binom{2}{1}\binom{3}{1}, \quad \binom{1}{1}\binom{2}{2}\binom{3}{0}
\]
stellen gerade die untern Zahlenreihen die erwähnten Complexionen dar. Dieses Gesetz, das aus dieser Art der Polarenberechnung unmittelbar hervorgeht, gilt auch allgemein.

Ueber die Anzahl dieser Variationen hat Cayley im Jahre 1856, Phil. Trans. Bd. 146, folgendes Gesetz aufgestellt:
\begin{quote}
\glqq Eine Zahl $p$ kann als Summe von $\varrho$ Zahlen der Reihe
$0, 1, 2, \ldots$ so oft dargestellt werden, als der Coefficient $x^p z^{\varrho}$
in der Entwicklung nach steigenden Potenzen von $z$ der
Function
\[
\Phi = \frac{1}{(1-z)(1-xz)(1-x^2 z) \ldots (1-x^{\varrho} z)}
\]
beträgt. (Vgl.\ auch Faà di Bruno, Theorie der binären Formen, übersetzt von Walter, Seite 124.)
\end{quote}

\Art{30}{30}{30. Benachbarte Glieder}\textit{Benachbarte Glieder.} Auch hier, bei Polaren eines Productes von Formen, sind wiederum zwei Glieder benachbart, wenn sie bis auf \gesperrt{ein} Factorenpaar $q_x \cdot r_y$ übereinstimmen (wobei $r$ und $q$ für irgend eines der Symbole $a, b, c, d, \ldots$ etc. stehen). Die Differenz zweier benachbarter Glieder besitzt wieder das Factorenpaar $(qr)(xy)$ zu Factoren. Bildet man alsdann die Differenz zweier beliebiger Glieder, oder die Differenz von Polare und einem ihrer Glieder, so hat diese Differenz zunächst den einen Factor $(xy)$. Der zweite Factor gliedert
\Folio{32}sich in eine Reihe von Summen, welche je mit einem der Klammerfactoren $(qr)$ multiplicirt auftreten. Jede solche Theilsumme ist somit ein Aggregat von Gliedern, die $(k-1)^{\text{ten}}$ Polaren angehören von Formen, welche aus $F$ durch Faltung entstanden sind. Es gilt somit noch immer der Satz:
\begin{quote}
\glqq Jedes Glied einer Polare von $F$ lässt sich darstellen durch die Polare selbst plus einer Summe von Gliedern, welche selbst wieder niedrigerern Polaren von Formen angehören, die aus $F$ durch Faltung entstanden sind.\grqq{}
\end{quote}

Wendet man auf diese Glieder niedrigerer Polaren den gleichen Satz an und wiederholt ihn so lange, bis alle Glieder durch Polaren ersetzt sind, so erkennt man die Richtigkeit des Satzes:
\begin{quote}
\glqq Jedes Glied einer Polare und damit jedes symbolische Product mit zwei \Example{72}Reihen Veränderlicher $x$ und $y$ kann in eine Summe von Polaren entwickelt werden, die nach Potenzen von $(xy)$ fortschreitet.\grqq{}
\end{quote}

\Art{31}{31}{31. Polaren mit mehr als zwei Reihen cogredienter Variabler}\textit{Polaren mit mehr als zwei Reihen cogredienter Variabler.} Wir haben schon in Nr.~\XR{18} den Polarenbegriff für \gesperrt{eine} Form dahin erweitert, dass wir als Polare auch das symbolische Product definirten:
\[
f_{y^k z^{\lambda}} = a_x^{n-k-\lambda} a_y^k a_z^{\lambda} .
\]
Aehnlich können wir allgemein ein beliebiges symbolisches Product nach mehreren Reihen Variabler $y, z, u, v \ldots$ etc. polarisiren. Wir ersetzen in dem symbolischen Product
\[
F = f \cdot \varphi \cdot \psi \ldots,
\]
welches vom Grade $m + n + p + \cdots = s$ in $x$ sein möge, die Variabeln $x_i$ durch $x_i + \varrho_1 y_i + \varrho_2 z_i + \cdots$, entwickeln die einzelnen Factoren $f, \varphi, \psi \ldots$ nach dem polynomischen Lehrsatz und multipliciren die so erhaltenen Summen. Irgend eine Polare, etwa die Polare $F_{y^k z^{\lambda} u^{\nu}}$ ist alsdann dargestellt durch den Coefficienten von $\varrho_1^k \varrho_2^{\lambda} \varrho_3^{\nu}$, dividirt durch den Polynomialcoefficienten:
\[
\frac{s!}{k! \, \lambda! \, \nu! \, (s-k-\lambda-\nu)!} .
\]
Wir nennen sie wiederum eine \gesperrt{\Example{64}gemischte} Polare und alle Sätze, welche über die einfachen Polaren und deren Glieder aufgestellt wurden, lassen sich auf diese Polaren und deren Glieder übertragen. Insbesondere gilt der Satz:
\begin{quote}
\glqq Jedes symbolische Product mit beliebig vielen Reihen cogredienter Veränderlicher $x, y, z, u \ldots$ kann in eine Summe von Polaren entwickelt werden, multiplicirt mit Potenzen von $(xy), (yz), (xz) \ldots$ etc.
\end{quote}

\NextFolio{33}\SecMark{Ueberschiebungsprocess}\GSec{3}{\Example{84}Ueberschiebungsprocess.}

\Art{32}{32}{32. Definition}\textit{Definition.} Die einfachsten symbolischen Producte $u$ sind
diejenigen, welche nur zwei Symbole enthalten:
\[
u = (ab)^k a_x^{m-k} b_x^{n-k}.
\]

Man nennt sie \glqq Ueberschiebungen\grqq{}, und der Process, durch den sie
entstehen, ist der Faltungsprocess: Das Product
\[
P = a_x^m \cdot b_x^n
\]
der beiden Formen $f = a_x^m$, $\varphi = b_x^n$ wird $k$ mal gefaltet. Wir
werden eine solche $k^{\text{te}}$ Ueberschiebung in der Folge auch sehr
häufig durch
\[
U = (f, \varphi)^k
\]
darstellen. Ist $n < m$, so kann $k$ alle Werthe von 0 bis $n$ annehmen.
Insbesondere ist:
\[
\begin{aligned}
(f, \varphi)^0 &= f \cdot \varphi = a_x^m \cdot b_x^n\\
(f, \varphi)^n &= (ab)^n a_x^{m-n}.
\end{aligned}
\]
Jede höhere Ueberschiebung als die $n^{\text{te}}$ verschwindet alsdann
identisch.

Die Ueberschiebung ist eine auch unsymbolisch darstellbare Form, eine
simultane Covariante von $f$ und $\varphi$, und der rein symbolische
Faltungsprocess liefert sonach hier ein Resultat, das sonst durch rein
rechnerische Operationen erhalten wird. (Siehe Nr.~\XR{35}.) Aus der Definition
der Ueberschiebung als Resultat der Faltung eines Productes $f \cdot \varphi$
erkennt man unmittelbar die Gültigkeit folgender Relationen:
\weq{$\alpha$}{(c \cdot f, \varphi)^k = c \cdot (f, \varphi)^k, \quad \text{d.\,h.:}}
\begin{quote}
\glqq Die Ueberschiebung eines Productes $c \cdot f$, wo $c$ eine
Constante, über eine Form $\varphi$ ist gleich dem Producte der
Ueberschiebung $(f, \varphi)^k$ in die Constante $c$.\grqq{}
\end{quote}
\weq{$\beta$}{(f + c_1 \cdot \psi,\ \varphi + c_2 \cdot \chi)^k = (f, \varphi)^k + c_1 \cdot (\psi, \varphi)^k + c_2 (f, \chi)^k + c_1 \cdot c_2 \cdot (\psi, \chi)^k, \quad \text{d.\,h.:}}
\begin{quote}
\glqq Die Ueberschiebung von linearen Systemen einzelner Formen ist gleich
einem linearen Systeme der Ueberschiebungen dieser Formen.\grqq{}
\end{quote}
\weq{$\gamma$}{(\varphi, f)^k = (ba)^k b_x^{n-k} a_x^{m-k} = (-1)^k \cdot (f, \varphi)^k, \quad \text{d.\,h.:}}
\begin{quote}
\glqq Die $k^{\text{te}}$ Ueberschiebung ändert, wenn man $f$ mit $\varphi$
vertauscht, ihr Zeichen, je nachdem $k$ gerade oder ungerade.\grqq{}
\end{quote}

Im Interesse späterer Untersuchungen will ich die Faltungen, durch welche
eine Ueberschiebung entsteht, noch auf einem umständlicheren Wege
ausführen. Wir denken uns nämlich einen Augenblick
\Folio{34}die $m$ symbolischen Factoren von $f$, und die $n$ Factoren von $\varphi$
verschieden, etwa:
\[
\begin{aligned}
f &= r_{1x} r_{2x} r_{3x} \cdots r_{mx} = a_x^m\\
\varphi &= s_{1x} s_{2x} s_{3x} \cdots s_{nx} = b_x^n.
\end{aligned}
\]
Die Ueberschiebung $(f, \varphi)^k$ entsteht alsdann, wenn wir das Product
\[
P = f \cdot \varphi = r_{1x} r_{2x} \cdots r_{mx} \times s_{1x} s_{2x} \cdots s_{nx}
\]
$k$ mal falten und nachträglich $r_k$ durch $a$, $s_k$ durch $b$ wieder
ersetzen. Um aber hierbei keine der einzelnen Factoren auszuzeichnen, werden
wir diese $k$ Faltungen auf alle möglichen Arten vornehmen, die Summe aller
so entstehenden symbolischen Producte bilden, und, damit wir nach
Einführung der alten Symbole $a$ und $b$ wieder auf das einzige Product
$(ab)^k a_x^{m-k} b_x^{n-k}$ kommen, diese Summe mit der Anzahl aller
Glieder dividiren. Diese Anzahl ist im Allgemeinen gleich dem Producte
\[
\binom{m}{k} k! \times \binom{n}{m} k! = m(m-1) \cdots (m-k+1) \cdot n(n-1) \cdots (n-k+1),
\]
da jede Variation ohne Wiederholung von $m$ Elementen zur $k^{\text{ten}}$
Klasse mit jeder Variation ohne Wiederholung von $n$ Elementen zu einer
Faltung Veranlassung giebt, wenn wir völlig symmetrisch verfahren wollen.
Man hat demnach:
\[
\begin{aligned}
(f, \varphi)^k ={}& \frac{1}{m(m-1) \cdots (m-k+1)} \cdot \frac{1}{n(n-1) \cdots (n-k+1)}\\
&\cdot \sum (r_{i_1} s_{l_1}) \cdots (r_{i_k} s_{l_k}) \cdot \frac{f\,.\,\varphi}{r_{i_1 x} r_{i_2 x} \cdots s_{k_1 x} \cdots s_{l_k x}},
\end{aligned}
\]
und dieser Ausdruck rechts reducirt sich auf
\[
(f, \varphi)^k = (ab)^k a_x^{m-k} b_x^k,
\]
wenn wir $r_k$ durch $a$, und $s_k$ durch $b$ ersetzen.

\Art{33}{33}{33. Der Omegaprocess und die Ueberschiebung}\textit{Der Omegaprocess und die Ueberschiebung.} Das gleiche
Resultat, das wir hier durch $k$ malige Faltung der beiden Formen $f$ und
$\varphi$ erhielten, entsteht auch durch $k$ malige Anwendung des
Omegaprocesses, wenn wir vorher in einer der beiden Formen $x$ mit $y$
vertauschen, und nach ausgeführter Operation wieder $y$ durch $x$
ersetzen. Man erkennt dies aus den Entwicklungen in Nr.~\XR{20}, nach welchen
der Omegaprocess angewendet auf das Product
\[
P = a_x^m b_y^n
\]
die Resultate lieferte:
\[
\begin{aligned}
\Omega(P) &= (ab)\, a_x^{m-1} b_y^{n-1}\\
\Omega^2(P) &= (ab)^2\, a_x^{m-2} b_y^{n-2} \quad \text{etc.}
\end{aligned}
\]

\Folio{35}Wir haben somit auch als weitere Definitionsgleichung:
\weq{III}{(f, \varphi)^k = \{\Omega^k (f_x \cdot \varphi_y)\}_{y=x}.}

\Art{34}{34}{34. Ueberschiebung der Polaren}\textit{Ueberschiebung der Polaren.} Nach der ursprünglichen Definition
wurde die Ueberschiebung in der Weise gebildet, dass man je zwei Factoren
$a_x b_x$ durch den Klammerfactor $(ab)$ ersetzte.

Wir können in diesen Process noch eine scheinbar überflüssige
Zwischenoperation einführen, die wir aber sofort als einen für die
Bildung der Ueberschiebung fundamentalen Process erkennen werden.
Ersetzen wir nämlich in dem Producte
\[
P = a_x^m \cdot b_x^n
\]
jedes der $k$ Factorenpaare $a_x b_x$ zuerst durch $k$ Factorenpaare
$a_y b_y$, und falten wir nun erst $k$ mal nach $y$, so entsteht wiederum
\[
U = (ab)^k a_x^{m-k} b_x^{n-k}.
\]
Die Zwischenoperation war aber nichts anderes als der Polarenprocess,
durch welchen aus $P$ die Form
\[
f_{y^k} \cdot \varphi_{y^k} = a_x^{m-k} a_y^k \cdot b_x^{n-k} b_y^k
\]
geworden war.

Die Ueberschiebung entstand hieraus durch Faltung der Polaren nach $y$.
Daraus erkennen wir den Satz, der namentlich für complicirtere Formen $f$
und $\varphi$ von Wichtigkeit wird:
\begin{quote}
\glqq \gesperrt{Die} $k^{\text{te}}$ \gesperrt{Ueberschiebung der} $k^{\text{ten}}$
\gesperrt{Polaren ist gleich der} $k^{\text{ten}}$ \gesperrt{Ueberschiebung der Formen},\grqq{}
oder:
\end{quote}
\weq{IV}{U = (f, \varphi)^k = (f_{y^k}, \varphi_{y^k})^k.}

Bei dieser Ueberschiebung der Polaren werden hier die Variabeln $x$ als
constant angesehen und die Ueberschiebung geht so weit als die Variabeln
$y$ gehen, d.\,h. die Operation liefert eine simultane \gesperrt{Invariante} der
Polaren in Bezug auf die $y$.

\Art{35}{35}{35. Unsymbolische Darstellung der Ueberschiebung zweier einfacher Formen f und φ}\textit{Unsymbolische Darstellung der Ueberschiebung zweier einfacher
Formen $f$ und $\varphi$.} Bezeichnen wir nun die $k^{\text{te}}$ Polare
von $f$ mit
\[
r_y^k = a_x^{m-k} a_y^k,
\]
und ebenso die $k^{\text{te}}$ Polare von $\varphi$ mit
\[
s_y^k = b_x^{n-k} b_y^k,
\]
dann ist also die $k^{\text{te}}$ Ueberschiebung dieser beiden Formen $f$
und $\varphi$ bezeichnet durch:
\[
(rs)^k = (f_{y^k}, \varphi_{y^k})^k = (f, \varphi)^k = a_x^{m-k} b_x^{n-k} (ab)^k.
\]

\Folio{36}Es ist aber $r_y^k = r$ als Function von $y$ betrachtet unsymbolisch
gegeben durch:
\[
r = \bar r_0 y_1^k + \binom{k}{1} \bar r_1 y_1^{k-1} y_2 + \binom{k}{2} \bar r_2 y_1^{k-2} y_2^2 + \cdots + \bar r_k y_2^k
\]
und ebenso
\[
s = \bar s_k y_2^k + \binom{k}{1} \bar s_{k-1} y_2^{k-1} y_1 + \binom{k}{2} \bar s_{k-2} y_2^{k-2} y_1^2 + \cdots + \bar s_0 y_1^k.
\]

Hierbei sind die unsymbolischen Coefficienten $r_i$, $\bar s_i$ im
Allgemeinen Functionen von $x$. Stellt man nun anderntheils $r$ und $s$
symbolisch dar, setzt also
\[
\begin{aligned}
r &= (r_1 y_1 + r_2 y_2)^k\\
s &= (s_1 y_1 + s_2 y_2)^k;
\end{aligned}
\]
dann ist in symbolischer Bezeichnung die Invariante
\weq{I}{(rs)^k = r_1^k s_2^k - \binom{k}{1} r_1^{k-1} r_2 s_2^{k-1} s_1 + \binom{k}{2} r_1^{k-2} r_2^2 s_2^{k-2} s_1^2 + \cdots \pm r_2^k s_1^k.}

Ersetzt man aber hierin die symbolischen Coefficienten
\[
\begin{gathered}
r_1^k, \quad r_1^{k-1} \cdot r_2, \quad r_2^{k-2} \cdot r_2^2, \quad \ldots\\
s_1^k, \quad s_1^{k-1} \cdot s_2, \quad s_2^{k-2} \cdot s_2^2, \quad \ldots
\end{gathered}
\]
durch die wirklichen
\[
\begin{gathered}
\bar r_0, \quad \bar r_1, \quad \bar r_2, \quad \ldots\\
\bar s_0, \quad \bar s_1, \quad \bar s_2, \quad \ldots,
\end{gathered}
\]
so erhält man als unsymbolische Darstellung der Ueberschiebung
$(f, \varphi)^k$ die Invariante der Polaren:
\weq{II}{(rs)^k = \bar r_0 \bar s_k - \binom{k}{1} \bar r_1 \bar s_{k-1} + \binom{k}{2} \bar r_2 \bar s_{k-2} - + \cdots \pm \bar r_k \bar s_0.}

Dieser Ausdruck ist eine simultane Covariante von $f$ und $\varphi$. Er
stellt direct die bilineare Invariante der beiden Formen dar, sobald
$m = n = k$, d.\,h. der Grad der beiden Formen mit dem Grade der
Ueberschiebung übereinstimmt.

Nun sind die Coefficienten der Polare nichts anderes als die Grössen
\[
\frac{(m-k)!}{m!} \frac{\partial^k f}{\partial x_1^{k-\varrho} \cdot \partial x_2^\varrho} \quad \text{(vergl. Nr.~\XR{14}, (8)).}
\]

Ersetzen wir daher dieselben in (I) durch diese Differentialquotienten,
so erhalten wir als Ausdruck der $k^{\text{ten}}$ Ueberschiebung
\[
\begin{aligned}
(f, \varphi)^k &= (rs)^k = \frac{(m-k)!}{m!} \frac{(n-k)!}{n!} \left\{ \frac{\partial^k f}{\partial x_1^k} \cdot \frac{\partial^k \varphi}{\partial x_2^k} \right.\\
&\quad \left. - \binom{k}{1} \frac{\partial^k f}{\partial x_1^{k-1} \partial x_2} \cdot \frac{\partial^k \varphi}{\partial x_2^{k-1} \partial x_1} + \cdots \pm \frac{\partial^k f}{\partial x_2^k} \frac{\partial^k \varphi}{\partial x_1^k} \right\},
\end{aligned}
\]
\Folio{37}oder in leicht verständlicher kürzerer Schreibweise:\GNoteText{Die Gleichung (III) lehrt, dass $(f, \varphi)^k = 0$ eine lineare
Differentialgleichung zur Bestimmung der Form $\varphi$ ist, sobald $f$ als bekannt
angenommen wird.}
\weq{III}{(f, \varphi)^k = \frac{(m-k)!}{m!}\,\frac{(n-k)!}{n!}\left\{\frac{\partial f}{\partial x_1}\frac{\partial \varphi}{\partial x_2} - \frac{\partial f}{\partial x_2}\cdot\frac{\partial \varphi}{\partial x_1}\right\}^k.\GMark }
Vergleicht man diese Darstellung mit der Darstellung der $k^{\text{ten}}$ Polare von $f=a_x^m$, Nr.~\XR{14} (8)
\[
f_{y^k} = \frac{(m-k)!}{m!}\left\{\frac{\partial f}{\partial x_1}y_1+\frac{\partial f}{\partial x_2}y_2\right\}^k,
\]
so erkennt man, dass sich der Ueberschiebungsprocess auch folgendermassen formuliren lässt:
\begin{quote}
\glqq Die $k^{\text{te}}$ Ueberschiebung von $f$ über $\varphi$ wird erhalten, wenn
man in der $k^{\text{ten}}$ Polare von $f$ $y_1$ durch $b_2$ und $y_2$ durch $-b_1$
ersetzt, und die entsprechende $(n-k)^{\text{te}}$ Potenz des Symbols
$b_x$ von $\varphi$ als Factor hinzufügt.\grqq{}
\end{quote}

\Art{36}{36}{36. Beispiele von simultanen Co- und Invarianten}\textit{Beispiele von simultanen Co- und Invarianten.} Ich will nun
eine Reihe von Ueberschiebungen wirklich bilden. Wie schon erwähnt,
erhält man die simultane bilineare Invariante zweier Formen gleichen
Grades unmittelbar durch die Relation (II).

Ist z.\,B.
\[
\begin{aligned}
f&=a_x^2=\bar a_0x_1^2+2\bar a_1x_1x_2+\bar a_2x_2^2\\
\varphi&=b_x^2=\bar b_0x_1^2+2\bar b_1x_1x_2+\bar b_2x_2^2,
\end{aligned}
\]
so ist
\weq{1}{(f,\varphi)^2=(a_y^2,b_y^2)^2=(ab)^2=\bar a_0\bar b_2-2\bar a_1\bar b_1+\bar a_2\bar b_0.}

Ebenso ist, wenn $f=a_x^3$ und $\varphi=b_x^3$:
\weq{2}{(ab)^3=\bar a_0\bar b_3-3\bar a_1\bar b_2+3\bar a_2\bar b_1-\bar a_3\bar b_0.}
Berechnen wir auch die zweite Ueberschiebung der beiden Formen $f$ und
$\varphi$. Die zweite Polare von $f$ ist unsymbolisch
\[
f_{y^2}=a_y^2a_x=(\bar a_0x_1+\bar a_1x_2)y_1^2+2(\bar a_1x_1+\bar a_2x_2)y_1y_2+(\bar a_2x_1+\bar a_3x_3)y_2^2.
\]

Ersetzt man hierin
\[
\begin{aligned}
y_1 &\ \text{durch}\ \ b_2\\
y_2 &\ \text{durch}\ -b_1
\end{aligned}
\]
und multiplicirt mit $b_x$, so erhält man
\[
(ab)^2a_xb_x=(\bar a_0x_1+\bar a_1x_2)b_2^2b_x-2(\bar a_1x_1+\bar a_2x_2)b_1b_2b_x+(\bar a_2x_1+\bar a_3x_3)b_1^2b_x,
\]
oder, wenn man $b_x$ durch $b_1x_1+b_2x_2$ ersetzt:
\[
\begin{aligned}
(ab)^2a_xb_x={}&(\bar a_0x_1+\bar a_1x_2)(b_1b_2^2x_1+b_2^3x_2)-2(\bar a_1x_1+\bar a_2x_2)(b_1^2b_2x_1+b_1b_2^2x_2)\\
&+(\bar a_2x_1+\bar a_3x_2)(b_1^3x_1+b_1^2b_2x_2).
\end{aligned}
\]

Führt man hier für die symbolischen Coefficienten $b_1^3, b_1^2, b_2$ etc.\ die
wirklichen ein und ordnet nach den Potenzen der Variabeln $x$, so kommt:
\weq{3}{\FolioM{38}
\begin{aligned}
(ab)^2a_xb_x={}&(\bar a_0\bar b_2-2\bar a_1\bar b_1+\bar a_2\bar b_0)x_1^2 - (\bar a_1\bar b_2+\bar a_2\bar b_1-\bar a_0\bar b_3+\bar a_3\bar b_0)x_1x_2\\
&+(\bar a_1\bar b_3-2\bar a_2\bar b_2+\bar a_3\bar b_1)x_2^2.
\end{aligned}
}

\Art{37}{37}{37. Beispiele von Co- und Invarianten einer Form}\textit{Beispiele von Co- und Invarianten einer Form.} Bei der
Darstellung des Ueberschiebungsprocesses waren $f$ und $\varphi$
beliebige Formen. Wir können nun als Form $\varphi$ die Form $f$
selbst wieder wählen und erhalten auf diese Weise Co- und Invarianten
einer einzigen Form, durch Ueberschiebung derselben über sich selbst.

So liefert das Beispiel (2) in Nr.~\XR{36} für die cubische Form
\[
\begin{aligned}
f&=a_x^3=b_x^3\\
(ab)^3&=\bar a_0\bar a_3-3\bar a_1\bar a_2+3\bar a_2\bar a_1-\bar a_3a_0=0,
\end{aligned}
\]
d.\,h.\ die dritte Ueberschiebung von $f$ über sich selbst verschwindet,
was a priori aus dem symbolischen Product $(ab)^3$ hervorgeht. (Vergleiche
Nr.~\XR{8}.)

Ebenso wird nach Beispiel (3) Nr.~\XR{36}
\weq{4}{(ab)^2a_xb_x=2\left[(\bar a_0\bar a_2-\bar a_1^2)x_1^2+(\bar a_0\bar a_3-\bar a_1\bar a_2)x_1x_2+(\bar a_1\bar a_3-\bar a_2^2)x_2^2\right].}

Bezeichnet man diese Covariante von $f$ mit $\Delta_x^2$, also ihre
Coefficienten mit $\bar\Delta_0, \bar\Delta_1, \bar\Delta_2$, so kann man von
ihr selbst einmal die erste Ueberschiebung über $f$, dann die zweite über
sich selbst auf folgende Weise bilden. Es ist:
\[
(f, \Delta)=(a\Delta)a_x^2\Delta_x=\frac{1}{2}\cdot\frac{1}{3}\left\{\frac{\partial f}{\partial x_1}\frac{\partial \Delta}{\partial x_2} - \frac{\partial f}{\partial x_2}\frac{\partial \Delta}{\partial x_1}\right\}.
\]

Man erhält somit
\[
\begin{aligned}
(a\Delta)a_x^2\Delta_x={}&(\bar a_0x_1^2+2\bar a_1x_1x_2+\bar a_2x_2^2)\Delta_2\Delta_x-(\bar a_1x_1^2+2\bar a_2x_1x_2+\bar a_3x_2^2)\Delta_1\Delta_x\\
={}&(\bar a_0x_1^2+2\bar a_1x_1x_2+\bar a_2x_2^2)(\Delta_1x_1+\bar\Delta_2x_2)\\
&-(\bar a_1x_1^2+2\bar a_2x_2+\bar a_3x_2^2)(\bar\Delta_0x_1+\bar\Delta_1x_2).
\end{aligned}
\]

Ersetzt man hierin die Coefficienten von $\Delta$ durch ihre Werthe,
also:
\[
\begin{aligned}
\bar\Delta_0 &\ \text{durch}\ \ 2(\bar a_0\bar a_2-\bar a_1^2)\\
\bar\Delta_1 &\ \text{durch}\ \ (\bar a_0\bar a_3-\bar a_1\bar a_2)\\
\bar\Delta_2 &\ \text{durch}\ \ 2(\bar a_1\bar a_3-a_2^2),
\end{aligned}
\]
und ordnet nach fallenden Potenzen von $x_1$, so erhält man:
\weq{5}{
\begin{aligned}
(a\Delta)a_x^2\Delta_x={}&(\bar a_0^2\bar a_3-3\bar a_0\bar a_1\bar a_2+2\bar a_1^3)x_1^3+3(\bar a_0\bar a_1\bar a_3-2\bar a_0\bar a_2^2+\bar a_1^2\bar a_2)x_1^2x_2\\
&-3(\bar a_0\bar a_2\bar a_3-2\bar a_1^2\bar a_3+\bar a_1\bar a_2^2)x_1x_2^2-(\bar a_0\bar a_3^2-3\bar a_1\bar a_2\bar a_3+2\bar a_2^3)x_2^3.
\end{aligned}
}

Endlich liefert die zweite Ueberschiebung der quadratischen Form
$\Delta$ über sich selbst
\[
\FolioM{39}\begin{aligned}
(\Delta, \Delta)^2&=(\Delta \Delta^{(1)})^2=(\Delta_1^2\Delta_2^{(1)2}-2\Delta_1\Delta_2^{(1)}\Delta_2\Delta_1^{(1)}+\Delta_2^2\Delta_1^{(1)2})=2(\bar\Delta_0\bar\Delta_2-\bar\Delta_1^2)\\
&=2\left\{4(\bar a_0\bar a_2-\bar a_1^2)(\bar a_1\bar a_3-\bar a_2^2)-(\bar a_0\bar a_3-\bar a_1\bar a_2)^2\right\},
\end{aligned}
\]
oder
\weq{6}{(\Delta, \Delta)^2=2\left\{6a_0a_1a_2a_3-4a_2^3a_0-4a_1^3a_3+3a_1^2a_2^2-a_0^2a_3^2\right\}.}

Wir haben somit durch einfache Ueberschiebungsprocesse eine
Invariante $4^{\text{ten}}$ Grades in den Coefficienten, eine
Covariante $3^{\text{ten}}$ Grades in Coefficienten und Variabeln,
und ferner eine Covariante $2^{\text{ten}}$ Grades der cubischen Form
$f$ kennen gelernt. Wir werden später sehen, dass diese drei Formen
überhaupt die einzigen \gesperrt{selbstständigen} Covarianten von $f$
sind, d.\,h.\ dass sich alle übrigen rational und ganz durch $f$ und
diese drei ausdrücken lassen.

\Art{38}{38}{38. Ueberschiebungen von Producten von Formen}\textit{Ueberschiebungen von Producten von Formen.} Wir gehen nun
zum complicirteren Falle des Ueberschiebungsprocesses über, in welchem
jede der beiden Formen, die zur Ueberschiebung gelangen sollen, ein
Product einfacher Formen ist. Die Ueberschiebung ist dann nicht mehr
wie im vorigen Falle durch ein \gesperrt{einziges} symbolisches
Product dargestellt, sondern durch eine ganze Reihe derselben, die wir
nunmehr ermitteln wollen.

Sei $F$ das Product der Formen
\[
f_1=a_x^m,\quad f_2=b_x^n,\quad\cdots f_k=k_x^p;
\]
ferner $\Phi$ das Product der Formen
\[
\varphi_1=\alpha_x^\mu,\quad \varphi_2=\beta_x^\nu,\quad\cdots \varphi_\varkappa=\varkappa_x^\pi.
\]

Für die linearen symbolischen Factoren der Formen $f_i$ führen wir der
Reihe nach die Factoren $r_{ix}$ ein; ihre Anzahl $s$ ist also gleich
der Summe der Grade aller Formen, also
\[
s=m+n+\cdots+p.
\]

Die linearen Factoren der Formen $\varphi$ ersetzen wir ebenso durch
die Factoren $\varrho_{ix}$; die Anzahl $\sigma$ derselben ist dann
\[
\sigma=\mu+\nu+\cdots+\pi.
\]

Die $k^{\text{te}}$ Ueberschiebung der beiden Formen $F$ und $\Phi$
wird dann erhalten, wenn wir das Product
\[
\Pi=r_{1x}r_{2x}\cdots r_{sx}\cdot\varrho_{1x}\varrho_{2x}\cdots\varrho_{\sigma x}
\]
auf alle möglichen Arten in der Weise $k$ mal falten, dass immer
andere Variationen von je $k$ Factoren $r_{ix}$ mit immer neuen
Variationen $k$ Factoren $\varrho_{\lambda x}$ zu $k$ Klammerfactoren
vereinigt werden. Die Summe aller so entstehenden symbolischen
Producte dividirt durch ihre Anzahl gibt die Ueberschiebung von $F$
über $\Phi$. Diese Anzahl ist daher
\Folio{40}gleich dem Producte der Anzahl der Variationen von $s$ Elementen zur
$k^{\text{ten}}$ Klasse in die Anzahl der Variationen von $\sigma$
Elementen zur $k^{\text{ten}}$ Klasse. Es ist also die Ueberschiebung
definirt durch die Gleichung:
\weq{I}{
\begin{aligned}
(F, \Phi)^k={}&\frac{(s-k)!}{s!}\cdot\frac{(\sigma-k)!}{\sigma!}\\
&\cdot\sum(r_{i_1}\varrho_{\lambda_1})(r_{i_2}\varrho_{\lambda_2})\cdots(r_{i_k}\varrho_{\lambda_k})r_{i_{k+1}x}\cdots r_{i_sx}\cdot\varrho_{\lambda_{k+1}x}\cdots\varrho_{\lambda_\sigma x}.
\end{aligned}
}

Ersetzt man in dieser Summe
\[
\begin{aligned}
r_{1x},\ r_{2x},\ \cdots r_{mx} &\ \text{durch}\ \ a_x\\
r_{m+1,x},\ \cdots r_{m+n,x} &\ \text{durch}\ \ b_x\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
\varrho_{1x},\ \varrho_{2x},\ \cdots \varrho_{\mu x} &\ \text{durch}\ \ \alpha_x\\
\varrho_{\mu+1,x},\ \cdots \varrho_{\mu+\nu,x} &\ \text{durch}\ \ \beta_x,\ \text{etc.}
\end{aligned}
\]
und fasst alle gleichen \Example{35}Glieder zusammen, so erhält man die
Ueberschiebung ausgedrückt durch die ursprünglichen Symbole von $F$
und $\Phi$. Die Summe aller Coefficienten dieser Summe ist gleich
Eins, wie aus der Definition der Ueberschiebung direct hervorgeht.
(Vergl.\ auch Nr.~\XR{32}.)

\textit{Anmerkung.} Es mag noch bemerkt werden, dass bei wirklicher
Berechnung solcher Ueberschiebungen nicht jede Variation der Elemente
$r_k$ mit jeder Variation der Elemente $\varrho_k$ verbunden zu werden
braucht. Es genügt vielmehr, jede \gesperrt{Combination} von $k$
Factoren $r_{kx}$ mit jeder Variation von $k$ Factoren $\varrho_{kx}$
zu falten, da bereits hierdurch alle möglichen Arten von wirklich
verschiedenen Verbindungen geliefert werden. Die Zahl der Glieder ist
alsdann gleich der oben erwähnten dividirt durch $k!$. Wenn ich in der
oben gegebenen Entwicklung mehr Faltungen als nöthig vornahm, so
geschah das einmal um die Symmetrie nicht zu verletzen, und
anderntheils um die Uebereinstimmung des numerischen Coefficienten
\[
\frac{(s-k)!}{s!}\ \frac{(\sigma-k)!}{\sigma!}
\]
mit dem Nr.~\XR{35} (III) gegebenen hervorzuheben.

\Art{39}{39}{39. Beispiel}\textit{Beispiel} 1. Ich will diese Darstellung des
Ueberschiebungsprocesses an einem einfachen Beispiele deduciren, das
bereits in Nr.~\XR{37} behandelt wurde. Wir hatten dort die zweite
Ueberschiebung der quadratischen Covariante einer cubischen Form über
sich selbst berechnet, und zu dem Zwecke für dieselbe das neue Symbol
$\Delta$ eingeführt. Bilden wir nun direct die zweite Ueberschiebung
dieser Form
\[
\Delta=(ab)^2a_xb_x=(cd)^2c_xd_x=\text{etc.}
\]
über sich selbst, so kommt nach den vorhergehenden Entwicklungen
\[
\begin{aligned}
\left((ab)^2a_xb_x,\ (cd)^2c_xd_x\right)^2&=(ab)^2(cd)^2(a_xb_x,\ c_xd_x)^2\\
&=\frac{1}{2}\left\{(ab)^2(cd)^2(ac)(bd)+(ab)^2(cd)^2(ad)(bc)\right\}.
\end{aligned}
\]
\Folio{41}Beide Glieder sind einander gleich; denn sie gehen in einander über
durch Vertauschung der gleichwerthigen Symbole $a$ und $b$, oder $c$
und $d$. Ihre Summe kann also durch das doppelte erste Glied ersetzt
werden und somit ist diese Invariante $(\Delta,\ \Delta)^2$ auch dargestellt durch
\[
(\Delta,\ \Delta)^2 = (ab)^2(cd)^2(ac)(bd) = (ab)^2(cd)^2(ad)(bc).
\]

\textit{Beispiel} 2. Wir stellen uns ferner die Aufgabe, eine durch ein
symbolisches Product dargestellte Covariante oder Invariante einer
Form $f$ in den Wurzeldifferenzen dieser Form zu berechnen. Die
Methode will ich an einem Beispiel entwickeln. Es sei gegeben die
Form $f = a_x^4$; sie besitzt eine Invariante $i = (ab)^4$. Um sie in den
Wurzeln $\alpha_1$, $\alpha_2$, $\alpha_3$, $\alpha_4$ von $f$ darzustellen, bilden wir zunächst diese
Invariante durch vierte Ueberschiebung von $a_x^4$ mit:
\[
f = \alpha_{1x}\ \alpha_{2x}\ \alpha_{3x}\ \alpha_{4x}
\]
und erhalten nach Nr.~\XR{38} (I):
\weq{1}{i = (ab)^4 = (a\alpha_1)(a\alpha_2)(a\alpha_3)(a\alpha_4);}
auf diese Weise ist bereits ein Symbol $b$ durch die Wurzeln $\alpha_1\alpha_2\alpha_3\alpha_4$
ersetzt. Es handelt sich also noch darum, auch für das Symbol $a$ die
Wurzeln $\alpha_i$ einzuführen. Wir ersetzen zu dem Zwecke in (1) $a$ durch
$z$ und überschieben die Polare $b_z^4 = \alpha_{1z}\alpha_{2z}\alpha_{3z}\alpha_{4z}$ viermal über die
Polare $a_z^4 = \alpha_{1z}\alpha_{2z}\alpha_{3z}\alpha_{4z}$. So erhalten wir nach Nr.~\XR{38} (I) und Anmerkung:
\[
\begin{aligned}
(a_z^4,\ b_z^4)^4 &= (ab)^4 = (\alpha_{1z}\cdot\alpha_{2z}\cdot\alpha_{3z}\cdot\alpha_{4z},\ \alpha_{1z}\alpha_{2z}\alpha_{3z}\alpha_{4z})^4\\
&= \frac{1}{4!}\sum (\alpha_{i_1}\alpha_1)(\alpha_{i_2}\alpha_2)(\alpha_{i_3}\alpha_3)(\alpha_{i_4}\alpha_4),
\end{aligned}
\]
oder mit Vernachlässigung jener Glieder der Summe, welche wegen
Factoren $(\alpha_{i_1}\alpha_{i_1}) = 0$ identisch verschwinden:
\[
(ab)^4 = i = \frac{1}{4!}\left\{(\alpha_1\alpha_2)(\alpha_3\alpha_4) + (\alpha_1\alpha_3)(\alpha_2\alpha_4) + (\alpha_1\alpha_4)(\alpha_2\alpha_3)\right\}^2.
\]

Ganz in derselben Weise verfährt man auch allgemein. Man ersetzt
zunächst ein Symbol der Covariante durch $y$, und bildet die
$n^{\text{te}}$ Ueberschiebung dieser Polare mit der Polare $f_{y^n} = \alpha_{1y}\alpha_{2y}\cdots\alpha_{ny}$.
So erhält man ein Aggregat von Gliedern, welche ein Symbol
weniger enthalten. In jedem dieser Glieder ersetzt man wiederum ein
Symbol durch $z$, und überschiebt dasselbe abermals $n$ mal über
$f_{z^n} = \alpha_{1z}\alpha_{2z}\cdots\alpha_{nz}$ etc. Dadurch ist die Zahl der Symbole um 2
reducirt, und so setzt man den Process fort.

\Art{40}{40}{40. Darstellung der Ueberschiebung durch Ueberschiebung von Polaren. Erster Fall}\textit{Darstellung der Ueberschiebung durch Ueberschiebung von
Polaren. Erster Fall.} Bei Berechnung einer Ueberschiebung, welche
an zwei Producten von Formen ausgeführt werden soll, kann man
sich nun
\Folio{42}aber auch wieder des bereits in Nr.~\XR{34} bewiesenen Satzes bedienen.
Die Sätze über Eigenschaften der Polaren lassen sich alsdann auf die
Ueberschiebung übertragen. Ich will mich indess bei den folgenden
Entwicklungen auf den Fall beschränken, in dem $F$ und $\Phi$ nur als
Producte von je zwei Formen vorausgesetzt werden, da die Verallgemeinerung nur eine öftere Anwendung der Operationen des speciellen
Falles erheischt, und keine neuen Ueberlegungen nöthig macht. Ueberdies sei zunächst vorausgesetzt, dass der Grad der beiden Producte
in $x$ gleich dem Grade $k$ der Ueberschiebung sei, dass also, wenn
\[
\begin{aligned}
F &= f\cdot\varphi = a_x^m\cdot b_x^n\\
\Phi &= \psi\cdot\chi = \alpha_x^\mu\cdot\beta_x^\nu
\end{aligned}
\]
für den Exponenten der Ueberschiebung
\[
U = (F,\ \Phi)^k
\]
die Beziehung bestehe
\[
k = m+n = \mu+\nu.
\]

Unter dieser Voraussetzung besteht nun aber die $k^{\text{te}}$ Polare von
$F$ aus dem einzigen Gliede
\[
F_{y^k} = a_y^m\cdot b_y^n
\]
und ebenso
\[
\Phi_{y^k} = \alpha_y^\mu\cdot\beta_y^\nu.
\]

Faltet man das Product $F_{y^k}\cdot \Phi_{y^k}$ auf alle möglichen Arten, etwa
indem man die linearen Factoren der einen Polare einen Moment durch
$r_{ix}$, die der andern durch $\varrho_{kx}$ ersetzt und nun die einzige Combination
der $r_{ix}$ mit allen Permutationen der $\varrho_{ix}$ durch Faltung verbindet, so
bildet die Summe aller dieser Glieder, dividirt durch ihre Anzahl, die
$k^{\text{te}}$ Ueberschiebung von $F$ über $\Phi$. Ersetzt man wieder $r_{ix}$ und $\varrho_{ix}$
in geeigneter Weise durch die ursprünglichen Factoren $a_x$ $b_x$ $\alpha_x$ $\beta_x$,
fasst hierauf alle gleichen Glieder zu einem einzigen Gliede $L_s$ zusammen, so ist die Ueberschiebung dargestellt durch
\[
(F,\ \Phi)^k = \sum q_s L_s,
\]
wo $L_s$ von der Form $(a\alpha)^{\nu_1}(b\beta)^{\nu_2}(a\beta)^{\nu_3}(b\beta)^{\nu_4}$, $\nu_1+\nu_2+\nu_3+\nu_4=k$,
und $q_s$ constante Coefficienten sind, deren Summe gleich Eins ist.

\Art{41}{41}{41. Zweiter Fall}\textit{Zweiter Fall.} Ist nun der Grad des Productes $F$, und der
des Productes $\Phi$ grösser als der der Ueberschiebung, oder höchstens
eines der beiden Producte von gleichem Grade wie die Ueberschiebung,
so ist die $k^{\text{te}}$ Polare von $F$ (vergl. Nr.~\XR{22})
\[
F_{y^k} = \binom{m}{0}\binom{n}{k} a_x^m b_x^{n-k} b_y^k + \binom{m}{1}\binom{n}{k-1} a_x^{m-1} a_y b_x^{n-k+1} b_y^{k-1} + \cdots = \sum c_i G_i
\]
und ebenso
\[
\FolioM{43}\Phi_{y^k} = \binom{\mu}{0}\binom{\nu}{k} \alpha_x^\mu \beta_x^{\nu-k} \beta_y^k + \binom{\mu}{1}\binom{\nu}{k-1} \alpha_x^{\mu-1} \alpha_y \beta_x^{\nu-k+1} \beta_y + \cdots = \sum p_\varrho H_\varrho.
\]

Die Ueberschiebung erhält man, indem man das Product
\[
F_{y^k}\cdot \Phi_{y^k} = \sum c_i G_i \cdot \sum p_\varrho H_\varrho
\]
auf alle möglichen Arten nach den in $y$ linearen Factoren faltet. Sie
ist also dargestellt durch die Summe
\weq{I}{(F,\ \Phi)^k = \sum\sum c_i\cdot p_\varrho (G_i,\ H_\varrho)^k,}
wo nun das Glied $(G_i,\ H_\varrho)^k$ entsteht, indem man auf irgend zwei
Glieder der $k^{\text{ten}}$ Polaren $k$ mal den Faltungsprocess anwendet. Die Ueberschiebung der beiden Formen $F$ und $\Phi$ ist also zurückgeführt auf
eine Summe von Ueberschiebungen solcher Formen $G_i$ und $H_\varrho$, deren
Grad in $y$ genau mit dem Grade der Ueberschiebung übereinstimmt.
Jede solche Ueberschiebung ist nach Nr.~\XR{40} dargestellt durch
\[
(G_i,\ H_\varrho)^k = \sum q_s L_s.
\]

Trägt man also dieselben in (I) ein, so erhält man:
\[
\begin{aligned}
(F,\ \Phi)^k &= \sum\sum c_i p_\varrho \sum q_s L_s = \sum\sum\sum c_i p_\varrho q_s L_s\\
&= \sum \lambda_{i\varrho s}(a\alpha)^{\nu_1}(b\beta)^{\nu_2}(a\beta)^{\nu_3}(b\beta)^{\nu_4}\, a_x^{m-(\nu_1+\nu_3)}\, b_x^{n-(\nu_2+\nu_4)}\, \alpha_x^{\mu-(\nu_1+\nu_3)}\, \beta_x^{\nu-(\nu_2+\nu_4)}.
\end{aligned}
\]

Hierbei ist die Summe der Coefficienten $\lambda_{i\varrho s}$ gleich Eins. Denn
es ist
\[
\left.\begin{aligned}
\sum c_i &= 1\\
\sum p_\varrho &= 1
\end{aligned}\right\}\ \text{nach Nr.~\XR{23}}
\]
und ebenso
\[
\sum q_s = 1 \quad \text{nach Nr.~\XR{40},}
\]
folglich auch
\[
\sum c_i \cdot \sum p_\varrho \cdot \sum q_s = \sum \lambda_{i\varrho s} = 1.
\]

\Art{42}{42}{42. Benachbarte Glieder einer Ueberschiebung}\textit{Benachbarte Glieder einer Ueberschiebung.} Wie bei den Polaren so spricht man auch hier von benachbarten Gliedern. Doch ist
die Mannigfaltigkeit der Nachbarschaft nun eine grössere geworden.
So können zwei Glieder benachbart sein, wenn in dem einen an
Stelle von
\weq{1}{a_x (b\alpha)\ \text{sich befindet}\ b_x (a\alpha),}
oder an Stelle von
\weq{2}{\alpha_x (a\beta)\ \text{sich befindet}\ \beta_x (a\alpha),}
während alle übrigen Factoren übereinstimmen. Im ersten Falle hat
die Differenz der betreffenden Glieder den Factor
\[
\FolioM{44}a_x(b\alpha) - b_x(a\alpha) = a_x(ab),
\]
im zweiten Falle den Factor
\[
\alpha_x(a\beta) - \beta_x(a\alpha) = a_x(\alpha\beta),
\]
wie aus dem Identitätssatz Nr.~\XR{11} hervorgeht.
Die Differenz zweier in dieser Weise benachbarter Glieder hat
demnach immer einen der beiden Factoren
\[
(ab)\quad\text{oder}\quad(\alpha\beta).
\]

Die Nachbarschaft zweier Glieder kann aber auch lediglich durch
Klammerfactoren bedingt sein. Es kann die Stelle von
\weq{3}{(a\alpha)(b\beta)\ \text{das Product}\ (a\beta)(b\alpha)}
einnehmen; dann hat nach dem Identitätssatze die Differenz dieser
beiden Glieder
\[
\begin{aligned}
G_1 - G_2 &= \bar{G}\left\{(a\alpha)(b\beta) - (a\beta)(b\alpha)\right\}\\
&= \bar{G}(ab)(\alpha\beta)
\end{aligned}
\]
den Factor $(ab)(\alpha\beta)$.
\begin{quote}
\glqq Diese Differenzen haben also in allen drei Fällen mindestens
\gesperrt{einen} Klammerfactor, der durch Faltung zwischen Formen $F$
\gesperrt{allein}, oder $\Phi$ \gesperrt{allein} entsteht, und nicht durch gegenseitige
Faltung von $F$ mit $\Phi$.\grqq{}
\end{quote}

So ist z.\,B. in der schon mehrfach berechneten Ueberschiebung
\[
\begin{aligned}
U &= \left((ab)^2 a_x b_x,\ (cd)^2 c_x d_x\right)^2\\
&= \frac{(ab)^2(cd)^2}{2}\left\{(ac)(bd) + (ad)(bc)\right\}
\end{aligned}
\]
die Differenz der beiden Glieder dargestellt durch
\[
\begin{aligned}
G_1 - G_2 &= (ab)^2(cd)^2\left\{(ac)(bd) - (ad)(bc)\right\}\\
&= (ab)^3(cd)^3.
\end{aligned}
\]

Die rechte Seite verschwindet aus bekannten Gründen, wenn $a$,
$b$, $c$, $d$ Symbole der cubischen Form $f = a_x^3$ sind. Dann ist also
\[
G_1 = G_2,
\]
folglich
\[
U = \frac{1}{2}\cdot 2 G_1 = (ab)^2(cd)^2(ac)(bd),
\]
was wir schon auf anderem Wege gezeigt haben. (Vergl. Nr.~\XR{39}.)

Die eben besprochene Eigenschaft der Differenz benachbarter
Glieder kann man auch für die Differenz zweier beliebiger Glieder
$L_i$ und $L_p$ nachweisen. Denn es ist
\[
L_i - L_p = (L_i - L_{i+1}) + (L_{i+1} - L_{i+2}) + \cdots + (L_{p-1} - L_p).
\]

\Folio{45}Jede Differenz rechts besitzt den Factor $(ab)$ oder $(\alpha\beta)$, also ist
die Differenz links durch ein Aggregat von Gliedern darstellbar, welche
entweder den Factor $(ab)$ oder den Factor $(\alpha\beta)$ oder beide besitzen.

\Art{43}{43}{43. Anwendungen}\textit{Anwendungen.} Man kann von diesen Sätzen interessante Anwendungen
machen, die für uns in der Folge von Wichtigkeit sein werden. Denken wir uns
eine Covariante $A_i$ der Form $f_n=a_x^n$, so können wir uns genau dieselbe
Covariante $B_i$ der Form $\varphi=\alpha_x^m$ bilden, wenn $m\geqq n$, indem
wir an der Potenz $\varphi^\varrho$ die nämlichen Faltungen vornehmen, die wir
an $f^\varrho$ machten, um die Form $A_i$ zu erhalten. Nennen wir der
Einfachheit halber $A_i$ das Modell, $B_i$ das Bild. Ist insbesondere
\[
\varphi=(ab)^{2\mu}a_x^{n-\mu}b_x^{n-\mu}=(aa_1)^{2\mu}a_x^{n-\mu}a_{1x}^{n-\mu},
\]
also eine gerade Ueberschiebung der Form $f$ über sich selbst, so können wir
mit Hilfe der Eigenschaft benachbarter Glieder für Bilder $B_i$, welche aus
dieser Form nach den Modellen $A_i$ gestaltet werden, eine Reihe von Sätzen
ableiten.

In diesem Falle nämlich kann man aus der Potenz
\[
\varphi^\varrho=(aa_1)^{2\mu}a_x^{n-\mu}a_{1x}^{n-\mu}\cdot(bb_1)^{2\mu}b_x^{n-\mu}b_{1x}^{n-\mu}\cdots(rr_1)^{2\mu}r_x^{n-\mu}r_{1x}^{n-\mu}
\]
eine Menge Bilder $B_i$ nach dem Modelle $A_i$ herstellen, je nachdem man die
durch $A_i$ dictirten Faltungen der Potenz
\[
f^\varrho=a_x^n\cdot b_x^n\cdot c_x^n\cdots r_x^n
\]
in $\varphi^\varrho$ ausführt, d.\,h. je nachdem man in $\varphi^\varrho$ die
entsprechenden Faltungen an $a_x^{n-\mu}b_x^{n-\mu}$, oder an
$a_x^{n-\mu}b_{1x}^{n-\mu}$, oder an $a_{1x}^{n-\mu}b_x^{n-\mu}$, oder
endlich an $a_{1x}^{n-\mu}b_{1x}^{n-\mu}$ vornimmt.

Wir nennen dann wieder zwei Bilder $B_i$ und $B_i'$ \gesperrt{benachbarte} Bilder, wenn
sie dadurch aus einander hervorgehen, dass man in zwei symbolischen Factoren
derselben $a$ mit $a_1$ vertauscht. Ihre Differenz hat dann immer um einen
Factor $(aa_1)=(bb_1)=(cc_1)$ mehr als das einzelne Bild.

Ist z.\,B.
\[
\begin{aligned}
B_i&=(ab)(a_1b_1)G_i\\
B_i'&=(a_1b)(ab_1)G_i,
\end{aligned}
\]
dann ist:
\[
\begin{aligned}
B_i-B_i'&=G_i\{(ab)(a_1b_1)-(a_1b)(ab_1)\}\\
&=G_i(aa_1)(bb_1);
\end{aligned}
\]
oder ist:
\[
\begin{aligned}
B_i&=a_x(a_1b)G_i\\
B_i'&=a_{1x}(ab)G_i,
\end{aligned}
\]
so ist
\[
B_i-B_i'=G_i\{a_x(a_1b)-a_{1x}(ab)\}=G_i(aa_1)b_x.
\]

\Folio{46}Genau wie vorhin erkennt man daher, dass auch die Differenz zwei beliebiger
Bilder $B_i$ und $\bar B_i$ sich durch ein Aggregat von Gliedern
darstellen lässt, deren jedes einen Factor $(aa_1)$ mehr besitzt als das
einzelne Bild. Da nun ein Bild mindestens $(aa_1)^{2\mu}$ bereits zum Factor
hat, so erkennt man die Richtigkeit der Behauptung:
\begin{quote}
\glqq Die Differenz zweier Bilder $B_i$ ist gleich einem Aggregat von
Gliedern, welche den Klammerfactor $(ab)^{2\mu+1}$ oder wegen Nr.~\XR{12}
$(ab)^{2\mu+2}$ besitzen.\grqq{}
\end{quote}

Man kann auch sagen:
\begin{quote}
\glqq Die Differenz zweier Bilder ist null, bis auf Glieder mit dem Factor
$(ab)^{2\mu+2}$.\grqq{}
\end{quote}

Wir werden einen derartigen aus Klammerfactoren zusammengesetzten
charakteristischen Factor \gesperrt{Modul} nennen, und demnach diesen Satz in die
algebraische Form kleiden:
\weq{1}{\bar B_i-B_i\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2}.}

Hat man nun drei symbolische Producte $A$, so dass
\[
\begin{aligned}
A_1&=a_x(bc)\psi\\
A_2&=b_x(ca)\psi\\
A_3&=c_x(ab)\psi,
\end{aligned}
\]
dann verschwindet wegen des Identitätssatzes ihre Summe identisch. Das
Gleiche gilt für die \gesperrt{erste Gattung} der oben erwähnten vier Bilder,
\[
\begin{aligned}
B_1&=a_x(bc)\psi'\\
B_2&=b_x(ca)\psi'\\
B_3&=c_x(ab)\psi',
\end{aligned}
\]
die ja neben andern Klammerfactoren genau dieselben enthalten wie die
Modelle $A_i$.

Nimmt man demnach drei \gesperrt{beliebige} Bilder $\bar B_1\ \bar B_2\
\bar B_3$, so ist wegen Gleichung (1)
\[
\sum_1^3\bar B_i-\sum_1^3 B_i\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2},
\]
weil aber $\sum B_i=0$, so erhält man
\weq{2}{\sum_1^3\bar B_i\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2}.}
Dieses Resultat lässt uns aber einen sehr wichtigen Satz beweisen:

\begin{quote}
\glqq Ist $F(A_i)$ eine ganze Function von symbolischen Producten $A_i$ der
Art, dass weder ihre Glieder einzeln null sind, noch
\Folio{47}sich gegenseitig aufheben; so ist, \gesperrt{wenn diese Function} $F$ \gesperrt{gleichwohl
identisch verschwindet}, die entsprechende Function von Bildern, also von
symbolischen Producten $B_i$ der Form $\varphi=(f,f)^{2\mu}$
\[
F(\bar B_i)\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2}.\text{\grqq}
\]
\end{quote}
Denn man kann setzen (vergl.\ \S\,1 Nr.~\XR{12}, und \S\,10 Nr.~\XR{117})
\[
F(A_i)=0=\sum\{(bc)a_x+(ca)b_x+(ab)c_x\}\varphi
\]
und demnach für die genau entsprechenden Bilder (erster Gattung)
\[
F(B_i)=\sum\{(bc)a_x+(ca)b_x+(ab)c_x\}\varphi'=0.
\]
Sind alsdann $\bar B_i$ beliebige Bilder, so ist
\[
F(\bar B_i)-F(B_i)\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2};
\]
also weil der Subtrahend links verschwindet
\weq{3}{F(\bar B_i)\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2}.}
Wir werden später von diesem Satze eine hervorragende Anwendung machen.

\Art{44}{44}{44. Differenz der Ueberschiebung selbst mit einem ihrer Glieder}\textit{Differenz der Ueberschiebung selbst mit einem ihrer Glieder.}
Die Eigenschaft, die wir für die Differenz zweier beliebiger Glieder einer
Ueberschiebung nachgewiesen haben, besitzt auch die Differenz zwischen einem
Gliede und der ganzen Ueberschiebung. Denn da in der Ueberschiebung die
Summe aller Coefficienten Eins ist, so folgt durch Subtraction der beiden
Gleichungen
\[
\begin{aligned}
U&=\sum\lambda_{i\varrho s}L_s\\
L_q&=L_q\sum\lambda_{i\varrho s}
\end{aligned}
\]
die Gleichung
\[
L_q=U+\sum_{i,\varrho,s}\lambda_{i\varrho s}(L_q-L_s)
\]
oder, wenn wir links in den Differenzen die Factoren $(ab)$ resp.
$(\alpha\beta)$ absondern:
\weq{I}{L_q=U+(ab)^{\varepsilon_1}(\alpha\beta)^{\varepsilon_2}\sum\lambda_{i\varrho s}P_s,\quad (\varepsilon_1\ \mathrm{u.}\ \varepsilon_2=0\ \mathrm{oder}\ 1)\ \varepsilon_1\gtrless\varepsilon_2=0.}

Nun sind die symbolischen Producte $(ab)^{\varepsilon_1}(\alpha\beta)^{\varepsilon_2}P_s$
Glieder, welche irgend einen Klammerfactor, wie ihn die Ueberschiebung $U$
involviren würde, weniger besitzen, dafür aber mindestens einen mehr, welcher
dieser Ueberschiebung $U$ fremd ist, insofern er nur durch Faltung der Formen
von $F$ unter sich, oder der Formen $\Phi$ unter sich entstehen kann. Daraus
lernen wir zweierlei: Erstens, diese Glieder in den
\Folio{48}Summen rechts gehören Ueberschiebungen an, die einen um mindestens \gesperrt{Eine}
Einheit niedrigeren Grad $k-1$ haben als die Ueberschiebung $U$; zweitens,
diese Ueberschiebungen beziehen sich auf Formen niedrigeren Grades, welche,
sei es aus $F$ oder sei es aus $\Phi$, durch Faltung entstanden sind.

Wir gewinnen also zunächst den Satz:
\begin{quote}
\glqq Jedes Glied einer Ueberschiebung lässt sich darstellen durch die
Ueberschiebung selbst plus einer Summe von Gliedern, welche niedrigeren
Ueberschiebungen von Formen niedrigeren Grades angehören.\grqq{}
\end{quote}

Ersetzen wir nun vermöge dieses Satzes abermals die Glieder
\[
(ab)^{\varepsilon_1}(\alpha\beta)^{\varepsilon_2}P_i
\]
durch ihre Ueberschiebungen und fahren in diesem Processe so lange fort, bis
wir zu nullten Ueberschiebungen von Formen gelangen, die aus $F$ oder $\Phi$
durch vielfache Faltung entstanden sind, so werden wir endlich zu dem Satze
geführt:
\begin{quote}
\glqq \gesperrt{Jedes Glied einer Ueberschiebung lässt sich darstellen durch eine Summe von Ueberschiebungen},\grqq{}
\end{quote}
oder
\weq{II}{L=U+\sum c_i^{(1)}U_i^{(1)}+\sum c_i^{(2)}U_i^{(2)}+\cdots+\sum c_i^{(k)}U_i^{(k)}.}
Dabei sind die Grössen $c_i^{(\varrho)}$ Constante, die Grössen
$U_i^{(\varrho)}$ der Reihe nach Ueberschiebungen $(k-1)^{\mathrm{ten}}$,
$(k-2)^{\mathrm{ten}}$ bis nullten Grades von Formen, die aus $F$ oder
$\Phi$ durch einmalige, zweimalige resp. $k$ malige Faltung entstanden sind.

Diese beiden Sätze (I) und (II) entsprechen den analogen Sätzen (I) und (II)
Nr.~\XR{25} über Polaren.

\Art{45}{45}{45. Jedes symbolische Product lässt sich auf eine Summe einfacher Ueberschiebungen zweier Formen reduciren}\textit{Jedes symbolische Product lässt sich auf eine Summe einfacher
Ueberschiebungen zweier Formen reduciren.} Der letzte Satz kann noch
erweitert werden, indem wir ihn auf ein beliebiges symbolisches Product,
ohne Rücksicht darauf, ob ihm die Bedeutung einer wirklichen binären Form
zukommt oder nicht, ausdehnen. Das Princip, das uns die Darstellung eines
solchen symbolischen Productes durch eine Summe von einfachen
Ueberschiebungen ermöglicht, liegt in der wiederholten Einführung neuer
Symbole, die so lange fortgesetzt wird, bis in jedem Gliede der
entstehenden Summe nur mehr zwei Symbole übrig sind. (Vgl.\ auch Camille
Jordan, Liouville Journal, sér.\,3, Bd.\,2 und 5.) Ich will der
Deutlichkeit halber ein Beispiel voraussenden.

Es sei gegeben das symbolische Product:
\[
P=(ab)^2(ac)^2(bc)^2 a_x b_x c_x.
\]
\Folio{49}Halten wir in demselben die beiden Symbole $a$ und $b$ fest, ersetzen dagegen das Symbol $c$ durch eine Variable $y$, so wird aus $P$, abgesehen vom Factor $(xy)$, der Ausdruck:
\[
G_\varrho = (ab)^2\,a_y^2\,b_y^2\,a_x\,b_x.
\]
Derselbe stellt nichts anderes dar, als ein Glied der vierten Polare einer Form:
\[
\alpha_x^6 = (ab)^2\,a_x^3\,b_x^3.
\]
Dieses Glied lässt sich in die Polare $(\alpha_x^6)_{y^4}$ plus einer Summe von Polaren niedrigerer Formen entwickeln, die aus $\alpha_x^6$ durch Faltung entstehen. Das Resultat der Entwicklung können wir direct aus dem Beispiel Nr.~\XR{26} ableiten, indem wir in der Gleichung
\[
a_x^2\,b_x^2\,a_y\,b_y = F_{y^2} - \frac{2}{5}\,(xy)\,\Phi_y
\]
$x$ mit $y$ vertauschen und mit $(ab)^2$ multipliciren; dies liefert
\[
(ab)^2\,a_y^2\,b_y^2\,a_x\,b_x = (\alpha_x^6)_{y^4} + \frac{2}{5}\,(xy)\,(\beta_x^4)_{y^3},
\]
wobei mit $\beta_x^4$ die Form $(ab)^3\,a_x^2\,b_x^2$ bezeichnet ist. Ersetzen wir hierin $y_1$ wieder durch $c_2$ und $y_2$ durch $-c_1$ und multipliciren mit dem aus dem unterdrückten Factor $(xy)$ durch diese Substitution wieder hergestellten Factor $c_x$, so erhalten wir:
\[
P = (ab)^2\,(ac)^2\,(bc)^2\,a_x\,b_x\,c_x = (\alpha_x^6,\, c_x^5)^4 + \frac{2}{5}\,(\beta_x^4,\, c_x^5)^3.
\]
Das symbolische Product $P$ ist somit durch eine vierte und eine dritte Ueberschiebung dargestellt.

\Art{46}{46}{46. Allgemeine Darstellung}\textit{Allgemeine Darstellung.} Um also ein symbolisches Product (mit beliebig vielen Reihen von Symbolen)
\[
\begin{array}{c}
a,\ b,\ c \dots \text{etc.} \\
\alpha,\ \beta,\ \gamma \dots \text{etc.} \\
\mathfrak{a},\ \mathfrak{b},\ \mathfrak{c} \dots \text{etc.} \\
\cdot\ \ \cdot\ \ \cdot\ \ \cdot\ \ \cdot\ \ \cdot\ \ .
\end{array}
\]
durch eine Summe von Ueberschiebungen darzustellen, verfahren wir folgendermassen. Wir halten eine Reihe von Symbolen fest, etwa die Symbole $a, b, c \dots$ etc., ersetzen alle übrigen durch Variable $y, z, u, v \dots$ etc. und sondern einen Augenblick die dadurch aus Factoren erster Art entstehenden identischen Covarianten $(xy), (xz), (xu), (xv) \dots$ ab. Der so entstehende Ausdruck ist dann nichts anderes, als ein Polarenglied einer Form, die wir mit $f$ bezeichnen wollen. Dieses Glied lässt sich aber nach Nr.~\XR{24} und \XR{31} in eine Reihe von Polaren entwickeln, welche Formen angehören mögen, die wir mit
\[
\varphi = A_x^\mu, \quad \psi = B_x^\nu, \quad \chi = C_x^\varrho \dots \text{etc.}
\]
\Folio{50}bezeichnen. Ersetzt man nun in dieser Reihe die Formen $\varphi, \psi, \chi \dots$ etc. durch das ihnen zugeordnete Symbol $A, B, C$ etc., substituirt sodann für die Variabeln $y, z, u \dots$ wieder die ursprünglichen Symbole
\[
\begin{array}{c}
\alpha,\ \beta,\ \gamma,\ \dots \text{etc.} \\
\mathfrak{a},\ \mathfrak{b},\ \mathfrak{c},\ \dots \text{etc.}
\end{array}
\]
und multiplicirt nun mit den vorhin abgesonderten Factoren $(xy), (xz) \dots$ d.\,i. mit:
\[
\begin{array}{c}
\alpha_x,\ \beta_x,\ \gamma_x \dots \\
\mathfrak{a}_x,\ \mathfrak{b}_x,\ \mathfrak{c}_x \dots,
\end{array}
\]
so entsteht auf der linken Seite das ursprüngliche Product $P$. Rechts dagegen erhalten wir eine Summe von symbolischen Producten, deren \gesperrt{jedes} statt der ganzen Symbolreihe
\[
a,\ b,\ c,\ \dots
\]
nur je ein \gesperrt{einziges} enthält, sei es das Symbol $A$ der Form $\varphi$, oder das Symbol $B$ der Form $\psi, \dots$ etc. Ein solches Glied enthält also \gesperrt{weniger} Symbole wie vorher, und wir können nun in jedem derselben, genau auf dieselbe Weise wie in $P$ selbst, die Zahl der Symbole reduciren.

Auf diese Weise gelangen wir schliesslich zu einer Summe von Gliedern, deren jedes nur mehr zwei Symbole enthält. Solche symbolische Producte haben wir aber als einfache Ueberschiebungen definirt, und wir sind somit berechtigt den Satz aufzustellen:
\begin{quote}
\glqq\gesperrt{Jedes symbolische Product lässt sich durch eine Summe von einfachen Ueberschiebungen darstellen}.\grqq{}
\end{quote}

\SecMark{Die einfachsten Ueberschiebungen}\GSec{4}{Die einfachsten Ueberschiebungen.}

\Art{47}{47}{47. Die Functionaldeterminante}\textit{Die \Example{28}Functionaldeterminante.} Unter den Ueberschiebungen haben insbesondere zwei eine hervorragende Bedeutung. Es sind gerade die beiden einfachsten Ueberschiebungen zweier Formen, nämlich die erste und die zweite. Die erste ist bekannt unter dem Namen \glqq Functionaldeterminante\grqq{} oder auch \glqq Jacobi'sche Determinante\grqq{} (vergl. Bd. I \S~9). Sie ist, wenn
\[
f = a_x^m, \quad \varphi = b_x^n
\]
die beiden Formen sind, dargestellt durch
\[
(f, \varphi) = a_x^{m-1}\,b_x^{n-1}\,(ab),
\]
und unterscheidet sich von der im ersten Bande \S~9 definirten Function nur um den Factor $m \cdot n$. Man erkennt dies unmittelbar aus der unsymbolischen Schreibweise dieser Form (vgl. Nr.~\XR{35}, III)
\weq{I}{\FolioM{51}(f, \varphi) = \begin{vmatrix} f_1, & f_2 \\ \varphi_1, & \varphi_2 \end{vmatrix},}
wobei
\[
f_i = \frac{1}{m}\,\frac{\partial f}{\partial x_i}, \quad \varphi_i = \frac{1}{n}\cdot\frac{\partial \varphi}{\partial x_i}.
\]

Diese Determinante lässt sich übrigens, was für die folgenden Betrachtungen bequemer ist, auch als eine dreigliedrige darstellen. Das symbolische Product
\[
(ab)\,a_x\,b_x = (a_1b_2 - b_1a_2)(a_1x_1 + a_2x_2)(b_1x_1 + b_2x_2)
\]
hat nämlich, wie die Determinantentheorie lehrt (vergl. Bd. I Nr.~40, Anmerkung), als Determinante geschrieben die Matrix
\[
\begin{vmatrix} a_1^2, & a_1a_2, & a_2^2 \\ b_1^2, & b_1b_2, & b_2^2 \\ x_2^2, & -x_1x_2, & x_2^2 \end{vmatrix} = (ab)\,a_x\,b_x.
\]

Multiplicirt man hier die erste Zeile mit $a_x^{m-2}$, die zweite mit $b_x^{n-2}$ und berücksichtigt, dass
\[
\begin{array}{ll}
a_1^2\,a_x^{m-2} = f_{11}, & b_1^2\,b_x^{n-2} = \varphi_{11} \\
a_1a_2\,a_x^{m-2} = f_{12}, & b_1b_2\,b_x^{n-2} = \varphi_{12} \\
a_2^2\,a_x^{m-2} = f_{22}, & b_2^2\,b_x^{n-2} = \varphi_{22},
\end{array}
\]
so erhält man für die Functionaldeterminante die dreigliedrige Determinante:
\weq{II}{(f, \varphi) = (ab)\,a_x^{m-1}\,b_x^{n-1} = \begin{vmatrix} f_{11}, & f_{12}, & f_{22} \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22} \\ x_2^2, & -x_1x_2, & x_1^2 \end{vmatrix}.}

\Art{48}{48}{48. Die Functionaldeterminante als Form ungeraden Charakters}\textit{Die Functionaldeterminante als Form ungeraden Charakters.} Da die Functionaldeterminante nur einen einzigen Klammerfactor besitzt, so ist sie eine Form ungeraden Charakters (forme gauche). Wir können zeigen, dass ihr Quadrat sich als eine ganze Function von Formen geraden Charakters darstellen lassen muss, eine Eigenschaft, die sie mit allen schiefen Co- und Invarianten theilt. (Vergl. Nr.~\XR{8}.)

In der That, vertauschen wir in (II) Nr.~\XR{47} die erste und letzte Colonne und multipliciren die zweite Colonne mit $-2$, so erhalten wir
\[
+2\,(f, \varphi) = \begin{vmatrix} f_{22}, & -2f_{12}, & f_{11} \\ \varphi_{22}, & -2\varphi_{12}, & \varphi_{11} \\ x_2^2, & +2x_1x_2, & x_1^2 \end{vmatrix}.
\]

\Folio{52}Bilden wir nun das Product dieser Determinante mit der ursprünglichen, so kommt:
\[
\begin{aligned}
2\,(f, \varphi)\cdot(f, \varphi) &= \begin{vmatrix} f_{11}, & f_{12}, & f_{22} \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22} \\ x_1^2, & -x_1x_2, & x_2^2 \end{vmatrix} \cdot \begin{vmatrix} f_{22}, & -2f_{12}, & f_{11} \\ \varphi_{22}, & -2\varphi_{12}, & \varphi_{11} \\ x_2^2, & 2x_1x_2, & x_1^2 \end{vmatrix} \\
&= \begin{vmatrix} 2(f_{11}f_{22} - f_{12}^2), & f_{22}\varphi_{11} - 2f_{12}\varphi_{12} + f_{11}\varphi_{22}, & f \\ f_{22}\varphi_{11} - 2f_{12}\varphi_{12} + f_{11}\varphi_{22}, & 2(\varphi_{22}\varphi_{11} - \varphi_{12}^2), & \varphi \\ f, & \varphi, & 0 \end{vmatrix}.
\end{aligned}
\]
Hierin ist nach Nr.~\XR{45}, III:
\[
\begin{array}{l}
f_{11}\varphi_{22} - 2f_{12}\varphi_{12} + f_{22}\varphi_{11} = (f, \varphi)^2 \\
2(f_{11}f_{22} - f_{12}^2) = (f, f)^2 \\
2(\varphi_{11}\varphi_{22} - \varphi_{12}^2) = (\varphi, \varphi)^2.
\end{array}
\]
Demnach erhalten wir als Ausdruck für das Quadrat der Functionaldeterminante $J = (f, \varphi)$
\[
J^2 = \frac{1}{2} \begin{vmatrix} (f, f)^2, & (f, \varphi)^2, & f \\ (f, \varphi)^2, & (\varphi, \varphi)^2, & \varphi \\ f, & \varphi, & 0 \end{vmatrix}
\]
oder
\weq{I}{J^2 = -\frac{1}{2}\left\{(f, f)^2\cdot\varphi^2 - 2(f, \varphi)^2 f\cdot\varphi + (\varphi, \varphi)^2\cdot f^2\right\}.}

Die Formen $f$ und $\varphi$ sowohl, als ihre zweiten Ueberschiebungen, sind aber Formen geraden Charakters; denn $f$ und $\varphi$ haben keine und ihre zweiten Ueberschiebungen haben zwei Klammerfactoren, gehen also bei Transformation bis auf eine \gesperrt{gerade} Potenz des Moduls $\Delta$ in sich selbst über.

Genau in derselben Weise kann man auch das Product zweier \gesperrt{verschiedener} Functionaldeterminanten darstellen. Man erhält
\[
\begin{aligned}
2\,(f, \varphi)\cdot(\chi, \psi) &= \begin{vmatrix} f_{11}, & f_{12}, & f_{22} \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22} \\ x_1^2, & -x_1x_2, & x_2^2 \end{vmatrix} \cdot \begin{vmatrix} \chi_{22}, & -2\chi_{12}, & \chi_{11} \\ \psi_{22}, & -2\psi_{12}, & \psi_{11} \\ x_2^2, & +2x_1x_2, & x_1^2 \end{vmatrix} \\
&= \begin{vmatrix} (f, \chi)^2, & (\varphi, \chi)^2, & \chi \\ (f, \psi)^2, & (\varphi, \psi)^2, & \psi \\ f, & \varphi, & 0 \end{vmatrix}
\end{aligned}
\]
oder
\weq{II}{(f, \varphi)\cdot(\chi, \psi) = -\frac{1}{2}\left\{(f, \chi)^2\varphi\cdot\psi - (f, \psi)^2\varphi\cdot\chi - (\varphi, \chi)^2 f\cdot\psi + (\varphi, \psi)^2 f\cdot\chi\right\}.}

\NextFolio{53}\Art{49}{49}{49. Die Functionaldeterminante der zweiten Polaren dreier Formen}\textit{Die Functionaldeterminante der zweiten Polaren dreier Formen.} Bildet man von den drei Formen
\[
f = a_x^m, \quad \varphi = b_x^n, \quad \psi = c_x^p
\]
die zweiten Polaren
\[
\begin{aligned}
f_{y^2} &= f_{11}y_1{}^2 + 2f_{12}y_1y_2 + f_{22}y_2{}^2 \\
\varphi_{y^2} &= \varphi_{11}y_1{}^2 + 2\varphi_{12}y_1y_2 + \varphi_{22}y_2{}^2 \\
\psi_{y^2} &= \psi_{11}y_1{}^2 + 2\psi_{12}y_1y_2 + \psi_{22}y_2{}^2,
\end{aligned}
\]
so können wir im Sylvester'schen Sinne (vergl. Bd. I. Nr.~143) die Resultante der drei in $y$ quadratischen Formen als Functionaldeterminante betrachten und erhalten, abgesehen von einem Factor 2, als Ausdruck derselben die Determinante
\weq{I}{
\begin{aligned}
U &= \begin{vmatrix} f_{11}, & f_{12}, & f_{22} \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22} \\ \psi_{11}, & \psi_{12}, & \psi_{22} \end{vmatrix}
= a_x^{m-2}b_x^{n-2}c_x^{p-2} \begin{vmatrix} a_1{}^2, & a_1a_2, & a_2{}^2 \\ b_1{}^2, & b_1b_2, & b_2{}^2 \\ c_1{}^2, & c_1c_2, & c_2{}^2 \end{vmatrix} \\
&= (ab)(ac)(bc)\,a_x^{m-2}b_x^{n-2}c_x^{p-2}.
\end{aligned}
}

Dieselbe Determinante geht auch aus $J = (f, \varphi)$ Nr.~\XR{47} (II) hervor, wenn wir $x_1$ durch $-\psi_2$ und $x_2$ durch $\psi_1$ ersetzen.

Auch diese Covariante $U$ ist eine Form ungeraden Charakters und wir können sie ganz in derselben Weise wie die Functionaldeterminante $J$ durch gerade Formen darstellen. Multipliciren wir sie nämlich mit
\[
2\,U = \begin{vmatrix} f_{22}, & -2f_{12}, & f_{11} \\ \varphi_{22}, & -2\varphi_{12}, & \varphi_{11} \\ \psi_{22}, & -2\psi_{12}, & \psi_{11} \end{vmatrix},
\]
so erhalten wir:
\weq{II}{
2\,U^2 = \begin{vmatrix} (f,\,f)^2, & (f,\,\varphi)^2, & (f,\,\psi)^2 \\ (f,\,\varphi)^2, & (\varphi,\,\varphi)^2, & (\varphi,\,\psi)^2 \\ (f,\,\psi)^2, & (\varphi,\,\psi)^2, & (\psi,\,\psi)^2 \end{vmatrix}.
}

Die Determinante rechts ist eine Covariante, die, wie wir später sehen werden, unter die Gattung der Combinanten zu rechnen ist. Ihre Elemente sind die Coefficienten von $\lambda$ in der zweiten Ueberschiebung
\[
(F,\,F)^2
\]
der Form
\[
F = \lambda_1 f + \lambda_2 \varphi + \lambda_3 \psi,
\]
über sich selbst. Denn bilden wir die zweite Polare
\[
F_{y^2} = \lambda_1 f_{y^2} + \lambda_2 \varphi_{y^2} + \lambda_3 \psi_{y^2},
\]
\Folio{54}so erhält man daraus die Ueberschiebung, wenn man in dem Producte
\[
\{\lambda_1 f_{y^2} + \lambda_2 \varphi_{y^2} + \lambda_3 \psi_{y^2}\}\{\lambda_1 f_{y^2} + \lambda_2 \varphi_{y^2} + \lambda_3 \psi_{y^2}\}
\]
alle nach der Multiplication entstehenden Glieder nach $y$ zweimal faltet. Dies ist, da wir hier einfache Formen zweiten Grades in $y$ haben, immer nur auf eine einzige Art möglich, so dass wir erhalten:
\[
(F,\,F)^2 = \lambda_1{}^2(f,\,f)^2 + \lambda_2{}^2(\varphi,\,\varphi)^2 + \cdots + 2\lambda_1\lambda_2(f,\,\varphi)^2 + \cdots
\]

\Art{50}{50}{50. Relation zwischen drei und vier binären Formen}\textit{Relation zwischen drei und vier binären Formen.} Das in diesem Paragraph nun schon zum wiederholten Male benutzte Princip, durch Determinantenmultiplication Relationen zu erhalten, wollen wir noch benutzen, um Relationen zwischen beliebigen Formen herzustellen.

Wir erhalten eine Relation zwischen den drei beliebigen Formen $f, \varphi$ und $\psi$, wenn wir die beiden Determinanten vom Werthe null
\weq{I}{
D = \begin{vmatrix} f_{11}, & f_{12}, & f_{22}, & 0 \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22}, & 0 \\ \psi_{11}, & \psi_{12}, & \psi_{22}, & 0 \\ x_1{}^2, & -x_1x_2, & x_2{}^2, & 0 \end{vmatrix}
}
und
\weq{II}{
2\,D = \begin{vmatrix} f_{22}, & -2f_{12}, & f_{11}, & 0 \\ \varphi_{22}, & -2\varphi_{12}, & \varphi_{11}, & 0 \\ \psi_{22}, & -2\psi_{12}, & \psi_{11}, & 0 \\ x_2{}^2, & +2x_1x_2, & x_1{}^2, & 0 \end{vmatrix}
}
mit einander multipliciren. Das Resultat der Multiplication ist:
\weq{III}{
0 = \begin{vmatrix} (f,\,f)^2, & (f,\,\varphi)^2, & (f,\,\psi)^2, & f \\ (f,\,\varphi)^2, & (\varphi,\,\varphi)^2, & (\varphi,\,\psi)^2, & \varphi \\ (f,\,\psi)^2, & (\varphi,\,\psi)^2, & (\psi,\,\psi)^2, & \psi \\ f, & \varphi, & \psi, & 0 \end{vmatrix} = \Delta.
}

Nach den Elementen der letzten Zeile und Reihe ausgewerthet, liefert sie, wenn man die Unterdeterminanten zweiter \Example{61}Ordnung mit $A_{\GInd{4k}{4i}}$ bezeichnet (vergl. Bd. I. Nr.~64 und Beispiel 65)
\[
\begin{aligned}
\Delta &= -\sum a_{4i}\,a_{k4}\,A_{\GInd{4k}{4i}} \\
&= -\left\{A_{\GInd{41}{41}}f^2 + A_{\GInd{42}{42}}\varphi^2 + A_{\GInd{43}{43}}\psi^2 + 2A_{\GInd{41}{42}}f\cdot\varphi + 2A_{\GInd{41}{43}}f\cdot\psi + 2A_{\GInd{42}{43}}\varphi\cdot\psi\right\},
\end{aligned}
\]
oder in leicht verständlicher Abkürzung:
\[
\Delta = -(A_1f + A_2\varphi + A_3\psi)^2 = 0.
\]

\Folio{55}Vertauscht man in den beiden Determinanten (I) und (II) wieder $x_1$ mit $\chi_2$ und $x_2$ mit $-\chi_1$, so erhält man durch Multiplication derselben die Relation:
\[
\begin{vmatrix}
(f,\,f)^2, & (f,\,\varphi)^2, & (f,\,\psi)^2, & (f,\,\chi)^2 \\
(f,\,\varphi)^2, & (\varphi,\,\varphi)^2, & (\varphi,\,\psi)^2, & (\varphi,\,\chi)^2 \\
(f,\,\psi)^2, & (\psi,\,\varphi)^2, & (\psi,\,\psi)^2, & (\psi,\,\chi)^2 \\
(f,\,\chi)^2, & (\chi,\,\varphi)^2, & (\chi,\,\psi)^2, & (\chi,\,\chi)^2
\end{vmatrix} = 0,
\]
und diese Determinante giebt eine Relation zwischen Covarianten von vier beliebigen Formen. Wir werden später, insbesondere bei der Theorie der quadratischen Formen, von den bisher entwickelten Relationen vielfach Gebrauch machen.

\Art{51}{51}{51. Die Functionaldeterminante (f, φ) und die erste Polare (f·φ)y}\textit{Die Functionaldeterminante $(f, \varphi)$ und die erste Polare $(f\cdot\varphi)_y$.} Die Functionaldeterminante giebt auch noch in anderer Richtung zu Relationen Veranlassung, die besonders für die symbolische Rechnung von Nutzen sind. Hierher gehört ihre Beziehung zur Polare $(f\cdot\varphi)_y$. Diese Polare ist nämlich, wenn $f = a_x^m = b_x^m\cdots$ und $\varphi = \alpha_x^n = \beta_x^n\cdots$, dargestellt durch:
\weq{1}{
(f\cdot\varphi)_y = \frac{m}{m+n}\cdot a_x^{m-1}a_y\alpha_x^n + \frac{n}{m+n}a_x^m\alpha_x^{n-1}\alpha_y = c_0G_0 + c_1G_1 \text{ (vgl. Nr.~\XR{22}).}
}

Die Differenz der beiden Glieder ist:
\[
G_1 - G_2 = a_x^{m-1}\alpha_x^{n-1}(a_y\alpha_x - \alpha_ya_x) = a_x^{m-1}\alpha_x^{n-1}(a\alpha)(yx),
\]
oder
\weq{2}{
(yx)\cdot(f,\varphi) = a_x^{m-1}a_y\alpha_x^n - a_x^m\alpha_x^{n-1}\alpha_y.
}

Eliminiren wir aus beiden Gleichungen (1) und (2) einmal das erste, sodann das zweite Glied rechts, so erhalten wir:
\weq{I}{\left.\begin{aligned}
(f\cdot\varphi)_y - \frac{m}{m+n}(yx)\cdot(f,\varphi) &= a_x^m\alpha_x^{n-1}\alpha_y = f\cdot\varphi_y \\
(f\cdot\varphi)_y + \frac{n}{m+n}(yx)\cdot(f,\varphi) &= a_x^{m-1}a_y\alpha_x^n = f_y\cdot\varphi
\end{aligned}\right\}.}

Diese beiden Gleichungen, von denen die zweite auch durch Vertauschung von $f$ mit $\varphi$ aus der ersten erhalten werden kann, setzen die Polare $(f\cdot\varphi)_y$ mit der Functionaldeterminante $(f,\varphi)$ und den Polaren $f_y$ und $\varphi_y$ in Beziehung.

Dabei haben wir nicht vorausgesetzt, dass $f$ und $\varphi$, unsymbolisch genommen, wirkliche binäre Formen sind. Die Relationen (I) gelten also auch, wenn wir in ihnen $f$ durch $a_x^{m-1}$ und $\varphi$ durch $\alpha_x^{n-1}$ ersetzen und nachträglich mit $(a\alpha)$ multipliciren. Dann geht aber
\[
(f\cdot\varphi)_y \text{ über in } (a\alpha)\cdot(a_x^{m-1}\cdot\alpha_x^{n-1})_y = (f,\varphi)_y,
\]
\Folio{56}ferner:
\[
(f,\varphi) \text{ über in } (a\alpha)(a_x^{m-1},\,\alpha_x^{n-1}) = (a\alpha)^2a_x^{m-2}\alpha_x^{n-2} = (f,\varphi)^2.
\]
Demnach können wir aus den Relationen (I) die beiden neuen gewinnen:
\weq{II}{\left.\begin{aligned}
(f,\varphi)_y - \frac{m-1}{m+n-2}(yx)\cdot(f,\varphi)^2 &= (a\alpha)\,a_x^{m-1}\alpha_y\alpha_x^{n-2} \\
(f,\varphi)_y + \frac{n-1}{m+n-2}(yx)\cdot(f,\varphi)^2 &= (a\alpha)\,a_x^{m-2}a_y\alpha_x^{n-1}
\end{aligned}\right\}.}

In ihnen sind die Ausdrücke rechts die Glieder der Polare $(f,\varphi)_y$ und die Relationen (I) und (II) sind somit nichts anderes, als die in Nr.~\XR{25} gegebene Darstellung eines Gliedes durch seine Polare und die Polaren von niedrigeren Formen.

\Art{52}{52}{52. Die Functionaldeterminante von (f,φ) und f oder φ}\textit{Die Functionaldeterminante von $(f,\varphi)$ und $f$ oder $\varphi$.} Eine besondere Rolle spielen bei späteren Untersuchungen die Functionaldeterminanten von Functionaldeterminanten, also die erste Ueberschiebung von $(f,\varphi)$ über eine dritte Form $\psi$, welche wir symbolisch bezeichnen mit
\[
((f,\varphi),\psi) = U.
\]

Diese Formen haben nämlich die Eigenschaft, dass sie sich immer durch ein Aggregat niedrigerer Formen darstellen lassen. Nehmen wir zunächst an, $\psi$ sei eine der beiden Formen $f$ oder $\varphi$ selbst. Die erste Ueberschiebung $U = ((f,\varphi),f)$ entsteht nämlich, wenn wir in der Polare $(f,\varphi)_y$ die Variabeln $y_1$ durch $b_2$, und $y_2$ durch $-b_1$ ersetzen (vergl. Nr.~\XR{35}) und mit $b_x^{m-1}$ multipliciren. Aus der zweiten der Relationen (II) erhalten wir demnach:
\[
((f,\varphi),f) = (a\alpha)(ab)a_x^{m-2}b_x^{m-1}\alpha_x^{n-1} - \frac{n-1}{m+n-2}(f,\varphi)^2\cdot b_x\cdot b_x^{m-1}.
\]

Hierin ist das zweite Glied rechts bereits das Product von zwei einfacheren Formen $(f,\varphi)^2$ und $b_x^m = f$. Das erste Glied $G_1$ lässt sich mit Hilfe des Identitätssatzes in ein ähnliches Product verwandeln. Vertauscht man nämlich in ihm die gleichwerthigen Symbole $a$ und $b$, so wird aus dem Gliede
\[
G_1 = (a\alpha)(ab)a_x^{m-2}b_x^{m-1}\alpha_x^{n-1}
\]
wiederum
\[
G_1 = -(b\alpha)(ab)b_x^{m-2}a_x^{m-1}\alpha_x^{n-1}.
\]
Durch Addition erhält man:
\[
2G_1 = (ab)a_x^{m-2}b_x^{m-2}\alpha_x^{n-1}\{(a\alpha)b_x - (b\alpha)a_x\},
\]
oder, weil gemäss dem Identitätssatze die Differenz in der Klammer gleich $(ab)\alpha_x$ ist,
\[
G_1 = \frac{1}{2}(ab)^2a_x^{m-2}b_x^{m-2}\alpha_x^n = \frac{1}{2}(f,f)^2\cdot\varphi.
\]
\Folio{57}Die Functionaldeterminante $((f,\ \varphi),\ f)$ ist somit dargestellt durch:
\weq{I}{((f,\ \varphi),\ f) = \frac{1}{2}(f,f)^2\cdot\varphi - \frac{n-1}{m+n-2}\cdot(f,\ \varphi)^2\cdot f.}
Dabei ist natürlich vorausgesetzt, dass beide Formen $f$ und $\varphi$ von höherem als dem ersten Grade in $x$ sind.

Vertauschen wir in der Relation (I) $f$ mit $\varphi$, so erhalten wir auch die andere erste Ueberschiebung $((\varphi,\ f),\ \varphi) = -((f,\ \varphi),\ \varphi)$ dargestellt durch die Gleichung:
\weq{II}{((f,\ \varphi),\ \varphi) = -\frac{1}{2}(\varphi,\ \varphi)^2\cdot f + \frac{m-1}{m+n-2}(f,\ \varphi)^2\cdot\varphi.}

\Art{53}{53}{53. Die Functionaldeterminante von (f, φ) und ψ}\textit{Die Functionaldeterminante von $(f,\ \varphi)$ und $\psi$.} Ist nun $\psi = r_x^p$ eine von $f$ und $\varphi$ verschiedene Form (sie kann auch selbst wieder eine Functionaldeterminante sein), so können wir die erste Ueberschiebung
\[
U = ((f,\ \varphi),\ \psi)
\]
auf folgende Weise durch Formen niederern Grades ausdrücken. Wir ersetzen zunächst wieder in der zweiten der beiden Relationen (II) Nr.~\XR{51} $y$ durch $r$, d.\,h. $y_1$ durch $r_2$, $y_2$ durch $-r_1$ und erhalten nach Multiplication mit $r_x^{n-1}$
\weq{1}{((f,\ \varphi),\ \psi) = (a\alpha)(ar)a_x^{m-2}\alpha_x^{n-1}r_x^{p-1} - \frac{n-1}{m+n-2}(f,\ \varphi)^2\cdot\psi.}
Zur Umformung des ersten Gliedes benutzen wir den Productsatz
\[
(a\alpha)(ar)\alpha_x r_x = \frac{1}{2}\left\{(a\alpha)^2 r_x^2 + (ar)_x^2\alpha_x^2 - (\alpha r)^2 a_x^2\right\}.
\]
Substituiren wir diesen Werth von $(\alpha a)(ar)\alpha_x r_x$ in (1), so kommt:
\[
\begin{aligned}
((f,\ \varphi),\ \psi) &= \frac{1}{2}\left\{(a\alpha)^2 a_x^{m-2}\alpha_x^{n-2}\cdot\psi + (ar)^2 a_x^{m-2}r_x^{p-2}\cdot\varphi - (ar)^2\alpha_x^{m-2}r_x^{p-2}\cdot f\right\}\\
&\quad {}- \frac{n-1}{m+n-2}(f,\ \varphi)^2\cdot\psi\\
&= \frac{1}{2}(f,\ \varphi)^2\cdot\psi + \frac{1}{2}(f,\ \psi)^2\cdot\varphi - \frac{1}{2}(\varphi,\ \psi)^2\cdot f - \frac{n-1}{m+n-2}(f,\ \varphi)^2\cdot\psi,
\end{aligned}
\]
oder endlich:
\weq{III}{((f,\ \varphi),\ \psi) = \frac{m-n}{2(m+n-2)}(f,\ \varphi)^2\cdot\psi + \frac{1}{2}\left\{(f,\ \psi)^2\cdot\varphi - (\varphi,\ \psi)^2\cdot f\right\}.}
Wir sind somit berechtigt, den Satz aufzustellen:
\begin{quote}
\glqq Die Functionaldeterminante einer Form $\psi$ mit einer andern Functionaldeterminante ist, wenn alle Formen vom höheren als vom ersten Grade in $x$ sind, immer durch Producte niedrigerer Formen ausdrückbar.\grqq{}
\end{quote}

Aus der Relation (III) gehen selbstverständlich die beiden früheren Relationen (I) oder (II) hervor, wenn wir $\psi$ durch $f$ oder $\varphi$ ersetzen.

\NextFolio{58}\Art{54}{54}{54. Die zweite Ueberschiebung einer Form f über sich selbst}\textit{Die zweite Ueberschiebung einer Form $f$ über sich selbst.} Als zweites Beispiel einer einfachen Ueberschiebung wollen wir noch die Covariante $(ab)^2 a_x^{m-2}b_x^{m-2}$ betrachten. Diese Form wurde zuerst von Hesse als eine Covariante einer Form $f = a_x^m = b_x^m$ entdeckt (Crelle Journal Bd. 28) und führt nach ihm den Namen Hesse'sche Determinante oder Hesse'sche Form. Sie ist dargestellt symbolisch durch
\[
(f,\ f)^2 = (ab)^2 a_x^{m-2}b_x^{m-2} = H,
\]
unsymbolisch durch:
\[
H = \frac{2}{m^2(m-1)^2}
\begin{vmatrix}
\dfrac{\partial^2 f}{\partial x_1{}^2}, & \dfrac{\partial^2 f}{\partial x_1\,\partial x_2} \\[2ex]
\dfrac{\partial^2 f}{\partial x_1\,\partial x_2}, & \dfrac{\partial^2 f}{\partial x_2{}^2}
\end{vmatrix}.
\]
Man kann sie auch auffassen als Functionaldeterminante der beiden ersten Differentialquotienten $\dfrac{\partial f}{\partial x_1}$ und $\dfrac{\partial f}{\partial x_2}$. Wir haben diese Covariante bereits in mehreren Beispielen kennen gelernt. So ist die Discriminante der quadratischen Form $f = a_x^2 = b_x^2$ nichts anderes als die Hesse'sche Form
\[
H = (ab)^2 = 2(\bar a_0\bar a_2 - \bar a_1{}^2),
\]
ebenso war die in Nr.~\XR{37} berechnete Covariante zweiten Grades einer cubischen Form die \Example{39}Hesse'sche Covariante
\[
H = (ab)^2 a_x b_x = 2\left\{(\bar a_0\bar a_2 - \bar a_1{}^2)x_1{}^2 + (\bar a_0\bar a_3 - a_1\bar a_2)x_1 x_2 + \cdots\right\}.
\]

\Art{55}{55}{55. Lehrsatz von Hesse}\textit{Lehrsatz von Hesse.} Von dieser Covariante hatte Hesse den allgemeinen Satz aufgestellt und bewiesen:
\begin{quote}
\glqq Ist die Determinante
\[
H =
\begin{vmatrix}
\dfrac{\partial^2 f}{\partial x_1{}^2}, & \dfrac{\partial^2 f}{\partial x_1\,\partial x_2}, & \dfrac{\partial^2 f}{\partial x_1\,\partial x_3} & \cdots & \dfrac{\partial^2 f}{\partial x_1\,\partial x_n} \\[9pt]
\dfrac{\partial^2 f}{\partial x_1\,\partial x_2}, & \dfrac{\partial^2 f}{\partial x_2{}^2}, & \dfrac{\partial^2 f}{\partial x_2\,\partial x_3} & \hdotsfor{2} \\[9pt]
\hdotsfor{5} \\[9pt]
\dfrac{\partial^2 f}{\partial x_1\,\partial x_n}, & \dfrac{\partial^2 f}{\partial x_2\,\partial x_n}, & \hdotsfor{2} & \dfrac{\partial^2 f}{\partial x_n{}^2}
\end{vmatrix}
\]
der zweiten Differentialquotienten einer Function $f$ mit $n$ Variabeln identisch Null, so reducirt sich die Dimension der Form $f$ um einen Grad.\grqq{}
\end{quote}

Im Jahre 1876 zeigten nun Gordan und Nöther, dass der Satz in dieser Allgemeinheit unrichtig ist.

Durch das Verschwinden der Hesse'schen Form reduciren sich zwar binäre Formen auf reine Potenzen eines linearen Ausdruckes, Formen mit \gesperrt{drei} Variabeln, also \gesperrt{ternäre} auf binäre, quaternäre auf ternäre; dagegen giebt es bereits quinäre Formen, deren $H$ zwar
\Folio{59}identisch verschwindet, die sich aber keineswegs auf quaternäre reduciren lassen.

Wir geben hier den Beweis des von Hesse aufgestellten Satzes für binäre Formen, indem wir ihn folgendermassen formuliren.
\begin{quote}
\glqq Ist die Covariante $(ab)^2 a_x^{m-2}b_x^{m-2}$ der Form $f(x_1 x_2)$ identisch null, so ist $f(x_1 x_2)$ eine reine Potenz: $(\bar a_1 x_1 + \bar a_2 x_2)^n$.\grqq{}
\end{quote}

Zum Beweise bringen wir zunächst die Voraussetzung
\weq{1}{H = (ab)^2 a_x^{m-2}b_x^{m-2} = 0}
durch eine andere Relation zum Ausdruck. Wir multipliciren Gleichung (1) mit $\tfrac{(xy)^2}{2}$, und können dann schreiben:
\[
\begin{aligned}
\frac{(xy)^2}{2}(ab)^2 a_x^{m-2}b_x^{m-2} &= \frac{1}{2}(a_x b_y - b_x a_y)^2 a_x^{m-2}b_x^{m-2}\\
&= \frac{1}{2}(a_x{}^2 b_x{}^2 - 2a_x b_y b_x a_y + b_x{}^2 a_y{}^2)a_x^{m-2}b_x^{m-2},
\end{aligned}
\]
oder, weil $a_x^m\cdot b_y^2 b_x^{n-2} = b_x^m a_y^2 a_x^{m-2} = f\cdot f_{y^2}$,
\weq{2}{\frac{(xy)^2}{2}H = f\cdot f_{y^2} - f_y{}^2 = 0.}
Zu dieser Voraussetzung (2) tritt noch eine zweite, dass nämlich jede Form $f(x)$ mindestens einen linearen Factor $\alpha_x$ besitzt (vgl. Fundamentalsatz der Algebra Bd. I \S~12), oder, um ganz allgemein zu sein, dass $f$ von der Form ist:\GNoteText{Man darf annehmen $\varrho > 1$. Für $\varrho = 1$ wird der Beweis genau ebenso geführt.}
\weq{3}{f = \alpha_x^{\varrho}\cdot\psi_x^{\sigma} = \alpha_x^{\varrho}\cdot\psi\,,\GMark \quad(\sigma + \varrho = m).}
Hier ist $\alpha_x$ wirklicher vielfacher Factor von $f$, $\varrho$ sein Exponent und $\psi$ das Product aller anderen Factoren. Unter diesen beiden Voraussetzungen lautet dann die Behauptung:

\[
\varrho = m.
\]
Wir bilden nun die erste und zweite Polare von $f = \alpha_x^{\varrho}\cdot\psi$, und erhalten nach Nr.~\XR{22}:
\begin{gather*}
m\cdot f_y = \varrho\cdot\alpha_x^{\varrho-1}\alpha_y\cdot\psi + \sigma\cdot\alpha_x^{\varrho}\cdot\psi_x^{\sigma-1}\psi_y \tag{4}\\
m(m-1)f_{y^2} = \varrho(\varrho-1)\alpha_x^{\varrho-2}\alpha_y{}^2\cdot\psi + 2\varrho\cdot\sigma\alpha_x^{\varrho-1}\alpha_y\psi_x^{\sigma-1}\psi_y + \sigma(\sigma-1)\alpha_x^{\varrho}\cdot\psi_x^{\sigma-2}\psi_y. \tag{5}
\end{gather*}
Quadriren wir also den Ausdruck (4) der ersten Polare und subtra\Folio{60}hiren das $(m-1)$fache dieses Quadrates von dem $m$fachen Producte der Form $f$ in die Form (5), so erhalten wir:
\[
\begin{aligned}
m^2(m-1)\{f\cdot f_{y^2} - f_y{}^2\} &= \{m\varrho(\varrho-1) - (m-1)\varrho^2\}\alpha_x^{2\varrho-2}\alpha_y{}^2\cdot\psi^2\\
&\quad {}+ \{2m\varrho\sigma - 2\varrho\sigma(m-1)\}\alpha_x^{2\varrho-1}\alpha_y\cdot\psi_y\cdot\psi\\
&\quad {}+ \{m\sigma(\sigma-1)\psi\cdot\psi_{y^2} - (m-1)\sigma^2\psi_y{}^2\}\alpha_x^{2\varrho} = 0.
\end{aligned}
\]
Da nun in dieser Identität die späteren Glieder rechts den Factor $\alpha_x$ in einer höheren Potenz enthalten als das erste, so muss dessen Zahlencoefficient für sich verschwinden, d.\,h. es muss sein:
\[
m\varrho(\varrho-1) = (m-1)\varrho^2
\]
oder
\[
m = \varrho,
\]
was zu beweisen war.

\SecMark{Der Aronhold'sche Process}\GSec{5}{Der \Example{4}Aronhold'sche Process.}

\Art{56}{56}{56. Aufgabe}\textit{Aufgabe.} Viele Fragen der Algebra und Geometrie erheischen die Lösung folgender Aufgabe: Gegeben ist eine Form $f$ und eine ihrer Invarianten (Covarianten) $i$; gegeben ist ferner eine Form $\varphi$ von gleichem Grade in $x$ wie die Form $f$. Dann besitzt das lineare System $f + \lambda\varphi$ eine entsprechende simultane Invariante $J$, welche aus $i$ entsteht, wenn man darin die Coefficienten $\bar a_i$ von $f$ durch die Coefficienten $\bar a_i + \lambda\bar\alpha_i$ von $f + \lambda\varphi$ ersetzt\GNote{Ist $\varphi$ eine Form höheren als $n^{\text{ten}}$ Grades, so bildet man die geeignete Polare und kann sich dann die gleiche Frage für die Form $f + \lambda\varphi_{yk}$ vorlegen.}. Diese Invariante $J$ lässt sich nach Potenzen von $\lambda$ anordnen, und die Coefficienten der Potenzen von $\lambda$ werden alsdann selbst wieder simultane Invarianten von $f$ und $\varphi$ sein. Die Aufgabe nun, die wir uns stellen, ist: womöglich eine independente Darstellung der Coefficienten von $\lambda^k$ zu geben. Es wird sich zeigen, dass sich, so lange $f$ und $\varphi$ von einander unabhängig sind, immer ein Process angeben lässt, eng verwandt mit dem Polarenprocess, vermöge welchem jeder dieser Coefficienten unmittelbar aus der Invariante $i$ hergestellt werden kann; im anderen Falle erhält man für dieselben Recursionsformeln.

Um die Begriffe zu fixiren, nehmen wir an, es sei:
\[
\begin{aligned}
f &= a_x^n = b_x^n = \cdots \text{ etc.}\\
&= \bar a_0 x_1^n + \binom{n}{1}\bar a_1 x_1^{n-1}x_2 + \binom{n}{2}\bar a_2 x_1^{n-2}x_2{}^2 + \cdots,\\
\varphi &= \alpha_x^n = \beta_x^n = \cdots \text{ etc.}\\
&= \bar\alpha_0 x^n + \binom{n}{1}\bar\alpha_1 x_1^{n-1}x_2 + \binom{n}{2}\bar\alpha_2 x_1^{n-2}x_2 + \cdots,
\end{aligned}
\]
\Folio{61}und die Invariante $\nu$ Grades in den Coefficienten von $f$
\[
i = \psi (\bar a_0,\ \bar a_1,\ \bar a_2,\ \ldots \bar a_n).
\]
Dann ist:
\[
f + \lambda\varphi = (\bar a_0 + \lambda \bar\alpha_0)x_1^n + \binom{n}{1}(\bar a_1+\lambda\bar\alpha_1)x_1^{n-1}x_2 + \cdots
\]
und demnach
\[
J = \psi (\bar a_0+\lambda\bar\alpha_0,\ \bar a_1+\lambda\bar\alpha_1,\ \ldots \bar a_n+\lambda\bar\alpha_n).
\]

Denken wir uns diese Invariante $J$ nach steigenden Potenzen von
$\lambda$ geordnet, und die Coefficienten der ersten bis $\nu^{\text{ten}}$ Potenz der Reihe
nach mit $\delta i,\ \delta^2 i \ldots \delta^\nu i$, so stellt sich $J$ in der Form
dar
\weq{I}{J = \lambda^0 i + \lambda^1 \delta i + \lambda^2 \delta^2 i + \lambda^3 \delta^3 i + \cdots \lambda^\nu \delta^\nu i.}
Dass der Coefficient von $\lambda^0$ die Invariante $i$ ist, geht daraus hervor,
dass für $\lambda = 0$ die Form $f+\lambda\varphi$ in $f$, also $J$ in $i$ übergehen muss.

\Art{57}{57}{57. Definition des Aronhold'schen Processes}\textit{Definition des Aronhold'schen Processes.} \gesperrt{Erster Fall}: $\varphi$ \gesperrt{ist
von} $f$ \gesperrt{unabhängig}. Um die Werthe der Grössen $\delta^k i$ zu ermitteln,
bedienen wir uns einen Augenblick einer neuen Art der symbolischen
Darstellung für die Invariante $i$. Da nämlich $i$ als Invariante eine
homogene Function $\nu^{\text{ten}}$ Grades in den Coefficienten $a_k$ ist, so kann
man sie symbolisch darstellen durch
\[
i = (\bar a_0 p_0 + \bar a_1 p_1 + \bar a_2 p_2 + \cdots \bar a_n p_n)^\nu = p_a^\nu.
\]

Hiebei sind die Coefficienten $p_i$ nur als Symbole numerischer
Grössen zu denken, d.\,h. der Zahlencoefficient — Null nicht ausgeschlossen — irgend des Gliedes $\bar a_{i_0}^{\mu_0}\bar a_{i_1}^{\mu_1}\ldots\bar a_{i_\nu}^{\mu_\nu}$ der Invariante ist repräsentirt durch
\[
\frac{\nu!}{\mu_0!\,\mu_1!\ldots}p_{i_0}^{\mu_0}p_{i_1}^{\mu_1}\cdots p_{i_\nu}^{\mu_\nu},\ \text{wo}\ \mu_0+\mu_1+\cdots\mu_\nu = \nu.
\]
Im allgemeinen, wenn $i$ Covariante, können diese Grössen $p_i$ noch
Functionen von $x$ sein.

Da nun $J$ aus $i$ dadurch entstanden ist, dass an Stelle von $\bar a_i$ die
Grösse $\bar a_i + \lambda\bar\alpha_i$ trat, so ist das analoge Symbol für $J$
\[
J = (\bar a_0 p_0+\bar a_1 p_1+\cdots+\lambda\bar\alpha_0 p_0+\lambda\bar\alpha_1 p_1+\cdots)^\nu = (p_a+\lambda p_\alpha)^\nu.
\]
Diesen Ausdruck kann man aber nach dem binomischen Lehrsatz entwickeln, wodurch man erhält:
\weq{II}{J = p_a^\nu + \binom{\nu}{1}p_a^{\nu-1}p_\alpha\lambda + \binom{\nu}{2}p_a^{\nu-2}p_\alpha^2\lambda^2 + \cdots \lambda^\nu p_\alpha^\nu.}

Vergleicht man diese Entwicklung mit der Entwicklung (I) Nr.~\XR{56},
so erhält man allgemein:
\weq{I}{\delta_i^k = \binom{\nu}{k}p_a^{\nu-k}p_\alpha^k.}
\Folio{62}Der Ausdruck rechts ist aber bis auf einen numerischen Coefficienten
nichts anderes als die $k^{\text{te}}$ Polare von $p_a^\nu$
\[
p_a^{\nu-k}p_\alpha^k = (p_a^\nu)_{\alpha^k} = \frac{1}{\nu(\nu-1)\cdots(\nu-k+1)}\left(\frac{\partial i}{\partial \bar a_0}\bar a_0+\frac{\partial i}{\partial \bar a_1}\bar a_1+\cdots\frac{\partial i}{\partial \bar a_n}\bar a_n\right)^k.
\]
Daher ist
\[
\delta^k i = \binom{\nu}{k}\ \frac{1}{\nu(\nu-1)\cdots(\nu-k+1)}\sum\frac{\partial^k i}{\partial\bar a_{i_1}\cdots\partial\bar a_{i_k}}\ \bar\alpha_{i_1}\bar\alpha_{i_2}\ldots\bar\alpha_{i_k}
\]
oder
\weq{II}{\delta^k i = \frac{1}{k!}\sum\frac{\partial^k i}{\partial\bar a_{i_1}\partial\bar a_{i_2}\cdots\partial\bar a_{i_k}}\ \bar\alpha_{i_1}\bar\alpha_{i_2}\cdots\bar\alpha_{i_k}.}
Wir erhalten demnach die Lösung:
\begin{quote}
\glqq Die Grösse $\delta^k i$ ist bis auf einen numerischen Coefficienten
gleich der $k^{\text{ten}}$ Polare von $i$ nach den Coefficienten $\bar a_i$, wobei
die Incremente jedesmal durch $\bar\alpha_i$ ersetzt werden.\grqq{}
\end{quote}

Nach den Eigenschaften der Polaren entsteht also $\delta^2 i$ ebenso aus
$\delta i$ wie $\delta i$ aus $i$, oder allgemein: Man erhält $\delta^k i$, wenn man $\delta^{k-1}i$ nach
jedem Coefficienten differentiirt, die Incremente durch $\bar\alpha_i$ ersetzt und
alle so erhaltenen Ausdrücke summirt. Der Process, welcher durch
\[
\delta i = \frac{\partial i}{\partial \bar a_0}\bar\alpha_0 + \frac{\partial i}{\partial \bar a_1}\bar\alpha_1 + \cdots + \frac{\partial i}{\partial \bar a_n}\bar\alpha_n
\]
ausgedrückt ist, wird somit, immer vorausgesetzt, dass die Coefficienten $\bar\alpha_i$
unabhängig sind von den Coefficienten $\bar a_i$, ein Iterationsprocess. Wir
nennen ihn den \gesperrt{Aronhold}'schen Process und bezeichnen die Ausführung desselben an einer In- oder Covariante mit dem Worte \glqq deltairen\grqq{}. Die Formen $f$ und $\varphi$ sind hiebei als lineare Functionen der
Variabeln $a_i$, $b_i$ aufgefasst, während die Potenzen $x^m$, $x^{m-1}$, $\ldots x^0$
als Constante betrachtet werden. Beide Formen haben in diesem
Sinne die nämlichen Coefficienten, aber verschiedene Variable und $i$
ist dann Covariante $\nu^{\text{ten}}$ Grades der Form $f$.

\Art{58}{58}{58. Beispiel}\textit{Beispiel.} 1) Die quadratische Form
\[
f = \bar a_0 x_1^2 + 2\bar a_1 x_1 x_2 + \bar a_2 x_2^2
\]
besitzt die Invariante
\[
i = \bar a_0 \bar a_2 - \bar a_1^2 = (f,\,f)^2.
\]
Ist nun $\varphi$ eine zweite quadratische Form
\[
\varphi = \bar\alpha_0 x_1^2 + 2\bar\alpha_1 x_1 x_2 + \bar\alpha_2 x_2^2,
\]
so ist die der Form $i$ entsprechende Invariante von $f+\lambda\varphi$
\[
\begin{aligned}
J &= (\bar a_0+\lambda\bar\alpha_0)(\bar a_2+\lambda\bar\alpha_2)-(\bar a_1+\lambda\bar\alpha_1)^2\\
&= (\bar a_0\bar a_2-\bar a_1^2) + \lambda(\bar a_0\bar\alpha_2-2\bar a_1\bar\alpha_1+a_2\alpha_0) + \lambda^2(\bar\alpha_0\bar\alpha_2-\bar\alpha_1^2)
\end{aligned}
\]
\Folio{63}Das gleiche Resultat erhalten wir, wenn wir die erste und zweite
Polare von $i$ bilden und die Werte von
\[
\begin{aligned}
2p_a\,p_\alpha &= \delta i\\
p_\alpha^2 &= \delta^2 i.
\end{aligned}
\]
in die Entwicklung
\[
J = i + \lambda\,\delta i + \lambda^2\,\delta^2 i
\]
eintragen. Denn es ist:
\[
\begin{aligned}
p_a\,p_\alpha &= \frac{1}{2}\left(\frac{\partial i}{\partial \bar a_0}\bar\alpha_0+\frac{\partial i}{\partial \bar a_1}\bar\alpha_1+\frac{\partial i}{\partial \bar a_2}\bar\alpha_2\right) = \frac{1}{2}(\bar a_2\bar\alpha_0-2\bar a_1\bar\alpha_1+\bar\alpha_2\bar a_0)\\
&= \frac{1}{2}(f,\,\varphi)^2 \ \text{(vergl. Nr.~\XR{36}, (1))}
\end{aligned}
\]
und ebenso (vgl. Nr.~\XR{14}, \XR{8})
\[
p_\alpha^2 = \frac{1}{2}\left(\frac{\partial i}{\partial \bar a_0}\bar\alpha_0+\frac{\partial i}{\partial \bar a_1}\bar\alpha_1+\frac{\partial i}{\partial \bar a_2}\bar\alpha_2\right)^2 = (\bar\alpha_0\bar\alpha_2-\bar\alpha_1^2) = (\varphi,\,\varphi)^2.
\]
Also ist
\[
J = i + \lambda(f,\,\varphi)^2 + \lambda^2(\varphi,\,\varphi)^2.
\]

\Art{59}{59}{59. Beispiel}\textit{Beispiel} 2. Die biquadratische Form $f=a_x^4$ besitzt eine Invariante dritten Grades in den Coefficienten, welche entsteht, wenn
man die Hesse'sche Form $(f,\,f)^2=(ab)^2a_x^2b_x^2$ viermal über $f=c_x^4$
selbst schiebt, nämlich die Invariante
\[
j = (ab)^2(ac)^2(bc)^2 = ((f,\,f)^2,\,f)^4.
\]
Ersetzt man hier die symbolischen Coefficienten durch die unsymbolischen, so findet man (vgl. auch Nr.~\XR{155} d. Bd.), vom Factor 6 abgesehen,
\[
j = \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2\\ \bar a_1 & \bar a_2 & \bar a_3\\ \bar a_2 & \bar a_3 & \bar a_4 \end{vmatrix}
\]
oder
\[
\begin{aligned}
j &= \bar a_0\bar a_2\bar a_4 + 2\bar a_1\bar a_2\bar a_3 - a_2^3 - \bar a_0\bar a_3^2 - \bar a_1^2\bar a_4
\\
&= \{p_0\bar a_0+p_1\bar a_1+p_2\bar a_2+p_3\bar a_3+p_4\bar a_4\}^3 = p_a^3.
\end{aligned}
\]
Die entsprechende Invariante $J$ von $f+\lambda\varphi$, wobei $\varphi=\alpha_x^4$, wird
\[
J = j + \lambda\,\delta j + \lambda^2\,\delta^2 j + \lambda^3\,\delta^3 j
\]
und die Coefficienten $\delta j$, $\delta^2 j$, $\delta^3 j$ sind bezw. gleich den Polaren:
\[
3(p_a^3)_\alpha,\quad 3(p_a^3)_{\alpha^2},\quad (p_a^3)_{\alpha^3}.
\]

Bezeichnen wir der Kürze halber obige Determinante durch
ihr Diagonalglied $(\bar a_0\,\bar a_2\,\bar a_4)$, so werden entsprechend diese drei Polaren durch
\[
\FolioM{64}\begin{aligned}
(p_a^3)_\alpha &= \frac{1}{3}\sum\frac{\partial j}{\partial\bar a_k}\bar\alpha_k = \frac{1}{3}\left\{(\bar\alpha_0\bar a_2\bar a_4)+(\bar a_0\bar\alpha_2\bar a_4)+(\bar a_0\bar a_2\bar\alpha_4)\right\}\\
(p_a^3)_{\alpha^2} &= \frac{1}{3\cdot 2}\sum\frac{\partial j}{\partial\bar a_k\partial\bar a_\lambda}\bar\alpha_k\bar\alpha_\lambda = \frac{2}{6}\left\{(\bar\alpha_0\bar\alpha_2\bar a_4)+(\bar\alpha_0\bar a_2\bar\alpha_4)+(\bar a_0\bar\alpha_2\bar\alpha_4)\right\}\\
(p_a^3)_{\alpha^3} &= \frac{1}{3\cdot 2\cdot 1}\sum\frac{\partial j}{\partial\bar a_k\partial\bar a_\lambda\partial\bar a_\nu}\cdot\bar\alpha_k\bar\alpha_\lambda\bar\alpha_\nu = (\bar\alpha_0\bar\alpha_2\bar\alpha_4) = ((\varphi,\,\varphi)^2,\,\varphi)^4
\end{aligned}
\]
dargestellt sein. Demnach wird
\[
\begin{aligned}
J = ((f,\,f)^2,\,f)^4 &+ \lambda\left\{(\bar a_0\bar\alpha_2\bar a_4)+(\bar a_0\bar\alpha_2\bar a_4)+(\bar a_0\bar a_2\bar\alpha_4)\right\}\\
&+ \lambda^2\left\{(\bar\alpha_0\bar\alpha_2\bar a_4)+(\bar\alpha_0\bar a_2\bar\alpha_4)+(\bar a_0\bar\alpha_2\bar\alpha_4)\right\} + \lambda^3((\varphi,\,\varphi)^2,\,\varphi)^4.
\end{aligned}
\]
Hierin sind auch die beiden mittleren Coefficienten Invarianten, deren
symbolische Darstellung wir sofort kennen lernen werden.

\Art{60}{60}{60. Darstellung des Aronhold'schen Processes δ i in seiner Wirkung auf ein symbolisches Product}\textit{Darstellung des Aronhold'schen Processes $\delta i$ in seiner Wirkung
auf ein symbolisches Product.} Schon das letzte Beispiel führte uns zur
Frage: Wie äussert sich der Aronhold'sche Process an einem symbolischen Product? Die Antwort hierauf will ich zunächst an dem gleichen Beispiel erläutern. Die gegebene Invariante
\weq{1}{j = (ab)^2(bc)^2(ac)^2 = 6\left\{\bar a_0\bar a_2\bar a_4+2\bar a_1\bar a_2\bar a_3-\bar a_2^3-\bar a_0\bar a_3^2-\bar a_1^2\bar a_4)\right\}}
ist vom dritten Grade in den Coefficienten. Denken wir uns dementsprechend die biquadratische Form $f=r_x^4$ einen Moment auf drei Arten
\gesperrt{unsymbolisch} dargestellt:
\[
\left.
\begin{aligned}
f &= \bar a_0 x_1^4+4\bar a_1 x_1^3x_2+\cdots \bar a_4 x_2^4\\
f &= \bar b_0 x_1^4+4\bar b_1 x_1^3x_2+\cdots \bar b_4 x_2^4\\
f &= \bar c_0 x_1^4+4c_1 x_1^3x_2+\cdots \bar c_4 x_2^4
\end{aligned}
\right\}\ r_i = \bar a_i = \bar b_i = \bar c_i,
\]
so können wir aus dem symbolischen Product $j=(ab)^2(bc)^2(ac)^2$ noch
zu einer andern unsymbolischen Darstellung $\bar j$ von $j$ gelangen, als der
in (1) gegebenen, wenn wir die Symbolreihe
\[
\begin{aligned}
a_1^4,\ a_1^3a_2,\ a_1^2a_2^2\ldots &\ \text{durch}\ \bar a_0\bar a_1\bar a_2\ldots\\
\text{und ebenso:}\quad b_1^4,\ b_1^3b_2,\ b_1^2b_2^2\ldots &\ \text{durch}\ \bar b_0\bar b_1\bar b_2\ldots\\
c_1^4,\ c_1^3c_2,\ c_1^2c_2^2\ldots &\ \text{durch}\ \bar c_0\bar c_1\bar c_2\ldots
\end{aligned}
\]
ersetzen. Der so erhaltene Ausdruck $\bar j$ ist aber nun linear in den
Grössen $\bar a_i$, $\bar b_i$, $\bar c_i$ und geht für $\bar a_i=\bar b_i=\bar c_i=\bar r_i$ in den unter (1) gegebenen über. Der partielle Differentialquotient von $\bar j$ nach $\bar r_i$ ist in
Folge dessen durch
\weq{2}{\frac{\partial\bar j}{\partial\bar r_i} = \frac{\partial\bar j}{\partial\bar a_i} + \frac{\partial\bar j}{\partial\bar b_i} + \frac{\partial\bar j}{\partial\bar c_i}}
\Folio{65}dargestellt, und der Aronhold'sche Process erhält den analytischen Ausdruck
\weq{3}{\begin{aligned}
\partial \bar j &= \sum_0^4 \frac{\partial \bar j}{\partial \bar r_i}\,\bar\alpha_i\\
&= \sum_0^4 \frac{\partial \bar j}{\partial \bar a_i}\,\bar\alpha_i + \sum_0 \frac{\partial \bar j}{\partial \bar b_i}\,\bar\alpha_i + \sum \frac{\partial \bar j}{\partial \bar c_i}\,\bar\alpha_i.
\end{aligned}}
Durch die erste der drei Operationen rechts wird aber in den in $\bar\alpha_i$ linearen Ausdruck $\bar j$, an Stelle des Coefficienten $\bar a_i$ der Coefficient $\bar\alpha_i$ oder also in $j$ an Stelle des Symboles $a_1^{4-i}a_2^{\,i}$ das Symbol $\alpha_1^{4-i}\alpha_2^{\,i}$ eingeführt. Wenn man daher zum symbolischen Product zurückkehrt, so erhält man an Stelle von $(ab)^2(bc)^2(ac)^2$ einfach $(\alpha b)^2(bc)^2(\alpha c)^2$.
Ebenso liefert die zweite und dritte Operation rechts in (3)
\[
(a\alpha)^2(\alpha c)^2(ac)^2, \quad (ab)^2(b\alpha)^2(a\alpha)^2.
\]
Weil aber alle drei Resultate identisch gleich sind, so hat man:
\[
\delta j = 3(ab)^2(b\alpha)^2(a\alpha)^2 = \big((ab)^2a_x^2b_x^2,\ \alpha_x^4\big)^4 = 3\big((f,f)^2,\varphi)\big)^4.
\]

\Art{61}{61}{61. Darstellung des A. Processes an einem symbolischen Product}In derselben Weise findet man:
\[
\begin{aligned}
\delta^2 j &= 3(a\alpha)^2(\alpha\beta)^2(a\beta)^2 = \big((\varphi,\varphi)^2,f\big)^4\\
\delta^3 j &= (\alpha\beta)^2(\alpha\gamma)^2(\beta\gamma)^2 = \big((\varphi,\varphi)^2,\varphi\big)^4.
\end{aligned}
\]
Denn in Gleichung (3) sind die drei Glieder rechts linear in den Grössen $\bar\alpha_i, \bar b_i, \bar c_i$; resp. $\bar\alpha_i, \bar a_i, \bar c_i$; $\bar\alpha_i, \bar a_i, \bar b_i$. Setzen wir nun der Einfachheit halber
\[
\begin{aligned}
\sum \frac{\partial \bar j}{\partial \bar a_i}\,\bar\alpha_i &= k_a\\
\sum \frac{\partial \bar j}{\partial \bar b_i}\,\bar\alpha_i &= k_b\\
\sum \frac{\partial \bar j}{\partial \bar c_i}\,\bar\alpha_i &= k_c
\end{aligned}
\]
und unterwerfen die Grössen $k_a$, $k_b$, $k_c$ wiederum dem Aronhold'schen Process, so erhalten wir entsprechend der Gleichung (3)
\[
\begin{aligned}
\delta k_a &= \sum_0^4 \frac{\partial k_a}{\partial \bar b_\varkappa}\,\bar\beta_\varkappa + \sum_0^4 \frac{\partial k_a}{\partial \bar c_\varkappa}\,\bar\beta_\varkappa\\
\delta k_b &= \sum_0^4 \frac{\partial k_b}{\partial \bar a_\varkappa}\,\bar\beta_\varkappa + \sum \frac{\partial k_b}{\partial \bar c_\varkappa}\,\bar\beta_\varkappa\\
\delta k_c &= \sum_0^4 \frac{\partial k_c}{\partial \bar a_\varkappa}\,\bar\beta_\varkappa + \sum \frac{\partial k_c}{\partial \bar b_\varkappa}\,\bar\beta_\varkappa.
\end{aligned}
\]
\Folio{66}Ersetzen wir in diesen drei Gleichungen $k_a$ durch $\displaystyle\sum \frac{\partial \bar j}{\partial \bar a_i}\,\bar\alpha_i$ etc. und addiren, so kommt:
\[
\sum_{a,\ b,\ c} \delta k_r = 2\left\{ \sum \frac{\partial \bar j}{\partial \bar a_i\,\partial \bar b_\varkappa}\,\bar\alpha_i\bar\beta_\varkappa + \sum \frac{\partial \bar j}{\partial \bar a_i\,\partial \bar c_\varkappa}\,\bar\alpha_i\bar\beta_\varkappa + \sum \frac{\partial \bar j}{\partial \bar b_i\,\partial \bar c_\varkappa}\,\bar\alpha_i\bar\beta_\varkappa \right\}.
\]
Die drei Summen rechts sind linear in $\bar\alpha_i\bar\beta_\varkappa\bar c_\lambda$, resp. $\bar\alpha_i\bar\beta_\varkappa\bar b_\lambda$, $\bar\alpha_i\bar\beta_\varkappa\bar a_\lambda$ und führen demnach wie vorhin eindeutig zurück auf die symbolischen Producte $(\alpha\beta)^2(\alpha c)^2(\beta c)^2$, resp. $(\alpha\beta)^2(\alpha b)^2(\beta b)^2$, $(\alpha\beta)^2(\alpha a)^2(\beta b)^2$, welche alle drei die nämliche Bedeutung haben. Demnach ist
\[
\sum_{a,\ b,\ c} \partial k_r = 6(a\alpha)^2(a\beta)^2(\alpha\beta)^2.
\]
Es ist aber
\[
\sum_{a,\ b,\ c} \partial k_r = 2\sum \frac{\partial j}{\partial \bar r_i\,\partial \bar r_k}\,\bar\alpha_i\bar\alpha_k
\]
und also gemäss der Definition des Aronhold'schen Processes
\[
\delta^2 j = \frac{1}{2}\sum \partial k_r = 3(a\alpha)^2(a\beta)^2(\alpha\beta)^2 = \big((\alpha\beta)^2\alpha_x^2\beta_x^2,\ a_x^4\big)^4.
\]
Ebenso findet man:
\[
\delta^3 j = \frac{1}{3\cdot 2}\sum \frac{\partial \bar j}{\partial \bar a_i\,\partial \bar b_k\,\partial \bar c_\lambda}\,\bar\alpha_i\bar\beta_k\bar\gamma_\lambda = (\alpha\beta)^2(\alpha\gamma)^2(\beta\gamma)^2 = \big((\alpha\beta)^2\alpha_x^2\beta_x^2,\ \gamma_x^4\big).
\]
Die im letzten Beispiele zu berechnende Invariante hat also die Form
\[
J = \big((f,f)^2,f\big)^4 + 3\lambda\big((f,f)^2,\varphi\big)^4 + 3\lambda^2\big((\varphi,\varphi)^2,f\big)^4 + \big((\varphi,\varphi)^2,\varphi\big)^4.
\]
Genau in derselben Weise, wie wir hier an dem einzelnen Beispiele die Wirkung des Aronhold'schen Processes auf ein symbolisches Product studirt haben, so können wir im allgemeinen Falle vorgehen. Wir finden alsdann:
\[
\delta^\varrho i = \frac{1}{\varrho!}\sum \frac{\partial i}{\partial \bar a_1\,\partial \bar b_2\,\partial \bar c_3\cdots \partial \bar m_\varrho}\cdot \bar\alpha_1\bar\beta_2\bar\gamma_3\cdots \bar\mu_\varrho,
\]
wobei sich die Summe über alle \gesperrt{Variationen} von $n$ Elementen zur $\varrho^{\text{ten}}$ Klasse ohne Wiederholung erstreckt. In Worten ausgedrückt lautet diese Formel:
\begin{quote}
\glqq Ein symbolisches Product wird $\varrho$ mal deltairt, wenn man je $\varrho$ Symbole $a$, $b$, $c\dots$ durch $\varrho$ Symbole $\alpha$, $\beta$, $\gamma\dots$ so oftmal ersetzt, als sich $n$ Elemente zur $\varrho^{\text{ten}}$ Klasse \gesperrt{combiniren} lassen und alsdann die Summe aller so erhaltenen Producte bildet.\grqq{}
\end{quote}

\Art{62}{62}{62. Zweiter Fall: Die beiden Formen f und φ sind nicht von einander unabhängig}\textit{Zweiter Fall: Die beiden Formen $f$ und $\varphi$ sind nicht von einander unabhängig.} Wir haben bisher angenommen, dass $f$ und $\varphi$ in keinerlei Weise durch ihre Coefficienten mit einander in Beziehung
\Folio{67}stehen. Sobald nun zwischen den beiden Formen $f$ und $\varphi$ ein Abhängigkeitsverhältniss etwa der Art existirt, dass die Coefficienten von $\varphi$ Functionen der Coefficienten von $f$ sind, so ist der Aronhold'sche Process kein Iterationsprocess mehr, d.\,h. $\delta^2 i$ wird nicht in derselben Weise aus $\delta i$ erhalten, wie $\delta i$ aus $i$. Denn wenden wir in diesem Falle auf $\delta i$ den Aronhold'schen Process an, so erhalten wir:
\[
\begin{aligned}
\delta\{\delta i\} &= \delta\left\{ \frac{\partial i}{\partial \bar a_0}\bar\alpha_0 + \frac{\partial i}{\partial \bar a_1}\bar\alpha_1 + \frac{\partial i}{\partial \bar a_2}\bar\alpha_2 + \cdots + \frac{\partial i}{\partial \bar a_n}\bar\alpha_n \right\}\\
&= \frac{\partial^2 i}{\partial \bar a_0^{\,2}}\bar\alpha_0^{\,2} + \frac{\partial^2 i}{\partial \bar a_1^{\,2}}\bar\alpha_1^{\,2} + \cdots + 2\frac{\partial^2 i}{\partial \bar a_0\,\partial \bar a_1}\bar\alpha_0\bar\alpha_1 + 2\frac{\partial^2 i}{\partial \bar a_0\,\partial \bar a_2}\bar\alpha_1\bar\alpha_2 + \cdots
\\
&\quad \cdots + \frac{\partial i}{\partial \bar a_0} \left\{ \frac{\partial \bar\alpha_0}{\partial \bar a_0}\bar\alpha_0 + \frac{\partial \bar\alpha_0}{\partial \bar a_1}\bar\alpha_1 + \cdots + \frac{\partial \bar\alpha_0}{\partial \bar a_n}\bar\alpha_n \right\} + \cdots\\
&\quad \cdots + \frac{\partial i}{\partial \bar a_n} \left\{ \frac{\partial \bar\alpha_n}{\partial \bar a_0}\bar\alpha_0 + \frac{\partial \bar\alpha_n}{\partial \bar a_1}\bar\alpha_1 + \cdots + \frac{\partial \bar\alpha_n}{\partial \bar a_n}\bar\alpha_n \right\},
\end{aligned}
\]
oder
\[
\delta\{\delta i\} = \sum_{\substack{k=0\\ \sigma=0}}^{\substack{\sigma=n\\ k=n}} \frac{\partial^2 i}{\partial \bar a_k\,\partial \bar a_\sigma}\cdot \bar\alpha_k\bar\alpha_\sigma + \sum_0^n \frac{\partial i}{\partial \bar a_k}\sum_0^n \frac{\partial \bar\alpha_i}{\partial \bar a_k}\bar\alpha_k.
\]

Nun ist aber nach Gleichung (II) Nr.~\XR{57} das erste Glied rechts identisch mit $2!\,\delta^2 i$, und anderntheils ist nach der Definition des Aronhold'schen Processes:
\[
\sum_0^n \frac{\partial \bar\alpha_i}{\partial \bar a_k}\bar\alpha_k = \delta\alpha_i.
\]
Demnach erhält man:
\[
2!\,\delta^2 i = \delta(\delta i) - \sum_0^n \frac{\partial i}{\partial \bar a_k}\,\delta\bar\alpha_k.
\]

In derselben Weise findet man weiter:
\[
\begin{aligned}
3!\,\delta^3 i &= \delta(2!\,\delta^2 i) - 2\sum_0^n \frac{\partial i}{\partial \bar a_k\,\partial \bar a_i}\bar\alpha_k\,\delta\alpha_i\\
4!\,\delta^4 i &= \delta(3!\,\delta^3 i) - 3\sum_0^u \frac{\partial i}{\partial \bar a_k\,\partial \bar a_i\,\partial \bar a_\varrho}\bar\alpha_k\bar\alpha_i\,\delta\bar\alpha_\varrho\\
&\ \ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
k!\,\delta^k i &= \delta\big((k-1)!\,\delta^{k-1}i\big) - (k-1)\sum_0^n \frac{\partial i}{\partial \bar a_{i_1}\,\partial \bar a_{i_2}\cdots \partial \bar a_{i_{k-1}}}\bar\alpha_{i_1}\bar\alpha_{i_2}\cdots \delta\bar\alpha_{i_{k-1}}.
\end{aligned}
\]

Dies ist die Recursionsformel für die Coefficienten $\delta^k i$ in der Entwicklung
\[
J = i + \lambda\delta i + \lambda^2\delta^2 i + \cdots \lambda^\nu \delta^\nu i,
\]
\Folio{68}sobald die beiden Formen $f$ und $\varphi$ zu einander in covariantem Verhältnisse stehen. Ich werde im nächsten Paragraphen Nr.~\XR{72} noch in ausführlicher Weise auf diese Recursionsformel zurückkommen. Hier will ich nur noch ein Beispiel zur Erläuterung anfügen, um auch für diesen Fall die Wirkung des Aronhold'schen Processes an einem symbolischen Product zu zeigen.

\Art{63}{63}{63. Beispiel}\textit{Beispiel.} Wir hatten in Nr.~\XR{37} jene drei Covarianten einer cubischen Form $f=a_x^3$ kennen gelernt, durch welche sich in Verbindung mit $f$ alle übrigen rational und ganz darstellen lassen. Sie waren (vergl. auch Nr.~\XR{9} und \XR{39}):
\[
\begin{aligned}
f &= a_x^3\\
\Delta &= (f,f)^2 = (ab)^2a_xb_x\\
Q &= \big(f,(f,f)^2\big) = (c\Delta)c_x^2\Delta_x = (ab)^2(cb)c_x^2a_x\\
R &= (\Delta,\Delta)^2 = (ab)^2(cd)^2(ac)(bd).
\end{aligned}
\]

Die Covariante $Q$ ist wie $f$ vom dritten Grade in den Variabeln, und man kann sich demnach wieder die Aufgabe stellen, irgend eine dieser drei Covarianten für die Form
\[
F = f + \lambda Q
\]
zu berechnen, etwa gerade die Form $Q_{f+\lambda Q}$ selbst. Sie wird dann dargestellt sein durch
\weq{I}{Q_{f+\lambda Q} = Q + \lambda\delta Q + \lambda^2\delta^2 Q + \lambda^3\delta^3 Q.}

Die Coefficienten $\delta Q$, $\delta^2 Q$, $\delta^3 Q$ lassen sich durch die eben aufgestellten Recursionsformeln berechnen. Zu dem Zwecke ist es nöthig, zunächst die Werthe von
\[
\delta f,\ \delta\Delta,\ \delta Q,\ \delta R
\]
zu ermitteln. Man erhält nach Nr.~\XR{60} und \XR{61}
\begin{gather*}
\delta f = \sum \frac{\partial f}{\partial \bar a_i}\bar Q_i = Q \tag{1}\\
\delta\Delta = \delta\{(ab)^2a_xb_x\} = 2(aQ)^2a_xQ_x = (f,Q)^2 = \Psi \tag{2}\\
\begin{aligned}
\delta Q &= \delta\{(c\Delta)c_x^2\Delta_x\} = (c\Psi)c_x^2\Psi_x + (Q\Delta)Q_x^2\Delta_x = \big(f,(f,Q)^2\big) + (Q,\Delta)\\
&= \big(f,(f,Q)^2\big) + (f,\Delta),\Delta),
\end{aligned} \tag{3}
\end{gather*}
oder weil die Functionaldeterminante
\[
\big((f,\Delta),\Delta\big) = -\frac{1}{2}(\Delta,\Delta)^2\cdot f + \frac{2}{3}(f,\Delta)^2\cdot\Delta,
\]
[vergl. Nr.~\XR{52} (II)], so wird endlich wegen $(\Delta,\Delta)^2=R$,
\[
\delta Q = \big(f,(f,Q)^2\big) - \frac{1}{2}R\cdot f + \frac{2}{3}\cdot(f,\Delta)^2\cdot\Delta.
\]

Ferner ist:
\weq{4}{\delta R = \delta(\Delta,\Delta)^2 = 2(\Delta,\Psi)^2 = 2\big(\Delta,(f,Q)^2\big).}

\Folio{69}Nun ist aber, wie wir in der Theorie der cubischen Formen sehen werden [vergl. Nr.~\XR{145} (I) und Nr.~\XR{146} (II)], oder wie man sich auch unschwer direct unsymbolisch berechnet:
\weq{5}{
(f,\, Q)^2 = 0 \quad \text{und} \quad (f,\, \Delta)^2 = 0.
}
Daher liefert der Aronhold'sche Process:
\weq{II}{
\left.\begin{aligned}
\delta f &= Q\\
\delta \Delta &= 0\\
\delta Q &= -\frac{1}{2}\,R\cdot f\\
\delta R &= 0
\end{aligned}\right\} .
}

\Art{64}{64}{64. Beispiel}Die Coefficienten $\delta^2 Q$ und $\delta^3 Q$ in (I) erhält man nun durch die folgenden Betrachtungen. Es ist nach Nr.~\XR{62}:
\[
2!\,\delta^2 Q = \delta(\delta Q) - \sum \frac{\partial Q}{\partial \bar a_k}\,\delta \bar Q_k.
\]

Da aber $\delta Q = -\tfrac{1}{2}\,R\,.\,f$, und demnach $\delta \bar Q_k = -\tfrac{1}{2}\,R \cdot \bar a_k$ sein muss, so geht die letzte Gleichung über in:
\[
2!\,\delta^2 Q = -\frac{1}{2}\,R \cdot \delta f - \frac{1}{2}\,f \cdot \delta R + \frac{R}{2} \sum \frac{\partial Q}{\partial \bar a_k}\, \bar a_k.
\]

Nach den Gleichungen (II) ist $\delta f = Q$, $\delta R = 0$, und nach dem Euler'schen Satze ist, weil $Q$ vom dritten Grade in den Coefficienten $\bar a_k$:
\[
\sum \frac{\partial Q}{\partial \bar a_k}\, \bar a_k = 3\,Q .
\]
Daher wird:
\weq{III}{
\delta^2 Q = -\frac{1}{4}\,R \cdot Q + \frac{3}{4}\,R \cdot Q = \frac{1}{2}\,R \cdot Q .
}

Tragen wir endlich diese Werthe von $2!\,\delta^2 Q$ und $\delta \bar Q_k$ in die Gleichung
\[
3!\,\delta^3 Q = \delta(2!\,\delta^2 Q) - 2 \sum \frac{\partial Q}{\partial \bar a_k \partial \bar a_i}\, \bar Q_k\, \delta \bar Q_k
\]
ein, so kommt:
\[
\begin{aligned}
3!\,\delta^3 Q &= \delta(R \cdot Q) + R \sum \frac{\partial Q}{\partial \bar a_k \partial \bar a_i}\, \bar Q_k \cdot \bar a_i\\[4pt]
&= -\frac{R^2}{2}\cdot f + R \sum \frac{\partial\!\left(\dfrac{\partial Q}{\partial \bar a_k}\right)}{\partial \bar a_i}\, \bar a_i \cdot \bar Q_k.
\end{aligned}
\]

Weil aber $\dfrac{\partial Q}{\partial \bar a_k}$ vom zweiten Grade in den Coefficienten und daher nach dem Euler'schen Satze:
\[
\FolioM{70}\sum \frac{\partial\!\left(\dfrac{\partial Q}{\partial \bar a_k}\right)}{\partial \bar a_i}\, a_i \cdot \bar Q_k = 2 \sum \frac{\partial Q}{\partial \bar a_k}\, \bar Q_k = 2\,\delta Q = -R f,
\]
so wird
\[
\delta^3 Q = -\frac{1}{4}\,R^2 f.
\]

Die cubische Covariante der Form $f + \lambda Q$ hat demnach die Form:
\weq{IV}{
Q_{f+\lambda Q} = Q - \frac{R}{2}\,f \lambda + \frac{R}{2}\,Q \lambda^2 - \frac{R^2}{4}\,f \lambda^3 ,
}
oder
\weq{V}{
Q_{f+\lambda Q} = \left(1 + \frac{R}{2}\cdot \lambda^2\right)\left(Q - \frac{R}{2}\,f \cdot \lambda\right) .
}

\SecMark{Die Combinanten}\GSec{6}{Die \Example{12}Combinanten.}

\Art{65}{65}{65. Definition der Combinante}\textit{Definition der Combinante.} Der zuletzt betrachtete Aronhold'sche Process ist auch noch dadurch von Bedeutung geworden, dass durch ihn eine Reihe simultaner Covarianten $i$ eines Systems von Formen $f, \varphi, \psi \ldots$ \gesperrt{gleichen} Grades in $x$ gekennzeichnet werden kann, welche bei vielen Untersuchungen, insbesondere der Geometrie, eine hervorragende Rolle spielen. Es sind das die unter dem Namen \gesperrt{Combinanten} bekannten Formen, welche wir folgender Weise definiren können:
\begin{quote}
\glqq{}Sind $f, \varphi, \psi \ldots$ irgend welche Formen $n^{\text{ten}}$ Grades, so ist eine simultane Covariante $i$ derselben Combinante, sobald sie bei Anwendung des Aronhold'schen Processes identisch verschwindet.\grqq{}
\end{quote}

Die Combinanten genügen also, wenn wir der Einfachheit halber nur ein System von zwei Formen $f = a_x^n$ und $\varphi = \alpha_x^n$ voraussetzen, der Differentialgleichung
\weq{I}{
\delta i = \frac{\partial i}{\partial \bar a_0}\, \bar \alpha_0 + \frac{\partial i}{\partial \bar a_1}\, \bar \alpha_1 + \cdots + \frac{\partial i}{\partial \bar a_n}\, \bar \alpha_n = 0 .
}

\Art{66}{66}{66. Eigenschaft der Combinante, wenn das gegebene System f, φ, ψ … aus unabhängigen Formen besteht}\textit{Eigenschaft der Combinante, wenn das gegebene System $f, \varphi, \psi \ldots$ aus unabhängigen Formen besteht.} Sind nun die gegebenen Formen $f$ und $\varphi$ von einander völlig unabhängig, so ergiebt sich aus dieser Definition sofort eine wichtige Eigenschaft für die Combinanten. Sie kann in dem Satze ausgesprochen werden:
\begin{quote}
\glqq{}Die Combinante $i$ von $f$ und $\varphi$ ändert sich nicht, wenn man $f$ durch $f + \lambda \varphi$ ersetzt, d.\,h., wenn $J$ die entsprechende Form von $f + \lambda \varphi$ und $f$ ist, so besteht die Gleichung:
\[
i = J.\text{\grqq}
\]
\end{quote}

\Folio{71}Denn in diesem Falle ist $J$ eine Function der Grössen $\bar a, \bar \alpha, \lambda$ und zwar in der Verbindung $\bar a_k + \lambda \bar \alpha_k$. Wendet man also auf $J$ den Aronhold'schen Process an, indem man $J$ nach $\bar a_k + \lambda \bar \alpha_k$ differentiirt und die Incremente durch $\bar \alpha_k$ ersetzt, so muss nach Definition $J$ der Differentialgleichung genügen:
\[
\frac{\partial J}{\partial(\bar a_0 + \lambda \bar \alpha_0)}\, \bar \alpha_0 + \frac{\partial J}{\partial(\bar a_1 + \lambda \bar \alpha_1)}\, \bar \alpha_1 + \cdots = \delta J = 0 .
\]

Die linke Seite dieser Gleichung ist aber nichts anderes als der Differentialquotient von $J$ nach $\lambda$; demnach ist $\dfrac{\partial J}{\partial \lambda} = 0$, d.\,h. $J$ von $\lambda$ unabhängig. Entwickelt man daher wie im vorigen Paragraphen $J$ nach Potenzen von $\lambda$
\weq{II}{
J = i + \lambda\,\delta i + \lambda^2\,\delta^2 i + \cdots + \lambda^\nu\,\delta^\nu i,
}
so müssen die Coefficienten der Potenzen von $\lambda$ einzeln verschwinden, was man auch bei der Unabhängigkeit von $f$ und $\varphi$ direct aus $\delta i = 0$ hätte folgern können. Gleichung (II) reducirt sich also auf $J = i$, wie behauptet war.

\Art{67}{67}{67. Beispiele}\textit{Beispiele.} Solche Combinanten sind alle \gesperrt{ungeraden} Ueberschiebungen zweier Formen
\[
f = a_x^n, \quad \varphi = \alpha_x^n,
\]
also die Covarianten
\[
\pi = (a\alpha)\, a_x^{n-1}\, \alpha_x^{n-1}, \quad (a\alpha)^3\, a_x^{n-3}\, \alpha_x^{n-3}, \quad \cdots \quad (a\alpha)^{2\nu+1}\, a_x^{n-(2\nu+1)}\, \alpha_x^{n-(2\nu+1)} .
\]
Denn durch Process $\delta \pi$ erhält man:
\[
\begin{aligned}
\delta \pi &= \delta\!\left[(a\alpha)^{2\nu+1}\, a_x^{n-(2\nu+1)}\, \alpha_x^{n-(2\nu+1)}\right]\\
&= (\beta\alpha)^{2\nu+1}\, \beta_x^{n-(2\nu+1)}\, \alpha_x^{n-(2\nu+1)} .
\end{aligned}
\]

Dieses symbolische Product verschwindet aber identisch, da es durch Vertauschung der gleichwerthigen Symbole $\alpha$ und $\beta$ nur sein Zeichen ändert. Aus denselben Gründen folgt, dass die geraden Ueberschiebungen $(f, \varphi)^{2\mu}$ keine Combinanten sein können.

Die Gesammtheit aller Combinanten zweier Formen $f = a_x^n$ und $\varphi = \alpha_x^n$ ergiebt sich wie Gordan im Bd. V der Math. Annalen gezeigt hat, aus der einen Form
\[
P = f(x)\,\varphi(y) - \varphi(x)\,f(y) = \begin{vmatrix} a_x^n, & \alpha_x^n \\ a_y^n, & \alpha_y^n \end{vmatrix} .
\]

Er nannte sie \glqq{}Fundamentalcombinante\grqq{} von $f$ und $\varphi$. Dass sie in der That eine Combinante ist, erkennen wir unmittelbar, wenn wir $P$ in der Gestalt schreiben:
\[
\FolioM{72}\begin{aligned}
P &= \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 & \ldots & \bar a_n \\ \bar \alpha_0 & \bar \alpha_1 & \bar \alpha_2 & \ldots & \bar \alpha_n \end{vmatrix} \cdot \begin{vmatrix} x_1^n, & \binom{n}{1} x_1^{n-1} x_2, & \ldots & x_2^n \\[4pt] y_1^n, & \binom{n}{1} y_1^{n-1} y_2, & \ldots & y_2^n \end{vmatrix}\\
&= \sum \binom{n}{1}\binom{n}{k} (\bar a_i\, \bar \alpha_k) \left\{ x_x^{n-k} x_2^i\, y_x^{n-i}\, y_2^k - x_1^{n-k} x_2^k\, y_1^{n-i}\, y_2^i \right\},
\end{aligned}
\]
eine Darstellung, wie wir sie in Bd. I Nr.~151 gegeben haben. Denn der Aronhold'sche Process verwandelt die Determinanten $(\bar a_i\, \bar \alpha_k)$ in die verschwindenden Determinanten $(\bar \alpha_i\, \bar \alpha_k)$. Wir werden im nächsten Paragraphen sehen, wie sich diese Form $P$ nach Potenzen von $(xy)$ entwickeln lässt, deren Coefficienten gerade die oben erwähnten ungeraden Ueberschiebungen $(f, \varphi)^{2\nu+1}$ sind.

In gleicher Weise hat Gordan a. a. O. gezeigt, dass die \Example{29}Fundamentalcombinante von $p$ Formen $f_1, f_2, \ldots f_p$ dargestellt ist durch:
\[
P = \begin{vmatrix}
f_1(x), & f_2(x), & f_3(x) & \ldots & f_p(x) \\
f_1(y), & f_2(y), & f_3(y) & \ldots & f_p(y) \\
f_1(z), & f_2(z), & \hdotsfor{3} \\
\hdotsfor{5} \\
f_1(u), & \hdotsfor{3} & f_p(u)
\end{vmatrix} .
\]

Sind z.\,B. $f = a_x^2$, $\varphi = b_x^2$, $\psi = c_x^2$ drei quadratische Formen, so ist ihre Fundamentalcombinante
\[
\begin{aligned}
P &= \begin{vmatrix} a_x^2, & b_x^2, & c_x^2 \\ a_y^2, & b_y^2, & c_y^2 \\ a_z^2, & b_z^2, & c_z^2 \end{vmatrix}
= \begin{vmatrix} a_1^2, & a_1 a_2, & a_2^2 \\ b_1^2, & b_1 b_2, & b_2^2 \\ c_1^2, & c_1 c_2, & c_2^2 \end{vmatrix} \cdot
\begin{vmatrix} x_1^2, & 2 x_1 x_2, & x_2^2 \\ y_1^2, & 2 y_1 y_2, & y_2^2 \\ z_1^2, & 2 z_1 z_2, & z_2^2 \end{vmatrix}\\
&= (ab)(ac)(bc) \cdot (xy)(xy)(yz) .
\end{aligned}
\]

Abgesehen von den identischen Covarianten $(xy)$, $(xz)$, $(yz)$ besitzen demnach drei quadratische Formen nur \gesperrt{eine} Combinante, die schon früher berechnete Form (vergl. Nr.~\XR{7})
\[
R = (ab)(ac)(bc) .
\]
So ist a. a. O. auch gezeigt, dass für drei Formen dritten Grades $f = a_x^3$, $\varphi = b_x^3$, $\psi = c_x^3$ die Fundamentalcombinante $P$ sich auf die eine Form
\[
Q = (ab)(ac)(bc)\, a_x\, b_x\, c_x
\]
reducirt. Alle Covarianten von $Q$ sind dann selbstverständlich Combinanten von $f$, $\varphi$ und $\psi$.

\Art{68}{68}{68. Ueber eine formale Eigenschaft aller Combinanten}\textit{Ueber eine formale Eigenschaft aller Combinanten.} Aus der Bedingung $\delta i = 0$, welcher eine simultane Covariante genügen muss, damit sie Combinante ist, kann man schliessen, dass diese Combinanten
\Folio{73}auch unsymbolisch vor den übrigen Covarianten sich auszeichnen. Denn dieser Bedingung genügen beispielsweise sicher alle jene Covarianten zweier Formen $f=a_x^n$, $\varphi=\alpha_x^n$, welche die Coefficienten $\overline a_i$, $\overline\alpha_i$ derselben nur in den zweigliedrigen Determinanten $(\overline a_i\ \overline\alpha_k)$ enthalten; dieselben sind demnach stets Combinanten. Also ist auch die Resultante $R_{f,\varphi}$ dieser beiden Formen Combinante, da sie sich in der Bézout'schen Determinantenform gerade als Function dieser Grössen $(\overline a_i\ \overline\alpha_k)$ darstellt. In der That haben wir auch im ersten Bande für sie die aus $\delta i=0$ resultirende Eigenschaft $J=i$ bewiesen, indem wir dort (vergl. § 11 Nr.~\XR{146}) zeigten, dass $R_{f,\varphi}=R_{f+\lambda\varphi,\varphi}$ ist.

In derselben Weise schliessen wir, dass die simultanen Covarianten von $p$ Formen $f_1, f_2, \cdots f_p$, welche die Coefficienten derselben nur in den $p$-gliedrigen Determinanten $(\overline a_{i_1}^{(1)}\overline a_{i_2}^{(2)}\overline a_{i_3}^{(3)}\cdots\overline a_{i_p}^{(n)})$ enthalten,
Combinanten sein müssen. Denn der Aronhold'sche Process bewirkt, dass jede dieser Determinanten zwei gleiche Zeilen oder Colonnen erhält; in Folge dessen verschwinden sie sämmtlich und mit ihnen die betreffende In- oder Covariante.

Verbinden wir nun aber mit diesen Schlüssen den Gordan'schen Satz, dass aus der Fundamentalcombinante
\[
P = (a_{1x}^n,\ a_{2y}^n,\ a_{3z}^n,\ \dots)
\]
überhaupt alle Combinanten von $p$ Formen $f_i$ abgeleitet werden können, einen Satz, in Bezug auf dessen Beweis ich auf die mehrmals schon citirte Abhandlung in Bd. V der Math. Ann. verweisen muss, so ergiebt sich hieraus:
\begin{quote}
\glqq Jede Combinante von $p$ binären Formen $f_i$ gleichen Grades in $x$ ist eine solche Function der wirklichen Coefficienten von $f_i$, welche dieselben nur in den Determinantenverbindungen $(\overline a_{i_1}^{(1)}\overline a_{i_2}^{(2)}\overline a_{i_3}^{(3)}\cdots\overline a_{i_p}^{(p)})$ enthält.\grqq{}
\end{quote}

\Art{69}{69}{69. Covarianten mit Combinanteneigenschaft binärer von einander abhängiger Formen}\textit{Covarianten mit Combinanteneigenschaft binärer von einander abhängiger Formen.} Sind nun die gegebenen Formen nicht, wie wir bisher annahmen, von einander unabhängig, sondern beispielsweise zu einander covariant, so sind zwar immer noch jene Co- und Invarianten $i$, welche der Gleichung $\delta i=0$ genügen, Combinanten der gegebenen Formen; aber dieselben haben alsdann nicht mehr die Eigenschaft $J=i$. Wir können alsdann zur Zeit ihre Eigenschaften überhaupt nicht allgemein discutiren.

Nur ein specieller Fall ist bisher im binären wie im ternären Gebiete untersucht. Das sind die Combinanten einer Form $f$ und ihrer Covariante gleichen Grades $\varphi$, für den Fall, dass, wenn $M$ eine
\Folio{74}Invariante von $f$, zwischen den beiden Formen die Wechselbeziehung stattfindet:
\weq{I}{\left.\begin{aligned}
\delta f &= \varphi\\
\delta \varphi &= M\cdot f
\end{aligned}\right\}.}

Ich habe bereits bei Gelegenheit der Darstellung des Aronhold'schen Processes ein diesbezügliches Beispiel gegeben. Die Form $f=a_x^3$ hat eine Covariante gleichen Grades $Q=(ab)^2(cb)a_x c_x^2$ und wir sahen damals, dass
\[
\begin{aligned}
\delta f &= Q\\
\delta Q &= -\frac{R}{2}\cdot f,
\end{aligned}
\]
wobei $R$ die Invariante $(\Delta,\Delta)^2$ der Form $f$ ist. Ebenso werden wir später bei den Formen vierten Grades in der Form $f=a_x^4$ und ihrer Hesse'schen Covariante $H=(ab)^2a_x^2b_x^2$ zwei covariante Formen erhalten, welche in derselben Wechselbeziehung stehen, nämlich
\[
\begin{aligned}
\delta f &= H\\
\delta H &= \frac{i}{3}\cdot f,
\end{aligned}
\]
wobei $i$ die Invariante $(ab)^4$ von $f$ bedeutet.

Besitzt nun in einem solchen Falle $f$ eine Invariante oder Covariante $i$, so beschaffen, dass $\delta i=0$, so haben wir, wenn auch nicht direct die gleichen, so doch analoge Bedingungen vor uns, wie wir sie ursprünglich zur Definition der Combinante voraussetzten. Wir stellen uns demnach auch die analoge Frage: In welcher Beziehung steht die entsprechende Invariante $J$ von $f+\lambda\varphi$ zur ursprünglichen $i$ von $f$?

In dem ersten der eben angeführten Beispiele haben wir bereits die Hesse'sche Form $\Delta$ von $f=a_x^3$ als eine solche Form erkannt, für welche $\delta\Delta=0$ (vergl. Nr.~\XR{63}, II). Es ist nun aber nicht mehr wie bei den eigentlichen Combinanten $\Delta_{f+\lambda\varphi}=\Delta$; vielmehr erhalten wir:
\[
\Delta_{f+\lambda\varphi} = \Delta + \lambda\,\delta\Delta + \lambda^2\delta^2\Delta,
\]
oder weil $\delta\Delta=0$, und demnach (vergl. Nr.~\XR{62})
\[
\begin{aligned}
2\,\delta^2\Delta &= \delta(\delta\Delta) - \sum \frac{\partial\Delta}{\partial\overline a_k}\,\delta\overline\alpha_k\\
&= \frac{R}{2}\sum \frac{\partial\Delta}{\partial\overline a_k}\,\overline a_k = R\cdot\Delta,
\end{aligned}
\]
so kommt:
\weq{II}{\Delta_{f+\lambda\varphi} = \left(1 + \frac{R}{2}\,\lambda^2\right)\cdot\Delta.}

Was sich aber hier in dem speciellen Beispiel ergeben hat, lässt sich auch allgemein beweisen, sobald die oben gegebenen Bedingungen
\Folio{75}(I) erfüllt sind, nämlich die Gleichung:
\[
J_{f+\lambda\varphi} = u\cdot i,
\]
wobei $u$ eine Function des Parameters $\lambda$ und jener Invarianten ist, die sich aus $M$ durch fortgesetztes Deltairen ergeben.

\Art{70}{70}{70. Beweis der Relation Jf+λφ=u· i}\textit{Beweis der Relation $J_{f+\lambda\varphi}=u\cdot i$.} Wir können diese aus den Bedingungen (I) in Nr.~\XR{69} resultirende Eigenschaft auf zwei Arten beweisen. Ich will sie zunächst direct durch Rechnung ableiten. Es ist, wie wir schon in Nr.~\XR{56} (I) erwähnt haben:
\weq{I}{J_{f+\lambda\varphi} = i + \lambda\delta i + \lambda^2\delta^2 i + \cdots + \lambda^\nu \delta^\nu i,}
wobei für die Coefficienten nach Nr.~\XR{62} die Recursionsformel gilt:
\[
\delta^k i = \frac{(k-1)!}{k!}\,\delta(\delta^{k-1}i) - \frac{k-1}{k!}\sum \frac{\partial i}{\partial\overline a_{i_1}\partial\overline a_{i_2}\cdots\partial\overline a_{i_{k-1}}}\cdot \overline\alpha_{i_1}\overline\alpha_{i_2}\cdots \delta\overline\alpha_{i_{k-1}}.
\]

Da aber nach Voraussetzung $\delta\varphi = M\cdot f$ und demnach
\[
\delta\overline\alpha_{i_k} = M.\overline a_{i_k},
\]
so wird:
\[
\begin{aligned}
\delta^k i &= \frac{1}{k}\,\delta(\delta^{k-1}i) - \frac{(k-1)M}{k!}\sum \overline\alpha_{i_1}\overline\alpha_{i_2}\cdots\overline\alpha_{i_{k-2}}\cdot \frac{\partial\left(\dfrac{\partial i}{\partial\overline a_{i_1}\partial\overline a_{i_2}\cdots\partial\overline a_{i_{k-2}}}\right)}{\partial\overline a_{i_{k-1}}}\cdot \overline a_{i_{k-1}}\\
&= \frac{1}{k}\,\delta(\delta^{k-1}i) - \frac{(\nu-k+2)\cdot(k-1)M}{k!}\sum \frac{\partial i}{\partial\overline a_{i_1}\partial\overline a_{i_2}\cdots\partial\overline a_{i_{k-2}}}\cdot \overline\alpha_{i_1}\overline\alpha_{i_2}\cdots\overline\alpha_{i_{k-2}}\\
&= \frac{1}{k}\,\delta(\delta^{k-1}i) - \frac{(\nu-k+2)(k-1)M\cdot(k-2)!}{k!}\,\delta^{k-2}i,
\end{aligned}
\]
oder endlich:
\weq{II}{\delta i^k = \frac{1}{k}\,\delta(\delta^{k-1}i) - \frac{\nu-k+2}{k}\,M\cdot\delta^{k-2}i.}
Legen wir hier der Grösse $k$ der Reihe nach alle Werthe $1, 2, 3\dots$ etc. bei, so erhalten wir:
\[
\begin{aligned}
\delta i &= 0\\
\delta^2 i &= \frac{1}{2}\,\delta(\delta i) - \frac{\nu}{2}\,M\delta^0 i = -\frac{\nu}{2}\,M\cdot i\\
\delta^3 i &= \frac{1}{3}\,\delta(\delta^2 i) - \frac{\nu-1}{3}\,M\delta i = -\frac{\nu}{6}\,i\cdot \delta M\\
\delta^4 i &= \frac{1}{4}\,\delta(\delta^3 i) - \frac{\nu-2}{4}\,M\delta^2 i = -\frac{\nu}{24}\,i\cdot \delta^2 M + \frac{\nu(\nu-2)}{8}\,M^2\cdot i, \quad \text{etc.}
\end{aligned}
\]

Man erkennt, dass rechts stets wieder der Factor $i$ auftritt, gerade weil $\delta i=0$. Der Coefficient jeder Potenz von $\lambda$ enthält sonach diesen Factor.

\Folio{76}Die Gleichung (I) kann also in der That auf die Form gebracht werden:
\[
J_{f+\lambda\varphi} = u\cdot i,
\]
wo $u$ eine Function der Grössen $\lambda$, $M$ und jener Invarianten ist, in welche $H$ durch den Aronhold'schen Process übergeht.

\Art{71}{71}{71. Zweiter Beweis für diese Relation}\textit{Zweiter Beweis für diese Relation.} Die Eigenschaft $J_{f+\lambda\varphi}=u\cdot i$ geht auch direct aus der Differentialgleichung $\partial i=0$ durch Integration hervor, wenn wir dieselbe nur vorher geeignet umformen. Zu dem Zwecke müssen wir uns aber zunächst die Frage vorlegen: Was wird aus der Covariante $\varphi$ von $f$, wenn $f$ in $f+\lambda\varphi$ übergeht, oder mit andern Worten: Was ist $\varphi_{f+\lambda\varphi}$?

Die Antwort auf die Frage giebt wiederum die Identität
\weq{I}{\varphi_{f+\lambda\varphi} = \varphi + \lambda\delta\varphi + \lambda^2\delta^2\varphi + \cdots + \lambda^\varrho\delta^\varrho\varphi.}

Die Coefficienten $\delta^k\varphi$ gehen aus der Recursionsformel
\[
\delta^k\varphi = \frac{1}{k}\,\delta(\delta^{k-1}\varphi) - \frac{\varrho-k+2}{k}\,M\delta^{k-2}\varphi
\]
hervor, die ich in Nr.~\XR{70} entwickelt habe. Ersetzen wir hierin $k$ durch $2, 3, \dots \varrho$, so erhalten wir, da
\[
\delta\varphi = M.f,
\]
der Reihe nach:
\[
\begin{aligned}
\delta^2\varphi &= \frac{1}{2}\,f\cdot\delta M + \frac{1-\varrho}{2}\,M\cdot\varphi\\
\delta^3\varphi &= \frac{1}{6}\,f\cdot\{\delta^2 M + 3(1-\varrho)M^2\} + \frac{2-\varrho}{6}\,\delta M\cdot\varphi., \quad \text{etc.}
\end{aligned}
\]

Es ergiebt sich, dass jeder Coefficient $\delta^k\varphi$ eine \gesperrt{lineare} Function der beiden Formen $f$ und $\varphi$ ist, was a priori einzusehen war, da durch den Aronhold'schen Process $f$ in $\varphi$ und $\varphi$ in $f$ verwandelt wird. Die obige Identität (I) lässt sich demnach in der Gestalt [vergl. Nr.~\XR{64} (IV)]
\[
\varphi_{f+\lambda\varphi} = A\cdot f + B\cdot\varphi
\]
schreiben, worin $A$ und $B$ Functionen der Grössen $\lambda$, der Invariante $M$ und der daraus durch Deltairen entstehenden Formen sind. Wenn also $f$ durch $f+\lambda\varphi$ ersetzt wird, so geht unter den Voraussetzungen $\delta f=\varphi$, $\delta\varphi=M\cdot f$, die Covariante $\varphi$ von $f$ in eine Form desselben Büschels $f+\lambda\varphi$ über, und die nämliche Stellung, welche eine Covariante oder Invariante $i$ von $f$ zu den Formen $f$ und $\varphi$ einnimmt, behauptet auch $J$ in Bezug auf $f+\lambda\varphi$ und $\varphi_{f+\lambda\varphi}=Af+B\varphi$.

Schreiben wir der Homogenität halber statt $f+\lambda\varphi$ in der Folge $\lambda_1 f+\lambda_2\varphi$, so besitzt diese Form die Coefficienten
\[
\overline a_k\lambda_1 + \overline\alpha_k\lambda_2;
\]
entsprechend besitzt $\varphi_{\lambda_1 f+\lambda_2\varphi}$ die Coefficienten:
\[
\overline a_k A + \overline\alpha_k B.
\]

\NextFolio{77}\Art{72}{72}{72. Umformung der Differentialgleichung δ i=0}\textit{Umformung der Differentialgleichung $\delta i=0$.} Ist nun $i$ entweder direct eine rationale Combinante von $f$ und $\varphi$, oder auch nur schlechthin eine Covariante, rational in den Coefficienten von $f$ von der Eigenschaft, dass $\delta i=0$ (wie in dem Beispiel Nr.~\XR{69} die Form $\Delta$), so genügt auch die entsprechende Form $J$ von $\lambda_1 f+\lambda_2\varphi$ der Differentialgleichung
\[
\overline{\partial} J=0,
\]
wenn nur der Process $\overline{\partial} J$ auch in der entsprechenden Form:
\[
\overline{\partial} J=\frac{\partial J}{\partial(\lambda_1\bar a_0+\lambda_2\bar \alpha_0)}\cdot(A\bar a_0+B\bar \alpha_0)+\frac{\partial J}{\partial(\lambda_1\bar a_1+\lambda_2\bar \alpha_1)}\cdot(A\bar a_1+B\bar \alpha_1)+\cdots
\]
ausgeführt wird. Schreibt man die rechte Seite dieser Gleichung in der Gestalt:
\[
\begin{aligned}
&A\left\{\frac{\partial J}{\partial(\lambda_1\bar a_0+\lambda_2\bar \alpha_0)}\cdot\bar a_0+\frac{\partial J}{\partial(\lambda_1\bar a_1+\lambda_2\bar \alpha_2)}\cdot\bar a_1+\cdots\right\}+\\
&B\left\{\frac{\partial J}{\partial(\lambda_1\bar a_0+\lambda_2\bar \alpha_0)}\cdot\bar \alpha_0+\frac{\partial J}{\partial(\lambda_1\bar a_1+\lambda_2\bar \alpha_1)}\cdot\bar \alpha_1+\cdots\right\},
\end{aligned}
\]
so erkennt man die Factoren von $A$ und $B$ als die partiellen Differentialquotienten $\dfrac{\partial J}{\partial\lambda_1}$, $\dfrac{\partial J}{\partial\lambda_2}$. Die Differentialgleichung $\overline{\partial J}=0$ lässt sich also auch durch
\weq{II}{A\frac{\partial J}{\partial\lambda_1}+B\frac{\partial J}{\partial\lambda_2}=0}
darstellen. Diese Differentialgleichung hatte bereits Aronhold als jene Gleichung erkannt, welcher die Combinanten zweier Formen $f$ und $\varphi$ genügen, wenn $\varphi$ Covariante von $f$. Das war der Grund, weshalb Gordan den Process des Deltairens als \gesperrt{Aronhold'schen Process} bezeichnet. Aus ihr können wir nun direct die Combinanteneigenschaft
\[
J=u\cdot i
\]
herleiten.

\Art{73}{73}{73. Beweise für deren Combinanteneigenschaft Jf+λφ = u i}Denn ist $g$ irgend eine particuläre Lösung dieser Gleichung
\[
A\frac{\partial\psi}{\partial\lambda_1}+B\frac{\partial\psi}{\partial\lambda_2}=0,
\]
so muss gemäss der Theorie der Differentialgleichungen die allgemeine Lösung $J$ eine ganze Function
\[
J=F(g)
\]
dieser speciellen Lösung $g$ sein.

Um nun eine solche Lösung $g$ zu finden, gehen wir von irgend einer Combinante von $f$ und $\varphi$ aus, etwa von der Functionaldeterminante $\vartheta=(f,\varphi)$. Es ist dann
\[
\begin{aligned}
\vartheta_{\lambda_1 f+\lambda_2\varphi}&=(\lambda_1 f+\lambda_2\varphi,\ Af+B\varphi)\\
&=(f,\varphi)\cdot\{\lambda_1 B-\lambda_2 A\}.
\end{aligned}
\]

\Folio{78}Die Form $\vartheta_{\lambda_1 f+\lambda_2\varphi}$ ist homogen in $\lambda_1$ und $\lambda_2$. Demnach auch die Form $\lambda_1 B-\lambda_2 A$, während $(f,\varphi)$ von diesen Parametern völlig unabhängig ist; da $\vartheta_{\lambda_1 f+\lambda_2\varphi}$ als Combinante der obigen Differentialgleichung genügt, so genügt ihr daher auch die specielle Form
\[
g=\lambda_1 B-\lambda_2 A.
\]

Dem Euler'schen Satz gemäss ist hierin:
\[
\begin{aligned}
A&=-g_2=-\frac{1}{\varrho}\,\frac{\partial g}{\partial\lambda_2},\\
B&=\ \ g_1=\ \ \ \frac{1}{\varrho}\,\frac{\partial g}{\partial\lambda_1}.
\end{aligned}
\]
Nun ist $J$ stets homogen in $\lambda_1$ und $\lambda_2$; es muss daher auch in der Gleichung
\[
J=F(g)
\]
die rechte Seite homogen sein, d.\,h. $F$ muss sich auf eine Potenz der particulären Lösung $g$ reduciren. Es ist also
\[
J=g^\mu\cdot\mathrm{Const.}
\]

Um die Constante zu bestimmen, setzen wir $\lambda_1=1$, $\lambda_2=0$; dann geht $J$ in $i$ über, und weil $\vartheta_{\lambda_1 f+\lambda_2\varphi}$ in $\vartheta$ sich verwandelt, auch $g$ in 1. Es ist demnach
\[
i=1^\mu\cdot\mathrm{Const.}
\]
und folglich:
\[
J=g^\mu\cdot i,
\]
was zu zeigen war. [Vergl. das Beispiel in Nr.~\XR{69} (II).]

\SecMark{Binäre Formen mit zwei und mehr Reihen cogredienter Variabler. (Process der Reihenentwicklung.)}\GSec{7}{Binäre Formen mit zwei und mehr Reihen cogredienter Variabler. (Process der Reihenentwicklung.)}

\Art{74}{74}{74. Symbolische Darstellung dieser Formen}\textit{Symbolische Darstellung dieser Formen.} Wir haben uns bisher im Allgemeinen beschränkt auf die Untersuchung von Formen mit einer einzigen Reihe Variabler $x_1$ und $x_2$. Schon die einfachen Polaren derselben führten uns indess auf Formen mit zwei Reihen Variabler $x_1x_2$, $y_1y_2$, während durch die gemischten Polaren sogar Formen mit mehr als zwei Reihen cogredienter Variabler in den Kreis unserer Betrachtungen hereingezogen wurden. Bei der Wichtigkeit, welche diese Formen für die ganze Invariantentheorie haben, wird es nunmehr nothwendig, dieselben einer eingehenden Betrachtung zu unterstellen und insbesondere die Haupteigenschaft derselben zu constatiren, dass alle Co- und Invarianten von Formen mit mehreren Reihen cogredienter Variabler sich durch die Co- und Invarianten von Formen mit nur einer Reihe Veränderlicher darstellen lassen. Dies gilt auch noch, wenn die Veränderlichen $x$ und $y$ nicht direct cogredient sind, sondern beliebig zusammenhängen; es existiren eben dann lineare
\Folio{79}Functionen $z$ der $y$, welche cogredient zu den Variabeln $x$ sind. Hier beschränken wir uns jedoch auf cogrediente Variable $x$ und $y$.

Es sei die Form $F=F(x;y)$ eine rationale ganze und homogene Function der beiden cogredienten Variabeln $x$ und $y$ und zwar sei dieselbe in $x$ homogen von der Dimension $m$, in $y$ homogen von der Dimension $n$. Jedes Glied dieser Function hat, von einem Coefficienten abgesehen, die Form
\weq{1}{x_1^{m-k}x_2^k\cdot y_1^{n-\lambda}y_2^\lambda.}
Die Zahl der Glieder ist $(n+1)(m+1)$, da jedes der $(n+1)$ Glieder einer allgemeinen Function $m^{\text{ten}}$ Grades in $x$ mit immer andern und andern Functionen $n^{\text{ten}}$ Grades in $y$ multiplicirt sein kann.

Um eine solche Form symbolisch darstellen zu können, braucht man auch \gesperrt{zwei Reihen} von Coefficienten, die eine um ein Glied hinsichtlich der Factoren $x$, die andere um es hinsichtlich der Factoren $y$ zu charakterisiren. Wir werden demnach als symbolischen Coefficienten des Gliedes (1) den Ausdruck wählen
\weq{2}{r_1^{m-k}r_2^k\cdot s_1^{n-\lambda}s_2^\lambda.}

Die Symbole $r$ und $s$ gehören unzertrennlich zusammen und der ganze Coefficient hat nur dann unsymbolische Bedeutung, wenn die Summe der Exponenten von $r_1$ und $r_2$ gleich $m$, die von $s_1$ und $s_2$ gleich $n$ ist. Die Potenz eines solchen Coefficienten werden wir durch ein Product von Ausdrücken (2) charakterisiren, in welchem die einzelnen zusammengehörigen Factoren durch obere Indices von den übrigen unterschieden sind. So ist die dritte Potenz des Coefficienten (2) dargestellt durch:
\[
r_1^{(1)m-k}r_2^{(1)k}s_1^{(1)n-\lambda}s_2^{(1)\lambda}\cdot r_1^{(2)m-k}r_2^{(2)k}s_1^{(2)n-\lambda}s_2^{(2)\lambda}\cdot r_1^{(3)m-k}r_2^{(3)k}s_1^{(2)n-\lambda}s_2^{(3)\lambda}.
\]

Multipliciren wir die Ausdrücke (1) und (2) mit einander, versehen sie sodann mit dem Product der Binomialcoefficienten
\weq{3}{\binom{m}{k}\binom{n}{\lambda}}
und summiren alle Glieder, die aus diesem einen hervorgehen, indem man den Grössen $k$ und $\lambda$ alle zulässigen Werthe beilegt, so entsteht die symbolische Darstellung
\[
F=(r_1x_1+r_2x_2)^m(s_1y_1+s_2y_2)^n=r_x^m s_y^n
\]
einer Form $F$ mit zwei Reihen cogredienter Variabler. In ihr kommt also erst der Verbindung von $r$ und $s$ eine reale Bedeutung zu, obwohl auch der Fall nicht ausgeschlossen zu werden braucht, dass $F$ in die beiden wirklichen Factoren $r_x^m$ und $s_y^n$ zerfällt.

\NextFolio{80}\Art{75}{75}{75. Die Elementarcovarianten von F}\textit{Die \Example{20}Elementarcovarianten von $F$.} Unsere Aufgabe ist nun, die Covarianten einer solchen Function mit zwei Reihen Variabler zu untersuchen. Unter dieselben gehören jedenfalls wieder die symbolischen Producte, welche sich zusammensetzen:

$\alpha$) aus den Factoren erster Art:
\[
r_x,\ r_x^{(1)},\ \dots,\ s_x,\ s_x^{(1)},\ \dots;\quad r_y,\ r_y^{(1)},\ \dots,\ s_y,\ s_y^{(1)},
\]

$\beta$) aus den Klammerfactoren:
\[
(rs),\ (r^{(1)}r),\ (rs^{(1)}),\ (ss^{(1)}),\ \dots
\]
Soll das symbolische Product unsymbolische Bedeutung haben, dann müssen die Symbole $r^{(i)}$ in $m$ und die Symbole $s^{(i)}$ in $n$ Factoren vorhanden sein.

Die \gesperrt{einfachsten} unter diesen Covarianten sind durch jene symbolischen Producte dargestellt, die nur ein einziges Symbolenpaar enthalten, d.\,h. also deren Coefficienten \gesperrt{lineare} Functionen der Coefficienten der Stammform sind. Dieser Fall trat bei den Formen mit nur einer Reihe von Variabeln nicht auf, da ja die einfachsten Covarianten dort die Ueberschiebungen $(ab)^k a_x^{m-k}b_x^{n-k}$ waren, die bereits vom Grade 2 in den Coefficienten sind.

Eine solche Covariante von $F$ ist dargestellt durch das Product:
\weq{4}{(rs)^\lambda r_x^g r_y^h s_x^k s_y^l,}
wobei
\[
\begin{aligned}
\lambda+g+h&=m\\
\lambda+k+l&=n
\end{aligned}
\]
ist. Unter diesen Covarianten sind wieder die einfachsten jene, in welchen $k=l=0$ ist, also jene, die nur eine einzige Variabelnreihe enthalten. Ihr Symbol ist:
\[
E=(rs)^\lambda r_x^{m-\lambda}s_x^{n-\lambda}=(\overline{rs})^\lambda.
\]

Wir nennen sie in der Folge: \gesperrt{Elementarcovarianten} der Form $F$. Jede Form $F$ besitzt $n+1$ solcher Elementarcovarianten, wenn $n$ der kleinere der beiden Exponenten $m$ und $n$ ist, nämlich die $n$ Formen:
\[
\begin{aligned}
(\overline{rs})^0&=r_x^m s_x^n\\
(\overline{rs})^1&=(rs)\,r_x^{m-1}s_x^{n-1}\\
(\overline{rs})^2&=(rs)^2\,r_x^{m-2}s_x^{n-2}\\
&\ \cdots\cdots\cdots\cdots\\
(\overline{rs})^n&=(rs)^n\,r_x^{m-n}.
\end{aligned}
\]
Sie gehen durch Faltung aus den beiden Factoren $r_x^m$ und $s_x^n$ hervor.

\NextFolio{81}\Art{76}{76}{76. Zusammenhang der ursprünglichen Form mit ihren Elementarcovarianten}\textit{Zusammenhang der ursprünglichen Form mit ihren Elementarcovarianten.} Diese letzterwähnten Formen tragen ihren Namen deshalb, weil ihnen die wichtigste Rolle aller Covarianten von $F$ zugetheilt ist. Es gilt nämlich der Satz:
\begin{quote}
\glqq\gesperrt{Die Form} $F$ \gesperrt{ist eine simultane Covariante ihrer Elementarcovarianten}.\grqq{}
\end{quote}

Damit ist aber die Gesammtheit aller invarianten Formen von $F$ auf die simultanen Formen dieser Elementarcovarianten zurückgeführt, und da dieselben nur eine Reihe von Variabeln enthalten, so ist die Theorie einer Form mit mehr Reihen cogredienter Variabler übereinstimmend mit der von simultanen Formen einer einzigen Reihe Variabler.

Wir beweisen den Satz in einer allgemeineren Fassung, indem wir zeigen, dass jedes Product
\[ P = (rs)^\lambda r_x^{m-\lambda} s_y^{n-\lambda}, \quad \lambda = 0, 1, 2, \cdots n, \]
das aus Nr.~\XR{75} (4) für $r=k=0$ entsteht, eine \gesperrt{lineare Function} der mit Potenzen von $(xy)$ multiplicirten Polaren der Elementarcovarianten $E$ ist. Die Form $F = r_x^m s_y^n$ ist dann das erste dieser Producte $P$ für $\lambda = 0$. Der Grad einer jeden solchen mit $(xy)^\nu$ multiplicirten Polare der Elementarcovariante $E$
\[ E_{y^\mu}(xy)^\nu = (\overline{rs})_{y^\mu}^\lambda (xy)^\nu \]
muss in $x$ und $y$ mit dem von $F$ übereinstimmen, wenn $F$ sich in der angegebenen Weise darstellen lässt, d.\,h. es muss sein:
\[ m+n-2\lambda-\mu+\nu = m \]
und ferner
\[ \mu+\nu = n. \]

Ist alsdann die Form $P$ eine lineare Function dieser Formen $(xy)^\nu E_{y^\mu}$, so ist sie damit auch simultane Covariante derselben.

\Art{77}{77}{77. Beweis, dass F eine lineare Function der Polaren Ey\^{}μ ist}\textit{Beweis, dass $F$ eine lineare Function der Polaren $E_{y^\mu}$ ist.} Wir werden den Beweis des im vorhergehenden Absatze aufgestellten fundamentalen Satzes zunächst ohne rechnerische Operationen führen, indem wir in den einzelnen Schlüssen genau wie in der Polarentheorie vorgehen.

Wir können die Form
\[ P = (rs)^\lambda r_x^{m-\lambda} s_y^{n-\lambda} \]
betrachten als ein Glied der $(n-\lambda)^{\text{ten}}$ Polare von der Elementarcovariante
\[ E = (\overline{rs})^\lambda = (rs)^\lambda r_x^{m-\lambda} s_x^{n-\lambda}. \]

Nach den Sätzen der Polarentheorie lässt sich $P$ alsdann durch
\Folio{82}die Polare der Elementarcovariante $E$ plus einer Summe von Gliedern darstellen von der Form
\[ G = (xy)(rs)^{\lambda+1} r_x^g r_y^h s_x^k s_y^l. \]

Diese Glieder enthalten ausser dem Factor $(xy)$ auch noch einen Klammerfactor $(rs)$ mehr als die Covariante $E = (\overline{rs})^\lambda$. Sie können demnach als Glieder einer Polare von
\[ E_1 = (rs)^{\lambda+1} r_x^{m-\lambda-1} s_x^{n-\lambda-1} \]
aufgefasst werden, und zwar einer Polare niedrigeren Grades als die eben betrachtete. Alle diese Glieder lassen sich wieder durch die Polare der Elementarcovariante $E_1$ darstellen plus einer Summe von abermals einfacheren Producten, die wieder einen Factor $(xy)$ und einen Factor $(rs)$ mehr besitzen. Dieses Verfahren kann fortgesetzt werden, bis man auf die nullte Polare der $(n+1)^{\text{ten}}$ Elementarcovariante gelangt, womit das gewünschte Ziel erreicht ist. Die Form $P$ ist alsdann durch eine lineare Function der Polaren ihrer Elementarcovarianten dargestellt, die nach steigenden Potenzen von $(xy)$ fortschreitet.

Manche Untersuchungen lassen es wünschenswerth erscheinen, in dieser Reihe wiederum eine der Polaren $E_{y^\mu}$ durch eines ihrer Glieder und niedrigere Polaren zu ersetzen. Die äussere Form der Reihe bleibt hierbei unverändert, da sich die niedrigeren Polaren mit den bereits vorhandenen zusammenziehen lassen, so dass sich nur die numerischen Coefficienten der Reihe in anderer Weise darstellen.

Diese Entwicklung war unabhängig von dem Werthe $\lambda$; sie gilt also auch für $\lambda = 0$, d.\,h. für die Form
\[ F = r_x^m s_y^n. \]
Es bleibt nur noch die Aufgabe zu erledigen, für diese einfachste Form mit zwei Reihen Veränderlicher die Coefficienten der einzelnen Glieder in independenter Weise aufzustellen.

\Art{78}{78}{78. Die Reihenentwicklung von F ist eindeutig}\textit{Die \Example{73}Reihenentwicklung von $F$ ist eindeutig.} Ehe wir jedoch zur Berechnung der Coefficienten schreiten, wollen wir noch zeigen, dass sich $F$ nur auf eine einzige Art in eine solche Reihe entwickeln lässt. Gäbe es nämlich zwei Entwicklungen für $F$, die nicht übereinstimmen:
\[ F = \sum C'_\mu \cdot E_{y^\mu} \cdot (xy)^\nu \]
und
\[ F = \sum C''_\mu \cdot E_{y^\mu} \cdot (xy)^\nu, \]
dann würde die Differenz beider eine Entwicklung für den Werth Null geben:
\[ 0 = \sum (C'_\mu - C''_\mu)\, E_{y^\mu} . (xy)^\nu. \]

\Folio{83}Nehmen wir nun an $C'_{\mu_i} - C''_{\mu_i}$ sei die erste nicht verschwindende Differenz in dieser Entwicklung, so können wir, nachdem wir dieselbe mit der niedrigsten Potenz von $(xy)$ dividirt haben, in ihr $x=y$ setzen. Dann verschwinden eben wegen des Factors $(xy)$ alle Glieder bis auf das erste. Man hätte also
\[ 0 = C'_{\mu_i} - C''_{\mu_i}, \ \text{oder} \ C'_{\mu_i} = C''_{\mu_i}. \]

Also können die beiden Entwicklungen nicht von einander verschieden sein.

\Art{79}{79}{79. Wirkung des Ω-Processes auf ein Product φ · ψ zweier Formen}\textit{Wirkung des $\Omega$-Processes auf ein Product $\varphi \cdot \psi$ zweier Formen.} Um nun die Coefficienten $C_\mu$ der Entwicklung zu bestimmen, müssen wir vorher noch eine Hilfsformel aufstellen, die uns lehrt, wie sich das Product $\varphi \cdot \psi$ zweier Formen mit zwei Reihen cogredienter Variabler unter dem Einfluss des Omegaprocesses verändert.

Es ist:
\[ \begin{aligned} \dfrac{\partial(\varphi\cdot\psi)}{\partial x_1} &= \varphi\,\dfrac{\partial\psi}{\partial x_1} + \psi\,\dfrac{\partial\varphi}{\partial x_1} \\ \dfrac{\partial(\varphi\cdot\psi)}{\partial x_2} &= \varphi\,\dfrac{\partial\psi}{\partial x_2} + \psi\,\dfrac{\partial\varphi}{\partial x_2}, \end{aligned} \]
und demnach:
\begin{gather*}
\dfrac{\partial^2(\varphi\cdot\psi)}{\partial x_1\partial y_2} = \varphi\,\dfrac{\partial^2\psi}{\partial x_1\partial y_2} + \dfrac{\partial\varphi}{\partial y_2}\dfrac{\partial\psi}{\partial x_1} + \dfrac{\partial\psi}{\partial y_2}\dfrac{\partial\varphi}{\partial x_1} + \psi\,\dfrac{\partial^2\varphi}{\partial x_1\partial y_2} \tag{1}\\
\dfrac{\partial^2(\varphi\cdot\psi)}{\partial x_2\partial y_1} = \varphi\,\dfrac{\partial^2\psi}{\partial x_2\partial y_1} + \dfrac{\partial\varphi}{\partial y_2}\dfrac{\partial\psi}{\partial x_1} + \dfrac{\partial\psi}{\partial y_1}\dfrac{\partial\varphi}{\partial x_2} + \psi\,\dfrac{\partial^2\varphi}{\partial x_2\partial y_1}. \tag{2}
\end{gather*}

Setzt man nun der Kürze halber
\[ \dfrac{\partial\varphi}{\partial y_2}\dfrac{\partial\psi}{\partial x_1} - \dfrac{\partial\varphi}{\partial y_1}\dfrac{\partial\psi}{\partial x_2} = (\varphi\overset{\smile}{,}\psi), \quad \dfrac{\partial\psi}{\partial y_2}\dfrac{\partial\varphi}{\partial x_1} - \dfrac{\partial\psi}{\partial y_1}\dfrac{\partial\varphi}{\partial x_2} = (\psi\overset{\smile}{,}\varphi), \]
so erhält man, wenn $\varrho$ und $\mu$ die Grade von $x$ in $\varphi$ resp. $\psi$ bedeuten, $\sigma$ und $\nu$ die von $y$ in $\varphi$ resp. $\psi$, aus (1) und (2) durch Subtraction:
\weq{I}{(\varrho+\mu)(\sigma+\nu)\Omega(\varphi\cdot\psi) = \mu\cdot\nu\cdot\varphi\,\Omega(\psi) + (\varphi\overset{\smile}{,}\psi) + \varrho\cdot\sigma\cdot\psi\,\Omega(\varphi) + (\psi\overset{\smile}{,}\varphi).}

Ist speciell $\psi = (xy)^\lambda$, so ist
\[ \lambda^2\Omega(xy)^\lambda = 2\lambda(xy)^{\lambda-1} + \lambda(\lambda-1)(xy)^{\lambda-1} = \lambda(\lambda+1)(xy)^{\lambda-1}, \]
ferner wird
\[
\begin{aligned}
(\varphi\overset{\smile}{,}(xy)^\lambda) &= \dfrac{\partial\varphi}{\partial y_2}\lambda(xy)^{\lambda-1}y_2 + \dfrac{\partial\varphi}{\partial y_1}\lambda(xy)^{\lambda-1}y_1\\
((xy)^\lambda\overset{\smile}{,}\varphi) &= \lambda(xy)^{\lambda-1}x_1\dfrac{\partial\varphi}{\partial x_1} + \lambda(xy)^{\lambda-1}x_2\dfrac{\partial\varphi}{\partial x_2},
\end{aligned}
\]
folglich nach dem Euler'schen Satze:
\[ (\varphi\overset{\smile}{,}\psi) + (\psi\overset{\smile}{,}\varphi) = \lambda(\varrho+\sigma)(xy)^{\lambda-1}\varphi. \]

Daher erhalten wir aus Gleichung (I) für $\psi = (xy)^\lambda$:
\weq{II}{(\varrho+\lambda)(\sigma+\lambda)\Omega(\varphi\cdot(xy)^\lambda) = \varrho\cdot\sigma\cdot(xy)^\lambda\Omega(\varphi) + \lambda(\varrho+\sigma+\lambda+1)(xy)^{\lambda-1}\cdot\varphi.}

\NextFolio{84}\Art{80}{80}{80. Berechnung der Coefficienten Cμ}\textit{Berechnung der Coefficienten $C_\mu$.} Die zuletzt erhaltene Formel benutzen wir nun, um die Coefficienten der Reihe
\weq{III}{(rs)^\lambda r_x^{m-\lambda} s_y^{n-\lambda} = \sum C_{\lambda,k} (\overline{rs})_{y^{n-k}}^k (xy)^{k-\lambda}, \quad k \geqq \lambda}
zu bestimmen. Dass die einzelnen Glieder rechts die hier gegebene Form besitzen müssen, haben wir bereits in Nr.~\XR{76} und \XR{77} entwickelt. Ihr Grad in $y$ ist
\[ n-k+k-\lambda = n-\lambda, \]
ihr Grad in $x$ ist
\[ m+n-2k-(n-k)+k-\lambda = m-\lambda, \]
wie es die linke Seite der Relation (III) auch erheischt.

Zunächst erhält man für $\lambda=k$ den ersten Coefficienten $C_{k,k}$, indem man $x=y$ setzt. Dabei geht die linke Seite in die Elementarcovariante
\weq{1}{E = (\overline{rs})^\lambda = (rs)^\lambda r_x^{m-\lambda} s_x^{n-\lambda}}
über, während die rechte Seite sich auf ihr erstes Glied
\weq{2}{C_{k,k}\left[(\overline{rs})_{y^{n-\lambda}}^\lambda\right]_{y=x} = C_{k,k}(\overline{rs})^\lambda}
reducirt. Durch Comparation von (1) mit (2) erhält man
\[ C_{k,k} = 1. \]

Um nun die weiteren Coefficienten zu finden, wenden wir auf beiden Seiten der Relation (III) den $\Omega$-Process an, was immer erlaubt ist, da dieselbe eine Identität darstellt. Die Rechnung erleichtert uns Formel (II), Nr.~\XR{79}. In ihr tritt nur an Stelle von $\varphi$ die Polare $(\overline{rs})_{y^{n-k}}^k$, an Stelle von $\lambda$ der Exponent $k-\lambda$; ebenso haben wir ihren Grad $\varrho$ in $x$ durch $m-\lambda$, ihren Grad $\sigma$ in $y$ durch $n-\lambda$ zu ersetzen.

Der $\Omega$-Process auf eine Polare angewendet liefert aber null (vgl. Nr.~\XR{19}). Es bleiben daher rechts nur die vom zweiten Terme der Formel (II) herrührenden Glieder unter dem Summenzeichen übrig, nämlich die Glieder:
\[ (k-\lambda)(m+n-k-\lambda+1)(xy)^{k-\lambda-1}\cdot(\overline{rs})_{y^{n-k}}^k. \]

Berücksichtigen wir nun, dass nach Nr.~\XR{20} (I)
\[ (m-\lambda)(n-\lambda)\Omega\!\left((rs)^\lambda r_x^{m-\lambda} s_y^{n-\lambda}\right) = (m-\lambda)(n-\lambda)(rs)^{\lambda+1} r_x^{m-\lambda-1} s_y^{n-\lambda-1}, \]
so liefert der $\Omega$-Process, angewendet auf die Reihe (III)
\weq{IV}{\begin{aligned}
&(m-\lambda)(n-\lambda)(rs)^{\lambda+1} r_x^{m-\lambda-1} s_y^{n-\lambda-1}\\
&\quad= \sum C_{\lambda,k}(k-\lambda)(m+n-k-\lambda+1)(xy)^{k-\lambda-1}(\overline{rs})_{y^{n-k}}^k.\end{aligned}}

\Folio{85}Ersetzen wir nun aber anderntheils in der Relation (III)
\[
\lambda \text{ durch } \lambda + 1,
\]
so erhalten wir für die linke Seite der Relation (IV) eine zweite Entwicklung
\weq{V}{(rs)^{\lambda+1} r_x^{m-\lambda-1} s_y^{n-\lambda-1} = \sum_{\lambda+1,\,k} (\overline{rs})^k_{y^{n-k}} (xy)^{k-\lambda-1}.}
Multipliciren wir diese Entwicklung mit $(m-\lambda)(n-\lambda)$ und compariren wir (IV) und (V), so erhalten wir die recurrente Coefficienten-Relation
\weq{VI}{(m-\lambda)(n-\lambda)\,C_{\lambda+1,\,k}=C_{\lambda,\,k}(k-\lambda)(m+n-k-\lambda+1),}
wobei
\[
C_{k,\,k}=1.
\]

\Art{81}{81}{81. Reihenentwicklung von F nach Potenzen von (xy)}Damit ist das Mittel gegeben, die Coefficienten einzeln zu berechnen. Setzen wir $k-\lambda=\varrho$, und somit $\lambda=k-\varrho$, so liefern die Substitutionen
\[
\varrho=1,\ \varrho=2,\ \dots\ \varrho=\varrho
\]
in die Formel
\[
(m-k+\varrho)(n-k+\varrho)\,C_{k+1-\varrho,\,k}=C_{k-\varrho,\,k}(m+n-2k+\varrho+1)\,\varrho
\]
der Reihe nach folgende Gleichungen:
\[
\begin{aligned}
(m-k+1)(n-k+1)\cdot 1 &= C_{k-1,\,k}(m+n-2k+2)\\
(m-k+2)(n-k+2)\,C_{k-1,\,k} &= C_{k-2,\,k}(m+n-2k+3)\cdot 2\\
(m-k+3)(n-k+3)\,C_{k-2,\,k} &= C_{\lambda-3,\,k}(m+n-2k+4)\cdot 3\\
\cdots\cdots\cdots\cdots &\cdots\cdots\cdots\cdots\\
\cdots\cdots\cdots\cdots &\cdots\cdots\cdots\cdots\\
(m-k+\varrho)(n-k+\varrho)\,C_{k-\varrho+1,\,k} &= C_{k-\varrho,\,k}(m+n-2k+\varrho+1)\,\varrho.
\end{aligned}
\]

Multiplicirt man die untereinander stehenden Gleichungen, so erhält man:
\[
\begin{aligned}
&(m-k+1)(m-k+2)\cdots(m-k+\varrho)(n-k+1)(n-k+2)\cdots(n-k+\varrho)\\
&= C_{k-\varrho,\,k}\cdot \varrho!\,(m+n-2k+2)(m+n-2k+3)\cdots(m+n-2k+\varrho+1),
\end{aligned}
\]
oder:
\weq{1}{\frac{(m-k+\varrho)!}{(m-k)!}\cdot\frac{(n-k+\varrho)!}{(n-k)!}=C_{k-\varrho,\,k}\cdot \varrho!\,\frac{(m+n-2k+\varrho+1)!}{(m+n-2k+1)!}.}

Nun ist aber:
\[
\frac{(m-k+\varrho)!}{(m-k)!}=\binom{m-k+\varrho}{\varrho}\cdot \varrho\,!
\]
und analoge Beziehungen gelten für die beiden andern Quotienten. Führt man also in (1) diese Werthe für die betreffenden Quotienten ein, so erhält man nach Division mit $(\varrho!)^2$:
\weq{VII}{\binom{m-k+\varrho}{\varrho}\binom{n-k+\varrho}{\varrho}=C_{k-\varrho,\,k}\binom{m+n-2k+\varrho+1}{\varrho}.}

Wir haben die Formel (VII) nicht in dieser Allgemeinheit nöthig, sondern nur für die Reihenentwicklung von
\[
F=r_x^m s_y^n,
\]
\Folio{86}also für den Fall
\[
\lambda=0,\ \text{d.\,h.}\ k=\varrho.
\]
Man erhält alsdann:
\[
\binom{m}{k}\binom{n}{k}=C_{0,\,k}\binom{m+n-k+1}{k},
\]
und demnach:
\[
F=r_x^m s_y^n=\sum C_{0,\,k}(\overline{rs})^k_{y^{n-k}}(xy)^k,
\]
oder
\weq{VIII}{r_y^m s_y^n=\sum \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n-k+1}{k}}\,(\overline{rs})^k_{y^{n-k}}(xy)^k.}

Diese Entwicklung wurde von Clebsch und Gordan gleichzeitig entdeckt, und wir haben hier dieselbe auf dem von Clebsch eingeschlagenen Wege gegeben. Durch sie ist also der Beweis geliefert:
\begin{quote}
\glqq Jede Form mit zwei Reihen cogredienter Variabeln ist eine simultane Covariante ihrer Elementarcovarianten, also von Formen mit nur einer Variabelnreihe.\grqq{}
\end{quote}

\Art{82}{82}{82. Beispiel für die Clebsch-Gordan'sche Reihenentwicklung}\textit{Beispiel für die Clebsch-Gordan'sche Reihenentwicklung.} Wir wollen die Form
\[
F=r_x^2 s_y
\]
in eine Reihe entwickeln, und durch einfache Rechnung die Identität der Entwicklung mit der ursprünglichen Form nachweisen. Es ist:
\[
F=r_x^2 s_y=\sum \frac{\binom{2}{k}\binom{1}{k}}{\binom{4-k}{k}}\,(\overline{rs})^k_{y^{n-k}}(xy)^k,
\]
oder
\[
r_x^2 s_y=(\overline{rs})^0_y+\frac{2}{3}(\overline{rs})^1(xy).
\]
Also:
\[
\begin{aligned}
F&=\frac{1}{3}\left\{r_x^2 s_y+2r_x s_x r_y\right\}+\frac{2}{3}(rs)r_x(xy)\\
&=\frac{1}{3}F+\frac{2}{3}r_x\left\{s_x r_y+(rs)(xy)\right\}.
\end{aligned}
\]

Nun ist aber:
\[
(rs)(xy)=r_x s_y - s_x r_y.
\]
Demnach wird:
\[
\begin{aligned}
F&=\frac{1}{3}F+\frac{2}{3}r_x\left\{s_x r_y+r_x s_y-s_x r_y\right\}\\
&=\frac{1}{3}F+\frac{2}{3}r_x^2 s_y=F.
\end{aligned}
\]

\Folio{87}\textit{Weitere Beispiele.} Es ist für die in $y$ linearen Formen $F$
\[
\begin{aligned}
r_x s_y&=(\overline{rs})^0_y+\frac{1}{2}(\overline{rs})^1(xy)\\
r_x^2 s_y&=(\overline{rs})^0_y+\frac{2}{3}(\overline{rs})^1(xy)\\
r_x^m s_y&=(\overline{rs})^0_y+\frac{m}{m+1}(\overline{rs})^1(xy).
\end{aligned}
\]
Ebenso erhalten wir für die in $y$ quadratischen Formen $F$
\[
\begin{aligned}
r_x^2 s_y^2&=(\overline{rs})^0_{y^2}+(\overline{rs})^1_y(xy)+\frac{1}{3}(\overline{rs})^2(xy)^2\\
r_x^4 s_y^2&=(\overline{rs})^0_{y^2}+\frac{4}{3}(\overline{rs})^1_y(xy)+\frac{3}{5}(\overline{rs})^2(xy)^2\\
r_x^m s_y^2&=(\overline{rs})^0_{y^2}+\frac{2m}{m+2}(\overline{rs})^1_y(xy)+\frac{m-1}{m+1}(\overline{rs})^2(xy)^2.
\end{aligned}
\]
Entwickeln wir endlich noch eine in $y$ biquadratische Form in ihre Reihe, etwa $r_x^4 s_y^4$, so erhalten wir:
\[
r_x^4 s_y^4=(\overline{rs})^0_{y^4}+2(\overline{rs})^1_{y^3}(xy)+\frac{12}{7}(\overline{rs})^2_{y^2}(xy)^2+\frac{4}{5}(\overline{rs})^3_y(xy)^3+\frac{1}{5}(\overline{rs})^4(xy)^4.
\]

\Art{83}{83}{83. Verallgemeinerung der Reihenentwicklung}\textit{Verallgemeinerung der Reihenentwicklung.} Wir können die eben gewonnene Reihenentwicklung noch auf etwas complicirtere Formen ausdehnen. Die zunächst liegenden Formen $F$ sind durch das symbolische Product dargestellt:
\[
r_x^\lambda s_y^m r_y^\varrho=F.
\]
Um die Reihen für diese Form zu erhalten, brauchen wir nur die Formel (VIII) $\varrho$mal nach $x$ zu differentiiren und die Incremente durch $y$ zu ersetzen; dann erhalten wir:
\[
\begin{aligned}
&m(m-1)(m-2)\dots(m-\varrho+1)\,r_x^{m-\varrho}s_y^n r_y^\varrho\\
&\quad=\sum \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n-k+1}{k}}(m-k)(m-k+1)\dots(m-k-\varrho+1)(xy)^k(\overline{rs})^k_{y^{n-k+\varrho}}.
\end{aligned}
\]
Hierbei muss $\varrho$ kleiner als $(m-k)$ sein. Nach Division der Gleichung mit dem Coefficienten der linken Seite erhält man
\weq{1}{\begin{aligned}
r_x^{m-\varrho} s_y^n r_y^\varrho&=\sum \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n-k+1}{k}}\cdot\frac{(m-k)\dots(m-k-\varrho+1)}{m(m-1)\dots(m-\varrho+1)}\\
&\quad\cdot(xy)^k(\overline{rs})^k_{y^{n-k+\varrho}}.
\end{aligned}}
Nun ist aber
\[
\begin{aligned}
\binom{m}{k}\cdot\frac{(m-k)\dots(m-k-\varrho+1)}{m(m-1)\dots(m-\varrho+1)}&=\frac{m(m-1)\dots(m-\varrho+1)(m-\varrho)\dots(m-\varrho-k+1)}{m(m-1)\dots(m-\varrho+1)\,.\,1\,.\,2\,.\,3\,.\,.\,k}\\
&=\binom{m-\varrho}{k}.
\end{aligned}
\]
\Folio{88}Setzen wir also $m-\varrho=\lambda$, so geht (1) über in:
\weq{IX}{r_x^\lambda s_y^n r_y^\varrho=\sum \frac{\binom{\lambda}{k}\binom{n}{k}}{\binom{\lambda+\varrho+n-k+1}{k}}\cdot(\overline{rs})^k_{y^{n-k+\varrho}}(xy)^k.}

\Art{84}{84}{84. F ist ein Product von vier und mehr Factoren}\textit{$F$ ist ein Product von vier und mehr Factoren.} Während also für die Reihenentwicklung einer binären Form $F$ mit zwei Reihen Variabeln die Coefficienten noch allgemein angegeben werden können, wenn $F$ durch drei Factoren repräsentirt wird, ist uns das nicht mehr möglich, wenn die Zahl der Factoren die Anzahl drei überschreitet. Die figurirten Zahlen reichen alsdann nicht mehr aus, das Coefficientengesetz allgemein festzustellen. Die Reihe muss dann für jeden einzelnen Fall berechnet werden. Für den Fall von vier Factoren kann man sich etwa in folgender Weise behelfen. Es sei
\[
F=r_x^\lambda r_y^\varrho s_y^\sigma s_x^\mu
\]
und $\mu$ der kleinste der Exponenten. Erheben wir die Identität
\[
r_y s_x=\{r_x s_y-(rs)(xy)\}
\]
auf die $\mu^{\text{te}}$ Potenz, entwickeln rechts nach dem binomischen Lehrsatz und multipliciren alsdann mit $r_y^{\varrho-\mu}r_x^\lambda s_y^\sigma$, so erhalten wir eine Reihe, in welcher nur mehr Factoren wie $r_x^k s_y^\lambda$ neben den Potenzen von $(xy)^k$ und den Polaren der Elementarcovarianten auftreten. Diese beiden Factoren der einzelnen Glieder entwickelt man nun nach Reihe (VIII) und erhält so die allgemeine Darstellung.

Eine andere Methode ist die folgende. Man setzt
\[
r_x^\lambda s_x^\mu\cdot r_y^\varrho s_y^\sigma=R_x^{\lambda+\mu}\cdot S_y^{\varrho+\sigma}.
\]
Nun entwickelt man $R_x^{\lambda+\mu}\cdot S_y^{\varrho+\sigma}$ nach Reihe (VIII), ersetzt in ihr hierauf $R$ und $S$ in geeigneter Weise durch $r_x^\lambda s_x^\mu$ und $r_y^\varrho s_y^\sigma$ und wendet sodann auf die erhaltenen neuen Glieder wiederum die Entwicklung (VIII) an.

\Art{85}{85}{85. Symmetrische und alternirende Formen}\textit{Symmetrische und alternirende Formen.} Diese Reihenentwicklungen werden durchgehends einfacher, sobald $F$ eine symmetrische oder eine alternirende Form ist, was natürlich von vornherein voraussetzt, dass $m=n$ sei. Im ersten Falle ändert sich nämlich $F=r_x^m s_y^m$ nicht, wenn $x$ mit $y$, oder was das nämliche ist, wenn $r$ mit $s$ vertauscht wird. Durch Vertauschung von $r$ mit $s$ verändern aber alle ungeraden Elementarcovarianten, also die Formen:
\[
E=(\overline{rs})^{2\lambda+1},
\]
ihr Zeichen. Sie müssen demnach, da die Function $F$ selbst unverändert
\Folio{89}bleibt, identisch null sein. Die Reihe reducirt sich sonach auf die Hälfte der Glieder.

Im zweiten Falle verschwinden aus dem gleichen Grunde die geraden Elementarcovarianten, also die Formen
\[
E = (rs)^{2\lambda},
\]
die ja bei Vertauschung von $r$ mit $s$ sich nicht ändern, während $F$ als alternirende Function ihr Zeichen ändert. Zu diesen Formen gehört unter andern die in Nr.~\XR{67} aufgestellte Fundamentalcombinante
\[
f(x)\varphi(y) - \varphi(x)f(y) = P.
\]

\Art{86}{86}{86. Umkehrung der Reihe (VIII)}\textit{\Example{86}Umkehrung der Reihe (VIII).} Ersetzt man in der Reihe (VIII) die Grössen $m$ und $n$ bezw. durch $m-\nu$, $n-\nu$ und multiplicirt auf beiden Seiten mit $(rs)^\nu \cdot (xy)^\nu$, so kommt:
\[
(rs)^\nu r_x^{m-\nu} s_y^{n-\nu} (xy)^\nu = \sum \frac{\binom{m-\nu}{k}\binom{n-\nu}{k}}{\binom{m+n-2\nu-k+1}{k}} (\overline{rs})_{y^{n-(\nu+k)}}^{\nu+k} (xy)^{k+\nu}.
\]
Legt man hier dem $\nu$ alle möglichen Werte bei von $\nu = 0$ bis $\nu = n$, so erhält man $(n+1)$ Gleichungen, in denen rechts nur die $(n+1)$ Polaren der $(n+1)$ Elementarcovarianten $(rs)^k$ in linearer Verbindung auftreten. Dabei beginnt mit wachsendem $\nu$ die Entwicklung rechts mit einer immer höheren Elementarcovariante, so dass also, wenn man diese $(n+1)$ Gleichungen nach der Determinantenmethode auflöst, die Nennerdeterminante den Werth \gesperrt{Eins} besitzt, da ihr Diagonalglied nur Elemente vom Werthe 1 und links derselben nur Elemente vom Werthe 0 enthält. Bei Auflösung der Gleichungen nach diesen Polaren tritt also kein Nenner auf, und es wird sich somit der Werth einer Polare in der Form darstellen:
\weq{1}{(\overline{rs})^k_{y^{n-k}} (xy)^k = \sum C_{k,\,\nu} (rs)^\nu r_x^{m-\nu} s_y^{n-\nu} (xy)^\nu.}
Die Glieder unter dem Summenzeichen rechts gehen, vom Factor $C_{k,\,\nu} (xy)^\nu$ abgesehen, aus $F = r_x^m s_y^n$ durch den $\Omega$-Process hervor (vgl. Nr.~\XR{20}).

Auch diese Reihenentwicklung ist eindeutig, wie sich durch die gleichen Schlüsse ergiebt, womit wir die Eindeutigkeit der Reihe (VIII) nachgewiesen haben. Wir dürfen also behufs Coefficientenbestimmung wiederum den $\Omega$-Process anwenden. Dabei beschränken wir uns indess auf den Fall $k=0$; der andere ergiebt sich aus diesem, wenn man nur für $m$ und $n$ entsprechend andere Werthe einführt.

\Art{87}{87}{87. Berechnung der Coefficienten}\textit{Berechnung der Coefficienten.} Für $k=0$, $\nu = k$ wird die Relation (1)
\weq{2}{(rs)^0_{y^n} = (r_x^m s_x^n)_{y^n} = \sum C_k (rs)^k r_x^{m-k} s_y^{n-k} (xy)^k.}
\Folio{90}Da links eine Polare steht, so liefert der $\Omega$-Process auf dieser Seite Null. Auf der rechten Seite erhalten wir nach Formel (II) Nr.~\XR{79} zwei Summen, von denen wir die eine nach links transponiren. Es entsteht dann, da $\varrho = (m-k)$ und $\sigma = (n-k)$, die Beziehung:
\weq{X}{\left.\begin{aligned}
&-\sum_{0}^{n} C_k\,(m-k)(n-k)(rs)^{k+1} r_x^{m-k-1} s_y^{n-k-1}(xy)^k\\
&\quad= \sum_{0}^{n} C_k\,k\,(m+n-k+1)(rs)^k r_x^{m-k} s_y^{n-k}(xy)^{k-1}
\end{aligned}\right\}.}
Da das erste Glied der Summe rechts verschwindet, so können wir auf dieser Seite $k$ durch $k+1$ ersetzen und erhalten:
\[
\begin{aligned}
&-\sum C_k\,(m-k)(n-k)(rs)^{k+1} r_x^{m-k-1} s_y^{n-k-1}(xy)^k\\
&\quad= \sum C_{k+1}\,(k+1)(m+n-k)(rs)^{k+1} r_x^{m-k-1} s_y^{n-k-1}(xy)^k.
\end{aligned}
\]
Hieraus ergiebt sich durch Comparation gleich hoher Potenzen
\weq{3}{-C_k\,(m-k)(n-k) = C_{k+1}\,(k+1)(m+n-k).}
Nun folgt aber aus Reihe (2) für $k=0$, $C_0 = 1$. Demnach erhalten wir aus (2), indem wir der Grösse $k$ alle Werthe von 0 bis $k$ beilegen:
\[
\begin{aligned}
m \cdot n &= C_1\,(m+n) \\
- C_1\,(m-1)(n-1) &= C_2\,(m+n-1)\cdot 2 \\
- C_2\,(m-2)(n-2) &= C_3\,(m+n-2)\cdot 3 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
- C_{k-1}\,(m-k+1)(n-k+1) &= C_k\,(m+n-k+1)\,k.
\end{aligned}
\]
Durch Multiplication dieser Gleichungen mit einander erhält man:
\[
(-1)^k \cdot \binom{m}{k} k! \binom{n}{k} k! = C_k \cdot k!\,k! \binom{m+n}{k}
\]
oder
\[
C_k = (-1)^k \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n}{k}}.
\]
Trägt man diesen Werth von $C_k$ in die Relation (2) ein, so erhält man:
\weq{XI}{(r_x^m s_x^n)_{y^n} = \sum (-1)^k \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n}{k}} (rs)^k r_x^{m-k} s_y^{n-k}(xy)^k.}

\SecMark{Anwendungen des Processes der Reihenentwicklung}\GSec{8}{Anwendungen des Processes der Reihenentwicklung.}

\Art{88}{88}{88. Zweck der Reihenentwicklungen}\textit{Zweck der Reihenentwicklungen.} Die Reihenentwicklungen dienen in erster Linie dazu, complicirte symbolische Producte in einfache überzuführen, oder unbekannte Formen durch bekannte darzu\Folio{91}stellen. Sie werden so das wichtigste Hilfsmittel für die symbolische Rechnung, insbesondere bei Aufstellung der von einander linear unabhängigen Co- und Invarianten einer Form $n^{\mathrm{ten}}$ Grades. Wesentliche Vortheile bieten die hier entwickelten Formeln auch, wenn es sich darum handelt, lineare Relationen zwischen Ueberschiebungen herzustellen. In seinem Programme \glqq Ueber das Formensystem binärer Formen\grqq{} (Teubner, 1875) hat Gordan aus der Hauptformel (VIII) noch mehrere andere durch Differentiation und einfache Substitutionen abgeleitet, welche ganz allgemein solche Relationen zwischen Ueberschiebungen mit drei Reihen von Symbolen bieten.

Im Folgenden wollen wir nun in einer Reihe von Anwendungen zeigen, inwiefern die Reihenentwicklungen zu einem so wirksamen Hilfsmittel der symbolischen Rechnung werden; zahlreiche specielle Beispiele werden wir im zweiten und dritten Teile dieses Bandes kennen lernen.

\Art{89}{89}{89. Die Ueberschiebnngen der Form f = ax\^{}4 über ihre Hesse'sche Covariante Δ = (ab)\^{}2 ax\^{}2 bx\^{}2}\textit{Die Ueberschiebnngen der Form $f = a_x^4$ über ihre Hesse'sche Covariante $\Delta = (ab)^2 a_x^2 b_x^2$.}
Als erste Anwendung will ich hier die Berechnung der vier Ueberschiebungen $(f,\Delta)^k$, $k=4,3,2,1$, so weit dies vortheilhaft, mit Reihenentwicklung geben.

Am einfachsten berechnet sich $(f,\Delta)^4$; man bedarf hierbei keiner Reihenentwicklung; vielmehr ergiebt sich unmittelbar aus der vierten Polare
\[
\Delta_{y^4} = (ab)^2 a_y^2 b_y^2,
\]
indem wir nach der in Nr.~\XR{35} gegebenen Theorie $y_1$ durch $c_2$, $y_2$ durch $-c_1$ ersetzen, der Werth:
\weq{1}{(\Delta, f)^4 = (ab)^2(ac)^2(bc)^2 = j.}
Zur Berechnung von $(f,\Delta)^3$ entwickeln wir ein Glied der dritten Polare von $\Delta$ nach der Reihe (IX) Nr.~\XR{83}. Wir erhalten, da $k$ nur die Werthe 0, 1 annehmen kann:
\[
\begin{aligned}
(ab)^2 b_x a_y^2 b_y &= (ab)^2 \sum \frac{\binom{1}{k}\binom{2}{k}}{\binom{1+1+2-k+1}{k}} \cdot (\overline{ab})^{k}_{y^{2-k+1}} (xy)^k \\
&= \left[(ab)^2 a_x^2 b_x^2\right]_{y^3} + \frac{2}{4}\left[(ab)^3 a_x b_x\right](xy).
\end{aligned}
\]
Weil aber $(ab)^3 a_x b_x$ identisch null, und $(ab)^2 a_x^2 b_x^2 = \Delta$, so hat man
\weq{I}{(ab)^2 b_x a_y^2 b_y = \Delta_{y^3} = \Delta_x \Delta_y^3.}
Ersetzen wir wiederum $y_1$ durch $c_2$, $y_2$ durch $-c_1$ und multipliciren mit $c_x$, so kommt:
\weq{2}{(ab)^2 (ac)^2 (bc)\, b_x c_x = (\Delta, f)^3 = 0,}
\Folio{92}weil die linke Seite durch Vertauschung von $b$ mit $c$ nur ihr Zeichen ändert. Vertauscht man in (I) $y$ mit $x$, so ergiebt sich aus dieser dritten Polare von $\Delta$ die erste, und damit durch die gleiche Substitution statt der dritten Ueberschiebung $(\Delta, f)^3$ die erste:
\weq{3}{(ab)^2 (bc)\, a_x^2 b_x c_x^3 = (\Delta, f) = t.}
Sie verschwindet nicht, und liefert somit eine Covariante sechsten Grades von $f = a_x^4$.

Es erübrigt nur noch die zweite Ueberschiebung von $f$ über $\Delta$ zu berechnen. Wir könnten zu dem Zwecke wiederum ein Glied der zweiten Polare von $\Delta$ in eine Reihe entwickeln. Vortheilhafter ist es aber, diesen Process für ein Glied der dritten Polare von $(f,f)$ vorzunehmen, nämlich für das Glied $(ab)a_x^3 b_y^3$. Da diese Form $(f,f)$ sowohl, als auch $(f,f)^3$ identisch verschwinden, so ist in der durch Formel (VIII) dictirten Entwicklung
\[
(ab)\,a_x^3 b_y^3 = (ab) \sum \frac{\binom{3}{k}\binom{3}{k}}{\binom{7-k}{k}} (\overline{ab})_{y^{3-k}} (xy)^k
\]
die erste und dritte Elementarcovariante null, und sie reducirt sich demnach auf die für $k=1$ und $k=3$ sich ergebenden Glieder:
\[
\begin{aligned}
(ab)\,a_x^3 b_y^3 &= \frac{3}{2}\left\{(ab)^2 a_x^2 b_x^2\right\}_{y^2} (xy) + \frac{1}{4}(ab)^4 (xy)^3 \\
&= \frac{3}{2}\Delta_{y^2}\cdot (xy) + \frac{1}{4}(ab)^4 (xy)^3.
\end{aligned}
\]
Ersetzen wir hierin $y_1$ durch $-c_2$, $y_2$ durch $+c_1$ und multipliciren mit $c_x$, so kommt:
\[
-(ab)(bc)^3 a_x^3 c_x = \frac{3}{2}(\Delta, f)^2 + \frac{i}{4} \cdot f,
\]
wenn wir die Invariante $(ab)^4$ von $f$ wie schon früher mit $i$ bezeichnen. Vertauscht man links $b$ mit $c$, nimmt die halbe Summe der so entstehenden symbolischen Producte und berücksichtigt, dass
\[
(ab)c_x - (ac)b_x = -(bc)a_x,
\]
so kommt endlich
\[
\frac{i}{2} f = \frac{3}{2}(\Delta, f)^2 + \frac{i}{4} f,
\]
oder:
\weq{4}{(\Delta, f)^2 = \frac{i}{6} \cdot f.}
Wir erhalten somit das Resultat:
\[
(\Delta, f) = t, \quad (\Delta, f)^2 = \frac{i}{6} \cdot f, \quad (\Delta, f)^3 = 0, \quad (\Delta, f)^4 = j.
\]
\Folio{93}Es möge hier bemerkt sein, dass die fünf Formen
\[
f,\ t,\ \Delta,\ i,\ j
\]
überhaupt die einzigen selbstständigen Covarianten der Form $f$ sind (wie wir später noch beweisen werden), durch welche sich alle andern rational und ganz darstellen lassen.

\Art{90}{90}{90. Die aszygetischen Covarianten dritten Grades in den Coefficienten von f=ax\^{}5}\textit{Die \Example{6}aszygetischen Covarianten dritten Grades in den Coefficienten von $f=a_x^5$.} Wir stellen uns weiter die Aufgabe, alle \gesperrt{aszygetischen}, d.\,i. linear von einander unabhängigen Covarianten dritten Grades in den Coefficienten einer Form fünfter Ordnung zu berechnen. Sie müssen jedenfalls durch symbolische Producte von der Form:
\weq{I}{P = (ab)^\mu (bc)^\varkappa (ca)^\lambda a_x^{\varkappa_1} b_x^{\lambda_1} c_x^{\mu_1}}
repräsentirt werden können, wobei die Exponenten den Gleichungen
\[
5 = \lambda + \mu + \varkappa_1 = \mu + \varkappa + \lambda_1 = \varkappa + \lambda + \mu_1
\]
genügen müssen.

Jedes solche Product $P$ lässt sich aber durch Ueberschiebungen von Formen zweiten Grades in den Coefficienten mit solchen ersten Grades darstellen, wie aus unsern allgemeinen Betrachtungen Nr.~\XR{45} und Nr.~\XR{46} erhellt. Die einzige Form ersten Grades ist aber die Originalform $f=a_x^5$ selbst, und die Formen zweiten Grades sind die aus $(f, f)^\varrho$ für $\varrho = 2$ und 4 sich ergebenden nicht verschwindenden Covarianten:
\[
\varphi = (ab)^2 a_x^3 b_x^3,\ \ i = (ab)^4 a_x b_x.
\]
Jede Form $P$ muss sich demnach, von $P = f^3 = a_x^5 b_x^5 c_x^5$ abgesehen, durch eine Summe von der Gestalt
\weq{II}{P = \sum m_i \cdot (f,\ \varphi)^\varrho + \sum n_i (f,\ i)^\sigma,}
wo $m_i$, $n_i$ noch zu bestimmende Constante sind, darstellen lassen, und zu solchen Summen gelangen wir, wenn wir nach bereits früher gegebenen Methoden das Symbol $c$ in $P$ zunächst durch $y$ ersetzen, und nun die so entstehende Form $P_y$ in eine Reihe entwickeln. Die Coefficienten der Potenzen von $(xy)$ sind dann Polaren von $\varphi$ oder $i$. Da nun in (I) kein Exponent die Zahl 4 aus bekannten Gründen überschreiten kann, so giebt es eine endliche Zahl von linearen Relationen (II). Aus ihnen eliminiren wir so viele Formen dritten Grades $P$, $(f,\ \varphi)^\varrho$, $(f,\ i)^\sigma$, als nur möglich, und gelangen so zu den linear unabhängigen Formen dritten Grades in den Coefficienten.

\Art{91}{91}{91. Die aszygetischen Covarianten dritten Grades in den Coefficienten von f = ax\^{}5}In unserem Falle können wir indess die aszygetischen Formen dritten Grades a priori erkennen, so dass die Reihenentwicklungen, welche in allgemeineren Fällen zur Bildung der Relationen (II) nöthig
\Folio{94}werden, sich hier auf ein Minimum beschränken. Denn da die sechs Formen:
\[
f^3,\ f\cdot\varphi,\ (f,\ \varphi),\ f\cdot i,\ (f,\ i),\ (f,\ i)^2
\]
von immer andern und andern Grade 15, 11, 9, 7, 5, 3 in den Variabeln sind, so können zwischen ihnen keine \gesperrt{linearen} Relationen bestehen. Unsere Aufgabe besteht also nur darin, zu zeigen, dass in der That keine weiteren Formen von der erwähnten Eigenschaft existiren.

Zum Zwecke dieses Beweises schreiten wir von den einfachsten Producten $P$ allmälig zu der Berechnung complicirterer vor, indem wir den Exponenten $\mu$, $\varkappa$, $\lambda$ der Klammerfactoren von $P$ immer grössere und grössere Zahlenwerthe beilegen. Dabei können wir schon von vorn herein eine Grenze angeben, über welche hinaus diese Grössen $\mu$, $\varkappa$, $\lambda$ nicht wachsen können. Nehmen wir nämlich an — was bei der Symmetrie in den Symbolen $a$, $b$, $c$ stets erlaubt ist ---
\[
P = (ab)^\mu (bc)^\varkappa (ca)^\lambda a_x^{\varkappa_1} b_x^{\lambda_1} c_x^{\mu_1}
\]
sei so geordnet, dass
\[
\mu > \varkappa \geqq \lambda,
\]
dann muss, wenn
\[
\mu + \varkappa + \lambda > 6
\]
ist, $\mu$ mindestens den Werth 3 besitzen. Jedes symbolische Product $P$ mit dem Factor $(ab)^3$ kann aber (vgl. Nr.~\XR{11}) stets auf eines mit dem Factor $(ab)^4$ reducirt werden. Nach unsern allgemeinen Ueberschiebungssätzen lässt sich aber alsdann eine solche Form $P$ dritten Grades linear durch Ueberschiebungen darstellen mit $i = (ab)^4 a_x b_x$, und einer Form ersten Grades, also der Form $f$, d.\,h. $P$ lässt sich linear durch $i\cdot f$, $(i,\ f)$, $(i,\ f)^2$ ausdrücken, und ist somit keine aszygetische Form zu diesen dreien.

Die Summe $\mu + \varkappa + \lambda$ der drei Exponenten kann also im günstigsten Falle den Werth 6 erreichen, und dabei kann $\mu$ oder $\varkappa$ oder $\lambda$ den Werth 4 nicht überschreiten.

\Art{92}{92}{92. Die aszygetischen Covarianten dritten Grades in den Coefficienten von f = ax\^{}5}Wir wollen im Folgenden die nach diesen Beschränkungen übrig bleibenden Möglichkeiten untersuchen.

1) Es sei: $\mu + \varkappa + \lambda = 0$, d.\,h. $\mu = \varkappa = \lambda = 0$, dann ist:
\[
P_0 = a_x^5 b_x^5 c_x^5 = f^3.
\]

2) Ist $\mu + \varkappa + \lambda = 1$, so lässt sich ein hiezu gehöriges symbolisches Product $P_1$ immer reduciren (vgl. Nr.~\XR{11}) auf ein Product $P_2$, für welches
\GTag{3)}{\mu + \varkappa + \lambda = 2,}
\Folio{95}und zwar $\mu = 2$, $\varkappa = \lambda = 0$ ist. In diesem Falle wird
\[
P_2 = (ab)^2 a_x^3 b_x^3 c_x^5 = \varphi \cdot f.
\]

4) Wenn $\mu + \varkappa + \lambda = 3$, so kann entweder
\[
\mu = k = \lambda = 1
\]
oder
\[
\mu = 2,\ \varkappa = 1,\ \lambda = 0
\]
oder
\[
\mu = 3,\ \varkappa = \lambda = 0.
\]
Die nach dem letzten der drei Fälle zu bildende Form ist identisch null. Die Form des ersten Falles dagegen lässt sich auf die des zweiten Falles reduciren, für welchen
\[
P_3 = (ab)^2 (bc) a_x^3 b_x^2 c_x^4.
\]
Ersetzt man hierin nach der allgemein gegebenen Methode $c$ durch $y$, und entwickelt nun $P_{3y}$ in eine Reihe, so kommt:
\[
(ab)^2 a_x^3 b_x^2 b_y = [(ab)^2 a_x^3 b_x^3]_y + \text{Const.} \times [(ab)^3 a_x^2 b_x^2] (xy) .
\]
Die zweite Elementarcovariante rechts ist identisch Null, die erste ist $\varphi$; also wird, wenn man wieder $y$ durch $c$ ersetzt:
\[
P_3 = (\varphi,\ f).
\]

5) Ist ferner: $\mu + \varkappa + \lambda = 4$, so ist entweder
\[
\begin{aligned}
\mu > 2,\quad \text{oder}\quad \mu &= 2,\ \varkappa = \lambda = 1\\
\mu &= 2,\ \varkappa = 2.
\end{aligned}
\]
Im ersten Falle ist entweder $P$ direct gleich $f \cdot i$, wenn $\mu = 4$, $k = \lambda = 0$
oder, wenn $\mu = 3$, $k = 1$, $\lambda = 0$:
\[
P_4 = (ab)^3 (ac) a_x b_x^2 c_x^4.
\]
Vertauscht man $a$ mit $b$ und nimmt die halbe Summe, so kommt:
\[
\begin{aligned}
P_4 &= \tfrac{1}{2} (ab)^3 a_x b_x c_x^4 \{(ac) b_x - c_x (ab)\}\\
&= \tfrac{1}{2} f \cdot i.
\end{aligned}
\]
Im zweiten Falle ist:
\[
\begin{aligned}
P_5 &= (ab)^2 (ac) (bc) a_x^2 b_x^2 c_x^3\\
&= \tfrac{1}{3} a_x^2 b_x^2 c_x^2 (ab)(ac)(bc) \{c_x (ab) + a_x (bc) + b_x (ca)\} = 0.
\end{aligned}
\]
Im dritten Falle ist
\[
P_6 = (ab)^2 (ac)^2 a_x b_x^3 c_x^3.
\]
Um diese Form durch Ueberschiebungen auszudrücken, entwickeln wir $(ac) a_y^3 a_x c_x^4$ in eine Reihe und erhalten:
\[
(ac) a_y^3 a_x c_x^4 = [(ac) a_x^4 c_x^4]_{y^3} + c_1 [(ac)^2 a_x^3 c_x^3]_{y^2} (yx) + c_2 [(ac)^3 a_x^2 c_x^2]_y (yx)^2 + c_3 [(ac)^4 a_x c_x] (yx)^3.
\]
\Folio{96}Hierin verschwindet der erste und dritte Term rechts identisch. Ersetzen wir also in dieser Reihe $y$ durch $b$, so kommt
\[
(ab)^3 (ac) a_x b_x^2 c_x^4 = c_1 (\varphi,\ f)^2 + c_3 \cdot i \cdot f.
\]
Die linke Seite ist $P_4 = \tfrac{1}{2} f \cdot i$; der erste Term rechts ist aber bis auf einen Zahlenfactor $P_6 = (ab)^2 (ac)^2 a_x b_x^3 c_x^3$. Denn die Polare
\[
[(ac)^2 a_x^3 c_x^3]_{y^2} = \varphi_{y^2} = \frac{3}{\binom{6}{2}} \left\{ 2 (ac)^2 c_x^3 a_x a_y^2 + 3 (ac)^2 a_x^2 c_x^2 a_y c_y \right\}
\]
geht durch die Substitution $y_1 = b_2$, $y_2 = -b_1$ in die Ueberschiebung über:
\[
\begin{aligned}
(\varphi,\ f)^2 &= \frac{1}{5} \left\{ 2 (ac)^2 c_x^3 a_x (ab)^2 b_x^3 + 3 (ac)^2 a_x^2 c_x^2 (ab)(cb) b_x^3 \right\}\\
&= \frac{1}{5} \{ 2 P_6 + 3 P_5 \},\ \text{oder weil } P_5 = 0,\\
&= \frac{2}{5} P_6.
\end{aligned}
\]
Demnach ist:
\[
P_6 = \varrho \cdot (f,\ \varphi)^2 = k \cdot i \cdot f,
\]
wo $\varrho$ und $k$ numerische Coefficienten. Zwischen den beiden Ueberschiebungen $(f,\ \varphi)^2$ und $i \cdot f$ besteht also eine lineare Relation.

6) Nehmen wir ferner an:
\[
\mu + \varkappa + \lambda = 5,
\]
so ist entweder:
\[
\mu = 5,\ \varkappa = 0,\ \lambda = 0,\ \text{also}\ P_7 = (ab)^5 c_x^5 = 0
\]
oder
\[
\mu = 4,\ \varkappa = 1,\ \lambda = 0,\ \text{also}\ P_8 = (ab)^4 (ac) b_x c_x^4 = (i,\ f)
\]
oder
\[
\mu = 3,\ \varkappa = 1,\ \lambda = 1,\ \text{also}\ P_9 = (ab)^3 (ac) (bc) a_x b_x c_x^3 = 0,
\]
da $P_9$ durch Vertauschung von $a$ mit $b$ sein Zeichen ändert,

oder
\[
\mu = 3,\ \varkappa = 2,\ \lambda = 0,\ \text{also}\ P_{10} = (ab)^3 (ac)^2 b_x^2 c_x^3.
\]
Dieses Product geht, wenn man $b$ mit $c$ vertauscht und die halbe Summe nimmt, in das Product
\[
P_{11} = (ab)^2 (ac)^2 (bc) b_x^2 c_x^2 a_x
\]
über, welches dem Werthsystem $\mu = 2$, $\varkappa = 2$, $\lambda = 1$ entspricht. Die Form $P_{11}$ verschwindet aber identisch, da sie nur ihr Zeichen ändert, bei Vertauschung von $b$ mit $c$.

7) Ist endlich:
\[
\mu + \varkappa + \lambda = 6,
\]
so sind die einzig möglichen Fälle:
\[
\begin{aligned}
\mu &= 4,\ \varkappa = 1,\ \lambda = 1,\ \text{also}\ P_{12} = (ab)^4 (ac) (bc) c_x^3 = (i,\ f)^2\\
\mu &= 3,\ \varkappa = 2,\ \lambda = 1,\ \text{also}\ P_{13} = (ab)^3 (ac)^2 (bc) b_x c_x^2\\
\mu &= 2,\ \varkappa = 2,\ \lambda = 2,\ \text{also}\ P_{14} = (ab)^2 (ac)^2 (bc)^2 a_x b_x c_x.
\end{aligned}
\]
\Folio{97}Die beiden Formen $P_{13}$ und $P_{14}$ führen auf dieselbe Ueberschiebung $(i,f)^2$ wie $P_{12}$. Denn vertauscht man in $P_{13}$ $a$ mit $b$ und nimmt die halbe Summe, so kommt:
\[
P_{13}=\frac{1}{2}(ab)^3(ac)(bc)c_x^2\{(ac)b_x-(bc)a_x\}=\frac{1}{2}(ab)^4(ac)(bc)c_x^3=\frac{1}{2}(i,f).
\]

Vertauscht man aber in $P_{13}$ $b$ mit $c$, so kommt durch Addition beider Producte:
\[
P_{13}=\frac{1}{2}(ab)^2(ac)^2(bc)b_xc_x\{(ab)c_x-(ac)b_x\}=\frac{1}{2}(ab)^2(ac)^2(bc)^2a_xb_xc_x,
\]
oder
\[
P_{14}=2P_{13}=(i,f)=(ab)^2(ac)^2(bc)^2a_xb_xc_x.
\]

Wir sind am Schlusse angelangt. Die sechs Formen $f^3$, $i\cdot f$, $(i,f)$, $(i,f)^2$, $\varphi\cdot f$, $(\varphi,f)$ sind in der That die einzigen aszygetischen Covarianten von $f$, die in den Coefficienten vom dritten Grade sind.

\Art{93}{93}{93. Reciprocitätsgesetz von Hermite}\textit{\Example{69}Reciprocitätsgesetz von Hermite.} Es ist nun sehr bemerkenswerth, das jedem aszygetischen System von Covarianten $P_i$ einer Form $f$ stets ein gleichfalls aszygetisches System von Covarianten $Q_i$ einer andern gewissen Form $\varphi$ entspricht, und zwar ist das Entsprechen nach Hermite durch folgendes Gesetz definirt:
\begin{quote}
\glqq Besitzt die Form $n^{\mathrm{ten}}$ Grades $f=a_x^n$ eine Covariante $P_i$ vom Grade $m$ in den Coefficienten, so besitzt die Form $m^{\mathrm{ten}}$ Grades $\varphi=A_x^m$ eine entsprechende Covariante $Q_i$ vom Grade $n$ in den Coefficienten und beide Covarianten sind von gleichem Grade $\lambda$ in $x$.
\end{quote}

So entsprechen den vorhin ermittelten sechs aszygetischen Formen $P_i$ dritten Grades in den Coefficienten
\[
f^3,\ f\cdot\varphi,\ (f,\varphi),\ f\cdot i.\ (f,i),\ (f,i)^2
\]
der Form $f=a_x^5$ ebenfalls sechs aszygetische Formen $Q_i$ fünften Grades
in den Coefficienten:
\[
\varphi^5,\ \varphi^3\cdot\Delta,\ \varphi^2\cdot Q,\ \varphi\cdot\Delta^2,\ Q\cdot\Delta,\ \varphi\cdot R
\]
der Form $\varphi=A_x^3$, wobei, wie wir früher gesehen haben (vgl. Nr.~\XR{37})
\[
\Delta=(AB)^2A_xB_x,\quad Q=(A\Delta)A_x^2\Delta_x,\quad R=(\Delta,\Delta)^2.
\]

Der Beweis dieses Reciprocitätsgesetzes kann auf folgende Weise geführt werden.

Es sei $P$ eine Covariante vom Grade $m$ in den Coefficienten von $f=a_x^n=b_x^n=$ etc. und vom Grade $\lambda$ in den Variabeln $x$. Es sei ferner $\varphi=A_x^m$ eine Form $m^{\mathrm{ten}}$ Grades in $x$, welche die $m$ Wurzeln $\alpha^{(k)}=\dfrac{\alpha_1^{(k)}}{\alpha_2^{(k)}}$ besitzen möge, und demgemäss sich auch in der Gestalt schreiben lässt (von einem constanten Factor abgesehen):
\[
\FolioM{98}\varphi=(\alpha_2^{(1)}x_1-\alpha_1^{(1)}x_2)(\alpha_2^{(2)}x_1-\alpha_1^{(2)}x_2)\cdots(\alpha_2^{(m)}x_1-\alpha_1^{(m)}x_2),
\]
oder
\[
\varphi=\alpha_{1x}\cdot\alpha_{2x}\cdot\alpha_{3x}\cdots\alpha_{mx}=A_x^m.
\]
Ersetzen wir alsdann in dem symbolischen Producte $P$ das Symbol $a$ durch $\alpha_1$, $b$ durch $\alpha_2$, \dots, $m$ durch $\alpha_m$, so geht dadurch $P$ zunächst in eine \gesperrt{simultane Covariante} $\overline{Q}$ der $m$ linearen Factoren $\alpha_{kx}$ über. Nun wird $P$ nicht geändert, wenn wir in ihm irgend welche zwei gleichberechtigte Symbole $a$ und $b$ vertauschen. Permutiren wir entsprechend in $\overline{Q}$ alle Wurzeln $\bar \alpha_k$, so gehört immer noch jedes $\overline{Q}$ zur nämlichen Form $P$. Aber die Summe aller dieser $\mu!$ Formen $\overline{Q}$ ist nun eine symmetrische Function der Wurzeln $\bar \alpha_k$ und lässt sich demnach \gesperrt{rational} in den Coefficienten von $\varphi$ darstellen. Da anderntheils jedes Glied $\overline{Q}$ gemäss seiner Ableitung Covarianteneigenschaft besass, so muss sie auch die Summe besitzen, d.\,h.
\[
Q=\sum\overline{Q}
\]
ist rationale Covariante von $\varphi=A_x^m$, und zwar vom Grade $\lambda$ in $x$, weil die Zahl der Factoren erster Art bei diesen Operationen unberührt blieb und vom Grade $n$ in den Coefficienten von $\varphi$, weil jede Wurzel $\bar \alpha_k$ in jedem $\overline{Q}$ gleich oft und zwar $n$ mal auftritt. (Vergl. Salmon, Lineare Transformationen, Art. 57 und 58, über Grad und Gewicht symmetr. Functionen der Wurzeln.) Es entspricht also in der That jeder Form $P$ von $f$ eine Form $Q$ von $\varphi$, und insbesondere einem aszygetischen System $P_i$ wieder ein aszygetisches System $Q_i$. So entspricht z.\,B. der Invariante
\[
j=(ab)^2(ac)^2(bc)^2
\]
dritten Grades in den Coefficienten der Form $f=a_x^4$ die Invariante
\[
R=(\alpha_1\alpha_2)^2(\alpha_1\alpha_3)^2(\alpha_2\alpha_3)^2,
\]
welche vierten Grades in den Coefficienten der Form
\[
\varphi=\alpha_{1x}\alpha_{2x}\alpha_{3x}=A_x^3
\]
ist, deren drei Wurzeln die Werthe $\alpha^{(1)}=\dfrac{\alpha_1^{(1)}}{\alpha_2^{(1)}}$, $\alpha^{(2)}=\dfrac{\alpha_1^{(2)}}{\alpha_2^{(2)}}$, $\alpha^{(3)}-\dfrac{\alpha_1^{(3)}}{\alpha_2^{(3)}}$
besitzen.

\Art{94}{94}{94. Darstellung einer in den Wurzeln von φ=Ax\^{}m ausgedrückten Covariante durch ein symbolisches Product; Beispiel}\textit{Darstellung einer in den Wurzeln von $\varphi=A_x^m$ ausgedrückten Covariante durch ein symbolisches Product; Beispiel.} Wir haben schon in \S~1 Nr.~\XR{8} darauf hingewiesen, dass jede symmetrische simultane Covariante der $m$ linearen Factoren $\alpha_{ix}$ von $\varphi$ auch eine \gesperrt{rationale} Covariante der Form $\varphi$ ist, und haben den einfachen Beweis dieser Thatsache eben gegeben. Die Reihenentwicklungen für Formen mit
\Folio{99}mehreren Reihen cogredienter Variablen setzen uns in den Stand, eine solche in den Wurzeln dargestellte Covariante direct in ein symbolisches Product umzuformen, was man allerdings auch gemäss der Theorie der symmetrischen Functionen auf einem Umwege über die unsymbolische Darstellung der Covariante erreichen könnte. Ehe wir die Methode allgemein entwickeln, will ich sie an einem Beispiele vorbereiten, und benutze hierzu die bereits vorhin angeführte simultane symmetrische Invariante
\[
R=(\alpha_1\alpha_2)^2(\alpha_1\alpha_3)^2(\alpha_2\alpha_3)^2
\]
der drei linearen Factoren $\alpha_{kx}$ von
\[
\varphi=\alpha_{1x}\alpha_{2x}\alpha_{3x}=A_x^3=B_x^3=\text{etc.}
\]

Wir wissen: $\varphi$ besitzt nur eine Invariante vierten Grades, nämlich die Discriminante (vergl. Nr.~\XR{37} und \XR{39})
\[
R_1=(\Delta,\Delta)^2=(AB)^2(DC)^2(BC)(AD),
\]
und wir wollen nun zeigen, wie sich successive $R$ in $R_1$ überführen lässt. Zu dem Zwecke setzen wir zunächst:
\weq{1}{\alpha_{2x}\alpha_{3x}=p_x^2=p}
und erhalten so eine quadratische Hilfsform, deren Invariante durch
\weq{2}{(pp_1)^2=(\alpha_{2x}\alpha_{3x},\ \alpha_{2x}\alpha_{3x})^2=-\frac{1}{2}(\alpha_2\alpha_3)^2}
dargestellt ist. Unter Benutzung dieser Werthe (1) und (2) wird:
\begin{gather*}
\varphi=p_x^2\alpha_{1x}=A_x^3, \tag{3}\\
R=-2(pp_1)^2(\alpha_1\alpha_2)^2(\alpha_1\alpha_3)^2. \tag{4}
\end{gather*}

Ueberschieben wir $p$ auch zweimal über $\alpha_{1x}$, so kommt:
\weq{5}{(p\alpha_1)^2=(\alpha_1\alpha_2)(\alpha_1\alpha_3)}
und demnach lässt sich Gleichung (4) auch schreiben:
\weq{6}{R=-2(pp_1)^2(p_2\alpha_1)^2(p_3\alpha_1)^2.}

In diesem Ausdrucke können wir nun successive die Symbole $A$, $B$, etc. der Form $\varphi$ einführen. Denn überschieben wir Gleichung (3) zweimal über $\alpha_{1x}$, so kommt:
\weq{7}{(p_2\alpha_1)^2\alpha_{1x}=3(A\alpha_1)^2A_x,}
und wenn wir hierin $x$ durch $p_3$ ersetzen:
\weq{8}{(p_2\alpha_1)^2(\alpha_1p_3)=3(A\alpha_1)^2(Ap_3);}
also:
\weq{9}{R=6(pp_1)^2(p_3\alpha_1)(A\alpha_1)^2(Ap_3).}

Damit ist eine erste Reduction von $R$ erzielt. Wir wollen nun weiter das Symbol $p_3$ eliminiren, und bilden dementsprechend die erste
\Folio{100}Ueberschiebung von $p_x^2\alpha_{1x}$ über $\alpha_{1x}$:
\weq{10}{2p_x(p\alpha_1)\alpha_{1x}=3A_x^2(A\alpha_1)=3B_x^2(B\alpha_1).}
Ersetzen wir hierin $x$ durch $A$, so kommt:
\[
2(Ap)(p\alpha_1)(A\alpha_1)=3(AB)^2(B\alpha_1),
\]
und demnach:
\[
R=9(pp_1)^2(A\alpha_1)(AB)^2(B\alpha_1),
\]
oder, weil $\Delta_x^2=(AB)^2A_xB_x$, und demnach $(\Delta\alpha_1)^2=(AB)^2(A\alpha_1)(B\alpha_1)$, so wird:
\[
R=9(pp_1)^2(\Delta\alpha_1)^2.
\]

Da aber nach dem Identitätssatze:
\[
\begin{aligned}
\{(pp_1)(\Delta\alpha_1)\}^2&=\{(p\Delta)(p_1\alpha_1)-(p_1\Delta)(p\alpha_1)\}^2\\
&=2(p\Delta)^2(p_1\alpha_1)^2-2(p\Delta)(p_1\Delta)(p\alpha_1)(p_1\alpha_1),
\end{aligned}
\]
so wird endlich:
\weq{11}{R=18(p\Delta)^2(p_1\alpha_1)^2-18(p\Delta)(p_1\Delta)(p\alpha_1)(p_1\alpha_1).}
Für die beiden Terme rechts können wir nun aber zwei Relationen aufstellen, mit Hilfe deren wir das gewünschte Ziel erreichen. Der erste Term geht nämlich aus $p_y^2\alpha_{1x}$ hervor, wenn wir darin $y$ durch $\Delta$, $x$ durch $p_1$ ersetzen und mit $(\alpha_1p_1)$ multipliciren. Es ist aber
\[
p_y^2\alpha_{1x}=\{p_x^2\alpha_{1x}\}_{y2}+\frac{2}{3}\{(p\alpha_1)p_x\}_y(yx)
\]
nach Formel (VIII) Nr.~\XR{81}, wobei nur $x$ mit $y$ vertauscht ist; und da nach Voraussetzung $p_x^2\alpha_x=B_x^3$, so wird, wenn wir die angegebene Substitution ausführen:
\[
(p\Delta)^2(p_1\alpha_1)^2=(B\Delta)^2(Bp_1)(\alpha_1p_1)+\frac{2}{3}(p\alpha_1)(p_1\alpha_1)(p\Delta)(p_1\Delta).
\]

Hierin ist der erste Term rechts identisch Null, da nach der Theorie der cubischen Formen jedes symbolische Product mit dem Klammerfactor $(B\Delta)^2$ verschwindet. [Vergl. Nr.~\XR{63}, (5) u. Nr.~\XR{145}, (I).] Demnach wird:
\weq{12}{(p\Delta)^2(p_1\alpha_1)^2=\frac{2}{3}(p\alpha_1)(p_1\alpha_1)(p\Delta)(p_1\Delta)}
und dies ist die erste der gesuchten Relationen. Um noch eine zweite zu erhalten, berücksichtigen wir, dass der zweite Term in Gleichung (11) aus $p_y(p\alpha_1)\alpha_{1x}$ hervorgeht, wenn wir darin $y$ durch $\Delta$, $x$ durch $p_1$ ersetzen und mit $(p_1\Delta)$ multipliciren. Es ist aber
\[
(p\alpha_1)p_y\alpha_{1x}=\{(p\alpha_1)p_x\alpha_{1x}\}_y+\frac{1}{2}\{(p\alpha_1)^2(yx)\}
\]
nach Formel (VIII) Nr.~\XR{81}, und weil nach Gleichung (10) die Form $(p\alpha_1)p_x\alpha_{1x}$ gleich $\frac{3}{2}(B\alpha_1)B_x^2$ ist, so wird nach Ausführung der Substitution
\[
\FolioM{101}-(p_1\Delta)(p\alpha_1)(p\Delta)(p_1\alpha_1) = \frac{3}{2}(B\alpha_1)(B\Delta)(Bp_1)(p_1\Delta) - \frac{1}{2}(p\alpha_1)^2(p_1\Delta)^2,
\]
oder, wenn wir für den zweiten Term rechts seinen Werth aus (12)
substituiren:
\weq{13}{(p\alpha_1)(p_1\alpha_1)(p\Delta)(p_1\Delta) = -\frac{9}{4}(B\alpha_1)(B\Delta)(Bp_1)(p_1\Delta).}

Die rechte Seite dieser Gleichung erhält man aus der Reihenentwicklung
\[
\alpha_{1x}p_{1x}p_{1y} = \{\alpha_{1x}p_{1x}^2\}_y + \frac{1}{2}\{(\alpha_1p_1)p_{1x}\}(xy),
\]
wenn man darin $x$ durch $B$, $y$ durch $\Delta$ ersetzt und mit $(B\Delta)$ multiplicirt. Berücksichtigt man noch, dass $p_{1x}^2\alpha_{1x} = C_x^3 = \varphi$, so ergiebt sich:
\[
(B\alpha_1)(Bp_1)(p_1\Delta)(B\Delta) = (BC)^2(B\Delta)(C\Delta) - \frac{1}{2}(B\Delta)^2(\alpha_1p_1)(p_1B).
\]

Hierbei verschwindet wieder der zweite Term rechts wegen $(B\Delta)^2$; substituirt man den sich so für die linke Seite ergebenden Werth $(BC)^2(B\Delta)(C\Delta)$, der nichts anderes ist als $(\Delta,\Delta)^2$, in (13), so kommt als zweite Relation:
\weq{14}{(p\alpha_1)(p_1\alpha_1)(p\Delta)(p_1\Delta) = -\frac{9}{4}(\Delta,\Delta)^2,}
also wegen (12):
\[
(p\Delta)^2(p_1\alpha_1)^2 = -\frac{3}{2}(\Delta,\Delta)^2,
\]
und demnach wegen (11):
\weq{15}{R = +\frac{27}{2}(\Delta,\Delta)^2 = (\alpha_1\alpha_2)^2(\alpha_1\alpha_3)^2(\alpha_2\alpha_3)^2,}
womit unsere Aufgabe erledigt ist.

\Art{95}{95}{95. Allgemeiner Fall}\textit{Allgemeiner Fall.} Schon dieses einfache Beispiel zeigt, dass die Aufgabe, eine in symmetrischen Functionen der Wurzeldifferenzen gegebene Covariante direct in ein symbolisches Product umzuformen, complicirter Natur ist. Noch ungleich schwieriger gestalten sich die Verhältnisse in allgemeineren Fällen. Indess wollen wir doch — theoretisch wenigstens — diese Frage erledigen, die auch anderweitig von Interesse ist. Es sei:
\[
Q = \sum \overline{Q}
\]
die gegebene Covariante der Form $(n+1)^{\text{ten}}$ Grades in $x$
\[
\varphi = \alpha_{1x}\cdot\alpha_{2x}\cdot\alpha_{3x}\cdots\alpha_{n+1,x} = A_x^{n+1} = B_x^{n+1} = \text{etc.}
\]
Dabei ist jedes Glied $\overline{Q}$ der Summe rechts ein Product von der Gestalt
\[
\overline{Q} = (\alpha_i\alpha_k)^{\lambda_1}(\alpha_i\alpha_\mu)^{\lambda_2}\cdots\alpha_{ix}^{\lambda_1}\alpha_{kx}^{\lambda_2}\alpha_{\mu x}^{\lambda_3}\cdots,
\]
wo jede Wurzel $\alpha_i$ in demselben Grad auftritt. Irgend eines der Glieder
\Folio{102}$\overline{Q}$ wollen wir als Repräsentant herausgreifen, an dem die Umformung gezeigt werden soll. Die Aufgabe ist alsdann, in $\overline{Q}$ successive durch Einführung von immer mehr und mehr Symbolen $A, B, C\ldots$ die Grössen $\alpha_i$ zu verdrängen. Hiezu benutzen wir wie im Beispiel die Hilfsform $n^{\text{ten}}$ Grades
\[
p = \alpha_{2x}\alpha_{3x}\alpha_{4x}\cdots\alpha_{n+1,x} = a_x^n = b_x^n = \text{etc.},
\]
welche sich von $\varphi$ nur um den Factor $\alpha_{1x}$ unterscheidet. Denken wir uns nun einen Augenblick in $Q = \sum \overline{Q}$ die Wurzel $\alpha_1$ durch $y$ ersetzt, so ist die entstehende Form jedenfalls Covariante von $p$, und wir können annehmen, dass wir die Aufgabe, die wir für Formen $(n+1)^{\text{ten}}$ Grades lösen wollen, für Formen $n^{\text{ten}}$ Grades bereits erledigt haben, dass es uns also möglich ist, alle in symmetrischen Functionen der Wurzeln gegebenen Covarianten der Form niedrigeren Grades $p = p_x^n$ durch die Symbole $a, b, c\cdots$ von $p$ darzustellen. Ersetzen wir alsdann wiederum $y$ durch $\alpha_1$, so ist nunmehr $Q = \sum \overline{Q}$ ausgedrückt in $\alpha_1$ und Symbolen $a, b, c$, d.\,h. $Q$ ist dargestellt als simultane Covariante der Formen $\alpha_{1x}$ und $p_x^n$. Die eben gemachte Annahme ist erlaubt, denn für Formen ersten Grades können wir sie jederzeit sofort realisiren.

\Art{96}{96}{96. Darstellung einer in den Wurzeln von φ = Ax\^{}m ausgedrückten Covariante durch ein symbolisches Product}Es handelt sich nun darum, vermöge der Identität
\weq{1}{A_x^{n+1} = a_x^n \cdot \alpha_{1x}}
die Symbole $a, b, c$ durch Symbole $A$ zu ersetzen und damit die Grösse $\alpha_1$ von selbst successive zu eliminiren. Zu dem Zwecke stellen wir zunächst nach dem in Nr.~\XR{46} gegebenen Satze den Repräsentanten $\overline{Q}$ durch eine Summe von Ueberschiebungen dar
\weq{2}{\overline{Q} = \sum (L,\,M)^\nu,}
wobei die Formen $L$ nur $\alpha_1$ und das Symbol $a$ enthalten, also die Gestalt
\weq{3}{L = (a\alpha_1)^k a_x^{n-k} \alpha_{1x}^\varrho}
besitzen, während die Formen $M$ irgend welche Covarianten von $p$ mit den Symbolen $b, c, d,\ldots$ bedeuten. Besitzt nun $L$ wirklich Factoren erster Art $\alpha_{1x}$, ist also $\varrho > 0$, so ergiebt sich durch $k$ malige successive Ueberschiebung von (1) über $\alpha_{1x}$:
\weq{4}{(n-k+1)(a\alpha_1)^k a_x^{n-k} \alpha_{1x} = (n+1)(A\alpha_1)^k A_x^{n-k+1},}
oder, wenn wir mit $\alpha_{1x}^{\varrho-1}$ multipliciren und mit (3) compariren:
\[
L = \frac{n+1}{n-k+1}(A\alpha_1)^k A_x^{n-k+1}\alpha_{1x}^{\varrho-1}.
\]

\Folio{103}Dies ist eine \gesperrt{erste} Reductionsformel für alle jene Glieder der Gleichung (2), welche durch Ueberschiebung von Formen $L$ entstehen, die Factoren erster Art $\alpha_{1x}$ besitzen. Durch sie wird der Exponent von $\alpha_{1x}^\varrho$ um 1 vermindert und gleichzeitig das Symbol $A$ an Stelle von $a$ eingeführt. Besitzt dagegen eine solche Form $L$ keine Factoren erster Art $\alpha_{1x}$, in welchem Falle wir sie einstweilen \gesperrt{\Example{58}normirte} Formen $L$ nennen wollen, so kann für sie die Formel (4) nicht Reductionsformel sein; wir werden diese normirten Formen $L$ später reduciren. Alle Glieder $G_i$ der Summe (2) dagegen, welche durch Formel (4) reducirbar waren, können wir nun wieder nach dem schon einmal citirten Satze in Nr.~\XR{46} darstellen in der Gestalt:
\[
G_i = \sum (\bar Q_1,\, A_x^{n+1}),
\]
wobei nun mit $\bar Q_1$ wieder simultane Covarianten vom Typus $\overline{Q}$ bezeichnet sind, deren $L$ jedoch einen Factor $\alpha_{1x}$ weniger enthalten und auch niedrigeren Grades in den Coefficienten von $p$ sind. Diese Formen $\bar Q_1$ reduciren wir alsdann in der gleichen Weise wie die $\overline{Q}$ und indem wir diesen Process immer von Neuem wiederholen, werden dabei in die bezeichneten Glieder immer und mehr Symbole $A, B, C,\ldots$ eingeführt, während gleichzeitig ihr Grad sich successive reducirt, bis schliesslich überhaupt keine Factoren erster Art $\alpha_{1x}$ in den sich immer neuerdings ergebenden Formen $L$ auftreten.

\Art{97}{97}{97. Darstellung einer in den Wurzeln von φ = Ax\^{}m ausgedrückten Covariante durch ein symbolisches Product}Die weitere Reduction fällt alsdann zusammen mit der Reduction jener Glieder in (2), die aus normirten Formen $L$ durch Ueberschiebung gebildet werden können. Für diese ergiebt sich die Reduction auf folgende Weise. Wir stellen zunächst den Repräsentanten $\overline{Q}$, wenn in ihm bereits Symbole $A, B, C\ldots$ auftreten sollten, als Summe von Ueberschiebungen dar, gebildet von Formen $\bar Q_1$, welche nur $\alpha_1$ und Symbole $a, b, c\ldots$ enthalten, über Covarianten von $\varphi = A_x^{n+1}$. In den Formen $\bar Q_1$ trennen wir alsdann wieder $\alpha_1$ und die Symbole $a, b, c, \ldots$ in zwei Gruppen: eine erste, welche $\alpha_1$ und die Symbole $a$ und $b$ umfasst, eine zweite für die noch übrigen Symbole $c, d, e,\ldots$. Dann lässt sich $\bar Q_1$ in der Gestalt darstellen:
\[
\bar Q_1 = \sum (N,\, R)^\nu,
\]
wo nun die Formen $N$ vom Typus
\[
N = (ab)^\mu (a\alpha_1)^k a_x^{n-k-\mu} b^{n-\mu}, \quad k > 1
\]
sind, während die Formen $R$ irgend welche Covarianten von $p$ bedeuten. Wie wir nun oben eine Reductionsformel für die Formen $L$ gegeben haben, so entwickeln wir jetzt eine solche für $N$. Die Form $N$
\Folio{104}geht nämlich bis auf den Factor $(-1)^{\mu+1}$ aus $b_y\alpha_{1y}b_x^{n-\mu}$ hervor, wenn wir darin $y$ durch $a$ ersetzen und mit $(a\alpha_1)^{k-1}a_x^{n-k-\mu}$ multipliciren. Nun ist aber nach (VIII) Nr.~\XR{81}
\[
b_y^\mu \alpha_{1y} b_x^{n-\mu} = \{b_x^n \alpha_{1x}\}_{y^{\mu+1}} + \frac{n-\mu}{n+1}(b\alpha_1)(xy)b_x^{n-\mu-1}b_y^\mu.
\]
Ersetzen wir darin die erste Elementarcovariante durch ihr Symbol $A_x^{n+1}$ nach (1) Nr.~\XR{96} und führen die Substitution aus, so kommt:
\[
\begin{aligned}
(-1)^{\mu+1} N &= (Aa)^{\mu+1}(a\alpha_1)^{k-1} A_x^{n-\mu} a_x^{n-k-\mu} \\
&\quad - \frac{n-\mu}{n+1}(b\alpha_1)(a\alpha_1)^{k-1}(ba)^\mu b_x^{n-\mu-1} a_x^{n-k-\mu+1}.
\end{aligned}
\]

Das erste Glied rechts besitzt einen Factor $(a\alpha_1)$ weniger als $N$ und statt des Symboles $b$ das Symbol $A$, ist also reducirt gegenüber der Form $N$. Nicht aber das zweite Glied rechts, das eher complicirter genannt werden muss. Indess geht dieses zweite Glied, das wir, vom Factor $-\frac{n-\mu}{n+1}$ abgesehen, mit $N_1$ bezeichnen wollen, aus $(a\alpha)^{k-1} a_y^\mu a_x^{n-k-\mu+1}\alpha_y$ hervor, wenn wir darin $y$ durch $b$ ersetzen und mit $b_x^{n-\mu-1}$ multipliciren. Es ist aber nach (VIII) Nr.~\XR{81}
\[
\begin{aligned}
(a\alpha_1)^{k-1} a_y^\mu \alpha_{1y} a_x^{n-k-\mu+1} &= \{(a\alpha_1)^{k-1} a_x^{n-k+1} a_{1x}\}_{y^{\mu+1}}\\
&\quad + \frac{n-k-\mu+1}{n-k+3}(a\alpha_1)^k a_y^\mu a_x^{n-k-\mu}(xy).
\end{aligned}
\]

Ersetzen wir darin die erste Elementarcovariante vermöge der Gleichung (4) durch $\frac{n+1}{n-k}(A\alpha_1)^{k-1}A_x^{n-k}$ und führen alsdann die Substitution aus, so geht die linke Seite über in $N_1$ und das zweite Glied rechts in $N$. Schaffen wir dieses Glied auf die linke Seite, so kommt:
\weq{1}{(-1)^{\mu+1} N_1 - \frac{n-k-\mu+1}{n-k+3} N = \frac{n+1}{n-k}(A\alpha_1)^{k-1}(Ab)^{\mu+1} b_x^{n-\mu-1} A_x^{n-k-\mu}.}
Hiezu hatten wir:
\weq{2}{(-1)^{\mu+1} N - \frac{n-\mu}{n+1} N_1 = (Ab)^{\mu+1}(b\alpha_1)^{k-1} A_x^{n-\mu} b_x^{n-k-\mu},}
und diese beiden Gleichungen zusammen liefern in der That eine Reduction für die Formen $N$ und $N_1$. Durch fortgesetzte Wiederholung dieses Verfahrens wird hierdurch successive nicht nur die Anzahl der Klammerfactoren, welche $\alpha_1$ enthalten, vermindert, sondern auch die Anzahl der Symbole $a, b, c,\ldots$.

Diese beiden Reductionsformeln (1) und (2) führen so endlich neben Gliedern, die bereits völlig in den Symbolen $A, B, C,\ldots$ dargestellt sind, auf Glieder, die ausser den Symbolen $A, B, C,\ldots$
\Folio{105}nur mehr ein Symbol $a$ und \gesperrt{einmal} die Wurzel $\alpha_1$ enthalten, die
also entstanden gedacht werden können durch Ueberschiebung von
Formen
\weq{3}{L = (a\alpha_1)\,a_x^{n-1}}
mit symbolischen Producten in den Symbolen $A, B, C, \dots$ Auf sie
lassen sich Gleichungen (1) und (2) nicht mehr anwenden, da dieselben
die gleichzeitige Anwesenheit von mindestens zwei Symbolen
$a$ und $b$ voraussetzen. Allein diese Glieder verschwinden (vergl.
auch das Beispiel) identisch. Um dies theoretisch einzusehen, denke man
sich nur auch die übrigen Glieder $\bar Q$ in derselben Weise wie den
Repräsentanten $\bar Q$ behandelt. Dann scheidet sich schliesslich die
Covariante
\[
Q = \sum \bar Q
\]
in zwei Theile, deren erster nur mehr symbolische Producte in $A, B, C$
enthält und also für sich symmetrisch in den Wurzeln $\alpha_i$, und deren
zweiter Theil alle Ueberschiebungen mit den Formen $L$ vom Typus
(3) enthält. Da aber $Q$ selbst symmetrisch ist, so muss dieser Theil
ebenfalls für sich symmetrisch in den Wurzeln $\alpha_i$ sein, und kann also
seinen Werth nicht ändern bei Vertauschungen zweier Wurzeln. Ersetzen
wir nun in diesem Theile
\[
\sum (L, M)^\nu = \sum \big((a\alpha_1)\,a_x^{n-1}, M\big)^\nu
\]
$a_x^n$ durch seinen Wert $\alpha_{2x}\,\alpha_{3x}\,\alpha_{4x}\cdots\alpha_{n+1\,x}$, so kommt:
\[
\sum (L, M)^\nu = \sum \Big( \sum (\alpha_2\alpha_1)\,\alpha_{3x}\,\alpha_{4x}\cdots, M \Big)^\nu.
\]

Die rechte Seite ändert aber ihren Werth, wenn man $\alpha_2$ mit $\alpha_1$
vertauscht, d.\,h. sie kann nur eine verschwindende symmetrische
Function sein. Wir werden im dritten Bande eine Erweiterung der hier
gegebenen Entwicklungen auf \Example{81}ternäre Formen kennen lernen.

\Art{98}{98}{98. Ueber Covarianten dritten Grades in den Coefficienten einer Form f = ax\^{}n}\textit{Ueber Covarianten dritten Grades in den Coefficienten einer
Form $f = a_x^n$.} Schon in dem ersten Paragraphen dieser Vorlesungen
haben wir gezeigt, dass ein symbolisches Product, dessen zumeist
auftretender Klammerfactor $(ab)^{2\mu-1}$ ist, sich stets durch eine Summe
anderer Producte darstellen lässt, die den Factor $(ab)^{2\mu}$ besitzen. Es
ist nun aber sehr bemerkenswerth, dass es auch eine Reihe symbolischer
Producte mit dem Factor $(ab)^{2\mu}$ giebt, welche in eine Summe
von andern Producten entwickelt werden können, die durchwegs
mindestens $(ab)^{2\mu+2}$ als Factor enthalten. Zu diesen gehören unter
andern alle geraden Ueberschiebungen:
\[
U = \big((f,f)^{2\mu}, f\big)^{2\mu+\varrho} = \big((ab)^{2\mu}\,a_x^{n-2\mu}\,b_x^{n-2\mu},\, c_x^n\big)^{2\mu+\varrho}, \]
\Folio{106}wenn $\varrho \geqq 0$, $\mu \leqq \tfrac{n}{4}$ ist. Nur in einem besondern Falle, wenn
nämlich $n = 4\mu$ und $\varrho = 2\mu$ ist, wird diese Entwicklung unmöglich. Die
Ueberschiebung $U$ ist dann eine Invariante $j = (ab)^{2\mu}(ac)^{2\mu}(bc)^{2\mu}$.
Indem wir nun die Möglichkeit der erwähnten Entwicklungen von $U$
im allgemeinen Falle darthun, ergiebt sich alsdann der etwas allgemeinere
Satz:
\begin{quote}
\glqq Symbolische Producte mit dem Factor $(ab)^{2\mu}(ac)^{2\mu}$ lassen
sich stets — von etwaigen Gliedern mit dem Factor
\[
j = (ab)^{2\mu}(ac)^{2\mu}(bc)^{2\mu}
\]
abgesehen — in eine Summe anderer Producte entwickeln,
welche mindestens den Factor $(ab)^{2\mu+2}$ besitzen.\grqq{}
\end{quote}

Der Beweis lässt sich folgendermassen durch Reihenentwicklung
führen. Das erste Glied der Ueberschiebung $U$ ist
\[
G_0 = (ab)^{2\mu}(ac)^{2\mu+\varrho}\,a_x^{n-4\mu-\varrho}\,b_x^{n-2\mu}\,c_x^{n-2\mu-\varrho}.
\]
Es entsteht aus dem Polarengliede: $(ab)^{2\mu}\,a_y^{2\mu+\varrho}\,a_x^{n-4\mu-\varrho}\,b_x^{n-2\mu}$
durch die Substitution $y_1 = c_2$, $y_2 = -c_1$; entwickeln wir aber
dasselbe in Reihe (VIII), so kommt:
\[
\begin{aligned}
\bar G_0 &= (ab)^{2\mu}\,a_y^{2\mu+\varrho}\,a_x^{n-4\mu-\varrho}\,b_x^{n-2\mu} \\
&= (f,f)^{2\mu}_{y^{2\mu+\varrho}} + \text{Const.}\times (f,f)^{2\mu+1}_{y^{2\mu+\varrho-1}}(yx) + \cdots,
\end{aligned}
\]
oder, weil rechts alle ungeraden Elementarcovarianten verschwinden:
\[
\bar G_0 = (f,f)^{2\mu}_{y^{2\mu+\varrho}} + \text{Const.}\times (f,f)^{2\mu+2}_{y^{2\mu+\varrho-2}}(yx)^2 + \cdots
\]

Jedes Glied rechts, vom ersten abgesehen, enthält den Factor
$(ab)^{2\mu+2}$, der auch erhalten bleibt, wenn wir nun $y_1$ durch $+c_2$ und
$y_2$ durch $-c_1$ ersetzen und mit $c_x^{n-2\mu-\varrho}$ multipliciren. Mit Rücksicht
auf den in Nr.~\XR{43} erläuterten Modulbegriff können wir daher nach
ausgeführter Substitution diese letzte Gleichung schreiben:
\[
(ab)^{2\mu}(ac)^{2\mu+\varrho}\,a_x^{n-4\mu-\varrho}\,b_x^{n-2\mu}\,c_x^{n-2\mu-\varrho}
\equiv \text{Const.}\times \big((f,f)^{2\mu}, f\big)^{2\mu+\varrho}\ \mathrm{mod.}\ (ab)^{2\mu+2}.
\]

Ist nun $\varrho > 0$, also mindestens gleich 1, so enthält nach dem in
Nr.~\XR{11} gegebenen Satze auch das Glied links den Factor $(ab)^{2\mu+2}$, und
wir haben demnach als erstes Resultat:
\weq{I}{\big((f,f)^{2\mu}, f\big)^{2\mu+\varrho} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \quad \mu < \dfrac{n}{4}, \quad \varrho > 0.}

Diese Gleichung gilt aber auch noch, wenn $\varrho = 0$, so lange nur
$n > 4\mu$, etwa $n = 4\mu + \lambda$. Zum Beweise gehen wir alsdann vom
symbolischen Producte $(ab)^{2\mu-1}\,a_y^{n-2\mu+1}\,b_x^{n-2\mu+1} = (ab)^{2\mu-1}\,a_y^{2\mu+\lambda+1}\,b_x^{2\mu+\lambda+1}$
\Folio{107}aus, und entwickeln dasselbe in Reihe (VIII). Dabei verschwinden
rechts wiederum alle ungeraden Ueberschiebungen, während die Elementarcovarianten
$(f,f)^{2\mu+2k}$, $k > 0$, von 0 verschieden sind.
Ersetzen wir alsdann wiederum $y_1$ durch $c_2$, $y_2$ durch $-c_1$ und multipliciren
mit $c_x^{n-2\mu-1}$, so kommt:
\[
(ab)^{2\mu-1}(ac)^{2\mu+\lambda+1}\,b_x^{2\mu+\lambda+1}\,c_x^{n-2\mu-1}
\equiv \text{Const.}\times \big((f,f)^{2\mu}, f\big)^{2\mu}\ \mathrm{mod.}\ (ab)^{2\mu+2},
\]
oder, weil das Glied links wegen $(ac)^{2\mu+1}$ selbst $\equiv\ \mathrm{mod.}\ (ab)^{2\mu+2}$, so ist:
\weq{II}{\big((f,f)^{2\mu}, f\big)^{2\mu} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \quad \mu < \dfrac{n}{4}.}

Diese Gleichung gilt auch, wenn $n = 4\mu$, also $\lambda = 0$ ist. Es
fragt sich jetzt nur noch, besteht auch Gleichung (I) für $n = 4\mu$.
In diesem Falle tritt alsdann kein Factor $(ac)^{2\mu+\varrho}$ neben $(ab)^{2\mu}$ auf,
und wir können, um dies zu entscheiden, nicht mehr von dem dort
benutzten Gliede $\bar G_0$ ausgehen. Wir benutzen vielmehr nun das symbolische
Product:
\[
P = (ab)^{2\mu-1}(ac)^{2\mu+1}(bc)^\varrho\,b_x^{2\mu-1-\varrho}\,c_x^{2\mu-1-\varrho},
\]
welches aus dem Polarengliede $\overline{\overline{G}}_0 = (ab)^{2\mu-1}\,a_y^{2\mu+1}\,b_y^\varrho\,b_x^{2\mu+1-\varrho}$ für $y_1 = c_2$,
$y_2 = -c_1$ hervorgeht. Die Reihenentwicklung liefert:
\[
\begin{aligned}
\overline{\overline{G}}_0 &= (f,f)^{2\mu-1}_{y^{2\mu+\varrho+1}} + \text{Const.}\,(f,f)^{2\mu}_{y^{2\mu+\varrho}}(yx) \\
&\qquad + \text{Const.}\times (f,f)^{2\mu+1}_{y^{2\mu+\varrho-1}}(yx)^2 + \cdots
\end{aligned}
\]

Hieraus entsteht nach ausgeführter Substitution:
\[
(ab)^{2\mu-1}(ac)^{2\mu+1}(bc)^\varrho\,b_x^{2\mu-1-\varrho}\,c_x^{2\mu-1-\varrho}
\equiv \text{C.}\,\big((f,f)^{2\mu}, f\big)^{2\mu+\varrho}\ \mathrm{mod.}\ (ab)^{2\mu+2}.
\]

Diese Gleichung besteht, so lange $\varrho \leqq 2\mu - 1$ und demnach hat
man unter dieser Bedingung immer:
\weq{III}{\big((f,f)^{2\mu}, f\big)^{2\mu+\varrho} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \quad n = 4\mu.}

Ist aber $\varrho = 2\mu$, so existirt kein symbolisches Product $P$, in
diesem Falle ist aber $\big((f,f)^{2\mu}, f\big)^{4\mu}$ die Invariante $j$, die sich somit
in kein anderes symbolisches Product umformen lässt. Nehmen wir
nun diese Invariante aber mit unter die Moduln auf, so können wir
die drei Gleichungen (I), (II), (III) in eine zusammenfassen:
\weq{IV}{U = \big((f,f)^{2\mu}, f\big)^{2\mu+\varrho} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \; j,}
wobei nun $n \geqq 4\mu$, und $\varrho \leqq 2\mu$ sein kann.

Nun besitzt jede Ueberschiebung $U$ ein Glied
\[
G = (ab)^{2\mu}(ac)^{2\mu}\cdot Q,
\]
wo $Q$ die übrigen symbolischen Factoren enthält. Anderntheils ist
nach Nr.~\XR{44} jedes Glied von $U$ durch $U$ selbst und Ueberschiebungen
\Folio{108}von Formen darstellbar, die aus $(f,f)^{2\mu} = (ab)^{2\mu}\,a_x^{n-2\mu}\,b_x^{n-2\mu}$, oder
$f = c_x^n$ durch Faltung entstehen. Die Faltung von $c_x^n$ liefert aber 0,
die von $(f,f)^{2\mu}$ einen weitern Klammerfactor $(ab)$. Demnach ist:
\[
G - U \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2},
\]
oder, weil $U$ selbst $\equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}$, $j$,
\[
G \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \; j.
\]
Alle symbolischen Producte aber mit dem Factor $(ab)^{2\mu}(ac)^{2\mu}$ kann
man sich aus $G$ durch Faltung mit anderen Formen entstanden denken.
Daher können wir schliesslich behaupten:
\[
(ab)^{2\mu}(ac)^{2\mu}\cdot R \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \; j,
\]
wo nun $R$ ein Product von irgend welchen symbolischen Factoren ist.
Der Eingangs aufgestellte Satz ist sonach bewiesen. Symbolische
Producte $G$ dieser Art liefern insbesondere die Ueberschiebungen
$\big((f,f)^{2\mu}, (f,f)^{2\mu}\big)^{2\mu}$; und demnach ist:
\[
U_1 = \big((f,f)^{2\mu}, (f,f)^{2\mu}\big)^{2\mu} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \; j,
\]
da wie vorhin so auch hier $G - U_1 \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}$ ist.

\Art{99}{99}{99. Ueber die Cayley'sche respective Bézout'sche Methode der Discriminantenbildung}\textit{Ueber die Cayley'sche respective Bézout'sche Methode der
Discriminantenbildung.} Die Discriminante einer Form $n^{\text{ten}}$ Grades ist
bekanntlich (vergl. auch Bd. I Nr.~173) bis auf einen Zahlenfactor gleich
der Resultante der beiden ersten Differentialquotienten der Form.
Anstatt aber die Resultante aus diesen beiden Formen $(n-1)^{\text{ten}}$ Grades
direct zu bilden, wie dies Sylvester gethan hat, reducirten Bézout und
Cayley die zwei Gleichungen $(n-1)^{\text{ten}}$ Grades auf $(n-1)$ Gleichungen
$(n-2)^{\text{ten}}$ Grades und erniedrigten so wesentlich den Grad der Eliminationsdeterminante.
(Vergl. Bd. I Nr.~150--152.) Wir wollen nun auch auf
symbolischem Wege diese Reduction vornehmen, um später bei der
Discriminantenbildung von Formen vierten, fünften und sechsten
Grades davon Gebrauch zu machen.

Angenommen die gegebene Form $f = a_x^n$ habe die Doppelwurzel
$\alpha$, dann verschwindet sowohl $f$, als auch $f_1$ und $f_2$ für $x = \alpha$, d.\,h.
es ist:
\begin{gather*}
(a\alpha)^n = 0 \tag{1}\\
(a\alpha)^{n-1}\,a_x = 0. \tag{2}
\end{gather*}

Aus der zweiten dieser Gleichungen folgt noch die dritte:
\weq{3}{(a\alpha)^{n-2}\,a_x^2 = \lambda \alpha^2.}
Denn bildet man die Functionaldeterminante dieser quadratischen
Form $(a\alpha)^{n-1}\,a_x^2 = c_x^2$ mit der linearen Form $\alpha_x$, so kommt:
\[
(c_x^2, \alpha_x) = \big((a\alpha)^{n-2}\,a_x^2, \alpha_x\big) = (a\alpha)^{n-1}\,\alpha_x = 0,
\]
\Folio{109}d.\,h. diese Functionaldeterminante verschwindet identisch. Aus dieser
Identität $(c\alpha)c_x = 0$ ergiebt sich unmittelbar durch Coefficientenvergleichung:
\[
\bar{c}_0\alpha_2 - \bar{c}_1\alpha_1 = 0 \quad \text{und} \quad \bar{c}_1\alpha_2 - \bar{c}_2\alpha_1 = 0,
\]
oder:
\[
\frac{c_1}{c_0} = \frac{\alpha_2}{\alpha_1}, \quad \frac{c_2}{c_0} = \frac{\alpha_2^2}{\alpha_1^2},
\]
und damit die in (3) ausgesprochene Thatsache, dass die quadratische
Form $c_x^2$ proportional ist dem Quadrat der linearen Form $\alpha_x$.

Irgend zwei der drei Gleichungen (1), (2), (3) liefern also die
Bedingungen, dass $\alpha$ eine Doppelwurzel von $f$ ist; insbesondere gehen
aus der Identität (2) zwei Gleichungen $(n-1)^{\text{ten}}$ Grades in $\alpha$ hervor,
die wir nunmehr nach dem Vorgange von Cayley und Bézout auf
$(n-1)$ Gleichungen $(n-2)^{\text{ten}}$ Grades reduciren wollen. Zu dem Zwecke
ersetzen wir in (2) $x$ durch $b$, $\alpha$ durch $y$, multipliciren alsdann mit
$b_x^{n-1}$ und entwickeln die so entstehende Form in die Reihe (VIII).
Da in ihr alle ungeraden Ueberschiebungen verschwinden, so kommt:
\[
(ab)\,a_y^{n-1}b_x^{n-1} = \frac{n-1}{2}(f,f)^2_{y^{n-2}}(yx) + \frac{\left(\dfrac{n-1}{3}\right)^2}{\dbinom{2n-4}{3}}(f,f)^4_{y^{n-4}}(yx)^3 + \cdots
\]

Ersetzen wir hierin wiederum $y$ durch $\alpha$, so verschwindet wegen
(2) die linke Seite dieser Gleichung. Wir dividiren alsdann dieselbe
durch $\alpha_x$ und ersetzen die erste der rechts auftretenden Ueberschiebungen
durch ihr erstes Glied, indem wir uns die Ueberschiebung nach diesem
Glied und niedrigeren Ueberschiebungen entwickelt denken. Die letzteren
vereinigen wir mit den nämlichen ohnehin bereits auf der rechten
Seite vorhandenen entsprechenden Ueberschiebungen, während wir das
erste Glied von $((f,f)^2, \alpha_x^{n-2})^{n-2}$ auf die linke Seite schaffen; so erhalten
 wir:
\[
(ab)^2(a\alpha)^{n-2}b_x^{n-2} = c_0\left((f,f)^4,\alpha_x^{n-4}\right)^{n-4}\alpha_x^2 + c_1\left((f,f)^\sigma,\alpha_x^{n-6}\right)^{n-6}\cdot\alpha_x^4 + \cdots,
\]
wo nun $c_0, c_1, \ldots$ von den obigen Constanten verschieden sind. Diese
letzte Identität repräsentirt aber $(n-1)$ Gleichungen $(n-2)^{\text{ten}}$ Grades
in $\alpha$, und damit ist die gewünschte Reduction bewerkstelligt. Die
Determinante dieser $(n-1)$ homogenen Gleichungen für die $(n-1)$
Unbekannten $\alpha^{n-2}, \alpha^{n-3}, \ldots \alpha^2, \alpha, 1$ verschwindet identisch, und
da sie vom Grade $2(n-1)$ in den Coefficienten ist, so kann sie von
der Discriminante nur um einen numerischen Factor verschieden sein.

\NextFolio{110}\SecMark{Beweis, dass jede In- und Covariante durch ein symbolisches Product darstellbar ist}\GSec{9}{Beweis, dass jede In- und Covariante durch ein symbolisches Product darstellbar ist.}

\Art{100}{100}{100. Formulirung der Aufgabe für eine binäre Form}\textit{Formulirung der Aufgabe für eine binäre Form.} Dass jedes
symbolische Product, sobald es nur die Symbole in geeigneter Zahl
enthält, eine simultane Invariante respective Covariante mehrerer gegebener
 Formen darstellt, haben wir bereits in \S~1 dieses Bandes erkannt. Dies genügte für die bisherigen Untersuchungen. Die nun
folgenden Untersuchungen erheischen aber die Existenz des umgekehrten
 Satzes: Jede Invariante und Covariante einer Form oder eines
simultanen Systemes von Formen ist durch ein symbolisches Product
darstellbar; diesen Satz wollen wir nunmehr auf zwei verschiedenen
Wegen beweisen und nicht nur für binäre Formen, sondern auch für
Formen mit beliebig vielen Veränderlichen. Dabei können wir uns
im Beweise auf Invarianten einer einzigen Form beschränken. Denn
es wird sich einestheils zeigen, dass die Voraussetzung einer simultanen
Invariante mehrerer Formen den Beweis nur quantitativ und nicht
qualitativ ändern würde, und was anderntheils den entsprechenden Beweis
 für Covarianten betrifft, so geht derselbe wegen der Cogredienz
der Symbolreihen $a_2, -a_1; b_2, -b_1;$ etc., mit der Variabelnreihe $x_1,
x_2$ (vergl. Nr.~\XR{4}) unmittelbar aus dem für Invarianten hervor. Ist
nämlich $\Phi$ eine simultane Covariante $m^{\text{ten}}$ Grades in $x$ der Formen
$f, \varphi, \psi, \chi \ldots$, und $g = g_1x_1 + g_2x_2$ irgend eine lineare Form, so ist
die Ueberschiebung $(\Phi, g^m)^m$ eine Invariante. Lässt sich nun diese Invariante
 durch ein symbolisches Product darstellen, so hat auch die
Covariante, die ja aus ihr durch die Substitution $x_1 = -g_2, x_2 = g_1$
wiederum hervorgeht, das analoge symbolische Product zum Repräsentanten.

Es sei nun $i$ eine Invariante $\mu^{\text{ten}}$ Grades in den Coefficienten der
Form
\[
\begin{aligned}
f &= \bar{a}_0x_1^n + \binom{n}{1}\bar{a}_1x_1^{n-1}x_2 + \binom{n}{2}\bar{a}_2x_1^{n-2}x_2^2 + \cdots + \bar{a}_nx_2^n\\
&= a_x^n = b_x^n = c_x^n = \ldots \text{etc.}
\end{aligned}
\]

Durch die Transformation
\[
x_1 = \xi_1y_1 + \eta_1y_2, \quad x_2 = \xi_2y_1 + \eta_2y_2
\]
vom Modul
\[
\Delta = (\xi\eta)
\]
geht diese Form $f$ über in die Form
\[
\begin{aligned}
F &= \bar{A}_0y_1^n + \binom{n}{1}\bar{A}_1y_1^{n-1}y_2 + \binom{n}{2}\bar{A}_2y_1^{n-2}y_2 + \cdots + \bar{A}_ny_2^n\\
&= (a_\xi y_1 + a_\eta y_2)^n = (b_\xi y_1 + b_\eta y_2)^n = \ldots \text{etc.},
\end{aligned}
\]
\Folio{111}und wir wissen (vergl. Nr.~\XR{3}), dass zwischen den transformirten wirklichen
 und symbolischen Coefficienten die analoge Beziehung:
\[
\bar{A}_k = a_\xi^{n-k}a_\eta^k
\]
besteht, wie zwischen den Coefficienten der ursprünglichen Form:
\[
\bar{a}_k = a_1^{n-k}a_2^k.
\]
Besitzt nun die Invariante der ursprünglichen Form $f$ den Ausdruck:
\[
i = \chi(\bar{a}),
\]
so muss gemäss der Definition einer Invariante der aus den Coefficienten
 $\bar{A}$ von $F$ gebildete Ausdruck
\[
J = \chi(\bar{A})
\]
bis auf eine Potenz des Transformationsmoduls dem ursprünglichen
gleich sein, d.\,h. die Bedingung, dass $i$ Invariante, stellt sich dar
durch die Gleichung
\weq{I}{J = i\cdot\Delta^\varrho = i\cdot(\xi\eta)^\varrho.}

Wir stellen nun die Behauptung auf: \glqq Die so definirte Function
\[
i = \chi(a)
\]
ist durch ein symbolisches Product oder eine Summe solcher Producte
darstellbar.\grqq{}

\Art{101}{101}{101. Umformung der Definitionsgleichung (I) einer Invariante}\textit{Umformung der Definitionsgleichung (I) einer Invariante.} Zunächst
 folgt aus der Identität (I), dass $i$ in den Coefficienten $\bar{a}$ homogen
und isobar vom Gewichte $\varrho$ sein muss. (Vergl. Nr.~\XR{8}.) Führt man
daher in diese ganze homogene Function $i$ der Coefficienten $\bar{a}$ die
symbolischen Coefficienten
\[
\bar{a}_k = a_1^{n-k}a_2^k = b_1^{n-k}b_2^k = c_1^{n-k}c_2^k \ldots
\]
ein, so setzt sich $i$ aus einer Summe von Gliedern $G_k$ zusammen,
deren jedes die Form besitzt:
\[
G_k = \lambda_k \cdot a_1^{n-k}a_2^k \cdot b_1^{n-k}b_2^k \cdots r_1^{n-\pi}r_2^\pi \cdot t_1^{n-\pi}t_2^\pi \cdots s_1^{n-\nu}s_2^\nu \cdots \text{etc.}
\]
Hierbei ist $\lambda_k$ ein bestimmter Zahlencoefficient. Ersetzen wir hierin
nun $a_1, b_1, r_1, t_1 \ldots$ etc. durch $a_\xi, b_\xi, r_\xi t_\xi \ldots$ etc. und ebenso $a_2,
b_2, r_2, t_2 \ldots$ etc. durch $a_\eta, b_\eta, r_\eta, t_\eta \ldots$ etc., so erhalten wir das entsprechende
 Glied
\weq{1}{\bar{G}_k = \lambda_k a_\xi^{n-k}a_\eta^k \cdot b_\xi^{n-k}b_\eta^k \cdots r_\xi^{n-\pi}r_\eta^\pi \cdot t_\xi^{n-\pi}t_\eta^\pi \cdots s_\xi^{n-\nu}s_\eta \cdots \text{etc.}}
der Invariante $J$. Es enthält $\varrho$ Factoren, die linear in $\xi$ und ebenso
viele, die linear in $\eta$ sind; daher können wir dasselbe kürzer bezeichnen
 mit
\[
\bar{G}_k = m^\varrho_{k,\xi}\,n^\varrho_{k,\eta}.
\]

\Folio{112}Die Invariante $J$ selbst ist dann dargestellt durch
\weq{2}{J = \sum_1^s \lambda_k m^\varrho_{k,\xi}\cdot n^\varrho_{k,\eta}.}

Die Summe rechts ist eine homogene Function mit zwei Reihen
variabler Parameter $\xi$ und $\eta$, und wir können sie stets symbolisch
durch
\weq{2a}{p^\varrho_\xi q^\varrho_\eta = (\mu_1m_\xi^{(1)} + \mu_2m_\xi^{(2)} + \cdots + \mu_sm_\xi^{(s)})^\varrho(\nu_1n_\eta^{(1)} + \nu_2n_\eta^{(2)} \cdots \nu_sn_\eta^{(s)})^\varrho}

repräsentiren, wenn wir nur die rechts auftretenden numerischen Grössen
$\mu_i$ und $\nu_i$ in Verbindung mit den sich ergebenden Polynomialcoefficienten
 so bestimmen, dass ihre jeweiligen Producte mit den in (2) vorhandenen
 numerischen Grössen $\lambda_k$ übereinstimmen.

Führt man diesen Ausdruck $p^\varrho_\xi q^\varrho_\eta$ für $J$ in die Identität (I) Nr.~\XR{100}
ein, so erhält man:
\weq{II}{p^\varrho_\xi q^\varrho_\eta = i\cdot(\xi\eta)^\varrho.}

An der so umgeformten Identität können wir nun in zweierlei
Weise den gewünschten Beweis erbringen. Einmal indem wir auf die
linke Seite (II) die Reihenentwicklung anwenden, das andere Mal
durch Anwendung des $\Omega$-Processes. Der erste Beweis lässt sich nicht
weiter verallgemeinern, ist aber insofern lehrreicher, als er zeigt, wie
sich direct durch die Reihenentwicklung die symbolische Darstellung
einer Invariante ergiebt. Der zweite Beweis ist dagegen der Erweiterung
 auf ein Gebiet mit beliebig vielen Variabeln fähig.

\Art{102}{102}{102. Erster Beweis}\textit{Erster Beweis.} Wir hatten in Nr.~\XR{81} für eine Form $F$ mit
zwei Reihen cogredienter Variabeln die Reihenentwicklung
\[
F = r_x^m s_y^n = \sum C_{0k}(\overline{rs})^k_{y^{n-k}}(xy)^k
\]
erhalten. Wenden wir dieselbe auf die linke Seite der Identität (II)
an, so kommt:
\weq{III}{p^\varrho_\xi q^\varrho_\eta = \sum_{k=0}^{k=\varrho} \frac{\binom{\varrho}{k}\binom{\varrho}{k}}{\binom{2\varrho-k+1}{k}}(\overline{pq})^k_{\eta^{\varrho-k}}(\xi\eta)^k.}

Diese Reihe ist eindeutig; wenn wir daher den Werth von $p^\varrho_\xi q^\varrho_\eta$
aus (III) in (II) eintragen, so müssen beide Seiten Glied um Glied
übereinstimmen. Da aber rechts alle $\varrho-1$ ersten Glieder verschwinden, so folgt aus
\[
\sum \frac{\binom{\varrho}{k}\binom{\varrho}{k}}{\binom{2\varrho-k+1}{k}}\cdot(\overline{pq})^k_{\eta^{\varrho-k}}(\xi\eta)^k = i\cdot(\xi\eta)^\varrho
\]
direct:
\[
\FolioM{113}\frac{\binom{\varrho}{\varrho}\binom{\varrho}{\varrho}}{\binom{\varrho+1}{\varrho}}\,(\overline{pq})^\varrho\,(\xi\,\eta)^\varrho = i\,(\xi\,\eta)^\varrho,
\]
oder
\[
\frac{1}{\varrho+1}(pq)^\varrho = i.
\]

Die Invariante $i$ stellt sich also zunächst als das symbolische Product $(pq)^\varrho$ dar. Nun ist aber gemäss der Gleichung (2a) Nr.~\XR{101}:
\[
\begin{aligned}
p_1 &= \mu_1 m_1^{(1)} + \mu_2 m_1^{(2)} + \cdots + \mu_s m_1^{(s)}\\
p_2 &= \mu_1 m_2^{(1)} + \mu_2 m_2^{(2)} + \cdots + \mu_s m_2^{(s)}\\
q_1 &= \nu_1 n_1^{(1)} + \nu_2 n_1^{(2)} + \cdots + \nu_s n_1^{(s)}\\
q_2 &= \nu_1 n_2^{(1)} + \nu_2 n_2^{(2)} + \cdots + \nu_s n_2^{(s)}.
\end{aligned}
\]

Ersetzt man daher in $(pq)$ die Grössen $p_1\,p_2\,q_1\,q_2$ durch diese ihre Werthe in $m^{(k)}$ und $n^{(k)}$, so geht $(pq)$ über in $\sum \mu_k \nu_\lambda (mn)$ und demnach wird:
\[
(pq)^\varrho = \left\{\sum \mu_k \nu_\lambda (mn)\right\}^\varrho = \sum c_i \cdot (m_{k_1} n_{\lambda_1})^{\varrho_1} (m_{k_2} n_{\lambda_2})^{\varrho_2} \cdots -,
\]
wobei $\varrho_1 + \varrho_2 + \varrho_3 + \cdots = \varrho$.

Jedes Product in der Summe rechts repräsentirt eine $\varrho^{\text{te}}$ Ueberschiebung je eines Productes von $\varrho$ \gesperrt{linearen} Factoren $a_\xi, b_\xi \ldots$, mit einem Product von $\varrho$ linearen Factoren $a_\eta, b_\eta\ldots$ Eine solche Ueberschiebung ist aber nach Nr.~\XR{38} (I) durch Aggregate von symbolischen Producten darstellbar, und damit auch die Form $(pq)^\varrho = (\varrho + 1) \cdot i$.

\textit{Anmerkung.} Wir haben diesen Beweis geführt für den Fall, dass $i$ eine Invariante von $f$ allein ist. Man erkennt aber, dass die Annahme, $i$ sei simultane Invariante von $f$, $\varphi$, $\psi$ etc., die ganze Beweisführung keineswegs ändern kann, da dieselbe lediglich eine Vermehrung in der Anzahl der Symbole bewirkt, von der der gegebene Beweis aber unabhängig ist. Daher ist auch jede simultane Invariante durch ein symbolisches Product darstellbar.

\Art{103}{103}{103. Zweiter Beweis}\textit{Zweiter Beweis.} Die Form $p_\xi^\varrho q_\eta^\varrho$ ist ebenso wie die Determinante $(\xi\eta)$ eine Form mit zwei Reihen binärer variabler Parameter. Wenden wir nun auf die Identität (II) Nr.~\XR{101} den Process
\[
\Omega(f) = \frac{\partial^2 f}{\partial \xi_1 \partial \eta_2} - \frac{\partial^2 f}{\partial \eta_1 \partial \xi_2}
\]
an, so erhalten wir gemäss der in Nr.~\XR{79} entwickelten Gleichung (II), insofern wir die rechte Seite differentiiren:
\[
\varrho^2 i \Omega(\xi\eta)^\varrho = i \varrho (\varrho + 1) (\xi\eta)^{\varrho - 1},
\]
\Folio{114}und insofern wir die linke Seite dem gleichen Processe unterwerfen:
\[
\begin{aligned}
\varrho^2 \cdot \Omega(p_\xi^\varrho q_\eta^\varrho) &= \varrho^2 p_1 q_2 \cdot p_\xi^{\varrho-1} q_\eta^{\varrho-1} - \varrho^2 p_2 q_1 \cdot p_\xi^{\varrho-1} q_\eta^{\varrho-1}\\
&= \varrho^2 (pq) p_\xi^{\varrho-1} q_\eta^{\varrho-1}.
\end{aligned}
\]

Die Identität (II) geht also über in:
\[
(\varrho + 1) \varrho \cdot (\xi\eta)^{\varrho-1} i = \varrho^2 (pq) p_\xi^{\varrho-1} q_\eta^{\varrho-1}.
\]
Unterwirft man diese neue Identität wiederholt dem gleichen Processe, so kommt:
\[
\begin{aligned}
(\varrho + 1) \varrho \cdot \varrho (\varrho - 1) \cdot (\xi\eta)^{\varrho-2} \cdot i &= \varrho^2 \cdot (\varrho - 1)^2 (pq)^2 p_\xi^{\varrho-2} q_\eta^{\varrho-2}\\
(\varrho + 1) \varrho (\varrho - 1) \cdot \varrho (\varrho - 1) (\varrho - 2) \cdot (\xi\eta)^{\varrho-3} \cdot i &= \varrho^2 (\varrho - 1)^2 (\varrho - 2)^2 (pq)^3 p_\xi^{\varrho-3} q_\eta^{\varrho-3}\\
&\quad \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ .
\end{aligned}
\]
und schliesslich nach $\varrho$ maliger Ausführung des $\Omega$-Processes
\[
(\varrho + 1)!\, \varrho!\, i = (\varrho!)^2 \cdot (pq)^2,
\]
oder
\[
i = \frac{1}{\varrho + 1} (p\varrho)^\varrho,
\]
ein Resultat, das mit dem im vorausgehenden Beweise gewonnenen übereinstimmt.

\Art{104}{104}{104. Verallgemeinerung des zweiten Beweises; vorbereitende Untersuchungen}\textit{Verallgemeinerung des zweiten Beweises; vorbereitende Untersuchungen.} Wie schon erwähnt, lässt sich der zweite Beweis auf ein Gebiet von beliebig vielen Variabeln ausdehnen. Es wird genügen, denselben auf quinäres Gebiet zu erweitern, da Gedankengang und Rechnung, die sich in engster Weise an den ebengeführten Beweis für binäre Formen anschliessen, ganz ebenso im allgemeinen Falle sich gestalten. Sei also
\[
f = a_x^n = (a_1 x_1 + a_2 x_2 + a_3 x_3 + a_4 x_4 + a_5 x_5)^n = b_x^n = \text{etc.}
\]
der symbolische Ausdruck einer ganzen homogenen Form mit fünf Variabeln, und $i = \chi(\bar a)$ sei irgend eine Invariante derselben, dargestellt in den unsymbolischen Coefficienten $\bar a$ von $f$.

Wenden wir auf $f$ die Substitutionen an
\weq{I}{
\left.\begin{aligned}
x_1 &= \xi_1 y_1 + \eta_1 y_2 + \zeta_1 y_3 + \lambda_1 y_4 + \tau_1 y_5\\
x_2 &= \xi_2 y_1 + \eta_2 y_2 + \zeta_2 y_3 + \lambda_2 y_4 + \tau_2 y_5\\
&\quad\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
x_5 &= \xi_5 y_1 + \eta_5 y_2 + \zeta_5 y_3 + \lambda_5 y_4 + \tau_5 y_5
\end{aligned}\right\},
}
so geht die ursprüngliche Function $f$ über in die Form
\[
\begin{aligned}
F &= (y_1 a_\xi + y_2 a_\eta + y_3 a_\zeta + y_4 a_\lambda + y_5 a_\tau) = A_y^n\\
&= B_y^n = C_y^n = \text{etc.}
\end{aligned}
\]

Waren demnach in $f$ die nicht symbolischen Coefficienten $\bar a$ dargestellt durch
\[
\FolioM{115}a_{k\varrho\mu\nu\sigma} = a_1^{n-k} a_2^\varrho a_3^\mu a_4^\nu a_5^\sigma, \quad k = \varrho + \mu + \nu + \sigma,
\]
so ist in der transformirten Form $F$ der entsprechende Coefficient
\[
A_{k\varrho\mu\nu\sigma} = a_\xi^{n-k} a_\eta^\varrho a_\zeta^\mu a_\lambda^\nu a_\tau^\sigma.
\]
Da ferner der Transformationsmodul durch die fünfreihige Determinante
\[
(\xi\eta\zeta\lambda\tau) =
\begin{vmatrix}
\xi_1 & \xi_2 & \xi_3 & \xi_4 & \xi_5\\
\eta_1 & \eta_2 & \eta_3 & \hdotsfor{2}\\
\zeta_1 & \hdotsfor{4}\\
\hdotsfor{5}\\
\tau_1 & \tau_2 & \tau_3 & \ldots & \tau_5
\end{vmatrix}
= \Delta
\]
dargestellt ist, so wird im quinären Gebiete der analytische Ausdruck für die Definition einer Invariante:
\weq{I}{J = i (\xi\eta\zeta\lambda\tau)^\varrho.}
Dabei ist also $i$ genau dieselbe homogene Function in den Symbolreihen $a_1 a_2 \ldots a_5$; $b_1 b_2 \ldots b_5$; $\ldots$ etc., welche $J$ in den Symbolreihen $a_\xi a_\eta a_\zeta a_\lambda a_\tau$; $b_\xi b_\eta b_\zeta b_\lambda b_\tau$; $\ldots$ etc. ist. Jedes einzelne Glied $\bar G_k$ von $J$ ist homogen von der $\varrho^{\text{ten}}$ Dimension jeder der fünf Variabeln $\xi\eta\zeta\lambda\tau$, und wir können es daher wie früher symbolisch darstellen durch
\[
\bar G_k = \lambda_k\, r_\xi^\varrho\, s_\eta^\varrho\, t_\zeta^\varrho\, u_\lambda^\varrho\, v_\tau^\varrho,
\]
wo $\lambda_k$ ein Zahlencoefficient.

Daher lässt sich auch die Summe aller dieser Glieder, d.\,h. die Invariante zunächst durch den symbolischen Ausdruck
\[
J = p_\xi^\varrho\, q_\eta^\varrho\, m_\zeta^\varrho\, n_\lambda^\varrho\, k_\tau^\varrho
\]
wiedergeben. Die Identität (I) kann also auch in der Form geschrieben werden:
\weq{II}{p_\xi^\varrho\, q_\eta^\varrho\, m_\zeta^\varrho\, n_\lambda^\varrho\, k_\tau^\varrho = i (\xi\eta\zeta\lambda\tau)^\varrho.}

\Art{105}{105}{105. Der Ω-Process für eine Form mit beliebig vielen Variabeln}\textit{Der $\Omega$-Process für eine Form mit beliebig vielen Variabeln.} Auf die zuletzt erhaltene Identität wenden wir nunmehr den $\Omega$-Process an. Derselbe lässt sich, von einem Zahlenfactor abgesehen, für fünf Reihen quinärer Variabler symbolisch durch die Determinante
\[
\Omega(f) =
\begin{vmatrix}
\dfrac{\partial f}{\partial \xi_1} & \dfrac{\partial f}{\partial \xi_2} & \dfrac{\partial f}{\partial \xi_3} & \dfrac{\partial f}{\partial \xi_4} & \dfrac{\partial f}{\partial \xi_5}\\[14pt]
\dfrac{\partial f}{\partial \eta_1} & \dfrac{\partial f}{\partial \eta_2} & \hdotsfor{3}\\[9pt]
\hdotsfor{5}\\[6pt]
\hdotsfor{5}\\[9pt]
\dfrac{\partial f}{\partial \tau_1} & \dfrac{\partial f}{\partial \tau_2} & \dfrac{\partial f}{\partial \tau_3} & \ldots & \dfrac{\partial f}{\partial \tau_5}
\end{vmatrix}
\]
\Folio{116}darstellen, analog wie wir ihn für Formen mit zwei Reihen binärer Variabler durch
\[
\Omega(f) =
\begin{vmatrix}
\dfrac{\partial f}{\partial \xi_1} & \dfrac{\partial f}{\partial \xi_2}\\[14pt]
\dfrac{\partial f}{\partial \eta_1} & \dfrac{\partial f}{\partial \eta_2}
\end{vmatrix}
\]
charakterisiren konnten. Dabei ist wie hier ein Determinantenglied nicht als Product von fünf ersten Differentialquotienten aufzufassen, sondern als ein einziger fünfter partieller Differentialquotient. Es fragt sich nun, in welcher Weise verändert sich die Identität (II), wenn wir die beiden Seiten derselben dem so definirten Processe $\Omega$ unterwerfen. Wir erledigen die Frage schrittweise. Zu dem Zwecke unterwerfen wir die Identität (II) zunächst den Operationen $\dfrac{\partial^2}{\partial \xi_1 \partial \eta_2}$ und $\dfrac{\partial^2}{\partial \xi_2 \partial \eta_1}$, indem wir uns alle übrigen Variabeln constant denken.

Aus der linken Seite erhalten wir durch die erste Operation:
\weq{1}{\frac{\partial^2}{\partial \xi_1 \partial \eta_2} (J_{\xi\eta}) = \varrho^2 \cdot p_\xi^{\varrho-1} q_\eta^{\varrho-1}\, m_\zeta^\varrho n_\lambda^\varrho k_\tau^\varrho \cdot p_1 q_2;}
die rechte Seite aber geht, abgesehen vom Factor $i$, über in
\[
\frac{\partial^2}{\partial \xi_1 \partial \eta_2} (\xi\eta\zeta\lambda\tau)^\varrho = \frac{\partial\left[\varrho \cdot \Delta^{\varrho-1} \cdot \dfrac{\partial \Delta}{\partial \xi_1}\right]}{\partial \eta_2},
\]
also
\weq{2}{\frac{\partial^2 (\Delta^\varrho)}{\partial \xi_1 \partial \eta_2} = \varrho \cdot (\varrho - 1) \cdot \Delta^{\varrho-2} \cdot \frac{\partial \Delta}{\partial \xi_1} \cdot \frac{\partial \Delta}{\partial \eta_2} + \varphi \cdot \Delta^{\varrho-1} \cdot \frac{\partial^2 \Delta}{\partial \xi_1 \partial \eta_2}.
}

Ganz ebenso liefert die Differentiation
\weq{3}{\frac{\partial^2 (\Delta^\varrho)}{\partial \xi_2 \partial \eta_1} = \varrho (\varrho - 1) \Delta^{\varrho-2} \cdot \frac{\partial \Delta}{\partial \xi_2} \cdot \frac{\partial \Delta}{\partial \eta_1} + \varrho \cdot \Delta^{\varrho-1} \cdot \frac{\partial^2 \Delta}{\partial \xi_2 \partial \eta_1},}
während die gleiche Operation auf der linken Seite ausgeführt, das Resultat:
\weq{4}{\frac{\partial^2 (J_{\xi\eta})}{\partial \xi_2 \partial \eta_1} = \varrho^2 \cdot p_\xi^{\varrho-1} \cdot q_\eta^{\varrho-1}\, m_\zeta^\varrho n_\lambda^\varrho k_\tau^\varrho \cdot p_2 q_1}
ergiebt. Subtrahirt man nun die vierte von der ersten Gleichung, so erhält man:
\weq{5}{\Omega(J_{\xi\eta}) = \varrho^2 p_\xi^{\varrho-1} q_\eta^{\varrho-1} m_\zeta^\varrho n_\lambda^\varrho k_\tau^\varrho (p_1 q_2 - q_1 p_2).}
Subtrahirt man ebenso die dritte Gleichung von der zweiten, so kommt
\weq{6}{\begin{aligned}
\Omega(\Delta^\varrho) &= \varrho (\varrho - 1) \Delta^{\varrho-2} \cdot \left\{\frac{\partial \Delta}{\partial \xi_1} \cdot \frac{\partial \Delta}{\partial \eta_2} - \frac{\partial \Delta}{\partial \xi_2} \cdot \frac{\partial \Delta}{\partial \eta_1}\right\}\\
&\quad + \varrho \cdot \Delta^{\varrho-1} \left\{\frac{\partial^2 \Delta}{\partial \xi_1 \partial \eta_2} - \frac{\partial^2 \Delta}{\partial \xi_2 \partial \eta_1}\right\}.
\end{aligned}}
\Folio{117}Nun sind aber $\dfrac{\partial \Delta}{\partial \xi_i}$, $\dfrac{\partial \Delta}{\partial \eta_i}$, $\dfrac{\partial^2 \Delta}{\partial \xi_i\, \partial \eta_k}$ nichts anderes als Minoren erster, bezw. zweiter Ordnung von $\Delta$, welche zum Elemente $\xi_i$, $\eta_i$, bezw. zum Producte $\xi_i \eta_k$ gehören, und man weiss aus der Lehre von den Determinanten einmal, dass
\[
\frac{\partial^2 \Delta}{\partial \xi_2\, \partial \eta_1} = -\, \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2}
\]
und ebenso, dass $\dfrac{\partial \Delta}{\partial \xi_1} \cdot \dfrac{\partial \Delta}{\partial \eta_2} - \dfrac{\partial \Delta}{\partial \xi_2} \cdot \dfrac{\partial \Delta}{\partial \eta_1}$ nichts anderes ist als der Minor $n - 2 = 3^{\text{ter}}$ Ordnung der zu $\Delta$ adjungirten Determinante, dass also der Werth dieses Ausdruckes dargestellt ist durch (vgl. Nr.~88, Bd. I)
\[
\Delta \cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2}.
\]
Trägt man also die so erhaltenen Werthe in (6), so reducirt sich der Ausdruck auf:
\[
\Omega(\Delta^{\varrho}) = \varrho(\varrho - 1)\cdot \Delta^{\varrho-1}\cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2} + 2\varrho \cdot \Delta^{\varrho-1}\cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2},
\]
oder:
\weq{7}{\Omega(\Delta^{\varrho}) = \varrho(\varrho + 1)\cdot \Delta^{\varrho-1}\cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2}.}
Durch Comparation der mit $i$ multiplicirten Gleichung (7) mit der Gleichung (5) erhält man sonach
\weq{I}{\varrho^2\, p_{\xi}^{\varrho-1} \cdot q_{\eta}^{\varrho-1} m_{\zeta}^{\varrho} n_{\lambda}^{\varrho} k_{\tau}^{\varrho} \cdot (pq) = i \cdot \varrho\, (\varrho + 1)\, \Delta^{\varrho-1}\cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2}.}

\Art{106}{106}{106. Wir untersuchen nun weiter die Wirkung des Ω-Processes, wenn auch noch die Variable ζ mit hereingezogen wird}\textit{Wir untersuchen nun weiter die Wirkung des $\Omega$-Processes, wenn auch noch die Variable $\zeta$ mit hereingezogen wird}, so dass nur mehr $\eta$ und $\tau$ als constant betrachtet werden. Zu dem Zwecke differentiiren wir die Gleichungen (I) von Nr.~\XR{105} partiell nach $\zeta_3$ und erhalten auf der linken Seite:
\weq{8}{\varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho}\, (p_1 q_2 - q_1 p_2) \cdot m_3,}
auf der rechten Seite dagegen:
\weq{9}{i \cdot \varrho \cdot (\varrho + 1)(\varrho - 1) \cdot \Delta^{\varrho-2} \cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2} \cdot \frac{\partial \Delta}{\partial \zeta_3} + i \cdot \varrho \cdot (\varrho + 1) \cdot \Delta^{\varrho-1} \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}.}
Hieraus entsteht durch cyklische Vertauschung der Zahlen 1, 2, 3 zunächst aus dem Producte (8)
\weq{10}{\varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho}\, (p_2 q_3 - q_2 p_3)\, m_1,}
und
\weq{11}{\varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho}\, (p_3 q_1 - q_3 p_1)\, m_2.}
Im Ausdrucke (9) bleibt bei dieser Vertauschung der zweite Term seinem Werte nach unverändert, da $\dfrac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}$, $\dfrac{\partial^3 \Delta}{\partial \xi_2\, \partial \eta_3\, \partial \zeta_1}$, $\dfrac{\partial^3 \Delta}{\partial \xi_3\, \partial \eta_1\, \partial \zeta_2}$ die nämlichen Unterdeterminanten inclusive Vorzeichen repräsentiren.

\Folio{118}In dem ersten Term ersetze ich \gesperrt{vor} der cyklischen Vertauschung das Product
\[
\Delta \cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2} \cdot \frac{\partial \Delta}{\partial \zeta_3}
\]
gemäss den Gesetzen über die Minoren adjungirter Determinanten (vgl. Bd. I, § 7 Nr.~87 und 88) durch:
\weq{12}{\left(\frac{\delta \Delta}{\partial \xi_1} \cdot \frac{\delta \Delta}{\partial \eta_2} - \frac{\delta \Delta}{\partial \xi_2} \cdot \frac{\delta \Delta}{\partial \eta_1}\right) \cdot \frac{\delta \Delta}{\partial \zeta_3},}
woraus durch cyklische Vertauschung die Ausdrücke entstehen:
\begin{gather*}
\left(\frac{\delta \Delta}{\partial \xi_2} \cdot \frac{\delta \Delta}{\partial \eta_3} - \frac{\delta \Delta}{\partial \xi_3} \cdot \frac{\delta \Delta}{\partial \eta_2}\right) \cdot \frac{\delta \Delta}{\partial \zeta_1} \tag{13}\\
\left(\frac{\delta \Delta}{\partial \xi_3} \cdot \frac{\delta \Delta}{\partial \eta_1} - \frac{\delta \Delta}{\partial \xi_1} \cdot \frac{\delta \Delta}{\partial \eta_3}\right) \cdot \frac{\delta \Delta}{\partial \zeta_2}. \tag{14}
\end{gather*}
Addirt man nun die durch cyklische Vertauschung für die linke Seite erhaltenen Resultate (8), (10), (11), so erhält man:
\[
\Omega(J_{\xi\eta\zeta}) = \varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho} \cdot
\begin{vmatrix}
p_1 & p_2 & p_3\\
q_1 & q_2 & q_3\\
m_1 & m_2 & m_3
\end{vmatrix}.
\]
Auf der rechten Seite findet sich nach vollzogener Addition einmal das dreifache des zweiten Terms von (9), sodann aber als Factor von $i \cdot \varrho \cdot (\varrho+1)(\varrho-1)\, \Delta^{\varrho-3}$ die Determinante
\[
\begin{vmatrix}
\dfrac{\partial \Delta}{\partial \xi_1} & \dfrac{\partial \Delta}{\partial \xi_2} & \dfrac{\partial \Delta}{\partial \xi_3}\\[14pt]
\dfrac{\partial \Delta}{\partial \eta_1} & \dfrac{\partial \Delta}{\partial \eta_2} & \dfrac{\partial \Delta}{\partial \eta_3}\\[14pt]
\dfrac{\partial \Delta}{\delta \zeta_1} & \dfrac{\partial \Delta}{\delta \zeta_2} & \dfrac{\partial \Delta}{\delta \zeta_3}
\end{vmatrix},
\]
welche als Minor zweiter Ordnung der zu $\Delta$ adjungirten Determinante den Werth besitzt
\[
\Delta^2 \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}.
\]
Substituirt man also diesen Werth und setzt die beiden Seiten einander gleich, so erhält man endlich:
\[
\begin{aligned}
\Omega(J_{\xi\eta\zeta}) &= \varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho} \cdot (pqm)\\
&= i \cdot \varrho \cdot (\varrho + 1)(\varrho - 1)\, \Delta^{\varrho-1} \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}\\
&\quad + i \cdot \varrho \cdot (\varrho + 1) \cdot 3\, \Delta^{\varrho-1} \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}
\end{aligned}
\]
oder:
\weq{II}{\varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho}\, (pqm) = i \cdot \varrho \cdot (\varrho + 1)(\varrho + 2) \cdot \Delta^{\varrho-1} \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}}
\Folio{119}Aus dem Resultate (I) Nr.~\XR{105} und dem soeben erhaltenen (II) geht nun das Gesetz der Wirkung des $\Omega$-Processes auf eine Form mit beliebig vielen Variabeln hinreichend klar hervor. Man erkennt, dass dasselbe, ausgedehnt auf alle fünf Variablen, durch den Ausdruck gegeben ist:
\weq{III}{\begin{aligned}
&\varrho^5 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho-1}\, k_{\tau}^{\varrho-1}\, (pqmnk)\\
&\quad= i \cdot \varrho\, (\varrho + 1)(\varrho + 2)(\varrho + 3)(\varrho + 4)\, (\xi\eta\zeta\lambda\tau)^{\varrho-1}.
\end{aligned}}
Unterwirft man nun (III) abermals dem $\Omega$-Process, so kommt:
\[
\begin{aligned}
&\varrho^5 \cdot (\varrho - 1)^5 \cdot p_{\xi}^{\varrho-2}\, q_{\eta}^{\varrho-2}\, m_{\zeta}^{\varrho-2}\, n_{\lambda}^{\varrho-2}\, k_{\tau}^{\varrho-2}\, (pqmnk)^2\\
&\quad= i \cdot \varrho \cdot (\varrho - 1) \cdot (\varrho + 1) \cdot \varrho \cdot (\varrho + 2)(\varrho + 1) \dots (\xi\eta\zeta\lambda\tau)^{\varrho-2}.
\end{aligned}
\]
Wiederholt man daher den Process $\varrho$ mal, so ergiebt sich endlich die Identität:
\[
(\varrho\,!)^5 \cdot (pqmnk)^{\varrho} = \varrho\, ! \, \frac{(\varrho+1)!}{1!}\, \frac{(\varrho+2)!}{2!}\, \frac{(\varrho+3)!}{3!}\, \frac{(\varrho+4)!}{4!}\, i
\]
oder ganz allgemein für $m$ beliebige Variable
\weq{IV}{(\varrho\,!)^m\, (pqmnk\dots)^{\varrho} = \varrho\, ! \, \frac{(\varrho+1)!}{1!}\, \frac{(\varrho+2)!}{2!} \dots \frac{(\varrho+m-1)!}{(m-1)!}\, i.}
Dadurch ist der Beweis erbracht, dass die Invariante $i$ einer Function von beliebig vielen Variabeln sich symbolisch durch ein Product von Klammerfactoren oder eine Summe solcher Producte darstellen lässt. Der Beweis gilt auch noch, wenn $i$ simultane Invariante mehrerer Formen mit beliebig vielen Variabeln ist.

\SecMark{Partielle Differentialgleichungen für Co- und Invarianten}\GSec{10}{Partielle \Example{62}Differentialgleichungen für Co- und Invarianten.}

\Art{107}{107}{107. Aufstellung der Differentialgleichungen, denen eine Invariante i einer einzigen Form f = ax\^{}n genügt}\textit{Aufstellung der Differentialgleichungen, denen eine Invariante $i$ einer einzigen Form $f = a_x^n$ genügt.} Wir hatten im § 1 als Definitionsgleichung einer Invariante die Gleichung aufgestellt:
\weq{I}{J = (\xi\eta)^{\varrho} \cdot i.}
Hiebei war $\varrho$ das Gewicht der Form $i$, und $J$ genau dieselbe ganze und homogene Function in den Coefficienten
\[
\bar A_k = a_{\xi}^{n-k} a_{\eta}^k
\]
der linear transformirten Form $F = A_y^n$, welche $i$ in den Coefficienten
\[
\bar a_k = a_1^{n-k} a_2^k
\]
der ursprünglichen Form $f = a_x^n$ war. Diese Definitionsgleichung (I)
\Folio{120}muss demnach die Quelle für die zu ermittelnden Differentialgleichungen bilden. Ihre rechte Seite giebt auch zugleich den Weg an, den wir hiebei einzuschlagen haben. Denn während $i$ von den vier willkürlichen Transformationsparametern $\xi_1\, \xi_2\, \eta_1\, \eta_2$ völlig unabhängig ist, ist der andere Factor $\Delta^{\varrho} = (\xi\eta)^{\varrho}$ eine vollständig bekannte Function derselben, für welche wir sehr leicht Differentialgleichungen aufstellen können. Man hat nämlich, wie man unmittelbar erkennt:
\weq{A}{\left.
\begin{aligned}
\frac{\partial \Delta}{\partial \xi_1}\, \xi_1 + \frac{\partial \Delta}{\partial \xi_2}\, \xi_2 &= \Delta\\
\frac{\partial \Delta}{\partial \xi_1}\, \eta_1 + \frac{\partial \Delta}{\partial \xi_2}\, \eta_2 &= 0\\
\frac{\partial \Delta}{\partial \eta_1}\, \xi_1 + \frac{\partial \Delta}{\partial \eta_2}\, \xi_2 &= 0\\
\frac{\partial \Delta}{\partial \eta_1}\, \eta_1 + \frac{\partial \Delta}{\partial \eta_2}\, \eta_2 &= \Delta
\end{aligned}
\right\}}
Und diese vier Gleichungen zeigen uns nun, wie erwähnt, die Richtung an, nach welcher wir behufs Aufstellung unserer Differentialgleichung zu gehen haben. Denn indem wir nun die Definitionsgleichung (I) den durch diese vier Gleichungen definirten Processen unterwerfen, erhalten wir unter Benutzung der unter (A) gewonnenen Resultate:
\weq{I}{\left.
\begin{aligned}
\frac{\partial J}{\partial \xi_1}\, \xi_1 + \frac{\partial J}{\partial \xi_2}\, \xi_2 &= \varrho \cdot J\\
\frac{\partial J}{\partial \xi_1}\, \eta_1 + \frac{\partial J}{\partial \xi_2}\, \eta_2 &= 0\\
\frac{\partial J}{\partial \eta_1}\, \xi_1 + \frac{\partial J}{\partial \eta_2}\, \xi_2 &= 0\\
\frac{\partial J}{\partial \eta_1}\, \eta_1 + \frac{\partial J}{\partial \eta_2}\, \eta_2 &= \varrho \cdot J
\end{aligned}
\right\}.}
Nun enthält aber $J$ die Grössen $\xi$ und $\eta$ nur in den festen Verbindungen:
\weq{B}{\left.
\begin{aligned}
\bar A_0 &= a_{\xi}^n\\
\bar A_1 &= a_{\xi}^{n-1} a_{\eta}\\
\bar A_2 &= a_{\xi}^{n-2} a_{\eta}^2\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
\bar A_k &= a_{\xi}^{n-k} a_{\eta}^k\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}
\right\}}
und demnach sind in dem Gleichungssystem (I) die Differentiationen zunächst nach den Grössen $A_k$ auszuführen, so dass dieses System auch in der Form geschrieben werden kann:
\weq{II}{\FolioM{121}
\left.\begin{aligned}
\sum_{k=0}^{k=n} \frac{\partial J}{\partial \bar A_k}\left(\frac{\partial \bar A_k}{\partial \xi_1}\,\xi_1 + \frac{\partial \bar A_k}{\partial \xi_2}\,\xi_2\right) &= \varrho J\\
\sum \frac{\partial J}{\partial \bar A_k}\left(\frac{\partial \bar A_k}{\partial \xi_1}\,\eta_1 + \frac{\partial \bar A_k}{\partial \xi_2}\,\eta_2\right) &= 0\\
\sum \frac{\partial J}{\partial \bar A_k}\left(\frac{\partial \bar A_k}{\partial \eta_1}\,\xi_1 + \frac{\partial \bar A_k}{\partial \eta_2}\,\xi_2\right) &= 0\\
\sum \frac{\partial J}{\partial \bar A_k}\left(\frac{\partial \bar A_k}{\partial \eta_1}\,\eta_1 + \frac{\partial \bar A_k}{\partial \eta_2}\,\eta_2\right) &= \varrho J
\end{aligned}\right\}.
}
Da jedoch, wie in Folge der Beziehungen (B), theils direct der
Euler'sche Satz, theils auch ganz einfache Rechnung ergiebt:
\[
\begin{aligned}
\frac{\partial \bar A_k}{\partial \xi_1}\,\xi_1 + \frac{\partial \bar A_k}{\partial \xi_2}\,\xi_2 &= (n-k)\,\bar A_k\\
\frac{\partial \bar A_k}{\partial \xi_1}\,\eta_1 + \frac{\partial \bar A_k}{\partial \xi_2}\,\eta_2 &= (n-k)\,\bar A_{k+1}\\
\frac{\partial \bar A_k}{\partial \eta_1}\,\xi_1 + \frac{\partial \bar A_k}{\partial \eta_2}\,\xi_2 &= k\,\bar A_{k-1}\\
\frac{\partial \bar A_k}{\partial \eta_1}\,\eta_1 + \frac{\partial \bar A_k}{\partial \eta_2}\,\eta_2 &= k\,\bar A_k,
\end{aligned}
\]
so nehmen die Gleichungen (II) unmittelbar die Form an:
\weq{II$_a$}{
\left.\begin{aligned}
\sum (n-k)\cdot \bar A_k\ \ \frac{\partial J}{\partial \bar A_k} &= \varrho J\\
\sum (n-k)\cdot \bar A_{k+1}\,\frac{\partial J}{\partial \bar A_k} &= 0\\
\sum k\cdot \bar A_{k-1}\,\frac{\partial J}{\partial \bar A_k} &= 0\\
\sum k\cdot \bar A_k\ \ \frac{\partial J}{\partial \bar A_k} &= \varrho J
\end{aligned}\right\}.
}
Sie gelten für jeden Wert von $\xi$ und $\eta$; also auch für $\xi_1 = \eta_2 = 1$, $\xi_2 = \eta_1 = 0$.
Für diese Werte geht aber $\bar A_k$ in $\bar a_k$ und demnach $J$ in $i$ über, so dass
endlich die gesuchten Differentialgleichungen in der Form sich ergeben:
\weq{III}{
\left.\begin{aligned}
n\,\frac{\partial i}{\partial \bar a_0}\,\bar a_0 + (n-1)\,\frac{\partial i}{\partial \bar a_1}\,\bar a_1 + (n-2)\,\frac{\partial i}{\partial \bar a_2}\,\bar a_2 + \cdots &= \varrho i\\
n\,\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + (n-1)\,\frac{\partial i}{\partial \bar a_1}\,\bar a_2 + (n-2)\,\frac{\partial i}{\partial \bar a_2}\,\bar a_3 + \cdots &= 0\\
1\,\frac{\partial i}{\partial \bar a_1}\,\bar a_0 + \phantom{(n{-}1)}2\,\frac{\partial i}{\partial \bar a_2}\,\bar a_1 + \phantom{(n{-}2)}3\,\frac{\partial i}{\partial \bar a_3}\,\bar a_2 + \cdots &= 0\\
1\,\frac{\partial i}{\partial \bar a_1}\,\bar a_1 + \phantom{(n{-}1)}2\,\frac{\partial i}{\partial \bar a_2}\,\bar a_2 + \phantom{(n{-}2)}3\,\frac{\partial i}{\partial \bar a_3}\,\bar a_3 + \cdots &= \varrho i
\end{aligned}\right\}.
}
\Folio{122}Dieses System von partiellen Differentialgleichungen, denen jede Invariante
 $i$ einer Form $f = a_x^n$ genügt, gab bereits Cayley im 47.\ Bd.
des Crelle'schen Journals.

\textit{Anmerkung.} Addirt man in dem Systeme (III) die erste und
vierte Gleichung, so erhält man:
\[
\frac{2\varrho i}{n} = \bar a_0\,\frac{\partial i}{\partial \bar a_0} + \bar a_1\,\frac{\partial i}{\partial \bar a_1} + \bar a_2\,\frac{\partial i}{\partial \bar a_2} + \cdots \bar a_n\,\frac{\partial i}{\partial \bar a_n}.
\]
Anderntheils ist nach dem Euler'schen Satze, wenn $\mu$ der Grad der
Invariante $i$ in den Coefficienten von $f$ ist,
\[
\mu i = \bar a_0\,\frac{\partial i}{\partial \bar a_0} + \bar a_1\,\frac{\partial i}{\partial \bar a_1} + \bar a_2\,\frac{\partial i}{\partial \bar a_2} + \cdots \bar a_n\,\frac{\partial i}{\partial \bar a_n}.
\]
Hieraus folgt für das Gewicht $\varrho$ der Invariante $i$ die Beziehung:
\[
\varrho = \frac{\mu \cdot n}{2}.
\]
Da $\varrho$ stets eine ganze Zahl ist, so lehrt diese Gleichung überdies,
dass Formen $f$ ungeraden Grades in $x$ nur Invarianten $i$ geraden Grades
in den Coefficienten von $f$ besitzen können.

\Art{108}{108}{108. Das System der Differentialgleichungen ist ein vollständiges}\textit{Das System der Differentialgleichungen ist ein vollständiges.} Bezeichnen
 wir diese vier Gleichungen (III), indem wir noch in der Gleichung
(1) und (4) die Grösse $\varrho i$ auf die rechte Seite schaffen, mit $A_1 = 0$,
$A_2 = 0$, $A_3 = 0$, $A_4 = 0$, so können wir, wie Clebsch zuerst bemerkt
 hat, zeigen, dass dieses System von Differentialgleichungen ein
vollständiges ist, d.\,h. dass die Anwendung der Differentialgleichungen
auf einander in der Weise, wie sie z.\,B. durch
\[
A_1(A_2) - A_2(A_1) = 0
\]
angedeutet sein mag, zu keinen neuen Differentialgleichungen führt,
sondern nur auf lineare Combinationen der bereits vorhandenen. Es
wird genügen, dies an einem Beispiele zu zeigen, indem wir $i$ etwa
als eine Potenz der Discriminante $\bar a_0 \bar a_2 - \bar a_1{}^2$ einer quadratischen Form
annehmen. Wir haben dann:
\[
\begin{aligned}
A_1 &= 2\,\frac{\partial i}{\partial \bar a_0}\,\bar a_0 + \frac{\partial i}{\partial \bar a_1}\,\bar a_1 - 2i = 0\\
A_2 &= 2\,\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + \frac{\partial i}{\partial \bar a_1}\,\bar a_2 \phantom{{}-2i{}} = 0.
\end{aligned}
\]
Folglich wird
\[
\FolioM{123}\begin{aligned}
0 = {}& A_1(A_2) - A_2(A_1)\\
= {}& 2\bar a_0\,\frac{\partial\left[2\dfrac{\partial i}{\partial \bar a_0}\,\bar a_1 + \dfrac{\partial i}{\partial \bar a_1}\,\bar a_2\right]}{\partial \bar a_0} + \bar a_1\,\frac{\partial\left[2\dfrac{\partial i}{\partial \bar a_0}\,\bar a_1 + \dfrac{\partial i}{\partial \bar a_1}\,\bar a_2\right]}{\partial \bar a_1} - 2i\left[2\,\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + \frac{\partial i}{\partial \bar a_1}\,\bar a_2\right]\\
& - 2\bar a_1\,\frac{\partial\left[2\dfrac{\partial i}{\partial \bar a_0}\,\bar a_0 + \dfrac{\partial i}{\partial \bar a_1}\,\bar a_1 - 2i\right]}{\partial \bar a_0} - \bar a_2\cdot\frac{\partial\left[2\dfrac{\partial i}{\partial \bar a_0}\,\bar a_0 + \dfrac{\partial i}{\partial \bar a_1}\,\bar a_1 - 2i\right]}{\partial \bar a_1}\\
= {}& 4\bar a_0\bar a_1\,\frac{\partial^2 i}{\partial \bar a_0{}^2} + 2\bar a_0\bar a_2\,\frac{\partial^2 i}{\partial \bar a_0 \partial \bar a_1} + 2\bar a_1{}^2\,\frac{\partial^2 i}{\partial \bar a_0 \partial \bar a_1} + \bar a_1\bar a_2\,\frac{\partial^2 i}{\partial \bar a_1{}^2}\\
& - 4\bar a_1 i\,\frac{\partial i}{\partial \bar a_0} - 2\bar a_2 i\,\frac{\partial i}{\partial \bar a_1}\\
& - 4\bar a_0\bar a_1\,\frac{\partial^2 i}{\partial \bar a_0{}^2} - 2\bar a_0\bar a_2\,\frac{\partial^2 i}{\partial \bar a_0 \partial \bar a_1} - 2\bar a_1{}^2\,\frac{\partial^2 i}{\partial \bar a_0 \partial \bar a_1} - \bar a_1\bar a_2\,\frac{\partial^2 i}{\partial \bar a_1{}^2}\\
& + 4\bar a_1\,\frac{\partial i}{\partial \bar a_0} + 2\bar a_2\,\frac{\partial i}{\partial \bar a_1}\\
= {}& -2i\left\{2\,\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + \frac{\partial i}{\partial \bar a_1}\,\bar a_2\right\} + 2\left\{\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + \frac{\partial i}{\partial \bar a_1}\,\bar a_2\right\}.
\end{aligned}
\]
Man erkennt, dass die ganze rechte Seite sich reducirt auf
\[
0 = -2i\,A_2 + 2A_2 = 2A_2\cdot(1-i),
\]
d.\,h. die Differentialgleichung $A_1(A_2) - A_2(A_1) = 0$ ist dieselbe, wie
$A_2 = 0$.

Den allgemeinen Beweis hat Clebsch in seinen \glqq Binären Formen\grqq{}
Seite 310 gegeben.

\textit{Anmerkung.} Zu den vier Differentialgleichungen treten nur dann
neue hinzu, wenn es sich darum handelt, specielle Invarianten zu
charakterisiren. So hat Brioschi noch specielle Differentialgleichungen
aufgestellt, um Discriminanten und Resultanten zu charakterisiren.
(Vgl. auch die Untersuchungen Nöther's in Faà di Bruno, übersetzt
von Walter, Seite 275.)

\Art{109}{109}{109. Differentialgleichungen für simultane Invarianten und Covarianten}\textit{Differentialgleichungen für simultane Invarianten und Covarianten.} Es hat nun keine Schwierigkeit, ein System von Differentialgleichungen
 für simultane Invarianten $i$ direct anzuschreiben. Ist
nämlich $i$ simultane Invariante der $s$ Formen
\[
f_1,\ f_2,\ f_3,\ \cdots f_s
\]
von den Graden $n_1$, $n_2$, $n_3$, $\ldots n_s$ in $x$, welche bezw. die Coefficienten
\[
\FolioM{124}a_k^{(1)},\quad a_k^{(2)},\quad \bar a_k^{(3)},\quad \cdots a_k^{(s)}
\]
besitzen, so geht aus der ganzen Ableitung dieser Differentialgleichungen
 direct hervor, dass sie für diesen Fall die Gestalt annehmen
 müssen:
\weq{IV}{
\left.\begin{aligned}
\sum_{\lambda=1}^{\lambda=s}\left(n\cdot\frac{\partial i}{\partial \bar a_0{}^{(\lambda)}}\,\bar a_0^{(\lambda)} + (n-1)\,\frac{\partial i}{\partial \bar a_1{}^{(\lambda)}}\,\bar a_1^{(\lambda)} + (n-2)\,\frac{\partial i}{\partial \bar a_2{}^{(\lambda)}}\,\bar a_2^{(\lambda)}\ldots\right) &= \varrho\cdot i\\
\sum_{\lambda=1}^{\lambda=s}\left(n\cdot\frac{\partial i}{\partial \bar a_0{}^{(\lambda)}}\,\bar a_1^{(\lambda)} + (n-1)\,\frac{\partial i}{\partial \bar a_1{}^{(\lambda)}}\,\bar a_2^{(\lambda)} + \cdots\cdots\cdots\cdots\right) &= 0\\
\sum_{\lambda=1}^{\lambda=s}\left(1\cdot\frac{\partial i}{\partial \bar a_1{}^{(\lambda)}}\,a_0^{(\lambda)} + \phantom{(n-1)}2\cdot\frac{\partial i}{\partial \bar a_2{}^{(\lambda)}}\,a_1^{(\lambda)} + \cdots\cdots\cdots\right) &= 0\\
\sum_{\lambda=1}^{\lambda=s}\left(1\cdot\frac{\partial i}{\partial \bar a_1{}^{(\lambda)}}\,\bar a_1^{(\lambda)} + \phantom{(n-1)}2\cdot\frac{\partial i}{\partial \bar a_2{}^{(\lambda)}}\,\bar a_2^{(\lambda)} + \cdots\cdots\cdots\cdots\right) &= \varrho\cdot i
\end{aligned}\right\}.
}

Da man nun an Stelle jeder Covariante\GNote{Vgl. auch Clebsch, \glqq Binäre Formen\grqq, S. 315 und diese Vorles. Nr.~\XR{100}.} eine Invariante einführen
kann, bei deren Bildung das simultane System um ebensoviel lineare
Formen vermehrt ist, als Reihen von Veränderlichen in der Covariante
existiren, so genügt jede Covariante ebenfalls einem simultanen
Systeme (IV) von Differentialgleichungen. Will man in ihnen die
Glieder absondern, welche die Differentialquotienten nach den Veränderlichen
 enthalten, so denke man sich einen Augenblick die
Coefficienten $l^{(i)}$ der linearen Formen an Stelle der Variabeln eingeführt. Dann treten links den vier Gleichungen entsprechend die
Summen auf:
\[
\sum l_1\,\frac{\partial i}{\partial l_1},\quad \sum l_2\,\frac{\partial i}{\partial l_1},\quad \sum l_1\,\frac{\partial i}{\partial l_2},\quad \sum l_2\,\frac{\partial i}{\partial l_2}
\]
oder, wenn wir nun wieder $l_1$ durch $x_2$, und $l_2$ durch $-x_1$ ersetzen:
\[
\sum x_2\,\frac{\partial i}{\partial x_2},\quad -\sum x_1\,\frac{\partial i}{\partial x_2},\quad -\sum x_2\,\frac{\partial i}{\partial x_1},\quad \sum x_1\,\frac{\partial i}{\partial x_1},
\]
oder endlich, wenn $i$ vom Grade $\sum \nu_i$ in den verschiedenen Variabelnreihen
 ist, gemäss dem Euler'schen Satze:
\[
\begin{aligned}
i\sum \nu_i - \sum x_1\,\frac{\partial i}{\partial x_1}, &\quad -\sum x_1\,\frac{\partial i}{\partial x_2},\\
-\sum x_2\,\frac{\partial i}{\partial x_1}, &\quad i\sum \nu_i - \sum x_2\,\frac{\partial i}{\partial x_2}.
\end{aligned}
\]
\Folio{125}Das System (IV) der Differentialgleichungen nimmt also, wenn man dort noch $\varrho+\Sigma\nu$ durch $\varrho$ ersetzt, für Covarianten auch die Formen an:
\weq{V}{\left.
\begin{aligned}
&\sum_{1}^{s}{}_{\lambda}\ \sum_{0}^{n_s-1}{}_{k}\ (n_s-k)\frac{\partial i}{\partial \bar a_k^{(\lambda)}}\bar a_k^{(\lambda)} - \sum x_1\frac{\partial i}{\partial x_1} = i\cdot\varrho\\
&\sum_{1}^{s}{}_{\lambda}\ \sum_{0}^{n_s-1}{}_{k}\ (n_s-k)\frac{\partial i}{\partial \bar a_k^{(\lambda)}}\bar a_{k+1}^{(\lambda)} - \sum x_1\frac{\partial i}{\partial x_2} = 0\\
&\sum_{1}^{s}{}_{\lambda}\ \sum_{1}^{n_s}{}_{k}\ k\cdot\frac{\partial i}{\partial \bar a_k^{(\lambda)}}\bar a_{k-1}^{(\lambda)} - \sum x_2\frac{\partial i}{\partial x_1} = 0\\
&\sum_{1}^{s}{}_{\lambda}\ \sum_{1}^{n_s}{}_{k}\ k\cdot\frac{\partial i}{\partial \bar a_k^{(\lambda)}}\bar a_k^{(\lambda)} - \sum x_2\frac{\partial i}{\partial x_2} = i\cdot\varrho
\end{aligned}
\right\}.}
Ist nun $i$ von den Graden $\mu_1,\mu_2\ldots\mu_s$ in den Coefficienten der Formen $f_1,f_2\cdots f_s$, so erhält man durch Addition der ersten und letzten Gleichung nach Anwendung des Euler'schen Satzes:
\[
\frac{1}{2}\left\{\sum_1^s \mu_i\nu_i - \sum \nu_i\right\} = \varrho.
\]
Ist insbesondere $s=1$, also $i$ Covariante einer einzigen Form $f=a_x^n$ mit einer Reihe von Variabeln, dann besteht wiederum zwischen Gewicht $\varrho$, dem Grade $\nu$ in $x$, dem Grade $\mu$ in den Coefficienten die Beziehung
\[
\varrho = \frac{1}{2}(\mu n - \nu).
\]
Daraus erkennt man, dass Formen ungeraden Grades keine Covarianten besitzen, die gleichzeitig ungeraden Grades in den Coefficienten und geraden Grades in den Variabeln sind, oder umgekehrt.

\Art{110}{110}{110. Die Differentialgleichungen (IV) resp. (V) sind nicht nur nothwendig, sondern auch hinreichend zur Definition einer Invariante, resp. Covariante}\textit{Die Differentialgleichungen (IV) resp. (V) sind nicht nur nothwendig, sondern auch hinreichend zur Definition einer Invariante, resp. Covariante.} Wir haben bisher gezeigt, dass jede ganze homogene Function $i$, welche der Gleichung
\weq{I}{J = i\cdot(\xi\eta)^\varrho}
genügt, stets ein System von Differentialgleichungen befriedigt. Es lässt sich nun aber auch umgekehrt der Beweis liefern, dass jede Lösung $i$ der Differentialgleichungen (IV) eine Invariante ist, d.\,h. dass für sie die Relation (I) besteht, in welcher $J$ aus $i$ durch die Vertauschung von $a_1$ mit $a_\xi$, $a_2$ mit $a_\eta$ etc. hervorgegangen ist.

\Folio{126}Um diesen Beweis zu erbringen, nehmen wir an: $J$ sei eine ganze homogene Function der Coefficienten $\bar A_k = a_\xi^{n-k}a_\eta^k$ etc., welche dem Systeme (IV) genügt, oder also, was dasselbe ist, dem Systeme (I). In gleicher Weise sei $K$ eine beliebige zweite Lösung dieser Gleichungen (I). Dann bestehen zunächst die beiden Systeme von Gleichungen:
\[
\begin{array}{r@{\ }l@{\qquad}r@{\ }l}
& \dfrac{\partial J}{\partial \xi_1}\xi_1+\dfrac{\partial J}{\partial \xi_2}\xi_2=\varrho J
& & \dfrac{\partial K}{\partial \xi_1}\xi_1+\dfrac{\partial K}{\partial \xi_2}\xi_2=\varrho K\\[14pt]
(1)\quad & \dfrac{\partial J}{\partial \xi_1}\eta_1+\dfrac{\partial J}{\partial \xi_2}\eta_2=0
& (2)\quad & \dfrac{\partial K}{\partial \xi_1}\eta_1+\dfrac{\partial K}{\partial \xi_2}\eta_2=0\\[9pt]
& \cdots\cdots
& & \cdots\cdots\\[9pt]
& \dfrac{\partial J}{\partial \eta_1}\eta_1+\dfrac{\partial J}{\partial \eta_1}\eta_2=\varrho J
& & \dfrac{\partial K}{\partial \eta_1}\eta_1+\dfrac{\partial K}{\partial \eta_2}\eta_2=\varrho K.
\end{array}
\]

Multipliciren wir das erste mit $K$, das zweite mit $J$ und subtrahiren je zwei in gleicher Zeile befindliche Gleichungen von einander, so bekommen wir, wenn wir die erhaltenen Differenzen noch mit $K^2$ dividiren:
\[
\begin{aligned}
\frac{K\dfrac{\partial J}{\partial \xi_1}-J\dfrac{\partial K}{\partial \xi_1}}{K^2}\,\xi_1+\frac{K\dfrac{\partial J}{\partial \xi_2}-J\dfrac{\partial K}{\partial \xi_2}}{K^2}\,\xi_2&=0\\
\frac{K\dfrac{\partial J}{\partial \xi_1}-J\dfrac{\partial K}{\partial \xi_1}}{K^2}\,\eta_1+\frac{K\dfrac{\partial J}{\partial \xi_2}-J\dfrac{\partial K}{\partial \xi_2}}{K^2}\,\eta_2&=0\text{, etc.}
\end{aligned}
\]
Setzen wir hierin:
\weq{c}{\frac{J}{K} = L\ldots}
so kommt:
\begin{gather*}
\frac{\partial L}{\partial \xi_1}\xi_1+\frac{\partial L}{\partial \xi_2}\xi_2=0,\quad \frac{\partial L}{\partial \xi_1}\eta_1+\frac{\partial L}{\partial \xi_2}\eta_2=0 \tag{1}\\
\frac{\partial L}{\partial \eta_1}\xi_1+\frac{\partial L}{\partial \eta_2}\xi_2=0,\quad \frac{\partial L}{\partial \eta_1}\eta_1+\frac{\partial L}{\partial \eta_2}\eta_2=0. \tag{2}
\end{gather*}
Jedes der beiden Gleichungssysteme (1) und (2) ist homogen in den Differentialquotienten; da die Determinante $(\xi\eta)$ nicht verschwindet, so haben sie nur die identischen Lösungen (vgl. Bd. I, Nr.~96 und 97)
\[
\frac{\partial L}{\partial \xi_1}=0,\quad \frac{\partial L}{\partial \xi_2}=0,\quad \frac{\partial L}{\partial \eta_1}=0,\quad \frac{\partial L}{\partial \eta_2}=0,
\]
d.\,h. die Grösse $L$ ist von $\xi$ und $\eta$ unabhängig. Nun ist aber $K$ eine beliebige specielle Lösung der Gleichungen (I), also etwa gleich $\Delta^\varrho$, von welcher wir wissen, dass sie eine solche ist. Benutzen wir dieselbe, so ist wegen (c)
\[
J = \Delta^\varrho \cdot L.
\]
\Folio{127}Setzen wir hier, da $\xi_1\eta_1\xi_2\eta_2$ beliebig sind, $\xi_1=1$, $\eta_2=1$, $\xi_2=0$, $\eta_2=0$, so geht $a_\xi$ über in $a_1$, $a_\eta$ in $a_2$, $\Delta$ in $1$, und $J$ in $i$, so dass wir erhalten

\[
L = i,
\]
d.\,h. jede Lösung der Differentialgleichung (IV) genügt der Relation
\[
J = \Delta^\varrho \cdot i,
\]
so dass dieselben in der That nur Invarianten definiren.

\Art{111}{111}{111. Begriff der Evectante}\textit{Begriff der \Example{23}Evectante.} Wir können die Differentialgleichungen für Invarianten auch direct aufstellen, ohne dabei von der Transformation Gebrauch zu machen. Zu dem Zwecke führen wir aber zunächst einen neuen Begriff ein, nämlich den der Evectante.

Wir haben schon mehrfach von dem Satze Gebrauch gemacht, dass man in einem symbolischen Producte jederzeit $a_1$ durch $x_2$ und $a_2$ durch $-x_1$ ersetzen darf, wodurch die Invarianteneigenschaft desselben nicht aufgehoben wird. Nun ist nach dem Euler'schen Satze
\[
\mu i = \frac{\partial i}{\partial \bar a_0}\bar a_0+\frac{\partial i}{\partial a_1}\bar a_1+\frac{\partial i}{\partial \bar a_2}\bar a_2+\cdots \frac{\partial i}{\partial \bar a_n}\bar a_n.
\]

Ersetzt man jeden zweiten Factor $\bar a_k$ der Summe rechts durch sein Symbol $a_1^n$, $a_1^{n-1}a_2$, $a_1^{n-2}a_2^2$, und in diesen Symbolen wieder $a_1$ durch $x_2$, $a_2$ durch $-x_1$, so erhält man als Resultat dieser Substitutionen die Covariante
\[
p_x^n = x_2^n\frac{\partial i}{\partial \bar a_0} - x_2^{n-1}x_1\frac{\partial i}{\partial \bar a_1} + x_2^{n-2}x_1^2\frac{\partial i}{\partial \bar a_2} - \cdots
\]
oder
\[
p_x^n = \sum(-1)^k\cdot x_2^{n-k}\cdot x_1^k\cdot\frac{\partial i}{\partial \bar a_k}.
\]
Man nennt diese Covariante \gesperrt{Evectante} von $i$, und zwar die erste Evectante, insofern $i$ nur einmal nach den Coefficienten $\bar a_k$ differentiirt wurde.

Die $r^{\text{te}}$ Evectante entsteht alsdann durch $r$-malige Wiederholung des angegebenen Processes.

\Art{112}{112}{112. Beispiel:}\textit{Beispiel:} Die Discriminante der quadratischen Form $a_x^2$ ist
\[
(ab)^2 = 2(\bar a_0\bar a_2-\bar a_1^2)=i;
\]
also ist nach dem Euler'schen Satze:
\[
2i=\left[\frac{\partial i}{\partial \bar a_0}\bar a_0+\frac{\partial i}{\partial \bar a_1}\bar a_1+\frac{\partial i}{\partial \bar a_2}\bar a_2\right]=\left[\frac{\partial i}{\partial \bar a_0}a_1^2+\frac{\partial i}{\partial \bar a_1}a_1a_2+\frac{\partial i}{\partial \bar a_2}a_2^2\right]
\]
und somit, wenn man rechts $a_1$ durch $x_2$, $a_2$ durch $-x_1$ ersetzt:
\[
p_x^2 = 2(\bar a_2x_2^2+2\bar a_1x_1x_2+\bar a_0x_1^2)=2a_x^2=2b_x^2,
\]
d.\,h. die erste Evectante der Discriminante ist die Form selbst.

\Folio{128}2) Die Discriminante der cubischen Form $a_x^3$ ist
\[
i=(ab)^2(cd)^2(ad)(cb)=[\bar a_0^2\bar a_3^2+4\bar a_0\bar a_2^3-6\bar a_0\bar a_1\bar a_2\bar a_3+4\bar a_1^3\bar a_3-3\bar a_1^2a_2^2]2;
\]

folglich ist
\[
4i=\frac{\partial i}{\partial \bar a_0}a_1^3+\frac{\partial i}{\partial \bar a_1}a_1^2a_2+\frac{\partial i}{\partial \bar a_2}a_1a_2^2+\frac{\partial i}{\partial \bar a_3}a_2^3;
\]
demnach
\[
\begin{aligned}
p_x^3 = {} & [(2\bar a_0a_3^2+4a_2^3-6a_1a_2a_3)x_2^3+(6a_0\bar a_2\bar a_3-12\bar a_1^2\bar a_3+6\bar a_1\bar a_2^2)x_2^2x_1\\
& {}+(12\bar a_0\bar a_2^2-6\bar a_0a_1a_3-6a_1^2\bar a_2)x_2x_1^2+(2\bar a_0^2\bar a_3-6\bar a_0\bar a_1a_2+4\bar a_1^3)x_1^3]2\\
= {} & 4(ab)^2(cb)c_x^2a_x.
\end{aligned}
\]
Diese Evectante ist aber nichts anderes als die Covariante dritten Grades von $f=a_x^3$, welche auch als Functionaldeterminante von $f$ mit der Hesse'schen Form von $f$ sich ergiebt. (Vgl. Nr.~\XR{37}.)

\Art{113}{113}{113. Symbolische Darstellung des Evectantenprocesses}\textit{Symbolische Darstellung des Evectantenprocesses.} Betrachten wir die beiden gegebenen Beispiele näher, so sieht man: durch den Evectantenprocess wurde aus $(ab)^2$ die ursprüngliche Form $f=2a_x^2=2b_x^2$. Dieselbe entsteht auch direct aus $(ab)^2$, indem man einmal die Symbolreihe $a_2,a_1$ durch $x_1,-x_2$, und dann aber auch die Symbolreihe $b_2,b_1$ durch $x_1,-x_2$ ersetzt. Die erste Operation giebt ein Glied $g_1$, die zweite ein Glied $g_2$, und es ist
\[
f=g_1+g_2=b_x^2+a_x^2=2a_x^2=2b_x^2.
\]
Ebenso erhält man im zweiten Falle durch successive Vertauschung der vier Symbole $a,b,c,d$ mit den Variabeln $x_1$ und $-x_2$ vier Glieder $g_1g_2g_3g_4$, und zwar, da alle vier Symbole vollständig symmetrisch auftreten, so ist:
\[
g_1+g_2+g_3+g_4=4g_1=4g_2=4g_3=4g_4,
\]
also ist
\[
p_x^3=4(ab)^2(cb)c_x^2a_x.
\]
Wir schliessen: \glqq{}Die erste Evectante entsteht aus der Invariante $\mu^{\text{ten}}$ Grades, indem wir aus ihr $\mu$ Glieder $g_1g_2\ldots g_\mu$ dadurch bilden, dass wir immer je eine Symbolreihe durch die Variabelnreihe der $x$ ersetzen, und dann die Summe aller Glieder nehmen.\grqq{} (Vgl. auch die Wirkung des Aronhold'schen Processes an einem symbolischen Producte, Nr.~\XR{60}.)

\Art{114}{114}{114. Umformung der Differentialgleichungen für Invarianten}\textit{Umformung der Differentialgleichungen für Invarianten.} Wir können nun die Differentialgleichungen (III) Nr.~\XR{107} für Invarianten auch in kürzerer Form schreiben. Vergleicht man in der Identität
\[
p_x^n=\sum(-1)^kx_1^kx_2^{n-k}\frac{\partial i}{\partial \bar a_k}
\]
\Folio{129}die Coefficienten gleich hoher Potenzen von $x$, so erhält man:
\[
\binom{n}{k} p_1^k p_2^{n-k} = \frac{\partial i}{\partial \bar a_k} (-1)^k.
\]
Tragen wir diese Werthe der Differentialquotienten in die Gleichungen (III) Nr.~\XR{107} ein, so kommt:
\[
\begin{aligned}
\varrho i &= \sum (n-k) \binom{n}{k} (-1)^k a_1^{n-k} a_2^k p_1^k p_2^{n-k}\\
&= \sum n \binom{n-1}{k} (-1)^k a_1^{n-k} a_2^k p_1^k p_2^{n-k}, \quad \text{etc.}
\end{aligned}
\]
oder:
\weq{VI}{
\left.
\begin{aligned}
\varrho i &= -\, n\, a_1 p_2\, (pa)^{n-1}\\
0 &= \phantom{-\,} n\, a_1 p_1\, (pa)^{n-1}\\
0 &= \phantom{-\,} n\, a_2 p_2\, (pa)^{n-1}\\
\varrho i &= +\, n\, a_2 p_1\, (pa)^{n-1}
\end{aligned}
\right\}.}

Dieses System (VI) lässt sich noch kürzer in die beiden folgenden Gleichungen zusammenfassen:
\weq{VII}{
\left.
\begin{aligned}
\frac{2\varrho i}{n} = \mu i &= (pa)^n\\
0 &= (pa)^{n-1} p_x a_x
\end{aligned}
\right\}.}

Die erste derselben ergiebt sich direct durch Addition der ersten und vierten Gleichung des Systemes (VI). Sie lehrt:
\begin{quote}
\glqq Die $n^{\text{te}}$ Ueberschiebung der ursprünglichen Form $f = a_x^n$ mit der ersten Evectante einer ihrer Invarianten $i$ liefert wiederum die Invariante $i$.\grqq{}
\end{quote}

Die zweite der Gleichungen (VII) erhalten wir, wenn wir die vier Gleichungen (VI) der Reihe nach mit $-x_1x_2$, $x_1^2$, $x_2^2$, $x_1x_2$ multipliciren und addiren. Sie lehrt:
\begin{quote}
\glqq Die $(n-1)^{\text{te}}$ Ueberschiebung der ursprünglichen Form $f=a_x^n$ mit der ersten Evectante einer ihrer Invarianten ist identisch null.\grqq{}
\end{quote}

\Art{115}{115}{115. Evectanten von Combinanten}\textit{Evectanten von Combinanten.} Ist $i$ eine Combinante der beiden Formen $f=a_x^n$, $\varphi=\alpha_x^n$, genügt also $i$ der Gleichung
\weq{1}{
\delta i = \sum \frac{\partial i}{\partial \bar a_k} \bar\alpha_k = \sum \frac{\partial i}{\partial \bar\alpha_k} \bar a_k = 0,
}
so liefert die $n^{\text{te}}$ Ueberschiebung der ersten Evectante von $i$ über eine der \Example{37}Grundformen nicht mehr $i$, wie im vorigen einfachen Falle. Vielmehr hat man nun:
\weq{2}{
(p\alpha)^n = (pa)^n = 0;
}
denn es ist:
\[
p_x^n = \sum (-1)^k \frac{\partial i}{\partial \bar a_k} x_1^k x_2^{n-k},
\]
also
\[
\frac{\partial i}{\partial \bar a_k} = (-1)^k \binom{n}{k} \bar p_{n-k}
\]

\Folio{130}Substituirt man den Werth dieser partiellen Differentialquotienten in (1), so erhält man:
\[
\sum_{k=n}^{k=0} (-1)^k \binom{n}{k} \bar p_{n-k} \bar\alpha_k = (\alpha p)^n = 0.
\]

Eine solche Combinante ist insbesondere die Resultante $R_{f,\varphi}$ der beiden Formen $f$ und $\varphi$. Für sie können wir die Richtigkeit der Gleichung (2) auch noch in anderer Weise zeigen, wodurch zugleich auf die Combinanteneigenschaft von $R_{f,\varphi}$ ein neues Licht geworfen wird. Man weiss nämlich (vergl. auch Bd.~I Nr.~164), dass die partiellen Differentialquotienten $\dfrac{\partial R_{f,\varphi}}{\partial \bar a_i}$ den Potenzen der gemeinschaftlichen Wurzel $\xi = -\dfrac{\xi_2}{\xi_1}$ von $f$ und $\varphi$ proportional sind. Ersetzt man also in der Evectante
\[
p_x^n = \sum (-1)^k \frac{\partial R_{f,\varphi}}{\partial \bar a_k} x_1^k x_2^{n-k}
\]
dementsprechend die Grössen $\dfrac{\partial R_{f,\varphi}}{\partial \bar a_k}$ durch $c\cdot(-1)^k\cdot\xi^{n-k}$, so kommt:
\[
p_x^n = \bar c \cdot (\xi_1 x_1 + \xi_2 x_2)^n = \bar c \cdot \xi_x^n.
\]
Folglich ist:
\[
(\varphi, p)^n = \bar c \cdot (\varphi, \xi^n)^n = \bar c \cdot \varphi(\xi).
\]

Da aber $\varphi(x)$ für die gemeinschaftliche Wurzel $x=\xi$ verschwindet, so ist $\varphi(\xi)=0$ und damit
\[
(\varphi, p)^n = 0.
\]

Ist nun aber $\chi = r_x^n$ neben $f=a_x^n$ und $\varphi=\alpha_x^n$ eine dritte Form, die gleichfalls für $x=\xi$ verschwindet, so ist auch
\[
(\chi, p)^n = \bar c \cdot (\chi, \xi^n)^n = 0.
\]
Es ist aber:
\[
(\chi, p)^n = \sum (-1)^k \binom{n}{k} \bar p_{n-k} \bar r_k = \sum \frac{\partial R_{f,\varphi}}{\partial \bar a_k} \cdot \bar r_k = \bar\delta R_{f,\varphi}.
\]
Demnach ist auch:
\[
\bar\delta R_{f,\varphi} = 0,
\]
wobei nun die Incremente durch die Coefficienten einer völlig fremden Form $\chi$ ersetzt werden, für welche nur die Bedingung besteht, dass sie mit $f$ und $\varphi$ eine gemeinschaftliche Wurzel $\xi$ besitzt. Wir werden später von diesem Satze Gebrauch machen.

\Art{116}{116}{116. Zweite Methode zur Aufstellung der Differentialgleichungen für Invarianten}\textit{Zweite Methode zur Aufstellung der Differentialgleichungen für Invarianten.} Das in Nr.~\XR{114} erhaltene System (VII) von Gleichungen ist nur eine andere Form des Systemes der Differentialgleichungen
\Folio{131}(III) Nr.~\XR{107} für Invarianten. Indem wir dasselbe direct aufstellen, erhalten wir einen zweiten Beweis, dass alle Invarianten gewissen Differentialgleichungen genügen müssen.

Die Aufgabe ist, die Richtigkeit der beiden Gleichungen nachzuweisen
\weq{A}{
\left.
\begin{aligned}
(p,f)^n &= \mu \cdot i\\
(p,f)^{n-1} &= 0
\end{aligned}
\right\}.}

Nun ist die erste Evectante $p$ von $i$ eine Summe symbolischer Producte $g$, welche entstehen, wenn jede der $\mu$ Symbolreihen $a$, resp. $b$, $c \ldots$ etc. durch $x$ ersetzt wird. Es ist also:
\weq{2}{
(p,f)^n = \sum_1^\mu (g,f)^n.
}

Anderntheils entsteht aber die $n^{\text{te}}$ Ueberschiebung zweier Formen, indem man umgekehrt die Variabeln $x_1 x_2$ durch Symbolreihen $a_2, -a_1$, resp. $b_2, -b_1$ etc. ersetzt. Beide Operationen hinter einander ausgeführt, der Evectantenprocess und der Ueberschiebungsprocess, ändern also das ursprüngliche symbolische Product nicht; jedes Glied der Summe (2) geht durch die Ueberschiebung wieder in $i$ über, so dass man in der That erhält:
\[
(p,f)^n = \mu \cdot i.
\]

Was nun die zweite Gleichung betrifft, so gestaltet sich ihr Beweis folgendermassen. Es ist wiederum zunächst
\[
(p,f)^{n-1} = \sum_1^\mu (g,f)^{n-1}.
\]

Jede der $\mu$ Ueberschiebungen rechts besitzt $n$ Terme. Denn ist z.\,B. $g_1$ jenes Glied der Evectante, das entstanden ist, indem man für die Symbolreihe $a$ die Variabeln $x$ einführte, so entsteht nach den Gesetzen der Ueberschiebung $(g_1,f)^{n-1}$ dadurch, dass man in immer andern und andern $(n-1)$ Factoren erster Art von $g_1$ umgekehrt $x_1$ und $x_2$ durch $a_2, -a_1$ ersetzt, was bei $n$ Elementen nur auf $n$ Arten möglich ist. Die Summe rechts enthält also $n \cdot \mu$ Terme, wobei $n \cdot \mu$ jedenfalls eine gerade Zahl ist, wie aus Nr.~\XR{107}, Anmerkung hervorgeht. Jeder der $n \cdot \mu$ Terme enthält zwei und nur zwei Factoren erster Art, da $f$ sowohl als jedes Glied $g_i$ vom Grade $n$ in $x$ ist. Man kann einen solchen Term auch erhalten, indem man z.\,B. in der Invariante $i$ in einem Klammerfactor $(ba)$ die Symbolreihe $a_1, a_2$ durch $-x_2, +x_1$ ersetzt und das so entstehende symbolische Product mit $a_x$ multiplicirt, so dass also $(ba)$ durch $b_x a_x$ ersetzt wurde. Es tritt
\Folio{132}aber alsdann bei dieser Bildung der $n \cdot \mu$ Terme, die ja völlig symmetrisch erfolgt, jedenfalls auch noch ein zweiter Term neben dem eben erwähnten auf, der entsteht, wenn in demselben Klammerfactor $(ba)$ von $i$ die Symbolreihe $b_1, b_2$ durch $-x_2, x_1$ ersetzt und das so entstehende symbolische Product mit $b_x$ multiplicirt wird. Da dieser Term aber bis auf das Vorzeichen mit dem vorhin erwähnten übereinstimmt, so sieht man, dass je zwei der $n \cdot \mu$ Terme sich gegenseitig aufheben, d.\,h. dass
\[
(p,f)^{n-1} = \sum_1^\mu (g,f)^{n-1} = 0,
\]
was wir zu beweisen hatten.

Wir haben somit durch reine Invariantenprocesse die Existenz der Gleichungen (A) nachgewiesen, welche das System der Differentialgleichungen (III) nach jeder Richtung ersetzen, und da jener Satz in Nr.~\XR{108}, dass dieses System von Differentialgleichungen ein vollständiges ist, zu seinem Beweise nur Processe der Invariantentheorie benutzt, so dürfte es jedenfalls möglich sein, auch ihn durch ein rein algebraisches Aequivalent zu ersetzen.

\Art{117}{117}{117. Umformung einer Relation F(Ai)=0 in}\textit{Umformung einer Relation $F(A_i)=0$ in}
\[
\sum \{(ab)c_x + (bc)a_x + (ca)b_x\} \varphi_\lambda = 0.
\]

Zum Schlusse noch eine Anwendung des Evectantenprocesses. Ich habe bereits in \S~1 an einem Beispiele gezeigt, wie sich eine in Coefficienten und Variabeln homogene Relation $F(A_i)=0$ von symbolischen Producten $A_i$ in die Gestalt bringen lässt
\[
\sum \{(ab)c_x + (bc)a_x + (ca)b_x\} = 0.
\]
Die Möglichkeit dieser Umformung wollen wir nun für eine beliebige Relation $F(A_i)=0$ nachweisen. Wir betrachten $F(A_i)$ als Covariante $\mu^{\text{ten}}$ Grades in den Coefficienten einer Form $f=a_x^n=b_x^n=$ etc.; da sie identisch verschwindet, so verschwinden auch die partiellen Differentialquotienten in der nach dem Euler'schen Satze gegebenen Darstellung:
\[
\mu F(A_i) = \sum \frac{\partial (F(A_i))}{\partial \bar a_k} \cdot \bar a_k,
\]
und demnach auch die erste Evectante dieser Covariante
\[
P_y^n = \sum (-1)^k \frac{\partial (F(A_i))}{\partial \bar a_k} \cdot y_1^k y_2^{n-k}.
\]

Nun erhält man diese Evectante auch, wenn man in $F(A_i)$ der Reihe nach das Symbol $a$, $b$, $c$ etc. durch $y$ ersetzt; es ist also:
\[
0 = P_y^n = F(A_i)_{a=y} + F(A_i)_{b=y} + \cdots + F(A_i)_{m=y} = \sum_{m=a,b,\ldots} F(A_i)_{m=y}.
\]
\Folio{133}Hiebei ist es gestattet, nachträglich rechts im zweiten, dritten, etc.,
letzten Posten, $a$ mit $b$, resp. $a$ mit $c$, etc. zu vertauschen, so dass
in keinem Gliede mehr das Symbol $a$ auftritt. Wir setzen nun voraus,
dass sich einfachere Relationen $F(A_i)$ — also insbesondere solche,
welche mindestens \gesperrt{ein} Symbol $a$, $b$, etc. weniger besitzen, oder
solche, welche durch Spaltung in zwei Factoren, deren einer mindestens \gesperrt{ein} Symbolfactor $r_x$ oder $(pq)$ ist, sich auf einfachere Relationen
reduciren, — stets in die Form $\sum \{(ab)\,c_x + (bc)\,a_x + (ca)\,b_x\}\,\varphi_\lambda = 0$
bringen lassen. Der Beweis gestaltet sich dann für complicirtere Fälle
folgendermassen.

$P_y^n$ wird sich im allgemeinen in zwei Theile trennen lassen, einen
Theil $M = (xy) \sum Q_i^{(1)}$, der also $(xy)$ zum Factor hat, und einen
Theil
\weq{1}{N = \sum c_i\,G_i,}
der diesen Factor nicht besitzt. Sollten zufälliger Weise in $P_y^n = 0$
alle Glieder diesen Factor enthalten, so dividire man mit der höchsten
Potenz von $(xy)$ diese Identität.

Setzen wir alsdann in $P_y^n = 0$ einen Moment $y = x$, so verschwindet
wegen des Factors $(xx)$ der erste Theil, und demnach auch der zweite,
d.\,h. wir haben
\weq{2}{N = \sum c_i\,H_i = 0,}
wenn wir die Glieder $G_i$ für $x = y$ mit $H_i$ bezeichnen. Da aber die
Glieder $H_i$ um das Symbol $a$ weniger Symbole besitzen als die ursprünglichen
Glieder in $F(A_i)$, so kann man nach Voraussetzung schreiben:
\weq{3}{N = \sum c_i\,H_i = \sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\varphi_\lambda = 0.}

Bilden wir nun wieder die $n^{\text{te}}$ Polare von $\sum c_i\,H_i$, wobei die
Polare von $H_i$ mit $\bar G_i$ bezeichnet sei, dann ist, weil die Glieder $G_i$
in (1) Glieder dieser Polaren sein müssen [vergl. Nr.~\XR{25}, (I)]:
\[
G_i = \bar G_i + (xy) \sum \varrho_i\,Q_i^{(2)},
\]
also
\[
\sum c_i\,G_i = \sum c_i\,\bar G_i + (xy) \sum \bar \varrho_i\,Q_i^{(3)},
\]
oder, weil $\sum c_i\,G_i = N$, und $\sum c_i\,\bar G_i = \big[\sum c_i\,H_i\big]_{y^n}$,
mit Benutzung von Gleichung (1) und (3)
\[
N = \Big[\sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\varphi_\lambda\Big]_{y^n} + (xy) \sum \bar \varrho_i\,Q_i^{(3)}.
\]

\Folio{134}Addiren wir hiezu:
\[
M = (xy) \sum Q_i^{(1)},
\]
so erhalten wir:
\[
P_y^n = \Big[\sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\varphi_\lambda\Big]_{y^\mu} + (xy) \sum \lambda_i\,Q_i^{(4)}.
\]

Ersetzen wir endlich hierin $y$ wieder durch $a$, so geht $P_y^\mu$ in
$\sum F(A_i)$ über, wobei die späteren Posten $F(A_i)$ aus dem ersten durch
Vertauschung von $a$ mit $b$, resp. $c$, $d$, \dots\ etc. entstehen. Da sonach
alle diese Posten einander gleich sind und nur $\mu$ Symbole $a$, $b$, $c$ \dots\
$m$ vorhanden sind, so wird:
\[
\mu\,F(A_i) = \sum F(A_i) = \sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\bar\varphi_\lambda + a_x \sum \bar \lambda_i\,Q_i^{(4)}.
\]

Weil nun $F(A_i)$ sowohl, als auch $\sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\varphi_\lambda$
identisch verschwinden, so verschwindet auch $\sum \bar \lambda_i\,Q_i^{(4)}$,
da aber wegen des abgesonderten Factors $a_x$ diese Relation
$\sum \bar \lambda_i\,Q_i^{(4)} = 0$ einen symbolischen Factor weniger besitzt
als die Relation $F(A_i) = 0$, so lässt sich nach Voraussetzung auch
$\sum \bar \lambda_i\,Q_i^{(4)}$ in die Form
\[
\sum \{(ab)\,c_x + (bc)\,a_x + (ca)\,b_x\}\,\bar \varphi_\lambda
\]
bringen und demnach hat man in der That:
\[
F(A_i) = \sum \{(ab)\,c_x + (bc)\,a_x + (ca)\,b_x\}\,\bar\varphi_\lambda = 0.
\]

\NextFolio{135}\GTheil{Zweiter Theil.}{Die Formen zweiten, dritten und vierten Grades.}

\SecMark{Die Form zweiten Grades: System einer und zweier simultaner Formen}\GSec{11}{Die Form zweiten Grades: System einer und zweier simultaner Formen.}

\Art{118}{118}{118. Ueberblick über die folgenden Untersuchungen}\textit{Ueberblick über die folgenden Untersuchungen.} Wir haben mit
den letzten Paragraphen die allgemeinen Untersuchungen über In- und
Covarianten binärer Formen (so weit sie sich nicht auf Systembildung
und associirte Formen beziehen) abgeschlossen und wenden uns nunmehr
den einzelnen Formen zu, indem wir mit der quadratischen Form
beginnen.

Die ersten Fragen, die wir uns hier stellen, sind die Fragen nach
dem \gesperrt{vollen System} einer quadratischen Form, oder zweier simultaner
Formen. Unter vollem System verstehen wir hier wie später die Gesammtheit
derjenigen Co- und Invarianten, durch welche sich alle übrigen
rational und ganz darstellen lassen. Dieses volle System aufzufinden,
wird immer eine unserer Hauptaufgaben sein. Eine allgemeine Methode,
das \gesperrt{kleinste} volle System aufzufinden, existirt nicht. Es muss immer
erst durch successive Begrenzung der Anzahl gezeigt werden, dass
wirklich keine der in das System aufgenommenen Formen überflüssig
ist, d.\,h. durch die übrigen sich rational und ganz darstellen lässt.
Diese Reduction der Formenanzahl stützt sich insbesondere auf einen
Begriff: den des \gesperrt{Reducenten}, dessen Definition im Laufe dieses
Paragraphen festgestellt wird.

Bei den quadratischen Formen lässt sich das volle System a priori
angeben. Nachdem wir dies für zwei simultane Formen erledigt und
die Relationen zwischen diesen Formen aufgestellt haben, werden wir
in einigen Anwendungen davon Gebrauch machen. Hieran schliessen
wir die Betrachtungen über das volle System dreier quadratischer
Formen, und den mannigfachen Relationen die zwischen den Co- und
Invarianten desselben bestehen. Das System lässt sich dann leicht
allgemein für eine beliebige Anzahl quadratischer Formen erweitern.
Nach diesen Untersuchungen über \gesperrt{allgemeine} Formen zweiten Grades
\Folio{136}wenden wir uns \gesperrt{speciellen} zu, insbesondere solchen, die bei Auflösung
der Gleichungen vierten und fünften Grades eine wesentliche Rolle
spielen.

\Art{119}{119}{119. System einer quadratischen Form}\textit{System einer \Example{68}quadratischen Form.} Es sei die quadratische
Form
\[
f = \bar a_0\,x_1^{\,2} + 2\,\bar a_1\,x_1 x_2 + \bar a_2\,x_2^{\,2}
\]
symbolisch dargestellt durch
\[
f = a_x^2 = b_x^2 = c_x^2 = \text{etc.}
\]

Die erste Ueberschiebung dieser Form über sich selbst ist
\[
(f,\,f) = (ab)\,a_x\,b_x;
\]
diese verschwindet aber identisch, da sie durch Vertauschung der völlig
gleichberechtigten Symbole $a$ und $b$ nur das Vorzeichen ändert, wie
wir bereits auch früher bemerkt haben. Die zweite Ueberschiebung
liefert die bekannte Discriminante
\[
D = (f,\,f)^2 = (ab)^2.
\]
Ihre unsymbolische Gestalt ist (vergl. auch Nr.~\XR{2})
\[
D = 2(\bar a_0\,\bar a_2 - \bar a_1^{\,2}).
\]

Die Ueberschiebung von $f$ über sich selbst führt somit nur auf eine
einzige Form, und da dieselbe Invariante ist, so können wir durch
diesen Process zu keinen weiteren Formen gelangen. Die Frage ist,
hat überhaupt die Form $f$ noch andere Co- und Invarianten und wenn
ja, lassen sich dieselben vielleicht als ganze rationale Functionen von
$f$ und $D$ darstellen.

Wir können zeigen, dass in der That beide Fragen bejaht werden
müssen, und bezeichnen deshalb $f$ und $D$ zusammen als volles System
der quadratischen Form.

Das allgemeinste symbolische Product nämlich, das eine Covariante
von $f$ darstellen kann, ist, weil höhere als erste Potenzen von $a_x$ und
$(ab)$ immer durch $f$ oder $D$ ersetzt werden können, dargestellt durch
\[
P = (ab)(ac) \dots (ik)\,a_x b_x c_x \dots i_x k_x.
\]

Greifen wir irgend einen Klammerfactor $(ab)$ aus diesem Producte
heraus, so müssen, soll $P$ wirkliche und nicht blos symbolische Bedeutung
haben, noch ausser ihm entweder die Factoren $a_x b_x$ oder die Factoren
$(ac)(bc)$ oder $(ad)(bc)$ \dots\ auftreten. Um diese Fälle in einen
zusammenzufassen, sagen wir
\[
Q = (ab)\,a_\xi\,b_\eta
\]
muss ein Theil des Productes $P$ sein, wenn $(ab)$ einer seiner Klammerfactoren
ist. Aber dieser Theil $Q$ lässt sich auf die bekannten Formen
\Folio{137}$f$ oder $D$ zurückführen. Vertauscht man nämlich $a$ und $b$, so kommt
\[
Q = -(ab)\,b_\xi a_\eta,
\]
also
\[
2Q = (ab)(a_\xi b_\eta - b_\xi a_\eta) = (ab)^2(\xi\eta),
\]
oder
\[
Q = \frac{1}{2}\,D\cdot(\xi\eta).
\]

Das Product $P$ hat also die Discriminante $D$ als Factor, und die Ursache liegt in dem Auftreten des Klammerfactors $(ab)$. Durch Absonderung dieses Factors $D$ wird $P$ auf ein einfacheres Product $P_1$ zurückgeführt; es ist, wie wir uns in Zukunft ausdrücken werden, \gesperrt{reducibel} auf $D$ und $P_1$. In $P_1$ treten aber immer nur Klammerfactoren vom Typus $(ab)$ auf, an deren Stelle wieder die Discriminante $D$ eingeführt werden kann. Was übrig bleibt ist eine Constante mal einer Potenz der Form $f$. $P$ ist also reducibel auf $D^\mu\cdot f^\nu$; d.\,h. irgend ein symbolisches Product $P$ ist rational durch $D$ und $f$ darstellbar.

\Art{120}{120}{120. Auflösung der quadratischen Gleichung}\textit{Auflösung der quadratischen Gleichung.} Eine Gleichung ist als gelöst zu betrachten, wenn sie in ihre Linearfactoren zerfällt. Diese Zerfällung kann man für
\[
f(x) = a_x^2 = b_x^2 = \ldots
\]
folgendermassen bewerkstelligen.

Quadrirt man die Identität
\[
(ab)(xy) = (a_x b_y - b_x a_y),
\]
so kommt:
\[
D\cdot(xy)^2 = a_x^2 b_y^2 + b_x^2 a_y^2 - 2a_x a_y b_x b_y.
\]

Es ist aber $a_x a_y = b_x b_y = f_y$ und demnach wird:
\[
D\cdot(xy)^2 = 2f(x)\cdot f(y) - 2f_y^2,
\]
oder
\[
f(x)\cdot f(y) = f_y^2 + \frac{D}{2}\,(xy)^2.
\]
Hieraus folgt:
\[
f(x) = \frac{1}{f(y)}\left\{f_y + (xy)\sqrt{-\frac{D}{2}}\right\}\cdot\left\{f_y - (xy)\sqrt{-\frac{D}{2}}\right\}.
\]

Die rechte Seite dieser Gleichung besteht aus zwei in $x$ linearen Factoren, wobei $y$ nur als willkürlicher Parameter fungirt, so dass die Lösung als eine ganz allgemeine erscheint. Wollen wir die specielle für die gewöhnliche Gleichung zweiten Grades, so brauchen wir nur
\[
y_1 = 1\,, \quad y_2 = 0
\]
zu setzen und erhalten alsdann die bekannte Zerfällung:
\weq{I}{f(x) = \frac{1}{a_0}\left\{a_0 x_1 + a_1 x_2 - x_2\sqrt{-\frac{D}{2}}\right\}\left\{a_0 x_1 + a_1 x_2 + x_2\sqrt{-\frac{D}{2}}\right\}.}

\NextFolio{138}\Art{121}{121}{121. Darstellung der Discriminante in den Coefficienten der Linearfactoren von f}\textit{Darstellung der \Example{18}Discriminante in den Coefficienten der Linearfactoren von $f$.} Bezeichnen wir in (I) die beiden Klammern rechts mit $p_x$ und $q_x$, setzen wir also, indem wir $\dfrac{1}{a_0}$ in einen dieser Factoren hereinziehen,
\[
f = p\cdot q,
\]
dann ist
\[
D = -\frac{1}{2}\,(pq)^2.
\]

Denn $D$ ist als zweite Ueberschiebung von $f$ über sich selbst dargestellt durch (vergl. Nr.~\XR{38}, I)
\[
\begin{aligned}
D &= (p_x q_x,\, p_x' q_x')^2 \\
&= \frac{1}{2}\,\{(pp')(qq') + (pq')(qp')\}.
\end{aligned}
\]

Da aber $p$ und $q$ lineare Formen sind, so sind ihre symbolischen Coefficienten gleich ihren wirklichen, und demnach ist:
\[
p = p'\,, \quad q = q',
\]
also
\[
(pp') = 0\,, \quad (qq') = 0 \quad \text{und} \quad (pq') = -(qp') = +(pq).
\]
Daher wird:
\[
D = \frac{1}{2}\,(pq)(qp) = -\frac{1}{2}\,(pq)^2.
\]

Das gleiche Resultat erhält man auch durch folgende Ueberlegung. Die Form $D=(ab)^2$ geht aus $f=a_x^2$ hervor, wenn man $x$ durch $b$, d.\,h. $x_1$ durch $b_2$ und $x_2$ durch $-b_1$ ersetzt. Wenn also
\[
f = p_x q_x = a_x^2,
\]
dann ist:
\[
D = (pb)(qb) = (ab)^2.
\]
Das symbolische Product $(bp)(bq)$ geht aber aus der ersten Polare
\[
2f_y = 2b_x b_y = p_x q_y + q_x p_y
\]
hervor, wenn man $x$ durch $p$, $y$ durch $q$ ersetzt; dies liefert die Beziehung:
\[
2(bp)(bq) = (qp)(pq) = -(pq)^2,
\]
und somit:
\[
D = -\frac{1}{2}\,(pq)^2.
\]

\Art{122}{122}{122. Simultanes System zweier quadratischer Formen}\textit{\Example{79}Simultanes System zweier quadratischer Formen.} Das volle simultane System zweier quadratischer Formen
\[
f = a_x^2\,, \quad \varphi = \alpha_x^2
\]
lässt sich nach den vorausgegangenen Entwicklungen leicht a priori angeben. Es besteht einmal aus denjenigen In- und Covarianten, welche die einzelnen Formen selbst besitzen, also aus den vier Formen
\[
\FolioM{139}\begin{aligned}
f &= a_x^2\,, & D_1 &= A_{ff} = (ab)^2, \\
\varphi &= \alpha_x^2\,, & D_2 &= A_{\varphi\varphi} = (\alpha\beta)^2,
\end{aligned}
\]
ferner aus jenen, welche durch Ueberschiebung von $f$ über $\varphi$ entstehen, also aus den zwei weitern Formen:
\[
\begin{aligned}
(f,\,\varphi) &= \vartheta_x^2 = \vartheta \\
(f,\,\varphi)^2 &= A_{f\varphi}.
\end{aligned}
\]

Da hiebei eine neue Covariante $\vartheta$ auftritt, so würden sich hieran jene Formen anschliessen, welche durch Ueberschiebung von $\vartheta$ über sich selbst und über $f$ und $\varphi$ sich ergeben. Indess entstehen aus diesen Ueberschiebungen keine neuen Formen; vielmehr lässt sich zeigen:
\begin{quote}
\glqq Das volle simultane System der beiden quadratischen Formen $f$ und $\varphi$ besteht aus den sechs Formen
\[
f,\ \varphi,\ A_{ff},\ A_{\varphi\varphi},\ \vartheta,\ A_{f\varphi};
\]
alle übrigen In- und Covarianten sind ganze und rationale Functionen derselben.\grqq{}
\end{quote}

\Art{123}{123}{123. Gedankengang im Beweise dieses Satzes}\textit{Gedankengang im Beweise dieses Satzes.} Das allgemeinste symbolische Product, das eine neue simultane Covariante von $f$ und $\varphi$ darstellen kann, wird die Symbole
\[
a,\ b,\ c,\ \ldots\,;\quad \alpha,\ \beta,\ \gamma,\ \ldots\,;\quad \vartheta,\ \vartheta_1,\ \vartheta_2,\ \ldots
\]
enthalten, da es aus den Formen $f$, $\varphi$, $\vartheta$ durch Ueberschiebung entstanden sein muss. Doch ist von vornherein klar, dass wir nur solche Producte zu untersuchen brauchen, in denen die Factoren erster Art, wie $a_x$, $\alpha_x$, $\vartheta_x$ nur in ersten Potenzen auftreten. Denn im andern Falle liessen sich ja sofort die bekannten Covarianten $f$, $\varphi$, $\vartheta$ des Systemes als Factoren absondern.

Was die Klammerfactoren betrifft, so können sie, da die Grundformen $f$, $\varphi$, $\vartheta$ selbst nur vom zweiten Grade sind, nur in ersten oder zweiten Potenzen auftreten. Die überhaupt denkbaren Klammerfactoren sind aber folgende sechs:
\weq{A}{(ab),\ (\alpha\beta),\ (a\alpha)\,;\quad (\vartheta\vartheta_1),\ (a\vartheta),\ (\alpha\vartheta).}

Wir zeigen nun zuerst:
\begin{quote}
\glqq Ein symbolisches Product, das einen solchen Factor quadratisch enthält, ist reducibel, d.\,h. es enthält Factoren, die sich aus den ursprünglichen Invarianten $A_{ff}$, $A_{\varphi\varphi}$, $A_{f\varphi}$ zusammensetzen.\grqq{}
\end{quote}

In zweiter Linie beweisen wir:
\begin{quote}
\glqq Ein symbolisches Product, in welchem ein solcher Factor linear auftritt, ist reducibel, d.\,h. es enthält Factoren, welche rationale ganze Functionen der ursprünglichen sechs Co- und Invarianten sind.\grqq{}
\end{quote}

\NextFolio{140}\Art{124}{124}{124. Begriff der Reducibilität und des Reducenten}\textit{Begriff der Reducibilität und des Reducenten.} Ich will hiebei zunächst die Begriffe der Reducibilität und des Reducenten, wie wir sie für jetzt, wie für später nöthig haben, fest umgrenzen. Ein symbolisches Product ist in drei Fällen als \gesperrt{reducibel} anzusehen: Erstens, wenn es identisch verschwindet; zweitens, wenn es bereits bekannte Formen, die in dem System schon aufgenommen sind, insbesondere Invarianten zu Factoren hat, oder gar durch solche Formen vollständig dargestellt werden kann; drittens, wenn es sich in andere symbolische Producte überführen lässt, die bereits als reducibel erkannt wurden, was sich oft dadurch schon ausweist, dass man es auf ein Product mit weniger bereits bekannten Symbolen zu reduciren vermag. (Vergl. auch Nr.~\XR{144}.)

Von den in einem solchen reduciblen Producte auftretenden Klammerfactoren sind alsdann insbesondere jene von Bedeutung, kraft deren die Reducibilität eintritt. Sie erhalten den Namen \glqq \gesperrt{Reducent}\grqq{}, sobald \gesperrt{jedes} symbolische Product, welches sie besitzt, reducibel ist. Hiezu ist nur nöthig, dass das ursprüngliche Product $P$, welches aus ihm und seinen Symbolen allein construirt ist, und alle aus $P$ durch Faltung entstehenden Producte $P_i$ reducible Formen sind. Denn ein beliebiges Product $\Pi$, das den betreffenden Reducenten besitzt, kann stets durch Ueberschiebungen dargestellt werden, welche diese reduciblen Formen $P$ und $P_i$ mit geeigneten andern Formen bilden. (Vergl. Nr.~\XR{46}.) Und diese Ueberschiebungen sind reducibel, wenn $P$ und $P_i$ es waren. (Vergleiche auch Nr.~\XR{144}.)

\Art{125}{125}{125. Beweis, dass alle Producte, welche einen der sechs Factoren (A) quadratisch enthalten, reducibel sind}\textit{Beweis, dass alle Producte, welche einen der sechs Factoren (A) quadratisch enthalten, reducibel sind.} Da die Grössen $(ab)^2$, $(\alpha\beta)^2$, $(a\alpha)^2$ nicht anderes als die Invarianten $A_{ff}$, $A_{\varphi\varphi}$, $A_{f\varphi}$ des Systemes sind, so können wir von vornherein von Producten mit diesen Klammerfactoren absehen.

Die Grösse $(\vartheta\vartheta_1)^2$ ist die Discriminante $A_{\vartheta\vartheta}$ der Form $\vartheta$, wir können zeigen, dass sie durch die drei Invarianten des Systemes ausdrückbar ist.

Zu dem Zwecke wollen wir diese Discriminante noch durch andere symbolische Producte darstellen, aus deren Vergleichung alsdann die Reducibilität ersichtlich ist.

Zunächst ersetzen wir in $(\vartheta\vartheta_1)^2$ das Symbol $\vartheta_1$ durch die ursprünglichen Symbole $a$, $\alpha$, gemäss der Definition
\[
\vartheta_{1x}^2 = (a\alpha)\,a_x \alpha_x,
\]
und erhalten so:
\weq{1}{(\vartheta\vartheta_1)^2 = (a\alpha)(\vartheta\alpha)(\vartheta a).}

\Folio{141}Das symbolische Product rechts erhalten wir aber auch, wenn wir
ein Glied der ersten Polare von $\vartheta_x^2 = (b\beta)\,b_x\beta_x$ in die Reihe (VIII)
\S~7 entwickeln. Es ist nämlich:
\weq{2}{(b\beta)\,b_x\beta_y = \{(b\beta)\,b_x\beta_x\}_y + \frac{1}{2}\,(b\beta)^2(xy),}
oder, indem wir nun $x$ durch $a$, $y$ durch $\alpha$ ersetzen und die Symbole
$\vartheta_x^2$, $A_{f\varphi}$ für $(b\beta)\,b_x\beta_x$, resp. $(b\beta)^2$ einführen und mit $(a\alpha)$
multipliciren:
\weq{3}{(b\beta)(ba)(\beta\alpha)(a\alpha) = (\vartheta a)(\vartheta\alpha)(a\alpha) + \frac{1}{2}\,A_{f\varphi}\cdot(a\alpha)^2.}

Hierin tritt bereits das symbolische Product der Gleichung (1)
auf, und da $(a\alpha)^2 = A_{f\varphi}$, so handelt es sich nur mehr darum, auch
die linke Seite dieser Gleichung (3) auf bekannte Formen zurückzuführen. Es ist aber, wenn wir darin $a$ mit $b$ vertauschen, und die
halbe Summe der so entstehenden Producte nehmen:
\[
(b\beta)(ba)(\beta\alpha)(a\alpha) = \frac{1}{2}\,(ab)(\alpha\beta)\{(a\alpha)(b\beta) - (b\alpha)(a\beta)\}
\]
oder
\weq{4}{= \frac{1}{2}\,(ab)^2(\alpha\beta)^2 = \frac{1}{2}\,A_{ff}\cdot A_{\varphi\varphi},}
wie der Identitätssatz unmittelbar liefert. Demnach erhalten wir aus
Gleichung (3) und (4)
\weq{5}{\frac{1}{2}\,\{A_{ff}\cdot A_{\varphi\varphi} - A_{f\varphi}^2\} = (a\alpha)(\vartheta\alpha)(\vartheta a),}
oder durch Vergleichung mit (1)
\weq{6}{(\vartheta\vartheta_1)^2 = \frac{1}{2}\,\{A_{ff}A_{\varphi\varphi} - A_{f\varphi}^2\},}
d.\,h.: \glqq Jedes symbolische Product mit dem Factor $(\vartheta\vartheta_1)^2$ ist
reducibel.\grqq{}
Dies gilt aber auch für symbolische Producte mit den Factoren
$(a\vartheta)^2$ und $(\alpha\vartheta)^2$. Denn es ist:
\weq{7}{
\left.
\begin{aligned}
0 &= A_{f\vartheta} = (a\vartheta)^2 = (b\alpha)(ab)(a\alpha) \\
0 &= A_{\varphi\vartheta} = (\alpha\vartheta)^2 = (a\beta)(\alpha a)(\alpha\beta)
\end{aligned}
\right\},
}
wie man unmittelbar erkennt, da die symbolischen Producte rechts
durch Vertauschung gleichberechtigter Symbole nur ihr Vorzeichen
ändern. Wir haben somit den Satz bewiesen:
\begin{quote}
\glqq Alle symbolischen Producte, welche einen der sechs möglichen
Klammerfactoren \gesperrt{quadratisch} enthalten, sind reducibel.\grqq{}
\end{quote}

Es erübrigt also nur noch, dieselbe Eigenschaft für symbolische
Producte nachzuweisen, welche diese Factoren linear besitzen.

\Art{126}{126}{126. Beweis, dass alle Producte, welche einen der sechs Factoren (A) in Nr. 123 linear enthalten, reducibel sind}\textit{Beweis, dass alle Producte, welche einen der sechs Factoren (A)
in Nr.~\XR{123} linear enthalten, reducibel sind.}

\Folio{142}Die Factoren $(ab)$ und $(\alpha\beta)$ haben wir bereits in Nr.~\XR{119} als Reducenten
erkannt; genau dieselbe Eigenschaft besitzt $(\vartheta\vartheta_1)$ aus gleichen Gründen.
Es bleiben also nur noch Producte mit den linearen Klammerfactoren
$(a\alpha)$, $(a\vartheta)$, $(\alpha\vartheta)$ zu untersuchen. Ein Product, das den Factor $(a\vartheta)$
oder $(\alpha\vartheta)$ besitzt, muss auch noch die Factoren $a_\xi\vartheta_\eta$ resp.
$\alpha_\xi\vartheta_\eta$ enthalten, wobei die Grössen $\xi$, $\eta$ für irgend welche andere
Symbole oder Variable stehen mögen. Wir brauchen also nur zu zeigen, dass
\[
(a\vartheta)\,a_\xi\,\vartheta_\eta \quad \text{und} \quad (\alpha\vartheta)\,\alpha_\xi\,\vartheta_\eta
\]
reducibel sind. Dies erkennen wir aber auf folgende Weise. Da $(a\vartheta)$
und $(\alpha\vartheta)$ die Klammerfactoren der Functionaldeterminanten $(f,\ \vartheta)$
und $(\varphi,\ \vartheta)$ sind, so sind sie sicher Reducenten, wenn diese Formen
und die aus ihnen durch Faltung entstehenden reducibel sind. Es
sind aber $(f,\ \vartheta)$ und $(\varphi,\ \vartheta)$ Functionaldeterminanten von Functionaldeterminanten, und als solche nach den früher gegebenen allgemeinen
Theorien stets durch einfachere Formen darstellbar. In der That
liefert Nr.~\XR{52}, (I) und (II) direct:
\[
\begin{aligned}
(f,\ \vartheta) &= \frac{1}{2}\,\{A_{f\varphi}\cdot f - A_{ff}\cdot\varphi\}\\
(\vartheta,\ \varphi) &= \frac{1}{2}\,\{A_{f\varphi}\cdot\varphi - A_{\varphi\varphi}\cdot f\}.
\end{aligned}
\]

Die aus $(f,\ \vartheta)$ und $(\vartheta,\ \varphi)$ durch Faltung entstehenden Formen
$A_{f\vartheta}$ und $A_{\varphi\vartheta}$ sind aber gleichfalls reducibel, da sie verschwinden;
demnach sind $(a\vartheta)$ und $(\alpha\vartheta)$ in der That Reducenten.

Man kann die Reducibilität der Formen $(a\vartheta)\,a_\xi\vartheta_\eta$ und $(\alpha\vartheta)\,\alpha_\xi\vartheta_\eta$
auch in anderer Weise einfach zeigen. Aus den Formeln Nr.~\XR{51}, (II)
erhält man nämlich direct:
\[
\begin{aligned}
(a\vartheta)\,\vartheta_\eta\,a_\xi &= (f,\ \vartheta)_\eta = \frac{1}{2}\,\{A_{f\varphi}\cdot f_\xi\cdot f_\eta - A_{ff}\ \cdot\varphi_\xi\cdot\varphi_\eta\}\\
-(\alpha\vartheta)\,\vartheta_\eta\,\alpha_\xi &= (\vartheta,\ \varphi)_\eta = \frac{1}{2}\,\{A_{f\varphi}\cdot\varphi_\xi\cdot\varphi_\eta - A_{\varphi\varphi}\cdot f_\xi\cdot f_\eta\}.
\end{aligned}
\]

Die symbolischen Producte rechts enthalten neben den bekannten
drei Invarianten des Systemes nur mehr ein Symbol $a$, respective
$\alpha$, also \gesperrt{weniger} Symbole wie die Ausdrücke links, wodurch deren
Reducibilität nachgewiesen ist.

Es erübrigt noch, die Reducibilität von Producten mit dem Klammerfactor $(a\alpha)$, oder, was dasselbe ist, mit dem Theilproduct $(a\alpha)\,a_\xi\alpha_\eta$
nachzuweisen. Sie ergiebt sich direct aus Nr.~\XR{125}, (2), wonach:
\[
(a\alpha)\,a_\xi\,\alpha_\eta = \vartheta_\xi\,\vartheta_\eta + \frac{1}{2}\,A_{f\varphi}\,(\xi\eta).
\]

\Folio{143}Die rechte Seite enthält nur reducible Glieder, das zweite wegen
des Factors $A_{f\varphi}$, das erste, da wir für jeden Klammerfactor mit dem
Symbol $\vartheta$ bereits die Eigenschaft nachgewiesen haben, ein Product,
dem er angehört, reducibel zu machen.

Wir sind also damit zu dem Resultate gelangt, dass jedes symbolische Product, welches irgend einen der sechs möglichen Klammerfactoren linear enthält, auf die sechs bekannten Formen reducirt
werden kann.
\begin{quote}
\glqq Demnach sind alle sechs Klammerfactoren

\[
(ab),\ (\alpha\beta),\ (a\alpha);\quad (a\vartheta),\ (\alpha\vartheta),\ (\vartheta\vartheta)
\]

Reducenten, und es lassen sich alle Co- und Invarianten der
Formen $f$ und $\varphi$ ganz und rational durch die Formen

\[
f,\ \varphi,\ \vartheta,\ A_{ff},\ A_{\varphi\varphi},\ A_{f\varphi}
\]

darstellen.\grqq{}
\end{quote}

\Art{127}{127}{127. Zusammenfassung der gewonnenen Relationen}\textit{Zusammenfassung der gewonnenen Relationen.} Ich will nur
noch tabellarisch auf die wichtigeren Relationen, die bei dieser Untersuchung sich ergeben haben, aufmerksam machen, indem ich sie im
Folgenden zusammenstelle. Ist $f = a_x^2$, $\varphi = \alpha_x^2$, $\vartheta = (a\alpha)\,a_x\,\alpha_x$, so
hat man:
\[
\begin{array}{rll}
(1) & 2A_{\vartheta\vartheta} = A_{ff}A_{\varphi\varphi} - A_{f\varphi}^2 & \text{(Nr.~\XR{125})} \\[4pt]
(2) & A_{f\vartheta} = 0,\quad A_{\varphi\vartheta} = 0 & \text{(Nr.~\XR{125})} \\[4pt]
(3) & 2(\vartheta,\ f) = A_{ff}\cdot\varphi - A_{f\varphi}\cdot f & \text{(Nr.~\XR{126})} \\[4pt]
    & 2(\varphi,\ \vartheta) = A_{\varphi\varphi}\cdot f - A_{f\varphi}\cdot\varphi. &
\end{array}
\]

Hiezu tritt:
\weq{4}{-2\vartheta^2 = A_{ff}\varphi^2 - 2A_{f\varphi}f\varphi + A_{\varphi\varphi}f^2,}
eine Relation (4), welche zwar hier nicht neuerdings abgeleitet wurde,
die sich aber unmittelbar aus der allgemeineren Nr.~\XR{48}, (I) ergiebt.

\Art{128}{128}{128. Erste Anwendung. Ist ϑ identisch Null, so sind f und φ einander proportional}\textit{Erste Anwendung. Ist $\vartheta$ identisch Null, so sind $f$ und $\varphi$ einander proportional.} Wir zeigen zuerst, dass $\vartheta = 0$ die \gesperrt{hinreichende} Bedingung ist, damit die Gleichung besteht
\[
f = \varrho \cdot \varphi,
\]
wo $\varrho$ ein Proportionalitätsfactor. Es ist nämlich
\[
2\vartheta_x\vartheta_y = (a\alpha)\{a_x\alpha_y + \alpha_x a_y\},
\]
und weil nach dem Productsatze:
\[
(xy) = \frac{1}{(a\alpha)}\{a_x\alpha_y - \alpha_x a_y\},
\]
so folgt durch Multiplication beider Gleichungen
\[
2(xy)\vartheta_x\vartheta_y = a_x^2\alpha_x^2 - a_y^2\alpha_x^2.
\]
\Folio{144}Wenn nun $\vartheta = 0$, dann ist auch $\vartheta_y = 0$, also wird in diesem Falle:
\[
a_x^2\,\alpha_y^2 = a_y^2\,\alpha_x^2,
\]
oder
\[
a_x^2 = \frac{a_y^2}{\alpha_y^2}\cdot\alpha_x^2 = \varrho\cdot\alpha_x^2.
\]

Die Bedingung $\vartheta = 0$ ist aber nicht nur hinreichend, sondern
auch nothwendig. Denn wenn
\[
\alpha_x^2 = \frac{1}{\varrho}\,a_x^2 = \frac{1}{\varrho}\,b_x^2,
\]
dann ist
\[
\vartheta = (a_x^2,\ \alpha_x^2) = \frac{1}{\varrho}\,(a_x^2,\ b_x^2) = \frac{1}{\varrho}\,(ab)\,a_x\,b_x = 0.
\]

\Art{129}{129}{129. Zweite Anwendung. Ist Aϑϑ identisch null, so besitzen f und φ einen gemeinsamen linearen Factor}\textit{Zweite Anwendung. Ist $A_{\vartheta\vartheta}$ identisch null, so besitzen $f$ und $\varphi$ einen gemeinsamen linearen Factor.} Diese Bedingung ist nothwendig; denn wenn $f$ und $\varphi$ einen gemeinsamen linearen Factor besitzen, also etwa
\[
\begin{aligned}
f &= p_x\,q_x\\
\varphi &= p_x\,r_x
\end{aligned}
\]
ist, dann wird $\vartheta$ ein reines Quadrat. Denn man hat nach Nr.~\XR{38}, (I)
\[
\vartheta = (p_x\,q_x,\ p_x\,r_x) = \frac{1}{4}\,\{(pp)\,q_x\,r_x + (pr)\,q_x\,p_x + (qp)\,p_x\,r_x + (qr)\,p_x^2\}.
\]
Da aber $(pp) = 0$ und $(pr)\,q_x + (qp)\,r_x = (qr)\,p_x$, so wird
\[
\vartheta = \frac{1}{4}\,\{(qr)\,p_x^2 + (qr)\,p_x^2\},
\]
oder
\[
\vartheta = \frac{1}{2}\,(qr)\cdot p_x^2.
\]
Die Functionaldeterminante $\vartheta$ ist also das Quadrat des gemeinsamen
linearen Factors $p_x$ und demnach $A_{\vartheta\vartheta}$ als Discriminante identisch null.

Die Bedingung $A_{\vartheta\vartheta} = 0$ ist aber auch hinreichend. Denn wenn
\[
A_{\vartheta\vartheta} = 0,
\]
dann ist
\[
\vartheta = m_x^2,
\]
wo $m_x$ eine lineare Form ist. Die zweite Ueberschiebung von $f = a_x^2$
über $\vartheta = m_x^2$ ist sodann
\[
A_{f\vartheta} = (am)^2 = a_m^2.
\]

Wir wissen aber, dass $A_{f\vartheta}$ wie $A_{\varphi\vartheta}$ identisch verschwinden; es
ist also sowohl
\[
a_m^2 = 0,
\]
als auch
\[
\alpha_m^2 = 0,
\]
\Folio{145}d.\,h. die Formen $a_x^2$ und $\alpha_x^2$ werden identisch null für $x=m$, oder was das
Nämliche ist, sie besitzen einen gemeinschaftlichen linearen Factor $m_x$.

Da also $A_{\vartheta\vartheta}=0$ die nothwendige und hinreichende Bedingung ist,
dass $f$ und $\varphi$ einen gemeinsamen Factor besitzen, so muss $A_{\vartheta\vartheta}$
der Resultante $R_{f,\varphi}$ beider Formen proportional sein. Die
Proportionalitätsconstante kann nur ein Zahlenfactor sein, da sowohl $A_{\vartheta\vartheta}$
als auch $R_{f,\varphi}$ vom vierten Grade in den Coefficienten beider Formen ist. Man
findet durch ein beliebiges Beispiel leicht:
\[
R_{f,\varphi} = -2A_{\vartheta\vartheta} = A_{f\varphi}^2 - A_{ff}A_{\varphi\varphi}.
\]

\textit{Anmerkung.} Die Identität:
\[
2\vartheta = (qr)\cdot p_x^2
\]
lehrt zugleich, wie man den gemeinschaftlichen Factor ermitteln kann. Denn vergleicht
man in der ersten Polare
\[
2\vartheta_x\vartheta_y = (qr)p_xp_y
\]
die Coefficienten von $y_1$ und $y_2$, so erhält man:
\[
\begin{aligned}
2\vartheta_x\vartheta_1 &= (qr)p_xp_1\\
2\vartheta_x\vartheta_2 &= (qr)p_xp_2,
\end{aligned}
\]
und somit durch Division:
\weq{1}{\vartheta_x\vartheta_1 : \vartheta_x\vartheta_2 = p_1:p_2}
für \gesperrt{jeden} Werth von $x$. Die beiden ersten partiellen Differentialquotienten von
$\vartheta$ sind sonach den Coefficienten des gemeinschaftlichen linearen Factors von
$f$ und $\varphi$ proportional; dies gilt insbesondere beispielsweise für $x_1=1,
x_2=0$, für welchen Fall Gleichung (1) in
\weq{2}{\bar\vartheta_0 : \bar\vartheta_1 = p_1 : p_2}
übergeht. Es ist aber nach Nr.~\XR{47}, (II)
\[
\vartheta = \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 \\ \bar\alpha_0 & \alpha_1 & \alpha_2 \\ x_1^2 & -x_1x_2 & x_2^2 \end{vmatrix} = \bar\vartheta_0 x_1^2 + 2\bar\vartheta_1 x_1x_2 + \bar\vartheta_2 x_2^2,
\]
wobei
\[
\bar\vartheta_0 = (\bar a_1\bar\alpha_2), \quad \bar\vartheta_1 = \frac{1}{2}(\bar a_0\bar\alpha_2), \quad \bar\vartheta_2=(\bar a_0\bar\alpha_1).
\]

Durch Substitution dieser Werthe in (2) erhalten wir:
\weq{3}{\frac{p_1}{p_2} = \frac{2(\bar a_1\bar\alpha_2)}{(\bar a_0\bar\alpha_2)}.}

\Art{130}{130}{130. Dritte Anwendung. Kanonische Form für zwei simultane quadratische Formen}\textit{Dritte Anwendung. Kanonische Form für zwei simultane
quadratische Formen.} Wir stellen uns die Aufgabe, zwei solche lineare
\Folio{146}Formen $r_x$ und $s_x$ zu ermitteln, dass durch dieselbe Transformation $f$ und
$\varphi$ gleichzeitig die Gestalt erhalten:
\weq{I}{\left.\begin{aligned} f &= \lambda_1 r_x^2 + \lambda_2 s_x^2\\ \varphi &= \mu_1 r_x^2 + \mu_2 s_x^2\end{aligned}\right\}.}

Die erste Untersuchung zur Lösung solcher Aufgaben ist immer: Wie gestaltet sich
das simultane Formensystem, wenn wir $f$ und $\varphi$ bereits in dieser kanonischen
Form zu Grunde legen? Es ergiebt sich sofort, dass $\vartheta$ das Product der beiden
linearen Formen $r_x$ und $s_x$ ist, bis auf einen constanten Factor. Denn man erhält:
\[
\begin{aligned}
\vartheta &= (f,\varphi) = (\lambda_1 r_x^2 + \lambda_2 s_x^3,\ \mu_1 r_x^2 + \mu_2 s_x^2)
\\
&= \lambda_1\mu_1(r_x^2,r_x^2) + \lambda_1\mu_2(r_x^2,s_x^2) + \lambda_2\mu_1(s_x^2,r_x^2) + \lambda_2\mu_2(s_x^2,s_x^2)
\\
&= \lambda_1\mu_2(rs)r_xs_x - \lambda_2\mu_1(rs)r_xs_x
\\
&= (\lambda\mu)(rs)r_xs_x.
\end{aligned}
\]

Wir lernen daraus: Die Factoren $r_x$ und $s_x$, durch welche sich $f$ und $\varphi$
gleichzeitig in die kanonische Form (I) bringen lassen, sind den linearen Factoren
von $\vartheta$ proportional. Damit also überhaupt diese Darstellung möglich ist,
muss $\vartheta$ wirklich zwei verschiedene lineare Factoren besitzen, d.\,h. $f$ und
$\varphi$ dürfen keinen Factor gemeinsam haben.

Die Einführung dieser beiden linearen Factoren von $\vartheta$ ist aber auch
hinreichend, um $f$ und $\varphi$ gleichzeitig als Summe zweier Quadrate darzustellen.
Denn sei
\[
\vartheta = r_x \cdot s_x,
\]
dann ist nach Nr.~\XR{126} (2):
\weq{1}{\left.\begin{aligned} A_{f\vartheta} &= (as)(ar) = 0\\ A_{\varphi\vartheta} &= (\alpha s)(\alpha r) = 0\end{aligned}\right\}.}

Nun hat man gemäss dem Identitätssatze:
\[
\begin{aligned}
a_x(rs) &= r_x(as) - s_x(ar)\\
\alpha_x(rs) &= r_x(\alpha s) - s_x(\alpha r).
\end{aligned}
\]

Also, indem man beide Identitäten quadrirt, und berücksichtigt, dass wegen der
Relationen (1) die mittleren Glieder rechts verschwinden:
\weq{II}{\left.\begin{aligned} f\cdot(rs)^2 &= r_x^2(as)^2 + s_x^2(ar)^2\\ \varphi\cdot(rs)^2 &= r_x^2(\alpha s)^2 + s_x^2(\alpha r)^2\end{aligned}\right\},}
wodurch in der That $f$ und $\varphi$ als Summen zweier Quadrate dargestellt sind.

Um die Transformation von $f$ und $\varphi$ wirklich auszuführen, wird man sonach
entweder die Form $\vartheta$ in ihre Linearfactoren spalten oder
\Folio{147}einfacher in folgender Weise verfahren. Man multiplicirt die Gleichungen (II) mit
1 resp. $\lambda$ und addirt dieselben; dann erhält man:
\[
f + \lambda\varphi = r_x^2\left\{\frac{(as)^2+\lambda(\alpha s)^2}{(rs)^2}\right\} + s_x^2\left\{\frac{(ar)^2+\lambda(\alpha r)^2}{(rs)^2}\right\}.
\]

Nun lässt sich $\lambda$ so bestimmen, dass der Coefficient von $r_x^2$ oder von
$s_x^2$ verschwindet; in diesem Falle geht dann $f+\lambda\varphi$ gerade in das
Quadrat der linearen Form $s_x$ resp. $r_x$ (bis auf einen constanten Factor) über.
Damit aber $f+\lambda\varphi$ ein reines Quadrat sei, muss die Discriminante:
\[
(f+\lambda\varphi,\ f+\lambda\varphi)^2 = (f,f)^2 + 2\lambda(f,\varphi)^2 + \lambda^2(\varphi,\varphi)^2
\]
identisch verschwinden. Dies liefert eine quadratische Gleichung für $\lambda$,
nämlich:
\[
A_{ff} + 2\lambda A_{f\varphi} + \lambda^2 A_{\varphi\varphi} = 0.
\]

Sind dann $\lambda_1$ und $\lambda_2$ die Wurzeln dieser Gleichung, so ist:
\[
\begin{aligned}
f + \lambda_1\varphi &= m_x^2\\
f + \lambda_2\varphi &= n_x^2,
\end{aligned}
\]
und somit:
\[
\begin{aligned}
f &= \frac{\lambda_2}{\lambda_2-\lambda_1}m_x^2 - \frac{\lambda_1}{\lambda_2-\lambda_1}n_x^2\\
\varphi &= \frac{1}{\lambda_1-\lambda_2}m_x^2 - \frac{1}{\lambda_1-\lambda_2}n_x^2.
\end{aligned}
\]

\SecMark{Die Form zweiten Grades: System dreier und mehr simultaner Formen}\GSec{12}{Die Form zweiten Grades: System dreier und mehr simultaner Formen.}

\Art{131}{131}{131. Das simultane System dreier quadratischer Formen}\textit{Das simultane System dreier quadratischer Formen.} Das volle System
dreier quadratischer Formen $f,\varphi,\psi$ besteht aus folgenden Bildungen.

1) Die Originalformen selbst:
\[
\begin{aligned}
f &= a_x^2 = b_x^2 = \dots\\
\varphi &= \alpha_x^2 = \beta_x^2 = \dots\\
\psi &= r_x^2 = s_x^2 = \dots;
\end{aligned}
\]

2) ihre sechs zweiten Ueberschiebungen:
\[
\begin{aligned}
(f,f)^2 &= A_{ff}, \quad (\varphi,\varphi)^2 = A_{\varphi\varphi}\\
(f,\varphi)^2 &= A_{f\varphi}, \quad (\varphi,\psi)^2 = A_{\varphi\psi}\\
(f,\psi)^2 &= A_{f\psi}, \quad (\psi,\psi)^2 = A_{\psi\psi};
\end{aligned}
\]

3) ihre drei Functionaldeterminanten (schiefe Covarianten):
\[
\begin{aligned}
(\varphi,\psi) &= \vartheta_1 = \vartheta_{1x}^2\\
(\psi,f) &= \vartheta_2 = \vartheta_{2x}^2\\
(f,\varphi) &= \vartheta_3 = \vartheta_{3x}^2;
\end{aligned}
\]

\Folio{148}4) ihre Combinante (die einzige schiefe Invariante):
\[
(a\alpha)(\alpha r)(ar) = \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 \\ \bar\alpha_0 & \bar\alpha_1 & \bar\alpha_2 \\ \bar r_0 & \bar r_1 & \bar r_2 \end{vmatrix} = R_{123},
\]
welch letztere wir bereits in § 1 kennen gelernt haben. Ausser diesen dreizehn
Formen existirt keine, die sich nicht als ganze rationale Function derselben
darstellen liesse.

\Art{132}{132}{132. Alle Producte mit quadratischen Klammerfactoren sind auf diese dreizehn Formen reducibel}\textit{Alle Producte mit quadratischen Klammerfactoren sind auf diese
dreizehn Formen reducibel.} Irgend ein symbolisches Product nämlich, das eine neue
Covariante der drei Formen repräsentiren soll, kann nur folgende Klammerfactoren
\weq{A}{\left.\begin{array}{lcccccc}
1) & (ab) & (\alpha\beta) & (rs) & (a\alpha) & (ar) & (\alpha r)\\
 & (a\vartheta_3) & (a\vartheta_2) & (\alpha\vartheta_1) & (\alpha\vartheta_3) & (r\vartheta_2) & (r\vartheta_1)\\
 & (\vartheta_1\vartheta_1) & (\vartheta_2\vartheta_2) & (\vartheta_3\vartheta_3);\\
2) & (a\vartheta_1) & (\alpha\vartheta_2) & (r\vartheta_3) & (\vartheta_1\vartheta_2) & (\vartheta_1\vartheta_3) & (\vartheta_2\vartheta_3)
\end{array}\right\}}
besitzen und zwar im höchsten Falle in der zweiten Potenz. Was die fünfzehn
Factoren der ersten Gruppe betrifft, so sahen wir bereits bei Aufstellung des
simultanen Systemes \gesperrt{zweier} quadratischer Formen, dass jedes Product, in welchem
sie quadratisch oder linear auftreten, auf die Formen des Systemes reducibel ist.
Unsere Aufgabe ist also nur noch nachzuweisen, dass auch die Klammerfactoren der
\gesperrt{zweiten} Gruppe Reducenten sind. Wir betrachten wiederum zuerst Producte, deren
Klammerfactoren den Exponenten 2 haben. Die Factoren
\[
(a\vartheta_1)^2,\ (\alpha\vartheta_2)^2,\ (r\vartheta_3)^2,\ (\vartheta_1\vartheta_2)^2,\ (\vartheta_1\vartheta_3)^2,\ (\vartheta_2\vartheta_3)^2
\]
gehören zunächst folgenden Ueberschiebungen an:
\begin{gather*}
(f,(\varphi,\psi))^2,\qquad (\varphi,(\psi,f))^2,\qquad (\psi,(f,\varphi))^2 \tag{1}\\
((\varphi,\psi),(\psi,f))^2,\quad ((\varphi,\psi),(f,\varphi))^2,\quad ((\psi,f),(f,\varphi))^2. \tag{2}
\end{gather*}

Es ist aber:
\weq{I}{\begin{aligned} (f,(\varphi,\psi))^2 &= (a_x^2,(\alpha r)\alpha_xr_x)^2 = (a\alpha)(\alpha r)(ar) = R_{123}\\ &= (\varphi,(\psi,f))^2 = (\psi,(f,\varphi))^2,\end{aligned}}
und folglich führen die Ueberschiebungen der Gruppe (1) auf keine neue Form, d.\,h.
Producte mit den Factoren $(a\vartheta_1)^2$, $(\alpha\vartheta_2)^2$,
$(r\vartheta_3)^2$ sind reducibel.

Was die Ueberschiebungen der Gruppe (2) betrifft, so können wir deren
Reducibilität auf folgende Art beweisen. Ich will zuerst den Weg der directen
Rechnung einschlagen. Es ist, wenn $f=a_x^2$, $\varphi=\alpha_x^2$, $\psi=r_x^2$,
$\chi=\mu_x^2$ irgend vier quadratische Formen darstellen:
\[
\FolioM{149}\begin{aligned}
U &= ((f,\varphi),(\psi,\chi))^2 = (a\alpha)(r\mu)(a_x\alpha_x,\ r_x\mu_x)^2\\
&= \frac{1}{2}(a\alpha)(r\mu)\{(ar)(\alpha\mu)+(a\mu)(\alpha r)\}\\
&= \frac{1}{2}(G_1+G_2).
\end{aligned}
\]

Die Differenz der beiden Glieder rechts ist:
\[
G_1-G_2=(a\alpha)(r\mu)\{(ar)(\alpha\mu)-(a\mu)(\alpha r)\},
\]
oder weil:
\[
(ar)(\alpha\mu)-(a\mu)(\alpha r)=(a\alpha)(r\mu)
\]
(Identitätssatz), so erhält man:
\[
G_1-G_2=(a\alpha)^2(r\mu)^2=A_{f\varphi}A_{\psi\chi}.
\]

Addiren wir die beiden Gleichungen:
\[
\begin{aligned}
U &= \frac{1}{2}(G_1+G_2)\\
\frac{1}{2}A_{f\varphi}A_{\psi\chi} &= \frac{1}{2}(G_1-G_2),
\end{aligned}
\]
so erhält man:
\[
U+\frac{1}{2}A_{f\varphi}A_{\psi\chi}=(a\alpha)(r\mu)(ar)(\alpha\mu),
\]
oder, wenn wir auf das symbolische Product rechts den Productsatz anwenden:
\[
U+\frac{1}{2}A_{f\varphi}A_{\psi\chi}=\frac{1}{2}\{A_{f\varphi}A_{\psi\chi}+A_{f\psi}A_{\varphi\chi}-A_{f\chi}A_{\varphi\psi}\},
\]
also
\weq{II}{U=((f,\varphi),(\psi,\chi))^2=\frac{1}{2}\{A_{f\psi}A_{\varphi\chi}-A_{f\chi}A_{\varphi\psi}\}.}

Für $\chi=f$ erhält man hieraus
\[
((f,\varphi),(\psi,f))^2=\frac{1}{2}(A_{f\psi}A_{f\varphi}-A_{ff}A_{\varphi\psi})=A_{\vartheta_3\vartheta_2}.
\]

Man kann das gleiche Resultat rascher durch den Aronhold'schen Process erlangen. Führt man nämlich in die Identität
\[
\begin{aligned}
2(\vartheta_3,\vartheta_3)^2 &= A_{ff}A_{\varphi\varphi}-A_{f\varphi}^2\\
&= (ab)^2(\alpha\beta)^2-(a\alpha)^2(b\beta)^2
\end{aligned}
\]
durch einmaliges Deltairen statt des Symboles $\alpha$ das Symbol $r$ ein, so kommt, weil
\[
\begin{aligned}
\delta(\vartheta_3) &= \delta(f,\varphi)=(f,\psi)=-\vartheta_2\\
-4(\vartheta_3,\vartheta_2)^2 &= 2(ab)^2(\alpha r)^2-2(a\alpha)^2(br)^2,
\end{aligned}
\]
oder
\weq{III}{A_{\vartheta_3\vartheta_2}=-\frac{1}{2}\{A_{ff}A_{\varphi\psi}-A_{f\varphi}A_{f\psi}\}=(\vartheta_3\vartheta_2)^2.}

Analoge Relationen erhält man für $A_{\vartheta_3\vartheta_1}$ und $A_{\vartheta_1\vartheta_2}$. Folglich sind Producte, welche die Factoren $(\vartheta_1\vartheta_2)^2$, $(\vartheta_1\vartheta_3)^2$, $(\vartheta_2\vartheta_3)^2$ besitzen, auf Formen des Systems reducibel.

\NextFolio{150}\Art{133}{133}{133. Producte, welche die Klammerfactoren (A) linear enthalten, sind reducibel}\textit{Producte, welche die Klammerfactoren (A) linear enthalten, sind reducibel.} Es bleiben also nur mehr Producte zu untersuchen, in denen kein Klammerfactor in höherer als in der ersten Potenz auftritt. Auch hier brauchen wir die Reducibilität nur mehr für Producte nachzuweisen, in welchen die letzten sechs Klammerfactoren
\[
(a\vartheta_1)\quad(\alpha\vartheta_2)\quad(r\vartheta_3)\quad(\vartheta_1\vartheta_2)\quad(\vartheta_1\vartheta_3)\quad(\vartheta_2\vartheta_3)
\]
linear auftreten. Der Beweis gestaltet sich genau wie bei zwei simultanen quadratischen Formen. Wir haben nur zu zeigen, dass die Producte
\[
(a\vartheta_1)a_x\vartheta_{1y},\ \ldots,\ (\vartheta_1\vartheta_2)\vartheta_{1x}\vartheta_{2y},\ \ldots
\]
reducibel sind. Die hiezu nöthigen Formeln gehen direct aus der Relation (2) Nr.~\XR{125}
\[
(f,\varphi)_y=(a\alpha)a_x\alpha_y-\frac{1}{2}A_{f\varphi}(xy)
\]
hervor. Ersetzt man hierin nämlich die quadratische Form $\varphi$ durch die quadratische Form $\vartheta_1$, so kommt:
\weq{I}{(f,\vartheta_1)_y=(a\vartheta_1)a_x\vartheta_{1y}-\frac{1}{2}A_{f\vartheta_1}(xy);}
und substituirt man hierin noch $\vartheta_2$ für $f$, so kommt auch:
\weq{II}{(\vartheta_2,\vartheta_1)_y=(\vartheta_2\vartheta_1)\vartheta_{2x}\vartheta_{1y}-\frac{1}{2}A_{\vartheta_2\vartheta_1}(xy).}

Beide Relationen lehren, dass die Producte
\[
(a\vartheta_1)a_x\vartheta_{1y}\quad\text{und}\quad(\vartheta_2\vartheta_1)\vartheta_{2x}\vartheta_{1y}
\]
reducibel sind; denn die Formen $A_{f\vartheta_1}$, $A_{\vartheta_2\vartheta_1}$ sind reducibel gemäss den Entwicklungen in Nr.~\XR{132}, und die Formen $(f,\vartheta_1)$ und $(\vartheta_2,\vartheta_1)$ sind als Functionaldeterminanten von Functionaldeterminanten reducibel, und zwar hat man, wie aus der allgemeinen Formel (III) Nr.~\XR{53} direct hervorgeht:
\weq{III}{(f,\vartheta_1)=(f,(\varphi,\psi))=-\frac{1}{2}\{A_{f\varphi}\psi-A_{f\psi}\varphi\},}
und ebenso:
\[
(\vartheta_2,\vartheta_1)=((\psi,f),\vartheta_1)=-\frac{1}{2}\{A_{f\vartheta_1}\psi-A_{\psi\vartheta_1}f\},
\]
oder weil:
\[
A_{\psi\vartheta_1}=(r\vartheta_1)^2=(\psi,(\varphi,\psi))^2=0
\]
und
\[
A_{f\vartheta_1}=(a\vartheta_1)^2=R_{123}:
\]
so wird:
\weq{IV}{(\vartheta_2,\vartheta_1)=-\frac{1}{2}R_{123}\psi.}

Die Relationen (I) und (II) gehen also unter Benutzung dieser Werthe (III) und (IV) über in:
\weq{V}{\FolioM{151}
\left.\begin{aligned}
(a\vartheta_1)a_x\vartheta_{1y} &= \frac{1}{2}\{A_{f\psi}\varphi_y\varphi_x-A_{f\varphi}\psi_y\psi_x+R_{123}(xy)\}\\
(\vartheta_1\vartheta_2)\vartheta_{2x}\vartheta_{1y} &= \frac{1}{2}\{R_{123}\psi_y\psi_x+\frac{1}{2}(xy)(A_{\psi\psi}A_{f\varphi}-A_{\psi\varphi}A_{\psi f})\}
\end{aligned}\right\}.
}

Somit sind alle Producte, welche irgend einen der vorhandenen Klammerfactoren \gesperrt{linear} enthalten, reducibel. Durch Faltung derselben entstehen Producte mit quadratischen Klammerfactoren, die gleichfalls auf die Formen des Systemes zurückgeführt werden können. Demnach sind alle Klammerfactoren Reducenten und das simultane System dreier quadratischer Formen besteht aus keinen weiteren als den Eingangs aufgezählten dreizehn Formen.

\Art{134}{134}{134. Relationen zwischen den Formen des Systemes}\textit{Relationen zwischen den Formen des Systemes.} Ich will zunächst der Uebersichtlichkeit halber wiederum die sämmtlichen, bisher gewonnenen Relationen tabellarisch ordnen, und durch einige neue ergänzen, die sich direct aus den allgemeinen Formeln über Functionaldeterminanten ergeben.

1) Relationen zwischen den zweiten Ueberschiebungen.
\[
\begin{gathered}
\alpha)\quad
\left.\begin{aligned}
A_{f\vartheta_2} &= A_{f\vartheta_3} = 0\\
A_{\varphi\vartheta_1} &= A_{\varphi\vartheta_3} = 0\\
A_{\psi\vartheta_1} &= A_{\psi\vartheta_2} = 0
\end{aligned}\right\}\ \text{vergl. Nr.~\XR{127} (2),}\\
\beta)\quad
\left.\begin{aligned}
2A_{\vartheta_1\vartheta_1} &= -R_{\varphi\psi} = A_{\varphi\varphi}A_{\psi\psi}-A_{\varphi\psi}^2\\
2A_{\vartheta_2\vartheta_2} &= -R_{f\psi} = A_{ff}A_{\psi\psi}-A_{f\psi}^2\\
2A_{\vartheta_3\vartheta_3} &= -R_{f\varphi} = A_{ff}A_{\varphi\varphi}-A_{f\varphi}^2
\end{aligned}\right\}\ \text{vergl. Nr.~\XR{127} (1),}\\
\gamma)\quad
\left.\begin{aligned}
2A_{\vartheta_1\vartheta_2} &= -A_{\psi\psi}A_{f\varphi}+A_{\psi f}A_{\psi\varphi}\\
2A_{\vartheta_1\vartheta_3} &= -A_{\varphi\varphi}A_{f\psi}+A_{\varphi f}A_{\varphi\psi}\\
2A_{\vartheta_2\vartheta_3} &= -A_{ff}A_{\varphi\psi}+A_{f\varphi}A_{f\psi}
\end{aligned}\right\}\ \text{vergl. Nr.~\XR{132} (III).}
\end{gathered}
\]

2) Relationen zwischen der Combinante und den zweiten Ueberschiebungen:
\[
\begin{aligned}
\alpha)\quad R_{123}&=A_{f\vartheta_1}=A_{\varphi\vartheta_2}=A_{\psi\vartheta_3},\ \text{vergl. Nr.~\XR{132} (I),}\\
\beta)\quad 2R_{123}^2&=
\begin{vmatrix}
A_{ff} & A_{f\varphi} & A_{f\psi}\\
A_{\varphi f} & A_{\varphi\varphi} & A_{\varphi\psi}\\
A_{\psi f} & A_{\psi\varphi} & A_{\psi\psi}
\end{vmatrix}.
\end{aligned}
\]

Diese Relation ist eine unmittelbare Folge der allgemeinen Relation (II) Nr.~\XR{49}. Man erkennt auch, dass die rechten Seiten der Relationen $\beta)$ und $\gamma)$ in (1) nichts anderes als die Minoren dieser Determinante sind. Aus dieser Relation kann man noch zahlreiche andere ableiten, wie sie die Lehrsätze über adjungirte Determinanten
\Folio{152}(vergl. Bd. I Nr.~87, 88) liefern; ich will hierauf indess nicht weiter eingehen.

3) Relationen zwischen den Covarianten des Systems.

$\alpha)$ Die Relationen für die Functionaldeterminanten $(f,\vartheta_i)$, $(\varphi,\vartheta_i)$, $(\psi,\vartheta_i)$, $(\vartheta_i,\vartheta_k)$. Sie ergeben sich sofort aus der allgemeinen Formel Nr.~\XR{53} (III). Aus ihr erhält man beispielsweise:
\[
\left.\begin{aligned}
2(f,\vartheta_1) &= -A_{f\varphi}\psi+A_{f\psi}\varphi\\
2(f,\vartheta_2) &= -A_{f\psi}f+A_{ff}\psi\\
2(f,\vartheta_3) &= -A_{ff}\varphi+A_{f\varphi}f
\end{aligned}\right\}\ \text{vergl. auch Nr.~\XR{127} (3)}
\]
und ebenso
\[
\left.\begin{aligned}
2(\vartheta_2,\vartheta_1) &= -R_{123}\psi\\
2(\vartheta_1,\vartheta_3) &= -R_{123}\varphi\\
2(\vartheta_3,\vartheta_2) &= -R_{123}f
\end{aligned}\right\}\ \text{vergl. Nr.~\XR{133} (IV).}
\]

$\beta)$ Darstellung der Functionaldeterminanten $\vartheta_i$ durch gerade Formen:
\[
\left.\begin{aligned}
-2\vartheta_1^2 &= A_{\varphi\varphi}\psi^2-2A_{\varphi\psi}\varphi\psi+A_{\psi\psi}\varphi^2\\
-2\vartheta_2^2 &= A_{ff}\psi^2-2A_{f\psi}f\psi+A_{\psi\psi}f^2\\
-2\vartheta_3^2 &= A_{ff}\varphi^2-2A_{f\varphi}f\varphi+A_{\varphi\varphi}f^2
\end{aligned}\right\}\ \text{Nr.~\XR{48} (I).}
\]

$\gamma)$ Allgemeine Relation für drei quadratische Formen:
\[
\begin{vmatrix}
A_{ff} & A_{f\varphi} & A_{f\psi} & f\\
A_{f\varphi} & A_{\varphi\varphi} & A_{\varphi\psi} & \varphi\\
A_{f\psi} & A_{\varphi\psi} & A_{\psi\psi} & \psi\\
f & \varphi & \psi & 0
\end{vmatrix}=0
\quad\text{und}\quad
\begin{vmatrix}
A_{\vartheta_1\vartheta_1} & A_{\vartheta_2\vartheta_1} & A_{\vartheta_3\vartheta_1} & \vartheta_1\\
A_{\vartheta_1\vartheta_2} & A_{\vartheta_2\vartheta_2} & A_{\vartheta_3\vartheta_2} & \vartheta_2\\
A_{\vartheta_1\vartheta_3} & A_{\vartheta_2\vartheta_3} & A_{\vartheta_3\vartheta_3} & \vartheta_3\\
\vartheta_1 & \vartheta_2 & \vartheta_3 & 0
\end{vmatrix}=0.
\]
Die beiden letzten Relationen gehen wieder unmittelbar aus der allgemeinen Formel (III) Nr.~\XR{50} hervor.

\Art{135}{135}{135. Weitere Relationen zwischen den Formen des Systemes}\textit{Weitere Relationen zwischen den Formen des Systemes.} Bei der eingreifenden Bedeutung der Theorie quadratischer Formen für andere Untersuchungen will ich diese Tabelle noch durch einige weitere Relationen ergänzen, die wir im Folgenden ableiten wollen. Aus den Identitäten
\[
\begin{aligned}
\bar a_0 x_1^2 + 2\bar a_1 x_1 x_2 + a_2 x_2^2 - f &= 0
\\
\bar\alpha_0 x_1^2 + 2\bar\alpha_1 x_1 x_2 + \bar\alpha_2 x_2^2 - \varphi &= 0\\
\bar r_0 x_1^2 + 2\bar r_1 x_1 x_2 + \bar r_2 x_2^2 - \psi &= 0\\
y_2^2 x_1^2 - 2y_1y_2x_1x_2 + y_1^2x_2^2 - (xy)^2 &= 0
\end{aligned}
\]
eliminiren wir die vier Grössen $x_1^2, 2x_1x_2, x_2^2, -1$ und erhalten die nothwendig verschwindende Determinante:
\[
\FolioM{153}\begin{vmatrix}
\bar a_0 & \bar a_1 & \bar a_2 & f \\
\bar \alpha_0 & \bar \alpha_1 & \bar \alpha_2 & \varphi \\
\bar r_0 & \bar r_1 & \bar r_2 & \psi \\
y_2{}^2 & -y_1y_2 & y_1{}^2 & (xy)^2
\end{vmatrix} = 0.
\]
Ordnen wir sie nach der letzten Colonne, so erhalten wir
\[
R\,(xy)^2 = (\bar \alpha_0\,\bar r_1\,y_1{}^2)\cdot f - (\bar a_0\,\bar r_1\,y_1{}^2)\cdot\varphi + (\bar a_0\,\bar \alpha_1\,y_1{}^2)\cdot\psi.
\]
Nun ist aber:
\[
\begin{aligned}
(\bar \alpha_0\,\bar r_1\,y_1{}^2) &=
\begin{vmatrix}
\bar \alpha_0 & \bar \alpha_1 & \bar \alpha_2 \\
\bar r_0 & \bar r_1 & \bar r_2 \\
y_1{}^2 & -y_1y_2 & y_1{}^2
\end{vmatrix}
=
\begin{vmatrix}
\alpha_1{}^2 & \alpha_1\alpha_2 & \alpha_2{}^2 \\
r_1{}^2 & r_1r_2 & r_2{}^2 \\
y_2{}^2 & -y_1y_2 & y_1{}^2
\end{vmatrix}\\
&= (\alpha_1 r_2 - \alpha_2 r_1)(\alpha_1 y_1 + \alpha_2 y_2)(r_1 y_1 + r_2 y_2)\\
&= (\alpha r)\,\alpha_y r_y = \vartheta_1(y).
\end{aligned}
\]
Demnach besteht folgende Relation:
\weq{I}{R\,(xy)^2 = f(x)\,\vartheta_1(y) + \varphi(x)\,\vartheta_2(y) + \psi(x)\,\vartheta_3(y)}
oder auch, wenn wir $x$ mit $y$ vertauschen,
\weq{II}{R\,(xy)^2 = f(y)\,\vartheta_1(x) + \varphi(y)\,\vartheta_2(x) + \psi(y)\,\vartheta_3(x).}
Beide bilden wieder eine Quelle neuer Relationen. Für $y_i = x_i$ ergiebt sich aus beiden Gleichungen (I) und (II) die Relation:
\weq{III}{f\vartheta_1 + \varphi\vartheta_2 + \psi\vartheta_3 = 0.}
Ersetzen wir dagegen in (II) $y_1$ durch $-a_2 (= -b_2)$, $y_2$ durch $a_1 (= -b_1)$ etc., so kommt:
\weq{IV$_\text{a}$}{\left.
\begin{aligned}
R f &= A_{ff}\vartheta_1 + A_{f\varphi}\vartheta_2 + A_{f\psi}\vartheta_3 \\
R \varphi &= A_{f\varphi}\vartheta_1 + A_{\varphi\varphi}\vartheta_2 + A_{\varphi\psi}\vartheta_3 \\
R \psi &= A_{f\psi}\vartheta_1 + A_{\varphi\psi}\vartheta_2 + A_{\psi\psi}\vartheta_3
\end{aligned}
\right\}\,.}
Ebenso findet man aus der Relation (I), indem man darin die Variable $y$ durch die Coefficienten der Form $\vartheta_i$ ersetzt:
\weq{IV$_\text{b}$}{\left.
\begin{aligned}
R \vartheta_1 &= A_{\vartheta_1\vartheta_1} f + A_{\vartheta_1\vartheta_2}\varphi + A_{\vartheta_1\vartheta_3}\psi \\
R \vartheta_2 &= A_{\vartheta_2\vartheta_1} f + A_{\vartheta_2\vartheta_2}\varphi + A_{\vartheta_2\vartheta_3}\psi \\
R \vartheta_3 &= A_{\vartheta_3\vartheta_1} f + A_{\vartheta_3\vartheta_2}\varphi + A_{\vartheta_3\vartheta_3}\psi
\end{aligned}
\right\}\,.}
In derselben Weise, wie wir seinerzeit (Nr.~\XR{48}) die Relation für $2\vartheta^2(x)$
\Folio{154}ermittelt haben, können wir nun auch Relationen für $2\vartheta^2_{1x}\vartheta^2_{1y}$ etc. berechnen. Es ist nämlich:
\[
\begin{aligned}
\vartheta_1(x) &= (\varphi,\ \psi) =
\begin{vmatrix}
\bar \alpha_0 & \bar \alpha_1 & \bar \alpha_2 \\
\bar r_0 & \bar r_1 & \bar r_2 \\
x_2{}^2 & -x_1x_2 & x_2{}^2
\end{vmatrix}\\
2\vartheta_1(y) &=
\begin{vmatrix}
\bar \alpha_2 & -2\bar \alpha_1 & \bar \alpha_0 \\
\bar r_2 & -2\bar r_1 & \bar r_0 \\
y_1{}^2 & 2y_1y_2 & y_2{}^2
\end{vmatrix}.
\end{aligned}
\]
Durch Multiplication beider Determinanten erhalten wir:
\weq{V}{2\vartheta_1(x)\vartheta_1(y) =
\begin{vmatrix}
A_{\varphi\varphi} & A_{\varphi\psi} & \varphi(x) \\
A_{\psi\varphi} & A_{\psi\psi} & \psi(x) \\
\varphi(y) & \psi(y) & (xy)^2
\end{vmatrix}\,.}
Analoge Relationen hat man für $2\vartheta_2(x)\vartheta_2(y)$, $2\vartheta_3(x)\vartheta_3(y)$. Rändern wir ferner die Determinante
\[
R = (\bar a_0\,\bar \alpha_1\,\bar r_2)
\]
einmal vertical mit Elementen $0$ und horizontal mit $x_1{}^2$, $-x_1x_2$, $x_2{}^2$, ein zweites Mal, nachdem wir in derselben Determinante die Colonnen gestürzt und die zweite Colonne mit $-2$ multiplicirt haben, vertical mit $0$, horizontal mit $y_1{}^2$, $2y_1y_2$, $y_2{}^2$ und bilden das Product der so erhaltenen zwei viergliedrigen Determinanten, so kommt als Resultat:
\weq{VI}{\begin{vmatrix}
A_{ff} & A_{f\varphi} & A_{f\psi} & f(y) \\
A_{\varphi f} & A_{\varphi\varphi} & A_{\varphi\psi} & \varphi(y) \\
A_{\psi f} & A_{\psi\varphi} & A_{\psi\psi} & \psi(y) \\
f(x) & \varphi(x) & \psi(x) & (xy)^2
\end{vmatrix} = 0\,.}
Rändern wir endlich die Determinante $R$ durch zwei Saumreihen, nämlich einmal vertical durch die Doppelreihe $0\ 0$, und horizontal durch die Zeilen
\[
\begin{array}{ccccc}
x_2{}^2 & -x_1x_2 & x_1{}^2 & 0 & 0\\
y_2{}^2 & -y_1y_2 & y_1{}^2 & 0 & 0,
\end{array}
\]
ein zweites Mal, nachdem wir die Colonnen gestürzt und die zweite Colonne mit $-2$ multiplicirt haben, vertical wieder durch die Doppelreihe $0\ 0$, aber horizontal durch die Zeilen
\[
\begin{array}{ccccc}
x_1{}^2 & 2x_1x_2 & x_2{}^2 & 0 & 0\\
y_1{}^2 & 2y_1y_2 & y_2{}^2 & 0 & 0,
\end{array}
\]
\Folio{155}so entsteht durch Multiplication der beiden fünfgliederigen Determinanten die letzte Relation:
\weq{VII}{\begin{vmatrix}
A_{ff} & A_{f\varphi} & A_{f\psi} & f(x) & f(y) \\
A_{\varphi f} & A_{\varphi\varphi} & A_{\varphi\psi} & \varphi(x) & \varphi(y) \\
A_{\psi f} & A_{\psi\varphi} & A_{\psi\psi} & \psi(x) & \psi(y) \\
f(x) & \varphi(x) & \psi(x) & 0 & (xy)^2 \\
f(y) & \varphi(y) & \psi(y) & (xy)^2 & 0
\end{vmatrix} = 0\,.}
Damit mögen die Relationen, welche zwischen den Formen des Systemes stattfinden, ihren Abschluss finden. Wir werden in mannigfachen Untersuchungen von ihnen Gebrauch machen.

\Art{136}{136}{136. Das simultane System von n quadratischen Formen}\textit{Das simultane System von $n$ quadratischen Formen.} Aus dem System der drei Formen $f$, $\varphi$ und $\psi$ lässt sich nun leicht das System beliebig vieler quadratischer Formen erschliessen. Bezeichnen wir die Formen mit $f_i$, so besteht dasselbe

1) aus den $n$ Formen $f_1, f_2, f_3 \ldots f_n$ selbst,

2) aus den $\tfrac{n(n-1)}{2}$ Functionaldeterminanten $\vartheta_{ik} = (f_i, f_k)$,

3) aus den $\tfrac{n(n+1)}{2}$ Invarianten $A_{f_i f_k} = (f_i, f_k)^2$,\GNote{Legt man, wie Herr Study es gethan hat, bei der symbolischen Darstellung einer Form $f$ nicht wie wir lineare Factoren zu Grunde, sondern quadratische, so lassen sich alle Invarianten von $f = a_x^{2n}$ darstellen durch simultane Invarianten dieser beiden Formengruppen vom Typus $(ab)^2$ und $(ab)(ac)(bc)$.}

4) aus den $\tfrac{n\cdot(n-1)(n-2)}{1\cdot 2\cdot 3}$ Combinanten $R_{ikm} = (f_i, (f_k, f_m))^2 = (f_k, (f_m, f_i))^2 = (f_m, (f_i, f_k))^2$.\,*)

Man könnte noch die Frage aufwerfen, ob nicht die Ueberschiebungen der Functionaldeterminanten zu neuen Formen führen, nämlich zweier solcher Functionaldeterminanten, welche zusammen \gesperrt{vier} verschiedene Grundformen enthalten, wie
\weq{I}{((f_i, f_k), (f_\varrho, f_\sigma))^\lambda\,, \qquad \lambda = 1,\ 2\,.}
Doch ist auch deren Reducibilität bereits nachgewiesen. Die erste Ueberschiebung ist nämlich reducibel, als Functionaldeterminante von Functionaldeterminanten, die zweite nach Nr.~\XR{132} (II). Das System besteht also in der That nur aus den oben angeführten Formen. Zwischen diesen bestehen natürlich wieder eine grosse Zahl von Relationen, welche den im Vorhergehenden aufgestellten entsprechen,
\Folio{156}von denen ich hier nur diejenigen anführen will, die sich auf die unter (I) angegebenen Ueberschiebungen beziehen. Man hat:
\begin{gather*}
\begin{aligned}
((f_i, f_k), (f_\varrho, f_\sigma))^0 &= \vartheta_{ik}\cdot\vartheta_{\varrho\sigma}\\
&= -\frac{1}{2}\left\{ A_{i\varrho} f_k f_\sigma - A_{i\sigma} f_k f_\varrho + A_{k\sigma} f_i f_\varrho - A_{k\varrho} f_i f_\sigma \right\}\,, \qquad \text{Nr.~\XR{48} (II)}
\end{aligned} \tag*{1)}\\
((f_i, f_k), (f_\varrho, f_\sigma))^1 = (\vartheta_{ik},\ \vartheta_{\varrho\sigma})
= \frac{1}{2}\left\{ R_{i\varrho\sigma} f_k - R_{k\varrho\sigma} f_i \right\} \qquad \text{Nr.~\XR{53} (III)} \tag*{2)}\\
((f_i, f_k), (f_\varrho, f_\sigma))^2 = (\vartheta_{ik},\ \vartheta_{\varrho\sigma})^2
= \frac{1}{2}\left\{ A_{i\varrho} A_{k\sigma} - A_{i\sigma} A_{k\varrho} \right\}\,. \qquad \text{Nr.~\XR{132} (II)} \tag*{3)}\\
(A_{\varrho\varrho},\ A_{kk},\ A_{\sigma\sigma},\ A_{ii}) = 0\,. \qquad \text{Nr.~\XR{50}.} \tag*{4)}
\end{gather*}

\SecMark{Specielle quadratische Formen}\GSec{13}{Specielle quadratische Formen.}

\Art{137}{137}{137. Conjugirte quadratische Formen}\textit{\Example{13}Conjugirte quadratische Formen.} Bei der Cayley'schen Methode der Auflösung einer Gleichung vierten Grades mit Hilfe der Invariantentheorie (vgl. Nr.~\XR{175}) zeigen sich drei quadratische Formen $\varphi$, $\psi$, $\chi$ (die quadratischen Factoren der Covariante $t$), deren zweite Ueberschiebungen $A_{\varphi\psi}$, $A_{\varphi\chi}$, $A_{\psi\chi}$ identisch verschwinden. Wir wollen allgemein drei solche quadratische Formen $f_0$, $f_1$, $f_2$ \gesperrt{conjugirt} nennen, sobald ihre simultanen Invarianten $A_{f_0f_1}$, $A_{f_0f_2}$, $A_{f_1f_2}$ identisch null sind. Das volle System dreier conjugirter quadratischer Formen enthält nicht mehr 13, sondern nur 7 selbständige Formen. Die Bedingung $A_{f_if_k} = 0$ bewirkt nämlich, dass die Functionaldeterminanten
\[
\vartheta_0 = (f_1, f_2)\,,\qquad \vartheta_1 = (f_0, f_2)\,,\qquad \vartheta_2 = (f_0, f_1)
\]
den Originalformen $f_0$, resp. $f_1$, $f_2$ proportional werden. Denn nach Formel Nr.~\XR{134}, \XR{3} $(\alpha)$ ist:
\[
2(f_0,\ \vartheta_0) = -A_{f_0f_1}\cdot f_2 + A_{f_0f_2}\cdot f_1.
\]
Da aber die beiden Invarianten rechts nach Voraussetzung verschwinden, so ist:
\[
(f_0,\ \vartheta_0) = 0
\]
und ebenso $(f_1,\ \vartheta_1)$, $(f_2,\ \vartheta_2)$. Das Verschwinden dieser Functionaldeterminanten lehrt aber nach Nr.~\XR{128}, dass die beiden Formen, aus denen sie gebildet wurden, einander proportional sind. Man hat demnach
\[
\begin{aligned}
\vartheta_0 &= c_0 \cdot f_0 \\
\vartheta_1 &= c_1 \cdot f_1 \\
\vartheta_2 &= c_2 \cdot f_2.
\end{aligned}
\]

\Art{138}{138}{138. Kanonische Form dreier conjugirter Formen}\textit{Kanonische Form dreier conjugirter Formen.} Man kann sich fragen: Welchen algebraischen Ausdruck besitzen drei conjugirte
\Folio{157}Formen, wenn man eine derselben in ihrer einfachsten kanonischen
Form $f_0 = 2x_1x_2$ zu Grunde legt? Zur Beantwortung dieser Frage
nehmen wir an $f_1 = \alpha_x^2$ sei eine zu $f_0 = a_x^2$ conjugirte Form, dann
muss, weil nach Vorausetzung
\[
A_{f_0f_1} = \bar a_0\bar\alpha_2 - 2\bar\alpha_1\bar a_1 + \bar\alpha_0\bar a_2 = 0, \quad \bar a_0 = \bar a_2 = 0, \quad \bar a_1 = 1,
\]
auch $\alpha_1 = 0$ sein, d.\,h. die betreffende Form $f_1$ muss dem \Example{10}Büschel
angehören:
\[
F = \bar\alpha_0 x_1^2 + \bar\alpha_2 x_2^2.
\]
Sind nun $f_1$ und $f_2$ zwei Formen des Büschels $F$, die nicht nur zu $f_0$,
sondern auch unter einander conjugirt sind, so müssen ausserdem noch
deren Coefficienten der Bedingung genügen:
\[
A_{f_1f_2} = \alpha_0\bar\alpha_2' + \bar\alpha_0'\bar\alpha_2 = 0.
\]
Hieraus ergiebt sich, dass die drei conjugirten Formen in diesem Falle
die Gestalt annehmen:
\[
\begin{aligned}
f_0 &= 2x_1x_2 \\
f_1 &= \bar\alpha_0 x_1^2 + \bar\alpha_2 x_2^2 \\
f_2 &= (\bar\alpha_0 x_1^2 - \bar\alpha_2 x_2^2)\dfrac{\bar\alpha_0'}{\bar\alpha_0}.
\end{aligned}
\]

\textit{Anmerkung.} Drei specielle Formen dieser Art erhalten wir, wenn
wir hierin $\bar\alpha_2 = 1$ setzen und überdies $\bar\alpha_0$ und $\bar\alpha_0'$ so bestimmen, dass
die Discriminanten $A_{f_1f_1}$, $A_{f_2f_2}$ denselben Werth $-2$ annehmen, den
auch $A_{f_0f_0}$ besitzt. Unter diesen Voraussetzungen wird
\[
\bar\alpha_0 = -1, \quad \bar\alpha_0' = i
\]
und somit werden diese drei speciellen Formen:
\[
\begin{aligned}
f_0 &= \phantom{-}2x_1x_2 \\
f_1 &= -(x_1^2 - x_2^2) \\
f_2 &= +i(x_1^2 + x_2^2).
\end{aligned}
\]
Für diese drei Formen berechnen sich die Proportionalitätsconstanten
in den am Schlusse von Nr.~\XR{137} erwähnten Gleichungen:
\[
\vartheta_0 = c_0f_0, \quad \vartheta_1 = c_1f_1, \quad \vartheta_2 = c_2f_2
\]
sehr einfach. Denn gerade wegen dieser Beziehungen reducirt sich
die allgemeine Relation Nr.~\XR{134} (2, $\alpha$)
\[
R_{012} = A_{f_0\vartheta_0} = A_{f_1\vartheta_1} = A_{f_2\vartheta_2}
\]
auf
\[
R_{012} = c_0A_{f_0f_0} = c_1A_{f_1f_1} = c_2A_{f_2f_2},
\]
\Folio{158}oder, indem wir die Zahlencoefficienten einführen, auf
\[
\begin{vmatrix} 0 & 1 & 0 \\ -1 & 0 & 1 \\ -i & 0 & i \end{vmatrix} = -2c_0 = -2c_1 = -2c_3.
\]
Daraus erhalten wir:
\[
c_0 = c_1 = c_2 = \sqrt{-1} = i.
\]
Das Product dieser drei quadratischen Formen ist eine Form sechsten
Grades
\[
t = \mathrm{Const.}\ x_1x_2(x_1^4 - x_2^4),
\]
welche Klein (vgl. Vorles. über das Ikosaeder § 10) \gesperrt{Octaeder} nennt.
Man kann nämlich die Gauss'sche Zahlenebene so auf eine im Nullpunkt
berührende Kugel projiciren, dass die sechs Wurzeln der Gleichung
$t = 0$ gerade die Eckpunkte eines in die Kugel einbeschriebenen
Octaeders werden. Wir werden auf das Octaeder noch später zu
sprechen kommen (vgl. § 19).

\Art{139}{139}{139. Die quadratischen Formen des Würfels}\textit{Die quadratischen Formen des Würfels.} Wir hatten uns in
Nr.~\XR{138} die Aufgabe vorgelegt, quadratische Formen aufzustellen,
deren zweite Ueberschiebungen $A_{f_if_k}$ $(i \gtrless k)$ verschwinden. Die Frage
kann man verallgemeinern: Lässt sich eine Gruppe von quadratischen
Formen, die keinen gemeinschaftlichen Factor besitzen, so bestimmen,
dass ihre sämmtlichen zweiten Ueberschiebungen $A_{f_if_k}$ $(i \gtrless k)$ einen
festen Werth $\varrho$ besitzen?

Zur Beantwortung wählen wir wiederum als eine der quadratischen
 Formen die Form
\[
f_0 = 2x_1x_2.
\]
Wir wissen, dass ihre Discriminante den Werth $-2$ besitzt, und wollen
annehmen, dass auch die übrigen Formen $f_i$ $(i = 1, 2 \dots n)$ eine
Normalform besitzen mögen, so dass ihre Discriminante
\[
A_{f_if_i} = -2
\]
sei. Dann lautet die Frage: Welches sind unter diesen Voraussetzungen
 die Formen $f_i$, deren zweite Ueberschiebungen $A_{f_if_k}$ $(i \gtrless k)$
sowohl unter einander als mit $f_0$ den festen Werth $\varrho$ besitzen? Es
mag von vornherein bemerkt sein, dass dieser Werth $\varrho$ von $\pm 2$ verschieden
 sein muss. Denn da die gesuchten Formen keinen gemeinschaftlichen
 Factor besitzen sollen, so müssen die Resultanten
\[
R_{f_if_k} \lessgtr 0
\]
sein. Nun ist aber nach Nr.~\XR{134} (1, $\beta$)
\[
\FolioM{159}R_{f_if_k} = \begin{vmatrix} A_{f_if_k} & A_{f_if_i} \\ A_{f_kf_k} & A_{f_if_k} \end{vmatrix} = \begin{vmatrix} A_{f_if_k} & -2 \\ -2 & A_{f_if_k} \end{vmatrix} = A_{f_if_k}^2 - 4 \gtrless 0.
\]
d.\,h. $A_{f_if_k}$ muss von $\pm 2$ verschieden sein.

\Art{140}{140}{140. Die vier quadratischen Formen des Würfels}Sei nun $f_1 = x^2 + 2bx + c$, wobei wir noch der Einfachheit
 halber den Coefficienten von $x^2$ gleich 1 annahmen, eine erste
Form von den verlangten Eigenschaften, und
\[
f_2 = \alpha x^2 + 2\beta x + \gamma
\]
eine zweite, dann müssen nach unseren Voraussetzungen die Beziehungen
 bestehen:
\weq{I}{
\left.\begin{aligned}
A_{f_1f_1} &= 2(c - b^2) = -2 \\
A_{f_0f_1} &= -2b = \varrho \\
A_{f_2f_2} &= 2(\alpha\gamma - \beta^2) = -2 \\
A_{f_0f_2} &= -2\beta = \varrho \\
A_{f_1f_2} &= \gamma + c\alpha - 2b\beta = \varrho
\end{aligned}\right\} .
}
Dies sind gerade fünf Gleichungen mit fünf Unbekannten. Aus den
ersten beiden bestimmen sich die Coefficienten von $f_1$ linear; aus den
drei letzten dagegen erhält man eine quadratische Gleichung für $\alpha$
oder $\gamma$, und erkennt somit, dass es ausser $f_0 f_1 f_2$ noch eine weitere
Form $f_3$ giebt, so dass die fünf Invarianten
\[
A_{f_0f_1}, \quad A_{f_0f_2}, \quad A_{f_0f_3}, \quad A_{f_1f_2}, \quad A_{f_1f_3}
\]
den Werth $\varrho$ besitzen. Das gestellte Problem verlangt aber, dass
auch $A_{f_2f_3} = \varrho$ sei. Da jedoch die Coefficienten von $f_2$ und $f_3$ durch
die obigen fünf Gleichungen schon völlig bestimmt sind, so kann
diese Forderung nur mehr eine Bedingung für $\varrho$ sein. Nehmen wir
also an, $\varrho$ sei eine positive Grösse und fragen uns, welchen numerischen
 Werth muss sie besitzen, damit allgemein
\[
A_{f_if_k} = \varrho
\]
ist. Die Beantwortung der Frage liefert uns die Relation Nr.~\XR{136} (4),
welche zwischen den zweiten Ueberschiebungen von vier Formen bestehen
 muss, und die wir allgemein in Nr.~\XR{50} abgeleitet haben. Dieselbe
 war:
\[
\begin{vmatrix}
(f,f)^2, & (f,\varphi)^2, & (f,\psi)^2, & (f,\chi)^2 \\
(\varphi,f)^2, & (\varphi,\varphi)^2, & (\varphi,\psi)^2, & (\varphi,\chi)^2 \\
(\psi,f)^2, & (\psi,\varphi)^2, & (\psi,\psi)^2, & (\psi,\chi)^2 \\
(\chi,f)^2, & (\chi,\varphi)^2, & (\chi,\psi)^2, & (\chi,\chi)^2
\end{vmatrix} = 0.
\]
\Folio{160}Setzen wir in ihr die Werthe $+\varrho$ und $-2$ der zweiten Ueberschiebungen
 ein, so kommt:
\[
\begin{vmatrix}
-2, & \varrho, & \varrho, & \varrho \\
\varrho, & -2, & \varrho, & \varrho \\
\varrho, & \varrho, & -2, & \varrho \\
\varrho, & \varrho, & \varrho, & -2
\end{vmatrix} = 0,
\]
oder, wenn man $-\tfrac{2}{\varrho} = \sigma$ setzt und geeignet reducirt:
\[
(1 - \sigma)^3 \begin{vmatrix}
\sigma & 1 & 1 & 1 \\
1 & -1 & 0 & 0 \\
1 & 0 & -1 & -1 \\
1 & 0 & 0 & -1
\end{vmatrix} = 0,
\]
oder endlich: $(1 - \sigma)^3(\sigma + 3) = 0.$

\Art{141}{141}{141. Die vier quadratischen Formen des Würfels}Der cubische Factor $(1 - \sigma)^3 = 0$ liefert $\varrho = -2$ als Lösung;
diese haben wir gerade ausgeschlossen. Es bleibt als einzige Lösung
\[
\sigma = -3
\]
also
\[
\varrho = +\frac{2}{3}.
\]
Unter Benutzung dieses Werthes gehen die fünf Coefficientenbedingungen
(I) über in:
\[
\begin{aligned}
A_{f_1f_1} &= \phantom{-}c - b^2 = -1 \\
A_{f_0f_1} &= -b = \phantom{-}\dfrac{1}{3} \\
A_{f_2f_2} &= \phantom{-}\alpha\gamma - \beta^2 = -1 \\
A_{f_0f_2} &= -\beta = \phantom{-}\dfrac{1}{3} \\
A_{f_1f_2} &= \gamma + c\alpha - 2b\beta = \phantom{-}\dfrac{2}{3}.
\end{aligned}
\]
Daraus folgt zunächst $b = -\tfrac{1}{3}$, $c = -\tfrac{8}{9}$, $\beta = -\tfrac{1}{3}$. Demnach
erhält man für $\alpha$ und $\gamma$:
\weq{II}{
\left.\begin{aligned}
\gamma - \dfrac{8}{9}\alpha &= +\dfrac{8}{9} \\
\alpha\gamma &= -\dfrac{8}{9}
\end{aligned}\right\} .
}
Denken wir uns in $f_2$ die Constante $\gamma$ in der Form $-\tfrac{8}{9}\gamma'$, dann
gehen die Gleichungen (II) in die symmetrisch gebauten:
\[
\begin{aligned}
\gamma' + \alpha &= -1\\
\alpha\gamma' &= \phantom{-}1
\end{aligned}
\]
\Folio{161}über, woraus man erkennt, dass $\alpha$ und $\gamma'$ die beiden dritten Wurzeln $\varepsilon$ und $\varepsilon^2$ der Einheit sind. Die vier gesuchten Formen $f$ sind demnach:
\[
\begin{aligned}
f_0 &= 2\,x_1x_2\\
f_1 &= x_1^2 - \frac{2}{3}\,x_1x_2 - \frac{8}{9}\,x_2^2\\
f_2 &= \varepsilon\,x_1^2 - \frac{2}{3}\,x_1x_2 - \frac{8}{9}\,\varepsilon^2 x_2^2\\
f_3 &= \varepsilon^2\,x_1^2 - \frac{2}{3}\,x_1x_2 - \frac{8}{9}\,\varepsilon\,x_2^2.
\end{aligned}
\]
Damit ist die Aufgabe gelöst, quadratische Formen $f$ so zu bestimmen, dass ihre zweiten Ueberschiebungen $A_{ik}$ durchwegs den Werth $+\varrho$ besitzen.

\textit{Anmerkung.} Das Product der vier quadratischen Formen liefert eine Form achten Grades:
\[
W = \text{Const.}\ xy\,(x^6 - 8x^3y^3 - 8y^6),
\]
wenn wir der Einfachheit halber $\frac{2}{3}x_2=y$, $x_1=x$ setzen. Klein nennt diese Form (vgl. Vorles. über das Ikosaeder \S~5 und 10) \gesperrt{Würfel}, da man wiederum die Gauss'sche Zahlenebene so auf eine im Nullpunkt derselben berührende Kugel projiciren kann, dass die acht Wurzeln von $W=0$ auf der Kugel acht Punkte bestimmen, die gerade die acht Ecken eines der Kugel einbeschriebenen Würfels bilden. Ueber diese Form $W$ vergleiche auch \S~19.

\Art{142}{142}{142. Relationen zwischen den vier Formen fi}\textit{Relationen zwischen den vier Formen $f_i$.} Man erkennt direct, dass die Summe aller vier Formen identisch verschwindet; demnach hat man als erste Relation:
\weq{1}{f_0+f_1+f_2+f_3=0.}
Aus ihr folgt, dass die Summe irgend zweier derselben bis auf das Vorzeichen gleich der Summe der beiden andern ist. Bezeichnen wir eine solche Summe mit $\varphi_{ik}$, so hat man:
\weq{2}{\begin{aligned}
\varphi_{01} &= -\varphi_{23}\\
\varphi_{02} &= -\varphi_{13}\\
\varphi_{03} &= -\varphi_{12}.
\end{aligned}}
Da also die sechs Summen zu je zweien der vier Formen $f_i$ nur drei verschiedene absolute Werthe annehmen, so müssen sie sich als Wurzeln einer Gleichung sechsten Grades darstellen lassen, die sich durch die einfache Substitution
\[
\varphi_{ik}^2 = z
\]
auf eine cubische $\Phi=0$ reduciren lässt.

\Folio{162}Die drei Formen $\varphi_{01}$, $\varphi_{02}$, $\varphi_{03}$ sind drei conjugirte quadratische Formen; denn man hat:
\weq{3}{\begin{aligned}
(\varphi_{01},\varphi_{02})^2 &= 0\\
(\varphi_{02},\varphi_{03})^2 &= 0\\
(\varphi_{03},\varphi_{01})^2 &= 0.
\end{aligned}}
Dies ergiebt sich sofort durch Rechnung. So ist beispielsweise:
\[
\begin{aligned}
(\varphi_{01},\varphi_{02})^2 &= (f_0+f_1,\,f_0+f_2)^2 = A_{00}+A_{01}+A_{02}+A_{12}\\
&= -2 + \frac{2}{3} + \frac{2}{3} + \frac{2}{3} = 0.
\end{aligned}
\]
Es ist ferner bemerkenswerth, dass auch eine lineare Relation zwischen den \gesperrt{Quadraten} der vier Formen $f_i$ existirt. Man verificirt nämlich sehr leicht durch Rechnung:
\weq{4}{f_0^2+f_1^2+f_2^2+f_3^2=0.}

\textit{Anmerkung.} 1. Wegen der Relationen (1) und (4) reducirt sich die Gleichung:
\[
(\xi-f_0)(\xi-f_1)(\xi-f_2)(\xi-f_3)=0
\]
auf die drei Glieder:
\[
\xi^4+A\xi+B=0.
\]
Durch die Substitution
\[
\xi=\eta\sqrt[3]{A}
\]
geht sie über in die Gleichung
\weq{I}{\eta^4+\eta+c=0,}
eine Gleichung vierten Grades, die nur einen einzigen Parameter $C$ besitzt. Sie hat eine cubische Resolvente, die oben erwähnte Gleichung $\Phi=0$, die natürlich ebenfalls nur diesen einen Parameter $C$ enthalten kann. Man könnte diesen Umstand benutzen — wenn man nicht aus praktischen Gründen davon absehen müsste — die allgemeine Gleichung vierten Grades aufzulösen. Zu dem Zwecke bringt man sie zunächst — was immer möglich ist — auf die Form (I), vergleicht die Parameter und löst nun die Gleichung (I) mit Hilfe der cubischen Resolvente, aus deren Wurzeln $\varphi_{ik}$ sich leicht die Wurzeln $f_i$ der vorgelegten Gleichung bestimmen lassen. (Vgl. auch \S~19.)

\textit{Anmerkung.} 2. Herr Brill hat im 20. Bande der Math. Annalen (Binäre Formen und Gleichung sechsten Grades) gleichfalls gezeigt: Man kann immer vier quadratische Formen so finden, dass zwischen ihnen sowohl als zwischen ihren Quadraten je eine lineare Relation besteht, also dass man, wenn $f_1$ $f_2$ $f_3$ $f_4$ die vier quadratischen Formen, die Beziehungen hat:
\begin{gather*}
f_1+f_2+f_3+f_4=0 \tag{1}\\
\alpha_1f_1^2+\alpha_2f_2^2+\alpha_3f_3^2+\alpha_4f_4^2=0. \tag{2}
\end{gather*}
\Folio{163}Er zeigt ferner, dass, wenn man irgend drei der vier Formen durch ihre drei Functionaldeterminanten $\vartheta_{ik}$ ersetzt, zwischen dieser und der vierten Form ebenfalls analoge Relationen bestehen. Da dies auf vier verschiedene Arten möglich ist, so haben folgende fünf Formenquadrupel
\[
\begin{array}{cccc}
f_1 & f_2 & f_3 & f_4\\
f_1 & \vartheta_{23} & \vartheta_{34} & \vartheta_{42}\\
\vartheta_{13} & f_2 & \vartheta_{34} & \vartheta_{41}\\
\vartheta_{12} & \vartheta_{24} & f_3 & \vartheta_{41}\\
\vartheta_{12} & \vartheta_{23} & \vartheta_{31} & f_4
\end{array}
\]
die nämliche Eigenschaft, gleichzeitig durch Relationen von der Form (1), (2) aneinander gebunden zu sein. Ist also \gesperrt{ein} Quadrupel gefunden, so erhält man aus ihm stets vier andere. Hiebei kann man jedes der fünf Quadrupel in \gesperrt{irgend einer} Permutation zu Grunde legen, um auf dieselben vier andern zu gelangen. Man hat also $24\cdot5=120$ Operationen zur Verfügung, um von einem Quadrupel auf ein anderes der fünf zu gelangen, und insofern bilden die fünf Quadrupel eine Gruppe im Sinne der Gleichungstheorie.

\Art{142b}{142}{142. Die quadratischen Formen des Ikosaeders}\textit{Die quadratischen Formen des Ikosaeders.} Indem wir der Invariante $A_{f_2f_3}$ die Bedingung auferlegten, dass auch sie in Uebereinstimmung mit den fünf übrigen den constanten Werth $+\varrho$ besitzen möge, gelangten wir zu vier quadratischen Formen, die durch diese Bedingung völlig bestimmt waren. Es stand uns damals aber frei, für $A_{f_2f_3}$ den Werth $\pm\varrho$ zu wählen, und wir wollen nun untersuchen, zu welchem Resultate die Wahl $A_{f_2f_3}=-\varrho$ führt. In diesem Falle wird die Bedingung für den numerischen Werth von $\varrho$ dargestellt durch die Determinante
\[
\begin{vmatrix}
-2, & \varrho, & \varrho, & \varrho\\
\varrho, & -2, & \varrho, & \varrho\\
\varrho, & \varrho, & -2, & -\varrho\\
\varrho, & \varrho, & -\varrho, & -2
\end{vmatrix} = 0.
\]
Wir ersetzen in ihr wiederum $-\tfrac{2}{\varrho}$ durch $\sigma$ und erhalten alsdann
\[
\begin{aligned}
\begin{vmatrix}
\sigma & 1 & 1 & 1\\
1 & \sigma & 1 & 1\\
1 & 1 & \sigma & -1\\
1 & 1 & -1 & \sigma
\end{vmatrix}
&=
\begin{vmatrix}
\sigma-1, & 1-\sigma, & 0, & 0\\
1, & \sigma, & 1, & 1\\
0, & 0, & (\sigma+1), & -(\sigma+1)\\
1, & 1, & -1, & \sigma
\end{vmatrix}\\[4pt]
&= (\sigma^2-1)
\begin{vmatrix}
1 & -1 & 0 & 0\\
1 & \sigma & 1 & 1\\
0 & 0 & 1 & -1\\
1 & 1 & -1 & \sigma
\end{vmatrix} = 0.
\end{aligned}
\]
\Folio{164}Der Factor $\sigma^2-1=0$ führt wiederum auf den Werth $\varrho=\pm 2$, den wir aus gleichen Gründen wie früher verwerfen müssen. Der andere Factor reducirt sich auf
\[
(\sigma+1)(\sigma-1)-4=0
\]
oder
\[
\sigma=\pm\sqrt5.
\]
Die Wahl des Vorzeichens steht uns frei. Wir nehmen zunächst
\[
\sigma=+\sqrt5
\]
und erhalten alsdann
\[
\varrho=\frac{-2}{\sqrt5}.
\]
Die Coefficientenrelationen (I) in Nr.~\XR{140} gehen dann, wenn wir diesmal den noch willkürlichen Coefficienten von $x^2$ in $f_1$ gleich $\tfrac{2}{\sqrt5}$ wählen, anstatt ihn wie früher gleich 1 zu setzen, über in:
\weq{III}{\left.\begin{aligned}
\frac{2}{\sqrt5}\,c - b^2 &= -1\\
b &= \frac{1}{\sqrt5}\\
\alpha\gamma-\beta^2 &= -1\\
\beta &= \frac{1}{\sqrt5}\\
\frac{2}{\sqrt5}\,\gamma+c\alpha-2b\beta &= \frac{-2}{\sqrt5}
\end{aligned}\right\}.}

Hieraus folgt zunächst:
\[
b=\frac{1}{\sqrt5}\,,\qquad \beta=\frac{1}{\sqrt5}\,,\qquad c=\frac{-2}{\sqrt5}.
\]
Die übrigen Gleichungen gehen durch Substitution dieser Werthe über in:
\[
\begin{aligned}
\frac{2}{\sqrt5}\,\gamma-\frac{2}{\sqrt5}\,\alpha-\frac{2}{5} &= \frac{-2}{\sqrt5}\\
\alpha\gamma &= \frac{-4}{5}.
\end{aligned}
\]
Wenn wir hier wiederum, um die Gleichungen symmetrischer zu gestalten, in $f_2$ den Coefficienten $\alpha$ durch $\tfrac{2}{\sqrt5}\alpha'$ und den Coefficienten $\gamma$ durch $\tfrac{-2}{\sqrt5}\gamma'$ ersetzen, so erhalten wir:
\weq{IV}{\left.\begin{aligned}
\alpha'+\gamma' &= \frac{-1+\sqrt5}{2}\\
\alpha'\gamma' &= 1
\end{aligned}\right\}.}
\Folio{165}Nun sind bekanntlich die fünften Wurzeln der Einheit
\[
\begin{aligned}
\varepsilon &= \dfrac{-1+\sqrt5}{4} + i\,\dfrac{\sqrt{10+2\sqrt5}}{4}, &
\varepsilon^3 &= \dfrac{-1-\sqrt5}{4} - i\,\dfrac{\sqrt{10-2\sqrt5}}{4} \\
\varepsilon^2 &= \dfrac{-1-\sqrt5}{4} + i\,\dfrac{\sqrt{10-2\sqrt5}}{4}, &
\varepsilon^4 &= \dfrac{-1+\sqrt5}{4} - i\,\dfrac{\sqrt{10+2\sqrt5}}{4} \\
\varepsilon^5 &= 1. &&
\end{aligned}
\]

Demnach kann man die Gleichungen (IV) auch in der Form schreiben
\weq{V}{\begin{aligned} \alpha' + \gamma' &= \varepsilon + \varepsilon^4 \\ \alpha'\,\gamma' &= \varepsilon\cdot\varepsilon^4 \end{aligned}}
oder, wenn man auch in den Gleichungen (IV) der $\sqrt5$ das negative Zeichen giebt, was nach unseren Entwicklungen erlaubt ist,
\weq{VI}{\begin{aligned} \alpha' + \gamma' &= \varepsilon^2 + \varepsilon^3 \\ \alpha'\,\gamma' &= \varepsilon^2\cdot\varepsilon^3. \end{aligned}}
Die beiden Gleichungen (V) und (VI) aber lehren:
\begin{quote}
\glqq Die Coefficienten $\alpha'$ und $\gamma'$ der quadratischen Form $f_2$ sind je ein Paar $\varepsilon^\nu$ und $\varepsilon^\mu$ der fünften Einheitswurzeln, wenn man dieselben so auswählt, dass die Exponentensumme $\nu+\mu=5$ ist.\grqq{}
\end{quote}

Es existiren demnach vier Formen $f_2$, welche die verlangten Eigenschaften besitzen. Wir erhalten also sechs quadratische Formen von der Beschaffenheit, dass ihre fünfzehn zweiten Ueberschiebungen $A_{f_if_k}$ $(i\gtrless k)$ bis auf das Vorzeichen übereinstimmen. Sie sind, wenn wir die Formen $f_1,\dots f_5$ noch mit $\tfrac{\sqrt5}{2}$ multipliciren, dargestellt durch:
\[
\begin{aligned}
f_0 &= 2x_1x_2 \\
\frac{\sqrt5}{2}f_1 &= x_1^2 + x_1x_2 - x_2^2 \\
\frac{\sqrt5}{2}f_2 &= \varepsilon\,x_1^2 + x_1x_2 - \varepsilon^4 x_2^2 \\
\frac{\sqrt5}{2}f_3 &= \varepsilon^2 x_1^2 + x_1x_2 - \varepsilon^3 x_2^2 \\
\frac{\sqrt5}{2}f_4 &= \varepsilon^3 x_1^2 + x_1x_2 - \varepsilon^2 x_2^2 \\
\frac{\sqrt5}{2}f_5 &= \varepsilon^4 x_1^2 + x_1x_2 - \varepsilon\, x_2^2.
\end{aligned}
\]

\textit{Anmerkung.} Das Product dieser sechs quadratischen Formen bezeichnete Klein mit dem Namen \glqq Ikosaeder\grqq{} (vergl. a. a. O.), aus den nämlichen Gründen, die ihn zu den Bezeichnungen \glqq Oktaeder\grqq{} und \glqq Würfel\grqq{} veranlassten. Die Gleichung des Ikosaeders ist demnach
\[
\FolioM{166}x_1x_2\big(x^5 - (\varepsilon+\varepsilon^4)^5 x_2^5\big)\big(x^5 - (\varepsilon^2+\varepsilon^3)^5 x_2^5\big) = 0\,,
\]
oder:
\[
x_1x_2\big(x_1^{10} + 11\,x_1x_2 - x_2^{10}\big) = 0.
\]

Ich möchte noch darauf aufmerksam machen, dass auch zwischen den sechs quadratischen Formen specielle Relationen bestehen müssen, und zwar vier an der Zahl, da sie nur von den zwei Parametern $x_1$ und $x_2$ abhängen. In der That findet man leicht durch directe Rechnung, wenn man die erste Form $f_0$ noch mit $\tfrac{\sqrt5}{2}$ multiplicirt und nun $\tfrac{\sqrt5}{2}f_i$ mit $\psi_i$ bezeichnet, die vier Identitäten:
\begin{gather*}
\sum_{i=0}^{i=5}\psi_i^2 = 0, \tag{1}\\
\sum_{i=0}^{i=5}\psi_i^4 = 0, \tag{2}\\
\sum_{i=0}^{i=5}\psi_i^6 = 0, \tag{3}\\
\sum_{i=0}^{i=5}\psi_i^3 = \dfrac{(1+\sqrt5)^3}{(1-\sqrt5)^2\sqrt5}\Big(\sum_1^5 \psi_i\Big)^3. \tag{4}
\end{gather*}

Aus den ersten drei Relationen geht sofort hervor, dass die Gleichung
\[
\prod_{i=0}^{i=5}(z-\psi_i^2) = 0
\]
die Form haben wird
\[
z^6 + az^2 + bz + c = 0.
\]

Durch die Transformation $z = \sqrt[4]{a}\cdot y$ geht sie über in die Form
\weq{5}{y^6 + y^2 + b'y + c' = 0.}

Aber auch diese beiden Constanten $b'$ und $c'$ sind noch von einander abhängig wegen der noch unbenutzten Relation (4). Sie sind beide Functionen ein und desselben Parameters $\lambda$, so dass also (5) eine Gleichung sechsten Grades mit einem \gesperrt{einzigen} Parameter darstellt. Wir werden später auf solche Gleichungen noch zu sprechen kommen. Nimmt man statt der sechs quadratischen Formen ihre ersten Polaren $f_{i_y}$, so bestehen immer noch vier analoge Identitäten, wie die oben angeführten. Aber die Gleichung sechsten Grades, welche die Quadrate dieser Formen zu Wurzeln hat, besitzt nunmehr \gesperrt{zwei} Parameter. Es ist dies dieselbe Gleichung sechsten Grades, welche Jacobi zwischen Thetareihen im 2. Bd. des Crelle'schen Journals erhalten hat. Setzt man nämlich:
\[
\FolioM{167}\Theta(q) = 1 + 2q + 2q^4 + 2q^9 + 2q^{16} + 2q^{25} + \cdots
\]
und
\[
\varepsilon = e^{\frac{2i\pi}{5}},
\]
so wird
\[
\Theta(\varepsilon^\varrho\cdot q) = 1 + 2\varepsilon^\varrho q + 2\varepsilon^{4\varrho}q^4 + 2\varepsilon^{4\varrho}q^9 + 2\varepsilon^\varrho q^{16} + 2q^{25} + \cdots,
\]
oder
\[
\Theta(\varepsilon^\varrho q) = \varepsilon^\varrho A_0 + A_1 + \varepsilon^{4\varrho}A_2,
\]
wobei
\[
\begin{aligned}
A_0 &= 2q + 2q^{16} + 2q^{36} + 2q^{81} + \cdots \\
A_1 &= 1 + 2q^{25} + 2q^{100} + 2q^{225} + \cdots \\
A_2 &= 2q^4 + 2q^9 + 2q^{49} + 2q^{64} + \cdots.
\end{aligned}
\]

Setzen wir aber $A_0 = x_1y_1$, $A_1 = (x_1y_2 + x_2y_1)$, $A_2 = -x_2y_2$, so haben wir:
\[
\begin{aligned}
\Theta(q) &= f_{1y} \\
\Theta(\varepsilon q) &= f_{2y} \\
\Theta(\varepsilon^2 q) &= f_{3y} \\
\Theta(\varepsilon^3 q) &= f_{4y} \\
\Theta(\varepsilon^4 q) &= f_{5y},
\end{aligned}
\]
und überdies:
\[
\Theta(q^{25}) = f_{0y}.
\]

Es lassen sich also in der That diese sechs Thetareihen mit den Polaren der sechs quadratischen Formen $f_0, f_1, \dots f_5$ identificiren.

\SecMark{Die Form dritten Grades}\GSec{14}{Die Form dritten Grades.}

\Art{143}{143}{143. Einleitende Bemerkungen}\textit{Einleitende Bemerkungen.} Wir haben bereits in den Beispielen Nr.~\XR{37} und Nr.~\XR{39}, welche den Ueberschiebungsprocess erläutern sollten, eine Reihe von Co- und Invarianten der Form dritten Grades kennen gelernt. Bezeichnet man die \Example{16}cubische Form mit
\[
\begin{aligned}
f &= \bar a_0 x_1^3 + 3\bar a_1 x_1x_2 + 3\bar a_2 x_1x_2^2 + \bar a_3 x_2^3 \\
&= a_x^3 = b_x^3 = c_x^5 = \text{etc.},
\end{aligned}
\]

so haben die a. a. O. gebildeten Covarianten die symbolischen Producte
\[
\begin{aligned}
(f,f)^2 &= (ab)^2\,a_xb_x = \Delta \\
(\Delta,\Delta)^2 &= (ab)^2(cd)^2(ad)(bc) = A_{\Delta\Delta} = R \\
(f,\Delta) &= (ab)^2(ca)\,b_x c_x^2 = Q
\end{aligned}
\]
zum Repräsentanten. Schon damals bemerkten wir, dass mit diesen vier Formen
\[
f,\ \Delta,\ R,\ Q
\]
das volle System von $f$ abgeschlossen ist, d.\,h. dass alle übrigen Co- und Invarianten von $f$ sich rational und ganz durch dieselben dar\Folio{168}stellen lassen, und es ist unsere erste Aufgabe, diese Behauptung nachzuweisen. Da nun alle weiteren Co- und Invarianten nur durch Ueberschiebung der drei Covarianten $f$, $\Delta$, $Q$ entstehen können und somit durch symbolische Producte dargestellt sein müssen, die irgend welche der sechs Klammerfactoren
\[
(ab),\ (a\Delta),\ (\Delta\Delta_1),\ (aQ),\ (\Delta Q),\ (QQ_1)
\]
zu Factoren haben, so besteht unsere Aufgabe darin, den Nachweis zu liefern, dass jeder dieser sechs Klammerfactoren \gesperrt{\Example{70}Reducent} ist (vergl. Nr.~\XR{124}), d.\,h. dass jedes symbolische Product, welches solche Klammerfactoren besitzt, entweder identisch verschwindet oder auf Producte mit Factoren $f$, $\Delta$, $R$, $Q$ reducirt werden kann. Indem ich nun diesen Beweis antrete, will ich nur den Beweis für die Reducenteneigenschaft des Klammerfactors $(ab)$ nochmals in voller Ausführlichkeit entwickeln. Da der Gedankengang bei den folgenden Beweisen derselbe bleibt, so wird alsdann eine grössere Kürze gestattet sein.

\Art{144}{144}{144. Der Factor (ab) ist Reducent}\textit{Der Factor $(ab)$ ist Reducent.} Jedes symbolische Product $P$, das den Factor $(ab)$ besitzt, muss in irgend welchen Verbindungen auch noch zwei weitere Symbole $a$ und zwei Symbole $b$ enthalten, wenn es eine wirkliche Covariante von $f$ darstellen soll. Wir drücken dies am allgemeinsten aus, wenn wir sagen:
\[
\pi = (ab)\,a_\xi a_x b_\eta b_y
\]
muss ein Factor des zu untersuchenden Productes $P$ sein, wobei $\xi$, $x$, $\eta$, $y$ durch irgend welche Symbole ersetzt sein können. Dieses Theilproduct $\pi$ kann als eine gemischte Polare der Form
\[
\Pi = (ab)\,a_x^2 b_y^2
\]
angesehen werden und ist mit dieser gleichzeitig \Example{71}reducibel. Die Form $\Pi$ ist aber ein Glied der zweiten Polare von
\[
(f,f) = (ab)\,a_x^2 b_x^2
\]
und lässt sich somit darstellen durch diese Polare $(f,f)_{y^2}$ selbst plus Gliedern, welche den Factor $(ab)^2(xy)$ besitzen (vergl. Nr.~\XR{25}). $\Pi$ ist also reducibel, sobald $(f,f)_{y^2}$ und auch die Glieder mit dem Factor $(ab)^2(xy)$, oder was dasselbe ist, sobald $(f,f)$ und $(ab)^2a_xb_y$ reducibel sind. Der Term $(ab)^2a_xb_y$ ist jedoch ein Glied der ersten Polare von
\[
(f,f)^2 = (ab)^2a_xb_x
\]
und lässt sich somit ersetzen durch diese plus Gliedern mit dem Factor $(ab)^3(xy)$. Die Reducibilität von $\Pi$ ist also zurückgeführt auf die drei Bedingungen, dass $(f,f)$, $(f,f)^2$, $(f,f)^3$ reducibel sind, d.\,h.
\Folio{169}auf bekannte Formen führen. Es ist aber
\[
(f,\,f) = 0, \quad (f,\,f)^2 = \Delta, \quad (f,\,f)^3 = 0,
\]
und demnach ist $\pi$ reducibel, und $(ab)$ Reducent.

\textit{Anmerkung.} Ich möchte noch bemerken, dass sich diese Darstellung der Reducibilität mit der in Nr.~\XR{124} gegebenen vollständig deckt. Wir belegten damals Klammerfactoren mit dem Namen Reducenten, sobald das Product, welches sie allein besass, sammt allen daraus durch Faltung entstehenden reducibel war. In der That sind wir hier zum gleichen Resultate gelangt, denn $(f,\,f)^2$ und $(f,\,f)^{3}$ entstehen aus $(f,\,f)$ durch Faltung.

\Art{145}{145}{145. Die Factoren (aΔ) und (ΔΔ1) sind Reducenten}\textit{Die Factoren $(a\Delta)$ und $(\Delta\Delta_1)$ sind Reducenten.} Die erste Ueberschiebung von $f$ über $\Delta$ lieferte die Covariante $Q$; die zweite Ueberschiebung aber verschwindet identisch (vergl. auch Nr.~\XR{62}, Beispiele). Denn ersetzt man in
\[
\Delta_x^2 = (ab)^2 a_x b_x
\]
$x$ durch $c$, so kommt:
\[
(c\Delta)^2 = (ab)^2 (ac)(bc),
\]
und somit:
\[
(f,\,\Delta)^2 = (c\Delta)^2 c_x = (ab)^2 (ac)(bc) c_x.
\]

Vertauscht man rechts einmal $c$ mit $b$, dann auch $c$ mit $a$ und addirt die drei so erhaltenen Ausdrücke für $(f,\,\Delta)^2$, so ergiebt sich:
\[
(f,\,\Delta)^2 = \frac{1}{3}(ab)(ac)(bc)\{(ab)c_x - (ac)b_x + (bc)a_x\},
\]
oder:
\weq{I}{(f,\,\Delta)^2 = 0,}
da der in der Klammer befindliche Ausdruck identisch verschwindet. Weitere Ueberschiebungen von $f$ über $\Delta$ existiren nicht; $(f,\,\Delta) = Q$, $(f,\,\Delta)^2 = 0$, folglich ist $(a\Delta)$ Reducent.

Ebenso ist $(\Delta\Delta_1)$ Reducent, weil $(\Delta,\,\Delta) = 0$, $(\Delta,\,\Delta)^2 = A_{\Delta\Delta}$ ist.

\Art{146}{146}{146. Der Factor (aQ) ist Reducent}\textit{Der Factor $(aQ)$ ist Reducent.} Nach den Entwicklungen in Nr.~\XR{144} haben wir nur den Werth der drei Ueberschiebungen:
\[
(f,\,Q), \quad (f,\,Q)^2 \quad \text{und} \quad (f,\,Q)^3
\]
zu untersuchen. Wir schlagen hiebei ganz den regulären Gang des Ueberschiebungsprocesses ein, indem wir zunächst die erste Polare von $Q$ bilden. Es wird:
\weq{1}{3\,Q_x^2 Q_y = (c\Delta)\{c_x^2 \Delta_y + 2\Delta_x c_x c_y\} = G_1 + 2G_2.}

Wir können den Ausdruck rechts vereinfachen. Die Differenz aus der Polare und einem ihrer Glieder, nämlich
\[
3\,Q_x^2 Q_y - 3G_2 = (c\Delta)\{c_x^2 \Delta_y + 2\Delta_x c_x c_y\} - 3(c\Delta)\Delta_x c_x c_y,
\]
\Folio{170}hat den Factor $(c\Delta)^2(xy)$. Ein Product mit dem Factor $(c\Delta)^2$ ist aber identisch Null, da $(f,\,\Delta)^2 = 0$, und ein solches Product aus dieser Form durch Ueberschiebung entstanden gedacht werden kann. Folglich sind die beiden Glieder in (1) einander gleich, d.\,h. es ist:
\[
(c\Delta)c_x^2 \Delta_y = (c\Delta)\Delta_x c_y c_x
\]
und demnach wird die Polare:
\weq{2}{Q_x^2 Q_y = (c\Delta)c_x^2 \Delta_y = (c\Delta)c_x c_y \Delta_x.}

Hieraus folgt für $y_1 = -b_2$, $y_2 = b_1$:
\[
(bQ)Q_x^2 b_x^2 = (c\Delta)(bc)c_x \Delta_x b_x^2,
\]
oder, indem man $b$ mit $c$ vertauscht und beide Ausdrücke addirt:
\[
\begin{aligned}
(f,\,Q) &= \frac{1}{2}(bc)c_x b_x \Delta_x \big((c\Delta)b_x - (b\Delta)c_x\big)\\
&= -\frac{1}{2}(bc)^2 b_x c_x \Delta_x^2,
\end{aligned}
\]
oder
\weq{I}{(f,\,Q) = -\frac{1}{2}\Delta^2.}

Bildet man ferner die erste Polare von $\Delta_x$, so kommt:
\weq{3}{\Delta_y \Delta_x = (ab)^2 a_x b_y.}
Wir ersetzen hierin $x$ durch $\Delta'$ und erhalten nach Multiplication mit $\Delta'_y$:
\[
(\Delta\Delta')\Delta_y \Delta'_y = (ab)^2(a\Delta')b_y \Delta'_y = (ab)^2(a\Delta)b_y \Delta_y.
\]

Substituiren wir dagegen in (2) für $x$ das Symbol $b$, so kommt:
\[
(Qb)^2 Q_y b_y = (cb)^2(c\Delta)b_y \Delta_y.
\]
Durch Comparation dieser beiden Gleichungen ergiebt sich:
\[
(Qb)^2 Q_y b_y = (\Delta\Delta')\Delta_y \Delta'_y.
\]

Rechts steht die erste Ueberschiebung von $\Delta_y^2$ über sich selbst, sie verschwindet identisch; also hat man:
\weq{II}{(f,\,Q)^2 = 0.}

Setzt man endlich in $Q = (c\Delta)c_x^2 \Delta_x$ das Symbol $b$ an die Stelle von $x$, so erhält man:
\[
(Qb)^3 = (c\Delta)(cb)^2(\Delta b).
\]

Dasselbe ergiebt sich, wenn man in $\Delta = (cb)^2 c_x b_x$ an Stelle von $x$ das Symbol $\Delta$ substituirt, nämlich:
\[
(\Delta,\,\Delta)^2 = (c\Delta)(cb)^2(b\Delta).
\]
Durch Comparation ergiebt sich also:
\weq{III}{(f,\,Q)^3 = -(Qb)^3 = (\Delta,\,\Delta)^2 = A_{\Delta\Delta}.}

Die drei Ueberschiebungen von $f$ über $Q$ sind somit auf bekannte Formen reducibel und demnach ist $(aQ)$ Reducent.

\NextFolio{171}\Art{147}{147}{147. Die Factoren (Δ Q) und (QQ') sind Reducenten}\textit{Die Factoren $(\Delta Q)$ und $(QQ')$ sind Reducenten.} Der Nachweis, dass auch diese letzten Factoren Reducenten sind, lässt sich nun auf Grund der eben gewonnenen Beziehungen einfach führen. Da nach Nr.~\XR{146} (2):
\weq{1}{Q_x^2 Q_y = (c\Delta)c_x^2 \Delta_y,}
so hat man hieraus für $y_1 = -\Delta_2$, $y_2 = +\Delta_1$
\[
\begin{aligned}
(\Delta Q)Q_x^2 \Delta_x &= (c\Delta)(\Delta'\Delta)c_x^2 \Delta'_x\\
&= \frac{1}{2}(\Delta'\Delta)c_x^2 \{(c\Delta)\Delta'_x - (c\Delta')\Delta_x\}\\
&= +\frac{1}{2}(\Delta'\Delta)^2 \cdot c_x^3,
\end{aligned}
\]
oder
\weq{IV}{(\Delta,\,Q) = \frac{1}{2}\cdot A_{\Delta\Delta}\cdot f.}

Setzt man in derselben Relation (1) statt $x$ das Symbol $\Delta (= \Delta')$, so kommt:
\[
(Q\Delta)^2 Q_y = (c\Delta)(c\Delta')^2 \Delta_y = 0,
\]
da rechts der Reducent $(c\Delta)^2$ auftritt (vergl. Nr.~\XR{145} und \XR{146}). Demnach ist:
\weq{V}{(\Delta,\,Q)^2 = 0}
und folglich ist $(\Delta Q)$ Reducent.

Substituirt man endlich $Q'$ in diese Relation (1) für die Variable $x$, und multiplicirt mit $Q'_y (= Q_y)$, so erhält man:
\[
(QQ')^2 Q_y Q'_y = (c\Delta)(cQ)^2 \Delta_y Q_y.
\]
Der symbolische Ausdruck rechts besitzt aber den Werth $\frac{1}{2}A_{\Delta\Delta}\cdot\Delta$. Denn die erste Polare der verschwindenden Ueberschiebung $(f,\,Q)^2 = (aQ)^2 a_x Q_x$ ist:
\[
(f,\,Q)_y^2 = (aQ)^2\{a_x Q_y + Q_x a_y\} = 0;
\]
anderntheils ist:
\[
(aQ)^2\{a_x Q_y - Q_x a_y\} = (aQ)^3(xy).
\]

Folglich erhält man durch Addition:
\[
(aQ)^2 a_x Q_y = \frac{1}{2}(aQ)^3(xy),
\]
und wenn man hierin $x$ durch $\Delta$ ersetzt, und $(aQ)^3$ durch seinen Werth $A_{\Delta\Delta}$, so kommt endlich:
\[
(a\Delta)(aQ)^2 \Delta_y Q_y = \frac{1}{2}A_{\Delta\Delta}\cdot \Delta_y^2;
\]
also ist in der That:
\weq{VI}{(Q,\,Q)^2 = \frac{1}{2}A_{\Delta\Delta}\cdot \Delta.}
\Folio{172}Weil aber auch aus bekannten Gründen $(Q,\,Q) = 0$ und $(Q,\,Q)^3 = 0$, so ist $(Q,\,Q')$ Reducent.

Demnach sind alle überhaupt möglichen Klammerfactoren Reducenten, und es besteht somit der Satz:
\begin{quote}
\glqq Das volle System der Form dritten Grades $f$ besteht aus den vier Formen $f$, $\Delta$, $A_{\Delta\Delta}$, $Q$.\grqq{}
\end{quote}

\Art{148}{148}{148. Tabelle der Ueberschiebungswerthe dieser vier Formen}\textit{Tabelle der Ueberschiebungswerthe dieser vier Formen.} Ich will die in diesem Beweise gewonnenen Resultate noch einmal tabellarisch ordnen. Ist
\[
f = a_x^3,
\]
so hat man als symbolische Darstellungen der Grundformen des Systemes:
\[
\begin{aligned}
(f,\,f)^2 &= \Delta = (ab)^2 a_x b_x\\
(\Delta,\,\Delta)^2 &= A_{\Delta\Delta} = R = (ab)^2(cd)^2(ad)(bc)\\
(f,\,\Delta) &= Q = (c\Delta)c_x^2 \Delta_x = (ab)^2(cb)c_x^2 a_x.
\end{aligned}
\]

Als Ueberschiebungswerthe erhielten wir:
\begin{gather*}
(f,\,f) = 0, \quad (f,\,f)^2 = \Delta, \quad (f,\,f)^3 = 0 \tag{1}\\
(\Delta,\,\Delta) = 0, \quad (\Delta,\,\Delta)^2 = A_{\Delta\Delta} = R \tag{2}\\
(Q,\,Q) = 0, \quad (Q,\,Q)^2 = \frac{1}{2}A_{\Delta\Delta}\cdot \Delta, \quad (Q,\,Q)^3 = 0 \tag{3}\\
(f,\,\Delta) = Q, \quad (f,\,\Delta)^2 = 0 \tag{4}\\
(\Delta,\,Q) = \frac{1}{2}A_{\Delta\Delta}\cdot f, \quad (\Delta,\,Q)^2 = 0 \tag{5}\\
(f,\,Q) = -\frac{1}{2}\Delta^2, \quad (f,\,Q)^2 = 0, \quad (f,\,Q)^3 = A_{\Delta\Delta}. \tag{6}
\end{gather*}

Unter den Covarianten des Systemes befindet sich eine schiefe Form, nämlich die Covariante $Q$. Ihr Quadrat muss sich durch die übrigen geraden Formen darstellen lassen. Um dies zu bewerkstelligen, berücksichtigen wir, dass sie Functionaldeterminante von $f$ und $\Delta$ ist. Indem wir die allgemeine Formel für Functionaldeterminanten benutzen (Nr.~\XR{48}, I), gelangen wir zu der bereits von Cayley entdeckten Relation zwischen den vier Grundformen des Systemes:
\[
2Q^2 =
\begin{vmatrix}
(f,\,f)^2, & (f,\,\Delta)^2, & f \\
(f,\,\Delta)^2, & (\Delta,\,\Delta)^2, & \Delta \\
f, & \Delta, & 0
\end{vmatrix}
=
\begin{vmatrix}
\Delta, & 0, & f \\
0, & R, & \Delta \\
f, & \Delta, & 0
\end{vmatrix}
\]
oder:
\weq{I}{2Q^2 + \Delta^3 + Rf^2 = 0.}

\Folio{173}Wir werden bei Auflösung der Gleichung dritten Grades von dieser Relation Gebrauch machen.

\Art{149}{149}{149. Das Formensystem von Q + λ f}\textit{Das \Example{27}Formensystem von $Q + \lambda f$.} Wir sahen, dass die Form $f$ eine Covariante gleichen Grades in den Variabeln besitzt, nämlich die Form $Q$ und können uns demnach die Frage vorlegen: welchen Werth haben die Grundformen des Büschels
\[
Q + \lambda f,
\]
also die Formen
\[
\Delta_{Q+\lambda f}, \quad R_{Q+\lambda f}, \quad Q_{Q+\lambda f}.
\]

Wir können zu diesem Zwecke den Weg directer Ueberschiebung oder auch den Aronhold'schen Process benutzen. Wir wollen hier den ersten einschlagen, und erhalten in einfacher Weise:
\begin{gather*}
\begin{aligned}
\Delta_{Q+\lambda f} &= (Q+\lambda f,\, Q+\lambda f)^2 = (Q,\,Q)^2 + 2\lambda(Q,\,f)^2 + \lambda^2(f,\,f)^2\\
&= \frac{1}{2}R\cdot\Delta + \lambda^2\Delta = \left(\lambda^2 + \frac{R}{2}\right)\Delta
\end{aligned} \tag{1}\\
\begin{aligned}
R_{Q+\lambda f} &= \left(\left(\lambda^2+\frac{R}{2}\right)\Delta,\, \left(\lambda^2+\frac{R}{2}\right)\Delta\right)^2 = \left(\lambda^2+\frac{R}{2}\right)^2(\Delta,\,\Delta)^2\\
&= \left(\lambda^2+\frac{R}{2}\right)^2 R
\end{aligned} \tag{2}\\
\begin{aligned}
Q_{Q+\lambda f} &= \left(Q+\lambda f,\, \left(\lambda^2+\frac{R}{2}\right)\Delta\right) = \left(\lambda^2+\frac{R}{2}\right)\left\{(Q,\,\Delta) + \lambda(f,\,\Delta)\right\}\\
&= \left(\lambda^2+\frac{R}{2}\right)\left\{-\frac{R}{2}f + \lambda Q\right\}.
\end{aligned} \tag{3}
\end{gather*}

\Art{150}{150}{150. Beispiele zur Uebung}\textit{Beispiele zur Uebung.} Wir hatten zur Berechnung der Tabelle in Nr.~\XR{148} lediglich den Ueberschiebungsprocess benutzt. Der Umstand, dass $f$ eine Covariante $Q$ besitzt, die gleichfalls dritten Grades in den Variabeln ist, legt den Gedanken nahe, mit Hilfe des verwandten Aronhold'schen Processes solche Ueberschiebungen in vielleicht einfacherer Weise zu ermitteln. In der That können wir, indem wir eine beliebige Ueberschiebung von bekanntem Werthe deltairen, auch Werthe von andern Ueberschiebungen berechnen. Ich erinnere zunächst daran, dass wir in Nr.~\XR{63}, unter der Voraussetzung
\weq{I}{\delta f = Q,}
folgende Beziehungen erhielten:
\weq{II}{\delta Q = -\frac{1}{2}Rf, \quad \delta\Delta = 0, \quad \delta R = 0.}

Deltairen wir nun die beiden Relationen
\[
\begin{aligned}
(f,\,\Delta)^2 &= 0\\
(f,\,Q)^2 &= 0,
\end{aligned}
\]
so erhalten wir:
\weq{1}{\delta(f,\,\Delta)^2 = (\delta f,\,\Delta)^2 + (f,\,\delta\Delta)^2 = 0,}
\Folio{174}also wegen den Beziehungen (I) und (II)
\begin{gather*}
(Q,\,\Delta)^2 = 0\\
\delta(f,\,Q)^2 = (\delta f,\,Q)^2 + (f,\,\delta Q)^2 = 0, \tag{2}
\end{gather*}
oder:
\[
(Q,\,Q)^2 + \left(f,\,-\frac{1}{2}R\cdot f\right)^2 = 0,
\]
oder:
\[
(Q,\,Q)^2 = \frac{R}{2}\cdot\Delta.
\]

Man erkennt, wie auf diesem Wege oft in sehr einfacher Weise Ueberschiebungen berechnet werden können. Wir werden bei Gelegenheit der Theorie biquadratischer Formen noch ausgiebiger von dieser Methode Gebrauch machen.

\Art{151}{151}{151. Erste Anwendung: Die Discriminante der Form f}\textit{Erste Anwendung: Die Discriminante der Form $f$.} Bekanntlich ist die Discriminante einer Form darstellbar als Resultante der gleich null gesetzten ersten Differentialquotienten dieser Form. (Vergl. Bd. I, Nr.~173 und 178.) In unserm Falle hier sind die beiden ersten Differentialquotienten von $f = a_x^3 = b_x^3$ zwei quadratische Formen
\[
\begin{aligned}
f_1 &= a_1 a_x^3\\
f_2 &= b_2 b_x^2,
\end{aligned}
\]
und die Resultante derselben ist nach Nr.~\XR{129} gleich der Discriminante ihrer Functionaldeterminante $\vartheta$, nämlich:
\weq{1}{2A_{\vartheta\vartheta} = -R_{f_1f_2}.}

Nun ist die Functionaldeterminante von $f_1$ und $f_2$ dargestellt durch
\[
\vartheta = (ab)\,a_x b_x a_1 b_2,
\]
oder, wenn man $a$ mit $b$ vertauscht:
\[
\vartheta = -(ab)\,a_x b_x b_2 a_1,
\]
folglich:
\[
2\vartheta = (ab)^2 a_x b_x = \Delta,
\]
d.\,h.: \glqq Die Discriminante der Form $f$ ist also bis auf einen Zahlenfactor gleich der Discriminante von $\Delta$.\grqq{}

Man hat:
\[
A_{\vartheta\vartheta} = \frac{1}{4}A_{\Delta\Delta},
\]
also wegen Relation (1)
\[
-\frac{1}{2}A_{\Delta\Delta} = R_{f_1f_2}.
\]

Verschwindet die Discriminante von $f$, dann hat also sowohl $f$ als $\Delta$ zwei gleiche Wurzeln. Wir werden sofort sehen, dass in diesem Falle $\Delta$ ein rationaler Factor von $f$ ist, und dass die Form $Q$ den
\Folio{175}Doppelfactor der beiden Formen $f$ und $\Delta$ dreifach enthält, also ein reiner Cubus ist.

\Art{152}{152}{152. Zweite Anwendung: Auflösung der cubischen Gleichung}\textit{Zweite Anwendung: Auflösung der cubischen Gleichung.} Die Methoden, eine Gleichung dritten Grades aufzulösen, werden naturgemäss zunächst darauf gerichtet sein, sie auf eine reine cubische Gleichung, deren Wurzeln uns ja bekannt sind, zurückzuführen. Hiezu bieten uns die vorausgegangenen Entwicklungen zwei Relationen, einmal die Cayley'sche Identität
\weq{1}{2Q^2 + \Delta^3 + Rf^2 = 0,}
dann aber auch die Relation
\weq{2}{\Delta_{Q+\lambda f} = \left(\frac{R}{2}+\lambda^2\right)\cdot\Delta.}

Wir gehen zunächst von der zweiten Gleichung aus. Sobald nämlich die Hesse'sche Form $\Delta_{Q+\lambda f}$ von $Q+\lambda f$ identisch verschwindet, ist nach Nr.~\XR{55} die Form $Q+\lambda f$ ein reiner Cubus. Dies tritt also immer ein, sobald
\weq{3}{\frac{R}{2}+\lambda^2 = 0,}
und damit haben wir eine quadratische Resolvente der cubischen Form. Setzen wir ihre beiden Wurzeln:
\[
\begin{aligned}
+\sqrt{-\frac{R}{2}} &= \lambda_1\\
-\sqrt{-\frac{R}{2}} &= \lambda_2,
\end{aligned}
\]
so sind die beiden Formen:
\[
Q+\lambda_1 f, \quad Q+\lambda_2 f
\]
die dritten Potenzen zweier linearer Formen, die wir mit $\alpha_x$ resp. $\beta_x$ bezeichnen wollen. Für jene Werthe von $x$ aber, welche das Verschwinden von $f$ bewirken, besteht wegen
\weq{4}{\left.\begin{aligned} Q+\lambda_1 f &= \alpha_x^3\\ Q+\lambda_2 f &= \beta_x^3 \end{aligned}\right\}}
die Beziehung
\[
\alpha_x^3 = \beta_x^3,
\]
d.\,h.: \glqq Die drei Wurzeln von $f$ bestimmen sich beziehungsweise aus den drei Gleichungen
\[
\begin{aligned}
\alpha_x - \beta_x &= 0\\
\alpha_x - \varepsilon\beta_x &= 0\\
\alpha_x - \varepsilon^2\beta_x &= 0.\text{\grqq}
\end{aligned}
\]

Demnach lässt sich $f$ bis auf eine Constante als Product folgender drei linearer Factoren schreiben:
\weq{5}{\FolioM{176}\begin{aligned}
f = c\cdot\Bigg\{&\sqrt[3]{Q+\sqrt{-\frac{R}{2}}\cdot f} - \sqrt[3]{Q-\sqrt{-\frac{R}{2}}\cdot f}\Bigg\}\times\\
\Bigg\{&\sqrt[3]{Q+\sqrt{-\frac{R}{2}}\cdot f} - \varepsilon\sqrt[3]{Q-\sqrt{-\frac{R}{2}}\cdot f}\Bigg\}\times\\
\Bigg\{&\sqrt[3]{Q+\sqrt{-\frac{R}{2}}\cdot f} - \varepsilon^2\sqrt[3]{Q-\sqrt{-\frac{R}{2}}\cdot f}\Bigg\}.
\end{aligned}}
Es ist hiebei nicht nöthig, direct die dritte Wurzel aus $Q\pm\sqrt{-\frac{R}{2}}\cdot f$ auszuziehen; vielmehr braucht man nur die erste Polare zu bilden
\[
\begin{aligned}
Q_x^2 Q_y + \lambda_1 f_x^2 f_y &= \alpha_x^2\alpha_y\\
Q_x^2 Q_y + \lambda_2 f_x^2 f_y &= \beta_x^2\beta_y
\end{aligned}
\]
und nun etwa $x_1 = 1,\ x_2 = 0$ zu setzen. Die sich so ergebenden Werthe $\alpha_y$ und $\beta_y$ sind bis auf Constante gleich den dritten Wurzeln aus dem vollständigen Cubus $Q+\lambda_i f$.

\Art{153}{153}{153. Auflösung cubischer Gleichungen}Wir können nun aber auch die Cayley'sche Relation zur Auflösung der Gleichung dritten Grades benutzen, welche uns zugleich auch Aufschluss über die Bedeutung der beiden linearen Formen $\alpha_x$ und $\beta_x$ giebt, auf die wir im Vorausgehenden geführt wurden. Wir schreiben zu dem Zwecke die Relation (I) Nr.~\XR{148} in der Form:
\[
\Delta^3 = -\{2Q^2 + Rf^2\},
\]
oder auch
\[
\Delta^3 = -2\left\{Q+f\sqrt{-\frac{R}{2}}\right\}\left\{Q-f\sqrt{-\frac{R}{2}}\right\}.
\]

Auf der linken Seite befindet sich nun ein reiner Cubus, und rechts das Product zweier Formen dritten Grades, welche, da im allgemeinen $f$ und $Q$ keinen gemeinschaftlichen Factor besitzen werden, ebenfalls keinen Theiler haben. Demnach muss jeder Factor rechts einzeln ein voller Cubus sein, etwa:
\[
\begin{aligned}
\frac{1}{2}\left\{Q+f\sqrt{-\frac{R}{2}}\right\} &= \alpha_x^3\\
\frac{1}{2}\left\{Q-f\sqrt{-\frac{R}{2}}\right\} &= \beta_x^3,
\end{aligned}
\]
wo nun $\alpha_x$ und $\beta_x$ bis auf den Factor $\frac{1}{2}$ mit den in Nr.~\XR{152} gleich bezeichneten linearen Factoren übereinstimmen. Wir haben demnach
\[
\Delta^3 = -8\alpha_x^3\beta_x^3,
\]
oder
\weq{1}{\Delta = -2\alpha_x\beta_x.}
\Folio{177}Hiebei ist rechts noch eine der dritten Einheitswurzeln als Factor zu denken.

Wenn wir nun die Form $f$ so transformiren, dass an Stelle der Variabeln $x_1$ und $x_2$ die Linearfactoren von $\Delta$ eintreten, so geht $f=0$ in eine reine cubische Gleichung über. Es ist nämlich nach Nr.~\XR{148}:
\[
(f,\Delta)^2=a_x(a\alpha)(a\beta)=0,
\]
d.\,h.: \glqq Jedes symbolische Product mit dem Factor $(a\alpha)(a\beta)$ hat den Werth null.\grqq{} Erhebt man daher die Identität
\[
a_x(\alpha\beta)=\alpha_x(a\beta)-\beta_x(a\alpha)
\]
auf die dritte Potenz, so ergiebt sich:
\weq{2}{a_x^3(\alpha\beta)^3=\alpha_x^3(a\beta)^3-\beta_x^3(a\alpha)^3=c\cdot f.}

Die Form $f$ ist also unter Zugrundelegung der Linearfactoren von $\Delta$ in eine reine cubische Form transformirt, und man erkennt zugleich, dass es hiebei wegen der überall auftretenden dritten Potenzen gleichgiltig ist, welche dritte Einheitswurzel wir der rechten Seite der Gleichung (1) als Factor geben.

Zur Auflösung der cubischen Gleichung:
\[
f=ax_1^{\,3}+3bx_1x_2^{\,2}+3cx_1x_2^{\,2}+dx_2^{\,3}=0
\]

hat man demnach folgenden Weg einzuschlagen.

Man bilde zunächst die Hesse'sche Form von $f$
\[
\frac{1}{2}\Delta=(ac-b^2)x_1^{\,2}+(ad-bc)x_1x_2+(bd-c^2)x_2^{\,2}
\]
und suche die beiden Wurzeln derselben:
\[
\frac{\lambda_i}{\mu_i}
=\frac{(bc-ad)\pm\sqrt{(ad-bc)^2-4(bd-c^2)(ac-b^2)}}{2(ac-b^2)}.
\]

Es ist alsdann:
\[
\frac{1}{2}\Delta=\frac{1}{\mu_1}(x_1\mu_1-x_2\lambda_1)(x_1\mu_2-x_2\lambda_2).
\]

Mit Hilfe der Transformation
\[
\begin{aligned}
y_1&=\mu_1x_1-\lambda_1x_2=\alpha_x\\
y_2&=\mu_2x_1-\lambda_2x_2=\beta_x
\end{aligned}
\]
geht $f$ in die Form über
\[
F=Ay_1^{\,3}+Dy_2^{\,3}=0,
\]
die nun durch Ausziehen der dritten Wurzel gelöst werden kann.

\Art{154}{154}{154. Schlussbemerkungen}\textit{Schlussbemerkungen.} Sind die Coefficienten von $f$ reell und ist $R=A_{\Delta\Delta}$ \gesperrt{negativ}, so besitzt $f$ eine reelle und zwei imaginäre Wurzeln. Dies erkennt man direct aus der Darstellung (5) der Form $f$ in Nr.~\XR{152}.

\Folio{178}Ist $R=0$, so besitzt $f$ zwei gleiche Wurzeln und ebenso $\Delta$. In diesem Falle ist natürlich die in Nr.~\XR{153} gegebene Transformation von $f$ unmöglich.
Die Hesse'sche Form ist dann, wie schon früher erwähnt, Factor von $f$. Denn da in \gesperrt{jedem} Falle nach Nr.~\XR{152} (4)
\[
\begin{aligned}
Q+\sqrt{-\frac{R}{2}}\,f&=\alpha_x^3\\
Q-\sqrt{-\frac{R}{2}}\,f&=\beta_x^3,
\end{aligned}
\]
so ist demnach:
\[
\begin{aligned}
2f\cdot\sqrt{-\frac{R}{2}}&=\alpha_x^3-\beta_x^3=(\alpha_x-\beta_x)\cdot(\alpha_x-\varepsilon\beta_x)\cdot(\alpha_x-\varepsilon^2\beta_x)\\
2Q&=\alpha_x^3+\beta_x^3\\
\Delta&=\varrho\cdot\alpha_x\beta_x,
\end{aligned}
\]
wo $\varrho$ eine Constante.

Ist nun $R=0$, also $\alpha_x=\beta_x$, so wird
\[
\begin{aligned}
Q&=\alpha_x^3\\
\Delta&=\varrho\alpha_x^2.
\end{aligned}
\]
Es ist aber
\[
(f,\Delta)=Q,
\]
oder:
\[
\varrho(a\alpha)a_x^2\alpha_x=\alpha_x^3,
\]
also nach Division mit dem linearen Factor $\alpha_x$:
\[
\varrho(a\alpha)a_x^2=\alpha_x^2.
\]
Daraus schliesst man, dass $\alpha_x$ der Doppelfactor von $f$. [Vergl. Nr.~\XR{99}, (3).] Ueberdies sieht man, dass, im Falle $R=0$, $Q$ die dritte Potenz des Doppelfactors von $f$ ist.

Ist endlich $\Delta$ selbst identisch null, so ist nach Nr.~\XR{55} die Form $f$ der Cubus einer linearen Form.

\SecMark{Das Formensystem der Form vierten Grades}\GSec{15}{Das Formensystem der Form vierten Grades.}

\Art{155}{155}{155. Die fundamentalen In- und Covarianten}\textit{Die fundamentalen In- und Covarianten.} Wie bei den Formen dritten Grades, so liefern auch hier die Ueberschiebungen von $f$ über sich selbst und über ihre Hesse'sche Covariante das vollständige System der Form vierten Grades, d.\,h. die Gesammtheit jener Formen, durch welche sich alle übrigen Co- und Invarianten ganz und rational ausdrücken lassen. Wir haben diese Ueberschiebungen $(f,f)^\lambda$, $(f,\Delta)^\lambda$ bereits früher, insbesondere auch in § 8 unter den Anwendungen des Processes der Reihenentwicklung, kennen gelernt, und wollen nur noch einmal die dort gewonnenen Resultate zusammenfassen.

\Folio{179}Bezeichnen wir mit
\[
\begin{aligned}
f&=\bar a_0x_1^{\,4}+4\bar a_1x_1^{\,3}x_2+6\bar a_2x_1^{\,2}x_2^{\,2}+4\bar a_3x_1x_2^{\,3}+\bar a_4x_2^{\,4}\\
&=a_x^4=b_x^4=c_x^4=\dots\ \text{etc.}
\end{aligned}
\]
die gegebene Form vierten Grades, so sind die erwähnten Formen durch folgende symbolische Producte dargestellt:\GNoteText{Es ist:
\[
\begin{aligned}
i&=(ab)^4=a_1^4b_2^4-4a_1^3a_2\cdot b_2^3b_1+6a_1^2a_2^2b_1^2b_2^2-\cdots\ \text{etc.}\\
&=2(\bar a_0\bar a_4-4\bar a_1\bar a_3+3\bar a_2^2),\\
j&=(ab)^2(bc)^2(ca)^2=\begin{vmatrix}a_1^2 & a_1a_2 & a_2^2\\ b_1^2 & b_1b_2 & b_2^2\\ c_1^2 & c_1c_2 & c_2^2\end{vmatrix}^2=6\begin{vmatrix}\bar a_0 & \bar a_1 & \bar a_2\\ \bar a_1 & \bar a_2 & \bar a_3\\ \bar a_2 & \bar a_3 & \bar a_4\end{vmatrix}\\
&=6(\bar a_0\bar a_2\bar a_4-\bar a_0\bar a_3^2-\bar a_1^2\bar a_4-\bar a_2^3+2\bar a_1\bar a_2\bar a_3)\ \text{(vergl. Bd. I, Nr.~40).}
\end{aligned}
\]
}
\[
\begin{aligned}
(f,f)^2&=(ab)^2a_x^2b_x^2=\Delta\\
(f,f)^4&=(ab)^4\phantom{a_x^2b_x^2}=i\,\GMark\\
(f,\Delta)&=(a\Delta)a_x^3\Delta_x^3=(ab)^2(cb)c_x^3a_x^2b_x=t\\
(f,\Delta)^4&=(a\Delta)^4\phantom{a_x^2b_x^2}=(ab)^2(bc)^2(ca)^2=j\,\GMark.
\end{aligned}
\]

Diese fünf Formen:
\[
f,\ \Delta,\ t,\ i,\ j
\]
bilden, wie schon erwähnt, das vollständige System der Form $f$, und mit dem Beweise dieser Behauptung wollen wir uns nun im Folgenden beschäftigen.

\Art{156}{156}{156. Gedankengang des Beweises}\textit{Gedankengang des Beweises.} Irgend eine Co- oder Invariante von $f$ kann nur durch Ueberschiebung der Formen $f$, $\Delta$, $t$ über sich selbst oder über einander entstehen. Legen wir hiebei $t$ in der Form $(a\Delta)a_x^3\Delta_x^3$ zu Grunde, so enthält jedes symbolische Product, das bei diesem Ueberschiebungsprocess entsteht, nur Symbole $a$ und $\Delta$, und zwar ausser in Factoren erster Art $a_x$, $\Delta_x$ nur in den drei allein möglichen Klammerfactoren:
\[
(ab),\ (a\Delta),\ (\Delta\Delta_1).
\]

Gelingt es uns also zu zeigen, dass alle Formen, welche einen dieser drei Klammerfactoren enthalten, \gesperrt{reducibel} sind, vergl. Nr.~\XR{124}, so ist damit auch bewiesen, dass ausser den erwähnten fünf Formen keine weitern existiren können, die sich nicht rational und ganz durch die gegebenen $f$, $\Delta$, $t$, $i$, $j$ ausdrücken lassen.

Wir werden demnach zuerst die zunächst liegenden einfachen Ueberschiebungen von $f$ über $\Delta$, und $\Delta$ über $\Delta$ berechnen, wobei
\Folio{180}sich als erstes Resultat ergiebt, dass sich die so entstehenden Formen in der That durch die fünf Grundformen rational und ganz ausdrücken lassen.

Sodann zeigen wir auf Grund dieser Thatsache, dass die Klammerfactoren
\[
(ab),\ (a\Delta)^2,\ (a\Delta)(b\Delta),\ (\Delta\Delta_1)
\]
\gesperrt{Reducenten} sind, und daraus ergiebt sich alsdann, dass jedes durch Ueberschiebung von $f$, $\Delta$ und $t$ entstehende Product reducibel ist.

Die obenerwähnten Klammerfactoren $(ab)$ und $(\Delta\Delta_1)$ sind unter diesen Reducenten, und was symbolische Producte mit dem Factor $(a\Delta)$ betrifft, so haben sie entweder diesen ganz allein und dann nothwendig auch noch die Factoren $a_x^3\cdot\Delta_x^3$, d.\,h. sie besitzen $t$ als Factor; oder sie haben als nächst einfachsten Fall die Factoren $(a\Delta)^2$, resp. $(a\Delta)(b\Delta)$, und von diesen wollen wir ja gerade beweisen, dass sie Reducenteneigenschaft besitzen.

\Art{157}{157}{157. Die Ueberschiebungen (f,Δ)\^{}λ, (Δ,Δ)\^{}λ}\textit{Die Ueberschiebungen $(f,\Delta)^\lambda$, $(\Delta,\Delta)^\lambda$.} Den ersten Theil des Beweises haben wir bereits in früheren Untersuchungen zum grössten Theil erledigt, oder können ihn wenigstens auf Grund der dort gewonnenen Resultate rasch zum Ziele führen.

Die Ueberschiebungen $(f,\Delta)$, $(f,\Delta)^4$ haben wir in das System aufgenommen, und $(\Delta,\Delta)$, $(\Delta,\Delta)^3$ verschwinden identisch; die Formen $(f,\Delta)^2$, $(f,\Delta)^3$ wurden in § 8 berechnet als erste Anwendung des Processes der Reihenentwicklung, wobei wir die Werthe
\[
\begin{aligned}
(f,\Delta)^2&=\frac{i}{6}\cdot f\\
(f,\Delta)^3&=0
\end{aligned}
\]
erhielten. Es erübrigt also nur noch die Berechnung von
\[
(\Delta,\Delta)^2\ \text{und}\ (\Delta,\Delta)^4.
\]

\Art{158}{158}{158. Berechnung von (Δ,Δ)\^{}2}\textit{Berechnung von $(\Delta,\Delta)^2$.} Die Ueberschiebung $(\Delta,\Delta)^2$ geht aus der zweiten Polare $\Delta_{y^2}$ hervor, wenn wir darin $y$ durch $\Delta_1$ ersetzen, und mit $\Delta_{1x}^2$ multipliciren. Diese zweite Polare ist aber das erste Glied in der Reihenentwicklung der Form
\[
(ab)a_x^3b_y^3=\frac{3}{2}\Delta_{y^2}(xy)+\frac{1}{4}i(xy)^3.
\]
Daher ist:
\weq{1}{(ab)(b\Delta)^3a_x^3\Delta_x=\frac{3}{2}(\Delta,\Delta)^2+\frac{1}{4}i\cdot\Delta.}

Hiebei entsteht das symbolische Product links, wenn wir in $(b\Delta)^3b_y\Delta_x$, $y$ durch $a$ ersetzen und mit $a_x^3$ multipliciren. Entwickeln
\Folio{181}wir aber diese Form nach Reihe (VIII) \S~7, so kommt:
\[
(b\Delta)^3 b_y \Delta_x = [(b\Delta)^3 b_x \Delta_x]_y + \frac{1}{2}(b\Delta)^4(yx),
\]
oder weil:
\[
\begin{aligned}
(b\Delta)^3 b_x \Delta_x &= (f,\Delta)^3 = 0 \\
(b\Delta)^4 &= (f,\Delta)^4 = j,
\end{aligned}
\]
so ergiebt sich nach Ausführung der erwähnten Substitution
\weq{2}{(ab)(b\Delta)^3 \Delta_x a_x^3 = \frac{1}{2} j\cdot f,}
und demnach durch Comparation von (1) und (2)
\weq{3}{(\Delta,\Delta)^2 = \frac{1}{3}\cdot j\cdot f - \frac{i}{6}\Delta.}

\Art{159}{159}{159. Berechnung von (Δ,Δ)\^{}4}\textit{Berechnung von $(\Delta,\Delta)^4$.} Der Werth dieser Invariante wird am einfachsten erhalten, wenn wir in der Ueberschiebung
\[
(f,\Delta)^2 = \frac{i}{6}\cdot a_x^4 = (a\Delta)^2 a_x^2 \Delta_x^2
\]
$x$ durch $b$, und gleichzeitig in der Identität
\[
\Delta_x^4 = (ab)^2 a_x^2 b_x^2
\]
$x$ durch $\Delta$ ersetzen. Wir erhalten alsdann:
\[
\begin{aligned}
\frac{i}{6}\cdot i &= (a\Delta)^2(ab)^2(\Delta b)^2 \\
(\Delta,\Delta)^4 &= (ab)^2(a\Delta)^2(b\Delta)^2,
\end{aligned}
\]
und demnach durch Comparation:
\weq{4}{(\Delta,\Delta)^4 = \frac{i^2}{6}.}

Hiemit ist der erste Theil unserer Aufgabe erledigt. Es zeigte sich, dass in der That die Ueberschiebungen $(f,\Delta)^\lambda$ und $(\Delta,\Delta)^\lambda$ keine neuen Formen erzeugen. Im zweiten Theile haben wir nunmehr nachzuweisen, dass
\[
(ab),\ (a\Delta)^2,\ (\Delta\Delta_1),\ (a\Delta)(b\Delta)
\]
Reducenten sind.

\Art{160}{160}{160. Die Reducenten}\textit{Die Reducenten.} Auf Grund der nunmehr berechneten Ueberschiebungswerthe ist nicht schwer nachzuweisen, dass zunächst $(ab)$, $(a\Delta)^2$, $(\Delta\Delta_1)$ Reducenteneigenschaft besitzen. Denn entwickelt man die entsprechenden einfachsten symbolischen Producte
\[
(ab)a_x^3 b_y^3,\ (a\Delta)^2 a_x^2 \Delta_y^2,\ (\Delta\Delta_1)\Delta_x^3\Delta_{1y}^3
\]
in die Reihe (VIII) \S~7, so findet man, dass die rechts auftretenden Elementarcovarianten sämmtlich Formen des Systems sind. Man erhält nämlich:
\begin{gather*}
\FolioM{182}(ab)a_x^3 b_y^3 = \frac{3}{2}\Delta_{y^2}(xy) + \frac{1}{4} i(xy)^3 \tag{1}\\
(a\Delta)^2 a_x^2 \Delta_y^2 = \frac{i}{6} f_{y^2} + \frac{1}{3} j\cdot(xy)^2 \tag{2}\\
(\Delta\Delta_1)\Delta_x^3\Delta_{1y}^3 = \frac{1}{2}\left(j\cdot f_{y^2} - \frac{i}{2}\Delta_{y^2}\right)(xy) + \frac{1}{24} i^2 (xy)^3. \tag{3}
\end{gather*}

Nun kann jedes symbolische Product, das $(ab)$, oder $(a\Delta)^2$, oder $(\Delta\Delta_1)$ zum Factor hat, durch Ueberschiebung mit den Formen (1), resp. (2), (3) oder deren Polaren gewonnen werden (vergl. \S~3) und die Gleichungen (1), (2), (3) lehren daher:
\begin{quote}
1) Alle Formen, welche $(ab)$ zum Factor haben, lassen sich reduciren auf Formen, welche an Stelle der beiden Symbole $a$ und $b$ nur mehr das eine $\Delta$ besitzen und auf Formen, die $i$ zum Factor haben.

2) Alle Formen, welche $(a\Delta)^2$, $(\Delta\Delta_1)$ besitzen, lassen sich auf Formen reduciren, welche $i$ oder $j$ zum Factor haben,
\end{quote}
und daher sind die erwähnten Klammerfactoren in der That Reducenten. (Vergl. Nr.~\XR{124}.)

\Art{161}{161}{161. Beweis der Endlichkeit dieses Systemes von Covarianten}Um nun die gleiche Eigenschaft auch für $(a\Delta)(b\Delta)$ nachzuweisen, denken wir uns wieder das einfachste symbolische Product, das $(a\Delta)(b\Delta)$ zu Klammerfactoren besitzt, nämlich
\[
P = (a\Delta)(b\Delta)a_x^3 b_y^3 \Delta_z^2
\]
in eine nach Potenzen von $(xy)$ fortschreitende Reihe entwickelt. Dann enthalten alle Elementarcovarianten, abgesehen von der ersten, den Factor $(ab)$ und sind demnach reducibel. Nun ist aber nach dem Productsatz diese erste Elementarcovariante:
\[
(a\Delta)(b\Delta)a_x^3 b_x^3 = \frac{1}{2} a_x^2 b_x^2 \{(b\Delta)^2 a_x^2 + (a\Delta)^2 b_x^2 - \Delta_x^2(ab)^2\},
\]
und somit, weil rechts nur Reducenten sich befinden, gleichfalls reducibel. Es ist also auch $P$ reducibel und $(a\Delta)(b\Delta)$ Reducent. Damit sind wir aber am Schlusse unseres Beweises angelangt. Jedes symbolische Product, das eine Co- oder Invariante der \Example{9}biquadratischen Form darstellen soll, kann zunächst reducirt werden auf eine Summe von Producten, die $i$ oder $j$ zum Factor haben, oder wenigstens auf Producte, mit weniger Symbolen $a$ oder $\Delta$. Durch Wiederholung der Reduction wird schliesslich jedes symbolische Product reducirt auf eine rationale ganze Function der Formen $f$, $\Delta$, $t$, $i$, $j$.

\Art{162}{162}{162. Die Fundamentalrelation zwischen den fünf Formen des Systemes}\textit{Die Fundamentalrelation zwischen den fünf Formen des Systemes.} Zwischen den fünf Formen des Systemes besteht eine Relation, die
\Folio{183}wir sofort nach allgemeinen Gesetzen berechnen können. Die Covariante $t$ sechsten Grades ist nämlich Functionaldeterminante von $f$ und $\Delta$, und demnach ist ihr Quadrat durch die geraden Formen des Systemes darstellbar. Man erhält nach Nr.~\XR{48}, (I):
\[
2t^2 = \begin{vmatrix}
\Delta, & \dfrac{i}{6} f, & f \\[14pt]
\dfrac{i}{6} f, & \dfrac{j}{6} f - \dfrac{i}{6}\Delta, & \Delta \\[9pt]
f, & \Delta, & 0
\end{vmatrix}
\]
oder:
\[
2t^2 = \frac{i}{2} f^2 \cdot \Delta - \Delta^3 - \frac{j}{3} f^3.
\]

\Art{163}{163}{163. Relationen zur Berechnung der Ueberschiebung von t über sich selbst und über f und Δ}\textit{Relationen zur Berechnung der Ueberschiebung von $t$ über sich selbst und über $f$ und $\Delta$.} Aus den letzten Untersuchungen geht hervor, dass die Ueberschiebungen von $t$ über sich selbst und über $f$ und $\Delta$ zu keinen neuen Covarianten Veranlassung geben können. Wenn wir im Folgenden sie dennoch berechnen, so geschieht dies einmal, weil sich uns hier ein lehrreiches Beispiel für die Behandlung derartiger Aufgaben darbietet, dann aber auch, weil gerade die Ueberschiebungen von $t$ über sich selbst interessante Aufschlüsse über den Charakter dieser Covariante gewähren. Am besten wählt man zur Bildung der durch diese Ueberschiebungen entstehenden Formen als Ausgangspunkt die Form:
\[
P = a_y^4 \Delta_x^4 - a_x^4 \Delta_y^4 = p_y^4 q_x^4,
\]
welche wir schon früher als Combinante charakterisirt haben. Entwickelt man dieselbe nach Potenzen von $(yx)$, so erhält man
\weq{1}{P = \sum \frac{\binom{4}{\varrho}\binom{4}{\varrho}}{\binom{8-\varrho+1}{\varrho}} \cdot (\overline{pq})^{\varrho}_{y^{4-\varrho}} (yx)^\varrho.}

Von den Elementarcovarianten dieser Form $P$ verschwinden aber alle bis auf die zweite:
\[
(\overline{pq})^1 = [(a\Delta)a_x^3 \Delta_x^3 - (\Delta a)a_x^3\Delta_x^3] = 2(a\Delta)a_x^3\Delta_x^3 = 2t_x^6.
\]

Der Coefficient dieses Gliedes der Reihe (1) ist $\tfrac{\binom{4}{1}\binom{4}{1}}{\binom{8}{1}} = 2$; also erhalten wir:
\weq{I}{a_y^4\Delta_x^4 - a_x^4\Delta_y^4 = 4t_x^3 t_y^3(yx);}
daraus ergeben sich durch Polarisation nach $y$ die zwei weitern Formeln:
\begin{gather*}
a_y^3 a_x \Delta_x^4 - a_x^4 \Delta_y^3\Delta_x = 3t_x^4 t_y^2(yx) \tag{II}\\
a_y^2 a_x^2\Delta_x^4 - a_x^4\Delta_y^2\Delta_x^2 = 2t_x^5 t_y(yx), \tag{III}
\end{gather*}
\Folio{184}wobei also:
\weq{IV}{(a\Delta)a_x^3\Delta_x^3 = t_x^6.}
Auf den rechten Seiten dieser vier Formeln befinden sich Polaren von $t$, von der nullten angefangen bis zur dritten. Je nachdem wir also für $y$ die Symbole $a$, $\Delta$, $t$ in dieselben eintragen, erhalten wir der Reihe nach die gewünschten Ueberschiebungen, ausgedrückt in Symbolen von $a$ und $\Delta$ allein.

\Art{164}{164}{164. Die ersten Ueberschiebungen}\textit{Die ersten Ueberschiebungen.} Hiezu benutzen wir Formel III, wir setzen darin zunächst $y_1 = b_2$, $y_2 = -b_1$ und multipliciren mit $b_x^2$; dann erhält man:
\weq{1}{(ab)_x^2 a_x^2 b_x^2 \cdot \Delta - f\cdot(b\Delta)^2 b_x^2\Delta_x^2 = 2(t,f) = \Delta^2 - \frac{i}{6}\cdot f^2,}
sodann ersetzen wir $y_1$ durch $\Delta'$, $y_2$ durch $\Delta_2'$ und bekommen:
\weq{2}{(a\Delta')^2 a_x^2 \Delta_x'^2 \cdot \Delta - f\cdot(\Delta\Delta')^2\Delta_x^2\Delta_x'^2 = 2(t,\Delta) = \frac{1}{3} f(i\Delta - jf).}

Hiezu tritt als erste Ueberschiebung von $t$ über sich selbst:
\weq{3}{(t,t) = 0.}

\Art{165}{165}{165. Die zweiten Ueberschiebungen}\textit{Die zweiten Ueberschiebungen.} Wir ersetzen in Formel (II) zuerst $y$ durch $b$, dann $y$ durch $\Delta'$; beide Male erhalten wir als Resultat null; daher
\begin{gather*}
(t,f)^2 = 0 \tag{4}\\
(t,\Delta)^2 = 0. \tag{5}
\end{gather*}

Substituiren wir aber für $y$ das Symbol $t'$, so entsteht:
\[
(at)^3 a_x t_x^3 \cdot \Delta - f\cdot(\Delta t)^3 \Delta_x t_x^3 = 3(t,t')^2 t_x^4 t_x'^4,
\]
oder
\[
(f,t)^3 \cdot \Delta - (\Delta,t)^3 f = (t,t')^2.
\]

Führen wir für die sofort zu berechnenden Ueberschiebungen $(f,t)^3$ und $(\Delta,t)^3$ ihre aus (7) und (8) hervorgehenden Ausdrücke ein, so kommt:
\[
\frac{1}{4}\{jf - i\Delta\}\Delta - \frac{1}{4}\left\{\frac{i^2}{6} f - j\Delta\right\}f = 3(t,t')^2,
\]
oder
\weq{6}{-\frac{1}{12}\left\{i\Delta^2 - 2j\Delta f + \frac{i^2}{6} f^2\right\} = (t,t')^2.}

\Art{166}{166}{166. Die dritten Ueberschiebungen}\textit{Die dritten Ueberschiebungen.} Sie gehen direct aus der Combinante $P$ selbst hervor [Gleichung (I)], indem man der Reihe nach $y$ durch $b$, $\Delta'$, $t'$ ersetzt. Man erhält:
\begin{gather*}
4(t,f)^3 = i\Delta - jf \tag{7}\\
4(t,\Delta)^3 = j\Delta - \frac{i^2}{6} f \tag{8}\\
4(t,t')^3 = 0. \tag{9}
\end{gather*}

\NextFolio{185}\Art{167}{167}{167. Die vierten und fünften Ueberschiebungen}\textit{Die vierten und fünften Ueberschiebungen.} Wir benutzen zu diesen Bildungen eine andere Ausgangsform.

Gemäss der Reihenentwicklung (IX), \S~7 ist:
\[
(a\Delta)\,\Delta_x^2\,a_y^3\,\Delta_y = \sum \frac{\binom{2}{k}\binom{3}{k}}{\binom{6-k+1}{k}}\,(f,\Delta)^k_{y^{3-k+1}}\,(xy)^k,
\]
oder
\[
(a\Delta)\,a_y^3\,\Delta_y\,\Delta_x^2 = t_{y^4} + \frac{i}{6}\cdot f_{y^3}(yx).
\]
Ersetzen wir hier $y$ durch $b$, so folgt:
\[
(a\Delta)(ab)^3(\Delta b)\Delta_x^2 = (t,f)^4 + \frac{i}{6}(f,f)^3.
\]

Nun ist aber $(f,f)^3=0$, und ebenso verschwindet die linke Seite, da sie durch Vertauschung von $a$ mit $b$ ihr Zeichen ändert, daher:
\weq{10}{(t,f)^4 = 0,}
und ebenso
\weq{11}{(t,\Delta)^4 = 0,}
wie aus (10) direct durch den Aronhold'schen Process (vergl. auch \S~16) hervorgeht. Beide Resultate sind auch a priori einleuchtend. Denn diese Ueberschiebungen würden quadratische Covarianten erzeugen, die aber unmöglich durch $f, \Delta, t$ sich rational ausdrücken lassen.

Die vierte Ueberschiebung von $t$ über sich selbst gewinnt man wiederum aus der Formel (II), Nr.~\XR{163}, wenn man darin zuerst $x$ mit $y$ vertauscht, also aus:
\[
a_y^4\,\Delta_x^3\,\Delta_y - a_x^3\,a_y\,\Delta_y^4 = 3\,t_y^4\,t_x^2\,(yx).
\]
Man substituirt $t$ für $y$ und erhält:
\[
(at)^4(\Delta t)\,\Delta_x^3\,t_x - a_x^3(at)(\Delta t)^4 t_x = 3\,(t,t')^4\,t_x^2\,t_x'^{\,2}.
\]

Die beiden Glieder links verschwinden einzeln wegen der Symbolfactoren $(at)^4$, resp. $(\Delta t)^4$, vermöge welcher dieselben durch Ueberschiebung mit $(f,t)^4=0$, resp. $(\Delta t)^4=0$ entstanden gedacht werden können.

Somit habeu wir die wichtige Relation
\weq{12}{(t,t)^4 = 0.}
Durch sie wird $t$ als eine ganz specielle Form ihres Grades charakterisirt. Wir werden in \S~19 solche Formen eingehender studiren. Hier möge nur so viel bemerkt sein, dass gerade wegen dieser Relation $(t,t)^4=0$
\Folio{186}nach den in \S~20 entwickelten Gesetzen das ganze Formensystem einer solchen Form $t$ sich auf die vier Formen reducirt
\[
t,\ (t,t)^2,\ ((t,t)^2,t),\ (t,t)^6.
\]
Insbesondere müssen daher alle Invarianten Potenzen von $(t,t)^6$ sein, welche, wie der nächste Absatz zeigt, den Werth $\frac{1}{4}\left(j^2-\frac{i^3}{6}\right)$ besitzt.

\Art{168}{168}{168. Die fünften und sechsten Ueberschiebungen}\textit{Die fünften und sechsten Ueberschiebungen.} Die fünften Ueberschiebungen sind durchwegs null, da ja $\Delta$ und $f$ nur vom vierten Grade sind und $(t,t)^5$ sein Zeichen ändert bei Vertauschung von $t$ mit $t'$.

Es bleibt sonach nur noch $(t,t)^6$ zu berechnen. Wir bilden von
\[
t_x^6 = (a\Delta)\,a_x^3\,\Delta_x^3
\]
die sechste Polare und ersetzen $y$ durch $t$:
\[
(t,t)^6 = (a\Delta)(at)^3(\Delta t)^3 = -(at)^3(a\Delta)(t\Delta)^3.
\]
Der Ausdruck rechts kann auch betrachtet werden als vierte Ueberschiebung von $\Delta$ über $(f,t)^3=(at)^3a_x t_x^3$; daher hat man:
\[
(t,t)^6 = -((f,t)^3,\Delta)^4 = -\frac{1}{4}\big((i\Delta-jf),\Delta\big)^4 = \frac{1}{4}\left(j^2-\frac{i^3}{6}\right).
\]

Wir werden alsbald sehen, dass die berechnete Grösse rechts nichts anderes ist als die Discriminante $R$ der Form $f=a_x^4$, abgesehen von einem Zahlenfactor.

\SecMark{Anwendung des Aronhold'schen Processes auf das Formensystem der Form vierten Grades}\GSec{16}{Anwendung des Aronhold'schen Processes auf das Formensystem der Form vierten Grades.}

\Art{169}{169}{169. Wirkung des Processes auf die Grundformen des Systemes}\textit{Wirkung des Processes auf die Grundformen des Systemes.} Wie die cubische Form eine Covariante $Q$ gleichen Grades besitzt, so haben wir auch im System der biquadratischen Form eine Covariante, die Hesse'sche Form $\Delta$, die gleichen Grades ist mit der Originalform $f$. Wir können daher in derselben Weise wie dort unter Einführung der Symbole $\Delta$, symbolische Producte, welche Covarianten von $f=a_x^4$ repräsentiren, dem Aronhold'schen Processe unterwerfen, und so wichtige Aufschlüsse über die Eigenschaften und den inneren Zusammenhang der Formen des Systems erhalten.

Ist $P$ irgend eine Covariante von $f=a_x^4$, so ist in unserm Falle der Aronhold'sche Process dargestellt durch:
\weq{I}{\delta P = \sum \frac{\partial P}{\partial \bar a_i}\,\bar\Delta_i,}
\Folio{187}wobei $\bar a_i$ und $\bar\Delta_i$ die unsymbolischen Coefficienten von $f$ resp. $\Delta$ bedeuten. Ersetzen wir nun in dieser Gleichung (I) die Covariante $P$ der Reihe nach durch $f, \Delta, i, t, j$, so erhalten wir:
\begin{gather*}
\delta f = \Delta; \tag{1}\\
\delta \Delta = \delta(f,f)^2 = 2(f,\delta f)^2 = 2(f,\Delta)^2 = \frac{i}{3}\cdot f. \tag{2}
\end{gather*}

Wir haben also hier wiederum die wechselseitige Beziehung, die wir schon mehrmals bei analogen Untersuchungen betont haben. Ebenso wie $\delta f$ auf $\Delta$ führt, so gelangt man umgekehrt durch $\delta\Delta$ wieder auf $f$ zurück.

Es ist weiter:
\begin{gather*}
\delta i = \delta(f,f)^4 = 2(f,\delta f)^4 = 2(f,\Delta)^4 = 2j; \tag{3}\\
\begin{aligned}
\delta t &= \delta(f,\Delta) = (\delta f,\Delta)+(f,\delta\Delta)\\
&= (\Delta,\Delta)+i\cdot(f,f) = 0.
\end{aligned} \tag{4}
\end{gather*}

Das letzte Resultat war a priori einzusehen, da $t$ als erste Ueberschiebung von $f$ und $\Delta$ eine Combinante dieser beiden Formen ist. (Vergl. \S~6.) Die allgemeinste Combinante des Systemes $f, \Delta$ ist die Form
\[
C = a_y^4\Delta_x^4 - a_x^4\Delta_y^4,
\]
wie wir bei Gelegenheit der Definition von Combinanten \S~6 erwähnt haben.

Da aber nach Gleichung Nr.~\XR{163} (I), $t$ die einzige Elementarcovariante von $C$ ist, so treten beide Combinanten $t$ wie $C$ gleichberechtigt im System auf. Endlich ist:
\weq{5}{\begin{aligned}
\delta j &= \delta(f,\Delta)^4 = (\delta f,\Delta)^4+(f,\delta\Delta)^4\\
&= (\Delta,\Delta)^4+\frac{i}{3}(f,f)^4 = \frac{i^2}{6}+\frac{i^2}{3}\\
&= \frac{i^2}{2}.
\end{aligned}}

Damit ist an den Grundformen des Systemes die Wirkung des $\delta$-Processes studirt. Man kann die eben gewonnenen Resultate wiederum verwenden, aus einfacheren Ueberschiebungen schwierigere zu berechnen. So erhalten wir z.\,B. den Werth von $(\Delta,\Delta)^4$, wenn wir
\[
(f,\Delta)^2 = \frac{i}{6}f
\]
dem $\delta$-Process unterwerfen. Es ergiebt sich:
\[
\FolioM{188}(\Delta,\Delta)^2 + \frac{i}{3}(f,f)^2 = \frac{j}{3}f + \frac{i}{6}\Delta,
\]
also
\[
(\Delta,\Delta)^2 = \frac{1}{3}jf - \frac{1}{6}i\Delta,
\]
was mit dem früher gewonnenen Resultat, Nr.~\XR{158}, (3), übereinstimmt.

\Art{170}{170}{170. Die Combinanten der Form φ=kf+λΔ}\textit{Die Combinanten der Form $\varphi=kf+\lambda\Delta$.} Wir haben seinerzeit eine Form $C$ als Combinante zweier binärer Formen $\chi$ und $\psi$ definirt, sobald sie der Differentialgleichung
\[
\delta C = \sum \frac{\partial C}{\partial \bar\chi_i}\cdot \psi_i = 0
\]
genügt. Ist nun $P$ irgend eine Combinante von $f=a_x^4$ und $\Delta=\Delta_x^4$, also, wenn wir uns in $P$ die Coefficienten von $\Delta$ durch ihre Werthe in den Coefficienten von $f$ ersetzt denken, eine Combinante von $f$, so besitzt die Form
\[
\varphi = kf + \lambda\Delta
\]
eine entsprechende Combinante $P_\varphi$, welche man erhält, wenn man in $P$ die Coefficienten $\bar a_i$ von $f$ durch die Coefficienten $k\bar a_i+\lambda\bar\Delta_i$ von $\varphi$ ersetzt. Insbesondere entspricht der einzigen Fundamentalcombinante $t=(f,\Delta)$ eine Form $t_\varphi$ von $\varphi$, aus der alle Combinanten dieser Form $\varphi$ entspringen. Die Berechnung derselben ist also zurückgeführt auf die Berechnung von $t_\varphi$. Nach den allgemeinen Entwicklungen in \S~6 hat man aber:
\weq{II}{t_\varphi = g^\varrho\cdot t.}
Hiebei ist $\varrho$ eine noch zu bestimmende ganze Zahl; ferner ist
\[
g = kB - \lambda A,
\]
worin $A$ und $B$ die Coefficienten in der Gleichung
\[
\Delta_{kf+\lambda\Delta} = Af+B\Delta,
\]
sind. Es handelt sich also zunächst darum, $\Delta_{kf+\lambda\Delta}=\Delta_\varphi$ zu berechnen.

\Art{171}{171}{171. Berechnung von Δφ}\textit{Berechnung von $\Delta_\varphi$.} Wir ermitteln diese Form direct durch Ueberschiebung. Man erhält:
\[
\begin{aligned}
\Delta_\varphi &= (kf+\lambda\Delta,\,kf+\lambda\Delta)^2\\
&= k^2\cdot(f,f)^2 + 2k\lambda\cdot(f,\Delta)^2 + \lambda^2\cdot(\Delta,\Delta)^2\\
&= k^2\cdot\Delta + \frac{i}{3}f\cdot k\lambda + \lambda^2\left(\frac{j}{3}f-\frac{i}{6}\Delta\right),
\end{aligned}
\]
also:
\[
\Delta_\varphi = \Delta\left\{k^2-\frac{i}{6}\lambda^2\right\} + f\left\{\frac{k\lambda i}{3}+\frac{j}{3}\lambda^2\right\}.
\]

Es ist sehr bemerkenswerth, dass die Coefficienten von $\Delta$ und $f$ auf der rechten Seite dieser Gleichung nichts anderes sind, als die
\Folio{189}ersten Differentialquotienten der Form
\weq{III}{g = k^3 - \frac{i}{2}\,k\lambda^2 - \frac{j}{3}\,\lambda^3}
nach $k$ beziehungsweise $\lambda$. Die Differentiation ergiebt nämlich unmittelbar
\[
\begin{aligned}
\frac{1}{3}\,\frac{\partial g}{\partial k} &= g_1 = k^2 - \frac{i}{6}\lambda^2\\
\frac{1}{3}\,\frac{\partial g}{\partial \lambda} &= g_2 = -\frac{k\lambda i}{3} - \frac{j}{3}\lambda^2.
\end{aligned}
\]

Die Form $g$ selbst aber ist eine \Example{17}cubische \Example{75}Resolvente der Gleichung
vierten Grades $f = a_x^4 = 0$, auf welche die Lagrange'sche Methode der
Auflösung dieser Gleichung direct führt\GNote{Sind $x_1\,x_2\,x_3\,x_4$ die Wurzeln von $f=0$, dann ist jene Gleichung, welche
die Grössen $y_1 = x_1x_2+x_3x_4$, $y_2 = x_1x_3+x_2x_4$, $y_3 = x_1x_4+x_2x_3$ zu Wurzeln
hat, cubische Resolvente von $f$. Aus ihr geht durch lineare Transformation die
Form $g$ hervor.}. Wir können also die Form
$\Delta_\varphi$ einfacher darstellen durch
\[
\Delta_\varphi = g_1\Delta - g_2 f = B\Delta + Af,
\]
und die Combinante $t_\varphi$ durch:
\[
t_\varphi = \left(k^3 - \frac{i}{2}\,k\lambda^2 - \frac{j}{3}\,\lambda^3\right)\cdot t.
\]

Denn die Constante $\varrho$ muss nothwendig den Werth $1$ besitzen,
da $t$ nur vom dritten Grade in den Coefficienten von $f$ und demnach
$t_\varphi$ auch nur vom dritten Grade in $k$ und $\lambda$ sein kann.

\Art{172}{172}{172. Berechnung der Formen iφ und jφ}\textit{Berechnung der Formen $i_\varphi$ und $j_\varphi$.} Die letzten Betrachtungen
haben uns veranlasst, die beiden Formen $\Delta$ und $t$ des Systemes von
$\varphi = kf + \lambda\Delta$ zu berechnen. Wir wollen zur Vervollständigung auch
noch die beiden übrigen Formen $i$ und $j$ dieser Form $\varphi$ ermitteln,
und schlagen zu dem Zwecke wiederum den Weg der directen Ueberschiebung ein. Gemäss der Definition von $i$ als vierte Ueberschiebung
der Grundform über sich selbst wird:
\[
\begin{aligned}
i_\varphi &= (kf+\lambda\Delta,\ kf+\lambda\Delta)^4 = k^2(f,f)^4 + 2k\lambda(f,\Delta)^4 + \lambda^2(\Delta,\Delta)^4\\
&= k^2 i + 2k\lambda j + \lambda^2\,\frac{i^2}{6}.
\end{aligned}
\]

Genau dieselbe Form erhält man als quadratische (also Hesse'sche)
Covariante $\tau$ der cubischen Form $g$. Da nämlich
\[
g = k^3 - \frac{i}{2}\,k\lambda^2 - \frac{j}{3}\,\lambda^3,
\]
\Folio{190}so wird die Determinante der zweiten Differentialquotienten:
\[
\begin{aligned}
\frac{1}{2}\,\tau_g &= \frac{1}{36}
\begin{vmatrix}
\dfrac{\partial^2 g}{\partial k^2} & \dfrac{\partial^2 g}{\partial k\,\partial \lambda} \\[9pt]
\dfrac{\partial^2 g}{\partial k\,\partial \lambda} & \dfrac{\partial^2 g}{\partial \lambda^2}
\end{vmatrix}
=
\begin{vmatrix}
k, & \dfrac{-i}{6}\lambda \\[9pt]
\dfrac{-i}{6}\lambda, & -\left(\dfrac{ik}{6}+\dfrac{j}{3}\lambda\right)
\end{vmatrix}\\
\tau_g &= -\frac{1}{3}\left\{ i k^2 + 2k\lambda j + \frac{i^2}{6}\lambda^2 \right\};
\end{aligned}
\]
daher
\[
i_\varphi = -3\tau_g.
\]

Wir erhalten endlich:
\[
\begin{aligned}
j_\varphi &= (kf+\lambda\Delta,\ g_1\Delta - g_2 f)^4 = k g_1 j - k g_2 i + \lambda g_1\,\frac{i^2}{6} - \lambda g_2 j\\
&= g_1\left(kj + \frac{\lambda i^2}{6}\right) - g_2(ki+\lambda j).
\end{aligned}
\]
Auch dieser Ausdruck rechts lässt sich als cubische Covariante $q$ der
Form $g$ herstellen; denn es ist
\[
\begin{aligned}
q_g &= (g,\ \tau_g) = \frac{1}{6}
\begin{vmatrix}
3g_1, & 3g_2 \\[9pt]
-\dfrac{2}{3}(ik+\lambda j), & -\dfrac{2}{3}\left(kj+\dfrac{i\lambda}{6}\right)
\end{vmatrix}\\
&= -\frac{1}{3}\left\{ g_1\left(kj+\frac{i\lambda}{6}\right) - g_2(ik+\lambda j) \right\}.
\end{aligned}
\]
Daher:
\[
j_\varphi = -3(g,\ \tau_g) = -3 q_g.
\]

Setzt man in die Relation, welche zwischen den In- und Covarianten
 der cubischen Form existirt [vgl. Nr.~\XR{148} (I)]
\[
q_g^2 = -\frac{1}{2}(\tau_g^3 + R_g g^2)
\]
die Werthe $q_g$, $\tau_g$, $R_g$, $g$ ein, ausgedrückt in den Formen $j$ und $i$,
so erhält man nach leichter Umformung auch noch
\[
i_\varphi^3 - 6 j_\varphi^2 = g^2(i^3 - 6j^2)
\]
eine Relation, welche nach Nr.~\XR{170} (II) diese Verbindung als \gesperrt{Combinante}
 charakterisirt. Das ganze Formensystem der Form $\varphi$ ist also
dargestellt durch:
\[
\begin{aligned}
\varphi &= kf+\lambda\Delta, \quad \Delta_\varphi = g_1\Delta - g_2 f, \quad t_\varphi = g\cdot t,\\
i_\varphi &= -3\tau_g, \quad j_\varphi = -3q_g,
\end{aligned}
\]
wobei $g = k^3 - \tfrac{ik\lambda^2}{2} - \tfrac{j}{3}\lambda^3$, und $g_1 = \tfrac{1}{3}\dfrac{\partial g}{\partial k}$, $g_2 = \tfrac{1}{3}\dfrac{\partial g}{\partial \lambda}$ ist.

\NextFolio{191}\SecMark{Die Gleichung vierten Grades}\GSec{17}{Die Gleichung vierten Grades.}

\Art{173}{173}{173. Die Discriminante von f=ax\^{}4}\textit{Die Discriminante von $f=a_x^4$.} Ehe wir uns mit der Auflösung
 der Gleichung vierten Grades und mit den Eigenschaften ihrer
Wurzeln eingehender beschäftigen, wollen wir zunächst jene Invariante
der Form vierten Grades berechnen, welche als Discriminante bezeichnet
wird. Sie muss sich nach dem Vorausgegangenen rational durch $i$
und $j$ darstellen lassen, da diese beiden Formen die einzigen selbstständigen
 Invarianten des Systemes sind.

Gesetzt nun, die Form $f=a_x^4$ besitze zwei gleiche Wurzeln und
sei dementsprechend dargestellt durch
\weq{1}{f = a_x^4 = \alpha_x^2\cdot p_x^2 ,}
wo $\alpha_x$ der lineare Doppelfactor, und $p_x^2$ irgend eine quadratische Form
ist, dann muss für diese Form die Discriminante identisch verschwinden. Es muss also in diesem Falle zwischen den beiden \Example{30}Fundamentalinvarianten
 $i$ und $j$ eine Relation bestehen, die sich von selbst
einstellen muss, sobald wir $i$ und $j$ für $f=\alpha_x^2\cdot p_x^2$ berechnen. Beide
Formen werden in diesem Falle durch einen gewissen Parameter $\varrho$
sich darstellen lassen, durch dessen Elimination sich die gewünschte
Relation ergiebt.

Nun hat die zweite Ueberschiebung von $f=\alpha_x^2\cdot p_x^2$ über $\alpha_x^2$ den
Werth:
\weq{2}{(a\alpha)^2 a_x^2 = \frac{1}{6}(p\alpha)^2\cdot\alpha_x^2 = \varrho\cdot\alpha_x^2}
und daher erhalten wir, indem wir diese Gleichung einmal über
$f=b_x^4$ schieben, als erste Ueberschiebung von $f$ über $\alpha$:
\weq{3}{(ab)(a\alpha)^2 a_x b_x^3 = -\varrho\cdot\alpha\cdot(f,\ \alpha).}
Die linke Seite enthält den Reducenten $(ab)$ und muss daher auf eine
Ueberschiebung von $\Delta$ über $\alpha$ führen. In der That erhält man durch
Anwendung des Identitätssatzes:
\[
(ab)(a\alpha)^2 a_x b_x^3 = (ab)(a\alpha)\,a_x b_x^2\{(b\alpha)a_x + (ab)\alpha_x\},
\]
oder, weil hier das erste Glied rechts durch Vertauschung von $a$ mit
$b$ nur sein Zeichen ändert und sonach verschwindet:
\weq{4}{(ab)(a\alpha)^2 a_x b_x^3 = (ab)^2(a\alpha)\,a_x b_x^2\alpha_x = \alpha\cdot(\Delta,\ \alpha).}
Subtrahirt man nun beide Gleichungen (3) und (4), so erhält man
nach Absonderung des Factors $\alpha_x$:
\weq{5}{(\Delta+\varrho\cdot f,\ \alpha) = 0.}
Da nun die Invarianten $i$ und $j$ durch viermalige Ueberschiebung von
$\Delta$ und $f$ über sich selbst und über einander entstehen, so brauchen
\Folio{192}wir nur, um die gewünschten Relationen für $i$ und $j$ zu erhalten,
die Gleichung (5) dreimal über $\Delta$ und über $f$, oder besser über die Combination
 $\Delta+\mu f$ zu schieben, wo $\mu$ jeden beliebigen Werth hat. Wir
erhalten dann zunächst:
\[
U = ((\Delta+\varrho f,\ \alpha),\ \Delta+\mu f)^3 = ((P,\ \alpha),\ Q)^3 = 0.
\]
Ersetzen wir hier einen Moment $\alpha$ durch $y$ und entwickeln das so
sich ergebende Polarenglied: $(PQ)^3 P_y Q_x$ in eine Reihe, so kommt,
wenn wir darin wiederum für $y$ das Symbol $\alpha$ einführen:
\[
U = 0 = ((\Delta+\varrho f,\ \Delta+\mu f)^3,\ \alpha) + \frac{1}{2}(\Delta+\varrho f,\ \Delta+\mu f)^4\cdot\alpha,
\]
oder, weil alle dritten Ueberschiebungen $(\Delta,\Delta)^3$, $(\Delta,f)^3$, $(f,f)^3$ verschwinden:
\[
(\Delta+\varrho f,\ \Delta+\mu f)^4 = 0,
\]
d.\,h.
\weq{6}{\frac{i^2}{6} + (\varrho+\mu)j + \varrho\mu\cdot i = 0.}
Da diese Identität für jeden Werth $\mu$ gilt, so müssen die Beziehungen
bestehen
\[
\begin{aligned}
\frac{i^2}{6} + \varrho\cdot j &= 0\\
i\varrho + j &= 0.
\end{aligned}
\]
Durch Elimination des Parameters $\varrho$ erhält man
\[
R_f = j^2 - \frac{i^3}{6} = 0
\]
und in dieser Relation muss die linke Seite als Discriminante der
Form $f$ angesehen werden, da diese Relation nur entstanden ist unter
der Bedingung des Vorhandenseins einer Doppelwurzel; sie ist in der
That auch vom Grade $2(n-1)=6$ in den Coefficienten von $f$.

\textit{Anmerkung.} Berechnet man die Discriminante $R_g$ der cubischen
Resolvente
\[
g = k^3 - \frac{i}{2}\,k\lambda^2 - \frac{j}{3}\,\lambda^3
\]
nach den Regeln der niederen Algebra (vgl. auch Bd. I Nr.~183), so
ergiebt sich
\[
R_g = \frac{1}{9}\left(j^2 - \frac{i^3}{6}\right).
\]
Ebenso haben wir gesehen, dass die Invariante
\[
(t,\ t)^6 = \frac{1}{4}\left(j^2 - \frac{i^3}{6}\right).
\]

\Art{174}{174}{174. Die Cayley'sche Auflösung der Gleichung vierten Grades}\textit{Die Cayley'sche Auflösung der Gleichung vierten Grades.} Die
invariantentheoretische Auflösung der Gleichung
\[
f = \bar a_0 x_1^4 + 4\bar a_1 x_1^3 x_2 + 6\bar a_2 x_1^2 x_2^2 + 4\bar a_3 x_1 x_2^3 + \bar a_4 x_2^4 = 0
\]
\Folio{193}knüpft Cayley an die in Nr.~\XR{162} aufgestellte Relation
\[
2t^2 = \frac{i}{2}\, f^2\, \Delta - \Delta^3 - \frac{j}{3}\, f^3,
\]
die wir auch in der Form schreiben können
\[
-2t^2 = \Delta^3 - \frac{i}{2}\, f^2\, \Delta - \frac{j}{3}\, (-f)^3.
\]

Vergleicht man nun die rechte Seite dieser Relation mit der cubischen Resolvente
\[
g = k^3 - \frac{i}{2}\, \lambda^2 k - \frac{j}{3}\, \lambda^3
\]
der Gleichung $f = 0$, so erkennt man, dass dieselbe daraus hervorgeht, wenn man $k$ durch $\Delta$ und $\lambda$ durch $-f$ ersetzt. Man hat also:
\[
-2t^2 = g(\Delta,\, -f)
\]
oder, wenn $k_1$, $k_2$, $k_3$ die drei Wurzeln von $g=0$ sind,
\weq{1}{-2t^2 = (\Delta+k_1f)(\Delta+k_2f)(\Delta+k_3f).}
Ist nun $f$ eine allgemeine Form ihres Grades, sind also ihre vier Wurzeln von einander verschieden, so ist die Discriminante $R$ von $f$ nicht null; folglich sind in diesem Falle keine zwei der drei Wurzeln $k_1$, $k_2$, $k_3$ einander gleich (da $R$ auch Discriminante der Resolvente $g$ ist); anderntheils können $f$ und $\Delta$ im Allgemeinen keinen Factor gemeinsam haben, wenn $R \gtrless 0$\GNote{Vgl. auch Nr.~\XR{177}, Anmerkung.}.

Die drei Factoren der Gleichung (I) sind also in Bezug auf ihre \gesperrt{linearen} Factoren von einander verschieden, und da die linke Seite ein völliges Quadrat ist, so muss jeder der drei Factoren rechts gleichfalls das Quadrat einer Form zweiten Grades sein.

Wir können daher setzen
\weq{2}{\left.\begin{aligned}
\Delta + k_1 f &= \varphi^2 \\
\Delta + k_2 f &= \psi^2 \\
\Delta + k_3 f &= \chi^2
\end{aligned}\right\},}
wo $\varphi$, $\psi$ und $\chi$ drei quadratische Formen sind.

Alsdann wird die Covariante
\[
t = \frac{1}{\sqrt{-2}} \cdot \varphi \cdot \psi \cdot \chi.
\]
Die drei quadratischen Formen $\varphi$, $\psi$, $\chi$ sind aber conjugirte Formen (vgl. Nr.~\XR{137}); denn die Functionaldeterminanten je zweier derselben sind immer der dritten proportional. So ist z.\,B.
\[
\FolioM{194}\begin{aligned}
(\Delta+k_2f,\ \Delta+k_3f) &= (\Delta,\Delta)+(k_2-k_3)(f,\Delta)+k_2k_3(f,f) \\
&= (k_2-k_3)\cdot t \\
&= \frac{(k_2-k_3)}{\sqrt{-2}} \cdot \varphi \cdot \psi \cdot \chi.
\end{aligned}
\]
Anderntheils ist
\[
(\psi^2,\ \chi^2) = (\psi,\chi)\cdot\psi\cdot\chi.
\]
Durch Comparation beider Gleichungen ergiebt sich
\weq{3}{\left.\begin{aligned}
(\psi,\chi) &= \frac{k_2-k_3}{\sqrt{-2}}\cdot\varphi \\
\text{uns analog}\quad (\chi,\varphi) &= \frac{k_3-k_1}{\sqrt{-2}}\cdot\psi \\
(\varphi,\psi) &= \frac{k_1-k_2}{\sqrt{-2}}\cdot\chi
\end{aligned}\right\}.}

Die Covariante $t$ ist also eine ganz specielle Form sechsten Grades, welche unter Adjunction der drei Wurzeln einer cubischen Gleichung in drei conjugirte quadratische Factoren gespalten werden kann.

\Art{175}{175}{175. Die Cayley'sche Auflösung der Gleichung vierten Grades}Gerade dieser Umstand gestattet aber die Wurzeln der Gleichung $f=0$ in einfacher Weise zu berechnen. Durch Subtraction je zweier der Gleichungen (2) erhalten wir nämlich
\weq{4}{\left.\begin{aligned}
(k_1-k_2)f &= \varphi^2-\psi^2 = (\varphi-\psi)(\varphi+\psi) \\
(k_2-k_3)f &= \psi^2-\chi^2 = (\psi-\chi)(\psi+\chi) \\
(k_3-k_1)f &= \chi^2-\varphi^2 = (\chi-\varphi)(\chi+\varphi)
\end{aligned}\right\}.}

Wir schliessen aus diesen Gleichungen (4), dass je eine Summe \gesperrt{und} Differenz je zweier solcher quadratischer Formen alle Wurzeln von $f$ enthalten, dass daher die Differenzen
\[
\begin{aligned}
&\varphi-\psi \quad \text{und} \quad \psi-\chi \\
\text{oder}\quad &\psi-\chi \quad \text{und} \quad \chi-\varphi \\
\text{oder}\quad &\chi-\varphi \quad \text{und} \quad \varphi-\psi
\end{aligned}
\]
oder die entsprechenden Summenpaare stets einen gemeinsamen linearen Factor von $f$ besitzen. Denn enthielten sie keinen solchen gemeinsamen Factor, so müsste sich einmal $f$ darstellen lassen z.\,B. durch
\[
(k_1-k_2)f = (\varphi-\psi)(\varphi+\psi),
\]
dann aber auch durch
\[
\varrho \cdot f = (\varphi-\psi)(\varphi-\chi).
\]
Also müsste bis auf eine Constante $\chi = -\psi$ sein, und analog $\varphi = -\chi$, d.\,h. alle drei quadratischen Formen müssten übereinstimmen und demnach $t$ Doppelwurzeln besitzen. Dann verschwindet aber die Discriminante von $t$, welche nur eine Potenz der Discriminante $R$ von $f$ sein kann,
\Folio{195}wie wir in Nr.~\XR{167} gesehen haben. Nach unserer Voraussetzung ist aber $R$ von null verschieden, und folglich haben in der That je zwei solche oben angeführte Summen- oder Differenzenpaare einen gemeinsamen Factor.

Nun hatten wir früher (Nr.~\XR{128}) den Satz erhalten: Besitzen zwei quadratische Formen einen gemeinsamen linearen Factor, so enthält ihre Functionaldeterminante denselben quadratisch. Also ist in der Relation
\[
\sqrt{-2}\cdot(\varphi-\psi,\ \varphi-\chi) = (k_3-k_1)\psi+(k_1-k_2)\chi+(k_2-k_3)\varphi
\]
die rechte Seite das vollständige Quadrat des gesuchten linearen Factors von $f$. Wir können diese rechte Seite auch in die Determinantenform bringen
\[
-D = \begin{vmatrix} 1 & k_1 & \varphi \\ 1 & k_2 & \psi \\ 1 & k_3 & \chi \end{vmatrix}.
\]
Um den Factor selbst zu erhalten, brauchen wir nur die erste Polare zu bilden; dann stellt
\[
-D_y = \begin{vmatrix} 1 & k_1 & \varphi_y \\ 1 & k_2 & \psi_y \\ 1 & k_3 & \chi_y \end{vmatrix}
\]
für $y_2=1$ und $y=0$ einen linearen Factor von $f$ dar. Nun hat bereits Euler gezeigt, dass, wenn $x_1=\sqrt{t}+\sqrt{u}+\sqrt{v}$ eine Lösung der Gleichung vierten Grades ist, die drei andern Lösungen daraus dadurch erhalten werden, dass man je zwei der drei Grössen $\sqrt{t}$, $\sqrt{u}$, $\sqrt{v}$ mit negativem Vorzeichen nimmt. Die vier linearen Factoren der Gleichung vierten Grades sind also:
\[
\begin{gathered}
\begin{vmatrix} 1, & k_1, & (+\sqrt{\Delta+k_1f})_y \\ 1, & k_2, & (+\sqrt{\Delta+k_2f})_y \\ 1, & k_3, & (+\sqrt{\Delta+k_3f})_y \end{vmatrix},
\quad
\begin{vmatrix} 1, & k_1, & (+\sqrt{\Delta+k_1f})_y \\ 1, & k_2, & (-\sqrt{\Delta+k_2f})_y \\ 1, & k_3, & (-\sqrt{\Delta+k_3f})_y \end{vmatrix},\\
\begin{vmatrix} 1, & k_1, & (-\sqrt{\Delta+k_1f})_y \\ 1, & k_2, & (+\sqrt{\Delta+k_2f})_y \\ 1, & k_3, & (-\sqrt{\Delta+k_3f})_y \end{vmatrix},
\quad
\begin{vmatrix} 1, & k_1, & (-\sqrt{\Delta+k_1f})_y \\ 1, & k_2, & (-\sqrt{\Delta+k_2f})_y \\ 1, & k_3, & (+\sqrt{\Delta+k_3f})_y \end{vmatrix}.
\end{gathered}
\]

\textit{Anmerkung.} Eine zweite und dritte Methode der Auflösung einer Gleichung vierten Grades wird in den nächsten Paragraphen gegeben werden.

\Art{176}{176}{176. Bedingung, dass f=0 drei gleiche Wurzeln enthält}\textit{Bedingung, dass $f=0$ drei gleiche Wurzeln enthält.} An die Auflösung der Gleichung vierten Grades knüpfen sich naturgemäss die
\Folio{196}Fragen: Unter welchen Bedingungen wird es eintreten, dass zwei, drei, vier der eben ermittelten Wurzelgrössen übereinstimmen? Was den ersten und letzten Fall betrifft, so sind die Bedingungen hiefür bereits ermittelt.

Die Gleichung $f=0$ hat \gesperrt{zwei} gleiche Wurzeln, sobald die Discriminante
\[
j^2 - \frac{i^3}{6} = 0.
\]

Die Gleichung $f=0$ hat \gesperrt{vier} gleiche Wurzeln, wenn die Hesse'sche Form identisch verschwindet, also wenn
\[
\Delta = (ab)^2 a_x^2 b_x^2 = 0 \quad \text{(vgl. Nr.~\XR{55})}.
\]
Es bleibt also noch zu untersuchen, unter welcher Bedingung $f=0$ drei gleiche Wurzeln besitzt.

Zu dem Zwecke wählen wir $f=a_x^4$ in einer Normalform, in welcher von vorn herein drei Wurzeln als gleich angenommen sind, nämlich
\[
f = 4x_1^3 x_2.
\]
Die Coefficienten $a_0\, a_1\, a_2\, a_3\, a_4$ sind also der Reihe nach: $0, 1, 0, 0, 0$. Trägt man die Werthe dieser Coefficienten in die Invarianten $i$ und $j$ ein, so findet sich:
\[
i = 0,\quad j = 0.
\]

Wir fragen uns nun, ob die beiden Bedingungen $i=0$, $j=0$ auch hinreichend sind, damit $f=0$ drei gleiche Wurzeln besitze. Da in Folge des Verschwindens dieser Invarianten auch die Discriminante $R=0$ wird, so hat $f$ sicher zwei gleiche Wurzeln und kann also in diesem Falle in der Form dargestellt werden
\[
f = a_0x_1^4 + 4a_1x_1^3x_2 + 6a_2x_1^2x_2^2.
\]
Bildet man aber für diese Form die Invariante $i$, so reducirt sie sich auf $a_2^2=0$, d.\,h. auch $a_2$ muss nach Voraussetzung verschwinden; dann ist aber $f$ von der Form
\[
f = a_0x_1^4 + 4a_1x_1^3x_2,
\]
d.\,h. $f=0$ besitzt drei gleiche Wurzeln, und $j=0$, $i=0$ sind also die nothwendigen und hinreichenden Bedingungen dafür.

\Art{177}{177}{177. Bedingung, dass f=ax\^{}4 ein vollständiges Quadrat ist}\textit{Bedingung, dass $f=a_x^4$ ein \Example{88}vollständiges Quadrat ist.} Es kann nun endlich noch der Fall eintreten, dass $f$ zwei Paare gleicher Wurzeln enthält, oder mit anderen Worten in das Quadrat einer Form zweiten Grades zerfällt. Um auch hiefür die Kriterien zu gewinnen, nehmen wir $f$ in einer entsprechenden Normalform
\[
f = cx_1^2 x_2^2
\]
\Folio{197}und bilden die Hesse'sche Covariante derselben. Sie wird (vgl. Nr.~\XR{54})
\[
\Delta=\frac{1}{18}\begin{vmatrix}cx_2{}^2 & 2cx_1x_2\\ 2cx_1x_2 & cx_1{}^2\end{vmatrix}=-\frac{1}{6}c^2x_1{}^2x_2{}^2=\varrho\cdot f.
\]
In diesem Falle ist sonach $\Delta$ proportional der Form $f$. Man kann auch sagen: Wenn $f$ ein vollständiges Quadrat ist, dann bestehen zwischen den Coefficienten von $f$ und $\Delta$ die Relationen:
\[
\bar a_0=\varrho\,\bar \Delta_0,\quad \bar a_1=\varrho\,\bar \Delta_1,\quad \bar a_2=\varrho\,\bar \Delta_2,\quad \bar a_3=\varrho\,\bar \Delta_3,\quad \bar a_4=\varrho\,\bar \Delta_4.
\]
Wir fragen uns nun: Ist umgekehrt, wenn $f=\varrho\cdot\Delta$, diese Bedingung hinreichend, damit $f$ zwei Paare gleicher Wurzeln enthält? Um die Frage zu entscheiden, bilden wir
\[
(yx)^2\cdot\Delta_x^4=(yx)^2(ab)^2a_x^2b_x^2=(a_xb_y-b_xa_y)^2a_x^2b_x^2=2\begin{vmatrix}f, & f_y\\ f_y, & f_{y^2}\end{vmatrix}.
\]
Ist nun $x=\alpha$ irgend eine Wurzel von $f$, so verschwindet in der Gleichung:
\weq{I}{(yx)^2\Delta_x^4=2\begin{vmatrix}f, & f_y\\ f_y, & f_{y^2}\end{vmatrix},}
wenn wir dieselbe für $x$ eintragen, zunächst $f$ selbst, dann aber auch $\Delta$ wegen der Proportionalität mit $f$. Sie reducirt sich also auf:
\[
0=f_y^2\quad\text{oder}\quad f_y=0,
\]
d.\,h. auch die erste Polare von $f$ verschwindet, wenn $x=\alpha$, für jeden Werth von $y$. Dies ist aber nur möglich, wenn in derselben
\[
f_y=y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}
\]
die Differentialquotienten für $x=\alpha$ einzeln verschwinden. Dann aber ist diese Wurzel $x=\alpha$ eine Doppelwurzel. Wenn aber jede Wurzel $\alpha$ von $f$ Doppelwurzel ist, so ist $f$ ein vollständiges Quadrat.

\textit{Anmerkung.} Aus der eben benutzten Relation (I) geht direct hervor, dass $\Delta$ und $f$ keine Wurzeln gemein haben können, wenn $R\gtrless 0$. Denn ersetzen wir darin $x$ der Reihe nach durch die vier Wurzeln $\alpha_1\,\alpha_2\,\alpha_3\,\alpha_4$ von $f$ und multipliciren die vier Identitäten, so kommt:
\[
\Delta(\alpha_1)\cdot\Delta(\alpha_2)\cdot\Delta(\alpha_3)\cdot\Delta(\alpha_4)=16\cdot\frac{f_y^2(\alpha_1)\cdot f_y^2(\alpha_2)\cdot f_y^2(\alpha_3)\cdot f_y^2(\alpha_4)}{(y\alpha_1)^2\cdot(y\alpha_2)^2\cdot(y\alpha_3)^2\cdot(y\alpha_4)^2}
\]
oder für $y_2=0$, $y_1=1$ erhalten wir (vgl. auch Bd. I Nr.~168, 173)
\[
(-1)^{4\cdot4}R_{\Delta,f}=16\cdot\varrho\left\{\left(\frac{\partial f}{\partial x}\right)_{x=\alpha_1}\cdot\left(\frac{\partial f}{\partial x}\right)_{x=\alpha_2}\cdot\left(\frac{\partial f}{\partial x}\right)_{x=\alpha_3}\cdot\left(\frac{\partial f}{\partial x}\right)_{x=\alpha_4}\right\}^2
\]
oder
\[
R_{\Delta,f}=16\cdot\varrho R_{f_1,f}^2=\mu\cdot R^2,\quad\text{d.\,h.}
\]
\begin{quote}
\glqq die Resultante von $\Delta$ und $f$ ist bis auf einen Zahlenfactor gleich dem Quadrat der Discriminante $R$ von $f$.\grqq{}
\end{quote}

\NextFolio{198}\SecMark{Normalform von f=ax\^{}4; Transformation in die Normalform}\GSec{18}{\Example{57}Normalform von $f=a_x^4$; Transformation in die Normalform.}

\Art{178}{178}{178. Das Formensystem der Normalform}\textit{Das Formensystem der Normalform.} Bei den Formen vierter Ordnung ist vorzugsweise \gesperrt{ein} Ausdruck derselben als canonische Form oder Normalform bezeichnet worden, nämlich jener, in welchem alle ungeraden Potenzen von $x$ fehlen, also
\[
f=x_1{}^4+6mx_1{}^2x_2{}^2+x_2{}^4.
\]
Wir studiren zunächst die algebraischen Ausdrücke des Systemes dieser Form, um alsdann umgekehrt aus dessen Eigenschaften die Mittel zu gewinnen, eine beliebige Form vierten Grades auf ihre Normalform zu transformiren.

Da die Coefficienten von $f$ der Reihe nach die Werthe haben
\[
1,\ 0,\ m,\ 0,\ 1,
\]
so wird die Hesse'sche Covariante derselben repräsentirt durch
\[
\Delta=2\begin{vmatrix}x_1{}^2+mx_2{}^2, & 2mx_1x_2\\ 2mx_1x_2 & mx_1{}^2+x_2{}^2\end{vmatrix}=2m(x_1{}^4+x_2{}^4)+2(1-3m^2)x_1{}^2x_2{}^2.
\]
Die rechte Seite dieser Gleichung enthält gleichfalls nur gerade Potenzen, also tritt auch $\Delta$ in der Normalform auf. Die Invarianten
\[
i=2(\bar a_0\,\bar a_4-4\bar a_1\,\bar a_3+3\bar a_2{}^2),\quad j=6\begin{vmatrix}\bar a_0 & \bar a_1 & \bar a_2\\ \bar a_1 & \bar a_2 & \bar a_3\\ \bar a_2 & \bar a_3 & \bar a_4\end{vmatrix}
\]
erhalten für die canonische Form von $f$ die Werthe:
\[
i=2(1+3m^2),\quad j=6m(1-m)^2.
\]
Endlich die Functionaldeterminante $t=(f,\ \Delta)$ ergiebt sich in der Form
\[
\begin{aligned}
t&=\frac{1}{16}\begin{vmatrix}\dfrac{\partial f}{\partial x_1}, & \dfrac{\partial f}{\partial x_2}\\[9pt] \dfrac{\partial\Delta}{\partial x_1}, & \dfrac{\partial\Delta}{\partial x_2}\end{vmatrix}\\
&=2\begin{vmatrix}x_1{}^3+3mx_1x_2{}^2, & x_2{}^3+3mx_1{}^2x_2\\ mx_1{}^3+\frac{1}{2}(1-3m^2)x_1x_2{}^2, & mx_2{}^3+\frac{1}{2}(1-3m^2)x_1{}^2x_2\end{vmatrix}\\
&=(1-9m^2)x_1x_2(x_1{}^4-x_2{}^4)=(1-9m^2)\cdot(x_1{}^2-x_2{}^2)(x_1{}^2+x_2{}^2)x_1x_2\\
&=(1-9m^2)\varphi\cdot\chi\cdot\psi.
\end{aligned}
\]
Die Covariante $t$ zerfällt also unter Zugrundelegung der obigen Normalform von $f$ nicht nur a priori in ihre drei conjugirten quadratischen Formen, sondern diese quadratischen Formen stellen sich hiebei selbst in der einfachsten Normalform ein; insbesondere reducirt sich $\varphi$ auf das Product der Linearfactoren $x_1\cdot x_2$. Dieser Umstand legt die Frage nahe, ob nicht umgekehrt durch die Transformation
\[
\FolioM{199}\begin{aligned}
y_1&=r_x\\
y_2&=s_x,
\end{aligned}
\]
wobei $r_x$ und $s_x$ die Linearfactoren der Form $\varphi$ einer in allgemeiner Darstellung gegebenen Form $f$ sind, diese Form $f$ auf die oben erwähnte Normalform gebracht werden kann.

\Art{179}{179}{179. Transformation der Form f in die Normalform}\textit{Transformation der Form $f$ in die Normalform.} In der That erreichen wir durch diese Transformation das gewünschte Ziel. Zunächst geht aus der Annahme $\varphi=r_x\cdot s_x$ auch die Gestalt der beiden andern conjugirten Formen hervor, nämlich (vgl. Nr.~\XR{137})
\weq{1}{\psi=r_x^2-s_x^2,\ \chi=r_x^2+s_x^2}
und wir wissen aus der Auflösung der Gleichung vierten Grades, dass, wenn wir setzen:
\weq{2}{\varphi^2=\Delta+k_1f,}
die Quadrate von $\psi$ und $\chi$ dargestellt sind durch
\begin{gather*}
\psi^2=\Delta+k_2f \tag{3}\\
\chi^2=\Delta+k_3f, \tag{4}
\end{gather*}
wo $k_1$, $k_2$, $k_3$ die Wurzeln der cubischen Resolvente $g=0$ sind. Nun können wir mit Hilfe der Identität
\[
a_x(rs)=(as)r_x-(ar)s_x
\]
den Ausdruck $f\cdot(rs)^4=a_x^4(rs)^4=[a_x(rs)]^4$ direct nach dem binomischen Lehrsatze entwickeln und erhalten
\[
\begin{aligned}
f\cdot(rs)^4&=(as)^4r_x^4-4(as)^3(ar)r_x^3s_x+6(as)^2(ar)^2r_x^2s_x^2-4(as)(ar)^3r_xs_x^3\\
&\quad+(ar)^4s_x^4.
\end{aligned}
\]

Wir haben also nur zu zeigen, dass in Folge der Beziehungen (1) (2) (3) und (4) das zweite und vierte Glied dieses Ausdruckes rechts verschwindet; dann ist in der That $f$ auf die gewünschte Normalform gebracht.

Zu dem Zwecke untersuchen wir die Ueberschiebungen $(\varphi,\ r_x^2)^2$ und $(\psi,\ r_xs_x)^2$. Beide sind null; denn nach Nr.~\XR{38} erhalten wir:
\[
(\varphi,\ r_x^2)^2=(r_x\cdot s_x,\ r_x\cdot r_x)^2=(rr)(sr)=0
\]
und
\[
(\psi,\ \varphi)^2=(r_x^2-s_x^2,\ r_x\cdot s_x)^2=(rr)(rs)-(sr)(ss)=0.
\]
Daraus folgt aber unmittelbar, dass auch:
\weq{5}{(\varphi^2,\ r_x^3\cdot s_x)^4=((\varphi^2,\ r_x^2)^2,\ r_xs_x)^2=0}
und
\weq{6}{(\psi^2,\ r_x^3\cdot s_x)^4=((\psi^2,\ \varphi)^2,\ r_x^2)^2=0}
ist, oder, indem wir beide Relationen combiniren, dass auch
\weq{7}{(\varphi^2-\psi^2,\ r_x^3s_x)^4=0.}

\Folio{200}Nun ist aber wegen der Gleichungen (2) und (3)
\[
\varphi^2-\psi^2=(k_1-k_2)f;
\]
also ist auch gemäss der Relation (7):
\weq{8}{(k_1-k_2)(f,\ r^3s)^4=(k_1-k_2)(ar)^3(as)=0}
und ebenso folgt, wenn wir in (8) $r$ mit $s$ vertauschen,
\[
(f,\ s^3r)^4=(ar)(as)^3=0.
\]

Die Coefficienten des zweiten und vierten Gliedes in der binomischen Entwicklung von $f\cdot(rs)^4$ verschwinden also, und daher hat man in der That:
\weq{A}{f\cdot(rs)^4=(ar)^4s_x^4+6(ar)^2(as)^2r_x^2s_x^2+(as)^4r_x^4.}

\textit{Anmerkung über die Verwerthung der Normalform bei Auflöung der Gleichung vierten Grades.} Die eben zum Abschluss gebrachten Untersuchungen geben eine weitere Methode, die Gleichung vierten Grades aufzulösen. Man berechnet zunächst die cubische Resolvente derselben
\[
g=k^3-\frac{i}{2}k-\frac{j}{3}
\]
und bestimmt die drei Wurzeln $k_1\,k_2\,k_3$ dieser Gleichung. Irgend eine derselben liefert wegen der Relation
\[
\Delta+k_1f=\varphi^2
\]
die quadratische Form $\varphi=\sqrt{\Delta+k_1f}$; man setzt dieselbe gleich null und bestimmt ihre linearen Factoren $r_x$ und $s_x$, mittelst welcher $f$ in die Normalform (A) transformirt wird. Dieselbe enthält nur mehr gerade Potenzen und kann also durch Quadratwurzeln gelöst werden.

\Art{180}{180}{180. Berechnung des Parameters m der Normalform aus der allgemeinen Form f=ax\^{}4}\textit{Berechnung des Parameters $m$ der Normalform aus der allgemeinen Form $f=a_x^4$.} Die Herstellung der Normalform von $f$ kann auch noch in anderer Weise erreicht werden, indem wir direct den Parameter $m$ berechnen. Man erhält denselben aus einer Gleichung dritten Grades, die man als eine zweite cubische Resolvente von $f=a_x^4$ auffassen kann. Sind nämlich $i'$ und $j'$ die aus $f=a_x^4$ direct gebildeten Invarianten der biquadratischen Form, so bestehen zwischen ihnen und den Invarianten
\weq{1}{i=2(1+3m^2),\quad j=6m(1-m^2)}
der transformirten Form
\[
f=x^4+6mx^2y^2+y^4
\]
die Relationen:
\weq{2}{\Delta^4i'=i\quad\text{und}\quad\Delta^6j'=j,}
wenn $\Delta$ der Modul der Transformation ist, durch welche die Form $f=a_x^4$ übergeht in $f=x^4+6mx^2y^2+y^4$.

\Folio{201}Bilden wir nun den Quotienten
\weq{3}{\frac{i^3}{j^2}=\frac{\Delta^{12}i'^3}{\Delta^{12}j'^2}=\frac{i'^3}{j'^2},}
der somit vom \Example{53}Modul unabhängig ist, so gewinnen wir damit unter Benutzung der Relationen (1) eine Gleichung für den Parameter $m$, nämlich:
\weq{4}{\frac{i'^3}{j'^2}=\frac{2}{9}\cdot\frac{(1+3m^2)^3}{m^2(1-m^2)^2}.}
Der Ausdruck links ist eine bekannte Constante, und $m$ lässt sich somit durch Auflösung einer cubischen Gleichung ermitteln.

Man nennt den Ausdruck $\tfrac{i^3}{j^2}$, da er, wie aus (3) erhellt, bei beliebiger linearer Transformation auch nicht einmal um eine Potenz des Moduls sich ändert, \gesperrt{absolute Invariante}.

\Art{181}{181}{181. Berechnung des Moduls der Transformation aus dem Parameter m der Normalform}\textit{Berechnung des Moduls der Transformation aus dem Parameter $m$ der Normalform.}

Sobald der Parameter $m$ bestimmt ist, so können wir den Modul $\Delta=(rs)$ der Transformation
\[
\left.\begin{aligned}
x_1 &= r_1 x + r_2 y\\
x_2 &= s_1 x + s_2 y
\end{aligned}\right\},
\]
durch welche $f=a_x^4$ übergeht in
\[
f = x^4 + 6mx^2y^2 + y^4,
\]
berechnen. Denn es ist wegen (2) und (1)
\[
\Delta^2\cdot\frac{j'}{i'} = \frac{3m(1-m^2)}{1+3m^2}
\]
oder
\weq{5}{\Delta^2 = \frac{3m(1-m^2)}{1+3m^2}\cdot\frac{i'}{j'}.}

Setzt man nun in Gleichung (4)
\[
m^2 = \frac{3i'\varrho+2j'}{3i'\varrho-6j'},
\]
so geht sie über in die cubische Resolvente $g$, nämlich:
\[
g(\varrho) = \varrho^3 - \frac{i'}{2}\varrho - \frac{j'}{3} = 0.
\]
Die Gleichung (5) aber geht durch dieselbe Substitution über in:
\[
\Delta^2 = -\frac{\varrho}{2m}.
\]
Man erhält also für das Quadrat des Moduls $\Delta$ drei Werthe. Dass sich nur das Quadrat desselben bestimmt, kann dadurch erklärt werden, dass die Normalform ungeändert bleibt, wenn man $m$ durch $-m$ und gleichzeitig $y$ durch $y\sqrt{-1}$ ersetzt. (Vergl. auch Clebsch, binäre Formen, Seite 168.)

\NextFolio{202}\Art{182}{182}{182. Rationale Transformation der biquadratischen Form}\textit{Rationale Transformation der biquadratischen Form.} Sowohl die Transformation mit Hilfe der linearen Factoren $r_x$, $s_x$ von $\varphi_x^2$, als auch jene, die sich auf die directe Berechnung des Parameters $m$ stützte, konnte nur auf irrationalem Wege, nämlich durch Lösung einer cubischen Resolvente hergestellt werden. \gesperrt{Hermite} hat im Crelle'schen Journal Bd. 52 eine rationale Methode angegeben, die wir im Folgenden klarlegen wollen. Bezeichnen wir den Quotienten $\tfrac{\Delta}{f}$ mit $y$, so ist nach den Regeln der Differentialrechnung
\[
dy = (f\cdot d\Delta - \Delta\cdot df):f^2,
\]
oder
\[
f^2\,dy = \begin{vmatrix} f, & df\\ \Delta, & d\Delta \end{vmatrix} = 4\begin{vmatrix} x_1f_1+x_2f_2, & f_1dx_1+f_2dx_2\\ x_1\Delta_1+x_2\Delta_2, & \Delta_1dx_1+\Delta_2dx_2 \end{vmatrix},
\]
die Determinante rechts ist aber das Product
\[
4\begin{vmatrix} x_1, & x_2\\ dx_1, & dx_2 \end{vmatrix}\cdot\begin{vmatrix} f_1, & f_2\\ \Delta_1, & \Delta_2 \end{vmatrix},
\]
dessen zweiter Factor die Functionaldeterminante $(f,\Delta)=t$ ist. Wir haben also die Beziehung:
\[
\frac{1}{4}f^2\,dy = t\cdot(x_1dx_2-x_2dx_1).
\]
Quadriren wir auf beiden Seiten und multipliciren mit $(-2)$, so folgt wegen der Identität
\[
\begin{aligned}
-2t^2 &= \Delta^3 - \frac{i}{2}\Delta f^2 + \frac{i}{3}f^3\\
-\frac{1}{8}f^4(dy)^2 &= \left(\Delta^3-\frac{i\Delta}{2}f^2+\frac{j}{3}f^3\right)(x_1dx_2-x_2dx_1)^2.
\end{aligned}
\]
Dividiren wir mit $f^3$ die ganze Gleichung und ziehen die Wurzel, so erhalten wir wegen $\tfrac{\Delta}{f}=y$
\[
\frac{dy\sqrt{-\dfrac{1}{8}}}{\sqrt{y^3-\dfrac{i}{2}y+\dfrac{j}{3}}} = \frac{x_1dx_2-x_2dx_1}{\sqrt{\bar a_0 x_1^4+4\bar a_1 x_1^3x_2+\cdots \bar a_4 x_2^4}}.
\]
Setzt man hier noch $y=\tfrac{j}{i}z$, so kommt:
\[
\frac{1}{i}\sqrt{\frac{-j}{8}}\cdot\frac{dz}{\sqrt{\dfrac{1}{3}-\dfrac{z}{2}+\dfrac{j^2}{i^3}z^3}} = \frac{x_1dx_2-x_2dx_1}{\sqrt{\bar a_0 x_1^4+4\bar a_1 x_1^3x_2\cdots \bar a_4 x_2^4}}.
\]
Damit ist der Ausdruck unter dem Wurzelzeichen rechts auf rationalem Wege in einen Ausdruck dritten Grades transformirt, der nur mehr \gesperrt{einen} Parameter, nämlich die \Example{1}absolute Invariante enthält.

\NextFolio{203}\Art{183}{183}{183. Das Doppelverhältniss der vier Wurzeln von ax\^{}4=0}\textit{Das \Example{19}Doppelverhältniss der vier Wurzeln von $a_x^4=0$.} Wir haben im Vorhergehenden eine Invariante $\tfrac{i^3}{j^2}$ kennen gelernt, die sich bei linearer Transformation auch nicht einmal um einen Zahlenfactor ändert. Dieselbe Eigenschaft besitzt bekanntlich auch das Doppelverhältniss von vier Punkten, die man sich durch $a_x^4=0$ repräsentirt denken kann. Um nun den Zusammenhang der absoluten Invariante mit dem Doppelverhältniss zu studiren, wählen wir die Form vierter Ordnung in der Legendre'schen Normalform:
\[
\begin{aligned}
f &= (1-x^2)(1-k^2x^2) = 1-(1+k^2)x^2+k^2x^4\\
  &= x_1^4-(1+k^2)x_1^2x_2^2+k^2x_2^4,
\end{aligned}
\]
deren Coefficienten der Reihe nach dargestellt sind durch
\[
1,\ 0,\ \frac{-(1+k^2)}{6},\ 0,\ k^2.
\]
Dann ist:
\[
i = \frac{1}{6}(12k^2+(1+k^2)^2), \quad j = \frac{1}{36}(k^2+1)((k^2+1)^2-36k^2).
\]
Demnach wird:
\[
\frac{i^3}{j^2} = 6\cdot\frac{(12k^2+(1+k^2)^2)^3}{((1+k^2)^2-36k^2)^2(k^2+1)^2}.
\]
Dividirt man Zähler und Nenner mit $k^6$, so kommt:
\[
\frac{i^3}{j^2} = 6\cdot\frac{\left(12+\left(k+\dfrac{1}{k}\right)^2\right)^3}{\left(k+\dfrac{1}{k}\right)^2\left(\left(k+\dfrac{1}{k}\right)^2-36\right)^2}.
\]
Substituirt man hier $12\lambda$ für $\left(k+\tfrac{1}{k}\right)^2$, so erhält man:
\weq{1}{\frac{i^3}{j^2} = 6\cdot\frac{(1+\lambda)^3}{\lambda(\lambda-3)^2}}
Nun sind anderntheils die vier linearen Factoren der Form:
\[
(x_1^2-x_2^2)(x_1^2-k^2x_2^2)=0
\]
dargestellt durch:
\[
x_1-x_2=0,\quad x_1+x_2=0,\quad x_1-kx_2=0,\quad x_1+kx_2=0,
\]
also ihr Doppelverhältniss durch:
\[
\varrho = \frac{1+k}{1-k}:\frac{-1+k}{-1-k} = \frac{1+k}{1-k}\cdot\frac{1+k}{1-k} = \frac{(1+k)^2}{(1-k)^2} = \frac{\left(k+\dfrac{1}{k}\right)^2}{\left(k-\dfrac{1}{k}\right)^2}.
\]
Daher:
\[
\varrho = \frac{3\lambda}{3\lambda-1}, \quad \text{oder} \quad \lambda = \frac{\varrho}{3(\varrho-1)}.
\]
Das Doppelverhältniss steht also in einem directen Zusammenhange
\Folio{204}mit der absoluten Invariante, und zwar erhält man durch Substitution von
\[
\lambda = \frac{\varrho}{3(\varrho-1)}
\]
in (1) die Beziehung:
\weq{2}{\frac{i^3}{j^2} = 6\cdot\frac{3\left(1+\dfrac{\varrho}{3(\varrho-1)}\right)^3(\varrho-1)}{\varrho\left(\dfrac{\varrho}{3(\varrho-1)}-3\right)} = 18\cdot\frac{(4\varrho-3)^3}{\varrho(9-8\varrho)^2}.}
Es ergeben sich sonach aus (2) drei Werthe für $\varrho$ resp. $\lambda$, und somit sechs Werthe für $k$ wegen der Beziehung $\left(k+\tfrac{1}{k}\right)^2=12\lambda$.

\SecMark{Ueber die Formen, für welche (f,f)\^{}4=0}\GSec{19}{Ueber die Formen, für welche $(f,f)^4=0$.}

\Art{184}{184}{184. Einleitende Bemerkungen}\textit{Einleitende Bemerkungen.} Wir haben gesehen, dass in dem Formensystem einer Form vierten Grades eine Covariante $t$ auftritt, sechsten Grades in den Variabeln und dritten Grades in den Coefficienten, welche zwei bemerkenswerthe Eigenschaften besitzt: einmal, dass sie in drei conjugirte quadratische Factoren zerfällt, also durch Wurzelziehen auflösbar ist, sodann, dass ihre vierte Ueberschiebung über sich selbst identisch verschwindet. Es liegt die Frage nach dem Zusammenhange dieser beiden Eigenschaften nahe, und \gesperrt{Clebsch} hatte sich die Aufgabe gestellt, zu untersuchen, ob jede Form sechsten Grades, deren vierte Ueberschiebung über sich selbst verschwindet, in drei conjugirte quadratische Factoren zerfällt. Es zeigte sich (vgl. Clebsch, \glqq Binäre Formen\grqq{}, \S~111), dass in der That die eine Eigenschaft die andere involvirt, und somit jede derartige Gleichung sechsten Grades auflösbar ist.

Wir stellen uns hier nach dem Vorgange von \gesperrt{Brioschi} und \gesperrt{Wedekind} die allgemeine Frage: Welche Eigenschaften besitzt eine beliebige Form $f$ $n^{\text{ten}}$ Grades, für welche $(f,f)^4$ identisch verschwindet?

Hierbei muss natürlich der Grad $n$ von $f>3$ sein. Die Untersuchung wird ergeben, dass der Bedingung $(f,f)^4=0$ ausser den Formen mit $(n-1)$fachem Factor nur ganz specielle Formen genügen, welche \gesperrt{Klein} mit den Namen Tetraeder, Octaeder und Ikosaeder belegt hat.

Von diesen Formen haben wir bereits in \S~12 gesehen, wie sie sich, sobald sie in einer gewissen Normalform vorliegen, in einfacher Weise in quadratische Factoren spalten lassen.

\Art{185}{185}{185. Die Coefficientenrelationen, die aus (f,f)\^{}4=0 hervorgehen}\textit{Die Coefficientenrelationen, die aus $(f,f)^4=0$ hervorgehen.} Die Identität $(f,f)^4=0$ liefert eine Reihe von Relationen für die
\Folio{205}Coefficienten der Form $f$, die wir in erster Linie zu untersuchen
haben, um die Eigenschaften solcher Formen $f$ kennen zu lernen.
Diese Relationen sind natürlich nicht alle von einander unabhängig.

Es sei:
\[
\begin{aligned}
f &= C_0 x_1^n + \binom{n}{1} C_1 x_1^{n-1}x_2 + \binom{n}{2} C_2 x_1^{n-2}x_2^2 + \cdots + C_n x_2^n = a_x^n\\
C_k &= a_1^{n-k}a_2^k,
\end{aligned}
\]
dann ist:
\[
\begin{aligned}
(f,f)^4 &= (ab)^4 a_x^{n-4}b_x^{n-4}\\
&= (ab)^4 (a_1x_1+a_2x_2)^{n-4}(b_1x_1+b_2x_2)^{n-4}\\
&= (ab)^4 \sum_{\lambda,\mu}\binom{n-4}{\mu}\binom{n-4}{\lambda}(a_1x_1)^{n-\lambda-4}(a_2x_2)^\lambda(b_1x_1)^{n-\mu-4}(b_2x_2)^\mu\\
&= 0.
\end{aligned}
\]

Da diese Identität für jeden Werth von $x$ gilt, so müssen die
Coefficienten der einzelnen Potenzen von $x_2$ für sich verschwinden.
Greifen wir aus dieser Entwicklung den Coefficienten von $x_2^\varrho$
heraus, wobei also $\varrho = \lambda + \mu$, oder $\mu = \varrho - \lambda$.
Er ist dargestellt durch:
\[
\begin{aligned}
0 &= (ab)^4 \sum \binom{n-4}{\varrho-\lambda}\binom{n-4}{\lambda} a_1^{n-\lambda-4}a_2^\lambda b_1^{n-\varrho+\lambda-4}b_2^{\varrho-\lambda}\\
&= \sum 2\,(a_1^4b_2^4 - 4a_1^3a_2b_1b_2^3\\
&\qquad + 3a_1^2a_2^2b_1^2b_2^2)\binom{n-4}{\varrho-\lambda}\binom{n-4}{\lambda} a_1^{n-\lambda-4}a_2^\lambda b_1^{n-\varrho+\lambda-4}b_2^{\varrho-\lambda},
\end{aligned}
\]
oder
\weq{1}{0 = \sum \binom{n-4}{\varrho-\lambda}\binom{n-4}{\lambda}\left\{C_\lambda C_{\varrho+4-\lambda} - 4C_{\lambda+1}C_{\varrho+3-\lambda} + 3C_{\lambda+2}C_{\varrho+2-\lambda}\right\},}
wobei die Summen über alle Werthe $\lambda$ zu erstrecken sind, für
welche die figurirten Zahlen noch Bedeutung haben. Hieraus gehen alle
Relationen hervor, welchen die Coefficienten von $f = a_x^n$ genügen
müssen, wenn wir der Reihe nach $\varrho = 0$ bis $\varrho = 2n-8$ setzen.
Ihre Anzahl ist also $2n-7$.

Insbesondere erkennt man, dass die Coefficienten von Formen $f$ mit
$n$-fachen, oder $(n-1)$-fachen Wurzeln immer diese $(2n-7)$ Relationen
befriedigen. Denn nehmen wir diese Formen in der Normalform, so kann
man sie darstellen durch
\weq{2}{\text{und}\quad\left.\begin{aligned} f &= x^n\\ f &= x^{n-1}y\end{aligned}\right\}.}

Im ersten Falle ist $C_0 = 1$, $C_1 = C_2 \cdots = C_n = 0$;
im zweiten Falle ist $C_1 = 1$, $C_0 = C_2 \cdots = C_n = 0$,
und diese Werthe der $C_i$ befriedigen immer die Gleichungen (1). Die
Formen (2) sind also selbstverständliche Formen, für welche
$(f,f)^4 = 0$.

\NextFolio{206}\Art{186}{186}{186. Formen f mit zwei- und mehrfachen Wurzeln}\textit{Formen $f$ mit zwei- und mehrfachen Wurzeln.} Nehmen wir
nun an, dass die Form $f$ eine $\nu$-fache Wurzel, mindestens aber
eine Doppelwurzel besitze. Man kann sie dann stets so transformiren,
dass die $\nu$ ersten Coefficienten verschwinden. Wir dürfen also in
diesem Falle $f$ in einer Normalform zu Grunde legen, in welcher
\weq{I}{C_0 = C_1 = C_2 = C_3 = \cdots = C_{\nu-1} = 0,\quad \nu > 1.}

Soll nun für diese Form $f$ auch die Relation
\[
(f,f)^4 = 0
\]
bestehen, dann können wir zeigen, dass in diesem Falle im Allgemeinen
alle weitern Coefficienten, $C_\nu$, $C_{\nu+1}\cdots C_{n-2}$,
gleichfalls verschwinden.

Zum Beweise genügt es, wenn wir zeigen, dass unter den
Voraussetzungen:
\begin{gather*}
(f,f)^4 = 0, \tag{A}\\
C_0 = C_1 = C_2 = \cdots = C_{\nu-1} = 0, \tag{B}
\end{gather*}
auch
\[
C_\nu = 0
\]
ist. Nehmen wir nämlich an $C_\nu \gtrless 0$, dann muss in jener
von $2n-7$ Relationen, in welcher vermöge der Bedingungen (B) die
Grösse $C_\nu^2$ \gesperrt{allein} auftritt, ihr Zahlencoefficient identisch
null sein. Es lässt sich aber zeigen, dass dieser $\gtrless 0$ ist
und sonach die Annahme $C_\nu \gtrless 0$ falsch sein muss.

Ersetzen wir nämlich in der Relation (1) Nr.~\XR{185} $\varrho$ durch
$2\nu-4$, so geht sie über in
\weq{II}{0 = \sum_{\lambda=0}^{\lambda=2\nu-4}\binom{n-4}{\lambda}\binom{n-4}{2\nu-4-\lambda}\left\{C_\lambda C_{2\nu-\lambda} - C_{\lambda+1}C_{2\nu-\lambda-1} + 3C_{\lambda+2}C_{2\nu-\lambda-2}\right\}.}

In jedem Gliede dieser Relation ist die Summe der Indices der
Coefficienten gleich $2\nu$. Wenn daher der erste Factor eines jeden
Gliedes einen Index besitzt, der grösser ist als $\nu$, so enthält
nothwendig der andere Factor $C$ einen Index $< \nu$; diese Glieder
verschwinden also wegen der Bedingungen (B) und es bleiben nur die
Glieder $C_\nu^2$ übrig. Solche Glieder treten aber in einer
Relation nur drei auf, nämlich nur, wenn $\lambda = \nu$, dann wird
der erste Term der Klammer $C_\nu^2$, ferner wenn $\lambda = \nu-1$,
wobei der zweite, und endlich, wenn $\lambda = \nu-2$, wobei der
dritte Term in $C_\nu^2$ übergeht.

Dabei ist für $\lambda = \nu$ der Zahlencoefficient von $C_\nu^2$
dargestellt durch $\binom{n-4}{\nu}\binom{n-4}{\nu-4}$, und in den
beiden andern Fällen durch
\[
-4\binom{n-4}{\nu-1}\binom{n-4}{\nu-3},\quad\text{resp.}\quad 3\binom{n-4}{\nu-2}\binom{n-4}{\nu-2},
\]
\Folio{207}so dass die Coefficientenrelation (II) übergeht in:
\[
C_\nu^2\left\{\binom{n-4}{\nu}\binom{n-4}{\nu-4} - 4\binom{n-4}{\nu-1}\binom{n-4}{\nu-3} + 3\binom{n-4}{\nu-2}\binom{n-4}{\nu-2}\right\} = 0.
\]

Da wir nun angenommen hatten $C_\nu \gtrless 0$, so müsste der
zweite Factor verschwinden. Das ist aber im Allgemeinen nicht der
Fall, vielmehr besitzt derselbe den Werth
\[
\frac{6(n-3)(n-2)\binom{n-4}{\nu-4}\binom{n-4}{\nu-2}}{\nu(\nu-1)(\nu-2)(\nu-3)},
\]
wie wir sofort zeigen können.

Es ist nämlich:
\[
\begin{aligned}
\binom{m}{\lambda}\binom{m}{\lambda+4} - \binom{m}{\lambda+1}\binom{m}{\lambda+3} &= \binom{m}{\lambda}\binom{m}{\lambda+3}\left\{\frac{m-\lambda-3}{\lambda+4} + 1 - \frac{m-\lambda}{\lambda+1} - 1\right\}\\
&= \binom{m}{\lambda}\binom{m}{\lambda+3}(m+1)\left\{\frac{1}{\lambda+4} - \frac{1}{\lambda+1}\right\}\\
&= \frac{-3(m+1)}{(\lambda+4)(\lambda+1)}\binom{m}{\lambda}\binom{m}{\lambda+3}.
\end{aligned}
\]

Ferner ist:
\[
\begin{aligned}
\binom{m}{\lambda+1}\binom{m}{\lambda+3} - \binom{m}{\lambda+2}^2 &= \binom{m}{\lambda}\binom{m}{\lambda+2}\left\{\frac{m-\lambda-2}{\lambda+3} + 1 - \frac{m-\lambda-1}{\lambda+2} - 1\right\}\\
&= \frac{-(m+1)}{(\lambda+3)(\lambda+2)}\binom{m}{\lambda+1}\binom{m}{\lambda+2}.
\end{aligned}
\]

Multipliciren wir diese Gleichung mit $-3$ und addiren sie zur
vorhergehenden, dann erhalten wir:
\[ \begin{aligned}
&\binom{m}{\lambda}\binom{m}{\lambda+4} - 4\binom{m}{\lambda+1}\binom{m}{\lambda+3} + 3\binom{m}{\lambda+2}^2\\
&= 3(m+1)\left\{\frac{\binom{m}{\lambda+1}\binom{m}{\lambda+2}}{(\lambda+3)(\lambda+2)} - \frac{\binom{m}{\lambda}\binom{m}{\lambda+3}}{(\lambda+1)(\lambda+4)}\right\}\\
&= \frac{3(m+1)\binom{m}{\lambda}\binom{m}{\lambda+2}}{(\lambda+3)(\lambda+1)}\left\{\frac{m-\lambda}{\lambda+2} + 1 - \frac{m-\lambda-2}{\lambda+4} - 1\right\}\\
&= \frac{6(m+1)(m+2)\binom{m}{\lambda}\binom{m}{\lambda+2}}{(\lambda+1)(\lambda+2)(\lambda+3)(\lambda+4)}.
\end{aligned} \]

Ersetzen wir hierin $m$ durch $n-4$ und $\lambda+4$ durch $\nu$, so
geht diese Gleichung über in
\weq{III}{\begin{aligned}
&\binom{n-4}{\nu-4}\binom{n-4}{\nu} - 4\binom{n-4}{\nu-3}\binom{n-4}{\nu-1} + 3\binom{n-4}{\nu-2}^2\\
&= \frac{6(n-3)(n-2)\binom{n-4}{\nu-4}\binom{n-4}{\nu-2}}{\nu(\nu-1)(\nu-2)(\nu-3)},
\end{aligned}}
was wir zu beweisen hatten. Die Grösse rechts ist stets von null
verschieden, sobald $n > 3$, wie wir vorausgesetzt, und $\nu$ solche
Werthe
\Folio{208}hat, dass überhaupt dieser Relation noch eine Bedeutung zukommt.
Dies trifft nicht mehr ein, wenn $\nu = 2, 3, n-2, n-3$; und diese
Fälle sind noch speciell zu untersuchen.

Im Allgemeinen verschwindet der Zahlencoefficient von $C_\nu^2$
nicht, folglich muss $C_\nu$ selbst verschwinden.

\Art{187}{187}{187. Untersuchung dieser Grenzfälle}\textit{Untersuchung dieser Grenzfälle.} Besitzt $\nu$ den
Werth 2, dann kann wegen der figurirten Zahlen in der Relation
\weq{I}{0 = \sum_{\lambda=0}^{\lambda=2\nu-4}\binom{n-4}{\lambda}\binom{n-4}{2\nu-4-\lambda}\left\{C_\lambda C_{2\nu-\lambda} - 4C_{\lambda+1}C_{2\nu-\lambda-1} + 3C_{\lambda+2}C_{2\nu-\lambda-2}\right\}}
die Grösse $\lambda$ den Werth 0 nicht übersteigen. Die Relation
geht also, weil nach Voraussetzung $C_0 = C_1 = C_{\nu-1} = 0$,
über in
\[
0 = 3\binom{n-4}{0}\binom{n-4}{0}C_2^2 = 3C_2^2,
\]
folglich:
\[
C_2 = 0.
\]

Besitzt $\nu$ den Werth 3, so kann $\lambda$ die Werthe 0, 1, 2
annehmen. In der Relation verschwinden dann, weil nach Voraussetzung
$C_0 = C_1 = C_2 = C_{\nu-1} = 0$ alle Glieder bis auf die Glieder
$C_3^2$, deren eines für $\lambda = 1$ aus $3C_{\lambda+2}C_{2\nu-\lambda-2}$
und deren anderes aus $-4C_{\lambda+1}C_{2\nu-\lambda-1}$ für
$\lambda = 2$ hervorgeht.

Der Zahlencoefficient von $C_3^2$ wird also:
\[
3\binom{n-4}{1}\binom{n-4}{1} - 4\binom{n-4}{2}\binom{n-4}{0} = -3(n-4)(n-2).
\]

Dieser Zahlencoefficient kann in der That verschwinden, wenn $n = 4$,
oder $n = 2$ ist. Im ersten Falle ist aber der Coefficient $C_3$
bereits der vorletzte Coefficient $C_{n-1}$, von dem wir überhaupt
nicht behauptet haben, dass er verschwinden muss, und im zweiten
Falle existirt kein Coefficient $C_3$ mehr.

Besitzt $\nu$ den Werth $n-3$, so geht für diesen Fall die Relation
(I) über in
\[
0 = \sum \binom{n-4}{\lambda}\binom{n-4}{2n-10-\lambda}\left\{C_\lambda C_{2n-6-\lambda} - 4C_{\lambda+1}C_{2n-7-\lambda} + 3C_{\lambda+2}C_{2n-8-\lambda}\right\}.
\]
Hierin muss $n-4 \geqq \lambda \geqq n-6$ sein, gemäss der beiden
figurirten Zahlen $\binom{n-4}{\lambda}$ resp.
$\binom{n-4}{2n-10-\lambda}$. Die Grösse $\lambda$ kann also nur
die Werthe $n-4$, $n-5$, $n-6$ annehmen, und da nach Voraussetzung
alle Coefficienten von $C_{\nu-1} = C_{n-4}$ incl. abwärts
verschwinden, so reducirt sich die Relation auf die beiden Glieder
\[
-4\binom{n-4}{n-4}\binom{n-4}{n-6}C_{n-3}^2 + 3\binom{n-4}{n-5}\binom{n-4}{n-5}C_{n-3}^2 = 0,
\]
oder, was dasselbe ist, auf:
\[
\left\{-4\binom{n-4}{2} + 3\binom{n-4}{1}^2\right\}C_{n-3}^2 = 0.
\]

\Folio{209}Der Coefficient von $C^2_{n-3}$ verschwindet aber nur für $n=4$ oder
$n=2$, wie wir soeben gesehen haben. Im ersten Falle ist aber
ohnehin auch $C_{n-3}=C_1$ nach Voraussetzung null, und im zweiten
Falle existirt $C_{n-3}$ überhaupt nicht.

Besitzt endlich $\nu$ den Werth $n-2$, so kann wegen der figurirten
Zahlen in der Relation:
\[
0=\sum\binom{n-4}{\lambda}\binom{n-4}{2n-8-\lambda}\left\{C_\lambda C_{2n-4-\lambda}-4C_{\lambda+1}C_{2n-5+\lambda}+3C_{\lambda+2}C_{2n-6-\lambda}\right\}
\]
die Grösse $\lambda$ von $n-4$ nicht verschieden sein; und da alle Coefficienten
von $C_{\nu-1}=C_{n-3}$ incl. abwärts verschwinden, so reducirt sich diese
Relation auf
\[
3\binom{n-4}{n-4}\binom{n-4}{n-4}C_{n-2}^2=3C_{n-2}^2=0,
\]
d.\,h.
\[
C_{n-2}=0.
\]

Es muss also auch dieser Coefficient nach unsern Voraussetzungen
verschwinden, während $C_{n-1}$ und $C_n$ von null verschieden sein
können. Ist dies aber der Fall, so reducirt sich $f$ auf
\[
f=x_2^{n-1}(C_{n-1}x_1+C_nx_2)=\xi^{n-1}\eta;
\]
$f$ ist also dann eine der selbstverständlichen Formen.

\Art{188}{188}{188. Formen f ohne mehrfache Wurzeln}\textit{Formen $f$ ohne \Example{51}mehrfache Wurzeln.} Wir sahen soeben, dass
keine Form $f$ mit \gesperrt{mehrfachen} Wurzeln existirt, abgesehen von den
selbstverständlichen Formen, welche der Bedingung $(f,f)^4=0$ genügen. Es erübrigt also noch, die Formen mit \gesperrt{einfachen} Wurzeln zu
untersuchen. Hiebei setzen wir $f$ in einer Normalform voraus, in
welcher
\weq{1}{C_0=0,\quad C_1=1,\quad C_2=0,}
was unter Adjunction einer Wurzel von $f=0$ immer zu erreichen
möglich ist, ohne der Allgemeinheit der Form Eintrag zu thun. Es
lässt sich alsdann zeigen:
\begin{quote}
\glqq Ist der Grad $n$ der Form $f$ von 4, 6 oder 12 verschieden,
so verschwindet, sobald $(f,f)^4=0$ ist, unter der Voraussetzung
 (1) nicht nur $C_2$, sondern auch $C_3, C_4\cdots C_n$, d.\,h. die
Form $f$ ist eine der selbstverständlichen Formen $f=x^{n-1}y$.\grqq{}
\end{quote}

Zum Beweise zeigen wir wiederum, dass, wenn alle Coefficienten
$C_3, C_4, \ldots C_{\nu-1}, \nu>1$, verschwinden, auch der Coefficient $C_\nu$ verschwinden
 muss. Wir haben nur zu sorgen, dass in der allgemeinen
Coefficientenrelation die Summe der Indices jedes Gliedes gleich
$\nu+1$ ist, damit stets ein Coefficient $C_i, i<\nu$, mit einem Coefficienten
$C_k, k>\nu$, verbunden auftritt, abgesehen von den Gliedern $C_\nu\cdot C_1$.
\Folio{210}Während alsdann die ersten Glieder nach Voraussetzung verschwinden
müssen, werden zunächst die Grössen $C_\nu C_1 \gtrless 0$ sein, so dass, wenn
gleichwohl die Relation $(f,f)^4=0$ bestehen soll, der Zahlencoefficient
von $C_\nu C_1$ nicht von null verschieden sein kann. Damit nun aber die
Summe der Indices gleich $\nu+1$ sei, setzen wir in der allgemeinen
Relation $\varrho=\nu-3$; sie geht dann über in
\[
0=\sum\binom{n-4}{\nu-3-\lambda}\binom{n-4}{\lambda}\left\{C_\lambda C_{\nu+1-\lambda}-4C_{\lambda+1}C_{\nu-\lambda}+3C_{\lambda+2}C_{\nu-1-\lambda}\right\}
\]
und reducirt sich gemäss den vorausgegangenen Bemerkungen auf
\weq{2}{\binom{n-4}{\nu-4}\binom{n-4}{1}C_1C_\nu-4\binom{n-4}{\nu-3}\binom{n-4}{0}C_1C_\nu=0,}
welche zwei Glieder aus ihr für $\lambda=1$ und $\lambda=0$ entstehen.

Die Gleichung (2) geht aber wegen $C_1=1$ über in
\[
\binom{n-4}{\nu-4}\left\{n-4-4\cdot\frac{n-\nu}{\nu-3}\right\}C_\nu=0,
\]
oder
\[
\frac{n}{\nu-3}\cdot\binom{n-4}{\nu-4}\left\{\nu-7+\frac{12}{n}\right\}C_\nu=0.
\]

Verschwindet nun der Zahlencoefficient von $C_\nu$ nicht, so muss
$C_\nu$ verschwinden. Dieser Zahlencoefficient kann aber nur dann gleich
null werden, wenn $n$ ein Theiler von 12 ist, also wenn $n$ gleich 4,
6 oder 12 ist. Es können also ausser den selbstverständlichen Formen
mit mehrfachen Wurzeln in der That Formen vierten, sechsten und
zwölften Grades auftreten, welche der Bedingung $(f,f)^4=0$ genügen.
Wir wollen daher im Folgenden diese speciellen Fälle $n=4, 6, 12$
noch eingehender untersuchen.

\Art{189}{189}{189. Die Formen des Tetraeders und Octaeders}\textit{Die Formen des \Example{82}Tetraeders und \Example{59}Octaeders.} Wir setzen hier
wie im Folgenden voraus, dass die Form vierten Grades $f$, welche
der Bedingung
\[
(f,f)^4=0
\]
genügt, wiederum in einer Normalform gegeben sei, in welcher
\[
C_0=0,\quad C_1=1,\quad C_2=0
\]
ist. Dann liefert die Bedingung $(f,f)^4=i=0$ unmittelbar
\[
C_0C_4-4C_1C_3+3C_2{}^2=0,
\]
oder
\[
-4C_1C_3=0,
\]
also
\[
C_3=0.
\]

Die betreffende Form $f$ hat daher die Gestalt:
\weq{1}{f=y(4x^3+C_4y^3).}

\Folio{211}Ich möchte hiebei erwähnen, dass man gewöhnlich die Tetraederform
 in folgender Normalform
\[
f=x^4+6mx^2y^2+y^4
\]
darstellt (vergl. Nr.~\XR{180}), wobei $m$ wegen $i=(f,f)^4=0$ vermöge
Gleichung (4) Nr.~\XR{180} den Werth
\[
m=\frac{1}{3}\sqrt{-3}
\]
besitzt. Es ist dann
\weq{2}{f=x^4\pm 2\sqrt{-3}\cdot x^2y^2+y^4.}
Die Form (1) geht in die Form (2) über durch eine Transformation,
deren Modul $\Delta$ der Gleichung
\[
\Delta^2=-\frac{\varrho}{2m},
\]
genügt, wobei $\varrho=\varepsilon^k\sqrt[3]{-\frac{1}{3}j}=\varepsilon^k\sqrt[3]{-2C_4}$, und $\varepsilon^k$ eine dritte Wurzel
der Einheit ist. (Vergl. auch Nr.~\XR{181}.)

\textit{Anmerkung.} Das Product der beiden Formen
\[
f=x^4\pm 2\sqrt{-3}\cdot x^2y^2+y^4
\]
liefert die Würfelform $x^8+14x^4y^4+y^8$. (Vergl. Nr.~\XR{141}.)

Um die Coefficienten der Form sechsten Grades, welche der Bedingung
 $(f,f)^4=0$ genügt, zu berechnen, gehen wir wieder zurück auf
die allgemeine Coefficientenrelation, die sich für $n=6$ in der Form
\[
0=\sum\binom{2}{\varrho-\lambda}\binom{2}{\lambda}\left\{C_\lambda C_{\varrho+4-\lambda}-4C_{\lambda+1}C_{\varrho+3-\lambda}+3C_{\lambda+2}C_{\varrho+2-\lambda}\right\}
\]
darstellt. Wir erhalten aus ihr vier Relationen, für $\varrho=0,1,2,3$,
wobei $\lambda$ entsprechend die Werthe $0; 0,1; 0,1,2; 1,2$ annehmen
kann. Es ergiebt sich, wenn wiederum $C_0=0$, $C_1=1$, $C_2=0$ gesetzt
 wird:
\weq{1}{C_0C_4-4C_1C_3+3C_2{}^2=0,}
also $C_3=0;$
\weq{2}{2\{C_0C_5-4C_1C_4+3C_2C_3\}+2\{C_1C_4-4C_2C_3+3C_3C_2\}=0,}
also $(-2\cdot4+2)C_1C_4=0,$

d.\,h. $C_4=0;$
\weq{3}{\begin{aligned}
&\{C_0C_6-4C_1C_5+3C_2C_4\}+4\{C_1C_5-4C_2C_4+3C_3{}^2\}\\
&\quad+\{C_2C_4-4C_3{}^2+3C_4C_2\}=0,
\end{aligned}}
oder $(-4+4)C_1C_5=0,$

d.\,h. $C_5$ braucht nicht zu verschwinden;
\weq{4}{2\{C_1C_6-4C_2C_5+3C_3C_4\}+2\{C_2C_5-4C_3C_4+3C_4C_3\}=0,}
d.\,h. $C_6=0.$
\Folio{212}Also hat das Octaeder die Form:
\[
xy(x^4+C_5y^4)=f,
\]
oder für $y_1=\sqrt[4]{C_5}\,y$
\[
f=\frac{1}{\varrho}xy_1(x^4+y_1{}^4),
\]
wo $\varrho$ eine Constante ist. (Vergl. auch Nr.~\XR{138}.)

\Art{190}{190}{190. Die Ikosaederform}\textit{Die \Example{42}Ikosaederform.} In derselben Weise wie vorhin, berechnet
 man der Reihe nach die Coefficienten der Form $f=a_x^{12}$, welche
der Bedingung $(f,f)^4=0$ genügt. Die allgemeine Coefficientenrelation
 wird hiebei
\[
0=\sum\binom{8}{\lambda}\binom{8}{\varrho-\lambda}\left\{C_\lambda C_{\varrho+4-\lambda}-4C_{\lambda+1}C_{\varrho+3-\lambda}+3C_{\lambda+2}C_{\varrho+2-\lambda}\right\}
\]
und es genügt, wenn wir hieraus die zehn Relationen bilden, die sich
für $\varrho=0$ bis $\varrho=9$ ergeben. Unter der Voraussetzung $C_0=0$,
$C_1=1$, $C_2=0$ findet man alsdann:
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccccrcl@{}}
Für & $\varrho=0$ & ist der & Coefficient & von & $C_1C_3$ & die Zahl & $-4$, & also & $C_3=0$.\\
\quotedblbase & $\varrho=1$ & \quotedblbase\quad \quotedblbase & \quotedblbase & \quotedblbase & $C_1C_4$ & \quotedblbase\quad \quotedblbase & $-24$, & \quotedblbase & $C_4=0$\\
\quotedblbase & $\varrho=2$ & \quotedblbase\quad \quotedblbase & \quotedblbase & \quotedblbase & $C_1C_5$ & \quotedblbase\quad \quotedblbase & $-48$, & \quotedblbase & $C_5=0$\\
\quotedblbase & $\varrho=3$ & \quotedblbase\quad \quotedblbase & \quotedblbase & \quotedblbase & $C_1C_6$ & \quotedblbase\quad \quotedblbase & $0$, & \quotedblbase & $C_6\lesseqqgtr 0$\\
\quotedblbase & $\varrho=4$ & \quotedblbase\quad \quotedblbase & \quotedblbase & \quotedblbase & $C_1C_7$ & \quotedblbase\quad \quotedblbase & $168$, & \quotedblbase & $C_7=0$\\
\quotedblbase & $\varrho=5$ & \quotedblbase\quad \quotedblbase & \quotedblbase & \quotedblbase & $C_1C_8$ & \quotedblbase\quad \quotedblbase & $336$, & \quotedblbase & $C_8=0$\\
\quotedblbase & $\varrho=6$ & \quotedblbase\quad \quotedblbase & \quotedblbase & \quotedblbase & $C_1C_9$ & \quotedblbase\quad \quotedblbase & $344$, & \quotedblbase & $C_9=0$\\
\quotedblbase & $\varrho=7$ & \quotedblbase\quad \quotedblbase & \quotedblbase & \quotedblbase & $C_1C_{10}$ & \quotedblbase\quad \quotedblbase & $192$, & \quotedblbase & $C_{10}=0$.
\end{tabular}
\end{center}

Für $\varrho=8$ ergiebt sich die Relation:
\[
\begin{aligned}
(8\cdot8-4)C_1C_{11}+\{28^2-4\cdot56^2+3\cdot70^2\}C_6{}^2&=0\\
&=60\{C_1C_{11}+49C_6{}^2\}=0,
\end{aligned}
\]
oder
\[
C_{11}+49C_6{}^2=0.
\]

Der Coefficient $C_{11}$ ist also linear von $C_6{}^2$ abhängig. Für $\varrho=9$
erhält man endlich:
\[
8C_1C_{12}=0,\quad\text{also}\quad C_{12}=0.
\]

Die Ikosaederform ist demnach dargestellt durch:
\[
f=12C_1x^{11}y+12\cdot11\cdot7C_6{}^2x^6y^6-49\cdot12C_6{}^2xy^{11},
\]
oder wegen $C_1=1$
\[
\frac{1}{12}f=xy(x^{10}+11\cdot7C_6x^5y^5-49C_6{}^2xy^{10}).
\]

Setzen wir hierin noch $y_1=\sqrt[5]{7C_5}\cdot y$, so erhalten wir die bekannte Form:
\[
\FolioM{213}\frac{\sqrt[5]{7C_0}}{12}\cdot f = xy_1(x^{10}+11\,x^5y_1^{5}-y_1^{10}).
\]

Vergleiche auch Nr.~\XR{142}, Anmerkung.

\Art{191}{191}{191. Allgemeine Betrachtungen über die regulären Körper}\textit{Allgemeine Betrachtungen über die regulären Körper.} Wir haben somit gesehen, dass die Formen
\[
\begin{aligned}
f &= xy(x^{10}+11\,x^5y^5-y^{10})\\
f &= xy(x^4+y^4)\\
f &= x^4 \pm 2\,i\sqrt{3}\,x^2y^2+y^4
\end{aligned}
\]
und die daraus durch lineare Transformation hervorgehenden Formen die einzigen sind, für welche $(f,f)^4$ identisch verschwindet. Das Formensystem dieser Formen reducirt sich nach den in \S~20 zu entwickelnden Gesetzen direct auf die drei Covarianten $f$, $(f,f)^2=H$, $((f,f)^2,f)=T$ und eine Invariante $A$. Da nun $T$ eine schiefe Covariante, so muss, weil sich das Quadrat derselben stets durch gerade Formen ausdrücken lässt, und aus Gründen der Homogeneität in den Variabeln für das Ikosaeder eine lineare Relation zwischen $f^5$, $H^3$, $T^2$, für das Octaeder eine ebensolche zwischen $f^4$, $H^3$, $T^2$, und für das Tetraeder eine solche zwischen $f^3$, $H^3$, $T^2$ bestehen. In allen drei Gleichungen treten natürlich noch gewisse Potenzen der Invariante $A$ auf, damit auch die Homogeneität in den Coefficienten gewahrt bleibt\GNote{Zu den regulären Körpern gelangt man auch, wenn man diese Relationen als Definitionsgleichungen auffasst. Halphen hat gezeigt (siehe \glqq Mémoire sur la réduction des équations différentielles linéaires aux formes intégrables\grqq{}, Paris 1883): Die Formen, welche der Gleichung
\[
c_1f^{\lambda}+c_2H^{\nu}+c_3T^{\mu}=0
\]
genügen, sind ausser den allgemeinen cubischen und biquadratischen Formen noch die regulären Körper und die aus diesen Formen durch die Substitution $x_1=\varphi(y)$, $x_2=\psi(y)$ hervorgehenden Formen. Er nennt die cubischen, biquadratischen und regulären Formen zum Unterschied von den übrigen \glqq primitive Formen\grqq{}. Diese primitiven Formen, sowie die aus ihnen durch die erwähnte Transformation hervorgehenden genügen auch den Gleichungen:
\begin{gather*}
(f,T)^2=0,\quad (T,H)^2=0,\quad (H,f)^2=0 \tag{I}\\
(f,T)=\varrho_i H^{\lambda},\quad (T,H)=\varrho_2\cdot f^{\mu},\quad (H,f)=\varrho_3\cdot T^{\nu}. \tag{II}
\end{gather*}
}.

Denken wir uns nun jede der Relationen mit $H^3$ dividirt, so sind
\[
\frac{Cf^5}{H^3},\quad \frac{C_1f^4}{H^3},\quad \frac{C_2f^3}{H^3}
\]
Formen nullten Grades in den Variabeln, und wenn $C$, $C_1$, $C_2$ geeignete Potenzen der betreffenden Invarianten, auch nullten Grades in den Coefficienten. Man nennt diese Formen von der Dimension null in den Variabeln und Coefficienten die \gesperrt{Parameter des Ikosaeders}, resp.
\Folio{214}\gesperrt{Octaeders} oder \gesperrt{Tetraeders} und bezeichnet sie mit $\varrho$. Man könnte ebenso den andern Quotienten $\tfrac{T^2}{H^3}$ als Parameter einführen; denn vermöge der linearen Relation ist der eine bekannt, wenn der andere Quotient gegeben ist.

Der Parameter $\varrho$ wird jedesmal null, wenn $f$ verschwindet; denn $H$ und $f$ können im Allgemeinen keinen Factor gemeinschaftlich haben, da ja sowohl die Discriminante von $f$ als auch die Resultante von $H$ und $f$ eine Potenz der einzigen im System nicht verschwindenden Invariante $A$ sein müssen.

Wenn es also gelingt, diese Functionen
\[
\frac{Cf^5}{H^3}=\varrho,\quad \frac{C_1f^4}{H^3}=\varrho,\quad \frac{C_2f^3}{H^3}=\varrho
\]
umzukehren, also $x=\dfrac{x_1}{x_2}$ in Function von $\varrho$ darzustellen, etwa
\[
x=\frac{x_1}{x_2}=\vartheta(\varrho),
\]
so ist damit auch unmittelbar die Auflösung des Ikosaeders, Octaeders und Tetraeders gegeben. Die Functionen $\vartheta(\varrho)$ nennt Klein die \gesperrt{Irrationalitäten} des Ikosaeders, Octaeders und Tetraeders. Die Berechnung der Ikosaederirrationalität verlangt die Auflösung einer Gleichung sechzigsten Grades, und ihre Darstellung ist nur auf transcendentem Wege möglich. Dagegen können die beiden andern durch Wurzelziehen hergestellt werden; wir wollen uns daher mit der Berechnung derselben nun beschäftigen und zwar einmal für die Normalformen des Octaeders und Tetraeders, dann aber auch für die allgemeinen Formen sechsten beziehungsweise achten Grades.

\Art{192}{192}{192. Berechnung der Octaederirrationalität für die Normalform}\textit{Berechnung der \Example{46}Octaederirrationalität für die Normalform.} Die Covariante $H$ der Form
\[
f=xy(x^4+y^4)
\]
besitzt den Werth
\[
H=x^8+14\,x^4y^4+y^8. \quad \text{(Vgl. Nr.~\XR{189}, Anm.)}
\]

Der Octaederparameter ist also, wenn wir die Invariante $C_1$ in die Grösse $\varrho$ hereinziehen, dargestellt durch
\[
\frac{x^4y^4(x^4+y^4)^4}{(x^8+14\,x^4y^4+y^8)^3}=\varrho.
\]

Die Grösse $\varrho=\tfrac{x}{y}$ genügt also einer Gleichung vierundzwanzigsten Grades. Um sie zu lösen, dividiren wir zunächst Nenner und Zähler der linken Seite mit $x^{12}y^{12}$ und erhalten, wenn wir im Zähler noch quadriren:
\[
\frac{\left(\dfrac{x^4}{y^4}+2+\dfrac{y^4}{x^4}\right)^2}{\left(\dfrac{x^4}{y^4}+14+\dfrac{y^4}{x^4}\right)^3}=\varrho,
\]
\Folio{215}oder, wenn wir nun
\weq{I}{\frac{x^4}{y^4}+\frac{y^4}{x^4}=\eta-14}
setzen:
\weq{II}{(\eta-12)^2=\varrho\cdot\eta^3.}

Hieraus lässt sich $\eta$ berechnen. Die Gleichung (I) liefert alsdann eine quadratische Gleichung für $\tfrac{x^4}{y^4}=\xi^4$, so dass sich endlich $\xi$ in der Form darstellt
\weq{III}{\xi=\varepsilon^k\sqrt[4]{\frac{\eta_i-14\pm\sqrt{\eta_i^{2}-28\eta_i+192}}{2}}=\vartheta(\varrho),}
wobei $\varepsilon^k$ eine der vier Wurzeln $\pm\sqrt{\pm i}$ und $\eta_i$ eine der drei Wurzeln von (II) ist.

\Art{193}{193}{193. Berechnung der Tetraederirrationalität für die Normalform}\textit{Berechnung der Tetraederirrationalität für die Normalform.} Wir bezeichnen das Tetraeder
\[
f=x^4\pm 2\,i\sqrt{3}\,x^2y^2+y^4
\]
mit $u$, wenn das obere Vorzeichen, mit $v$, wenn das untere Vorzeichen gemeint ist. Die Hesse'sche Form $H$ von $u$ fällt dann mit $v$, und umgekehrt die Hesse'sche Form $H$ von $v$ mit $u$ bis auf eine Constante zusammen. Die Gleichung für die Tetraederirrationalität ist also dargestellt durch
\[
\frac{u^3}{v^3}=\varrho,
\]
oder
\[
\frac{u}{v}=\frac{(x^4+2\,i\sqrt{3}\,x^2y^2+y^4)}{(x^4-2\,i\sqrt{3}\,x^2y^2+y^4)}=\sqrt[3]{\varrho}.
\]

Hieraus folgt, wenn $\varepsilon$ die dritte Wurzel der Einheit bezeichnet, nach bekannten Proportionsgesetzen:
\weq{1}{\frac{\varepsilon u-\varepsilon^2v}{\varepsilon^2u-\varepsilon v}=\frac{\varepsilon\sqrt[3]{\varrho}-\varepsilon^2}{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}.}
Weil aber
\[
\varepsilon-\varepsilon^2=i\sqrt{3},
\]
so geht die linke Seite der Gleichung (1) über in
\[
-\left(\frac{x^2+y^2}{x^2-y^2}\right)^2.
\]
Demnach erhält man:
\[
\frac{x^2+y^2}{x^2-y^2}=\pm\sqrt{-\frac{\varepsilon\sqrt[3]{\varrho}-\varepsilon^2}{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}},
\]
oder nach bekannten Methoden
\[
\frac{x^2}{y^2}=\frac{1\pm\sqrt{-\dfrac{\varepsilon\sqrt[3]{\varrho}-\varepsilon^2}{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}}}{-1\pm\sqrt{-\dfrac{\varepsilon\sqrt[3]{\varrho}-\varepsilon^2}{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}}}.
\]

\Folio{216}Die Tetraederirrationalität ist also schliesslich dargestellt durch:
\[
\xi=\frac{x}{y}=\pm\sqrt{\frac{\pm\sqrt{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}\pm\sqrt{-\varepsilon\sqrt[3]{\varrho}+\varepsilon^2}}{\pm\sqrt{-\varepsilon\sqrt[3]{\varrho}+\varepsilon^2}\mp\sqrt{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}}}=\vartheta(\varrho).
\]

\Art{194}{194}{194. Auflösung der allgemeinen Octaedergleichung}\textit{Auflösung der allgemeinen Octaedergleichung.} Es sei nun eine Form
\[
f=\bar a_0x_1^{6}+6\,\bar a_1x_1^{5}x_2+\cdots \bar a_6x_2^{6}
\]
gegeben, welche die Eigenschaft besitzt, dass
\[
(f,f)^4=0
\]
ist. Wir bilden den zugehörigen Octaederparameter
\[
\frac{Cf^4}{H^3}=\varphi(x)=\varrho.
\]

Die gebrochene Function $\varphi(x)$ ist vom nullten Grade in $x$, und wenn $C=(f,f)^6$, auch vom nullten Grade in den Coefficienten. Bei einer linearen Transformation dieses Parameters hebt sich, da im Nenner und Zähler gleichviel Klammerfactoren sich befinden, die Transformationsdeterminante weg.

Denkt man sich daher die Transformation von $f$ in die Normalform ausgeführt, wobei $f(x)$ in $f'(y)$, $H(x)$ in $H'(y)$, $\varphi(x)$ in $\varphi'(y)$ und $C$ in $C'$ übergeht, so besteht direct die Gleichung
\weq{1}{\varphi(x)=\varphi'(y)=\varrho.}
Die Grösse $y$ ist die Octaederirrationalität, $y=\vartheta(\varrho)$, oder auch
\weq{2}{y=\vartheta(\varphi(x)).}
Ersetzen wir nun die Variable $x$ durch einen \gesperrt{festen} numerischen Werth $\xi$, dem der Werth $\eta$ von $y$ entsprechen möge, so geht diese Gleichung über in:
\weq{3}{\eta=\vartheta(\varphi(\xi)).}
Ist insbesondere $\alpha$ eine Wurzel der Gleichung $\varphi(\xi)=\varrho=0$, so ist der dem $\alpha$ entsprechende Werth von $y$ dargestellt durch
\weq{4}{\beta=\vartheta(\varphi(\alpha)).}
Da nun $\varphi'(y)$ durch \gesperrt{lineare} Transformation aus $\varphi(x)$ hervorgegangen ist, so entspricht demnach dem Werthe
\[
\xi+\lambda\alpha \quad \text{der Werth} \quad \eta+\lambda\beta
\]
und die Gleichung (1) geht durch Substitution dieser entsprechenden Werthe über in
\weq{5}{\varphi(\xi+\lambda\alpha)=\varphi'(\eta+\lambda\beta)}
oder
\[
\frac{C\cdot f^4(\xi+\lambda\alpha)}{H^3(\xi+\lambda\alpha)}=\frac{C'\cdot f'^4(\eta+\lambda\beta)}{H'^3(\eta+\lambda\beta)}.
\]
\Folio{217}Es müssen demnach Zähler und Nenner beiderseits einander proportional sein, d.\,h. es müssen die Gleichungen bestehen:
\[
\begin{aligned}
C\cdot f^4(\xi+\lambda\alpha) &= m\cdot C'\cdot f'(\eta+\lambda\beta)\\
H^3(\xi+\lambda\alpha) &= m\cdot H'^3(\eta+\lambda\beta).
\end{aligned}
\]
Hieraus folgt durch Vergleichung der Coefficienten von $\lambda^1$
\[
\begin{aligned}
C\cdot f^3(\xi)\cdot f_\alpha(\xi) &= m\cdot C'\cdot f'^3(\eta)\cdot f'_\beta(\eta)\\
H^2(\xi)H_\alpha(\xi) &= m\cdot H'^2(\eta)\cdot H'_\beta(\eta).
\end{aligned}
\]
Dividirt man die beiden Gleichungen, so kommt:
\weq{6}{C\cdot f^3(\xi)\cdot f(\xi)_\alpha\cdot H'^2(\eta) H'_\beta(\eta) - C'\cdot f'^3(\eta)f'_\beta(\eta)\cdot H^2(\xi) H_\alpha(\xi) = 0.}
Hierin ist $\xi$ eine Constante, etwa $\xi_1=1$, $\xi_2=0$. Berechnet man zu diesem Werthe von $\xi$ die Grösse $\eta$ vermöge $\eta=\vartheta(\varphi(\xi))$, so liefert, weil auch $\beta=\vartheta(\varphi(\alpha))=\vartheta(0)$ eine völlig bekannte Grösse, die Relation (6) eine lineare Bestimmungsgleichung für die Wurzel $\alpha$ der Gleichung $\varphi(x)=0$, deren Wurzeln mit den Wurzeln von $f(x)=0$ übereinstimmen.

Es ist also auf diese Weise möglich, die Wurzeln der allgemeinen Octaedergleichung rational durch die Wurzeln der Normalform und bekannte Grössen darzustellen.

\textit{Anmerkung.} Nach Art der Gleichung (6) lassen sich auch die Wurzeln der allgemeinen Ikosaederform durch die Wurzeln der Normalform und bekannte Grössen ausdrücken.

\Art{195}{195}{195. Auflösung der Gleichung vierten Grades}\textit{Auflösung der Gleichung vierten Grades.} Ist die gegebene Gleichung vierten Grades $f=0$ von vornherein eine Tetraedergleichung, d.\,h. genügt $f$ der Bedingung $(f,f)^4=(ab)^4=i=0$, so kann man genau das nämliche Verfahren zur Auflösung derselben einschlagen, das wir vorhin bei der Octaedergleichung verfolgten.

Man kann indess auch die Auflösung einer beliebigen Gleichung vierten Grades
\[
f = a_x^4 = 0
\]
mit Hilfe der Tetraederirrationalität bewerkstelligen. Der Gedanke, der uns hierbei leitet, entspringt aus der Thatsache, dass man, von einer Originalform $f$ ausgehend, stets zwei Tetraederformen sich verschaffen kann, nämlich
\[
F = \Delta+\lambda_1 f,\quad F_1=\Delta+\lambda_2 f,
\]
in denen $\Delta$ das bekannte Symbol für die Hesse'sche Covariante und
\Folio{218}$\lambda_1$ und $\lambda_2$ die Wurzeln der Gleichung\GNote{Man bemerke, dass die Discriminante dieser Gleichung auch die Discriminante der biquadratischen Form $f=a_x^4$ selbst ist. (Vgl.\ Nr.~\XR{173}.)}
\weq{1}{i_{\Delta+\lambda f} = \frac{i^2}{6} + 2\lambda j + i\lambda^2 = 0}
bedeuten.

Da nun $F$ und $F_1$ Tetraederformen sind, so müssen sie sich durch lineare Transformation in die Formen $u = y_1^4 + 2\sqrt{-3}\cdot y_1^2y_2^2+y_2^4$ und $v=y_1^4-2\sqrt{-3}y_1^2y_2^2+y_2^4$ bringen lassen. Alsdann ist:
\begin{gather*}
\Delta+\lambda_1 f = r\cdot u \tag{2}\\
\Delta+\lambda_2 f = s\cdot v, \tag{3}
\end{gather*}
wobei $r$ und $s$ noch zu ermittelnde Constante sind. Zu ihrer Berechnung können wir unter anderm die Hesse'schen Formen von (2) und (3) benutzen. Wir erhalten:
\[
\begin{aligned}
\Delta_{\Delta+\lambda_1 f} &= r^2\cdot(u,\,u)^2\\
&= r^2\cdot\frac{48\sqrt{-3}}{72}\cdot v = r^2\cdot\frac{2\sqrt{-3}}{3}\cdot v.
\end{aligned}
\]
Es ist aber nach Nr.~\XR{171}
\weq{4}{\Delta_{\Delta+\lambda_1 f} = \left(\lambda_1^2-\frac{i}{6}\right)\Delta+\left(\frac{j}{3}+\frac{i}{3}\lambda_1\right)\cdot f.}
Demnach hat man:
\[
\left(\lambda_1^2-\frac{i}{6}\right)\left\{\Delta+\frac{1}{3}\cdot\frac{j+\lambda_1 i}{\lambda_1^2-\frac{i}{6}}f\right\} = \frac{2r^2\sqrt{-3}}{3}\cdot v.
\]
Diese Gleichung ist eine Identität; es muss also insbesondere
\[
\Delta+\frac{1}{3}\cdot\frac{j+\lambda_1 i}{\lambda_1^2-\frac{i}{6}}f = \Delta+\lambda_2 f
\]
und
\weq{5}{\left(\lambda_1^2-\frac{i}{6}\right)s = \frac{2r^2\sqrt{-3}}{3}}
sein, vermöge der Gleichung (3). Ersetzt man in (5) die Grösse $\frac{i}{6}$ durch $\lambda_1\lambda_2$, was nach Gleichung (1) erlaubt ist, so kommt:
\[
\lambda_1(\lambda_1-\lambda_2)s = r^2\cdot\frac{2}{3}\sqrt{-3}.
\]
Entsprechend ergiebt sich bei Bildung der Hesse'schen Form von Gleichung (3)
\weq{6}{\lambda_2(\lambda_1-\lambda_2)r = s^2\cdot\frac{2}{3}\sqrt{-3}.}
\Folio{219}Aus diesen beiden letzten Gleichungen folgt durch Division:
\[
\frac{\lambda_1}{\lambda_2} = \frac{r^3}{s^3}
\]
und damit ist der Quotient $\frac{r}{s}$ bis auf eine dritte Wurzel der Einheit vollständig bestimmt.

Behufs Auflösung der allgemeinen Gleichung vierten Grades verfahren wir nun ganz analog wie bei Auflösung der allgemeinen Octaedergleichung.

Wir lösen zuerst die Tetraederform $\Delta+\lambda_1 f$, deren Hesse'sche Form durch $\lambda_1(\lambda_1-\lambda_2)\{\Delta+\lambda_2 f\}$ dargestellt ist. Es ist alsdann wie dort:
\weq{7}{C\cdot\left(\frac{\Delta+\lambda_1 f}{\Delta+\lambda_2 f}\right)^3 = \varphi(x) = \varrho,}
wobei nun $C = j_{\Delta+\lambda_1 f}:(\lambda_1-\lambda_2)\lambda_1$ ist. Wegen der Gleichungen (2) und (3) erhält man sonach auch:
\[
\frac{C\cdot r^3}{s^3}\cdot\frac{u^3(y)}{v^3(y)} = \varphi(y) = \varrho.
\]
Die Tetraederirrationalität ist
\[
y = \vartheta(\varrho) = \vartheta(\varphi(x)).
\]

Jedem Werth $\xi$ von $x$ entspricht ein Werth $\eta$ von $y$. Ist insbesondere $\alpha$ eine Wurzel der Gleichung $\varphi(x)=\varrho=0$, so entspricht ihr ein Werth
\[
\beta = \vartheta(\varphi(0)).
\]
Die lineare Gleichung zwischen $\alpha$ und $\beta$ erhält man wie früher, nur dass man hier einfacher die erste Polare von $\frac{u}{v}$ statt von $\frac{u^3}{v^3}$ nehmen kann. Sie geht wie früher wegen
\[
\left(\frac{\Delta+\lambda_1 f}{\Delta+\lambda_2 f}\right)^3 = \frac{r^3}{s^3}\cdot\frac{u^3}{v^3}
\]
aus der ersten Polare
\[
\left\{\frac{\Delta(\xi)+\lambda_1 f(\xi)}{\Delta(\xi)+\lambda_2(f\xi)}\right\}_\alpha = \varepsilon^\varkappa\sqrt[3]{\frac{\lambda_1}{\lambda_2}}\cdot\left\{\frac{u(\eta)}{v(\eta)}\right\}_\beta
\]
hervor, wobei $\varepsilon^\varkappa$ eine dritte Wurzel der Einheit ist. Die sich hieraus ergebende Wurzel $\alpha$ ist eine Wurzel der Gleichung $\Delta+\lambda_1 f=0$. Dagegen erhält man für $\varrho=C$, also $\beta=\vartheta(\varphi(C))$ die Wurzeln der Gleichung $f=0$; denn wenn $f$ verschwindet, geht (7) in die Relation
\[
C=\varrho
\]
über.

\Folio{220}Durch die eben entwickelte Methode für die Auflösung der Gleichung vierten Grades könnte man demnach, sobald man im Besitze von Tafeln für die Tetraederirrationalität
\[
y = \vartheta(\varrho)
\]
wäre, die Wurzeln jeder biquadratischen Gleichung durch zweimaliges Aufschlagen der Tafel und sonst rationales Rechnen ermitteln.

\NextFolio{221}\GTheil{Dritter Theil.}{Systeme einzelner und simultaner Formen höheren Grades.}

\SecMark{Ueberschiebung von Systemen}\GSec{20}{\Example{85}Ueberschiebung von Systemen.}

\Art{196}{196}{196. Begriff des Systemes}\textit{Begriff des Systemes.} Wenn wir eine Anzahl symbolischer Ausdrücke in ihrer Gesammtheit bezeichnen wollen, so werden wir dasselbe kurz mit dem Namen \glqq System von Formen\grqq{} belegen. Der Begriff eines Formensystems ist damit in seinen weitesten Grenzen gegeben. Die Formen desselben können einzelne symbolische Producte sein mit oder ohne Zahlenfactoren. Sie können aber auch ganze Aggregate symbolischer Producte repräsentiren; nur wollen wir in diesem Falle voraussetzen, dass alle Glieder des Aggregates die gleiche Anzahl von Symbolen der etwa auftretenden Formen enthalten. Das ganze System kann \gesperrt{alle} Covarianten und Invarianten eines simultanen Systems binärer Formen $f_1, f_2, f_3 \ldots f_n$ umfassen; es kann sich aber auch auf irgend eine durch gewisse Eigenschaften definirte Gruppe derselben beschränken. Dabei ist nicht nothwendig, dass \gesperrt{alle} Co- und Invarianten eines solchen Systems von einander unabhängig sind; doch werden wir im allgemeinen wenigstens die Annahme machen, dass keine eine \gesperrt{ganze} Function von andern Formen des Systemes ist.

\Art{197}{197}{197. Ueberschiebung zweier Systeme}\textit{Ueberschiebung zweier Systeme.} Denken wir uns nun zwei solche Formensysteme mit je einer endlichen Anzahl von Formen gegeben, einmal das System
\weq{I}{\overset{a_1}{A_1(x)}, \quad \overset{a_2}{A_2(x)}, \quad \overset{a_3}{A_3(x)} \ldots \overset{a_r}{A_r(x)},}
sodann ein zweites System
\weq{II}{\overset{b_1}{B_1(x)}, \quad \overset{b_2}{B_2(x)}, \quad \overset{b_3}{B_3(x)} \ldots \overset{b_s}{B_s(x)},}
wobei mit $A_i(x)$, $B_i(x)$ irgend welche symbolische Producte oder ganze Aggregate von solchen bezeichnet sind, und die darüber geschriebenen Zahlen $a_i$, $b_i$ ihren Grad in $x$ ausdrücken.

\Folio{222}Wir stellen uns die Aufgabe, beide Systeme übereinander zu schieben. Wie wir früher die Ueberschiebung zweier Formen dadurch bildeten, dass wir an dem Product derselben alle möglichen Faltungen des betreffenden Ueberschiebungsgrades ausführten, so werden wir auch jetzt eine Ueberschiebung der beiden Systeme erhalten, indem wir irgend ein Product aus den Formen des Systemes (I) mit einem Product von Formen des Systemes (II) falten.

Sei
\[
U = A_1{}^{\alpha_1} A_2{}^{\alpha_2} \ldots A_r{}^{\alpha_r}
\]
ein Product aus den Formen des ersten,
\[
V = B_1{}^{\beta_1} B_2{}^{\beta_2} \ldots B_s{}^{\beta_s}
\]
ein Product aus den Formen des zweiten Systemes, wobei die Exponenten $\alpha_i$, $\beta_i$ irgend welche ganze Zahlen, Null nicht ausgeschlossen, bedeuten.

Das Product $U$ ist in $x$ vom Grade
\[
a_1 \alpha_1 + a_2 \alpha_2 + \cdots a_r \alpha_r;
\]
das Product $V$ vom Grade
\[
b_1 \beta_1 + b_2 \beta_2 + \cdots b_s \beta_s.
\]
Um eine beliebige Ueberschiebung $(U, V)^{\nu}$ zu bilden, haben wir (vgl. Nr.~\XR{38}) das Product $U \cdot V$ auf alle möglichen Arten $\nu$mal zu falten und die erhaltene Summe von symbolischen Producten durch die Anzahl ihrer Glieder zu dividiren. Jedes dieser Glieder besitzt einmal die \gesperrt{alten}, von vornherein dem ganzen Aggregat gemeinschaftlichen Klammerfactoren, die ja an der Faltung nicht betheiligt sind, dann aber auch $\nu$ \gesperrt{neue} Klammerfactoren, in deren jedem ein Symbol des Systemes der $A_i(x)$ mit einem Symbol des Systemes der $B_i(x)$ verbunden ist; ausserdem enthalten diese Glieder im Allgemeinen noch Factoren \gesperrt{erster} Art. Ist der Grad eines Gliedes der Ueberschiebung in den Factoren erster Art aus dem Systeme (I) noch $\varrho$, und ebenso in den Factoren erster Art aus dem Systeme (II) noch $\sigma$, dann müssen für jedes Glied und damit auch für die ganze Ueberschiebung $(U, V)^{\nu}$ die Gleichungen bestehen:
\begin{gather*}
a_1 \alpha_1 + a_2 \alpha_2 + a_3 \alpha_3 \cdots + a_r \alpha_r = \varrho + \nu \tag{1}\\
b_1 \beta_1 + b_2 \beta_2 + b_3 \beta_3 \cdots + b_r \beta_r = \sigma + \nu. \tag{2}
\end{gather*}

Ist umgekehrt ein Zahlensystem $\alpha_i$, $\beta_i$, $\nu$ gegeben, das diese Gleichungen befriedigt, so können wir uns auch dazu eine Ueberschiebung der Producte $U$ und $V$ verschaffen. Denn durch die Exponenten $\alpha_i$ ist das Product $U$, durch die Exponenten $\beta_i$ das Product
\Folio{223}$V$ eindeutig bestimmt, und zwei solche Producte haben nur \gesperrt{Eine} Ueberschiebung vom Grade $\nu$.

\Art{198}{198}{198. Umgrenzung der zu betrachtenden Ueberschiebungen}\textit{Umgrenzung der zu betrachtenden Ueberschiebungen.} Die beiden Systeme können natürlich auf diese Weise zu unzähligen Ueberschiebungen Veranlassung geben. Denn die beiden Gleichungen (1) und (2) sind lineare diophantische Gleichungen mit den Unbekannten $\alpha_i$, $\beta_i$, $\nu$, und zwar solche (vgl. Bd.\ I, Nr.~187), die immer positive ganzzahlige Lösungen besitzen. Jeder Ueberschiebung entspricht aber eine solche Lösung, und umgekehrt sahen wir soeben, gehört jeder positiven ganzzahligen Lösung eine und nur eine Ueberschiebung zu. Von dieser unendlich grossen Anzahl von Ueberschiebungen interessiren uns aber nun jene, durch welche wesentlich neue Formen entstehen. Es werden nämlich wie früher bei der Systembildung einfacher Formen die Ueberschiebungen in zwei Gruppen zu theilen sein: in eine erste Gruppe von Ueberschiebungen, bei denen die Faltung des Productes $U \cdot V$ kein zerfallendes Glied liefert, und in eine zweite, welche solche Glieder enthalten. Hierbei nennen wir \gesperrt{ein Glied} $G$ \gesperrt{ein zerfallendes}, wenn man dasselbe in zwei Theile $G_1$ und $G_2$ spalten kann, von denen der eine, also auch der andere, ein Glied einer früheren, niedrigeren Ueberschiebung ist, oder auch ein Product ursprünglicher Formen. Die Ueberschiebungen der zweiten Gruppe aber können keine wesentlich \gesperrt{neuen} Formen liefern, da sich ja nach den allgemeinen Sätzen in \S~3 jede solche Ueberschiebung durch dieses Glied und niedrigere Ueberschiebungen, also durch Bekanntes ausdrücken lässt. (Siehe als Beisp. etwa Nr.~\XR{211}.) Wir beschränken uns also auf das Studium der ersten Ueberschiebungsgruppe, deren Formen wir in diesem Paragraphen mit $C_i$ bezeichnen werden. Von diesen Formen werden wir in der Folge \gesperrt{vier} Lehrsätze aufstellen, mit deren Hilfe die Endlichkeit des Formensystems einer binären Form sich einfach beweisen lässt. Hiebei bezeichnen wir als Form $C_i$ nur ein einziges übrigens willkürliches Glied der betreffenden Ueberschiebung, die nach unsern allgemeinen Ueberschiebungssätzen durch ein solches Glied vollständig definirt ist.

\Art{199}{199}{199. Erster Lehrsatz:}\textit{Erster Lehrsatz:} \glqq \gesperrt{Ist das System der Formen} $A_i$ \gesperrt{sowohl als auch das System der Formen} $B_i$ \gesperrt{ein endliches, so ist auch das durch Ueberschiebung entstandene System der Formen} $C_i$ \gesperrt{endlich}.\grqq{}

Der Beweis wird mit Hilfe des im ersten Bande dieser Vorlesungen \S~15 bewiesenen Satzes erbracht, wonach ein simultanes System linearer diophantischer Gleichungen nur eine \gesperrt{endliche Zahl einfacher} Lösungen besitzt. Wir sahen nämlich soeben, dass jeder
\Folio{224}Lösung der beiden diophantischen Gleichungen (1) und (2) Nr.~\XR{197} eine und nur eine Ueberschiebung entspricht. Können wir also zeigen, dass jeder \gesperrt{zusammengesetzten} Lösung eine Ueberschiebung mit zerfallenden Gliedern zugehört und umgekehrt, dann können die Ueberschiebungen mit nicht zerfallenden Gliedern, also unsere Formen $C_i$, nur den einfachen Lösungen entsprechen. Diese sind aber nur in endlicher Zahl vorhanden, also auch die Formen $C_i$.

Angenommen aber, die Ueberschiebung $(U, V)^{\nu}$ enthalte ein Glied
\[
G = G_1 \cdot G_2,
\]
wobei $G_1$ und $G_2$ Glieder niedrigerer Ueberschiebungen vom Grade $\nu_1$ bezw. $\nu_2$ sind, so dass $\nu = \nu_1 + \nu_2$, dann lässt sich zu jedem der beiden Glieder je eine Lösung $L_1 = (\alpha_i^{(1)}, \beta_i^{(1)}, \nu_1)$, beziehungsweise $L_2 = (\alpha_i^{(2)}, \beta_i^{(2)}, \nu_2)$ angeben, welche diese niedrigeren Ueberschiebungen völlig bestimmen. Dabei ist alsdann, wenn $L = (\alpha_i, \beta_i, \nu)$ die Lösung ist, durch welche die Ueberschiebung mit dem Gliede $G = G_1 \cdot G_2$ erhalten wurde:
\[
\begin{aligned}
\nu &= \nu_1 + \nu_2 \\
\alpha_i &= a_i^{(1)} + \alpha_i^{(2)} \\
\beta_i &= \beta_i^{(1)} + \beta_i^{(2)},
\end{aligned}
\]
d.\,h. die Lösung $L$ lässt sich zusammensetzen aus den Lösungen $L_1$ und $L_2$. Umgekehrt: Entsprechen den Lösungen $L_1$ und $L_2$ bezw. die Ueberschiebungen $(U_1, V_1)^{\nu_1}$ und $(U_2, V_2)^{\nu_2}$, so entspricht der zusammengesetzten Lösung $L = L_1 + L_2$ nothwendig die Ueberschiebung:
\[
(U_1 U_2, \ V_1 V_2)^{\nu_1+\nu_2}
\]
und diese enthält zerfallende Glieder. Denn unter den Gliedern, die aus dem Producte
\[
U_1\, U_2\, V_1\, V_2
\]
hervorgehen, indem man dasselbe auf \gesperrt{alle möglichen} Arten $(\nu_1+\nu_2)$-mal faltet, treten auch Producte von Gliedern auf, die entstehen, wenn man erst $U_1 V_1$ $\nu_1$-mal und dann $U_2 V_2$ $\nu_2$-mal faltet, die also Glieder der niedrigeren Ueberschiebungen
\[
(U_1, V_1)^{\nu_1} \text{ und } (U_2, V_2)^{\nu_2}
\]
darstellen. Es können also in der That die Ueberschiebungen \gesperrt{ohne} zerfallende Glieder nur den \gesperrt{einfachen} Lösungen entsprechen, und deren Anzahl ist eine endliche.

\Art{200}{200}{200. Definition eines vollständigen Systemes}\textit{Definition eines \Example{89}vollständigen Systemes.} Wir nennen nun ein System von Formen $A_i$ \gesperrt{ein vollständiges}, sobald aus einer einzelnen Form oder einem Producte derselben durch Faltung keine wesentlich neue Form entstehen kann, sondern immer nur Formen, welche ganze rationale Functionen der $A_i$ sind.

\Folio{225}Solche vollständige Systeme sind die bereits früher aufgestellten
Systeme der Form zweiter, dritter oder vierter Ordnung. Jede
Ueberschiebung $(U,\ U')^\nu$ zweier Producte $U$ und $U'$ der Formen
$A_i$ ist also darstellbar in der Form
\[ (U,\ U')^\nu = F(A_1,\ A_2,\ \ldots\ A_r) = F(A_i), \]
wo $F$ eine ganze rationale Function der Formen $A_i$ bedeutet. So ist
z.\,B. für die Form vierter Ordnung
\[ (f^{\alpha_1}\cdot \Delta^{\alpha_2}\cdot t^{\alpha_3}\cdot i^{\alpha_4}\cdot j^{\alpha_5},\ \ f^{\beta_1}\cdot \Delta^{\beta_2}\cdot t^{\beta_3}\cdot i^{\beta_4}\cdot j^{\beta_5})^\nu = F(f,\ \Delta,\ t,\ i,\ j). \]

\Art{201}{201}{201. Zweiter Lehrsatz}\textit{Zweiter Lehrsatz.} Sind die Systeme $(A)$ und $(B)$
vollständige Formensysteme mit den Formen
\begin{gather*}
A_1,\ A_2,\ A_3,\ \ldots\ A_r \tag{I}\\
B_1,\ B_2,\ B_3,\ \ldots\ B_s, \tag{II}
\end{gather*}
gelten also für diese die Bedingungen
\begin{gather*}
(U,\ U')^\nu = F(A_i) \tag{1}\\
(V,\ V')^\nu = \Phi(B_i), \tag{2}
\end{gather*}
dann führt wiederum die Ueberschiebung derselben auf ein drittes
System selbstständiger Formen
\weq{III}{ C_1,\ C_2,\ C_3,\ \ldots\ C_p, }
zu welchem selbstverständlich als \gesperrt{nullte} Ueberschiebungen auch die
Formen der beiden ersten Systeme gehören.

Von diesem System können wir behaupten:
\begin{quote}
\glqq Das System der Formen $C_i$ ist ein vollständiges, sobald die
ursprünglichen Systeme $(A)$ und $(B)$, aus denen dasselbe durch
Ueberschiebung entstanden ist, vollständig sind.\grqq{}
\end{quote}

Unsere Aufgabe besteht darin, den Nachweis zu führen, dass auch
für das System der Formen $C_i$, wie für die beiden ursprünglichen
Systeme, die Gleichung besteht
\weq{3}{ (\Gamma,\ \Gamma')^\nu = \Psi(C_i), }
wenn $\Gamma$ und $\Gamma'$ beliebige Producte der $C_i$ sind.

Nun entsteht jede dieser Ueberschiebungen (3) durch Faltung der
in $\Gamma$ enthaltenen Formen $C_i$ mit jenen, die sich in $\Gamma'$
befinden. Diese Formen $C_i$ sind aber aus Producten $U_i$ der Formen
$A_i$ durch Faltung mit Producten $V_i$ der Formen $B_i$ hervorgegangen.
Also kann man sich auch die Form $\Psi$ direct durch Faltung eines
Productes $U\cdot V$ entstanden denken, wobei einmal Faltungen an den
Factoren $A_i$ von $U$, sodann Faltungen an den Factoren $B_i$ von $V$
und endlich Faltungen der Factoren $A_i$ mit Factoren $B_i$ auszuführen
sind. Bezeichnen wir das durch Faltungen der ersten Art aus $U$
entstehende Product mit $\overline U$, das durch Faltungen der zweiten
Art aus $V$ entstehende mit
\Folio{226}$\overline V$, dann entsteht $\Psi$ aus dem Producte $\overline U\cdot\overline V$
durch Faltungen der dritten Art, und kann somit als Glied der
Ueberschiebung
\[ (\overline U,\ \overline V)^\varrho,\quad \varrho \leqq \nu, \]
angesehen werden. Daher lässt sich $\Psi$ durch diese und niedrigere
Ueberschiebungen dieser Art nach \S~3 Nr.~\XR{44} darstellen, d.\,h. es ist
\[ (\Gamma,\ \Gamma')^\nu = \sum (\overline U,\ \overline V)^{\varrho_i}. \]

Da aber $\overline U$ durch Faltung von Formen $A_i$, $\overline V$ durch Faltung
von Formen $B_i$ entstanden ist, so kann nach Voraussetzung
\weq{4}{ \left.\begin{aligned} \overline U &= \sum (U'',\ U')^\nu = F(A_i) \\ \overline V &= \sum (V'',\ V')^\mu = \Phi(B_i) \end{aligned}\right\} }
gesetzt werden, und demnach ist
\[ (\Gamma,\ \Gamma')^\nu = \sum \big(F(A_i),\ \Phi(B_i)\big)^{\varrho_i}; \]
weil aber die Functionen $F$ und $\Phi$ rational und ganz in den
Formen $A_i$ bezw. $B_i$ sind, also
\[
\begin{aligned}
F &= \sum A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_r^{\alpha_r} = \sum U\\
\Phi &= \sum B_1^{\beta_1} B_2^{\beta_2} \ldots B_s^{\beta_s} = \sum V,
\end{aligned}
\]
und weil die Ueberschiebung von Summen gleich der Summe der
Ueberschiebungen ihrer Posten ist, so wird endlich
\weq{5}{ (\Gamma,\ \Gamma')^\nu = \sum (U,\ V)^{\varrho_i}. }

Die Ueberschiebungen $(U,\ V)^{\varrho_i}$ sind aber nun entweder
Ueberschiebungen der ersten Gruppe, d.\,h. (vergl. Nr.~\XR{198}) sie enthalten
keine zerfallenden Glieder und wir können sie direct durch die Formen
$C_i$ ersetzen, oder aber sie enthalten zerfallende Glieder
$G_i = G_1\cdot G_2$; dann ersetzen wir sie zunächst nach Nr.~\XR{44} durch
$G_1\cdot G_2$ plus Glieder \gesperrt{niedrigerer} Ueberschiebungen
$(U,\ V)^\lambda$, wo $\lambda < \varrho_i$. Gleichzeitig führen wir alsdann
auch für die Factoren $G_1$ wie $G_2$ die ihnen einzeln entsprechenden
niedrigeren Ueberschiebungen nach demselben Satze Nr.~\XR{44} ein. Damit
ist eine erste Reduction der rechten Seite der Gleichung hergestellt.
Diese Reduction werden wir nöthigenfalls so lange fortsetzen, bis nur
mehr nullte Ueberschiebungen, d.\,i. Producte der $C_i$ auftreten. Die
rechte Seite der letzten Gleichung lässt sich also in der That auf
eine Function der Formen $C_i$ successive reduciren und die
Behauptung:
\[ (\Gamma,\ \Gamma)^\nu = \Psi(C_i) \]
ist sonach erwiesen.

\NextFolio{227}\Art{202}{202}{202. Definition relativ vollständiger Systeme}\textit{Definition \Example{74}relativ vollständiger Systeme.} Es kann nun
aber auch der Fall eintreten, dass durch Faltung des Productes $U$
der Formen $A_i$, die einem bestimmten Systeme (I) angehören, Formen
$\overline U$ entstehen, welche der Gleichung
\weq{1}{ \overline U = F(A_i) + \sum G\cdot W }
genügen. Dabei ist $F(A_i)$ wieder eine ganze rationale Function
der $A_i$, $\sum G\cdot W$ aber ein Aggregat von symbolischen Producten,
deren jedes mindestens einen aus mehreren von vornherein bezeichneten
Klammerfactoren $G$ (oder auch ein Product solcher) zum Factor
besitzt. Diese Gruppe von Klammerfactoren $G$ nennen wir \glqq
Moduln\grqq{} (vergl. Nr.~\XR{43}) des Formensystemes $(A)$, und sagen
alsdann:
\begin{quote}
\glqq Das Formensystem $(A)$ ist relativ vollständig in Bezug auf
die Moduln $G$.\grqq{}
\end{quote}

Wir drücken dies durch die Gleichung (1) aus oder auch durch die
Congruenz:
\weq{2}{ \overline U \equiv F(A_i)\ \mathrm{mod.}\ G. }
So bilden z.\,B. im Formensystem der Form vierter Ordnung $f=a_x^4$
die Formen
\[
\begin{aligned}
f &= a_x^4, & t &= (ab)^2(ca)a_xb_x^2c_x^3\\
\Delta &= (ab)^2 a_x^2 b_x^2, & j &= (ab)^2(bc)^2(ca)^2
\end{aligned}
\]
für sich ein relativ vollständiges System \Example{54}modulo $(ab)^4$, insofern
alle aus dem Product
\[ f^\lambda\cdot \Delta^\mu\cdot t^\nu\cdot j^\sigma = \Gamma \]
durch Faltung entstehenden Formen ganze Functionen dieser vier
Formen sind bis auf Glieder mit dem Factor $(ab)^4$. Wir drücken
dies aus durch
\[ \overline\Gamma = (\Gamma,\ \Gamma')^\nu = F(f,\ \Delta,\ t,\ j) + \sum (ab)^4 W, \]
oder\GNoteText{Es dürfte hiebei die selbstverständliche Bemerkung erlaubt sein, dass, wenn $i=(ab)^4$ identisch null ist, dieses relativ vollständige System zu einem absolut vollständigen wird. (Vergl. auch Nr.~\XR{209}.)}
\[ \overline\Gamma = (\Gamma,\ \Gamma')^\nu \equiv F(f,\ \Delta,\ t,\ j)\ \mathrm{mod.}\ (ab)^4.\GMark \]

\Art{203}{203}{203. Dritter Lehrsatz}\textit{Dritter Lehrsatz.} Sind nun zwei Systeme $(A)$ und $(B)$
gegeben, deren jedes relativ vollständig mod. $G$ ist, dann können
wir wiederum durch Ueberschiebung derselben ein drittes System $(C)$
erhalten. Von diesem System gilt der Satz:
\begin{quote}
\glqq Das System der Formen $C_i$ ist relativ vollständig in Bezug
auf die Moduln $G$, sobald es auch die beiden ursprünglichen
\Folio{228}Systeme $(A)$ und $(B)$ sind, aus denen das System $(C)$ durch
Ueberschiebung entstanden ist.\grqq{}
\end{quote}

Wir haben wiederum, wenn $\Gamma$ und $\Gamma'$ zwei beliebige
Producte der Formen $C_i$ sind, die Richtigkeit der Gleichung:
\[ (\Gamma,\ \Gamma')^\nu = \Psi(C_i) + \sum W\cdot G, \]
nachzuweisen. Der Beweis gestaltet sich analog wie der des zweiten
Lehrsatzes. Zunächst schliessen wir ganz in derselben Weise wie
dort, dass sich die Form $(\Gamma,\ \Gamma')^\nu$ als Glied der
Ueberschiebung
\[ (\overline U,\ \overline V)^\varrho,\quad \varrho \leqq \nu, \]
darstellen lässt, wobei $\overline U$ und $\overline V$ Formen sind, die
aus $U$ resp. $V$ durch Faltung der Formen $A_i$ resp. $B_i$
entstehen. Es lässt sich demnach $(\Gamma,\ \Gamma')^\nu$ wiederum
durch eine Summe von Ueberschiebungen vom Typus $(\overline U,\ \overline V)^\varrho$
darstellen, so dass man hat
\[ (\Gamma,\ \Gamma')^\nu = \sum (\overline U,\ \overline V)^{\varrho_i}, \]

Nun ist aber nach Voraussetzung
\[
\begin{aligned}
\overline U &= F(A_i) + \sum G\cdot W\\
\overline V &= \Phi(B_i) + \sum G\cdot W',
\end{aligned}
\]
also wird
\[ (\Gamma,\ \Gamma')^\nu = \sum \big(F(A_i) + {\textstyle\sum} G\cdot W,\ \ \Phi(B_i)+{\textstyle\sum} G\cdot W'\big)^{\varrho_i}, \]
oder nach Nr.~\XR{32}, $(\beta)$
\[
\begin{aligned}
&= \sum \big(F(A_i),\ \Phi(B_i)\big)^{\varrho_i} + \sum \big(F(A_i),\ {\textstyle\sum} G\cdot W'\big)^{\varrho_i}\\
&\quad + \sum \big({\textstyle\sum} G\cdot W,\ \Phi(B_i)\big)^{\varrho_i} + \sum \big({\textstyle\sum} G\cdot W,\ {\textstyle\sum} G\cdot W'\big)^{\varrho_i}.
\end{aligned}
\]

Der erste Term rechts reducirt sich in derselben Weise wie früher
auf $\sum (U,\ V)^{\varrho_i}$; die übrigen Terme auf Formen, welche die
Moduln $G$, die ja als Klammerfactoren nicht gefaltet werden können,
zu Factoren haben. Daher können wir die letzte Gleichung schreiben
\[ (\Gamma,\ \Gamma')^\nu = \sum (U,\ V)^{\varrho_i} + \sum G\cdot Q. \]

Die Ueberschiebungen $(U,\ V)^{\varrho_i}$ führen aber entweder wieder
auf Formen $C_i$ oder sind Ueberschiebungen mit zerfallenden
Gliedern $G_i$ und wir können alsdann genau wie in Nr.~\XR{201} die
allmähliche Reduction auf Formen $C_i$ vornehmen. Also ist in der
That
\[ (\Gamma,\ \Gamma')^\nu \equiv \Psi(C_i)\ \mathrm{mod.}\ G. \]

\NextFolio{229}\Art{204}{204}{204. Vierter Lehrsatz}\textit{Vierter Lehrsatz.} Von den Moduln, in Bezug auf welche ein
erstes System $(A)$ relativ vollständig ist, können einige als Klammerfactoren
von Formen $B_i$ eines zweiten Systemes $(B)$ auftreten. Wir wollen diese
Moduln mit $H$, die übrigen des Systemes $(A)$ mit $G$ bezeichnen. Es möge
nun das System $(A)$ der Gleichung genügen:
\weq{1}{\overline U = F(A_i) + \sum H\cdot W + \sum G\cdot W'.}

Nehmen wir alsdann an, dass im System $(B)$, das wir gleichfalls relativ
vollständig mod. $G$ voraussetzen, zu jedem der Moduln $H$ eine
entsprechende Form $B_i$ vorhanden sei, die neben Factoren erster Art \gesperrt{nur} diesen Modul als Klammerfactor hat, dann genügt System $(B)$ immer noch der
Gleichung
\weq{2}{\overline V = \Phi(B_i) + \sum G\cdot W'',}
wobei allerdings unter den Klammerfactoren von $W''$ auch Moduln $H$
vorhanden sein können, die wir jedoch hier neben den Moduln $G$ nicht
weiter hervorheben wollen.

Durch Ueberschiebung beider Systeme $(A)$ und $(B)$ entsteht ein drittes
System $(C)$. Von ihm gilt der Satz:
\begin{quote}
\glqq Genügt das System $(A)$ der Gleichung (1), das System $(B)$ aber, das
je eine Covariante besitzen möge, die je einem Modul $H$ von $(A)$
entspricht, der Gleichung (2), so genügt auch das System $(C)$ der
Gleichung
\[ (\Gamma,\ \Gamma')^\nu = F(C_i) + \sum G\cdot W''', \]
d.\,h. es ist relativ vollständig modulo $G$.\grqq{}
\end{quote}

Ehe ich den Beweis antrete, will ich den Fall durch ein Beispiel
illustriren. Im System der Form $f=a_x^6$ bilden, wie wir demnächst sehen
werden, die drei Formen
\[ f = a_x^6,\quad H = (ab)^2 a_x^2 b_x^2,\quad t = (ab)^2(ca) a_x^3 b_x^4 c_x^5 \]
für sich ein in Bezug auf die beiden Moduln $(ab)^4$ und $(ab)^6$ relativ
vollständiges System $(A)$, d.\,h. es ist:
\[ \overline U = F(f,\ H,\ t) + \sum (ab)^4\cdot W + \sum (ab)^6\cdot W'. \]

Stellen wir diesem System $(A)$ das volle System $(B)$ der biquadratischen
Covariante $k=(f,f)^4=(ab)^4a_x^2b_x^2$ von $f$ gegenüber
\weq{B}{\left.\begin{aligned}
B_1&=k, & B_2&=(k,\ k)^2, & B_3&=(k,\ k)^4\\
B_4&=(k,\ (k,\ k)^2), & B_5&=((k,\ k)^2,\ k)^2
\end{aligned}\right\},}
so ist dasselbe gerade ein System mit einer Form (nämlich der Grundform
$B_1=k$ selbst), die den Modul $(ab)^4$ besitzt, und das im übrigen,
\Folio{230}wie der nächste Paragraph schon lehren wird, relativ vollständig ist
modulo $(ab)^6$. Durch Ueberschiebung beider Systeme entsteht das System
$(C)$, welches der Gleichung genügt:
\[ (\Gamma,\ \Gamma')^\nu = F(C_i) + \sum (ab)^6\cdot W'''. \]

Wir werden sehen, dass dieses System $(C)$ zusammen mit der Invariante
$(ab)^6$ selbst, gerade das \gesperrt{volle} System von $f=a_x^6$ bildet.

Der Beweis unseres Satzes gestaltet sich nun wie die beiden
vorhergehenden. Es ist wiederum zunächst:
\[
\begin{aligned}
(\Gamma,\ \Gamma')^\nu &= \sum (\overline U,\ \overline V)^{\varrho_i}, \quad \varrho_i \leqq \nu\\
&= \sum \bigl(F(A_i) + {\textstyle\sum} H\cdot W + {\textstyle\sum} G\cdot W',\ \ \Phi(B_i) + {\textstyle\sum} G\cdot W''\bigr)^{\varrho_i},
\end{aligned}
\]
oder:
\weq{3}{(\Gamma,\ \Gamma')^\nu = \sum \bigl(F(A_i),\ \Phi(B_i)\bigr)^{\varrho_i} + \sum \bigl(H\cdot W,\ \Phi(B_i)\bigr)^{\varrho_i} + \sum G\cdot Q.}

Hierin führt der erste Term rechts in bekannter Weise auf Formen $C_i$;
der dritte besitzt nur Formen, welche Moduln $G$ zu Factoren haben. Es
erübrigt also nur die Discussion des zweiten Termes. Nun kann $H\cdot W$
als Glied der Ueberschiebung $(B_i,\ U_1)^\lambda$ erhalten werden, eben
weil der Modul $H$ auch einer Form $B_i$ als Klammerfactor angehört
(vergl. Nr.~\XR{45}), und lässt sich folglich durch solche Ueberschiebungen
darstellen. Man kann daher statt des zweiten Termes auch schreiben:
\[ \sum \sum \bigl((B_i,\ \overline U_1)^{\lambda_k},\ \Phi(B_i)\bigr)^{\varrho_i}. \]

Die Glieder dieser Ueberschiebungen entstehen durch Faltung aus Producten
\[ B_i \cdot \overline U_1 \cdot \Phi(B_i), \]
also aus Producten, die eine Form $B_i$ mehr als das ursprüngliche $\overline V$ und demnach eine Form $A_i$ \gesperrt{weniger} als das ursprüngliche Product
$\overline U$ in der Gleichung $(\Gamma,\ \Gamma')^\nu = \sum (\overline U,\ \overline V)^{\varrho_i}$ enthalten. Ersetzen wir nun das gegenüber $\overline U$
reducirte Product $\overline U_1$ durch seinen Werth $F_1(A_i) + \sum H\cdot
W_1 + \sum G\cdot W_1'$, wobei in jedem dieser drei Terme \gesperrt{eine} Form $A_i$
weniger betheiligt ist als in (1), so gelangen wir genau durch dieselben
Schlüsse wie bisher zu einer abermaligen Reduction des zweiten Termes in
(3), indem derselbe hiedurch auf Producte zurückgeführt wird, die aus
\[ B_k \cdot B_i \cdot \overline U_2 \cdot \Phi(B_i) \]
durch Faltung entstehen. Hierin besitzt das Product $\overline U_2$ abermals
einen Factor $A_i$ weniger als $\overline U$. Durch fortgesetzte Wiederholung
dieses Verfahrens wird schliesslich der Ausdruck
\[ \FolioM{231}\sum \bigl(H\cdot W,\ \Phi(B_i)\bigr)^{\varrho_i} \]
in (3) auf eine Summe von symbolischen Producten reducirt, die nur mehr
durch Faltung von Producten der $B$, also durch Faltung einer Grösse
$\overline V$ entstehen. Dies liefert aber nach (2):
\[ \overline V = \Phi(B_i) + \sum G\cdot W'', \]
oder, weil die Formen $B_i$ zu den Formen $C_i$ gehören:
\[ \overline V = \Phi(C_i) + \sum G\cdot W''. \]

Somit ist auch dieser Term $\equiv \Phi(C_i)$ mod. $G$ und damit die
ganze rechte Seite der Gleichung (3), was zu beweisen war.

\SecMark{Beweis für die Endlichkeit des Formensystems einer binären Form}\GSec{21}{Beweis für die \Example{22}Endlichkeit des Formensystems einer binären Form.}

\Art{205}{205}{205. Gedankengang des Beweises}\textit{Gedankengang des Beweises.} Der soeben bewiesene Satz
bildet nun die Grundlage des von Gordan zum ersten Male im 69. Bande des
Borchardt'schen Journals bewiesenen Fundamentalsatzes:
\begin{quote}
\glqq Jede binäre Form besitzt ein endliches System von Covarianten,
durch welche sich alle unendlich vielen übrigen rational und ganz
darstellen lassen.\grqq{}
\end{quote}

Ehe wir hier zum Beweise schreiten, will ich versuchen, dessen
Gedankengang klar zu legen.

Denken wir uns sämmtliche Covarianten von $f=a_x^n$ gefunden und in den
Symbolen $a,\ b,\ c\ldots$ der Form $f$ dargestellt. Jedes dieser
symbolischen Producte können wir nach § 1, Nr.~\XR{11} so umformen, dass die
in ihm zumeist auftretende Potenz eines Klammerfactors, etwa des
Factors $(ab)$, eine \gesperrt{gerade} ist. Ist dann $g$ die grösste in
$\tfrac{n}{2}$ enthaltene ganze Zahl, so können wir sämmtliche
Covarianten von $f$ in folgende $g$ Klassen eintheilen, wobei die
späteren Klassen alle Covarianten der früheren umfassen. Die erste
Klasse enthält alle Covarianten mit dem zumeist auftretenden
Klammerfactor $(ab)^0$; wir bezeichnen sie als System $(A^{(0)})$ und
erkennen, dass es nur aus der Originalform $f=a_x^n$ allein bestehen
kann.

Die zweite Klasse enthält alle Covarianten, deren zumeist auftretender
Klammerfactor höchstens $(ab)^2$ ist; wir bezeichnen sie als System
$(A^{(1)})$.

Das System $(A^{(2)})$ wird sodann alle Covarianten umfassen, deren
zumeist auftretender Klammerfactor höchstens $(ab)^4$ ist etc., und
endlich das System $(A^{(g)})$ alle Covarianten von $f$ überhaupt, da ja
keine
\Folio{232}Covariante einen höheren Klammerfactor als $(ab)^{2g}$ besitzen kann,
insoferne eben $2g=n$, oder $n-1$ ist. \gesperrt{Jedes solche System}
$(A^{(k)})$ \gesperrt{ist relativ vollständig in Bezug auf den Modul} $(ab)^{2k+2}$,
\gesperrt{und alle höheren Potenzen von} $(ab)$. Denn durch Faltung eines
Productes von Formen $A_i^{(k)}$ können nur symbolische Producte
entstehen, deren zumeist auftretender Klammerfactor $(ab)^{2\varrho}$,
$\varrho \leqq k$, ist, und symbolische Producte mit dem Factor
$(ab)^{2\varrho}$, $\varrho > k$.

Da nun aber das System $(A^{(k)})$ \gesperrt{sämmtliche} Covarianten enthalten
soll, deren zumeist auftretender Klammerfactor höchstens $(ab)^{2k}$
ist, so kann die erste Sorte von Producten nur wieder auf Formen
$A_i^{(k)}$ führen, und es ist demnach in der That:
\[ \overline U^{(k)} \equiv F(A_i^{(k)}) \ \text{mod. } (ab)^{2k+2},\ (ab)^{2k+4}\ \text{etc.,} \]
und insbesondere
\[ \overline U^{(g)} \equiv F(A_i^{(g)}) \ \text{mod. } (ab)^{2g+1}, \]
wobei $(A^{(g)})$ das volle System von $f=a_x^n$.\GNote{\textit{Beispiel.} Bei Formen vierter Ordnung besteht das System
$(A^{(0)})$ aus der Form
\[ f = a_x^4; \]
das System $(A^{(1)})$ aus den Formen:
\[ f,\ \Delta,\ t,\ j; \]
das System $(A^{(2)})$ aus den Formen:
\[ f,\ \Delta,\ t,\ j,\ i, \]
und es ist:
\[
\begin{aligned}
\overline U^{(0)} &\equiv F(f) + \sum (ab)^2\cdot W\\
\overline U^{(1)} &\equiv F(f,\ \Delta,\ t,\ j) + \sum (ab)^4\cdot W \qquad\text{(vergl. Nr.~\XR{202})}\\
\overline U^{(2)} &\equiv F(f,\ \Delta,\ t,\ j,\ i).
\end{aligned}
\]
}

Hiebei ist das erste System $(A^{(0)})$ endlich; denn es besteht aus der
Form $f$ allein. Gelingt es uns nun durch Ueberschiebung des Systemes
$(A^{(0)})$ mit einem andern gleichfalls endlichen Systeme $(B^{(0)})$
das System $(A^{(1)})$ zu erhalten, und weiter durch Ueberschiebung des
Systemes $(A^{(1)})$, das nun nothwendig nach Nr.~\XR{199} gleichfalls
endlich ist, mit einem endlichen System $(B^{(1)})$ das System
$(A^{(2)})$ zu erzeugen etc. etc., so ist der Beweis der Endlichkeit
geliefert. Solche brauchbare Systeme $(B^{(k)})$ liefert aber sofort der
bereits in Nr.~\XR{43} geschilderte Process, und ich gehe nun dazu über,
diese \gesperrt{Bildsysteme} aufzustellen.

\Art{206}{206}{206. Aufstellung der Bildsysteme (B\^{}(k))}\textit{Aufstellung der Bildsysteme $(B^{(k)})$.} Es sei $A_i^{(k)}$
irgend eine Form des Systemes $(A^{(k)})$; sie sei durch eine gewisse
Anzahl Faltungen
\Folio{233}aus einer Potenz $f^\varrho = a_x^n \cdot b_x^n \cdot c_x^n \cdots r_x^n$ gewonnen worden. Nehmen
wir nun \gesperrt{genau dieselben} Faltungen an der $\varrho^{\mathrm{ten}}$ Potenz der Covariante
$\varphi = (ab)^{2k+2} a_x^{n-2k-2} b_x^{n-2k-2}$ vor, was (vergl. Nr.~\XR{43}) auf mehrere
Weisen möglich ist, so entsteht wiederum eine Covariante von $f$, die
wir mit $B_i^{(k)}$ bezeichnen. Wir sagen: die Form $B_i^{(k)}$ ist nach dem
\gesperrt{Modell} $A_i^{(k)}$ aus der Covariante $\varphi = (f,f)^{2k+2}$ gebildet worden. Auf
dieselbe Weise können wir nach jeder Form des Systemes $(A^{(k)})$ ein
Bild herstellen, so lange der Grad der Covariante $\varphi$ grösser oder
gleich $n$ ist, und wir nennen alsdann die Gesammtheit dieser Formen
\gesperrt{ein System} $(B^{(k)})$. Nur wenn der Grad $2n - 4k - 4$ dieser Form
$\varphi$ kleiner wird als $n$, kann diese Operation unausführbar werden, da
alsdann $\varphi^\varrho$ möglicher Weise nicht mehr die nöthige Anzahl Factoren
erster Art besitzt, durch deren Faltung das Bild $B_i^{(k)}$ nach dem Muster
von $A_i^{(k)}$ entstehen soll. In diesem Falle aber nehmen wir alsdann
die vollen Systeme der Formen niedrigerer Ordnung, also der Formen
$(n-1)^{\mathrm{ten}}$, $(n-2)^{\mathrm{ten}}$ etc. Grades zum Muster für die Bildung des
Systemes $(B^{(k)})$. Da wir die Endlichkeit des Systemes einer Form
$n^{\mathrm{ter}}$ Ordnung beweisen wollen, so dürfen wir die vollen Systeme der
Formen niedrigerer Ordnung als endliche annehmen, wie wir dies ja
auch in der That bei Formen ersten bis vierten Grades gesehen haben.

Um zu wiederholen: Ist $k \leqq \frac{n}{4} - 1$, so stellen wir das System
$(B^{(k)})$ nach dem Modelle der vorhin Nr.~\XR{205} definirten Systeme $(A^{(k)})$
an der Form $\varphi = (f,f)^{2k+2}$ her. Alle spätern Systeme $(B^{(k)})$ haben
die vollen Systeme $(\overline{A}^{(k)})$ der Formen niedrigeren Grades zum Muster,
die wir als endliche Systeme voraussetzen. Die Systeme $(A^{(k)})$ von
$k = 0$ bis $k \leqq \frac{n}{4} - 1$ genügen, wie wir in Nr.~\XR{205} gesehen, der
Congruenz:
\weq{1}{\overline{U}^{(k)} \equiv F(A_i^{(k)}) \ \mathrm{mod.}\ (ab)^{2k+2},\ (ab)^{2k+4},\ \text{etc.};}
die späteren Systeme $(\overline{A}^{(k)})$ aber, als \gesperrt{endliche} Systeme, der Gleichung
\weq{2}{\overline{U}^{(k)} = F(\bar A_i^{(k)}).}

\Art{207}{207}{207. Eigenschaft der Bildsysteme (B\^{}(k))}\textit{Eigenschaft der Bildsysteme $(B^{(k)})$.} Während so die Modellsysteme, wenn sie nicht a priori endlich sind, der Congruenz (1) genügen, befriedigen sämmtliche Bildsysteme die Congruenz:
\weq{3}{\overline{U}^{k} \equiv F(A_i^{(k)}) \ \mathrm{mod.}\ (ab)^{2k+4},\ (ab)^{2k+6} \ldots}

Dies erkennt man für die Systeme $(B^{(k)})$, $k > \frac{n}{4} - 1$, unmittelbar.
Denn ihre Modellsysteme genügen der Gleichung (2), d.\,h. zwischen
\Folio{234}den Formen des Systemes und einer Form $\overline{U}^{(k)}$, die aus ihnen durch
Faltung entsteht, besteht die Relation:
\[
\overline{U}^{(k)} - F(A_i^{(k)}) = 0.
\]
Jedes Bild derselben ausgeführt an $\varphi = (f,f)^{2k+2}$ genügt alsdann
nach Nr.~\XR{43}, (3) der Relation:
\[
\overline{V}^{(k)} - F(B_i^{k}) \equiv 0 \ \mathrm{mod.}\ (ab)^{2k+4},
\]
d.\,h. es ist:
\[
\overline{V}^{(k)} \equiv F(B_i^{k}) \ \mathrm{mod.}\ (ab)^{2k+4}.
\]

Für die übrigen Systeme $(B^{(k)})$ von $k = 0$ bis $k \leqq \frac{n}{4} - 1$ ergiebt
 sich die Richtigkeit unserer Behauptung auf folgendem Wege.
Wir schreiben wieder die Congruenz (1), welcher ihre Modelle genügen,
in der Gleichungsform:
\weq{4}{\overline{U}^{(k)} - F(A_i^{(k)}) - \sum(ab)^{2k+2} W - \sum(ab)^{2k+4} W' - \cdots = 0,}
und erkennen in ihr eine Relation von symbolischen Producten, deren
Glieder sich weder gegenseitig aufheben, noch einzeln verschwinden.
Von einer solchen Relation haben wir in Nr.~\XR{43} gezeigt, dass ihr
Bild hergestellt an der Form $\varphi = (f,f)^{2k+2}$ sich darstellen lässt durch
symbolische Producte, die mindestens $(ab)^{2k+4}$ als Klammerfactor besitzen.

Nun ist das Bild von $\overline{U}^{(k)}$ die Form $\overline{V}^{(k)}$, das Bild von $F(A_i^{(k)})$
die Function $F(B_i^{(k)})$; dabei seien die Formen $B_i^{(k)}$, die ja auf verschiedene
 Arten nach dem Modell $A_i^{(k)}$ hergestellt werden können, so
gewählt, dass die Bilder des dritten Termes $\sum(ab)^{2k+2} W$, und auch
der späteren, die Form annehmen
\weq{5}{\sum(ab)^{2k+2}(aa_1)^{2k+2}\overline{W},\ \text{etc.};}
dies ist immer möglich, weil ebenso wie der dritte Term in (4) durch
mindestens $(2k+2)$-malige Faltung aus $f^\varrho = a_x^n b_x^n c_x^n \cdots r_x^n$, auch das
Bild durch mindestens $(2k+2)$-malige Faltung aus
\[
\varphi^\varrho = (ab)^{2k+2} a_x^{n-2k-2} b_x^{n-2k-2} \cdot (a_1 b_1)^{2k+2} a_{1x}^{n-2k-2} b_{1x}^{n-2k-2}
\]
entstehen muss. Allein alle symbolischen Producte, wie sie in der
Summe (5) auftreten, lassen sich durch andere Producte darstellen,
die mindestens den Factor $(ab)^{2k+4}$ besitzen, wie wir in Nr.~\XR{98} ausführlich
 gezeigt haben. Es ist also für $k \leqq \frac{n}{4} - 1$ zunächst:
\[
\FolioM{235}\begin{gathered}
\overline{V}^{(k)} - F(B_i^{(k)}) - \sum(ab)^{2k+2}(aa_1)^{2k+2}\overline{W} - \sum(ab)^{2k+4}(aa_1)^{2k+4}\overline{W}' \cdots \\
\equiv 0 \ \mathrm{mod.}\ (ab)^{2k+4},
\end{gathered}
\]
oder weil vom dritten Terme links incl. ab alle Producte den nämlichen
 Modul $(ab)^{2k+4}$ als Factor besitzen:
\[
\overline{V}^{(k)} \equiv F(B_i^{(k)}) \ \mathrm{mod.}\ (ab)^{2k+4},\ (ab)^{2k+6}\ \text{etc.}
\]

\Art{208}{208}{208. Rückblick}\textit{Rückblick.} Wir haben so die Gesammtheit aller Covarianten
von $f$ in doppelter Weise eingetheilt: Einmal in Systeme $(A^{(k)})$ relativ
vollständig modulo $(ab)^{2k+2}$, $(ab)^{2k+4}$, etc. Dann in Systeme $(B^{(k)})$,
welche die \gesperrt{gleiche Anzahl} von Formen enthalten, wie das
entsprechende Modell $(A^{(k)})$, welche ferner relativ vollständig sind
modulo $(ab)^{2k+4}$, $(ab)^{2k+6} \ldots$ etc., und welche endlich jedesmal mindestens
\gesperrt{eine} Form enthalten, die den niedrigsten Modul $(ab)^{2k+2}$ des Modellsystemes
 $A^{(k)}$ zum Factor hat. Denn $(B^{(k)})$ hat immer die jeweilige
Form $\varphi = (f,f)^{2k+2}$ als Originalform. Je zwei Systeme $(A^{(k)})$ und
$(B^{(k)})$ sind also gerade zwei Systeme, wie sie der vierte Lehrsatz
Nr.~\XR{204} voraussetzt und durch Ueberschiebung derselben entsteht
sonach ein relativ vollständiges Covariantensystem von $f$, das als
niedrigsten Modul den Modul $(ab)^{2k+4}$ besitzt, d.\,h. das System
$(A^{(k+1)})$ der Form $f$. Und darin liegt der Hauptschritt des Beweises für
den an die Spitze dieses Paragraphen gestellten Lehrsatzes.

\Art{209}{209}{209. Beweis der Endlichkeit des Formensystemes}\textit{Beweis der Endlichkeit des Formensystemes.} Nachdem wir
nun gesehen haben, wie durch die Hilfssysteme $(B^{(k)})$ aus einem Systeme $(A^{(k)})$ das nächst höhere System $(A^{(k+1)})$ vermittelst Ueberschiebung
erzeugt wird, erübrigt uns nur mehr, dass wir uns von der Endlichkeit
 der einzelnen relativ vollständigen Systeme $(A^{(k)})$ überzeugen.
Daraus folgt dann von selbst die Endlichkeit des Systemes $(A^{(g)})$,
d.\,i. des vollen Systemes von $f$. Nun besteht aber das System $(A^{(0)})$
aus der Form $f$ allein und demnach das Bildsystem $(B^{(0)})$ aus
$\varphi = (ab)^2 a_x^{n-2} b_x^{n-2}$ allein; durch ihre Ueberschiebungen entsteht das
System $(A^{(1)})$, das somit endlich ist, weil es die Systeme $(A^{(0)})$ und
$(B^{(0)})$ waren. Nach dem Muster $(A^{(1)})$ bilden wir $(B^{(1)})$; es enthält
dieselbe endliche Anzahl von Formen wie $(A^{(1)})$ und durch Ueberschiebung
 beider entsteht das endliche System $(A^{(2)})$ etc. etc. So gelangen
 wir schliesslich zum vollen System $(A^{(g)})$, von dem wir nun
erkennen, dass es in der That endlich sein muss. In diesem Systeme
$(A^{(g)})$ treten freilich im Allgemeinen noch viele überflüssige Formen
auf, d.\,h. solche, die sich rational und ganz durch die übrigen des
Systemes ausdrücken lassen. Dieselben zu erkennen bleibt immer eine
der Hauptaufgaben bei der wirklichen Systembildung. Sollte eine
\Folio{236}Form $f = a_x^n$ so beschaffen sein, dass $(f,f)^{2k+2+2\varrho}$, $\varrho = 1, 2, \ldots$
identisch verschwindet, dann bildet natürlich bereits das System
$(A^{(k+1)})$ das vollständige System von $f$. (Vergl. die Systeme der
regulären Körper \S~19).\GNote{Im 100. Bande des Crelle'schen Journals hat neuerdings auch Herr
\gesperrt{Mertens} einen Beweis für die Endlichkeit des Formensystems erbracht.
Indem er voraussetzt, dass das System $S$ der Form $p = a_x^n$ endlich
sei, bildet er zunächst das simultane System von $p$ und einer linearen
Form $\alpha_{1x}$. Mit Hilfe von diophantischen Gleichungen zeigt er, dass
dieses System eine \gesperrt{endliche} Anzahl von Formen $B$ enthält, welche
in den Coefficienten von $p$ und $\alpha_1$ vom \gesperrt{gleichen} Grade sind.
Nun identificirt er die Form $f = A_x^{n+1}$ mit $p \cdot \alpha_1 = p_x^n \cdot \alpha_{1x}$, indem
er $\alpha_1$ als den einen und $p_x^n$ als das Product $\alpha_{2x}\alpha_{3x}\cdots\alpha_{n+1,x}$ der
übrigen linearen Factoren von $f$ betrachtet.}

\SecMark{Das Formensystem der Form fünfter Ordnung}\GSec{22}{Das Formensystem der Form fünfter Ordnung.}

\Art{210}{210}{210. Aufstellung der Systeme (A\^{}(k)) und (B\^{}(k))}\textit{Aufstellung der Systeme $(A^{(k)})$ und $(B^{(k)})$.} Die eben entwickelte
 Theorie wollen wir nunmehr durch die Aufstellung des Formensystemes
 einer Form fünfter Ordnung erläutern. Das Formensystem
$A^{(0)}$ ist dargestellt durch die Form
\GTag{$(A^{(0)})$}{f = a_x^5;}
das Formensystem $(B^{(0)})$ durch die Form
\GTag{$(B^{(0)})$}{\varphi = (ab)^2 a_x^3 b_x^3 = (f,f)^2.}

Die Ueberschiebung beider Systeme liefert das System $(A^{(1)})$. Die
Formen dieses Systemes sind also enthalten in dem Ausdruck
\[
U = \left(f^\alpha,\ ((f,f)^2)^\beta\right)^\lambda.
\]

Es handelt sich nun zunächst darum, jene Ueberschiebungen auszuscheiden, welche zerfallende oder reducible Glieder enthalten. Hieher
gehören in erster Linie alle jene, für welche $\lambda > 1$ ist, welche Werthe
auch $\alpha > 0$, $\beta > 0$ haben mögen. Denn diese Ueberschiebungen enthalten
 Glieder mit den Klammerfactoren $(ab)^2 (ac)^2$. Solche symbolische
Producte sind aber bereits (nach Nr.~\XR{98}) $\equiv 0\ \mathrm{mod.}\ (ab)^4$.

$\lambda$ kann also nur den Werth 1 besitzen; in diesem Falle darf aber
wiederum $\alpha$ oder $\beta$ nicht grösser als 1 sein, da ja alsdann schon $f$
und $\varphi$ allein den zur \gesperrt{einmaligen} Faltung nöthigen Factor erster
Art liefern, während die übrigen Factoren $f$ und $\varphi$ nur multiplicativ
zum Faltungsglied hinzutreten und so dieses Glied zu einem zerfallenden
 Gliede machen würden.

Die einzige neue Form, welche sonach durch die Ueberschiebung
der Systeme $(A^{(0)})$ und $(B^{(0)})$ entsteht, ist die Form
\[
\FolioM{237}t = (f,\, (f,f)^2) = (ab)^2(ca)\, a_x^2 b_x^3 c_x^4
\]
und das System $(A^{(1)})$ besteht somit aus den drei Formen
\[
f,\ (f,f)^2,\ (f,\,(f,f)^2).
\]

Dies galt schon bei den Formen dritten und viertes Grades und
gilt auch noch bei höheren Formen. Für die regulären Körper ist
das System $(A^{(1)})$, abgesehen von einer Invariante, das volle System.

Nach diesem Modelle wäre nun an der Form
\[
i = (ab)^4 a_x b_x = (f,f)^4
\]
das System $(B^{(1)}) \equiv 0\ \mathrm{mod.}\  (ab)^5$ zu bilden. Da jedoch $i$ bereits eine
Form zweiter Ordnung ist, so muss man das System einer Form
$f = a_x^2$ zum Muster nehmen, das nur aus den Formen $a_x^2$ und $(ab)^2$
besteht. Demnach enthält $(B^{(1)})$ die beiden Formen
\GTag{$(B^{(1)})$}{i,\ (i,i)^2 = (ab)^4(cd)^4(ac)(bd) = A.}

Dieses System ist $\equiv 0\ \mathrm{mod.}\  (ab)^5$. Durch Ueberschiebung desselben
 mit $(A^{(1)})$ erhält man somit das vollständige System $(A^{(2)})$ der
Form $f = a_x^5$.

\Art{211}{211}{211. Ueberschiebung der Systeme (A\^{}(1)) und (B\^{}(1))}\textit{Ueberschiebung der Systeme $(A^{(1)})$ und $(B^{(1)})$.} Unsere nächste
Aufgabe besteht nun wiederum darin, aus den Ueberschiebungen
$(U,V)^\lambda$ jene auszuscheiden, welche zerfallende Glieder enthalten. Zu
dem Zwecke untersuchen wir zuerst die Ueberschiebungen einzelner
Formen aus beiden Systemen, sodann die Ueberschiebungen von Producten
 $U$ mit Producten $V$. Wir beginnen mit den Ueberschiebungen:
\[
(f^\mu,\, i^\varrho)^\lambda.
\]

Ist hier $\mu = 1$, so ergeben sich von $\lambda = 1$ bis $\lambda = 5$ Ueberschiebungen
 ohne zerfallende Glieder, nämlich die Formen
\[
(f,i),\ (f,i)^2,\ (f,i^2)^3,\ (f,i^2)^4,\ (f,i^3)^5,
\]
wovon man sich leicht überzeugt, wenn man das Product
\[
f \cdot i^\varrho
\]
bezw. 1, 2, 3, 4, 5-mal auf alle möglichen Arten faltet.

Bei sechsmaliger Faltung des Productes
\[
f^2 \cdot i^3 = c_x^5 \cdot d_x^5 \cdot (ab)^4 a_x b_x \cdot (a_1 b_1)^4 a_{1x} b_{1x} \cdot (a_2 b_2)^4 a_{2x} b_{2x}
\]
entstehen dagegen zerfallende Glieder; so z.\,B. wenn man die vier ersten
Factoren $c_x$ mit den vier Factoren $a_x b_x a_{1x} b_{1x}$, und zwei Factoren $d_x$
mit $a_{2x} b_{2x}$ faltet. Das so entstehende Glied der Ueberschiebung
$(f^2, i^3)^6$ ist nichts anderes als das Product zweier Glieder niedriger
Ueberschiebungen, nämlich der Ueberschiebungen
\[
(f, i^2)^4 \ \text{und}\ (f, i)^2.
\]

\Folio{238}Ganz ebenso zeigt man, dass die Ueberschiebungen
\[
(f^2, i^4)^7,\ (f^2, i^4)^8,\ (f^2, i^5)^9
\]
zerfallende Glieder enthalten. Dagegen liefert die Ueberschiebung
\[
(f^2, i^5)^{10},
\]
wie man leicht wieder durch den Faltungsprocess erkennt, keine zerfallenden
 Glieder; sie ist eine Invariante vom Grade 12 in den Coefficienten
 von $f$.

Wenn man nun weitere Potenzen von $i$ mit $f^3, f^4, \ldots$ etc. zur
Faltung bringt, so sieht man, dass immer Glieder hiebei gebildet
werden können, welche diese Invariante zum Factor haben. Wir erhalten
 sonach von dieser Seite aus keine neuen Formen mehr.

\textit{Die Ueberschiebungen $(\varphi^\mu, i^\varrho)^\lambda$.} Nicht zerfallende Glieder enthalten
 die Ueberschiebungen:
\[
(\varphi, i),\ (\varphi, i)^2,\ (\varphi, i^2)^3,\ (\varphi, i^2)^4,\ (\varphi, i^3)^5,\ (\varphi, i^3)^6,
\]
wie man wieder unmittelbar aus den entsprechenden Faltungsprocessen
erkennt. Hiebei liefert die letzte Ueberschiebung eine Invariante vom
Grade 8 in den Coefficienten von $f$.

Bei allen weitern Ueberschiebungen von Potenzen der Form $\varphi$
mit Potenzen von $i$ kann man sich stets durch Faltung Glieder verschaffen, welche diese Invariante zum Factor haben, so dass die Reihe
der Formen, die hier entstehen konnten, ebenfalls abgeschlossen ist.

\textit{Die Ueberschiebungen $(t^\mu, i^\varrho)^\lambda$.} Hier enthalten alle \gesperrt{ungeraden}
Ueberschiebungen von $t$ über $i, i^2, i^3, i^4, i^5$, ausgenommen die neunte
Ueberschiebung, stets reducible Glieder.

Denn setzen wir einen Augenblick
\[
i = (ab)^4 a_x b_x = i_x^2 \qquad
t = (cd)^2 (ce)\, c_x^2 d_x^3 e_x^4,
\]
so tritt bei diesen ungeraden Ueberschiebungen stets ein Glied auf
mit den Faltungen
\[
(ci)(ce)\, i_x c_x.
\]

Dieser Theil des Gliedes kann aber nach dem Productsatz in die
Form gebracht werden:
\[
(ci)(ce)\, i_x c_x = \frac{1}{2} \left\{ (ci)^2 e_x + (ce)^2 i_x^2 - (ie)^2 c_x^2 \right\},
\]
und wenn man daher die rechte Seite für die linke in das betreffende
Glied substituirt, so spaltet es sich in drei zerfallende Glieder.

\Folio{239}Dagegen tritt bei den geraden Ueberschiebungen kein solches
Glied auf, weil hiebei jedesmal alle Factoren erster Art $i_x$, und ebenso keines bei der neunten Ueberschiebung, weil hier alle Factoren erster
Art $t_x$ aufgebraucht werden.

Wir erhalten sonach aus den Ueberschiebungen mit $t_x^9$ die Formen
\[
(t, i)^2,\ (t, i^2)^4,\ (t, i^3)^6,\ (t, i^4)^8,\ (t, i^5)^9.
\]

Weitere Ueberschiebungen brauchen hier nicht mehr untersucht
zu werden, da das Quadrat der Form $t$, welche ja Functionaldeterminante
 ist, durch niedrigere Formen sich ausdrücken lässt.

\Art{212}{212}{212. Die Ueberschiebungen von Producten von Formen}\textit{Die Ueberschiebungen von Producten von Formen.} Es erübrigt
also nur noch die Ueberschiebungen der Form $i^\varrho$ über das Product
der Formen
\[
f^\alpha \cdot \varphi^\beta \cdot t^\gamma
\]
zu studiren.

Hiebei kann aber, da $i$ quadratisch ist, also bei Faltung sich
seine Linearfactoren höchstens auf \gesperrt{zwei} Formen vertheilen lassen,
stets einer der Exponenten gleich null genommen werden. Von den
sich so ergebenden drei verschiedenen Producten
\[
t^\gamma \cdot \varphi^\beta,\ \ f^\alpha \cdot \varphi^\beta,\ \ f^\alpha \cdot t^\gamma
\]
können die beiden ersten unberücksichtigt bleiben, da sie je eine Form
geraden und je eine ungeraden Grades enthalten und somit stets die
Linearfactoren von $i^\varrho$ bei Faltung zunächst auf alle Factoren erster
Art von $\varphi$ vertheilt werden können, so dass eine Potenz der Invariante
$(\varphi, i^3)^6$ als Factor auftritt.

Sonach bleiben nur noch die Ueberschiebungen
\[
(f^\alpha \cdot t^\gamma,\, i^\varrho)^\lambda
\]
zu studiren. Dabei muss $2\varrho$ sowohl als $\lambda$ den Grad 9 von $t$ übersteigen, da ja sonst a priori zerfallende Glieder in der Ueberschiebung
auftreten, nämlich die bereits in das System aufgenommenen Ueberschiebungen
 von $t$ über $i^\varrho$.

Setzen wir in erster Linie $\alpha = \gamma = 1$. Die Ueberschiebungen
\[
(f \cdot t, i^5)^{10},\ (f \cdot t, i^6)^{11},\ (f \cdot t, i^6)^{12},\ (f \cdot t, i^7)^{13}
\]
enthalten Glieder, welche in Producte von Gliedern zerfallen, die bereits
betrachteten Ueberschiebungen angehören. Um nur ein Beispiel anzuführen: die Ueberschiebung $(f \cdot t, i^6)^{11}$ enthält ein Glied, in welchem
die sechs Factoren erster Art von $i^3$ mit sechs Factoren von $t$ zur
Faltung kommen, während von den übrigen sechs Factoren fünf mit
$f$ gefaltet werden. Dieses Glied ist also ein Product zweier Glieder,
\Folio{240}welche den Ueberschiebungen
\[
(t, i^3)^6,\ \text{bezw.}\ (f, i^2)^5
\]
angehören.

Dagegen liefert die Ueberschiebung
\[
(f \cdot t, i^7)^{14}
\]
eine neue Invariante, die wir mit $R$ bezeichnen wollen. Ueberschiebungen
 höherer Potenzen von $f$ und $t$ brauchen nicht betrachtet
zu werden; denn jede solche Ueberschiebung enthält immer Glieder,
die $R$ als Factor haben.

\Art{213}{213}{213. Ueberblick über das vollständige Formensystem von f = ax\^{}5}\textit{Ueberblick über das vollständige Formensystem von $f = a_x^5$.}
Wir haben somit das ganze Formensystem der Form fünfter Ordnung
aufgestellt. Es besteht aus den 23 Formen:
\[
\begin{aligned}
1) &\quad f,\ \varphi = (f,f)^2,\ t = (f,\,(f,f)^2),\ i = (f,f)^4,\ A = (i,i)^2 \\
2) &\quad (f,i)^1,\ (f,i)^2,\ (f,i^2)^3,\ (f,i^2)^4,\ (f,i^3)^5 \\
3) &\quad (\varphi,i)^1,\ (\varphi,i)^2,\ (\varphi,i^2)^3,\ (\varphi,i^2)^4,\ (\varphi,i^3)^5,\ (\varphi,i^3)^6 \\
4) &\quad (t,i)^2,\ (t,i^2)^4,\ (t,i^3)^6,\ (t,i^4)^8,\ (t,i^5)^9 \\
5) &\quad (f^2,i^5)^{10},\ (f \cdot t, i^7)^{14}.
\end{aligned}
\]

Es ist freilich noch nicht gezeigt, dass nicht einige dieser Formen
durch die übrigen sich rational und ganz ausdrücken lassen; doch
darf die Annahme gemacht werden, dass dieses System nicht mehr
weiter reducibel ist, da alle bisherigen diesbezüglichen Untersuchungen
keine gegentheiligen Resultate zu Tage gefördert haben.

Unter diesen 23 Formen befinden sich drei fundamentale Invarianten,
nämlich:
\[
(i,i)^2,\ (\varphi, i^3)^6,\ (f^2, i^5)^{10},
\]
vom beziehungsweise vierten, achten und zwölften Grade in den Coefficienten. Hiezu tritt noch die Invariante
\[
(f \cdot t, i^7)^{14}.
\]

Sie ist vom Grade 18 in den Coefficienten und hat die Eigenschaft, bei der Transformation
\[
x_1 = y_1,\quad x_2 = -y_2,
\]
deren Modul $\Delta = -1$ ist, das Zeichen zu ändern. Denn das symbolische
 Product
\[
\bigl(f \cdot (f,\,(f,f)^2),\, i^7\bigr)^{14}
\]
enthält 90 Buchstaben, 70 herrührend von $i^7$, und viermal je fünf
herrührend von $f$; dieselben vertheilen sich sonach auf 45 Klammerfactoren, und da bei dieser Transformation jeder solcher Klammerfactor
sein Zeichen ändert, so ändert dasselbe die ganze Form, d.\,h. sie ist
eine \glqq schiefe Invariante\grqq{} (vergl. Nr.~\XR{8}).

\NextFolio{241}\Art{214}{214}{214. Uebernommene Formen}\textit{Uebernommene Formen.} Die Formen $(f, f)^2$, $(f, (f, f)^2)$,
$(f, f)^4$, welche in diesem Systeme auftreten, haben wir bereits auch
im System der Form vierten Grades vorgefunden, und es ist die Frage,
ob sich unter den Covarianten der Form fünften Grades nicht auch
eine Covariante
\weq{1}{j = (ab)^2 (ac)^2 (bc)^2 a_x b_x c_x}
befindet, welche der Invariante
\weq{2}{j = (ab)^2 (ac)^2 (bc)^2}
der Form vierten Grades entspricht. Erinnern wir uns, dass die
Invariante $j$ unsymbolisch die Form hatte:
\weq{3}{j = 6 \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 \\ \bar a_1 & \bar a_2 & \bar a_3 \\ \bar a_2 & \bar a_3 & \bar a_4 \end{vmatrix},}
so können wir nunmehr für die Form fünften Grades die analoge
Determinante bilden:
\weq{4}{j = 6 \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 & \bar a_3 \\ \bar a_1 & \bar a_2 & \bar a_3 & \bar a_4 \\ \bar a_2 & \bar a_3 & \bar a_4 & \bar a_5 \\ -x_2^3 & x_1 x_2^2 & -x_1^2 x_2 & x_1^3 \end{vmatrix}.}
Setzt man hierin statt der wirklichen Coefficienten die symbolischen,
so erhält man in derselben Weise, wie wir früher die Determinante
(3) in (2) umgeformt hatten, für die Determinante (4) das symbolische
Product (1).

Diese Covariante $j$ befindet sich aber nicht \gesperrt{unmittelbar} im
System, und es ist die nächste Frage, welche Stellung sie zu ihm
einnimmt. Zu dem Zwecke werden wir sie so umformen, dass sie
den Factor $(ac)^4$ erhält, was nach Nr.~\XR{98} stets möglich ist. Es ist:
\[ a_x (bc) = b_x (ac) - c_x (ab), \]
also
\[ j = (ab)^2 (ac)^3 (bc) b_x^2 c_x - (ab)^3 (ac)^2 (bc) b_x c_x^2. \]
Vertauscht man im zweiten Terme $b$ mit $c$, so kommt:
\[ j = 2 (ab)^2 (ac)^3 (bc) b_x^2 c_x. \]
Vertauscht man hierin $a$ mit $c$ und nimmt die halbe Summe der so
entstehenden Ausdrücke, so erhalten wir endlich
\[ j = -(ac)^4 (ab) (cb) b_x^3. \]
Das symbolische Product rechts wird aber durch die Ueberschiebung
erhalten:
\[ ((ac)^4 a_x c_x, b_x^5)^2 = (i, f)^2, \]
\Folio{242}d.\,h. $j$ ist bis auf den Factor $-1$ nichts anderes, als die bereits im
Systeme aufgenommene Ueberschiebung $(f, i)^2$.

Wir erkennen also die bemerkenswerthe Thatsache, dass sämmtliche
Formen
\weq{1}{f, \ \Delta, \ t, \ i, \ j}
des vollständigen Systemes vierter Ordnung ihre entsprechenden
Formen im System von $f = a_x^5$ besitzen, wobei die gegenseitige Beziehung
 durch die je zwei solchen Formen gemeinschaftlichen charakteristischen
 Klammerfactoren hergestellt ist. Wir nennen diese Formen
\weq{2}{f, \ (f, f), \ (f, (f, f)^2), \ (f, f)^4, \ -(f, i)^2}
\gesperrt{übernommene} Formen. Sie gehen aus dem Systeme (1) einfach
dadurch hervor, dass man die Formen desselben jedem Symbole entsprechend
 mit je einem Factor erster Art multiplicirt. Diese merkwürdige
 Thatsache wiederholt sich indessen später nicht mehr; das
System der Form fünften Grades kann nicht mehr in das System der
Form sechsten Grades in dieser Weise übernommen werden.

\Art{215}{215}{215. Zweite Definition der Form j}\textit{Zweite Definition der Form $j$.} Es möge gleich an dieser
Stelle eine die Form $j$ geradezu definirende Eigenschaft derselben
erwähnt werden. Wenn man nämlich die Ueberschiebungen von $f$ mit
$j$ bildet, so zeigt sich, dass die dritte Ueberschiebung $(f, j)^3$ identisch
verschwindet. Denn man hat:
\[ (f, j)^3 = -(ab)^3 (bi)^2 a_x^2. \]
Setzt man hierin
\[ a_x (bi) = b_x (ai) - i_x (ab), \]
so kommt:
\[ -(ab)^3 (bi) (ai) a_x b_x + (ab)^4 (bi) a_x i_x = (f, j)^3. \]
Beide Terme links verschwinden; der erste, weil er bei Vertauschung
von $a$ mit $b$ nur sein Zeichen ändert; der zweite, weil er nichts anderes
 darstellt, als die erste Ueberschiebung der quadratischen Form
$i = (ab)^4 a_x b_x$ über sich selbst. Es ist also in der That:
\[ (f, j)^3 = 0. \]
Durch diese Eigenschaft ist aber $j$ vollständig charakterisirt, d.\,h.
ist $\psi$ eine beliebige cubische Form, so beschaffen, dass
\[ (f, \psi)^3 = 0, \]
dann ist stets:
\[ \psi = j, \]
bis auf einen constanten Factor.

Ist nämlich
\[ (f, \psi)^3 = a_x^2 (a\psi)^3 = a_x^2 (a_1 \psi_2 - \psi_1 a_2)^3 = 0 \]
\Folio{243}so müssen die Coefficienten von $x$ einzeln verschwinden, d.\,h. es müssen die Gleichungen bestehen:
\[
\begin{aligned}
a_1^2 (a_1 \psi_2 - \psi_1 a_2)^3 &= \bar a_0\, \bar \psi_3 - 3 \bar a_1\, \bar \psi_2 + 3 \bar a_2\, \bar \psi_1 - \bar a_3\, \bar \psi_0 = 0 \\
a_1 a_2 (a_1 \psi_2 - \psi_1 a_2)^3 &= \bar a_1\, \bar \psi_3 - 3 \bar a_2\, \bar \psi_2 + 3 \bar a_3\, \bar \psi_1 - \bar a_4\, \bar \psi_0 = 0 \\
a_2^2 (a_1 \psi_2 - \psi_1 a_2)^3 &= \bar a_2\, \bar \psi_3 - 3 \bar a_3\, \bar \psi_2 + 3 \bar a_4\, \bar \psi_1 - \bar a_5\, \bar \psi_0 = 0.
\end{aligned}
\]
Bestimmt man hieraus die Verhältnisse der $\psi_i$ und trägt deren
Werthe in
\[ \psi = \bar \psi_0 x_1^3 + 3 \bar \psi_1 x_1^2 x_2 + 3 \bar \psi_2 x_1 x_2^2 + \bar \psi_3 x_2^3 \]
ein, so erhält man gerade die Covariante $j$.

\textit{Anmerkung.} Alle Formen, welche den Factor $(aj)^3$ besitzen, verschwinden
 identisch, denn sie können durch Ueberschiebung mit
$(f, j)^3 = (aj)^3 a_x^2$
entstanden gedacht werden. Der Klammerfactor $(aj)^3$ ist demnach
\gesperrt{Reducent}.

\Art{216}{216}{216. Ersetzung der Formen des Systemes durch eines ihrer Glieder}\textit{Ersetzung der Formen des Systemes durch eines ihrer Glieder.}
Während nun die übernommenen Formen bereits einen einfachen symbolischen
 Ausdruck besitzen, der für die weiteren Rechnungen tauglich
 ist, sind die meisten der übrigen Formen des Systemes durch ein Aggregat symbolischer Producte dargestellt, das die symbolische Rechnung
 sehr erschweren würde. Es ist daher angezeigt, hier von dem
Satze Gebrauch zu machen, dass sich jede Ueberschiebung durch eines
ihrer Glieder und niedrigere Ueberschiebungen darstellen lässt. Indem
wir alsdann von den niedrigeren Ueberschiebungen, als bekannten
Bildungen, absehen, können wir direct das betreffende Glied, das ja
alle charakteristischen Merkmale der Ueberschiebung besitzt, welcher
es angehört, an Stelle der Ueberschiebung selbst in das Formensystem
einfügen. Insbesondere wollen wir nun im Folgenden die quadratischen
und linearen Covarianten, sowie die Invarianten durch eines ihrer
Glieder ersetzen, soweit die betreffenden Ueberschiebungen nicht ohnehin
 schon durch ein einfaches symbolisches Product dargestellt sind.

\Art{217}{217}{217. Die drei quadratischen Covarianten}\textit{Die drei quadratischen Covarianten.} Als erste quadratische
Covariante erhielten wir:
\[ i = i_x^2 = (ab)^4 a_x b_x. \]
Zu einer zweiten giebt die Hesse'sche Form $\tau$ der cubischen Covariante
$j$ Veranlassung:
\[ \tau = \tau_x^2 = (j j_1)^2 j_x j_{1x}. \]
Diese Form $\tau$ lässt sich auch noch in anderer Weise darstellen. Es ist:
\weq{1}{(f, (j, i))^3 = (a_x^5, (ji) j_x^2 i_x)^3 = a_x^2 (aj)^2 (ai) (ji).}
\Folio{244}Setzt man nach dem Identitätssatze:
\weq{2}{a_x (ji) = -i_x (aj) + j_x (ai)}
und führt diesen Werth von $a_x (ji)$ in (1) ein, so kommt, da der
erste Term wegen des Reducenten $(aj)^3$ null ist:
\[ (f, (ji))^3 = a_x j_x (aj)^2 (ai)^2. \]
Der Ausdruck rechts kann als zweite Ueberschiebung von
\[ a_x^3 (ai)^2 \quad \text{über} \quad j_x^3 \]
angesehen werden, oder auch, weil $a_x^3 (ai)^2 = -j_x^3$, als zweite Ueberschiebung
 von $-j_x^3$ über $j_x^3$. Es ist also:
\[ (f, (j, i))^3 = -(j j_1)^2 j_x j_{1x} = -\tau. \]
Die dritte quadratische Covariante endlich, die wir mit in unsere
nächsten Betrachtungen hereinziehen, ist die Functionaldeterminante
von $i$ und $\tau$, nämlich
\[ \vartheta = (i, \tau) = (i \tau) i_x \tau_x. \]

Es fragt sich nun, in welchem Zusammenhange $\tau$ und $\vartheta$ mit den
beiden andern im Systeme auftretenden quadratischen Covarianten
$(\varphi, i^2)^4$ und $(\varphi, i^3)^5$ stehen.

Was die Covariante $\tau$ betrifft, so erkennt man sie leicht als ein
Glied der Ueberschiebung $(\varphi, i^2)^4$. Denn da $j = -(ai)^2 a_x^3$, so ist
\[ \tau = (j j')^2 j_x j'_x = ((ai)^2 a_x^3, (bi')^2 b_x^3)^2 = (ab)^2 (ai)^2 (bi')^2 a_x b_x. \]
Der Term rechts kann aber durch viermalige Faltung des Productes
\[ \varphi \cdot i^2 = (ab)^2 a_x^3 b_x^3 \cdot i_x^2 \cdot i_x'^2 \]
erhalten werden, wodurch die Behauptung erwiesen ist.

Ganz ebenso ist $\vartheta$ ein Glied der Covariante $(\varphi, i^3)^5$. Denn
\[ (i, \tau) = (i_x''^2, (ab)^2 (ai)^2 (bi')^2 a_x b_x) = -(ab)^2 (ai)^2 (bi')^2 (ai'') b_x i_x''. \]
Der Ausdruck rechts geht durch fünfmalige Faltung aus dem Product
\[ (ab)^2 a_x^3 b_x^3 \cdot i_x^2 \cdot i_x'^2 \cdot i_x''^2 \]
hervor, ist also in der That ein Glied von $(\varphi, i^3)^5$.

\Art{218}{218}{218. Die fundamentalen Invarianten}\textit{Die fundamentalen Invarianten.} Wir hatten im Systeme zunächst
 drei gerade fundamentale Invarianten erhalten; es waren dies
die Formen
\[ (i, i)^2, \quad (\varphi, i^3)^6, \quad (f^2, i^5)^{10}. \]
Die erste derselben behalten wir im Folgenden bei und bezeichnen
sie mit
\[ A_{ii} = A = (i, i)^2. \]
An Stelle der zweiten setzen wir die zweite Ueberschiebung von $i$
über $\tau$, d.\,i. die Invariante
\[ B = (i, \tau)^2. \]
\Folio{245}Sie ist gleichfalls vom achten Grade in den Coefficienten und man erkennt sie als ein Glied der Ueberschiebung $(\varphi,\ i^3)^6$. Denn es ist
\[
(i,\ \tau)^2 = (i_x^{\prime\prime 2},\ (ab)^2(ai)^2(bi')^2 a_x b_x)^2 = (ab)^2(ai)^2(bi')^2(ai'')(bi''),
\]
ein Term, der auch durch sechsmalige Faltung aus $(ab)^2 a_x^3 b_x^3 \cdot i_x^2 i_x^{\prime 2} i_x^{\prime\prime 2}$ erhalten wird. Die dritte Invariante des Systemes ersetzen wir durch die Discriminante von $j$, oder (was das nämliche ist) durch die Discriminante von $\tau$; wir erhalten
\[
(\tau,\ \tau)^2 = C.
\]
Ihren Zusammenhang mit $(f^2, i^5)^{10}$ werden wir später kennen lernen. (Vgl. Nr.~\XR{226}). Da $\tau$ vom sechsten Grade ist in den Coefficienten von $f$, so ist $C$ vom zwölften Grade wie $(f^2, i^5)^{10}$.

\Art{219}{219}{219. Die vier linearen Covarianten}\textit{Die vier linearen Covarianten.} Wir hatten im System als einfachste lineare Covariante erhalten:
\weq{1}{(f,\ i^2)^4 = (a_x^5,\ i_x^2 \cdot i_x^{\prime 2})^4 = (ai)^2(ai')^2 a_x.}
Wir bezeichnen sie im Folgenden mit $\alpha$, und man erkennt aus dem Factor $(ai)^2$, dass $\alpha$ betrachtet werden kann als zweite Ueberschiebung von $j = -(ai)^2 a_x^3$ über $i$, d.\,h. man hat:
\[
\alpha = -(ji)^2 j_x.
\]
Als zweite lineare Covariante trat im Systeme die Form $(f^3, i)^5$ auf. Wir ersetzen sie durch
\weq{2}{\beta = (i,\ \alpha).}
Beide Formen stimmen überein, denn man hat einestheils:
\[
(i,\ \alpha) = (i_x^2,\ (i'a)^2(i''a)^2 a_x) = (ia)(i'a)^2(i''a)^2 i_x
\]
und anderntheils
\[
-(f,\ i^3)^5 = (i^3,\ f)^5 = (i_x^2 i_x^{\prime 2} i_x^{\prime\prime 2},\ a_x^5)^5 = (ia)(i'a)^2(i''a)^2 i_x.
\]
Die dritte lineare Covariante $\gamma$ wird von der Ueberschiebung
\[
(t,\ i^4)^8 = ((ab)^2(ca)\,a_x^2 b_x^3 c_x^4,\ i_{1x}^2 i_{2x}^2 i_{3x}^2 i_{4x}^2)^8
\]
geliefert. Wir benutzen von ihr nämlich das Glied
\[
\gamma = (ab)^2(ac)(ai_1)^2(bi_2)^2 b_x (ci_3)^2(ci_4)^2.
\]
Führen wir rechts das Symbol $\alpha_x = (ci_3)^2(ci_4)^2 c_x$ ein, so geht $\gamma$ über in
\[
\gamma = (ab)^2(a\alpha)(ai_1)^2(bi_2)^2 b_x.
\]
Das symbolische Product rechts ist aber nichts anderes als die erste Ueberschiebung von
\[
\tau = (jj')^2 j_x j'_x = (ab)^2(ai)^2(bi')^2 a_x b_x
\]
über $\alpha_x$;
\Folio{246}daher können wir die lineare Covariante $\gamma$ darstellen durch
\weq{3}{\gamma = (\tau,\ \alpha).}
Was endlich die vierte lineare Covariante $(t, i^5)^9$ betrifft, welche im Systeme auftritt, so ersetzen wir sie zunächst durch ihr Glied:
\[
(ab)^2(ac)(ia)^2(i_1b)^2(i_2c)^2(i_3c)^2(i_4b)\,i_{4x} = G.
\]
Vermöge der Identität: $(ac)i_{4x} = (i_4c)a_x - (i_4a)c_x$ geht dasselbe über in:
\[
\begin{aligned}
G &= (ab)^2(ia)^2(i_1b)^2(i_2c)^2(i_3c)^2(i_4c)(i_4b)\,a_x \\
  &\quad - (ab)^2(ia)^2(i_1b)^2(i_4a)(i_4b)\cdot(i_2c)^2(i_3c)^2\,c_x = G_1 - G_2.
\end{aligned}
\]
Der Term $G_2$ besitzt den Factor $\alpha_x = (i_2c)^2(i_3c)^2 c_x$, während sein anderer Factor nichts anderes ist als die Invariante
\[
B = (\tau,\ i)^2 = ((ab)^2(ai)^2(bi_1)^2 a_x b_x,\ i_{4x}^2)^2.
\]
Wir können daher von diesem Terme $G_2 = B \cdot \alpha$, als einem Producte bekannter Formen, absehen, und nunmehr $G_1$ als die einzuführende lineare Invariante $\delta$ definiren:
\[
\delta = (ab)^2(ia)^2(i_1b)^2(i_2c)^2(i_3c)^2(i_4c)(i_4b)\,a_x.
\]
Berücksichtigen wir, dass $(i_2c)^2(i_3c^2)(i_4c)i_{4x} = \beta_x$, so können wir diese Covariante $\delta$ (vom Vorzeichen abgesehen) auch darstellen durch
\[
\begin{aligned}
\delta &= (ab)^2(ia^2)(i_1b)^2(b\beta)\,a_x \\
       &= ((ab)^2(ia)^2(i_1b)^2 b_x a_x,\ \beta_x) = ((jj_1)^2 j_x j_{1x},\ \beta_x),
\end{aligned}
\]
oder endlich durch\GNoteText{Clebsch führt in seinen \glqq Binären Formen\grqq{} als vierte lineare Covariante die Form $(\vartheta,\ \alpha)$ ein.}
\weq{4}{\delta = (\tau,\ \beta).\GMark}

\Art{220}{220}{220. Die schiefe Invariante}\textit{Die schiefe Invariante.} Wir greifen aus der Ueberschiebung $(f\cdot t,\ i^7)^{14}$, welche wir als schiefe Invariante erkannt haben, jenes Glied heraus, welches durch viermalige Faltung von $a_x^5$ mit $i_1^2$, also durch Bildung von $\alpha$, sodann durch weitere achtmalige Faltung von $b_x^2 c_x^3 d_x^4$ mit $i_2^4$, also durch Bildung von $\gamma$, und endlich durch zweimalige Faltung von $\alpha \cdot \gamma$ mit $i_3$ entsteht. Dieses Glied
\[
R = (i_x^2,\ \alpha_x \gamma_x)^2 = (i_x^2,\ (\tau\alpha)\tau_x \cdot \alpha_x)^2
\]
oder
\weq{5}{R = (i\tau)(\tau\alpha)(i\alpha)}
führen wir als schiefe Invariante an Stelle von $(f\cdot t,\ i^7)^{14}$ in das System ein.

Wir können das symbolische Product (5) noch in verschiedener Weise durch Ueberschiebung erzeugen; so ist
\weq{6}{\begin{aligned}
(i\tau)(\tau\alpha)(i\alpha) &= -((\tau\alpha)\tau_x,\ (i\alpha)i_x) = -(\gamma,\ \beta) = (\beta\gamma)\\
&= -(\tau\alpha)(\tau\beta)
\end{aligned}}
\Folio{247}oder
\weq{7}{(i\tau)(\tau\alpha)(i\alpha) = ((i\alpha)(i\tau)\tau_x,\ \alpha_x) = -(\delta,\ \alpha) = (\alpha\delta)}
oder
\weq{8}{(i\tau)(\tau\alpha)(i\alpha) = ((i\tau)i_x\tau_x,\ \alpha_x^2)^2 = (\vartheta,\ \alpha^2)^2.}

\Art{221}{221}{221. Tabelle der wichtigsten Formen}\textit{Tabelle der wichtigsten Formen.} Ehe wir nun zu Anwendungen übergehen, wollen wir noch einmal jene Formen zusammenstellen, die wir in den folgenden Untersuchungen vorzugsweise benutzen werden. Es sind dies

1) die übernommenen Formen
\[
\begin{aligned}
f &= a_x^5 \\
\varphi &= (ab)^2 a_x^3 b_x^3 \qquad t = (ab)^2(ca)\,a_x^2 b_x^3 c_x^4 \\
i &= (ab)^4 a_x b_x \qquad\ \ -j = (ai)^2 a_x^3,
\end{aligned}
\]

2) die Covarianten:
\[
\begin{aligned}
\tau &= (jj_1)^2 j_x j_{1x} = -(f,\ (j,\ i))^3 \\
\vartheta &= (i\tau)i_x\tau_x \\
\alpha &= (ai)^2(ai_1)^2 a_x = -(ji)^2 j_x \\
\beta &= (i\alpha)i_x \\
\gamma &= (\tau\alpha)\tau_x \\
\delta &= (\tau\beta)\tau_x,
\end{aligned}
\]

3) die Invarianten:
\[
\begin{aligned}
A &= (i,\ i)^2,\quad B = (i,\ \tau)^2,\quad C = (\tau,\ \tau)^2,\\
R &= (\beta\gamma) = (\alpha\delta) = (\vartheta\alpha)^2 = (i\tau)(\tau\alpha)(i\alpha) = -(\tau\alpha)(\tau\beta).
\end{aligned}
\]
Hiezu treten noch

4) drei Hilfsinvarianten
\[
\begin{aligned}
M &= (i\alpha)^2 = (\beta\alpha) \\
N &= (\tau\alpha)^2 = (\gamma\alpha) \\
P &= (\tau\beta)^2 = (\delta\beta),
\end{aligned}
\]
welche bezw. vom 12., 16. und 20. Grade in den Coefficienten sind, während $A$, $B$, $C$ bezw. die Grade 4, 8, 12 besitzen. Wir werden die Darstellung der Formen $M$, $N$, $P$ durch die drei Fundamentalinvarianten in den folgenden Paragraphen kennen lernen.

\SecMark{Relationen zwischen den In- und Covarianten der Form fünften Grades}\GSec{23}{Relationen zwischen den In- und Covarianten der Form fünften Grades.}

\Art{222}{222}{222. Die Quadrate der linearen Covarianten β, γ, δ}\textit{Die Quadrate der linearen Covarianten $\beta$, $\gamma$, $\delta$.} Die im vorigen Paragraphen eingeführten linearen Covarianten $\beta$, $\gamma$, $\delta$ haben wir in Functionaldeterminantenform dargestellt; ihre Quadrate müssen
\Folio{248}sich also durch einfachere Formen ausdrücken lassen. In der That, erhebt man zunächst die Identität
\[
(ii_1)\alpha_x = (\alpha i_1)i_x - (\alpha i)i_{1x}
\]
in das Quadrat, so erhält man:
\[
(ii_1)^2 \cdot \alpha^2 = (\alpha i_1)^2 \cdot i + (\alpha i)^2 \cdot i_1 - 2(\alpha i_1)(\alpha i)i_{1x}i_x
\]
oder:
\weq{1}{A \cdot \alpha^2 = 2M \cdot i - 2\beta^2.}
Ebenso findet man unter Benutzung der Identitäten
\[
\begin{aligned}
(\tau\tau_1)\alpha &= (\alpha\tau_1)\tau_x - (\alpha\tau)\tau_{1x} \\
(\tau\tau_1)\beta &= (\beta\tau_1)\tau_x - (\beta\tau)\tau_{1x}
\end{aligned}
\]
die Relationen:
\begin{gather*}
C \cdot \alpha^2 = 2N \cdot \tau - 2\gamma^2 \tag{2}\\
C \cdot \beta^2 = 2P \cdot \tau - 2\delta^2. \tag{3}
\end{gather*}

\Art{223}{223}{223. Die simultanen Invarianten der vier linearen Covarianten}\textit{Die simultanen Invarianten der vier linearen Covarianten.} Die vier linearen Formen $\alpha$, $\beta$, $\gamma$, $\delta$ liefern ferner sechs simultane Invarianten:
\[
(\beta\alpha),\quad (\gamma\alpha),\quad (\delta\beta);\quad (\delta\alpha),\quad (\delta\gamma),\quad (\gamma\beta).
\]
Die drei ersten derselben haben wir bereits als Hilfsinvarianten $M$, $N$, $P$ eingeführt; die Formen $(\delta\alpha)$ und $(\gamma\beta)$ stimmen mit $-R$ überein; es bleibt also nur noch die Form $(\delta\gamma)$ zu berechnen. Nun ist:
\weq{1}{(\delta,\ \gamma) = (\tau\beta)(\tau\gamma) = ((\tau\gamma)\tau_x,\ \beta) = ((\tau_1\alpha)(\tau\tau_1)\tau_x,\ \beta).}
Gemäss dem Identitätssatze ist aber
\[
(\tau_1\alpha)\tau_x - (\tau\alpha)\tau_{1x} = -(\tau\tau_1)\alpha_x.
\]
Vertauscht man also in (1) $\tau$ mit $\tau_1$ und nimmt die halbe Summe, so kommt:
\weq{2}{(\delta\gamma) = \left(-\tfrac{1}{2}(\tau\tau_1)^2 \alpha_x,\ \beta_x\right) = \tfrac{1}{2} M \cdot C.}
Damit ist auch die sechste dieser simultanen Invarianten auf bekannte Formen reducirt. Es tritt an uns nunmehr die Aufgabe heran, die hiebei benutzten Hilfsinvarianten $M$, $N$, $P$ als ganze Functionen der drei Fundamentalinvarianten darzustellen. Was die letzte dieser drei Formen betrifft, so können wir sie unmittelbar auf die beiden andern reduciren. Denn überschiebt man die Relation (1) Nr.~\XR{222} zweimal über $\tau$, so findet man unmittelbar:
\weq{3}{P = \tfrac{1}{2}\left\{2BM - AN\right\}.}
Demnach bleibt uns nur mehr die Aufgabe, $M$ und $N$ als Functionen von $A$, $B$ und $C$ darzustellen.

\NextFolio{249}\Art{224}{224}{224. Berechnung der Form N}\textit{Berechnung der Form N.} Das Princip, das uns bei Aufstellung von Relationen leitet, lässt sich dahin formuliren: Ein und dieselbe Form in zweifacher Weise durch Ueberschiebung darzustellen. Nun war $N$ definirt durch
\weq{1}{N = (\tau\alpha)^2 = (jj_1)^2(j_1\alpha)(j\alpha).}
Es handelt sich also nur darum, das symbolische Product $(jj_1)^2(j_1\alpha)(j\alpha)$ durch Ueberschiebung anderer Formen zu gewinnen. Der symbolische Factor $(j\alpha)$ veranlasst uns, die erste Ueberschiebung von $j$ über $\alpha = -(ji)^2j_x$ zu berechnen.

Man erhält:
\[
\begin{aligned}
(j,\alpha) &= -j_x^2(jj_1)(j_1i)^2\\
&= -j_x(jj_1)(j_1i)\{j_{1x}(ji) - i_x(jj_1)\}\\
&= -j_xj_{1x}(jj_1)(j_1i)(ji) + j_xi_x(jj_1)^2(j_1i).
\end{aligned}
\]
Der erste Term rechts ist null; denn er ändert durch Vertauschung von $j$ mit $j_1$ nur sein Zeichen. Der zweite Term ist aber nichts anderes, als $-\vartheta$; denn man hat:
\[
-\vartheta = (\tau,\,i) = \big((jj_1)^2j_xj_{1x},\,i_x^2\big) = j_xi_x(jj_1)^2(j_1i).
\]
Daher hat man zunächst die Relation
\weq{2}{(j,\alpha) = -\vartheta.}
Ueberschiebt man aber diese Gleichung zweimal über sich selbst, so kommt:
\weq{3}{(j\alpha)(j_1\alpha)(jj_1)^2 = (\vartheta,\,\vartheta)^2.}
Es ist aber nach der Theorie der quadratischen Formen
\weq{4}{2(\vartheta,\,\vartheta)^2 = A_{ii}A_{\tau\tau} - A_{i\tau}^2 = AC - B^2}
und demnach durch Comparation von (1), (3) und (4)
\[
N = \frac{1}{2}(AC-B^2).
\]

\Art{225}{225}{225. Hilfssatz zur Berechnung von M}\textit{Hilfssatz zur Berechnung von M.} Es erübrigt noch, die Form $M$ zu berechnen; zu dem Zwecke beweisen wir zuerst die Hilfsrelation
\[
(f,\,\tau)^2 = -\left\{\frac{2}{3}Aj + i\alpha\right\},
\]
indem wir von einem der symbolischen Producte rechts, etwa von $Aj$, ausgehen und dasselbe geeignet umformen. Es ist
\[
-\frac{2}{3}Aj = -\frac{2}{3}(ab)^4(ai)(bi)\cdot j_x^3.
\]
Gemäss dem Identitätssatze ist
\[
(ab)^3j_x^3 = (aj)^3b_x^3 - 3(aj)^2(bj)b_x^2a_x + 3(aj)(bj)^2b_xa_x^2 - (bj)^3a_x^3,
\]
\Folio{250}also, da der erste und letzte Term rechts wegen des Reducenten $(aj)^3$ verschwinden:
\[
\begin{aligned}
-\frac{2}{3}Aj &= \left\{2(ab)(aj)^2(bj)b_x^2a_x - 2(ab)(aj)(bj)^2b_xa_x^2\right\}(ai)(bi)\\
&= 2(ab)(aj)(bj)(ai)(bi)b_xa_x\{(aj)b_x - (bj)a_x\}\\
&= 2(ab)^2(aj)(bj)j_x\cdot(ai)(bi)b_xa_x.
\end{aligned}
\]
Unter Benutzung des Productsatzes
\[
(ai)(bi)a_xb_x = \frac{1}{2}\left\{(ai)^2b_x^2 + (bi)^2a_x^2 - (ab)^2i_x^2\right\}
\]
geht das letzte symbolische Product über in
\[
\begin{aligned}
-\frac{2}{3}Aj &= (ab)^2(aj)(bj)(ai)^2b_x^2j_x\\
&\quad + (ab)^2(aj)(bj)(bi)^2a_x^2j_x - (ab)^4(aj)(bj)j_x\cdot i.
\end{aligned}
\]
Die beiden ersten Terme rechts repräsentiren die nämliche Form; der zweite Term zerfällt in $(i,\,j)^2\cdot i = -\alpha\cdot i$. Demnach wird
\[
-\frac{2}{3}Aj = 2(ai)^2(ab)^2(aj)(bj)b_x^2j_x + i\cdot\alpha.
\]
Der symbolische Factor $(ai)^2$ des ersten Termes rechts veranlasst uns, da ja $(ai)^2a_x^3 = -j_x^3$ das Symbol $j_1' = -(ai)^2a_1$, $j_2' = -(ai)^2a_2$ einzuführen. Dadurch wird
\[
\begin{aligned}
-\frac{2}{3}Aj &= -2(j'b)^2(j'j)(bj)b_x^2j_x + i\alpha\\
&= -\{(j'b)j_x - (jb)j_x'\}(j'b)(j'j)(bj)b_x^2 + i\alpha\\
&= -(j'j)^2(j'b)(bj)b_x^3 + i\alpha\\
&= \big(f,\,(jj')^2j_xj_x'\big)^2 + i\alpha,
\end{aligned}
\]
oder, weil ja $\tau = (jj')^2j_xj_x'$:
\weq{1}{(f,\,\tau)^2 = -\left\{\frac{2}{3}Aj + i\alpha\right\}.}

\Art{226}{226}{226. Berechnung der Form M}\textit{Berechnung der Form M.} Schiebt man nun diese Relation
\[
-3(a\tau)^2a_x^3 = 2Aj + 3i\alpha
\]
dreimal über die Form
\[
(j,\,i) = (ji)j_x^2i_x,
\]
so entsteht links:
\[
-3(a\tau)^2(ji)(aj)^2(ai) = +3(a\tau)(aj)^2(ai)\{(ai)(\tau j) + (ja)(\tau i)\},
\]
d.\,i., weil wegen $(aj)^3a_x^2 = 0$ der zweite Term rechts verschwindet:
\[
\begin{aligned}
&= 3(a\tau)(\tau j)(aj)^2(ai)^2 = -3(ai)^2(aj)^2(a\tau)(j\tau)\\
&= -3\big((ai)^2(aj)^2a_xj_x,\,\tau_x^2\big)^2.
\end{aligned}
\]
\Folio{251}Nun ist aber $-(ai)^2a_x^3 = j$; daher lässt sich diese Ueberschiebung auch schreiben
\weq{1}{= +3\big((jj_1)^2j_xj_{1x},\,\tau\big)^2 = 3(\tau,\,\tau)^2 = 3C.}
Auf der rechten Seite erhalten wir durch die dreimalige Ueberschiebung: 1) das Glied
\weq{2}{(2Aj,\,(j,\,i))^3 = 2A\cdot(j_1i)(jj_1)^2(ji) = 2A\cdot(\tau,\,i)^2 = 2A\cdot B,}
2) das Glied
\[
(3i_1\cdot\alpha,\,(ji)j_x^2i_x)^3 = (ji)(i_1j)^2(\alpha i) + 2(ji)(\alpha j)(i_1j)(i_1i).
\]
Der zweite Term rechts ist null; denn er ändert durch Vertauschung von $i$ mit $i_1$ nur sein Zeichen. Der erste Term kann aber dargestellt werden durch
\weq{3}{\begin{aligned}
(ji_1)^2(ji)(\alpha i) &= \big((ji_1)^2j_x,\,(\alpha i)i_x\big)\\
&= (-\alpha_x,\,(\alpha i)i_x)\\
&= -(\alpha i)^2 = -M.
\end{aligned}}
Die gesuchte Relation wird demnach
\[
3C = 2AB - M.
\]
Fassen wir die bisher gewonnenen Resultate zusammen, so erhalten wir:
\begin{gather*}
(\tau\alpha)^2 = N = \frac{1}{2}(AC-B^2) \tag{4}\\
(i\alpha)^2 = M = 2AB - 3C \tag{5}\\
(\tau\beta)^2 = P = \frac{1}{4}(9AB^2 - A^2C - 12BC). \tag{6}
\end{gather*}
Die Gleichnng (5) lehrt auch, dass wir berechtigt waren, $(\tau,\,\tau)^2 = C$ an Stelle von $(f^2,\,i^5)^{10}$ einzuführen.
Denn $(i\alpha)^2$ ist das Glied
\[
G = \big((ai_1)^2(ai_2)^2a_x\cdot(bi_3)^2(bi_4)^2b_x,\,i_{5x}^2\big)^2
\]
dieser Ueberschiebung $(f^2,\,i^5)^{10}$.

\Art{227}{227}{227. Die Ueberschiebungen der quadratischen Formen i, τ, ϑ}\textit{Die Ueberschiebungen der quadratischen Formen $i,\,\tau,\,\vartheta$.} Eine weitere Reihe von Relationen, deren wir später bedürfen, liefern die gegenseitigen Ueberschiebungen der quadratischen Formen des Systemes, sowie die Ueberschiebungen dieser Formen über die vier linearen Formen. Sie sind leicht zu ermitteln, da die simultanen Systeme dieser Formen niedrigern Grades nach den früheren Entwicklungen bekannt sind. Es ist überhaupt, wie wir schon bisher sehen konnten, nützlich, das Studium der Systeme höherer Formen dadurch zu vereinfachen, dass man insbesondere die Ueberschiebungen der linearen und quadratischen Formen des Systemes in den Vordergrund stellt.

Die drei quadratischen Formen des Systemes waren $i,\,\tau,\,\vartheta$.
\Folio{252}Da $\vartheta$ Functionaldeterminante der beiden ersten Formen ist, so haben wir nach der Theorie der quadratischen Formen unmittelbar folgende Relationen (vgl. Nr.~\XR{127}):
\begin{gather*}
(i,\,\vartheta) = \frac{1}{2}\left\{B\cdot i - A\cdot\tau\right\} \tag{1}\\
(\tau,\,\vartheta) = \frac{1}{2}\left\{C\cdot i - B\cdot\tau\right\} \tag{2}\\
\left.\begin{aligned}
(i,\,\vartheta)^2 &= A_{i\vartheta} = 0\\
(\tau,\,\vartheta)^2 &= A_{\tau\vartheta} = 0
\end{aligned}\right\} \tag{2a}\\
-2\vartheta^2 = A\tau^2 - 2Bi\tau + Ci^2. \tag{3}
\end{gather*}
Aus der letzten dieser Relationen geht ohne weiteres die Beziehung hervor, welche zwischen dem Quadrat der schiefen Invariante $R$ und den übrigen fundamentalen Invarianten besteht. Denn es war
\[
R = (\vartheta,\,\alpha^2)^2.
\]
Ersetzt man also in dieser Relation $x$ durch $\alpha$, so kommt:
\weq{4}{-2R^2 = AN^2 - 2BMN + CM^2.}

\Art{228}{228}{228. Die Ueberschiebungen von ϑ über α, β, γ, δ}\textit{Die Ueberschiebungen von $\vartheta$ über $\alpha,\,\beta,\,\gamma,\,\delta$.} Von den Ueberschiebungen der quadratischen Formen $i,\,\tau,\,\vartheta$ will ich, soweit wir sie nicht ohnehin schon berechnet haben, noch jene Formen ermitteln, welche sich bei einmaliger Ueberschiebung der Form $\vartheta$ über $\alpha,\,\beta,\,\gamma,\,\delta$ ergeben. Alle weiteren Ueberschiebungen mögen der selbstständigen Uebung zugewiesen sein.

Um nun aber $(\vartheta,\,\alpha),\,(\vartheta,\,\beta),\,(\vartheta,\,\gamma),\,(\vartheta,\,\delta)$ zu berechnen, benutzen wir einfach die schon bei Gelegenheit der quadratischen Formen gegebene Reihenentwicklung [vgl. Nr.~\XR{125} (2)]:
\[
\vartheta_x\vartheta_y = (i\tau)i_x\tau_y - \frac{B}{2}(xy) = (i\tau)i_y\tau_x - \frac{B}{2}(yx).
\]
Wir ersetzen in diesen Gleichungen $x$ resp. $y$ der Reihe nach durch $\alpha,\,\beta,\,\gamma,\,\delta$ und erhalten nach einfacher Umformung:
\begin{gather*}
(\vartheta,\,\alpha) = (i\tau)(i\alpha)\tau_x - \frac{B}{2}\alpha = -(\tau\beta)\tau_x - \frac{B}{2}\alpha = -\delta - \frac{B}{2}\alpha \tag{1}\\
\begin{aligned}
(\vartheta,\,\beta) &= (i\tau)(i\beta)\tau_x - \frac{B}{2}\beta = (i\tau)(ii_1)(i_1\alpha)\tau_x - \frac{B}{2}\beta\\
&= \frac{A}{2}(\tau\alpha)\tau_x - \frac{B}{2}\beta = +\frac{A}{2}\gamma - \frac{B}{2}\beta
\end{aligned} \tag{2}\\
\begin{aligned}
(\vartheta,\,\gamma) &= (i\tau)(\tau\gamma)i_x + \frac{B}{2}\gamma = (i\tau)(\tau\tau_1)(\tau_1\alpha)i_x + \frac{B}{2}\gamma\\
&= -\frac{C}{2}\beta + \frac{B}{2}\gamma
\end{aligned} \tag{3}\\
\begin{aligned}
(\vartheta,\,\delta) &= (i\tau)(\tau\delta)i_x + \frac{B}{2}\delta = (i\tau)(\tau\tau_1)(\tau_1\beta)i_x + \frac{B}{2}\delta\\
&= +\frac{AC}{4}\alpha + \frac{B}{2}\delta.
\end{aligned} \tag{4}
\end{gather*}
\Folio{253}In ähnlicher Weise erhält man unter Benutzung dieser vier Relationen
die Ueberschiebungen von $\vartheta$ über Producte der linearen Covarianten.

Damit will ich diese Untersuchungen vorläufig abschliessen. Wir
werden im folgenden Paragraphen noch eine Reihe anderer Ueberschiebungen
berechnen, so weit wir derselben zur Lösung der dort
gestellten Aufgabe bedürfen. Insbesondere werden wir an geeigneter
Stelle die Ueberschiebungen von $f$ über die linearen Covarianten $\alpha$, $\beta$,
$\gamma$, $\delta$ durch Formen des Systemes und durch Ueberschiebungen derselben
darstellen.

\SecMark{Typische Darstellung der Form fünften Grades}\GSec{24}{Typische Darstellung der Form fünften Grades.}

\Art{229}{229}{229. Begriff der typischen Darstellung}\textit{Begriff der \Example{83}typischen Darstellung.} Unter typischer Darstellung
einer Form $f = a_x^n$ versteht man im Allgemeinen eine derartige
Darstellung derselben, dass die Coefficienten Invarianten und
die beiden Variabeln irgend zwei Covarianten des Systemes sind. Der
neue Ausdruck für $f$ ist alsdann der unveränderliche Typus für alle
Formen, die aus $f$ durch lineare Transformation hervorgehen; und umgekehrt:
Haben zwei Formen $f$ die nämliche typische Form, so können
sie stets durch lineare Transformation in einander übergeführt werden.

Für Formen ungeraden Grades kann die typische Darstellung unter
anderm auf folgendem Wege erreicht werden. Dieselben besitzen im
allgemeinen Falle und wenn $n > 3$ stets mindestens zwei \gesperrt{lineare}
Covarianten $\alpha_x$ und $\beta_x$ mit nicht verschwindender Determinante $(\alpha\beta)$,
wie Clebsch (vgl. \glqq Binäre Formen\grqq{} \S~90, Seite 357) gezeigt hat, und
diese werden als neue Variable für die typische Darstellung benutzt.
Erhebt man nämlich die Identität:
\[
a_x(\alpha\beta) = \alpha_x(a\beta) - \beta_x(a\alpha)
\]
auf die $n^{\mathrm{te}}$ Potenz, so kommt:
\[
a_x^n \cdot (\alpha\beta)^n = \alpha_x^n(a\beta)^n - \binom{n}{1}\alpha_x^{n-1}\beta_x(a\beta)^{n-1}(a\alpha) + \cdots \pm \beta_x^n(a\alpha)^n
\]
oder:
\weq{I}{\begin{aligned}
(\alpha\beta)^n \cdot f &= (f,\ \beta^n)^n \cdot \alpha_x^n - \binom{n}{1}(f,\ \beta^{n-1}\alpha)^n \cdot \alpha_x^{n-1}\beta_x\\
&\quad + \binom{n}{2}(f,\ \beta^{n-2}\alpha^2)^n \cdot \alpha_x^{n-2}\beta_x^2 - \cdots
\end{aligned}}
Hierin sind aber die Variabeln Covarianten, die Coefficienten Invarianten,
und man hat nur noch die Aufgabe zu lösen, diese Invarianten:
\weq{II}{(f,\ \beta^n)^n,\quad (f,\ \beta^{n-1}\alpha)^n,\quad (f,\ \beta^{n-2}\alpha^2)^n \cdots (f,\ \alpha^n)^n,\quad (\alpha\beta)^n}
durch die fundamentalen Invarianten des Systemes zu ersetzen. Man
\Folio{254}hätte auch, wie dies Hermite gethan hat, statt der linearen Formen
$\alpha$ und $\beta$ die linearen Factoren einer quadratischen Covariante des
Systemes benutzen können. Dadurch ist man freilich genöthigt, Irrationalitäten
einzuführen; aber die typischen Coefficienten sind alsdann
vom niedrigeren Grade in den Coefficienten der ursprünglichen Form.

Um nun die Form $f = a_x^5$ typisch darzustellen, benutzen wir zunächst
die beiden linearen Covarianten
\[
\alpha_x = (f,\ i^2)^4, \quad \beta_x = -(f,\ i^3)^5.
\]
Wir erhalten alsdann, weil $(\alpha\beta) = -M = 3C - 2AB$:
\[
\begin{aligned}
(-M)^5 \cdot f &= \alpha_x^5 \cdot (f,\ \beta^5)^5 - 5\alpha_x^4\beta_x \cdot (f,\ \beta^4\alpha)^5\\
&\quad + 10\alpha_x^3\beta_x^2(f,\ \beta^3\alpha^2)^5 - \cdots - \beta_x^5(f,\ \alpha^5)^5
\end{aligned}
\]
und unsere Aufgabe besteht nun darin, die sechs Invarianten
\[
(f,\ \beta^5)^5,\quad (f,\ \beta^4\alpha)^5,\quad (f,\ \beta^3\alpha^2)^5,\quad (f,\ \beta^2\alpha^3)^5,\quad (f,\ \beta\alpha^4)^5,\quad (f,\ \alpha^5)^5
\]
durch die Invarianten $A$, $B$, $C$, $R$ des Systemes darzustellen.

\Art{230}{230}{230. Berechnung der Ueberschiebungen (f, α\^{}ϱ)\^{}ϱ}\textit{Berechnung der Ueberschiebungen $(f, \alpha^{\varrho})^{\varrho}$.} Zu dem Zwecke
haben wir zunächst die fünf Ueberschiebungen von $f$ über $\alpha$ durch
andere Ueberschiebungen darzustellen, eine Aufgabe, die wir hier,
wenn auch nicht in voller Ausführlichkeit, erledigen wollen. Man
findet zunächst:
\begin{gather*}
(f,\ \alpha) = 2\left((f,\ j)^2,\ i\right) \tag{I}\\
(f,\ \alpha^2)^2 = \frac{3}{2}\,\alpha\tau - Ai\alpha + \lambda j, \tag{II}
\end{gather*}
wobei $\lambda$ den Werth $B - \frac{2}{3}A^2$ besitzt. Um zur ersten Gleichung zu
gelangen, hat man in $(a\alpha)a_x^4$ die Form $\alpha_x$ durch ihren Werth
$-(ji)^2 j_x$ zu ersetzen und das so entstehende symbolische Product durch
den Identitätssatz umzuformen. Indem man dann anderntheils die Polare
$(f,\ j)_y^2$ berechnet und darin $y$ durch $i$ ersetzt, kommt man durch abermalige
Anwendung derselben Identität direct zu Gleichung (I).

Complicirter gestaltet sich die Herstellung der zweiten Relation.
Man benutzt die eben gewonnene Relation (I) und überschiebt sie
nochmals über die Form $\alpha$, indem man der Einfachheit halber für
$(f,\ j)^2$ zunächst die Bezeichnung $p_x^4$ einführt. Dies liefert
\[
4(f,\ \alpha^2)^2 = 6p_x^2 i_x (p\,i)(p\alpha) i_x + 2p_x^3(p\,i)(i\alpha),
\]
oder, indem man im zweiten Terme rechts $p_x(i\alpha)$ durch $i_x(p\alpha) - \alpha_x(p\,i)$
ersetzt:
\weq{1}{4(f,\ \alpha^2)^2 = 8(p\,i)(p\alpha)p_x^2 i_x - 2(p\,i)^2 \alpha_x p_x^2.}
Man hat nun zu berücksichtigen, dass die beiden Glieder der schon
mehrmals benutzten Polare $(f,\ j)_y^2$ einander gleich sind, da ihre Differenz
\Folio{255}wegen des sich einstellenden Factors $(aj)^3$ verschwindet, dass also
\begin{gather*}
p_x^3 p_y = (aj)^2 a_x^3 j_y \tag{2}\\
p_x^3 p_y = (aj) a_x^2 j_x a_y. \tag{3}
\end{gather*}
Mit Hilfe dieser beiden Gleichungen lässt sich nun leicht in (1) das
Symbol $p$ wiederum eliminiren, da auch die beiden Glieder von $p_x^2 p_y^2$
in (3) identisch gleich sind, und man findet so:
\weq{4}{4(f,\ \alpha^2)^2 = 8(aj)^2(ai)(j\alpha)a_x^2 i_x - 2(aj)^2(ai)^2 a_x j_x \alpha_x.}
Hierin ist der zweite Term incl. Vorzeichen nichts anderes als $+2\tau \cdot \alpha$.
Der erste Term aber geht durch die Substitution $i_x(aj) = j_x(ai) - a_x(j\,i)$
über in
\weq{5}{8(aj)^2(ai)(j\alpha)a_x^2 i_x = 8(aj)(ai)^2(j\alpha)j_x a_x^2 - 8(aj)(ai)(j\alpha)(j\,i)a_x^3,}
wobei [vgl. auch Nr.~\XR{221}, und Nr.~\XR{224} (2)]
\[
\begin{aligned}
(aj)(ai)^2(j\alpha)j_x a_x^2 &= \left(-(ai)^2 a_x^3,\ -(j\alpha)j_x^2\right) = (j,\ \vartheta) = \frac{\tau \cdot \alpha}{2}\\
-(aj)(ai)(j\alpha)(j\,i)a_x^3 &= \left(a_x^5,\ -(j\alpha)(j\,i)i_x j_x\right)^2 = (f,\ (\vartheta,\ i))^2.
\end{aligned}
\]
Demnach wird
\[ 4(f,\ a^2)^2 = 6\alpha\tau + 8(f,\ (\vartheta,\ i))^2.
\]
Führen wir hierin nun den in Nr.~\XR{227} (1) berechneten Werth von
$(\vartheta,\ i)$ ein und eliminiren die sich hiebei einstellende Form $(f,\ \tau)^2$ mittelst
Gleichung (1) Nr.~\XR{225}, so ergiebt sich in der That die oben gegebene
Relation (II). Aus den beiden Relationen (I) und (II) gehen
nun die übrigen Ueberschiebungen direct hervor. Man überschiebt (II)
abermals über $\alpha$ und findet:
\weq{III}{(f,\ \alpha^3)^3 = \alpha \cdot \gamma - \frac{2}{3}A \cdot \alpha \cdot \beta - \lambda \cdot \vartheta}
und hieraus durch weitere Ueberschiebungen
\begin{gather*}
(f,\ \alpha^4)^4 = \mu \cdot \alpha + \lambda \cdot \delta \tag{IV}\\
(f,\ \alpha^5)^5 = -\lambda \cdot R, \tag{V}
\end{gather*}
wobei $\mu$ den Werth $\frac{1}{2}N - \frac{1}{3}AM + \lambda\frac{B}{2}$ besitzt.

\Art{231}{231}{231. Berechnung der typischen Coefficienten}\textit{Berechnung der typischen Coefficienten.} Die soeben berechneten
Ueberschiebungen gestatten uns nun in Verbindung mit den in
Nr.~\XR{222} gegebenen Relationen für die Quadrate der Functionaldeterminanten
$\beta^2$, $\gamma^2$, $\delta^2$ in einfacher Weise nicht nur die typischen Coefficienten,
sondern überhaupt alle Ueberschiebungen von $f$ über ein Product
$\alpha^{\varkappa}\beta^{\lambda}\gamma^{\mu}\delta^{\nu}$, $\varkappa + \lambda + \mu + \nu = 5$, durch die Invarianten des
Systemes darzustellen. Insbesondere ist:
\[
\FolioM{256}\begin{aligned}
(f,\ \alpha^5)^5 &= -\lambda \cdot R\\
(f,\ \alpha^4\beta)^5 &= \left((f,\ \alpha^4)^4,\ \beta\right) = -\mu \cdot M + \lambda P\\
(f,\ \alpha^3\beta^2)^5 &= \left((f,\ \alpha^3)^3,\ \beta^2\right)^2 = (f,\ \alpha^3 \cdot i)^5 M - (f,\ \alpha^5)^5 \frac{A}{2}\\
&= +R\left(M + \frac{\lambda}{2}A\right), \quad \text{[weil: } (f,i)^2 = -j,\ -(j,\alpha)^3 = (\vartheta,\alpha^2)^2 = R\text{]}\\
(f,\ \alpha^2\beta^3)^5 &= \left((f,\ \alpha^2)^2,\ \beta\left(Mi - \frac{A\alpha^2}{2}\right)\right)^3\\
&= (f,\ \alpha^2\beta i)^5 M - (f,\ \alpha^4\beta)^5 \frac{A}{2}, \quad \text{[weil: } (-j,\alpha^2\beta)^3 = (\vartheta,\alpha\beta)^2\text{]}\\
&= M\left(\frac{A}{2}N - \frac{B}{2}M\right) - \frac{A}{2}(\lambda P - \mu M), \quad \text{[vgl. Nr.~\XR{228} (1)]}\\
(f,\ \alpha \cdot \beta^4)^5 &= -AMR - \frac{A^2}{4} \cdot \lambda \cdot R\\
(f,\ \beta^5)^5 &= (f,\ \beta i^2)^5 M^2 - (f,\ \beta\alpha^2 i)^5 A \cdot M + (f,\ \beta\alpha^4)^5 \frac{A^2}{4}, \quad [-(j,i)^2 = \alpha]\\
&= -M^3 + AM\left(\frac{A}{2}N - \frac{B}{2}M\right) + \frac{A^2}{4}(\lambda P - \mu M).
\end{aligned}
\]

\Art{232}{232}{232. Typische Darstellung der Covariante j}\textit{Typische Darstellung der Covariante $j$.} Ehe wir die typischen
Darstellungen der Form $f$ weiter verfolgen, wollen wir auch für die
Covariante $j$ eine solche geben, indem wir hiezu die linearen Covarianten
$\alpha$ und $\delta$ benutzen. Nach dem binomischen Lehrsatze erhält
man:
\[
(\alpha\delta)^3 j_x^3 = (j\delta)^3 \alpha_x^3 - 3(j\delta)^2(j\alpha)\alpha_x^2\delta_x + 3(j\delta)(j\alpha)^2\alpha_x\delta_x - (j\alpha)^3\delta_x^3.
\]
Hierin ist:
\begin{gather*}
(j\alpha)^3 = ((j,\alpha),\alpha^2)^2 = (-\vartheta,\alpha^2)^2 = -R \quad \text{(vgl. Nr.~\XR{224} (2), 220 (8)),} \tag*{1)}\\
\begin{aligned}
(j,\alpha^2\delta)^3 &= ((j,\alpha),\alpha\delta)^2 = (-\vartheta,\alpha\delta)^2 = (-(\vartheta,\alpha),\delta)\\
&= \left(\delta + \frac{B}{2}\alpha,\ \delta\right) = +\frac{B}{2} \cdot R \quad \text{(vgl. Nr.~\XR{228} (1)),}
\end{aligned} \tag*{2)}\\
\begin{aligned}
(j,\alpha\delta^2)^3 &= (-\vartheta,\delta^2)^2 = \left(-\vartheta,\ P\tau - C \cdot \frac{\beta^2}{2}\right)^2 \quad \text{(vgl. Nr.~\XR{222} (3)),}\\
&= -P \cdot (\vartheta,\tau)^2 + \frac{C}{2}(\vartheta,\beta^2)^2,
\end{aligned} \tag*{3)}
\end{gather*}
oder, weil nach Nr.~\XR{227} (2a) die Form $(\vartheta,\tau)^2 = 0$, so kommt:
\begin{gather*}
(j,\ \alpha\delta^2)^3 = \frac{C}{2}\left((\vartheta,\beta),\beta\right) = \frac{C}{2}\left(\frac{A}{2}\gamma - \frac{B}{2}\beta,\ \beta\right) = -\frac{CA}{4}R,\\
(j,\delta^3)^3 = \left(j,\ \delta\left(P\tau - \frac{C}{2}\beta^2\right)\right)^3 = P \cdot (j,\delta\tau)^3 - \frac{C}{2}(j,\delta\beta^2)^3, \tag*{4)}
\end{gather*}
oder, weil $(j,\tau)^2$ gemäss der Theorie cubischer Formen verschwindet:
\[
(j,\ \delta^3)^3 = -\frac{C}{2}\left(j,\ \delta\left(Mi - \frac{A\alpha^2}{2}\right)\right)^3 = +\frac{CR}{2}\left(M + \frac{AB}{4}\right).
\]

\Folio{257}Die typische Darstellung von $j$ wird also, da $(\alpha\delta) = +R$, nach
Division mit $R$
\weq{I}{
R^2\cdot j = \delta^3 + \frac{3B}{2}\cdot\delta^2\alpha + \frac34\,AC\cdot\delta\alpha^2 + \frac{C}{2}\left(M+\frac{AB}{4}\right)\cdot\alpha^3.
}

Nehmen wir an, die cubische Form $j$ besitze, gleich null gesetzt, drei
verschiedene Wurzeln $m_1\,m_2\,m_3$, was ja im Allgemeinen auch der
Fall sein wird, da sonst die Invariante $C = (\tau,\tau)^2$ des Systems
verschwinden würde, so können wir schreiben:
\weq{II}{
R^2\cdot j = (\delta - m_1\alpha)(\delta - m_2\alpha)(\delta - m_3\alpha).
}

\Art{233}{233}{233. Darstellung der Form f durch drei fünfte Potenzen}\textit{Darstellung der Form $f$ durch drei fünfte Potenzen.} Eine
der wichtigsten typischen Darstellungen der Form $f$ ist die typische
Darstellung durch fünfte Potenzen. Der Umstand, dass
\weq{1}{
(f,\,j)^3 = 0,
}
zeigt, dass es immer möglich ist, $f$ in die Gestalt
\[
f = k_1\,p_x^5 + k_2\,q_x^5 + k_3\,r_x^5
\]
zu bringen, wo $p_x$, $q_x$, $r_x$ die drei linearen als von einander
verschieden angenommenen Factoren der cubischen Form $j$ sind. Denn
nach den Ueberschiebungsgesetzen (vergl. Nr.~\XR{38}) ist stets:
\[
(k_1p_x^5 + k_2q_x^5 + k_3r_x^5,\ p_xq_xr_x)^3 = 0,
\]
und diese Gleichung ist ja gerade die Definitionsgleichung der Covariante $j = p_xq_xr_x$ (vgl. Nr.~\XR{215}).

Legen wir $j$ in der typischen Darstellung (II) zu Grunde, dann ist
\[
\begin{aligned}
p &= \delta - m_1\alpha\\
q &= \delta - m_2\alpha\\
r &= \delta - m_3\alpha,
\end{aligned}
\]
und demnach die typische Form von $f$
\weq{2}{
f = k_1(\delta - m_1\alpha)^5 + k_2(\delta - m_2\alpha)^5 + k_3(\delta - m_3\alpha)^5.
}

Die Berechnung der Constanten $k_1\,k_2\,k_3$ kann in folgender Weise
vorgenommen werden.

Wir überschieben Gleichung (2) fünfmal über $\alpha^5$, resp. $\alpha^4\delta$,
$\alpha^3\delta^2$ und erhalten:
\weq{3}{
\left.
\begin{aligned}
(f,\ \alpha^5)^5 &= -\ (k_1 + k_2 + k_3)\ R^5\\
(f,\ \alpha^4\delta)^5 &= -\ 5(k_1m_1 + k_2m_2 + k_3m_3)\ R^5\\
(f,\ \alpha^3\delta^2)^5 &= -\ 10(k_1m_1^2 + k_2m_2^2 + k_3m_3^3)\ R^5
\end{aligned}
\right\}.
}

Die Werthe der linken Seite dieser drei Gleichungen ergeben sich
unmittelbar aus den Gleichungen (III), (IV), (V) Nr.~\XR{230}, und da die
Determinante dieses Systemes (3) von linearen Gleichungen nicht
\Folio{258}verschwindet (wegen $(\tau_1\tau)^2 \gtrless 0$), so lassen sich aus ihm die drei
Constanten $k_1$, $k_2$, $k_3$ eindeutig berechnen.

\Art{234}{234}{234. Typische Darstellung von f, wenn C = 0}\textit{Typische Darstellung von $f$, wenn $C = 0$.} Sind nun aber die
drei Wurzeln der Covariante $j = 0$ nicht von einander verschieden,
sind vielmehr zwei derselben einander gleich, dann ist die Darstellung
durch fünfte Potenzen allein nicht mehr möglich. Immer noch aber
liefert die typische Darstellung von $f$ unter Zugrundelegung der Linearfactoren von $j$ ein sehr einfaches Resultat, wovon man sich sofort
überzeugen kann. In diesem Falle ist nämlich:
\weq{1}{
j = p_x^2\,q_x
}
und demnach
\weq{2}{
(f,\,j)^3 = (ap)^2(aq)\,a_x^2 = 0.
}

Erhebt man also die Identität
\[
a_x(pq) = p_x(aq) - q_x(ap)
\]
auf die fünfte Potenz, so verschwinden in der binomischen Entwicklung
rechts alle Glieder, in denen die Klammerfactoren $(ap)^2(aq)$ auftreten.
Demnach reducirt sich dieselbe auf
\weq{3}{
(pq)^5\cdot f = (aq)^5p_x^5 - 5(ap)(aq)^4q_xp_x^4 - (ap)^5q_x^5,
}
oder also auf
\weq{4}{
(pq)^5\cdot f = c_1p_x^5 + 5c_2p_x^4q_x + c_3q_x^5,
}
wo $c_1\,c_2\,c_3$ gewisse Constante sind, die wir nun berechnen wollen.

\Art{235}{235}{235. Berechnung der Coefficienten der Gleichung (4)}\textit{Berechnung der Coefficienten der Gleichung (4).} Zu dem
Zwecke gehen wir wiederum von der typischen Darstellung der Covariante $j$ aus. [Vergl. Nr.~\XR{232}, (I).] Da aber $j$ nach Voraussetzung
einen linearen Doppelfactor besitzt, und demnach ihre Discriminante
$C = (\tau,\tau)^2 = 0$ ist, so reducirt sich dieselbe auf
\[
R^2\cdot j = \delta^2\left(\delta + \frac32\,B\alpha\right).
\]

Setzen wir also
\weq{5}{
\varrho = \delta + \frac32\,B\alpha,
}
so hat man:
\weq{5a}{
R^2\cdot j = \delta^2\cdot\varrho,
}
und
\weq{5b}{
(\delta\varrho) = \frac32\,B(\delta\alpha) = -\,\frac32\,B\cdot R.
}

Die Gleichung (4) geht also über in
\[
(\delta\varrho)^5\cdot f = (a\varrho)^5\delta_x^5 - 5(a\delta)(a\varrho)^4\delta_x^4\varrho_x - (a\delta)^5\varrho_x^5,
\]
oder
\weq{6}{
(\delta\varrho)^5f = c_1\delta^5 + 5c_2\delta^4\varrho + c_3\varrho^5.
}

\Folio{259}Die Berechnung der Coefficienten $c_i$ bewerkstelligt man nun genau
in derselben Weise wie im allgemeineren Falle Nr.~\XR{233}. Wir bilden
die fünften Ueberschiebungen dieser Gleichung (6) über $\alpha^5$, $\alpha^4\delta$, $\alpha^3\delta^2$,
und erhalten dadurch drei Gleichungen zur Bestimmung der Grössen $c_i$.

Es ergiebt sich nämlich dadurch, wenn wir einen Augenblick den
Factor $(\delta\varrho)^5$ mit $m\cdot R^5$ bezeichnen [siehe Gleichung (5b)]:
\weq{6a}{
\left.
\begin{aligned}
R^5\cdot m\cdot(a\alpha)^5 &= c_1(\delta\alpha)^5 + 5c_2(\delta\alpha)^4(\varrho\alpha) + c_3(\varrho\alpha)^5\\
R^5\cdot m\cdot(a\alpha)^4(a\delta) &= 5c_2(\delta\alpha)^4(\varrho\delta) + c_3(\varrho\alpha)^4(\varrho\delta)\\
R^5\cdot m\cdot(a\alpha)^3(a\delta)^2 &= c_3(\varrho\alpha)^3(\varrho\delta)^2
\end{aligned}
\right\}.
}

Nun ist gemäss den Relationen (IV) und (V) in Nr.~\XR{230}
\begin{gather*}
(a\alpha)^5 = -\,\lambda R, \tag{7}\\
(a\alpha)^4(a\delta) = \ \mu R.
\end{gather*}

Um aber $(f,\,\alpha^3\delta^2)^5$ zu berechnen, benutzen wir am einfachsten
die Relation $\delta^2 = P\tau - \tfrac{C}{2}\beta^2$ (vergl. Nr.~\XR{222}), oder weil $C = 0$, die
Relation:
\[
\delta^2 = P\tau.
\]
Dann wird:
\[
\begin{aligned}
(a\alpha)^3(a\delta)^2 &= (f,\,\alpha^3P\tau)^5 = P((f,\tau)^2,\,\alpha^3)^3,\\
&= P\left(\left(-i\alpha - 2\,\frac{A}{3}\,j\right),\ \alpha^3\right)^3 \qquad \text{[vergl. Nr.~\XR{225}, (1)]}\\
&= \frac23\,PA(-j,\,\alpha^3)^3 = \frac23\,PA(-(j,\alpha),\,\alpha^2)^2 \qquad \text{[Nr.~\XR{224}, (2)]}\\
&= \frac23\,AP(\vartheta,\,\alpha)^2 = \frac23\,APR,
\end{aligned}
\]
oder, weil für $C = 0$ die Invariante $P = \tfrac94\,AB^2$ wird [vgl. Nr.~\XR{226}, (6)]:
\weq{9}{
(a\alpha)^3(a\delta)^2 = \frac32\,A^2B^2R.
}
Anderntheils ist:
\[
(\delta\alpha) = -\,R, \quad (\varrho\alpha) = -\,R, \quad (\varrho\delta) = +\,\frac32\,B\cdot R.
\]

Demnach ergeben sich durch Eintragen dieser Werthe aus den
Gleichungen (6a) die folgenden Gleichungen:
\weq{10}{
\left.
\begin{aligned}
m\cdot\lambda\cdot R &= c_1 + 5c_2 + c_3\\
m\cdot\mu\cdot R &= {}+\,\frac{15}{2}\,B\cdot c_2 + \frac32\,B\cdot c_3\\
-\,\frac32\,m\cdot A^2\cdot B^2\cdot R &= {}+\,\frac94\,B^2\cdot c_3
\end{aligned}
\right\}.
}
Hieraus findet sich zunächst
\[
c_3 = -\,\frac23\,A^2\cdot m\cdot R.
\]

\Folio{260}Indem man alsdann $\mu$ und $\lambda$ durch ihre Werthe (Nr.~\XR{230}) in $A$
und $B$ ersetzt, findet man ferner
\[
c_2 = c_1 = \frac{B}{6}\cdot m\cdot R.
\]

Die typische Darstellung der Form $f$ wird demnach für $C = 0$
\weq{11}{
6R^4\cdot f = B\delta^5 + 5B\delta^4\varrho - 4A^2\varrho^5.
}
Setzen wir $f = 0$, so haben wir in dieser Darstellung die
\glqq \gesperrt{Bring'sche}\grqq{} Normalform der Gleichung fünften Grades. Durch die
Substitutionen
\[
\frac{5B}{-4A^2} = Z, \quad \frac{\varrho}{\delta} = t\sqrt[4]{Z}
\]
geht sie in die von Hermite benutzte Gestalt über
\[
t^5 - t - \frac{1}{5\sqrt[4]{Z}} = 0.
\]

Sobald also $C = 0$, lässt sich immer eine lineare Transformation
angeben, wodurch die allgemeine Gleichung fünften Grades in diese
Normalform mit dem \gesperrt{einzigen} Parameter $X = \tfrac{1}{5\sqrt[4]{Z}}$ übergeht. Dagegen kann die allgemeine Gleichung fünften Grades nur durch eine
Transformation vierten Grades in diese Normalform gebracht werden.

\Art{236}{236}{236. Bedeutung der Relation C = 0}\textit{Bedeutung der Relation $C = 0$.} Es ist interessant, die Bedeutung der Relation $C = 0$ für das Formensystem noch weiter zu
untersuchen. Man findet alsdann insbesondere zweierlei: 1) Die Covarianten $j$ und $i$ besitzen, sobald $C = 0$, einen gemeinsamen linearen
Factor, oder mit andern Worten: die Invariante $C$ ist bis auf einen
Zahlenfactor gleich der Resultante von $j$ und $i$; 2) dieser gemeinsame
Factor von $i$ und $j$ ist nichts anderes als die oben eingeführte lineare
Covariante $\varrho$.

Indem wir die diesbezüglichen Untersuchungen hier anfügen, verfolgen wir einen doppelten Zweck: einmal an einem Beispiel zu zeigen,
wie durch symbolische Rechnung die Resultante zweier Covarianten
abgeleitet wird, dann aber auch, um durch die sich ergebenden Resultate ein neues Licht auf das Wesen der Bring'schen Normalform
zu werfen.

Wir beginnen damit, die Resultante von $j$ und $i$ zu berechnen.

Angenommen, die beiden linearen Factoren der quadratischen
Form $i$ seien
\[
i = r_x\,s_x;
\]
sie besitze also die Wurzeln $\xi_1 = \dfrac{-r_2}{r_1} = r$, $\xi_2 = \dfrac{-s_2}{s_1} = s$; dann ist,
\Folio{261}von einem Zahlenfactor abgesehen, die Resultante von $j(x)$ und $i(x)$
bekanntlich dargestellt durch (vergl. auch Bd.\ I Nr.~168)
\[
\begin{aligned}
R_{j,\,i} &= j(r)\cdot j(s) = (jr)^3\cdot(j's)^3 \\
&= (jr)^2(j's)^2\{(jj')(rs)+(js)(j'r)\} \\
&= (jr)^2(j's)^2(jj')(rs)+(jr)^2(j'r)(j's)^2(js) \\
&= (jr)(j's)(jj')(rs)\{(jj')(rs)+(js)(j'r)\}+(jr)^2(j'r)(j's)^2(js) \\
&= (jj')^2(jr)(j's)(rs)^2+(jr)(js)(j'r)(j's)(jj')(rs) \\
&\qquad {}+(jr)^2(js)(j's)^2(j'r).
\end{aligned}
\]

Der erste Term rechts zerfällt in die Factoren
\[
(rs)^2 = -\,2(i,\,i)^2 = -\,2A
\]
und
\[
(jj')^2(jr)(j's) = (\tau,\,rs)^2 = (\tau,\,i)^2 = B.
\]

Der zweite Term verschwindet identisch, da er durch Vertauschung
von $j$ mit $j'$ nur sein Zeichen ändert; der dritte Term endlich zerfällt
wiederum in die beiden Factoren
\[
\begin{aligned}
(jr)^2(js) &= (j,\,rs\cdot r)^3 = (j,\,i\cdot r)^3 = ((j,\,i),\,r) \\
&= -(\alpha,\,r) = -(\alpha r),
\end{aligned}
\]
und
\[
(j's)^2(jr) = -(\alpha s).
\]
Durch Substitution dieser Werthe der einzelnen Glieder erhalten wir
\[
\begin{aligned}
R_{j,\,i} &= -\,2AB+(\alpha r)(\alpha s) \\
&= -\,2AB+(\alpha^2,\,i)^2 \\
&= -\,2AB+M,
\end{aligned}
\]
oder endlich, weil $M=2AB-3C$:
\weq{1}{R_{j,\,i} = -\,3C.}

Die Resultante von $j$ und $i$ stimmt also in der That mit der
Invariante $C$ bis auf einen numerischen Factor überein.

\Art{237}{237}{237. Berechnung des gemeinsamen Factors}\textit{Berechnung des gemeinsamen Factors.} Nehmen wir nun an,
die Invariante $C$ verschwinde, und der gemeinsame lineare Factor von
$j$ und $i$ sei $r_x$, dann können wir uns die Aufgabe stellen, diesen gemeinsamen
 Factor, der sich bekanntlich auf rationalem Wege berechnen
 lässt, durch die linearen Covarianten des Systemes auszudrücken.

Um diese Aufgabe zu lösen, gehen wir von der Form aus
\[
F = (jr)^3 s_x^3 - (js)^3 r_x^3,
\]
welche sich für den Fall, dass $r$ oder $s$ der gemeinschaftliche Factor
ist, wegen $(jr)^3=0$, resp.\ $(js)^3=0$ auf den Cubus dieses gemeinschaftliches
 Factors reducirt. Nun ist aber
\[
\FolioM{262}\begin{aligned}
F &= \{(jr)s_x-(js)r_x\}\{(jr)^2s_x^2+(jr)(js)r_xs_x+(js)^2r_x^2\} \\
&= (rs)j_x\{[(jr)s_x-(js)r_x]^2+3(jr)(js)r_xs_x\} \\
&= (rs)j_x\{j_x^2(rs)^2+3(jr)(js)r_xs_x\} \\
&= \{j\cdot(rs)^2+3(jr)(js)j_xr_xs_x\}(rs).
\end{aligned}
\]

Der Factor $(rs)$ ist eine von null verschiedene Constante; der
erste Term in der Klammer hat den Werth $=-\,2A\cdot j$, der zweite
Term den Werth $3(j,\,i)^2\cdot i=-\,3\alpha\cdot i$. Also wird
\[
F = \text{Const.}\{-\,2Aj-3\alpha i\},
\]
oder, wenn wir den Factor 3 herausziehen und mit der Constanten
vereinigen:
\[
F = \text{Const.}\left\{-\frac{2}{3}\,Aj-\alpha i\right\},
\]
d.\,i. wegen Nr.~\XR{225}, (1)
\[
= \text{Const.}\,(f,\,\tau)^2.
\]

Wir haben also den Satz:
\begin{quote}
\glqq Besitzen $j$ und $i$ einen gemeinsamen Factor, ist also $C=0$,
so ist die zweite Ueberschiebung von $f$ und $\tau$ proportional
dem Cubus dieses gemeinsamen Factors.\grqq{}
\end{quote}

Schiebt man diesen Cubus $(f,\,\tau)^2$ zweimal über irgend eine beliebige
 Form zweiten Grades, so erhält man den gemeinschaftlichen
Factor \gesperrt{linear}. Wir wählen hiezu die Form $\tau$ und erhalten
\[
((f,\,\tau)^2,\,\tau)^2 = \text{Const.}\left(-\frac{2}{3}\,Aj-\alpha i,\,\tau\right)^2;
\]
nach der Theorie der cubischen Formen aber ist $(j,\,\tau)^2=0$; demnach
wird, unter Vernachlässigung der Grösse: $-\tfrac{3}{2}\cdot\text{Const.}$,
\[
\begin{aligned}
((f,\,\tau)^2,\,\tau)^2 &= +3(\alpha i,\,\tau)^2 = ((i\tau)^2\alpha+2(i\tau)(\alpha\tau)i_x) \\
&= B\cdot\alpha+2(i\tau)\{(i\tau)\alpha_x-(i\alpha)\tau_x\} \\
&= B\cdot\alpha+2(i\tau)^2\alpha-2(i\tau)(i\alpha)\tau_x \\
&= 3B\cdot\alpha+2(\tau,\,(i\alpha)i_x) \\
&= 3B\cdot\alpha+2(\tau,\,\beta) = +3B\cdot\alpha+2\delta,
\end{aligned}
\]
also wegen Nr.~\XR{235}, (5)
\[
((f,\,\tau)^2,\,\tau)^2 = \frac{1}{2}\,\varrho.
\]

Es ergiebt sich daher:
\begin{quote}
\glqq Ist $C=0$, so ist die lineare Covariante $\varrho$ der gemeinschaftliche
 Factor von $j$ und $i$, und die Gleichung fünften Grades
geht durch die Substitution $x_1=\varrho$, $x_2=\delta$ in die Bring'sche
Normalform über.\grqq{}
\end{quote}

\NextFolio{263}\Art{238}{238}{238. Typische Darstellung der Form fünften Grades für B=0}\textit{Typische Darstellung der Form fünften Grades für $B=0$.}
Unter den verschiedenen Normalformen der Gleichung fünften Grades
beansprucht neben der Bring'schen Normalform auch noch eine
von \gesperrt{Brioschi} herrührende ein hervorragendes Interesse. Auf diese
Brioschi'sche Normalform wird man direct geführt, sobald man die
typische Darstellung einer solchen Form $f$ unternimmt, deren Invariante
$B$ identisch verschwindet. Man hat nur statt der früher benutzten
linearen Covarianten $\alpha$ und $\beta$, resp.\ $\delta$ und $\varrho$ in diesem Falle die
Formen $\alpha$ und $\gamma$ für die betreffende typische Darstellung zu Grunde
zu legen. Wir wollen im Folgenden diese Normalform von $f=a_x^5$
für den Fall $B=0$ entwickeln, müssen aber zu dem Zwecke zunächst
die Ueberschiebung $(f,\,\gamma)$ durch andere Formen des Systemes darstellen, um alsdann in einfacher Weise die typischen Coefficienten
\[
(f,\,\alpha^5)^5,\quad (f,\,\alpha^4\gamma)^5,\quad (f,\,\alpha^3\gamma^2)^5,\quad (f,\,\alpha^2\gamma^3)^5,\quad (f,\,\alpha\gamma^4)^5,\quad (f,\,\gamma^5)^5
\]
berechnen zu können.

\Art{239}{239}{239. Hilfssatz für die typische Darstellung von f für B=0}\textit{Hilfssatz für die typische Darstellung von $f$ für $B=0$.} Wir
behaupten: Die lineare Ueberschiebung $(f,\,\gamma)$ lässt sich in der Form
darstellen
\weq{1}{(f,\,\gamma) = \frac{3}{2}\,\tau^2 + B\cdot(f,\,j)^2.}

Man erkennt schon aus dieser Relation deren Tragweite. Denn
für $B=0$ reducirt sich die rechte Seite auf das Quadrat der Form
$\tau$, und alle typischen Coefficienten — von dem bereits bekannten
$(f,\,\alpha^5)^5$ abgesehen — ergeben sich dann durch Ueberschiebung dieser
Form $\tau$ über Potenzen von linearen Formen\GNote{Man kann $(f,\,\gamma)$ als Polare $f_y$ für $y=\gamma$ betrachten. Im Falle $B=0$
besitzt also die betreffende Form $f$ eine erste Polare, die ein volles Quadrat ist.
Umgekehrt: Weiss man von einer Form fünften Grades, dass sie eine erste Polare
besitzt, die ein volles Quadrat ist, so ist für diese Form $B=0$, und diese Polare
ist mit $(f,\,\gamma)$ identisch.}.

Um diese Relation (1) zu beweisen, schreiben wir sie zunächst
in der Form
\[
(f,\,\gamma) - \frac{\tau^2}{2} = \tau^2 + B\cdot(f,\,j)^2
\]
und formen nun jede Seite dieser Gleichung durch symbolische Rechnung
geeignet um.

Wir erhalten dann für die linke Seite, da nach der Theorie der
cubischen Formen $(j,\,(j,\,\tau)) = -\tfrac{\tau^2}{2} = (j'\tau)(j\tau)j_x^2j_x'^2$:
\[
(f,\,\gamma) - \frac{\tau^2}{2} = (a\gamma)a_x^4 + (j'\tau)(j\tau)j_x^2j_x'^2
\]
\Folio{264}und, wenn wir im ersten Gliede $\gamma$ durch $(\tau\alpha)\tau_x$ oder wegen $\alpha_x=-(ji)^2j_x$
durch $-(ji)^2(\tau j)\tau_x$ ersetzen und im zweiten Gliede an Stelle von $j_x'^3$
das gleichwerthige Symbol $-(ai)^2a_x^3$ einführen:
\[
(f,\,\gamma) - \frac{\tau^2}{2} = -\,a_x^4(a\tau)(\tau j)(ji)^2 - a_x^2(ai)^2(a\tau)(j\tau)j_x^2,
\]
oder
\weq{2}{(f,\,\gamma) - \frac{\tau^2}{2} = a_x^2(a\tau)(j\tau)\begin{vmatrix} a_x^2, & (ai)^2 \\ j_x^2, & (ji)^2 \end{vmatrix}.}
Für die rechte Seite dagegen erhalten wir successive
\[
\begin{aligned}
B\cdot(f,\,j)^2+\tau^2 &= (i\tau)^2\cdot(aj)^2a_x^3j_x+\tau_x^2\cdot(jj')^2j_xj_x' \\
&= a_x^3j_x\{(a\tau)(ij)+(j\tau)(ai)\}^2-\tau_x^2\cdot(ai)^2(aj)^2j_xa_x.
\end{aligned}
\]

Ersetzen wir im zweiten Term rechts $(ai)j_x$ durch $(aj)i_x+(ji)a_x$,
dann reducirt sich derselbe wegen $(aj)^3a_x^2=0$ auf $\tau_x^2\cdot(ai)(aj)^3(ji)a_x^2$.
Wenn wir also darin $(aj)\tau_x$ durch $(\tau j)a_x-(\tau a)j_x$ ersetzen, so geht
die letzte Gleichung über in:
\[
B\cdot(f,\,j)^2+\tau^2 = a_x^3j_x\cdot\{(a\tau)(ij)+(j\tau)(ai)\}^2 - (ai)(ji)a_x^2\{(\tau j)a_x-(\tau a)j_x\}^2.
\]

Nun ist $(j,\,\tau)^2=0$, also verschwindet im ersten Binom rechts
das dritte, im zweiten Binom das erste Glied, während sich die beiden
mittleren Glieder gegenseitig aufheben. Es bleibt demnach:
\[
B\cdot(f,\,j)^2+\tau^2 = a_x^3j_x\cdot(a\tau)^2(ij)^2 - (ai)(ji)a_x^2\cdot(\tau a)^2j_x^2,
\]
oder
\weq{3}{B\cdot(f,\,j)^2+\tau^2 = a_x^2(a\tau)^2\begin{vmatrix} a_xj_x, & (ai)(ji) \\ j_x^2, & (ji)^2 \end{vmatrix}.}

Subtrahiren wir nun Gleichung (2) von Gleichung (3), so erhalten
 wir:
\[
\begin{aligned}
B\cdot(f,\,j)^2 + \frac{3}{2}\tau^2 - (f,\,\gamma) &= a_x^2(a\tau)^2\begin{vmatrix} a_xj_x, & (ai)(ji) \\ j_x^2, & (ji)^2 \end{vmatrix}\\
&\quad {}- a_x^2(a\tau)(j\tau)\begin{vmatrix} a_x^2, & (ai)^2 \\ j_x^2, & (ji)^2 \end{vmatrix}\\
&= a_x^2\cdot\begin{vmatrix} (a\tau)^2, & a_x^2, & (ai)^2 \\ (a\tau)(j\tau), & a_xj_x, & (ai)(ji) \\ 0, & j_x^2, & (ji)^2 \end{vmatrix},
\end{aligned}
\]
oder wegen $0=(j,\,\tau)^2=(j\tau)^2j_x$
\weq{4}{B\cdot(f,\,j)^2 + \frac{3}{2}\tau^2 - (f,\,\gamma) = a_x^2\begin{vmatrix} (a\tau)^2, & a_x^2, & (ai)^2 \\ (a\tau)(j\tau), & a_xj_x, & (ai)(ji) \\ (j\tau)^2, & j_x^2, & (ji)^2 \end{vmatrix}.}

\Folio{265}Die Determinante rechts verschwindet aber identisch; denn sie
ist durch Multiplication der beiden Determinanten
\[
\begin{vmatrix} \tau_1^{2}, & -\tau_1\tau_2, & \tau_2^{2} \\ x_1^{2}, & x_1x_2, & x_2^{2} \\ i_1^{2}, & -i_1i_2, & i_2^{2} \end{vmatrix}
\cdot
\begin{vmatrix} a_1^{2}, & 2a_1a_2, & a_2^{2} \\ a_1j_1, & a_1j_2+j_1a_2, & a_2j_2 \\ j_1^{2}, & 2j_1j_2, & j_2^{2} \end{vmatrix}
\]
entstanden. Die erste dieser Determinanten besitzt den Werth (vergl.
Bd. I Nr.~40, Anmerkung)
\[ \tau_x\cdot(\tau i)\cdot i_x, \]
die zweite besitzt den Werth:
\[ (aj)^3. \]

Die rechte Seite der Gleichung (4) geht also über in
\[ (aj)^3a_x^2\cdot(\tau i)\tau_x i_x, \]
und diese Grösse ist null, da der eine Factor $(aj)^3a_x^2=(f,j)^3$ identisch
verschwindet. Also hat man:
\[ B\cdot(f,j)^2+\frac{3}{2}\tau^2=(f,\gamma) \]
wie oben behauptet war.

\Art{240}{240}{240. Berechnung der typischen Coefficienten, wenn B=0}\textit{Berechnung der typischen Coefficienten, wenn $B=0$.} Die
typische Darstellung der Form $f=a_x^5$ für $B=0$ ergiebt sich nun,
indem wir die Identität:
\[ (\alpha\gamma)a_x=(a\gamma)\alpha_x-(a\alpha)\gamma_x \]
auf die fünfte Potenz erheben, und die typischen Coefficienten alsdann
in Function der Fundamentalinvarianten darstellen. Zu letzterem
Zwecke berücksichtigen wir, dass wegen $B=0$ folgende Beziehungen
bestehen:
\begin{gather*}
(f,\gamma) = \frac{3}{2}\tau^2, \quad (\tau,\alpha)^2 = -(\alpha\gamma) = N = \frac{AC}{2} \quad \text{(vgl. Nr.~\XR{221})} \tag{1}\\
(i,\alpha)^2 = M = -3C \quad \text{(vgl. Nr.~\XR{226})} \tag{2}\\
(\tau,\gamma)=(\tau',(\tau,\alpha))=-\frac{C}{2}\cdot\alpha \quad \text{(Identitätssatz)} \tag{3}\\
(\tau,\gamma^2)^2=((\tau,\gamma),\gamma)=-\frac{C}{2}(\alpha\gamma)=\frac{C}{2}\cdot N=\frac{AC^2}{4}\quad[\text{nach (3)}] \tag{4}\\
(\tau\gamma)(\tau\alpha)=-\frac{C}{2}(\alpha_1\alpha)=0\quad[\text{nach (3)}] \tag{5}\\
\lambda=-\frac{2}{3}A^2. \quad (\text{nach Nr.~\XR{230}}) \tag{6}
\end{gather*}

Dann erhalten wir der Reihe nach folgende Gleichungen:
\begin{gather*}
\begin{aligned}
(a\alpha)^5&=\lambda\cdot R=-\frac{2}{3}A^2\cdot R \quad \text{(vergl. Nr.~\XR{230})}\\
(a\alpha)^4(a\gamma) &= ((f,\gamma),\alpha^4)^4=\frac{3}{2}(\tau^2,\alpha^4)^4=\frac{3}{2}(\tau\alpha)^2\cdot(\tau\alpha)^2=\frac{3A^2\cdot C^2}{8}
\end{aligned}\\
\FolioM{266}\begin{aligned}
(a\alpha)^3(a\gamma)^2&=((f,\gamma),\alpha^3\gamma)^4=\frac{3}{2}(\tau^2,\alpha^3\gamma)=\frac{3}{2}(\tau\alpha)^2\cdot(\tau\gamma)(\tau\alpha)=0\\
(a\alpha)^2(a\gamma)^3 &= ((f,\gamma),\alpha^2\gamma^2)^4=\frac{3}{2}(\tau^2,\alpha^2\gamma^2)^4= \begin{pmatrix}\text{nach Ueberschiebungs-}\\ \text{gesetzen}\end{pmatrix}\\
&=\frac{3}{2}\cdot\frac{1}{6}\left\{(\tau\alpha)^2\cdot(\tau'\gamma)^2+4(\tau\gamma)(\tau\alpha)\cdot(\tau'\gamma)(\tau'\alpha)+(\tau'\alpha)^2(\tau'\gamma)^2)\right\}\\
&=\frac{1}{4}\left\{[(\tau\alpha)(\tau'\gamma)-(\tau\gamma)(\tau'\alpha)]^2+6(\tau\gamma)(\tau\alpha)\cdot(\tau'\gamma)(\tau'\alpha)\right\}\\
&=\frac{1}{4}(\tau\tau')^2\cdot(\alpha\gamma)^2=\frac{1}{4}C\cdot N^2=\frac{A^2C^3}{16}\\
(a\alpha)(a\gamma)^4&=((f,\gamma),\alpha\gamma)^4=\frac{3}{2}(\tau^2,\alpha\gamma^3)^4=\frac{3}{2}(\tau\gamma)^2\cdot(\tau\gamma)(\tau\alpha)=0\\
(a\gamma)^5&=((f,\gamma),\gamma^4)^4=\frac{3}{2}(\tau^2,\gamma^4)=\frac{3}{2}(\tau\gamma)^2\cdot(\tau\gamma)^2=\frac{3A^2C^4}{32}.
\end{aligned}
\end{gather*}

Tragen wir die soeben berechneten Werthe der typischen Coefficienten
 in die Gleichung
\[ (\alpha\gamma)^5\cdot a_x^5=\{\alpha_x(a\gamma)-\gamma_x(a\alpha)\}^5 \]
ein, so erhalten wir:
\[ -\frac{A^5\cdot C^5}{32}\cdot f = \frac{3}{32}A^2C^4\alpha^5+\frac{10}{16}A^2C^3\alpha^3\gamma^2+\frac{15}{8}A^2C^2\alpha\gamma^4-\frac{2}{3}A^2R\gamma^5. \]

Dividiren wir diese Gleichung mit $A^2C^2$ und setzen
\[ \frac{\alpha}{\gamma}\sqrt{-\frac{3}{2}C}=\xi, \]
so kommt endlich nach leichter Reduction:
\[ -\frac{1}{4}\cdot\frac{A^3C^4}{\gamma^5}\cdot\sqrt{-\frac{3C}{2}}\cdot f=\xi^5-10\xi^3+45\xi-\frac{16\sqrt{-\frac{3}{2}}}{\sqrt{C^3}}\cdot R. \]

Die Form fünften Grades erscheint hiemit abermals in einer
Normalform, die nur \gesperrt{einen} Parameter besitzt, und diese Normalform
wird die \gesperrt{Brioschi'sche} genannt. Eine ganz \gesperrt{elementare} Methode,
die allgemeine Gleichung fünften Grades durch eine Tschirnhaustransformation
 in die Brioschi'sche Form zu bringen, hat Gordan
neuerdings in den Math. Ann. Bd. XXVIII publicirt.

\SecMark{Die Discriminante und die Auflösung der Gleichung fünften Grades}\GSec{25}{Die Discriminante und die Auflösung der Gleichung fünften Grades.}

\Art{241}{241}{241. Erste Darstellung der Discriminante durch die Fundamentalinvarianten}\textit{Erste Darstellung der Discriminante durch die Fundamentalinvarianten.} Aus der in Nr.~\XR{235}, (11) gegebenen Darstellung der Form
$f$ lässt sich unmittelbar der Werth der Discriminante $\Delta$ von $f$ erschliessen. Die Discriminante muss nämlich als Resultante von $\dfrac{\partial f}{\partial x_1}$
und $\dfrac{\partial f}{\partial x_2}$ vom Grade 8 in den Coefficienten sein; deshalb kann in der
\Folio{267}ganzen und rationalen Function von Invarianten, durch welche sie
sich ausdrücken lassen muss, die Invariante $C$ zwölften Grades in
den Coefficienten nicht auftreten. $\Delta$ ist sonach unabhängig von $C$
und ändert sich daher nicht, wenn $C=0$ gesetzt wird. Die Discriminante
der Form
\[ 6R^4f = B\delta^5+5B\delta^4\varrho-4A^2\varrho^5=0 \]
ist also auch die Discriminante der allgemeinen Form. Es ist aber
\[
\begin{aligned}
\frac{\partial f}{\partial\delta} &= 5\{B\delta^4+4B\delta^3\varrho\}=0\\
\frac{\partial f}{\partial\varrho} &= 5\{B\delta^4-4A^2\varrho^4\}=0.
\end{aligned}
\]
Die erste der beiden Gleichungen liefert
\[ \frac{\delta}{\varrho} = -4. \]

Substituirt man diesen Werth in die zweite, so ergiebt sich als
Resultat der Elimination von $\tfrac{\delta}{\varrho}$:
\[ \Delta = 64B-A^2. \]

\Art{242}{242}{242. Zweite Darstellung der Discriminante}\textit{Zweite Darstellung der Discriminante.} Wir wollen im Folgenden
 noch eine zweite Methode zur Berechnung der Discriminante geben,
die an die allgemeine Form $f=a_x^5$ anknüpft und auf denselben Grundsätzen
 beruht, wie früher die Berechnung der Discriminante einer
Form vierten Grades.

Wie damals nehmen wir wieder an, die Form $f$ besitze einen
linearen Doppelfactor $p_x$, sei also dargestellt durch
\[ f = p^2\cdot l = a_x^5, \]
wo $l$ irgend eine cubische Form bedeute. Indem wir uns alsdann die
Frage stellen, auf welche Invariantenrelation $F(A,B)=0$ führt diese
Annahme, werden wir naturgemäss auf die eine geführt, deren linke
Seite wir als Discriminante bezeichnen müssen.

Die Beantwortung der Frage lässt sich mannigfach bewerkstelligen.
Es handelt sich in der Hauptsache darum, die Invarianten $A$ und $B$
der allgemeinen Form mit dem simultanen System unserer Form $f$
und $p$ in Beziehung zu setzen. Hiezu liefern uns die in Nr.~\XR{99} aus
der Bedingung $f=p^2\cdot l$ abgeleiteten Gleichungen die geeigneten
Mittel. Wir erhielten damals:
\begin{gather*}
(ap)^5=0, \quad (ap)^4a_x=0 \tag{1}\\
(ap)^3a_x^2=\lambda\cdot p^2 \tag{2}\\
(ab)^2(ap)^3b_x^3=\frac{1}{2}(i,p)\cdot p^2, \tag{3}
\end{gather*}
\Folio{268}wobei Gleichung (3) aus $(ap)^4a_x=0$ durch die a. a. O. angegebene
Reihenentwicklung entsteht. Man könnte nun direct aus diesen
Gleichungen und der Voraussetzung $a_x^5=p^2l$ die Formen $A=(i,i)^2$,
$B=(\tau,i)^2$ zu berechnen suchen; dabei würde man finden, dass beide
Formen $A$ und $B$ sich als Functionen von $(ip)^2$ und $(\tau p)^2$ darstellen
lassen. Indem wir daher hier von vornherein nach der Berechnung
dieser beiden Grössen streben, gelangen wir auf kürzerem Wege
zum Ziele.

Um den Werth von $(ip)^2$ zu ermitteln, überschieben wir (2) zweimal
über $f$ und erhalten:
\[ (ab)^2(ap)^3b_x^3 = \lambda\cdot(f,p^2)^2, \]
oder durch Comparation mit (3)
\weq{4}{(i,p)\cdot p^2=2\lambda\cdot(f,p^2)^2.}

Indem wir aber diese Gleichung abermals mit $p$ überschieben,
kommt:
\[ (i,p)^2\cdot p^2 = 6\lambda\cdot(f,p^3)^3, \]
oder endlich wegen (2)
\weq{5}{6\lambda^2=(ip)^2.}

Zur Berechnung von $(\tau p)^2$ stellen wir zunächst eine Entwicklung für
das Product $i\cdot p^4$ her, indem wir die Identität $(ab)p_x=(ap)b_x-(bp)a_x$
auf die vierte Potenz erheben, und nachträglich mit $a_xb_x$ multipliciren.
Dann kommt nach einfacher Reduction, weil $(ap)^4a_x=0$:
\[ i\cdot p^4 = -8(ap)^3a_x^2\cdot(bp)b_x^4+6(ap)^2a_x^3\cdot(bp)^2b_x^3, \]
oder:
\[ i\cdot p^4 = -8\lambda p^2\cdot(f,p)+6(f,p^2)^2\cdot(f,p^2)^2 \]
und demnach wegen Gleichung (4)
\weq{6}{i\cdot p^4 = -8\lambda p^2\cdot(f,p)+\frac{6}{4\lambda^2}\cdot p^4\cdot(ip)(i_1p_1)i_xi_{1x}.}

Das symbolische Product $2(ip)(i_1p_1)i_xi_{1x}$ lässt sich mit Hilfe des
Productsatzes (vergl. Nr.~\XR{11}) leicht in die Form $12i\lambda^2-Ap^2$ bringen,
so dass alsdann die Gleichung (6) die Form annimmt:
\weq{7}{8ip^2 = 8\lambda\cdot(f,p)+\frac{3}{4\lambda^2}Ap^4,}
wie man sieht, eine Gleichung für die einzige uns noch unbekannte
Ueberschiebung der Form $f$ über $p$. Aus ihr lässt sich zunächst
$(j,p)=(-(f,i)^2,p)$ berechnen, womit der erste Schritt zur Darstellung
 von $(\tau p)^2$ gemacht ist, da ja $\tau=(j,j)^2$. Wir überschieben
nämlich (7) zweimal über $i$ und erhalten:
\[ \frac{8}{6}\{Ap^2+4(ii_1)(pi_1)i_xp_x+i\cdot(pi_1)^2\} = -8\lambda\cdot(j,p)+\frac{3}{4\lambda^2}A\cdot p^2\cdot(pi)^2, \]
\Folio{269}oder, weil nach dem Identitätssatze das mittlere Glied links mit $2\,A\,p^2$ übereinstimmt und $(i\,p)^2 = 6\,\lambda^2$, so kommt:
\weq{8}{8\,\lambda\cdot(j,\,p) = \frac{1}{2}\,A\,p^2 - 8\,\lambda^2\cdot i.}

Ueberschiebt man aber diese Gleichung zweimal über sich selbst, so erhalten wir nach Division mit $16\,\lambda^2$:
\weq{9}{4\,(\tau p)^2 = \lambda^2\cdot A.}

Ueberschiebt man dagegen Gleichung (8) zweimal über $\tau$, so kommt, weil nach der Theorie der cubischen Formen $(j,\,\tau)^2$ verschwindet:
\[
0 = \frac{1}{2}\,A\cdot(\tau p)^2 - 8\,\lambda^2\cdot B,
\]
oder wegen (9)
\weq{10}{0 = A^2 - 64\,B.}

Wenn also $f$ einen Doppelfactor besitzt, so besteht zwischen $A$ und $B$ die Relation (10), d.\,h. $A^2-64B$ ist die Discriminante von $f$.

\Art{243}{243}{243. Auflösung der Gleichung fünften Grades}\textit{Auflösung der Gleichung fünften Grades.} Die Auflösung der Gleichung fünften Grades ist bekanntlich durch algebraische Methoden allein nicht mehr möglich. Die Grenze, bis zu welcher die Algebra vorgehen kann, haben wir bereits kennen gelernt: sie ist durch die Transformation der allgemeinen Gleichung in eine Form mit einem einzigen Parameter $Z$ gekennzeichnet. Dieselbe kann unter anderm stets nach \gesperrt{Klein} (vergl. \glqq Vorlesungen über das Ikosaeder\grqq{} \S~10, Seite 252) in \gesperrt{rationaler} Weise auf die in Nr.~\XR{192} erwähnte Ikosaedergleichung $\dfrac{C_2\cdot f^3}{H^3} = \varrho$ zurückgeführt werden, deren Wurzeln $\xi = \dfrac{x_1}{x_2} = \vartheta(\varrho)$ sich mit Hilfe elliptischer Modulfunctionen darstellen lassen. (Vergl. \gesperrt{Klein}: \glqq Vorlesungen über das Ikosaeder\grqq{} \S~7, Seite 132.) Wenn wir uns also hier mit Auflösung von Gleichungen fünften Grades beschäftigen, so müssen wir uns auf specielle Fälle beschränken, bei welchen vermöge gewisser Invariantenrelationen die Auflösung sich ohne transcendente Methoden bewerkstelligen lässt. Aus der grossen Mannigfaltigkeit der hier gegebenen Möglichkeiten besprechen wir hier nur einige wichtige Fälle. Hieher gehören in erster Linie die Formen $f$, für welche $R=0$, $M\gtrless 0$, $N\gtrless 0$; denn während für $B=0$ resp. $C=0$ nur Reductionen der Form $f$ auf gewisse, besonders interessante Normalformen eintreten und die Bedingung $A=0$ überhaupt keine bemerkenswerthe Typik zur Folge hat, zerfällt für $R=0$ die Form $f$ rational in einen linearen und einen biquadratischen Factor. Hieher gehören ferner die Fälle:
\[
\FolioM{270}\begin{aligned}
\text{II)}\quad \alpha &= 0, \text{ und eine der drei Formen } A,\ B,\ C\gtrless 0,\\
\text{III)}\quad \alpha &= 0,\ B=0,\ C=0,\ A_1=0,\ j\gtrless 0,\\
\text{IV)}\quad \alpha &= 0,\ A=B=C=0,\ j=0.
\end{aligned}
\]

\Art{244}{244}{244. Erster Fall}\textit{Erster Fall.} Wir betrachten zunächst den Fall, in welchem die schiefe Invariante verschwindet, also den Fall
\[
R=0,\ M\gtrless 0,\ N\gtrless 0.
\]

Da alle schiefen Invarianten des Systemes $R$ zum Factor haben müssen, so verschwinden dieselben durchwegs.

Solche schiefe Invarianten sind z.\,B.
\[
(f,\ \alpha)^5,\ \ (f,\ \alpha^3\beta^2)^5,\ \ (f,\ \alpha\beta^4)^5,
\]
ebenso
\[
(f,\ \gamma)^5,\ \ (f,\ \gamma^3\alpha^2)^5,\ \ (f,\ \gamma\alpha^4)^5.
\]
Wenn wir also entweder
\[
a_x(\beta\alpha) = \beta_x(a\alpha) - \alpha_x(a\beta),
\]
oder
\[
a_x(\gamma\alpha) = \gamma_x(a\alpha) - \alpha_x(a\gamma)
\]
auf die fünfte Potenz erheben, so verschwinden stets drei Glieder in der binomischen Entwicklung rechts, so dass wir erhalten:
\[
f\cdot(\beta\alpha)^5 = c_1\alpha^5 + c_2\alpha^3\beta^2 + c_3\alpha\beta^4,
\]
oder
\[
f\cdot(\gamma\alpha)^5 = \bar c_1\alpha^5 + \bar c_2\alpha^3\gamma^2 + \bar c_3\alpha\gamma^4,
\]
wo $c_1\,c_2\,c_3$, $\bar c_1\,\bar c_2\,\bar c_3$ wie in Nr.~\XR{235} zu berechnen sind. $(\beta\alpha)$ ist dabei gleich $M$, $(\gamma\alpha) = N$; da diese Invarianten nicht verschwinden, so sind die rechten Seiten in der That Entwicklungen von $F$. Setzen wir sie gleich null, so erhalten wir in beiden Fällen von vornherein eine Wurzel von $f$, nämlich $\alpha_x=0$. Der andere Factor ist dann eine biquadratische Gleichung, die sich leicht auf eine quadratische reduciren lässt.

\Art{245}{245}{245. Zweiter Fall}\textit{Zweiter Fall.} Wir nehmen an, dass die beiden Invarianten $M$ und $N$ verschwinden, woraus von selbst hervorgeht, dass auch $R$ null wird [vergl. Nr.~\XR{227}, (4)], also dass
\[
M=0,\ N=0,\ R=0.
\]
Die Invariante $C$ sei von null verschieden.

Wenn aber $M=N=0$, dann ist, wie wir nun beweisen wollen, auch $\alpha=0$, und folglich existirt in diesem Falle überhaupt keine lineare Covariante.

Nehmen wir zunächst an, $\alpha$ wäre von null verschieden. Es ist nun:
\weq{11}{i_x^2\tau_y^2 - \tau_x^2 i_y^2 = (i_x\tau_y - \tau_x i_y)(i_x\tau_y + \tau_x i_y) = 2\,\vartheta_x\vartheta_y(xy).}

\Folio{271}Ersetzen wir $y$ durch $\alpha$, so kommt:
\[
i_x^2(\tau\alpha)^2 - \tau_x^2(i\alpha)^2 = 2(\vartheta\alpha)\vartheta_x\alpha_x.
\]
Weil aber
\[
\begin{aligned}
(\tau\alpha)^2 &= N = 0,\\
(i\alpha)^2 &= M = 0,
\end{aligned}
\]
so folgt:
\[
(\vartheta,\ \alpha) = 0,
\]
d.\,h. $\vartheta$ hat den Factor $\alpha$. Da nun aber
\[
j_x^2(j\alpha) = -\vartheta, \quad \text{[vergl. Nr.~\XR{224}, (2)]}
\]
so ist auch
\[
(j\alpha)^2 j_x = ((j\alpha)j_x^2,\ \alpha) = -(\vartheta,\ \alpha) = 0.
\]
Daraus folgt, dass $j$ den linearen Factor $\alpha$ mindestens quadratisch besitzt, dass also, wenn $\varrho$ irgend ein linearer Factor
\[
j = \alpha^2\cdot\varrho,
\]
und folglich (vergl. Nr.~\XR{154})
\[
\tau = \alpha^2\cdot c,
\]
wo $c$ eine Constante ist.

Erinnern wir uns nun, dass [vergl. Nr.~\XR{230}, (II) und 225, (1)]
\weq{12}{(f,\ \alpha^2)^2 = A\cdot(f,\ \tau)^2 + Bj + \frac{3}{2}\,\alpha\tau,}
folglich
\[
(f,\ \alpha^2)^2 = Ac\cdot(f,\ \alpha^2)^2 + B\alpha^2\varrho + \frac{3}{2}\,c\alpha^3;
\]
und bedenken wir ferner, dass
\[
0 = (f,\ j)^3 = (f,\ \varrho\alpha^2)^3 = ((f,\ \alpha^2),\ \varrho),
\]
so folgt, wenn wir (10) dreimal über $\varrho$ schieben:
\[
((f,\ \alpha^2),\ \varrho^3)^3 = Ac\,((f,\ \alpha^2)^2,\ \varrho^3)^3 + B\,(\alpha^2\varrho,\ \varrho^3)^3 + \frac{3}{2}\,c\,(\alpha\varrho)^3.
\]
Nun ist aber $(\alpha^2\varrho,\ \varrho^3)^3 = 0$, und wegen
\[
((f,\ \alpha^2),\ \varrho) = 0
\]
sowohl das Glied links als auch das erste Glied rechts gleich null; es bleibt also noch
\[
(\alpha\varrho)^3 = 0,
\]
d.\,h.
\[
\varrho = c_1\alpha,
\]
folglich
\[
j = c_1\alpha^3.
\]

Da aber auch $i$ den Factor $\alpha$ besitzen muss wegen
\[
M = (i\alpha)^2 = 0,
\]
so ist auch
\[
(j,\ i)^2 = -\alpha = 0,
\]
was der Voraussetzung widerspricht.

Die Bedingung $M=0$, $N=0$ führt also stets $\alpha=0$ mit sich, wie umgekehrt aus $\alpha=0$ auch sofort das Verschwinden von $M$ und $N$ sich ergiebt.

\NextFolio{272}\Art{246}{246}{246. Zweiter Fall: R = 0, M = 0, N = 0, also auch α = 0}Wir nehmen also an, die lineare Covariante $\alpha$ verschwinde, doch von den drei fundamentalen Invarianten $A$, $B$, $C$ sei wenigstens eine von null verschieden.

Wegen $\alpha=0$ ist zunächst
\[
\vartheta = -(j,\ \alpha) = 0,
\]
und daher [vergl. Nr.~\XR{227}, (1)]
\[
2(\vartheta,\ i) = A\tau - Bi = 0.
\]

Es ist sonach $\tau$ proportional der Covariante $i$. Und da nun
\[
(f,\ \alpha) = 2((f,\ j)^2,\ i) = 0, \quad \text{[vergl. Nr.~\XR{230}, (I)]}
\]
so muss, so lange $A=(i,\ i)^2\gtrless 0$, $(f,\ j)^2$ eine Potenz von $i$ sein, d.\,h. es muss die Relation bestehen:
\[
(aj)^2 a_x^3 j_x = c\cdot i^2,
\]
oder weil
\[
A\tau = Bi,
\]
auch
\[
(aj)^2 a_x^3 j_x = c_1\tau^2,
\]
wo $c_1$ eine Constante.

Schiebt man diese Relation einmal über $j$, so erhält man, da die beiden Glieder der ersten Polare von $(aj)^2 a_x^3 j_x$ einander gleich sein müssen — ihre Differenz hat den Factor $(aj)^3$ ---
\weq{13}{(aj)^2(jj_1)a_x^3 j_{1x}^2 = c_1(\tau^2,\ j) = c_1\tau\cdot(\tau,\ j).}

Vertauscht man links $j$ mit $j_1$ und nimmt die halbe Summe, so kommt:
\[
\begin{aligned}
&\frac{1}{2}\,a_x^3(jj_1)\{(aj)^2 j_{1x}^2 - (aj_1)^2 j_x^2\}\\
&= \frac{1}{2}\,a_x^3(jj_1)\{(aj)j_{1x} - (aj_1)j_x\}\{(aj)j_{1x} + (aj_1)j_x\}\\
&= \frac{1}{2}\,a_x^4(jj_1)^2(aj)j_{1x} + \frac{1}{2}\,a_x^4(jj_1)^2(aj_1)j_x.
\end{aligned}
\]

Beide Glieder sind aber ein und dasselbe symbolische Product, welches nichts anderes darstellt, als die Functionaldeterminante von $f$ und $\tau=(jj_1)^2 j_x j_{1x}$. Wir haben also:
\[
(jj_1)^2(aj)a_x^4 j_{1x} = (f,\ \tau),
\]
und folglich lässt sich Gleichung (13) in der Form schreiben:
\[
(f,\ \tau) + c_1\tau(j,\ \tau) = 0,
\]
oder
\[
(f + c_1\tau j,\ \tau) = 0.
\]

Es müsste also, da $\tau = \tfrac{B}{A}\cdot i$ von null verschieden ist
und keine zwei gleichen Factoren besitzt, $f+c_1\tau j$ eine Potenz von $\tau$ sein. Dies ist aber unmöglich, da $f$ und $j$ ungeraden Grades. Daher bleibt nur
\[
f + c_1\tau j = 0,
\]
\Folio{273}d.\,h., wenn die lineare Covariante $\alpha$ verschwindet, aber nicht alle
fundamentalen Invarianten, so zerfällt die Form fünften Grades in ihre
Covariante $j$ und deren Hesse'sche $\tau$:
\[
f = c_2 \cdot j \cdot \tau.
\]

\Art{247}{247}{247. Dritter Fall}\textit{Dritter Fall.} Wir nehmen nun an, dass neben $\alpha = 0$ auch
die Invarianten $B$ und $C$ verschwinden mögen, während die Invariante $A$
noch willkürlich sei.

Aus der Relation [vgl. Nr.~\XR{230} (II)]
\[
(f,\alpha^2)^2 = \frac{3}{2}\,\alpha\tau - Ai\alpha + \left(B - \frac{2}{3}A^2\right) j
\]
folgt alsdann für $\alpha = 0$ die Beziehung:
\[
-\frac{2}{3}A^2 j = 0.
\]

Daraus ergiebt sich, dass entweder $A$ oder $j$ verschwinden muss. Nehmen wir an
\weq{1}{j \gtrless 0,\quad A = 0.}
Dann ist einmal $(f,\tau)^2 = 0$, weil ja nach Nr.~\XR{225}:
\weq{1}{(f,\tau)^2 = -i\alpha - \frac{2}{3}Aj,}
und ebenso [vgl. Nr.~\XR{245} (11)]:
\weq{2}{i_x^2\tau_y^2 - i_y^2\tau_x^2 = 0,}
da $\vartheta = -(j,\alpha) = 0$. Ersetzen wir in (2) $y$ durch $a$, so kommt:
\[
i\cdot(f,\tau)^2 - \tau\cdot(f,i)^2 = 0,
\]
also wegen $(f,\tau)^2 = 0$
\[
\tau\cdot(f,i)^2 = 0 = -j\cdot\tau.
\]

Da $j$ von null verschieden sein soll, so folgt daraus
\[
\tau = 0,
\]
d.\,h. aber, die Covariante $j$ ist ein reiner Cubus:
\[
j = \varrho_x^3 .
\]
Und weil nun in jedem Falle:
\[
(f,j)^3 = 0,
\]
so ist nunmehr
\[
(a\varrho)^3 a_x^2 = 0,
\]
und daraus erkennt man, dass $f$ den Factor $\varrho$ dreimal enthält. Wenn
also: $\alpha = 0$, $B = 0$, $C = 0$, $A = 0$ und $j \gtrless 0$, dann ist
\[
f = \varrho_x^3 \cdot l,
\]
wo $l$ quadratische Form ist.

\Art{248}{248}{248. Vierter Fall: B = 0, C = 0, α = 0, j = 0, A ≷ 0}Setzen wir nun aber voraus, dass
\weq{2}{A \gtrless 0,\quad j = 0;}
\Folio{274}dann besitzt zunächst $i$ wegen $A = A_{ii} \gtrless 0$ zwei verschiedene
lineare Factoren
\[
i = \varrho \cdot \sigma.
\]
Aber aus:
\[
-j = (f,i)^2 = (a\varrho)(a\sigma)a_x^3 = 0
\]
folgt, dass jedes symbolische Product mit dem Reducenten
\[
(a\varrho)(a\sigma)
\]
verschwindet. Wenn man daher die Identität
\[
a_x(\varrho\sigma) = \varrho_x(a\sigma) - \sigma_x(a\varrho)
\]
auf die fünfte Potenz erhebt, so reducirt sich die binomische Entwicklung
rechts auf ihr erstes und letztes Glied, und wir erhalten
\[
f\cdot(\varrho\sigma)^5 = c_1\varrho^5 + c_2\sigma^5,
\]
d.\,h. $f$ ist in diesem Falle eine binomische Gleichung.

\Art{249}{249}{249. Vierter Fall}\textit{Vierter Fall.} Nehmen wir endlich an, dass neben $\alpha = 0$,
$B = 0$, $C = 0$ auch
\weq{3}{j = 0 \text{ und } A = 0}
sei, dann ist zunächst $i$ ein volles Quadrat, also
\[
i = \varrho_x^2,
\]
und weil
\[
-j = (f,i)^2 = (a\varrho)^2 a_x^3 = 0,
\]
so muss $f$ den linearen Factor $\varrho$ viermal enthalten. Daraus geht
aber umgekehrt hervor, dass $i$ selbst verschwinden muss. Denn es ist
\weq{1}{\varrho_x^4(ab)^4 a_x b_x = \{b_x(a\varrho) - a_x(b\varrho)\}^4 a_x b_x .}
Der Ausdruck rechts verschwindet aber wegen der Reducenten
\[
(a\varrho)^2,\quad (b\varrho)^2,
\]
und folglich auch
\[
\varrho_x^4(ab)^4 a_x b_x = i^3 = 0.
\]
Wenn also $\alpha = 0$, $B = C = A = 0$, und $j = 0$, dann verschwindet auch $i$.

Fragen wir uns nun aber umgekehrt, welche Eigenschaft besitzt $f$, wenn $i$
verschwindet, so geht aus dieser einen Bedingung zunächst das Verschwinden
aller Invarianten hervor, so dass $f$ jedenfalls mindestens einen
quadratischen Factor besitzt, den wir mit $\varrho$ bezeichnen wollen.
Bilden wir nun:
\weq{2}{\varrho_x^4(ab)^4(a\varrho)(b\varrho) = \{b_x(a\varrho) - a_x(b\varrho)\}^4(a\varrho)(b\varrho),}
so ist der Ausdruck links gleich dem Product $\varrho_x^4\cdot(i,\varrho^2)^2 = 0$.
Die rechte Seite reducirt sich aber wegen $(a\varrho)^4 a_x = (b\varrho)^4 b_x = 0$ auf
\weq{3}{(a\varrho)^3 a_x^2 \cdot (b\varrho)^3 b_x^2 = \{(a\varrho)^3 a_x^2\}^2 = 0,}
\Folio{275}d.\,h. $f$ enthält $\varrho$ cubisch. Aus diesem Grunde erhalten wir aus der
Identität
\[
0 = \varrho_x^4\cdot(ab)^4(b\varrho)a_x = \{b_x(a\varrho) - a_x(b\varrho)\}^4(b\varrho)a_x
\]
die Beziehung:
\weq{4}{(a\varrho)^2 a_x^3 = 0,}
welche lehrt, dass $f$ den Factor $\varrho$ viermal besitzt. Verschwindet
also die Form $(f,f)^4$ identisch, so reducirt sich $f$ auf
$\varrho_x^4\cdot\sigma_x$, wo $\varrho$ und $\sigma$ lineare Formen sind,
ein Resultat, das wir schon in der allgemeinen Untersuchung § 19 erhalten
haben.

\SecMark{Das Formensystem der Form sechsten Grades f=ax\^{}6}\GSec{26}{Das Formensystem der Form sechsten Grades $f=a_x^6$.}

\Art{250}{250}{250. Aufstellung der Systeme (A\^{}(i)) und (B\^{}(i))}\textit{Aufstellung der Systeme $(A^{(i)})$ und $(B^{(i)})$.} Wie bei
der Form fünften Grades, so ist auch hier das System $(A^{(0)})$ durch
$f = a_x^6$, das System $(B^{(0)})$ durch $(f,f)^2 = (ab)^2 a_x^4 b_x^4$
dargestellt, und man zeigt wie dort, dass das aus beiden durch
Ueberschiebung entstehende System $(A^{(1)})$ nur die drei Formen enthält:
\[
f,\quad (f,f)^2,\quad ((f,f)^2, f).
\]

Dieses System $(A^{(1)})$ ist relativ vollständig mod. $(ab)^4$. Wir
überschieben dasselbe mit dem Bildsystem resp. wirklichen System
$(B^{(1)})$ der Form:
\[
k = (f,f)^4 = (ab)^4 a_x^2 b_x^2 .
\]
Da diese Form $k$ vierten Grades ist, so ist ihr System bereits bekannt.
Es besteht aus den fünf Formen:
\[
k,\quad (k,k)^2,\quad ((k,k)^2, k),\quad i_k = B,\quad j_k = C,
\]
und ist relativ vollständig mod. $(ab)^6$. Die beiden Formen $i_k$ und
$j_k$ sind Invarianten und als solche an der Ueberschiebung nicht
betheiligt. Das vollständige Formensystem $(A^{(2)})$ von $f$ besteht
demnach aus den durch Ueberschiebung der Covarianten
\[
f,\quad (f,f)^2,\quad ((f,f)^2, f)
\]
über die Covarianten
\[
k,\quad (k,k)^2,\quad ((k,k)^2, k)
\]
sich ergebenden Formen, zu welchen ausserdem die drei Invarianten
\[
A = (f,f)^6,\quad B = (k,k)^4,\quad C = ((k,k)^2, k)^4
\]
hinzutreten.

\Art{251}{251}{251. Methode der Ueberschiebung beider Systeme}\textit{Methode der Ueberschiebung beider Systeme.} Es ist nun
vortheilhaft, diesen Ueberschiebungsprocess nicht direct auf dem
allgemeinen Wege vorzunehmen, wie ihn die aus je drei Formen bestehenden
Systeme dictiren würden. Vielmehr bietet die folgende Methode wesentliche
Vereinfachungen. Denken wir uns das volle System von $f$ gebildet, so
können wir die symbolischen Producte, durch welche die Formen des
Systemes dargestellt sind, in zwei Klassen theilen.

\Folio{276}Bei den Faltungen, welche die Ueberschiebungen des Systemes $(A^{(1)})$
über das System $(B^{(1)})$ vorschreiben, entstehen nämlich nur
Klammerfactoren vom Typus $(ak)$. Alle sich so ergebenden Formen des
Systemes werden demnach mindestens die erste und höchstens die vierte
Potenz dieses Klammerfactors $(ak) = (bk_1) = (ck_2)$ etc. enthalten.
Fassen wir nun \gesperrt{alle} Formen zusammen, welche die höchste Potenz $(ak)^4$
enthalten, so kann man sich dieselben entstanden denken durch
Ueberschiebung mit der Form
\[
l = (ak)^4 a_x^2,
\]
während sämmtliche Formen, welche die drei ersten Potenzen dieses
Factors enthalten, für sich ein modulo $(ak)^4$ relativ vollständiges
System $S$ bilden. Dieses System $S$ suchen wir zuerst zu ermitteln;
indem wir dasselbe alsdann mit der Form $l$ überschieben, erhalten wir
das volle System $(A^{(2)})$ der Form $f$.

Auf diese Weise ist die Arbeit getheilt in zwei übersichtlichere und
einfachere Aufgaben, einmal weil das mod. $(ak)^4$ relativ vollständige
System viel kleiner ist als das gesammte System, dann aber auch, weil
die Ueberschiebungen über eine quadratische Form $l$ leicht discutirbar
sind.

\Art{252}{252}{252. Aufstellung der Reducenten; erster Reducent (ab)\^{}3}\textit{Aufstellung der Reducenten; erster Reducent $(ab)^3$.} Ehe
wir jedoch die erste Aufgabe in Angriff nehmen, das System $S$ zu
ermitteln, wollen wir versuchen, uns über die Reducenten, sei es nun des
Systemes $S$, oder sei es des vollen Systemes $(A^{(2)})$ zu orientiren.
Dabei erinnere ich, dass ein Klammerfactorenproduct als Reducent
bezeichnet wird, sobald das aus ihm allein construirte Stammproduct,
sowie alle daraus durch Faltung entstehenden reducibel sind. (Vergl.
Nr.~\XR{124} und \XR{144}.)

So ist $(ab)^3$ Reducent. Denn das Stammproduct $(ab)^3 a_x^3 b_x^3$ ist
reducibel, weil es verschwindet, und die aus ihm durch Faltung
hervorgehenden von null verschiedenen Formen
\[
k = (ab)^4 a_x^2 b_x^2,\quad A = (ab)^6
\]
sind bekannte in das System $(A^{(2)})$ bereits aufgenommene Formen.

\Art{253}{253}{253. Zweiter Reducent (ak)\^{}3}\textit{Zweiter Reducent $(ak)^3$.} Aus diesem Reducenten $(ab)^3$
lässt sich sofort ein zweiter gewinnen. Denn ersetzen wir in dem
symbolischen Product:
\[
(ab)^3 a_y^3 b_y b_x^2 = k_y^3 k_x (yx)
\]
$y$ durch $c$, so erhalten wir:
\[
(ab)^3(ac)^3(bc) b_x^2 c_x^2 = (kc)^3 c_x^3 k_x^3 = (ka)^3 a_x^3 k_x.
\]

\Folio{277}Da die linke Seite verschwindet, wie man durch Vertauschung von $b$ mit $c$
erkennt, so ist auch das Product:
\weq{1}{(ak)^3 a_x^3 k_x = 0 = (f,\,k)^3,}
d.\,h. reducibel; aus ihm entsteht durch Faltung die zum System $(A^{(2)})$
gehörige Form
\[
l = (ak)^4 a_x^2 ;
\]
und somit ist $(ak)^3$ Reducent.

Besitzt also ein symbolisches Product den Factor $(ab)^3$ oder $(ak)^3$,
so lässt es sich im ersten Falle, von Producten mit dem Invariantenfactor
$A$ ganz abgesehen, auf Ueberschiebungen mit der Form $k$, im zweiten
Falle auf Ueberschiebungen mit der Form $l$ reduciren. Die irreduciblen
Formen dieser beiden Ueberschiebungsgruppen werden wir alsbald kennen
lernen.

\Art{254}{254}{254. Dritter Reducent (k k')}\textit{Dritter Reducent $(k\,k')$.} Durch Combination der beiden
Reducenten $(ab)^3$ und $(ak)^3$ ergiebt sich ein dritter. Denn die
Polarenglieder $(ab)^3 a_y^3 b_x^3$ und $(ak)^3 a_y^3 k_x$ ihrer beiden
Stammproducte lassen sich in die Reihen entwickeln
\begin{gather*}
(ab)^3 a_y^3 b_x^3 = \frac{3}{2}\,k_{y^2}(yx) + \frac{1}{4}\,A(yx)^3 \tag{1}\\
(ak)^3 a_y^3 k_x = \frac{3}{4}\,l_{y^2}(yx). \tag{2}
\end{gather*}

Ersetzt man in (1) $y$ durch $k$, in (2) aber durch $b$ und
vergleicht die beiden sich so ergebenden Ueberschiebungsrelationen, so
kommt direct
\weq{I}{(f,\,l)^2 = 2\Delta + \frac{A}{3}\,k,}
wobei $\Delta$ die Hesse'sche Form von $k$ ist. Wir werden später die
Form $(f,\,l)^2$, wie überhaupt alle Ueberschiebungen von $f$ mit
$l^\varrho$, $[\varrho = 1,\,2,\,3]$, in das System $(A^{(2)})$ aufnehmen.
Die Covariante $\Delta$ ist dann eine reducible Form vermöge Gleichung
(I). Daraus folgt, dass drittens $(k\,k')$ Reducent ist. Denn
\[
(k\,k')\,k_x^3\,k_x'^{\,3} = 0
\]
und die aus diesem Stammproduct durch Faltung entstehenden sind
$\Delta$ und die Invariante $B$. Jedes symbolische Product mit dem
Factor $(k\,k')$ lässt sich also reduciren auf solche, die entweder die
Invarianten $B$ bezw. $A$ zu Factoren haben, oder auf Ueberschiebungen
mit dem Factor $(al)^2$. Die letzteren werden wir aber, soweit wir nicht
noch deren abermalige Reduction zeigen, im System vorfinden und somit
ist $(k\,k')$ Reducent auf diese Formen.

\NextFolio{278}\Art{255}{255}{255. Vierter Reducent (ab)\^{}2(ak)\^{}2}\textit{Vierter Reducent $(ab)^2(ak)^2$.} Einen vierten Reducenten
gewinnen wir durch folgende Betrachtung. Es ist nach Nr.~\XR{81} (VIII):
\weq{1}{(ak)^3 a_y a_x^2 k_x = \frac{1}{4}\,l\cdot(yx)\ \text{(wegen }(f,\,k)^3=0\text{)}}
und nach Nr.~\XR{83} (IX):
\weq{2}{(ab)\,a_y^3 a_x^2 b_x^5 = \frac{3}{2}\,(f,f)^2_{y^2}(yx) + \frac{5}{28}\,k\cdot(yx)^3.}

Ersetzen wir in (1) $y$ durch $b$, in (2) aber durch $k$, so kommt durch
Comparation der gleichen rechten Seiten:
\weq{II}{\frac{3}{2}\,\big((f,f)^2,\,k\big)^2 = \frac{1}{4}\,l\cdot f - \frac{5}{28}\,k^2.}

Es ist also $\big((f,f)^2,\,k\big)^2$ eine reducible Form, und daraus
ergiebt sich $(ab)^2(ak)^2$ als Reducent. Denn das Stammproduct
\[
P = (ab)^2(ak)^2\,a_x^2\,b_x^4\,k_x^2
\]
ist ein Glied der Ueberschiebung $\big((f,f)^2,\,k\big)^2$ und als
solches durch diese plus einer Summe niedrigerer Ueberschiebungen
darstellbar, die mindestens den Reducenten $(ab)^3$ zum Factor haben,
da sie ja aus $(f,f)^2$, resp. $k$ durch Faltung entstehen müssen (vergl.
Nr.~\XR{42}). Faltet man in dem Product $P$ den Factor $a_x$ mit $b_x$, so
entsteht $(ab)^3$, $a_x$ mit $k_x$, so kommt $(ak)^3$, und endlich $b_x$
mit $k_x$, so ergeben sich mittelst des Identitätssatzes beide
Reducenten. Es ist also $P$ und jedes aus ihm durch Faltung entstehende
Product reducibel, und folglich $(ab)^2(ak)^2$ Reducent.

\Art{256}{256}{256. Fünfter Reducent (ak)\^{}2(al)\^{}2}\textit{Fünfter Reducent $(ak)^2(al)^2$.} Da $(f,\,l)^2 = 2\Delta
+ \frac{A}{3}\,k$, so erhalten wir einen weitern Reducenten durch
Ueberschiebung dieser Form mit $k$. Es ist nämlich:
\[
\big((f,l)^2,\,k\big)^2 = (ak)^2(al)^2\,a_x^2\,k_x^2 =
\Big(2\Delta + \frac{A}{3}\,k,\ k\Big)^2.
\]

Weil aber nach der Theorie der biquadratischen Formen
\[
(\Delta,\,k)^2 = \frac{B}{6}\,k,
\]
so erhält man
\[
(ak)^2(al)^2\,a_x^2\,k_x^2 = \frac{1}{3}\,B\cdot k + \frac{1}{3}\,A\cdot\Delta.
\]

Das symbolische Product links ist also reducibel. Durch einmalige
Faltung desselben entsteht der Reducent $(ak)^3$ und demnach ist
$(ak)^2(al)^2$ Reducent.

\Art{257}{257}{257. Sechster Reducent (ab)\^{}2(al)\^{}2}\textit{Sechster Reducent $(ab)^2(al)^2$.} Da endlich $\Delta$
eine reducible Form, so ist es auch $(f,\,\Delta)^2$, und zwar findet
man ihren Werth auf folgende Weise. Es ist:
\begin{gather*}
\FolioM{279}(ak)^3 a_x^3 k_y = -\frac{3}{4}\,l(yx) \tag{1}\\
(k\,k_1)\,k_y^3\,k_{1x}^3 = \frac{3}{2}\,\Delta_{y^2}(yx) + \frac{B}{4}\,(yx)^3. \tag{2}
\end{gather*}

Ersetzt man in (1) $y$ durch $k$, in (2) aber durch $a$, so erhält man
durch Comparation der beiden entstehenden Ueberschiebungsresultate die
Relation:
\weq{III}{\frac{3}{4}\,l\cdot k = \frac{3}{2}\,(\Delta,\,f)^2 + \frac{B}{4}\,f.}
Anderntheils ist aber
\[
\begin{aligned}
(ab)^2(al)^2\,b_x^4\,a_x^2 &= \big((f,l)^2,\,f\big)^2 =
\Big(2\Delta+\frac{A}{3}\,k,\ f\Big)^2\\
&= 2(\Delta,\,f)^2 + \frac{A}{3}\,(k,\,f)^2,
\end{aligned}
\]
also wegen (III)
\weq{IV}{(ab)^2(al)^2\,b_x^4\,a_x^2 = l\cdot k - \frac{B}{3}\,f + \frac{A}{3}\,(f,\,k)^2.}

Demnach ist das symbolische Product links reducibel, und weil jedes aus
ihm durch Faltung entstehende Product wegen des Factors $(ab)^3$
gleichfalls reducibel ist, so ist $(ab)^2(al)^2$ Reducent.

\Art{258}{258}{258. Rückblick}\textit{Rückblick.} Wir haben sonach sechs Reducenten erhalten:
\[
\begin{gathered}
(ab)^3,\ (ak)^3,\ (k\,k_1),\ (ab)^2(ak)^2,\\
(ak)^2(al)^2,\ (ab)^2(al)^2.
\end{gathered}
\]

Jedes symbolische Product, das eine dieser sechs Grössen zum Factor
besitzt, ist auf andere reducibel, welche entweder eine der Invarianten
$A$ resp. $B$ zum Factor haben, oder welche durch Einführung der
Symbole $k$ resp. $l$ als \gesperrt{einfachere} Ueberschiebungen dieser Formen
über andere Formen des Systemes sich darstellen lassen. Diese
letzteren Ueberschiebungen werden wir, insoweit nicht selbst wieder
lineare Relationen unter ihnen bestehen, in das System $(A^{(2)})$
aufzunehmen haben.

Wir erhielten ferner folgende Beziehungen:
\begin{gather*}
2\Delta = 2(k,\,k)^2 = (f,\,l)^2 - \frac{1}{3}\,A\cdot k \tag{I}\\
3\,l\cdot k = 6(\Delta,\,f)^2 + B\cdot f \tag{II}\\
\big((f,l)^2,\,f\big)^2 = l\cdot k - \frac{B}{3}\,f + \frac{A}{3}\,(f,\,k)^2 \tag{III}\\
(f,\,k)^3 = 0.
\end{gather*}

Vermöge der Gleichung (I) erhält man hiezu noch die beiden
Invariantenrelationen:
\begin{gather*}
A_{ll} = (l,\,l)^2 = 2C + \frac{A}{3}\,B \tag{IV}\\
(k,\,l^2)^4 = \frac{2}{3}\,(B^2+AC). \tag{V}
\end{gather*}

\Folio{280}Die erste derselben entsteht aus (I), indem man diese Gleichung viermal
über $k$ schiebt:
\[
2(\Delta,\,k)^4 = \big((f,l)^2,\,k\big)^4 - \frac{1}{3}\,AB
\]
oder:
\[
2j_k = \big((f,k)^4,\,l\big)^2 - \frac{1}{3}\,AB
\]
oder:
\[
2C = (l,\,l)^2 - \frac{1}{3}\,AB.
\]
Die zweite wird durch die viermalige Ueberschiebung von (I) über sich
selbst geliefert:
\[
4(\Delta,\,\Delta)^4 = \big((f,l)^2,(f,l)^2\big)^4 -
\frac{2}{3}\,A\big((f,l)^2,\,k\big)^4 + \frac{1}{9}\,A^2(k,\,k)^4
\]
oder
\weq{$\alpha$}{\frac{2}{3}\,B^2 = (ab)^4(al)^2(bl_1)^2 - \frac{2}{3}\,A\Big(2C+\frac{AB}{3}\Big) + \frac{1}{9}\,A^2 B.}
Der erste Term rechts ist aber ein Glied der Ueberschiebung
\[
(k,\,l^2)^4 = \frac{1}{3}\,(ab)^4\big\{(\alpha l)^2(bl_1)^2 + 2(al)(al_1)(bl)(bl_1)\big\},
\]
welche unter Anwendung des Productsatzes auf das zweite Glied rechts in
\weq{$\beta$}{(k,\,l^2)^4 = (ab)^4(al)^2(bl_1)^2 - \frac{1}{3}\,A\cdot A_{ll}}
übergeht. Durch Substitution des hieraus sich ergebenden Werthes von
$(ab)^4(al)^2(bl_1)^2$ in Gleichung ($\alpha$) ergiebt sich die
Relation (V).

\Art{259}{259}{259. Aufstellung des Systemes S≡ 0 mod. (ak)\^{}4}\textit{Aufstellung des Systemes $S\equiv 0$ mod. $(ak)^4$.} Nach
diesen Vorbereitungen sind wir nun im Stande, durch Ueberschiebung des
Systemes $(A^{(1)})$ über das System $(B^{(1)})$ in einfacher Weise das
neue System $S\equiv 0\ \mathrm{mod}\ (ak)^4$ herzustellen. Es ergiebt
sich nämlich wegen der Reducenten und der letzten Relationen direct,
dass hiebei überhaupt nur die Ueberschiebungen der Form $k$ über die
Formen des Systemes $(A^{(1)})$ in Betracht kommen und selbst hier nur
die Ueberschiebung der ersten Potenz von $k$.

Denn die Form $\Delta$ ist nach Relation (I) Nr.~\XR{258} auf $(f,l)^2$,
also auf eine Form mit dem Modul $(ak)^4$, und auf $k$ reducibel, und
demnach reduciren sich die Ueberschiebungen zwischen ihr und den Formen
des Systemes $(A^{(1)})$ auf die Ueberschiebungen von $k$.

Die Form $(\Delta,\,k)$ ist wegen der nämlichen Relation gleichfalls
auf Formen mit dem Modul $(ak)^4$ reducibel, sei es a priori oder sei es
mittelst des Reducenten $(k\,k_1)$, also ebenfalls überflüssig.

Die Formen $B=i_k$ und $C=j_k$ sind aber Invarianten. Also bleibt in der
That vom ganzen Systeme $(B^{(1)})$ nur die Form $k$ für die
\Folio{281}zu untersuchenden Ueberschiebungen mit $f$, $(f, f)^2$, $((f, f)^2, f)$ übrig.
Nun ist bereits $(ak)^3$ Reducent, und zwar ist $(ak)^3 Q \equiv 0 \bmod (ak)^4$,
wo $Q$ irgend ein symbolisches Product. Folglich sind höhere als
zweite Ueberschiebungen überflüssig, und wir können uns demnach
auf die erste Potenz von $k$ beschränken.

Durch ein- und zweimalige Ueberschiebung von $k$ über die
Formen des Systemes $(A^{(1)})$ entstehen aber die Covarianten:
\[
\begin{aligned}
&(f,\, k), \quad (f,\, k)^2, \quad ((f,\, f)^2,\, k); \quad ((f,\, f)^2,\, k)^2, \quad \bigl(((f,\, f)^2,\, f),\, k\bigr),\\
&\qquad \bigl(((f,\, f)^2,\, f),\, k\bigr)^2.
\end{aligned}
\]
Die drei letzten Formen sind überflüssig; denn $((f, f)^2, k)^2$ ist schon
nach Nr.~\XR{255} (II) als eine reducible Form erkannt worden. Die Form
$\bigl(((f, f)^2, f), k\bigr)$ ist aber reducibel als Functionaldeterminante von einer
Functionaldeterminante und im gleichen Sinne ist auch $\psi = \bigl(((f,f)^2, f), k\bigr)^2$
eine reducible Form, in so ferne die Glieder dieser Ueberschiebung
durch den Productsatz in Aggregate umgestaltet werden können, deren
einzelne Terme theils reducible, theils bereits in das System aufgenommene
 Formen zu Factoren haben. Hievon überzeugt man sich
unmittelbar auch auf folgende Weise. Gemäss den Ueberschiebungsgesetzen
 Nr.~\XR{44} ist, da $(f, f)^5 = k^{(1)} = 0$,
\[
\bigl(((f, f)^2, f), k\bigr)^2 = G_0 + \sum(T^{(1)}, k)^1 + \sum(T^{(2)}, k)^0 + \sum(T, k^{(2)})^0,
\]
wobei das Anfangsglied $G_0 = (ab)^2 (ak)^2 (ac) a_x b_x^4 c_x^5 k_x^2$ und $T^{(1)}, T^{(2)}$;
$k^{(1)}, k^{(2)}$ Formen sind, die aus $T = ((f, f)^2, f)$ resp. $k = (f, f)^4$ durch
einmalige, resp. zweimalige Faltung entstehen. Die letzte Summe
rechts hat nur den einen Summanden $T \cdot A$; alle Summanden der
zweiten Summe zerfallen in Producte, deren einer Factor die Form $k$.
Die Formen $T^{(1)}$ in der ersten Summe sind
\[
\begin{aligned}
(ab)^3 (ac) a_x^2 b_x^3 c_x^5 &= \tfrac{1}{2} (ab)^3 a_x^2 b_x^2 c_x^5 \{(ac) b_x - (bc) a_x\} = \tfrac{1}{2} k \cdot f\\[4pt]
(ab)^2 (ac)^2 a_x^2 b_x^4 c_x^4 &= \tfrac{1}{4} \{(ab)^2 c_x^2 + (ac)^2 b_x^2 - (bc)^2 a_x^2\}^2 a_x^2 b_x^2 c_x^2 = \tfrac{1}{2} k \cdot f\\[4pt]
(ab)^2 (ac) (bc) a_x^2 b_x^3 c_x^4 &= \tfrac{1}{2} \{(ac)^2 b_x^2 + (bc)^2 a_x^2 - (ab)^2 c_x^2\} (ab)^2 a_x^2 b_x^2 c_x^2 = 0,
\end{aligned}
\]
so dass also auch die Formen $(T^{(1)}, k)^1$, wenn sie nicht verschwinden,
eine der Formen $k$ oder $f$ zu Factoren haben. $G_0$ ist aber ohnehin
reducibel nach Nr.~\XR{255} und damit die ganze rechte Seite.

\Folio{282}Das ganze System $S \equiv 0 \bmod (ab)^4$ besteht demnach aus den
zehn Formen:
\[
\left.
\begin{array}{l}
f, \quad (f, f)^2, \quad ((f, f)^2, f)\\[2pt]
k, \quad (f, k), \quad (f, k)^2, \quad ((f, f)^2, k)\\[2pt]
A, \quad B, \quad C.
\end{array}
\right\}\ S
\]

\Art{260}{260}{260. Ueberschiebung dieses Systemes S über l = (ak)\^{}4 ax\^{}2}\textit{Ueberschiebung dieses Systemes $S$ über $l = (ak)^4 a_x^2$.} Unsere
letzte Aufgabe ist somit, die Ueberschiebungen der sieben Covarianten
dieses Systemes über die Covariante
\[
l = (ak)^4 a_x^2
\]
zu studiren. Dabei ist es überhaupt nicht nöthig, Producte dieser
Formen über $l$ zu schieben. Denn alle sieben Covarianten sind geraden
 Grades, und demnach würden in jeder Ueberschiebung eines Productes
 dieser Formen über Potenzen von $l$ zerfallende Glieder gebildet
 werden können.

Wir haben also nur die erste Potenz jeder der sieben Covarianten
über Potenzen von $l$ zu schieben.

Die Form $f$ liefert dadurch die sechs neuen Formen
\[
(f, l), \quad (f, l)^2, \quad (f, l^2)^3, \quad (f, l^2)^4, \quad (f, l^3)^5, \quad (f, l^3)^6.
\]

Die Form $(f, f)^2$ giebt nur zu einer neuen Form
\[
((f, f)^2, l)
\]
Veranlassung; denn bereits bei der zweiten Ueberschiebung tritt der
Reducent $(ab)^2 (al)^2$ auf. [Vgl. Nr.~\XR{257} (IV)].

Aus den Ueberschiebungen von $((f, f)^2, f)$ mit $l$ entstehen überhaupt
 keine neuen Formen; denn die erste ist als Functionaldeterminante
 von einer Functionaldeterminante reducibel; alle weiteren besitzen
 den Reducenten $(al)^2 (ab)^2$.

Als weitere Formen des Systemes ergeben sich ferner die Ueberschiebungen
\[
(k, l), \quad (k, l)^2, \quad (k, l^2)^3,
\]
während die Invariante $(k, l^2)^4$ nach (V) Nr.~\XR{258} reducibel ist.

Von den Ueberschiebungen der Form $(f, k)$ über Potenzen von $l$
liefern die ungeraden überflüssige Formen. Denn sie enthalten resp.
Glieder wie:
\[
\begin{aligned}
&(ak) (al) l_x a_x^4 k_x^3\\
&(ak) (al)^2 (al_1) l_x a_x^2 k_x^3\\
&(ak) (al)^2 (al_1)^2 (al_2) l_{2x} k_x^3\\
&(ak) (al)^2 (al_1)^2 (al_2) (kl_3)^2 l_{2x} k_x,
\end{aligned}
\]
\Folio{283}welche stets wegen des Productsatzes auf andere Formen des Systems reducibel sind. So ist z.\,B.
\[
\begin{aligned}
(ak) (al) k_x l_x \cdot a_x^4 k_x^2 &= a_x^4 k_x^2 \{(ak)^2 l_x^2 + (al)^2 k_x^2 - (kl)^2 a_x^2\}\\
&= (f, k)^2 \cdot l + (f, l)^2 \cdot k - (f, l)^2 \cdot (k, l)^2.
\end{aligned}
\]
Dagegen liefern die geraden Ueberschiebungen vier neue Formen:
\[
((f, k), l)^2, \quad ((f, k), l^2)^4, \quad ((f, k), l^3)^6, \quad ((f, k), l^4)^8.
\]
Hiezu tritt als weitere Covariante die erste Ueberschiebung der sechsten
Covariante $(f, k)^2$ über $l$, also die Form
\[
((f, k)^2, l),
\]
während bereits ihre zweite Ueberschiebung wegen des Reducenten
$(ak)^2 (al)^2$ reducibel ist.

Die siebente Covariante $((f, f)^2, k)$ endlich liefert keine neue Form
mehr. Denn ihre erste Ueberschiebung mit $l$ ist nach dem nun wiederholt
 citirten Satze als Functionaldeterminante reducibel, und jede
weitere hat den Reducenten $(ab)^2 (al)^2$.

\Art{261}{261}{261. Tabelle der Formen des Systemes (A\^{}(2))}\textit{Tabelle der Formen des Systemes $(A^{(2)})$.} Die Gesammtheit
aller Formen des vollen Systemes von $f = a_x^6$ ist also durch folgende
26 Formen gegeben.

1) vier gerade Invarianten:
\[
A, \ B, \ C, \ (f, l^3)^6 \text{ und eine schiefe } ((f, k), l^4)^8;
\]

2) sechs quadratische Covarianten:
\[
l, \ (k, l)^2, \ (f, l^2)^4, \ (k, l^2)^3 \ (f, l^3)^5, \ ((f, k), l^3)^6;
\]

3) fünf biquadratische Formen:
\[
k, \ (f, l)^2, \ (k, l), \ (f, l^2)^3, \ ((f, k), l^2)^4;
\]

4) fünf Covarianten sechsten Grades in $x$:\GNoteText{$(f, k)^2 = p$ bei Clebsch \glqq Binäre Formen\grqq{}.}
\[
f, \ (f, k)^2,\GMark  \ (f, l), \ ((f, k)^2, l), \ ((f, k), l)^2;
\]

5) drei Covarianten achten Grades:
\[
(f, f)^2, \ (f, k), \ ((f, f)^2, l);
\]

6) eine Covariante zehnten und eine zwölften Grades, nämlich:
\[
((f, f)^2, k), \ \text{resp.} \ ((f, f)^2, f).
\]

\SecMark{Relationen zwischen den Formen des Systemes von f=ax\^{}6}\GSec{27}{Relationen zwischen den Formen des Systemes von $f=a_x^6$.}

\Art{262}{262}{262. Einführung von Ueberschiebungsgliedern in das System}\textit{Einführung von Ueberschiebungsgliedern in das System.} Nachdem
 wir durch die vorausgegangenen Untersuchungen in den Besitz
sämmtlicher Formen des vollen Systemes von $f = a_x^6$ gelangt sind,
\Folio{284}tritt an uns die Aufgabe heran, diese Formen, wenn nöthig, durch
eingliedrige symbolische Producte zu ersetzen, die für die symbolische
Rechnung als besonders tauglich erscheinen. Dies gilt insbesondere
für die fünf Invarianten des Systemes, sowie für die sechs einfachsten
Covarianten, d.\,i. für die sechs quadratischen Formen.

Von den Invarianten sind aber die drei ersten ohnehin einfache
symbolische Producte, nämlich
\[
\begin{aligned}
A &= (ab)^6, \quad B = (kk_1)^4,\\
C &= (kk_1)^2 (kk_2)^2 (k_1k_2)^2;
\end{aligned}
\]
diese werden wir beibehalten. Dagegen werden wir an Stelle der
Ueberschiebungen $(f, l^3)^6$, $((f, k), l^4)^8$ symbolische Producte einführen,
die sich aus dem simultanen System der sechs quadratischen Covarianten
 ergeben.

Von den quadratischen Covarianten sind die beiden Formen $l$
und $(k, l)^2$ durch je ein einfaches symbolisches Product dargestellt;
alle übrigen ersetzen wir durch eines ihrer Glieder.

\Art{263}{263}{263. Die quadratischen Formen}\textit{Die quadratischen Formen.} Wie bei der Form fünften
Grades die linearen Covarianten, so spielen hier die quadratischen eine
wichtige Rolle. Auch hier ist das simultane System von vornherein
bekannt, und die erste Aufgabe ist, dessen Stellung zum vollen System
von $f = a_x^6$ kennen zu lernen. Diese Aufgabe aber deckt sich mit der
vorhin gestellten: die complicirteren quadratischen Covarianten durch
einfache symbolische Producte zu ersetzen. Setzen wir nämlich neben
\weq{1}{(ak)^4 a_x^2 = l, \quad (k, l)^2 = (kl)^2 k_x^2 = m,}
die wir a priori beibehalten, auch noch
\[
(k, m)^2 = n,
\]
dann zeigt sich, dass die in dem Systeme dieser drei Formen $l, m, n$
auftretenden Functionaldeterminanten
\weq{2}{\lambda = (m, n), \quad \mu = (n, l), \quad \nu = (l, m)}
Glieder von $(k, l^2)^3$ resp. $(f, l^3)^5$, $((f, k), l^3)^6$ sind, während $n$ an
Stelle der Ueberschiebung $(f, l^2)^4$ treten kann. Denn man hat wegen
der Relation [Nr.~\XR{258} (I)]
\[
(f, l)^2 = 2\Delta + \tfrac{1}{3} A \cdot k
\]
durch zweimalige Ueberschiebung mit $l$ die Beziehung
\[
(f, l^2)^4 = 2(\Delta, l)^2 + \tfrac{1}{3} A (k, l)^2.
\]
Hierin ist nach unseren Bezeichnungen (1) $(k, l)^2 = m$; das erste
\Folio{285}Glied rechts ergiebt sich aber als zweite Ueberschiebung von $\Delta=(k,\ k)^2$
über $l$ aus der Reihenentwicklung
\[
(kk_1)^2 k_x^2 k_{1y}^2 = \Delta_{y^2} + \frac{1}{3} B (yx)^2 ,
\]
indem wir darin $y$ durch $l$ ersetzen; man erhält
\[
(kk_1)^2 (k_1 l)^2 k_x^2 = (\Delta,\ l)^2 + \frac{1}{3} B \cdot l_x^2
\]
oder
\[
\big((k,\ l)^2,\ k\big)^2 = (\Delta,\ l)^2 + \frac{1}{3} B \cdot l
\]
oder
\weq{3}{(m,\ k)^2 = n = (\Delta,\ l)^2 + \frac{1}{3} B \cdot l.}
Demnach wird:
\weq{4}{(f,\ l^2)^4 = 2n - \frac{2B}{3}\cdot l + \frac{A}{3} m,}
und folglich kann $(f,\ l^2)^4$ durch $n$ ersetzt werden.

Es ist ferner:
\[
\begin{aligned}
(k,\ l^2)^3 &= \frac{2}{2} (kl)^2(kl_1)k_xl_x = \big((k,\ l)^2,\ l\big) = (m,\ l) = -\nu\\[4pt]
(f,\ l^3)^5 &= \frac{3}{3} (al)^2(al_1)^2(al_2)a_xl_x = \big((f,\ l^2)^4,\ l\big)\\
&= \Big(2n-\frac{2}{3}Bl+\frac{1}{3}Am,\ l\Big) = 2(n,\ l)+\frac{1}{3}A(m,\ l)\\
&= 2\mu-\frac{A}{3}\nu,
\end{aligned}
\]
und endlich
\[
\begin{aligned}
-(ak)(al)^2(al_1)^2(kl_2)^2a_xk_x &= \big((kl_2)^2k_x^2,\ (al)^2(al_1)^2a_x^2\big)\\
&= \big(m,\ (f,\ l^2)^4\big)\\
&= \Big(m,\ 2n-\frac{2B}{3}l+\frac{A}{3}m\Big) = 2(m,\ n)+\frac{2}{3}B(l,\ m)\\
&= 2\lambda+\frac{2}{3}B\nu.
\end{aligned}
\]
Das symbolische Product links ist aber ein Glied der Ueberschiebung
$\big((f,\ k),\ l^3\big)^6$, so dass damit der lineare Zusammenhang von $\lambda$
mit dieser Form des Systemes hergestellt ist.

Die sechs quadratischen Covarianten des Systemes werden also der Reihe nach
durch die Formen:
\[
\begin{aligned}
&l = (ak)^4a_x^2, \quad m = (kl)^2k_x^2, \quad n = (km)^2k_x^2 = (kl)^2(kk_1)^2k_{1x}^2\\
&\lambda = (m,\ n), \quad \mu = (n,\ l), \quad \nu = (l,\ m)
\end{aligned}
\]
ersetzt.

\NextFolio{286}\Art{264}{264}{264. Die fünf Invarianten}\textit{Die fünf Invarianten.} Von den Formen
\[
(f,\ f)^6,\quad (k,\ k)^4,\quad \big((k,\ k)^2,\ k\big)^4,\quad (f,\ l^3)^6,\quad \big((f,\ k),\ l^4\big)^8
\]
werden, wie schon Eingangs erwähnt, die drei ersten beibehalten. Die vierte
ersetzen wir durch die Invariante $(l,\ n)^2 = A_{ln} = D$, die fünfte durch
die Combinante $-(lm)(mn)(nl) = R$. Was nämlich die Form $(f,\ l^3)^6$
betrifft, so hat man:
\[
\begin{aligned}
(f,\ l^3)^6 &= (al)^2(al_1)^2(al_2)^2 = \big((al)^2(al_1)^2a_x^2,\ l_{2x}^2\big)^2\\
&= \big((f,\ l^2)^4,\ l\big)^2 = \Big(2(\Delta,\ l)^2+\frac{A}{3}m,\ l\Big)^2\\
&= \Big(2n-\frac{2}{3}Bl+\frac{A}{3}m,\ l\Big)^2\\
&= 2(n,\ l)^2-\frac{2}{3}B(l,\ l)^2+\frac{1}{3}A(m,\ l)^2.
\end{aligned}
\]
Diese Gleichung lehrt, dass in der That an Stelle von $(f,\ l^3)^6$ die Form
$(n,\ l)^2 = A_{ln}$ treten darf.

In Bezug auf die Invariante $\big((f,\ k),\ l^4\big)^8$ ergiebt sich aber, dass
sie sich überhaupt nur um einen numerischen Factor von der Form
$R=-(lm)(mn)(nl)$ unterscheiden kann. Denn im Systeme von $f=a_x^6$ tritt nur
diese eine fundamentale schiefe Invariante auf, und sie ist vom Grade 15 in
den Coefficienten von $f$. Die Form $R$ ist aber gleichfalls schiefe Invariante
und vom Grade 15 in den Coefficienten; sie kann also nur eine lineare Function
der ersteren sein, d.\,h.
\[
R = \varrho\cdot\big((f,\ k),\ l^4\big)^8.
\]
Die fünf Invarianten des Systemes können demnach dargestellt werden durch die
symbolischen Producte
\[
\begin{aligned}
&A=(ab)^6,\quad B=(kk_1)^4\\
&C=(kk_1)^2(k_1k_2)^2(k_2k)^2,\quad D=A_{ln}\\
&R=-(lm)(mn)(nl).
\end{aligned}
\]

\Art{265}{265}{265. Die zweiten Ueberschiebungen von Δ und k über die quadratischen Formen l, m, n}\textit{Die zweiten Ueberschiebungen von $\Delta$ und $k$ über die
quadratischen Formen $l$, $m$, $n$.} Neben den fundamentalen quadratischen
Formen interessiren uns noch eine Reihe anderer Covarianten zweiten Grades,
die wir im Folgenden berechnen wollen. Es sind das in erster Linie die
zweiten Ueberschiebungen von $\Delta$ und $k$ über $l$, $m$, $n$, so weit sie
nicht bisher schon in Betracht gezogen wurden.

Was die Ueberschiebungen von $k$ betrifft, so war
\weq{1}{\left.\begin{aligned}
&(k,\ l)^2 = m\,, \quad (k,\ m)^2 = n\\
\text{Hiezu ergiebt sich}\quad &(k,\ n)^2 = \frac{Bm}{2}+\frac{Cl}{3}.
\end{aligned}\right\}}
\Folio{287}Denn es ist
\[
(k,\ n)^2 = (kn)^2k_x^2 = (kk_1)^2(k_1m)^2k_x^2 = (kk_1)^2(k_1k_2)^2(k_2l)^2k_x^2.
\]
Nach den Gesetzen der Reihenentwicklung hat man aber
\[
(kk_1)^2(k_1k_2)^2k_{2y}^2k_x^2 = \frac{1}{2}Bk_{y^2}+\frac{1}{3}C(yx)^2
\]
und daraus folgt unmittelbar für $y=l$ die obige Relation. Von den zweiten
Ueberschiebungen der Form $\Delta$ über $l$, $m$, $n$ ist $(\Delta,\ l)^2$
bereits berechnet [Nr.~\XR{263} (3)]. Es war
\weq{2}{\left.\begin{aligned}
&(\Delta,\ l)^2 = n-\frac{B}{3}l.\\
\text{Hiezu findet sich:}\quad &(\Delta,\ m)^2 = \frac{B}{6}m+\frac{C}{3}l\\
&(\Delta,\ n)^2 = \frac{B}{6}n+\frac{C}{3}m.
\end{aligned}\right\}}
Die zweite dieser Relationen erhalten wir, indem wir in der
Reihenentwicklung
\weq{$\alpha$}{(k\Delta)^2k_y^2\Delta_x^2 = \frac{B}{6}k_{y^2}+\frac{C}{3}(yx)^2}
$y$ durch $l$ und alsdann $(k\Delta)^2(kl)^2\Delta_x^2 = \big((\Delta,\ (kl)^2k_x^2\big)^2$ durch $(\Delta,\ m)^2$ ersetzen, während die dritte aus
derselben Entwicklung $(\alpha)$ für $y=m$ hervorgeht.

\Art{266}{266}{266. Die Ueberschiebungen von f über Producte von l, m, n}\textit{Die Ueberschiebungen von $f$ über Producte von $l$, $m$, $n$.}
Eine weitere Reihe quadratischer Covarianten liefern die vierten
Ueberschiebungen von $f$ über $l^2$, $lm$, $ln$, $m^2$, $mn$, $n^2$. Die drei
ersten ergeben sich unmittelbar durch zweimalige Ueberschiebung der schon
früher gegebenen Relation:
\[
(f,\ l)^2 = 2\Delta + \frac{A}{3}k
\]
über $l$, $m$ und $n$ unter Benutzung der eben gefundenen Relationen (1) und
(2). Das Resultat ist:
\weq{3}{\left.\begin{aligned}
(f,\ l^2)^4 &= -\frac{2}{3}Bl+\frac{A}{3}m+2n\\
(f,\ lm)^4 &= +\frac{2}{3}Cl+\frac{B}{3}m+\frac{A}{3}n\\
(f,\ ln)^4 &= +\frac{1}{9}ACl+\Big(\frac{2}{3}C+\frac{1}{6}AB\Big)m+\frac{B}{3}n
\end{aligned}\right\}.}
Hiezu treten durch nachfolgende Untersuchungen die drei weiteren Relationen:
\weq{4}{\FolioM{288}\left.\begin{aligned}
(f,\ m^2)^4 &= \Big\{\frac{1}{2}A_{lm}+\frac{AC}{9}\Big\}l+\frac{1}{6}\Big\{\frac{AB}{3}-A_{ll}\Big\}m+\frac{B}{3}n\\
(f,\ mn)^4 &= \Big\{\frac{1}{2}A_{ln}+\frac{BC}{9}\Big\}l+\frac{1}{2}\Big\{\frac{B^2}{2}+\frac{AC}{3}\Big\}m+\frac{1}{3}\Big\{\frac{AB}{6}-A_{ll}\Big\}n\\
(f,\ n^2)^4 &= \Big\{\frac{1}{2}A_{mn}-\frac{C^2}{9}\Big\}l+\Big\{A_{ln}-\frac{CB}{18}\Big\}m+\frac{1}{3}\Big\{\frac{B^2}{6}-2A_{lm}\Big\}n
\end{aligned}\right\},}
wenn wir die Invarianten $(l,\ l)^2$, $(l,\ m)^2$, $(l,\ n)^2$ etc. resp. mit
$A_{ll}$, $A_{lm}$, $A_{ln}$ etc. bezeichnen.

Zur Ermittelung dieser drei letzten Ueberschiebungen ist es nöthig, zuvor
$(f,\ m)^2$ und $(f,\ n)^2$ zu berechnen. Wir gehen aus von der schon in Nr.~\XR{255} benutzten Reihenentwicklung (1)
\weq{$\beta$}{(ak)^3a_x^2k_xa_y = \frac{l}{4}(yx).}
Ersetzen wir in ihr $y$ durch $l$, so erhält man:
\[
2(ak)^3a_x^2k_x(al)l_x = \frac{l^2}{2}.
\]
Entwickelt man die linke Seite nach dem Productsatz, so kommt:
\[
\begin{aligned}
\frac{l^2}{2} &= a_x^2(ak)^2\big\{(ak)^2l+(al)^2k_x^2-(kl)^2a_x^2\big\}\\
&= l^2+(ak)^2(al)^2a_x^2k_x^2-(ak)^2(kl)^2a_x^4\\
&= l^2+\big((f,\ l)^2,\ k\big)^2-\big(f,\ (kl)^2k_x^2\big)^2\\
&= l^2+\Big(2\Delta+\frac{A}{3}k,\ k\Big)^2-(f,\ m)^2\\
&= l^2+\frac{B}{3}\cdot k+\frac{A}{3}\Delta-(f,\ m)^2,
\end{aligned}
\]
daher
\weq{5}{(f,\ m)^2 = \frac{l^2}{2}+\frac{B}{3}\cdot k+\frac{A}{3}\Delta.}
Ersetzt man dagegen in $(\beta)$ $y$ durch $m$, so erhalten wir
\[
2(ak)^3(am)a_x^2k_xm_x = \frac{l\cdot m}{2}.
\]
Wendet man wiederum auf die linke Seite den Productsatz an, dann erhält man:
\[
\begin{aligned}
\frac{lm}{2} &= (ak)^2a_x^2\big\{(ak)^2m_x^2+(am)^2k_x^2-(km)^2a_x^2\big\}\\
&= (f,\ k)^4\cdot m + \big((f,\ m)^2,\ k\big)^2-\big(f,\ (km)^2k_x^2\big)^2\\
&= lm+\Big(\frac{l^2}{2}+\frac{B}{3}k+\frac{A}{3}\Delta,\ k\Big)^2-(f,\ n)^2.
\end{aligned}
\]
Im mittleren Gliede rechts ist die Ueberschiebung $(l^2,\ k)^2$ zu berechnen.
\Folio{289}Wir benutzen hiezu die Reihe:
\weq{II}{l_x l_y \cdot l_x l_y = (l^2)_{y^2} + \frac{1}{3} A_{ll} (yx)^2.}
Ersetzt man hier $y$ durch $k$, so kommt
\[
(lk)^2 k_x^2 \cdot l_x^2 = (l^2,\, k)^2 + \frac{1}{3}\left(2C+\frac{AB}{3}\right)k_x^4,
\]
oder
\[
(l^2,\, k)^2 = lm - \frac{1}{3}\left(2C+\frac{AB}{3}\right)k.
\]
Trägt man diesen Werth in (6) ein, so erhält man:
\[
\frac{lm}{2} = lm + \left\{\frac{1}{2}\left(lm-\frac{2}{3}Ck-\frac{1}{9}ABk\right)+\frac{B}{3}\Delta+\frac{AB}{18}k\right\}-(f,\,n)^2.
\]
Daraus folgt endlich:
\weq{7}{(f,\,n)^2 = lm - \frac{1}{3}Ck + \frac{B}{3}\Delta.}
Mit Hilfe der Relationen (5) und (7) lassen sich nun in einfacher Weise die Ueberschiebungen $(f,\,m^2)^4$, $(f,\,mn)^4$, $(f,\,n^2)^4$ berechnen.

Es ist:
\[
(f,\,m^2)^4 = \frac{1}{2}(l^2,\,m)^2+\frac{B}{3}(k,\,m)^2+\frac{A}{3}(\Delta,\,m)^2.
\]
Hierin ist, wenn wir in der Reihenentwicklung (II) $y$ durch $m$ ersetzen:
\[
(l^2,\,m)^2=(l,\,m)^2\cdot l - \frac{1}{3}A_{ll}m.
\]
Ferner hatten wir in (2) Nr.~\XR{265}
\[
(\Delta,\,m)^2=\frac{B}{6}m+\frac{C}{3}l,
\]
und da ausserdem $(k,\,m)^2=n$, $(l,\,m)^2=A_{lm}$, so ist endlich:
\[
(f,\,m^2)^4=\frac{1}{2}\left\{A_{lm}\cdot l - \frac{1}{3}A_{ll}\cdot m\right\}+\frac{B}{3}n+\frac{A}{3}\left\{\frac{B}{6}m+\frac{C}{3}l\right\}.
\]
Schieben wir aber die Relation (5) zweimal über $n$, so kommt:
\[
(f,\,m\cdot n)^4=\frac{1}{2}(l^2,\,n)+\frac{B}{3}(k,\,n)^2+\frac{A}{3}(\Delta,\,n)^2.
\]
Aus der Reihe (II) folgt wiederum für $y=n$
\[
(l^2,\,n)=(l,\,n)^2\cdot l - \frac{1}{3}A_{ll}n.
\]
Die Ueberschiebung wird also unter Berücksichtigung der Relationen (1) und (2) Nr.~\XR{265}
\[
(f,\,mn)^4=\frac{1}{2}\left\{A_{ln}l-\frac{1}{3}A_{ll}n\right\}+\frac{B}{3}\left(\frac{B}{2}m+\frac{C}{3}l\right)+\frac{A}{3}\left(\frac{B}{6}n+\frac{C}{3}m\right).
\]
Endlich ergiebt sich aus der Gleichung (7):
\[
(f,\,n^2)^2=(lm,\,n)^2-\frac{1}{3}C(k,\,n)^2+\frac{B}{3}(\Delta,\,n)^2.
\]
\Folio{290}Zur Berechnung des ersten Gliedes der rechten Seite benutzen wir die Reihe
\[
lm_y^2+ml_y^2=2(lm)_{y^2}+\frac{2}{3}A_{lm}(yx)^2.
\]
Ersetzt man hier $y$ durch $n$, so kommt:
\[
2(lm,\,n)^2=lA_{mn}+mA_{ln}-\frac{2}{3}A_{lm}n.
\]
Demnach wird
\[
\begin{aligned}
(f,\,n^2)^2&=\frac{1}{2}\left\{A_{mn}l+A_{ln}m-\frac{2}{3}A_{lm}n\right\}-\frac{C}{3}\left\{\frac{C}{3}l+\frac{B}{2}m\right\}\\
&\quad+\frac{B}{3}\left\{\frac{B}{6}n+\frac{C}{3}m\right\}.
\end{aligned}
\]
Damit wollen wir die Berechnung von quadratischen Covarianten der Form sechster Ordnung abschliessen, und zur Berechnung der Invarianten der quadratischen Fundamentalcovarianten übergehen.

\Art{267}{267}{267. Berechnung der Invarianten des simultanen Systemes l, m, n}\textit{Berechnung der Invarianten des simultanen Systemes $l$, $m$, $n$.} Die drei quadratischen Covarianten besitzen ausser der schiefen Invariante $R=(lm)(mn)(ln)$ noch sechs simultane Invarianten (vgl. Nr.~\XR{131})
\[
A_{ll},\quad A_{lm},\quad A_{ln},\quad A_{mm},\quad A_{mn},\quad A_{nn},
\]
die wir nun im Folgenden durch die Fundamentalinvarianten des Systemes von $f=a_x^6$ darstellen wollen.

Wir hatten bereits früher erhalten (vgl. Nr.~\XR{258} und Nr.~\XR{264})
\weq{1}{\left.\begin{aligned} A_{ll}&=2C+\frac{1}{3}AB\\ A_{lm}&=(k,\,l^2)^4=\frac{2}{3}(B^2+AC)\\ A_{ln}&=D. \end{aligned}\right\}.}
Hiezu ergiebt sich:
\weq{2}{\left.\begin{aligned} A_{mm}&=D\\ A_{mn}&=\frac{1}{3}\left\{B^3+2C^2+\frac{4}{3}ABC\right\}\\ A_{nn}&=\frac{1}{2}BD+\frac{2}{9}C(B^2+AC) \end{aligned}\right\}.}
Denn man hat:
\[
\begin{aligned}
A_{mm}&=((k,\,l)^2,\,m)^2=(k,\,ml)^4=((k,\,m)^2,\,l)^2=(n,\,l)^2\\
A_{mn}&=((k,\,l)^2,\,n)^2=(k,\,nl)^4=((k,\,n)^2,\,l)^2=\left(\frac{B}{2}m+\frac{C}{3}l,\ l\right)^2\\
A_{nn}&=((k,\,m)^2,\,n)^2=(k,\,mn)^4=((k,\,n)^2,\,m)^2=\left(\frac{B}{2}m+\frac{C}{3}l,\ l\right)^2.
\end{aligned}
\]

\NextFolio{291}\Art{268}{268}{268. Die Relationen für die schiefe Invariante}\textit{Die Relationen für die schiefe Invariante.} Aus der Theorie der simultanen quadratischen Formen ergiebt sich unmittelbar, dass (vgl. Nr.~\XR{133}) $R$ auch dargestellt werden kann durch
\[
R=A_{l\lambda}=A_{m\mu}=A_{n\nu},
\]
und dass ferner zwischen $R^2$ und den übrigen fundamentalen Covarianten eine Relation bestehen muss, welche aus
\[
2R^2=\begin{vmatrix} A_{ll}, & A_{lm}, & A_{ln} \\ A_{ml}, & A_{mm}, & A_{mn} \\ A_{nl}, & A_{nm}, & A_{nn} \end{vmatrix}
\]
durch Substitution der in Nr.~\XR{267} berechneten Werthe der Determinantenelemente hervorgeht.

Weitere Relationen will ich nicht mehr anführen. Die schon früher in der Theorie der quadratischen Formen gewonnenen zahlreichen Beziehungen lassen sich hier direct übertragen. In ähnlicher Weise würde man auch die Theorie der biquadratischen Formen benutzen können, um Relationen zwischen den Covarianten vierten Grades des Systemes aufzustellen.

\SecMark{Die Discriminante der Form sechsten Grades und irrationale Relationen}\GSec{28}{Die Discriminante der Form sechsten Grades und irrationale Relationen.}

\Art{269}{269}{269. Vorbereitende Untersuchungen}\textit{Vorbereitende Untersuchungen.} Die erste Berechnung der Discriminante einer Form sechsten Grades haben wir von \gesperrt{Brioschi}. Er benutzte hiebei die allgemeinen Differentialgleichungen, denen Invarianten überhaupt genügen, und charakterisirte dann die Discriminante, indem er ihnen specielle hinzufügte, welche nur durch Discriminanten befriedigt werden (Crelle's Journal Bd. 53. Vgl. auch Faà di Bruno, \glqq Theorie der binären Formen\grqq{}, deutsche Uebersetzung von Walter, S. 275).

Die genaue Kenntniss des vollen Systemes von $f$ gestattet uns indess hier wiederum den nun schon mehrmals eingeschlagenen directen Weg zu verfolgen (vgl. Discrim. der Form vierten und fünften Grades), indem wir uns fragen:
\begin{quote}
\glqq Welche Relation besteht zwischen den Invarianten $A$, $B$, $C$, $D$, wenn $f=\alpha_x^2\cdot\varphi$, wo $\alpha_x$ eine lineare und $\varphi$ eine biquadratische Form ist?\grqq{}
\end{quote}

Wie bei der Form fünften Grades, und wie überhaupt allgemein (vgl. Nr.~\XR{99}), gehen aus der Voraussetzung $f=\alpha_x^2\cdot\varphi$ folgende vier wichtige Beziehungen hervor:
\begin{gather*}
\FolioM{292}(a\alpha)^6=0,\quad (a\alpha)^5a_x=0, \tag{1}\\
(a\alpha)^4a_x^2=\lambda\cdot\alpha_x^2, \tag{2}\\
\frac{5}{2}(ab)^2(a\alpha)^4b_x^4 - \frac{5}{2}(k\alpha)^2k_x^2\cdot\alpha_x^2=\frac{1}{3}A\cdot\alpha_x^4, \tag{3}
\end{gather*}
wobei Gleichung (3) aus $(a\alpha)^4a_x$ durch die in Nr.~\XR{99} angegebene Reihenentwicklung gewonnen wird. Der Werth des Parameters $\lambda$ berechnet sich gleichfalls wie früher. Wir ersetzen in (2) $x$ durch $b$ und multipliciren mit $b_x^4$, dann erhalten wir:
\[
(a\alpha)^4(ab)^2b_x^4=\lambda\cdot(f,\,\alpha^2)^2
\]
und demnach wegen (3)
\weq{4}{\lambda\cdot(f,\,\alpha^2)^2=(k\alpha)^2k_x^2\cdot\alpha_x^2+\frac{2}{15}A\cdot\alpha_x^4.}
Ueberschiebt man aber diese Relation zweimal über $\alpha_x^2$, so kommt in Verbindung mit Gleichung (2) direct:
\weq{5}{\lambda^2=\frac{1}{6}(k\alpha)^4.}
Die nächste Aufgabe wäre nun, wiederum auch eine Relation für die erste Ueberschiebung $(f,\,\alpha)$ zu ermitteln und auf Grund der so berechneten Ueberschiebungen von $f$ und $\alpha$ das Formensystem der simultanen Invarianten von $f$ und $\alpha$ mit den Invarianten $A$, $B$, $C$, $D$ in Beziehung zu setzen. Hiebei zeigt sich aber, dass insbesondere die höheren Ueberschiebungen von $k$, $\Delta$ und $l$ über $\alpha$ die hervorragendste Rolle spielen, und wir suchen demnach hier von vornherein sie mit dem allgemeinen Formensystem in Beziehung zu setzen.

\Art{270}{270}{270. Berechnung von (lα)\^{}2 und (Δα)\^{}2}\textit{Berechnung von $(l\alpha)^2$ und $(\Delta\alpha)^2$.} Zur Berechnung der Ueberschiebungen von $l$ über $\alpha$ benutzen wir am geschicktesten die Relation (4), indem wir sie dreimal über $k$ schieben. Dann kommt:
\weq{1}{\begin{aligned} \lambda(a\alpha)^2(ak)^3a_xk_x&=\frac{1}{2}\left\{(kk_1)^2(\alpha k_1)\alpha_x+(kk_1)(\alpha k_1)^2k_x\right\}(k\alpha)^2k_{1x}-\frac{2}{15}A(k,\,\alpha^3)^3\alpha_x\\ &=-\frac{1}{2}(\Delta,\,\alpha^3)^3\alpha_x-\frac{2}{15}A(k,\,\alpha^3)^3\alpha_x,\end{aligned}}
weil das zweite Glied der Klammer rechts identisch verschwindet und $\Delta=(kk_1)^2k_x^2k_{1x}^2$ ist. Anderntheils ist aber, da nach Nr.~\XR{253}, $(f,\,k)^3=0$,
\[
(ak)^3a_y^2k_xa_x=-\frac{1}{2}l_xl_y\cdot(xy),
\]
und demnach
\weq{2}{(a\alpha)^2(ak)^3a_xk_x=\frac{1}{2}(l,\,\alpha)\cdot\alpha_x.}
Führt man diesen Werth in (1) ein, so kommt nach Division mit $\frac{1}{2}\alpha_x$:
\weq{3}{\lambda\cdot(l,\,\alpha)=-\left\{(\Delta,\,\alpha^3)^3+\frac{4}{15}A\cdot(k,\,\alpha^3)^3\right\}}
\Folio{293}und hieraus durch abermalige Ueberschiebung mit $\alpha$:
\weq{4}{\lambda\cdot(l,\ \alpha^2)^2=-\left\{(\Delta,\ \alpha^4)^4+\frac{4}{15}A\cdot(k,\ \alpha^4)^4\right\}.}
Eine zweite Gleichung zwischen $(l\alpha)^2$ und $(\Delta\alpha)^4$ erhalten wir durch
viermalige Ueberschiebung von Relation (4) mit der Form $k$, nämlich
\weq{5}{\lambda\cdot(l\alpha)^2=(\Delta,\ \alpha^4)^4+\frac{2}{15}A\cdot(k,\ \alpha^4)^4.}
Indem wir beide Gleichungen addiren, erhalten wir wegen $(k\alpha)^4=6\lambda^2$
\weq{6}{(l\alpha)^2=-\frac{2}{5}A\cdot\lambda,}
und indem wir sie subtrahiren
\[
(\Delta\alpha)^4=-\frac{6}{5}A\cdot\lambda^2.
\]
Nun lässt sich aber Gleichung (3) auch in der Form darstellen
\[
\left(\lambda\cdot l+(\Delta,\ \alpha^2)^2+\frac{4}{15}A\cdot(k,\ \alpha^2)^2,\ \alpha\right)=0,
\]
d.\,h. (vgl. Nr.~\XR{99}) die quadratische Form
\[
\lambda\cdot l_x^2+(\Delta\alpha)^2\Delta_x^2+\frac{4A}{15}(k\alpha)^2k_x^2
\]
ist eine Potenz von $\alpha$, so dass also, wenn $\varrho$ eine Proportionalitätsconstante, die Relation besteht
\weq{7}{\varrho\cdot\alpha_x^2-\lambda\cdot l_x^2=(\Delta\alpha)^2\Delta_x^2+\frac{4}{15}A\cdot(k\alpha)^2k_x^2.}
Die Constante $\varrho$ finden wir sofort, wenn wir diese Relation (7) zweimal
über sich selbst schieben. Hiebei ergiebt sich links, da
\[
(l,\ l)^2=2C+\frac{1}{3}AB,
\]
der Werth:
\weq{8}{-2\lambda\cdot\varrho(l\alpha)^2+\lambda^2\left(2C+\frac{1}{3}AB\right);}
rechts dagegen erhalten wir:
\[
(\Delta\alpha)^2(\Delta_1\alpha)^2(\Delta\Delta_1)^2+\frac{8}{15}A\cdot(\Delta\alpha)^2(k\alpha)^2(\Delta k)^2+\frac{16}{225}A^2\cdot(k\alpha)^2(k_1\alpha)^2(kk_1)^2,
\]
oder, weil nach der Theorie der biquadratischen Formen $(\Delta,\ k)^2=\frac{B}{6}k$
und $(\Delta,\ \Delta)^2=\frac{C}{3}k-\frac{B}{6}\Delta$:
\weq{9}{\frac{C}{3}(k\alpha)^4-\frac{B}{6}(\Delta\alpha)^4+\frac{8}{90}AB\cdot(k\alpha)^4+\frac{16}{225}A^2\cdot(\Delta\alpha)^4.}
Tragen wir nun in (8) und (9) die Werthe von $(k\alpha)^4$, $(\Delta\alpha)^4$, $(l\alpha)^2$
ein und setzen beide Ausdrücke wieder einander gleich, so kommt
nach einfacher Reduction:
\weq{10}{\varrho=\frac{1}{2}B-\frac{8}{75}A^2.}

\NextFolio{294}\Art{271}{271}{271. Die Discriminante}\textit{Die Discriminante.} Die Relation (7) gestattet nun aber
auch die Invariante $D=(mm_1)^2$ mit den simultanen Invarianten
$(\Delta\alpha)^4$ und $(k\alpha)^4$ in Beziehung zu setzen und damit erreichen wir zugleich
 das Ziel unserer Aufgabe. Ueberschiebt man nämlich die erwähnte
 Relation (7) zweimal über $k$, so erhält man wegen $(k,\ l)^2=m$
zunächst:
\weq{1}{\varrho\cdot(k,\ \alpha^2)^2-\lambda\cdot m=(\Delta\alpha)^2(\Delta k)^2k_x^2+\frac{4}{15}A\cdot(k\alpha)^2(k_1k)^2k_x^2.}
Die Werthe der beiden Terme rechts ergeben sich aus den entsprechenden
 Reihenentwicklungen:
\[
\begin{aligned}
(\Delta k)^2\Delta_y^2k_x^2 &= \{(\Delta,\ k)^2\}_{y^2}+\frac{1}{3}(\Delta,\ k)^4(yx)^2=\frac{B}{6}k_x^2k_y^2+\frac{C}{3}(yx)^2\\
(kk_1)^2k_x^2k_{1y}^2 &= \{(k,\ k)^2\}_{y^2}+\frac{1}{3}(k,\ k)^4(xy)^2=\Delta_x^2\Delta_y^2+\frac{B}{3}(yx)^2,
\end{aligned}
\]
indem man darin $y$ durch $\alpha$ ersetzt. Führt man alsdann diese
Werthe in (1) ein und ersetzt $\varrho$ durch $\frac{1}{2}B-\frac{8}{75}A^2$, so kommt
nach Multiplication mit $-3$:
\[
3\lambda m=\left(B-\frac{8}{25}A^2\right)(k\alpha)^2k_x^2-\frac{4}{5}A\cdot(\Delta\alpha)^2\Delta_x^2-\left(C+\frac{4}{15}AB\right)\alpha_x^2.
\]
Bilden wir nun auf beiden Seiten dieser Gleichung
\[
3\lambda m=P\cdot(k\alpha)^2k_x^2+Q\cdot(\Delta\alpha)^2\Delta_x^2+R\cdot\alpha_x^2
\]
die Hesse'sche Form, so erhalten wir
\[
\begin{aligned}
9\lambda^2D &= P^2(\Delta\alpha)^4+Q^2((\Delta,\ \Delta)^2,\ \alpha^4)^4\\
&\quad+2P\cdot Q\cdot((\Delta,\ k)^2,\ \alpha^4)^4+2P\cdot R\cdot(k\alpha)^4+2QR(\Delta\alpha)^4.
\end{aligned}
\]

Ersetzen wir hierin $(\Delta,\ \Delta)^2$ und $(\Delta,\ k)^2$ durch ihre Werthe
$\frac{C}{3}k-\frac{B}{6}\Delta$, resp. $\frac{B}{6}k$ und ordnen alsdann nach den Ueberschiebungen
$(\Delta\alpha)^4$ und $(k\alpha)^4$, so geht diese Gleichung über in:
\[
9\lambda^2D=(\Delta\alpha)^4\left\{P^2-\frac{B}{6}Q^2+2QR\right\}+(k\alpha)^4\left\{\frac{C}{3}\cdot Q^2+\frac{B}{3}\cdot PQ+2PR\right\}
\]
oder wenn wir nun $(\Delta\alpha)^2$, $(k\alpha)^2$, $P$, $Q$, $R$ durch ihre Werthe ersetzen
und mit $\lambda^2$ dividiren:
\[
\begin{aligned}
9D &= -\frac{6}{5}A\left\{B^2-\frac{8}{25}\cdot A^2B+\frac{64}{625}A^4+\frac{8}{5}AC\right\}\\
&\quad+6\left\{\frac{4}{3}\cdot\frac{16}{25}A^2C-\frac{4}{5}AB^2+\frac{32}{125}A^3B-2BC\right\}.
\end{aligned}
\]
Das ist die Invariantenrelation, welche die Voraussetzung $f=\alpha_x^2\cdot\varphi$
zur Folge hat. Wir können sie auf die einfachere Form bringen,
indem wir $\frac{2}{5}A=A_1$ setzen:
\[
\FolioM{295}12A_1^5-30A_1^3B-20A_1^2C+15A_1B^2+12BC+9D=0,
\]
und die linke Seite dieser Gleichung müssen wir als Discriminante
von $f$ bezeichnen, mit der sie auch in Bezug auf den Grad in den
Coefficienten übereinstimmt.

\Art{272}{272}{272. Irrationale Relationen bei Combinanten}\textit{Irrationale Relationen bei Combinanten.} Ehe wir die Untersuchungen
 über Co- und Invariantenrelationen verlassen, will ich
noch auf eine Gattung von irrationalen Beziehungen zwischen Combinanten
 hinweisen, auf welche bereits \gesperrt{Brill}, \gesperrt{Stephanos}, \gesperrt{Meyer}
und \gesperrt{Stroh} aufmerksam gemacht haben.

Sind nämlich $f=r_x^n$ und $\varphi=s_x^n$ zwei binäre Formen $n^{\mathrm{ten}}$ Grades,
so ist nach einem Satze von Gordan (vgl. Nr.~\XR{68} und Math. Ann.
Bd. V) jede Combinante der beiden Formen Covariante des Cayley'schen
Ausdruckes
\[
\Psi=f(x)\varphi(y)-\varphi(x)f(y),
\]
also seiner Elementarcovarianten. Diese Elementarcovarianten sind
in unserem Falle die ungeraden Ueberschiebungen von $f$ über $\varphi$, da
die geraden sich gegenseitig aufheben, also die Formen:
\[
(f,\ \varphi),\quad (f,\ \varphi)^3,\quad (f,\ \varphi)^5\ \ldots\ \text{etc.}
\]
Aber diese Covarianten können nicht von einander unabhängig sein.
Denn wenn $\varphi$ proportional $f$ ist, so verschwindet $\Psi$ und demnach alle
Elementarcovarianten, und umgekehrt: Ist $\Psi$ identisch null, so ist
$f=\varrho\cdot\varphi$, wo $\varrho$ eine Constante. Damit aber $f$ und $\varphi$ einander proportional
 sind, ist es bekanntlich schon hinreichend, dass ihre Functionaldeterminante
 $(f,\ \varphi)$ identisch verschwindet. Wenn also schon das
Verschwinden der ersten Elementarcovariante auch das Verschwinden
von $\Psi$ und damit aller übrigen Elementarcovarianten nach sich zieht,
so können diese letzteren nicht mehr unabhängig sein von $(f,\ \varphi)$.
Es müssen vielmehr die Coefficienten der späteren Ueberschiebungen
homogene und irrationale Functionen der Coefficienten von $(f,\ \varphi)$ sein.

Man kann daher sich die Fragen stellen: Welches sind diese
Coefficientenrelationen und wie gelangt man zu ihnen? Was die zweite
Frage betrifft, so kann man zu ihrer Beantwortung einen schon mehrfach
 benutzten Weg einschlagen. Wir bilden eine Covariante von
$(f,\ \varphi)$ durch Ueberschiebung dieser Form über sich selbst, und sehen
nach, ob sich diese Form nicht auch simultan durch eine Ueberschiebung
 von $F=(f,\ \varphi)$ über eine der übrigen Elementarcovarianten
darstellen lässt. Dies ist sicher der Fall, wenn z.\,B. ein Glied der
Ueberschiebung $(F,\ F)^\nu$ verschwindet, da man weiss, dass jedes Glied
einer Ueberschiebung nach dieser und niedrigeren Ueberschiebungen
von $F$ über andere Formen entwickelt werden kann.

\Folio{296}Nun tritt bereits für $\nu=4$, also in $(F,\ F)^4$ ein solches Glied
auf. Es ist, wenn $F=(f,\ \varphi)=(rs)r_x^{n-1}s_x^{n-1}$, das Glied
\[
(rs)(r_1s_1)(rr_1)(sr_1)(rs_1)(ss_1)r_x^{n-3}s_x^{n-3}r_{1x}^{n-3}s_{1x}^{n-3},
\]
welches verschwindet, weil es durch Vertauschung von $r$ mit $r_1$ nur
sein Zeichen ändert. Es muss also eine Relation bestehen von der
Form
\weq{I}{0=(F,\ F)^4+\sum_{\nu=0}^{\nu=3}\varrho_\nu(F,\ \Phi_\mu)^\nu,}
wobei $\Phi_\mu$ irgend welche spätere Elementarcovarianten niedrigerern
Grades als $F$ sind. Durch Coefficientenvergleichung findet man alsdann
 jene Relationen, welche die Coefficienten der Formen $\Phi_\mu$ mit
denen von $F$ in Beziehung setzen.

\Art{273}{273}{273. Beispiel}\textit{Beispiel.} Wir wollen hier an einem speciellen Falle, in
welchem die Functionaldeterminante $F=(f,\ \varphi)$ eine Form sechsten
Grades ist, diese allgemeinen Betrachtungen erläutern. Die Formen
$f$ und $\varphi$ sind alsdann zwei biquadratische Formen
\[
f=r_x^4,\quad \varphi=s_x^4,
\]
und ihre Combinanten entstehen durch Ueberschiebung der beiden
einzig vorhandenen Elementarcombinanten
\[
\begin{aligned}
F &= (rs)r_x^3s_x^3=a_x^6\\
\Phi &= (rs)^3r_xs_x.
\end{aligned}
\]

Nach dem Vorausgegangenen sind die Coefficienten der Form $\Phi$
irrationale Functionen der Coefficienten von $F$, und unsere Aufgabe
ist, die Beziehungen zwischen diesen Coefficienten herzustellen. Da
wir es hier ausser der Combinante $F$ nur noch mit \gesperrt{einer} Combinante
$\Phi$ zu thun haben, so wird die oben aufgestellte allgemeine Relation
(I) in einfacher Weise zum Ziele führen. Wir bilden demnach $(F,\ F)^4$,
also die Covariante $k$ von $F=a_x^6$. Da diese Form $k=(ab)^4a_x^2b_x^2$
aus der gemischten Polare $a_x^2a_y^2a_z^2$ für $y=z=b$ hervorgeht, so wollen
wir zunächst diese gemischte Polare in Symbolen $r$, $s$ darstellen.

Wir substituiren zu dem Zwecke in der Identität:
\[
a_x^6=(rs)r_x^3s_x^3
\]
für $x_i$ den Werth $\lambda_1x_i+\lambda_2y_i+\lambda_3z_i$, dann kommt:
\[
(\lambda_1a_x+\lambda_2a_y+\lambda_3a_z)^6=(rs)(\lambda_1r_x+\lambda_2r_y+\lambda_3r_z)^3(\lambda_1s_x+\lambda_2s_y+\lambda_3s_z)^3.
\]
Durch Comparation der Glieder mit dem Factor $\lambda_1^2\lambda_2^2\lambda_3^2$ erhält man:
\[
90a_x^2a_y^2a_z^2=36(rs)r_xr_yr_zs_xs_ys_z+9(rs)\sum r_x^2r_ys_ys_z^2,
\]
\Folio{297}wobei sich die Summe über die sechs möglichen Producte von der Gestalt $r_x^2 r_y s_y s_z^2$ erstreckt. Addiren wir rechts sechsmal das Product $9\,(rs)\,r_x r_y r_z s_x s_y s_z$, indem wir gleichzeitig jeden solchen Summanden von je einem Gliede unter dem Summenzeichen subtrahiren, so findet man nach zweimaliger Anwendung der Identitäten
\[
r_x s_y - s_x r_y = (rs)(xy), \quad r_x s_z - s_x r_z = (rs)(xz), \quad r_y s_z - r_z s_y = (rs)(yz)
\]
die Relation:
\[
90\,a_x^6\,a_y^2\,a_z^2 = 90\,(rs)\,r_x r_y r_z s_x s_y s_z + 9\,(rs)^3 \sum (xy)^2 r_z s_z.
\]

Dividiren wir dieselbe durch 45 und setzen nun
\[
\frac{2}{5}\,\Phi = \frac{2}{5}\,(rs)^3\,r_x s_x = p_x^2\text{, etc.},
\]
so kommt:
\[
2\,a_x^2 a_y^2 a_z^2 = 2\,(rs)\,r_x r_y r_z s_x s_y s_z + \frac{1}{2}\left\{ p_x^2 (yz)^2 + p_y^2 (xz)^2 + p_z^2 (xy)^2 \right\},
\]
oder, indem wir den Productsatz
\[
p_y p_z (xy)(xz) + \frac{1}{2} p_x^2 (yz)^2 = \frac{1}{2}\left\{ p_y^2(xz)^2 + p_z^2(xy)^2 \right\}
\]
auf den zweiten Term rechts anwenden:
\weq{II}{
2\,a_x^2 a_y^2 a_z^2 = 2\,(rs)\,r_x r_y r_z s_x s_y s_z + p_x^2 (yz)^2 + p_y p_z (xy)(xz).
}

Ersetzen wir hierin $y$ und $z$ durch $b$ und multipliciren mit $b_x^2$, so kommt:
\weq{III}{
2\,(ab)^4 a_x^2 b_x^2 = 2\,(rs)(rb)^2(sb)^2 r_x s_x b_x^2 + (bp)^2 b_x^4.
}

Der zweite Term rechts ist nichts anderes als $\frac{2}{5}(F,\Phi)^2$. Der Werth des ersten Termes ergiebt sich aus derselben Gleichung (II), wenn wir darin $y$ durch $r$, $z$ durch $s$ ersetzen und mit $(rs)\,r_x s_x$ multipliciren; man erhält alsdann:
\weq{1}{
2\,(rs)(ar)^2(as)^2 a_x^2 r_x s_x = p_x^2\cdot(rs)^3 r_x s_x + (pr)(ps)(rs)\,r_x^2 s_x^2.
}

Hierin ist der zweite Term rechts ein Glied der Ueberschiebung
\[
(f,p)^2 = (rs)(r_x^3 s_x^3, p_x^2)^3 = \frac{(rs)}{5}\left\{ (pr)^2 r_x s_x^3 + (ps)^2 s_x r_x^3 + 3(pr)(ps) r_x^2 s_x^2 \right\}.
\]

Ersetzt man in der Klammer rechts die Grösse $(pr)^2 s_x^2 + (ps)^2 r_x^2$ nach dem Productsatz durch $2(pr)(ps) r_x s_x + (rs)^2 p_x^2$, so kommt:
\weq{2}{
(f,p)^2 = (ps)(pr)(rs)\,r_x^2 s_x^2 + \frac{1}{5}(rs)^3\,r_x s_x\cdot p_x^2.
}

Führt man also in die Gleichung (1) den aus dieser Gleichung (2) sich ergebenden Werth von $(ps)(pr)(rs)\,s_x^2 r_x^2$ ein, so erhalten wir
\[
2\,(rs)(ar)^2(as)^2\,a_x^2 r_x s_x = \frac{4}{5}\,p_x^2\cdot(rs)^3\,r_x s_x + (f,p)^2,
\]
\Folio{298}oder, weil $p_x^2 = p = \frac{2}{5}(rs)^3 r_x s_x$,
\[
2\,(rs)(ar)^2(as)^2\,a_x^2 r_x s_x = 2p^2 + (f,p)^2 = \frac{8}{25}\,\Phi^2 + \frac{2}{5}(F,\Phi)^2.
\]

Durch Substitution dieses Werthes in (III) ergiebt sich endlich nach Division mit dem Factor 2:
\weq{IV}{
(F,F)^4 = \frac{4}{25}\,\Phi^2 + \frac{2}{5}(F,\Phi)^2,
}
und dies ist die gesuchte Fundamentalrelation zwischen den Coefficienten von $F$ und $\Phi$.

\Art{274}{274}{274. Als Beispiel die Functionaldeterminante sechsten Grades zweier biquadratischer Formen f und φ}Führen wir in dieselbe die Symbole $a$, $k$ und $p$ von $F$ resp. $(F,F)^4$ und $\frac{2}{5}\Phi$ ein, so nimmt sie die Gestalt an
\weq{3}{
k = p^2 + (ap)^2\,a_x^4.
}

Durch Vergleichung der Coefficienten von $x$ auf beiden Seiten dieser Identität erhält man fünf Gleichungen zur Berechnung der drei Grössen $p_0\,p_1\,p_2$. Doch lässt sich dieses System in einfacher Weise auf eine einzige Gleichung für die Discriminante $P=(pp_1)^2$ der quadratischen Form $p$ reduciren. Ich überschiebe diese Identität zunächst viermal über $f$, und erhalte, da $(k,f)^4=(ak)^4 a_x^2=l$,
\[
l = (f,p^2)^4 + (f,(f,p)^2)^4 = (ap)^2(ap_1)^2 a_x^2 + (ab)^4(bp)^2 a_x^2.
\]

Der Werth des ersten Termes rechts folgt aus der Fundamentalrelation (3), indem man sie zweimal über $p$ schiebt:
\[
(f,p^2)^4 = (k,p)^2 - \frac{2}{3}\,P\cdot p.
\]

Um das zweite Glied zu berechnen, bilde ich die Ueberschiebung
\[
\begin{aligned}
(k,p)^2 &= (ab)^4(a_x^2 b_x^2,\, p_x^2) = \frac{(ab)^4}{3}\left\{ (bp)^2 a_x^2 + 2(ap)(bp)\,a_x b_x \right\} \\
&= \frac{(ab)^4}{3}\left\{ (bp)^2 a_x^2 + (ap)^2 b_x^2 + (bp)^2 a_x^2 - (ab)^2 p \right\}.
\end{aligned}
\]
Hieraus folgt direct:
\[
(ab)^4(bp)^2 a_x^2 = (f,(f,p)^2)^4 = (k,p)^2 + \frac{A}{3}\,p.
\]
Demnach wird
\weq{V}{
l = 2(k,p)^2 + \frac{1}{3}\,p\,(A - 2P).
}

Bildet man nun die zweite Ueberschiebung dieser Relation über $p$, so findet man:
\weq{4}{
(lp)^2 = 2(k,p^2)^4 + \frac{P}{3}(A-2P).
}

Die Fundamentalrelation (3) liefert aber für $(k,p^2)^4$ unmittelbar durch viermalige Ueberschiebung über $k$:
\[
(k,p^2)^4 = B - (lp)^2.
\]

\Folio{299}Trägt man diesen Werth in die letzte Gleichung (4) ein, so kommt:
\weq{VI}{
3(lp)^2 = 2B + \frac{P}{3}(A-2P).
}

Gelingt es uns nun, die Ueberschiebung $(lp)^2$ noch auf eine zweite Art darzustellen, so erhalten wir in Verbindung mit Gleichung (VI) eine Relation für $P$.

\Art{275}{275}{275. Als Beispiel die Functionaldeterminante sechsten Grades zweier biquadratischer Formen f und φ}Nun erinnern wir uns aber daran, dass die zweimalige Ueberschiebung von $\Delta$ über $l$ dargestellt ist durch (vergl. Nr.~\XR{265}, \XR{2})
\[
(\Delta,l)^2 = n - \frac{B}{3}\,l,
\]
dass also rechts wiederum die Covariante $l$ auftritt.

Wenn wir daher die Relation (V) zweimal über $\Delta$ schieben, so erhalten wir eine neue Relation für $l$, nämlich:
\weq{5}{
n - \frac{1}{3}\,Bl = 2\big((k,p)^2,\Delta\big)^2 + \frac{1}{3}(\Delta,p)^2(A-2P).
}
Es ist aber:
\[
\big((k,p)^2,\Delta_x^4\big)^2 = (kp)^2(k\Delta)^2\Delta_x^2.
\]

Der Term rechts ist ein Glied der Ueberschiebung
\[
\big((k,\Delta)^2,p\big)^2 = \left(\frac{B}{6}\,k,\,p\right)^2.
\]
Denn man hat:
\[
\big((k,\Delta)^2,p\big)^2 = \frac{(k\Delta)^2}{6}\left\{ (kp)^2\Delta_x^2 + (\Delta p)^2 k_x^2 + 4(kp)(\Delta p)\,k_x\Delta_x \right\},
\]
oder, da die beiden ersten Glieder rechts die nämliche Covariante darstellen, wie man unmittelbar erkennt, wenn man $\Delta$ durch $(k_1 k_2)^2 k_{1x}^2 k_{2x}^2$ ersetzt, und da der dritte Term der Klammer nach dem Productsatz sich durch $2(\Delta p)^2 k_x^2 + 2(kp)^2\Delta_x^2 - 2(k\Delta)^2 p$ ersetzen lässt, so wird
\[
\big((k,\Delta)^2,p\big)^2 = \frac{(k\Delta)^2}{6}\left\{ 6(kp)^2\Delta_x^2 - 2(k\Delta)^2 p \right\},
\]
oder
\[
\frac{B}{6}(k,p)^2 = (k\Delta)^2(kp)^2\Delta_x^2 - \frac{1}{3}\,C\,p,
\]
und folglich
\[
2(kp)^2(k\Delta)^2\Delta_x^2 = \frac{1}{3}\,B(k,p)^2 + \frac{2}{3}\,Cp.
\]
Durch Substitution dieses Werthes in (5) erhält man:
\weq{6}{
n - \frac{1}{3}\,Bl = \frac{1}{3}\,B(k,p)^2 + \frac{1}{3}(\Delta,p)^2(A-2P) + \frac{2}{3}\,Cp.
}

Hierin ist $(k,p)^2$ wegen Gleichung (V) bekannt. $(\Delta,p)^2$ aber geht aus der nämlichen Relation (V) durch zweimalige Ueberschiebung über $k$ hervor; dies liefert nämlich:
\[
\FolioM{300}(k,l)^2 = m = 2\big(k,(k,p)^2\big)^2 + \frac{1}{3}(k,p)^2(A-2P),
\]
oder:
\[
m = 2(kk_1)^2(k_1p)^2 k_x^2 + \frac{1}{3}(k,p)^2(A-2P).
\]

Der erste Term rechts ist ein Glied der Ueberschiebung $(\Delta,p)^2$; denn man hat:
\[
\begin{aligned}
(\Delta,p)^2 &= (kk_1)^2(k_x^2 k_{1x}^2,\,p)^2 = \frac{(kk_1)^2}{3}\left\{ (k_1p)^2 k_x^2 + 2(kp)(k_1p)\,k_{1x} k_x \right\} \\
&= (kk_1)^2(k_1p)^2 k_x^2 - \frac{1}{3}\,Bp,
\end{aligned}
\]
oder:
\[
2(kk_1)^2(k_1p)^2 k_x^2 = 2(\Delta,p)^2 + \frac{2B}{3}\,p.
\]
Demnach wird:
\weq{7}{
m = 2(\Delta,p)^2 + \frac{2}{3}\,Bp + \frac{A-2P}{3}(k,p)^2.
}

Wir haben also, wenn wir der Einfachheit halber
\[
A - 2P = 6\varrho
\]
setzen, folgende drei Relationen:
\[
\begin{aligned}
\frac{l}{2} &= (k,p)^2 + p\cdot\varrho \quad\text{[vgl.\ (V)]} \\
\frac{m}{2} &= (k,p)^2\cdot\varrho + (\Delta,p)^2 + p\cdot\frac{B}{3} \quad\text{[vgl.\ (7)]} \\
\left(\frac{n}{2}-\frac{B}{6}l\right) &= (k,p)^2\cdot\frac{B}{6} + (\Delta,p)^2\cdot\varrho + p\cdot\frac{C}{3} \quad\text{[vgl.\ (6)].}
\end{aligned}
\]

\Art{276}{276}{276. Als Beispiel die Functionaldeterminante sechsten Grades zweier biquadratischer Formen f und φ}Multiplicirt man die erste Gleichung mit $\varrho^2-\frac{B}{6}$, die zweite mit $-\varrho$, die dritte mit $1$ und addirt, so kommt:
\[
\frac{l}{2}\left(\varrho^2-\frac{B}{6}\right) - \frac{m}{2}\,\varrho + \left(\frac{n}{2}-\frac{B}{6}l\right) = p\left\{ \varrho^3 - \frac{B}{6}\varrho - \frac{B}{3}\varrho + \frac{C}{3} \right\},
\]
oder:
\[
\left(\frac{\varrho^2}{2}-\frac{B}{4}\right) l - \frac{\varrho}{2}\,m + \frac{n}{2} = p\left\{ \varrho^3 - \frac{B}{2}\varrho + \frac{C}{3} \right\}.
\]

Ueberschiebt man endlich diese Relation zweimal über $l$ und ersetzt $A_{ll}$, $A_{ml}$, $A_{nl}$ durch ihre Werthe $2C+\frac{AB}{3}$, resp. $\frac{2}{3}(B^2+AC)$ und $D$, so kommt als zweite Relation für $(lp)^2$:
\[
\left(\frac{\varrho^2}{2}-\frac{B}{4}\right)\left(2C+\frac{AB}{3}\right) - \frac{\varrho}{3}(B^2+AC) + \frac{D}{2} = (lp)^2\left\{ \varrho^3 - \frac{B}{2}\varrho + \frac{C}{3} \right\}.
\]

Ersetzen wir hierin gemäss Gleichung (VI) $(lp)^2$ durch
\[
\frac{2}{3}\,B + \frac{P}{9}(A-2P) = -2\varrho^2 + \frac{A}{3}\varrho + \frac{2}{3}B,
\]
so kommt nach gehöriger Vereinfachung:
\[
\FolioM{301}2\varrho^5 - \frac{A}{3}\varrho^4 - \frac{5B}{3}\varrho^3 + \frac{AB+5C}{3}\varrho^2 - \frac{4AC}{9}\varrho - \left(\frac{AB^2}{12} + \frac{13}{18}BC - \frac{D}{2}\right) = 0.
\]

Die Discriminante $P$ der quadratischen Form $p$ ist also von einer Gleichung fünften Grades abhängig, deren Coefficienten die Invarianten der ersten Elementarcovariante sind. In ähnlicher Weise würde man finden, dass für zwei Formen dritten Grades $f$ und $\varphi$ die zweite Elementarcovariante, welche in diesem Falle bereits Invariante ist, durch eine quadratische Gleichung sich aus den Coefficienten der ersten Elementarcovariante berechnen lässt.

\Art{277}{277}{277. Schlussbemerkungen}\textit{Schlussbemerkungen.} Ich will die letzten Betrachtungen mit dem Hinweis auf deren Verallgemeinerung schliessen. Zunächst hatte \gesperrt{Brill} (Math. Annalen Bd. XX) die Bedeutung dieser ersten Elementarcombinante für alle übrigen Combinanten bemerkt, auch für den Fall, dass das zu Grunde gelegte simultane System aus mehr als zwei Formen $f, \varphi$ besteht. Unter anderm zeigte er, dass sie eine allgemeine Form ihres Grades ist und dass ihre Discriminante in zwei rationale Factoren zerfällt. \gesperrt{Stephanos}, der in den Comptes Rendus 1882 gleichzeitig auf diese Beziehungen aufmerksam machte, hat alsdann in seinen Abhandlungen: \glqq Mémoire sur les faisceaux de formes binaires ayant une même Jacobienne\grqq{} vom Jahre 1883, und \glqq Mémoire sur la Théorie des Formes binaires et sur l'élimination\grqq{} vom Jahre 1884 dieselben noch eingehender untersucht. Er sowohl als Franz Meyer (\Example{3}Apolarität und rationale Curven, Seite 391) zeigen, dass die in unserm speciellen Falle aufgestellte Endgleichung fünften Grades für die Coefficienten der zweiten Elementarcovariante im allgemeinen Falle, wenn $f$ und $\varphi$ vom $n^{\text{ten}}$ Grade sind, den Grad $N = \tfrac{(2(n-1))!}{(n-1)!\,n!}$ besitzt. Bezüglich weiterer interessanter Resultate müssen wir auf die citirten Quellen verweisen. Hier sei nur noch auf die Umkehrung der im Vorigen behandelten Aufgabe aufmerksam gemacht. Man kann sich nämlich fragen: welche Formen $f$ und $\varphi$ gehören zu einer gegebenen ersten Elementarcovariante $F$ von $f$ und $\varphi$? Für unser Beispiel lässt sich die Frage einfach beantworten. Es war $f = r_x^4$, $\varphi = s_x^4$, also:
\[
\psi = r_x^4 s_y^4 - s_x^4 r_y^4 = \mathrm{Const.}\, F_{y^3}(yx) + \mathrm{Const.}\, \Phi_y(yx).
\]

Da $F$ gegeben ist, $\Phi$ durch eine Gleichung fünften Grades aus $F$ sich berechnen lässt, $y$ aber willkürlich ist, so erkennt man, dass zu einer gegebenen Form $F$ stets fünf Schaaren oder lineare Systeme
\[
\Psi = \mu\, r_x^4 + \lambda\, s_x^4
\]
gehören. Einer solchen Schaar gehören insbesondere zwei specielle Formen an, für welche die Invariante $i = 0$ ist, also die beiden
\Folio{302}Tetraeder der Schaar, welche durch die aus $i = 0$ sich ergebende quadratische Gleichung für $\tfrac{\lambda}{\mu}$ bestimmt sind. In einer Mittheilung an die Société mathématique de France (1880) hat Stephanos gezeigt, dass, wenn $f$ und $\varphi$ Formen $n^{\text{ten}}$ Grades sind, die Zahl der linearen Systeme, welche zu einer gegebenen Functionaldeterminante zweier Formen $f$ und $\varphi$ gehören, gleich der oben angeführten Zahl $N = \tfrac{(2(n-1))!}{(n-1)!\,n!}$ ist.

\SecMark{Typische Darstellung der Form sechsten Grades}\GSec{29}{Typische Darstellung der Form sechsten Grades.}

\Art{278}{278}{278. Allgemeiner Fall}\textit{Allgemeiner Fall.} In den Systemen von Formen gerader Ordnung treten im allgemeinen Falle lineare Covarianten nicht auf. Dagegen besitzen dieselben im Allgemeinen, wenn $n > 4$, stets mindestens zwei quadratische Covarianten $\varphi$ und $\psi$, deren Resultante $R_{\varphi,\psi}$ nicht verschwindet. (Vergl. Clebsch, \glqq Binäre Formen\grqq, § 102, Seite 140.) Diese zwei quadratischen Formen können nun unter anderm als Grundlage für die typische Darstellung von Formen gerader Ordnung benutzt werden, wie Clebsch und Gordan, Annali di Mat., Ser. II., t. 1, gezeigt haben. Denn zwischen vier quadratischen Formen $a_x^2, l_x^2, m_x^2, n_x^2$ besteht stets die Relation (vergl. Nr.~\XR{135}, I, worin $y = a$ zu setzen ist)
\[
a_x^2 \cdot R_{lmn} = l(a\lambda)^2 + m(a\mu)^2 + n(a\nu)^2,
\]
wobei $\lambda, \mu, \nu$ die Functionaldeterminanten $(mn)\,m_xn_x$, respective $(nl)\,n_xl_x$, $(lm)\,l_xm_x$ repräsentiren. Und diese Relation findet hier dieselbe Verwendung, wie bei den Formen ungeraden Grades die Identität
\[
a_x(\alpha\beta) = \alpha_x(a\beta) - \beta_x(a\alpha).
\]

Wir erheben sie auf die $\tfrac{n}{2}^{\text{te}}$ Potenz und erhalten die Beziehung
\weq{I}{R_{lmn}^{\frac{n}{2}} \cdot f = \left\{ l(a\lambda)^2 + m(a\mu)^2 + n(a\nu)^2 \right\}^{\frac{n}{2}},}
aus welcher die typische Darstellung von $f$ unmittelbar hervorgeht. Es treten dabei allerdings an Stelle der zwei alten Variabeln $x_1x_2$ drei neue $l, m, n$ auf; doch sind diese nicht von einander unabhängig. Denn zwischen ihnen besteht die Relation [vergl. Nr.~\XR{134}, \XR{3}, $(\gamma)$]
\[
0 = \begin{vmatrix}
A_{ll}, & A_{lm}, & A_{ln}, & l \\
A_{lm}, & A_{mm}, & A_{mn}, & m \\
A_{ln}, & A_{nm}, & A_{nn}, & n \\
l, & m, & n, & 0
\end{vmatrix}
\]
und somit ist die typische Darstellung (I) von $f$ in der That eine binäre.

\NextFolio{303}\Art{279}{279}{279. Typische Darstellung im allgemeinen Falle}Was nun die Form $f = a_x^6$ betrifft, so könnten wir deren typische Darstellung unmittelbar auf Gleichung (I) basiren. Indessen bietet in diesem Falle die in Nr.~\XR{135}, (VII) gegebene Relation ein noch bequemeres Mittel, zum nämlichen Resultate zu gelangen, so lange die Invariante $R$ von $0$ verschieden ist.

Ersetzen wir in derselben nämlich $f, \varphi, \psi$ durch die drei quadratischen Formen $l, m, n$ des Systemes von $f = a_x^6$, so geht dieselbe über in:
\[
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & l_x^2 & l_y^2 \\
A_{lm} & A_{mm} & A_{mn} & m_x^2 & m_y^2 \\
A_{ln} & A_{mn} & A_{nn} & n_x^2 & n_y^2 \\
l_x^2 & m_x^2 & n_x^2 & 0 & (xy)^2 \\
l_y^2 & m_y^2 & n_y^2 & (xy)^2 & 0
\end{vmatrix} = 0.
\]

Entwickeln wir diese Determinante mit Hilfe des Additionstheorems für Determinanten (vergl. Bd. I Nr.~35 u. 36) nach Potenzen von $(xy)$, so erhalten wir:
\[
0 = -2R^2\cdot(yx)^4 - 2
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & l_x^2 \\
A_{lm} & A_{mm} & A_{mn} & m_x^2 \\
A_{ln} & A_{mn} & A_{nn} & n_x^2 \\
l_y^2 & m_y^2 & n_y^2 & 0
\end{vmatrix}(yx)^2 +
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & l_x^2 & l_y^2 \\
A_{lm} & A_{mm} & A_{mn} & m_x^2 & n_y^2 \\
A_{ln} & A_{mn} & A_{nm} & n_x^2 & n_y^2 \\
l_x^2 & m_x^2 & n_x^2 & 0 & 0 \\
l_y^2 & m_y^2 & n_y^2 & 0 & 0
\end{vmatrix}.
\]

Hierin besitzt der Coefficient von $2(yx)^2$ gemäss der Relation (VI) Nr.~\XR{135} den Werth $-2R^2(yx)^2$, wie sich aus derselben wiederum nach dem Additionsgesetze für Determinanten ergiebt. Demnach geht die letzte Gleichung, wenn wir überdies $y$ durch $a$ ersetzen und mit $a_x^2$ multipliciren, über in:
\[
-2R^2\cdot f = a_x^2
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & l & (al)^2 \\
A_{lm} & A_{mm} & A_{mn} & m & (am)^2 \\
A_{ln} & A_{mn} & A_{nn} & n & (an)^2 \\
l & m & n & 0 & 0 \\
(al)^2 & (am)^2 & (an)^2 & 0 & 0
\end{vmatrix}.
\]

\Art{280}{280}{280. Typische Darstellung im allgemeinen Falle}Entwickelt man diese Determinante nach den Minoren der letzten zwei Zeilen und Colonnen (vergl. insbesondere Bd. I Seite 72, Beispiel 2), so erhält man:
\weq{I}{\begin{aligned}
-2R^2\cdot f ={}& \sum A_{nn}\left\{ l^2(f,m^2)^4 - 2lm(f,ml)^4 + m^2(f,l^2)^4 \right\} \\
&{}- 2\sum A_{mn}\left\{ l^2(f,mn)^4 - lm(f,ln)^4 + mn(f,l^2)^4 - nl(f,ml)^4 \right\},
\end{aligned}}
\Folio{304}wobei jede Summe sich über drei Glieder erstreckt, deren zweites und drittes aus den angeschriebenen durch cyclische Vertauschung von $l\, m\, n$ hervorgehen.

Die in der Entwicklung rechts auftretenden quadratischen Formen
\[
(f, l^2)^4,\quad (f, m^2)^4,\quad (f, n^2)^4,\quad (f, lm)^4,\quad (f, ln)^4,\quad (f, mn)^4
\]
sind aber, wie wir bereits gezeigt haben, \gesperrt{lineare} Functionen der Covarianten $l, m, n$. Diese Entwicklung rechts ist also eine Function dritten Grades in den Variabeln $l, m, n$, und die darin auftretenden Coefficienten sind Invarianten. Die typische Darstellung von $f$ ist also in der That durch die Gleichung (I) geleistet. Betrachtet man in ihr die Covarianten $l, m, n$ als drei Coordinaten $x_1, x_2, x_3$, so stellt die rechte Seite dieser Gleichung eine Curve dritter Ordnung dar. Da aber nach der Schlussbemerkung in Nr.~\XR{278} dieselben drei Coordinaten den Kegelschnitt
\weq{II}{
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & x_1 \\
A_{lm} & A_{mm} & A_{mn} & x_2 \\
l_{ln} & l_{mn} & A_{nn} & x_3 \\
x_1 & x_2 & x_3 & 0
\end{vmatrix} = 0
}
befriedigen, so erkennt man: Die Wurzeln der Gleichung sechsten Grades $f = 0$ werden durch die typische Darstellung von $f$ als Schnittpunkte einer Curve dritter Ordnung und eines Kegelschnittes erhalten.

\Art{281}{281}{281. Der specielle Fall R = 0}\textit{Der specielle Fall $R = 0$.} Wir hatten bisher vorausgesetzt, dass $R$ von null verschieden sei. Nehmen wir nun an, dass $R$ identisch verschwinde, so dürfen, wenn die typische Darstellung gleichwohl möglich sein soll, die Covarianten $l, m, n$ keinen gemeinsamen Factor haben. Zu dem Zwecke genügt es, dass $A_{ll}A_{mm} - A_{ml}^2$ von null verschieden sei.

Wir benutzen alsdann behufs typischer Darstellung die in der Theorie der quadratischen Formen gegebene Identität [vgl. Nr.~\XR{135}, (V)]
\[
2\nu_x^2 \cdot \nu_y^2 =
\begin{vmatrix}
A_{ll} & A_{lm} & l \\
A_{lm} & A_{mm} & m \\
l_y^2 & m_y^2 & (xy)^2
\end{vmatrix},
\]
welche, nach $(xy)^2$ entwickelt, die Form annimmt:
\[
(xy)^2 A_{\nu\nu} = 2\nu_x^2\nu_y^2 -
\begin{vmatrix}
A_{ll} & l_{lm} & l \\
A_{lm} & A_{mm} & m \\
l_y^2 & m_y^2 & 0
\end{vmatrix}.
\]

Erheben wir dieselbe auf die dritte Potenz und ersetzen alsdann $y$ durch $a$, so kommt:
\[
\FolioM{305}\begin{aligned}
A_{\nu\nu}^3\cdot f&=\prod_{i=1}^{i=3}\left\{2\,\nu\,(\nu_ia)^2-\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_ia)^2 & (m_ia)^2 & 0\end{vmatrix}\right\}\\
&=8\,\nu^3\cdot(f,\,\nu^3)^6-4\,\nu^2\sum(\nu_1a)^2(\nu_2a)^2\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_3a)^2 & (m_3a)^2 & 0\end{vmatrix}\\
&\quad+2\,\nu\sum(\nu_1a)^2\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_2a)^2 & (m_2a)^2 & 0\end{vmatrix}\cdot\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_3a)^2 & (m_3a)^2 & 0\end{vmatrix}\\
&\quad-\prod_{i=1}^{i=3}\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_ia)^2 & (l_ia)^2 & 0\end{vmatrix},
\end{aligned}
\]
wobei sich die beiden Summen $\sum$ über je drei Glieder erstrecken.

In der Entwicklung rechts verschwindet das erste und dritte Glied. Denn die Invarianten
\[
(f,\,\nu^3)^6,\quad (f,\,\nu l^2)^6,\quad (f,\,\nu m^2)^6,\quad (f,\,\nu lm)^6,
\]
welche in diesen zwei Gliedern als Coefficienten auftreten, sind schiefe Invarianten von den Graden 25, bezw. 15, 19, 17 in den Coefficienten von $f$, sie müssen daher, da nur die einzige schiefe Fundamentalinvariante $R$ im Systeme existirt, diese zum Factor haben, und sonach gleichzeitig mit $R$ verschwinden.

Es reducirt sich also die typische Darstellung auf:
\weq{III}{\begin{aligned}
A_{\nu\nu}^3 f&\equiv -\prod\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_ia)^2 & (m_ia)^2 & 0\end{vmatrix}\\
&\quad-4\,\nu^2\sum(\nu_1a)^2(\nu_2a)^2\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_3a)^2 & (m_3a)^2 & 0\end{vmatrix}.
\end{aligned}}

Da $\nu$ als Functionaldeterminante von $l$ und $m$ der Relation genügt
\weq{IV}{-2\,\nu^2=\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ l & m & 0\end{vmatrix},}
so erhält man nach Substitution dieses Werthes von $\nu^2$ in die drei letzten Glieder der Gleichung (III) auf der rechten Seite einen in den Formen $l$ und $m$ homogenen cubischen Ausdruck von der Gestalt:
\[
A_{\nu\nu}^3 f=C_1l^3+C_2l^2m+C_3lm^2+C_4m^3.
\]

\Folio{306}Die Coefficienten $C_i$ dieser Darstellung sind Functionen der Invarianten $A_{ll}$, $A_{lm}$, $A_{mm}$ und ausserdem der Invarianten
\[
(f,\,l^3)^6,\quad (f,\,m^3)^6,\quad (f,\,l^2m)^6,\quad (f,\,lm^2)^6;
\]
denn die zwei Invarianten $(f,\,\nu^2l)^6$, $(f,\,\nu^2m)^6$ lassen sich sofort wegen (IV) auf dieselben reduciren.

Von diesen wurde die erste bereits früher berechnet (Nr.~\XR{264}):
\[
(f,\,l^3)^6=2A_{ln}-\frac{2}{3}BA_{ll}+\frac{1}{3}A_{lm}.
\]

Die drei andern ergeben sich direct aus den beiden ersten Relationen in (3) Nr.~\XR{266}, indem man dieselben zweimal über $m$, resp. $l$ schiebt. Die Coefficienten der typischen Darstellung
\weq{V}{A_{\nu\nu}^3\cdot f=C_1l^3+C_2l^2m+C_3lm^2+C_4m^3}
sind somit vollständig bekannte Grössen.

Weitere specielle Fälle sind in Bezug auf typische Darstellung noch wenig untersucht worden. In den \glqq Binären Formen\grqq{} Clebsch's findet sich noch neben dem eben besprochenen Fall die typische Darstellung von $f$, wenn $A=0$, $B=0$, $C=0$, $D$ und $R$ von Null verschieden. Es ergiebt sich das Resultat:
\[
D^2f=2n^3+\frac{3D}{2}l^2m,
\]
wobei $n$ und $l$ reine Quadrate sind. (Vergl. a. a. O. Seite 467.)

\SecMark{Auflösung specieller Gleichungen sechsten Grades}\GSec{30}{Auflösung specieller Gleichungen sechsten Grades.}

\Art{282}{282}{282. Ueberblick}\textit{Ueberblick.} Von den Gleichungen sechsten Grades, welche vermöge gewisser Invarianten- oder Covariantenbedingungen den Charakter von speciellen Gleichungen tragen, sind einmal jene hervorzuheben, deren Invariantenrelationen ihre Reduction auf Gleichungen niedrigerern Grades involviren, dann aber auch jene, durch deren Invariantenbeziehungen zwar nicht ihr Grad reducirt wird, welche aber durch andere bemerkenswerthe Eigenschaften unser Interesse erregen, insofern sie mit Modulargleichungen oder Multiplicatorgleichungen identificirt werden können. Wir wollen einige wichtige Fälle dieser speciellen Gleichungen sechsten Grades im Folgenden eingehender untersuchen, insbesondere um auf die Art und Weise hinzudeuten, wie die hier einschlägigen Fragen mit unsern Mitteln behandelt werden können. Der uns zunächst interessirende Fall ist der Fall, in welchem $R=0$, und die Resultante $R_{lm}=-2A_{\nu\nu}$ von $l$ und $m$ von Null verschieden ist. Hieran schliessen sich die Untersuchungen über den Fall $R=0$, $A_{\nu\nu}=0$, die zu drei Unterabtheilungen von Bedingungen Veranlassung geben, jenachdem das Verschwinden von $A_{\nu\nu}$ eine Folge davon, dass $l$ und
\Folio{307}$m$ einen linearen Factor gemeinschaftlich besitzen, oder dass $l$ proportional $m$ ist, oder endlich, dass $l$ oder $m$ selbst identisch null wird. Im letzten Falle wird sich zeigen, dass, wenn eine der drei quadratischen Formen verschwindet, nothwendig auch die zwei andern null werden, und die Form $(f,f)^4$ entweder das Quadrat oder die vierte Potenz einer Form zweiten resp. ersten Grades ist, so dass also nur noch diese beiden Möglichkeiten zu besprechen sind, um den Fall $R=0$, $A_{\nu\nu}=0$ völlig zu erschöpfen.

Zum Schlusse weisen wir noch auf die beiden Fälle: $A=0$, $C=0$ und $B=\text{Const.}\times A^2$, $C=\text{Const.}\times A^3$ hin, unter welchen Bedingungen sich die allgemeine Gleichung sechsten Grades durch lineare Transformation auf Gleichungen mit einem einzigen Parameter reduciren lässt.

\Art{283}{283}{283. Erster Fall: R=0, Aνν≷ 0}\textit{Erster Fall: $R=0$, $A_{\nu\nu}\gtrless 0$.} Die typische Darstellung der Form $f=a_x^6$ für $R=0$ am Schlusse des letzten Paragraphen lehrt:
\begin{quote}
\glqq Verschwindet die Invariante $R$, so ist die Gleichung sechsten Grades $f=0$ algebraisch lösbar, und ihre Wurzeln sind drei Elementenpaare einer \Example{45}Involution, deren Doppelpunkte durch die linearen Factoren von $\nu=0$ bestimmt sind.\grqq{}
\end{quote}

Denn durch die Substitution
\[
y=\frac{l}{m}
\]
geht die unter Nr.~\XR{281} gegebene Gleichung (V) über in
\[
C_1y^3+C_2y^2+C_3y+C_4=0.
\]

Die Wurzeln dieser Gleichung seien $y_1$, $y_2$, $y_3$; die Wurzeln von $f=0$ werden alsdann durch die drei quadratischen Gleichungen:
\weq{1}{l-y_1m=0,\quad l-y_2m=0,\quad l-y_3m=0}
geliefert. Da nach Voraussetzung $A_{\nu\nu}\gtrless 0$, also $l$ und $m$ keinen gemeinschaftlichen Factor haben, so kann man diese beiden quadratischen Covarianten auf die \Example{48}canonische Form:
\[
\begin{aligned}
l&=\alpha_1\xi^2+\beta_1\eta^2\\
m&=\alpha_2\xi^2+\beta_2\eta^2
\end{aligned}
\]
durch eine gemeinschaftliche lineare Transformation bringen (vergl. Nr.~\XR{130}), wobei $\xi$ und $\eta$ die linearen Factoren von $\nu=0$ sind. Alsdann gehen die drei quadratischen Formen (1) über in:
\[
c_1\xi^2-c_2\eta^2=0,\quad c_1'\xi^2-c_2'\eta^2=0,\quad c_1''\xi^2-c_2''\eta^2=0
\]
und diese drei Gleichungen repräsentiren drei Punktepaare, welche zu den Punkten $\xi=0$, $\eta=0$ \Example{38}harmonisch liegen, was zu beweisen war.

\NextFolio{308}\Art{284}{284}{284. Zweiter Fall; erste Unterabtheilung: R=0, Aνν=0}\textit{Zweiter Fall; erste Unterabtheilung: $R=0$, $A_{\nu\nu}=0$.} Wir nehmen an, das Verschwinden von $A_{\nu\nu}=A_{ll}A_{mm}-A_{lm}^2$ sei dadurch bedingt, dass $l$ und $m$ einen gemeinschaftlichen linearen Factor $\alpha$ haben. Da aber die Bedingung $R=0$ eine lineare Relation:
\[
2\,\nu\cdot R=\begin{vmatrix}A_{ll} & A_{lm} & A_{ln}\\ A_{ml} & A_{mm} & A_{mn}\\ l & m & n\end{vmatrix}=c_1l+c_2m+c_2n=0
\quad\text{(vgl. Nr.~\XR{135}, IV$_{\text{b}}$)}
\]
zwischen den drei Covarianten $l$, $m$, $n$ involvirt, so muss auch $n$ mit $l$ und $m$ denselben linearen Factor $\alpha$ gemeinschaftlich haben.

Die Bedingungen für unsern Fall lassen sich demnach auch in der Form schreiben
\weq{1}{l=\alpha\cdot r,\quad m=\alpha\cdot s,\quad n=\alpha\cdot t,}
wobei die linearen Factoren $r$, $s$, $t$ von einander verschieden sein sollen. Aus diesen drei Bedingungen (1) gehen direct die Relationen
\weq{2}{(l\alpha)^2=0,\quad (m\alpha)^2=0,\quad (n\alpha)^2=0}
hervor, während nach der Theorie der quadratischen Formen
\[
\alpha^2=(l,\,m)=\nu\quad\text{ist.}
\]

Nun ist aber die Covariante $l$ nichts anderes als $(f,k)^4$ und es liegt die Frage nahe, ob eine dieser beiden Formen $f$ und $k$ den \gesperrt{rationalen} linearen Factor $\alpha_x$ besitzt. Um dies zu untersuchen, hat man nur die Ueberschiebungen von $k$, resp. $f$ über $\alpha$ zu bilden und nachzusehen, welche derselben identisch verschwindet. Man findet alsdann:
\weq{3}{(k\alpha)^3k_x=0}
und
\weq{4}{(f\alpha)^4f_x^2=0.}

Die erste Gleichung lehrt: $k$ besitzt den Factor $\alpha_x$ quadratisch, die zweite: $f$ enthält ihn cubisch\GNote{Dass die Deutung dieser beiden Gleichungen richtig ist, kann man sofort erkennen, wenn man eine Form $f=a_x^n$ mit Hilfe zweier linearer Formen $\alpha_x$ und $\beta_x$ vermöge der Identität
\[
\alpha_x(\alpha\beta)=(\alpha\beta)\alpha_x-(a\alpha)\beta_x
\]
darzustellen versucht. Erhebt man dieselbe auf die $n^{\text{te}}$ Potenz und entwickelt rechts nach dem binomischen Lehrsatz, so ergiebt sich unmittelbar unter der Voraussetzung $(f,\alpha)^{n-k}=0$, dass $f$ den Factor $\alpha^{k+1}$ besitzt.}.

Denn multipliciren wir, um die Bedingungen (2) zum Beweise einführen zu können, $(k\alpha)^3k_x$ mit $(rs)\gtrless 0$, so erhalten wir unter Anwendung des Identitätssatzes:
\[
\FolioM{309}\begin{aligned}
(k\alpha)^3k_x(rs) &= (k\alpha)^3\{(ks)r_x-(kr)s_x\} = (k,\alpha^3s)^4-(k,\alpha^3r)^4\\
&= ((k,\alpha s)^2,\alpha^2)^2-((k,\alpha r)^2,\alpha^2)^2=((k,m)^2,\alpha^2)^2-((k,l)^2,\alpha^2)^2\\
&= (n\alpha)^2-(m\alpha)^2=0.
\end{aligned}
\]

Da aber $(rs)\gtrless 0$ ist, so muss $(k\alpha)^3k_x=0$ sein. Es enthält demnach in der That $k$ den Factor $\alpha_x$ zweifach, und folglich nach der Theorie der biquadratischen Formen auch die Hesse'sche Form $\Delta$ von $k$. Weil sich nun aber alle zweiten Ueberschiebungen von $f$ über $l$, $m$, $n$ als lineare Functionen von $k$, $\Delta$, $l^2$, $lm$ darstellen lassen, so muss auch jede dieser Formen $(f,l)^2$, $(f,m)^2$, $(f,n)^2$ den linearen Factor $\alpha$ quadratisch enthalten, d.\,h. es muss sein:
\begin{gather*}
(f,l)^2=a_x^4(a\alpha)(ar)=\alpha_x^2\cdot\varphi \tag{5}\\
(f,m)^2=a_x^4(a\alpha)(as)=\alpha_x^2\cdot\psi, \tag{6}
\end{gather*}
wo $\varphi$ und $\psi$ quadratische Formen sind, die für $x=\alpha$ nicht verschwinden. Ueberschiebt man diese beiden Formen dreimal über $\alpha^3$, so müssen diese Ueberschiebungen wegen $(\alpha,\alpha)=0$ verschwinden, d.\,h. man hat:
\[
\begin{aligned}
(\alpha_x^2\cdot\varphi,\alpha_x^3)^3&=a_x(a\alpha)^4(ar)=0\\
(\alpha_x^2\cdot\psi,\alpha_x^3)^3&=a_x(a\alpha)^4(as)=0.
\end{aligned}
\]

Multiplicirt man die erste dieser Gleichungen mit $-s_x$, die zweite mit $r_x$ und addirt, so kommt
\[
a_x(a\alpha)^4\big((as)r_x-(ar)s_x\big)=a_x^2(a\alpha)^4(rs)=0,
\]
oder:
\[
a_x^2(a\alpha)^4=0,
\]
d.\,h. $f$ besitzt den Factor $\alpha_x$ cubisch. Man hat also den Satz:
\begin{quote}
\glqq Haben die drei quadratischen Formen $l$, $m$, $n$ einen gemeinsamen Factor $\alpha_x$, so besitzt $f$ denselben dreifach.\grqq{}
\end{quote}

\Art{285}{285}{285. Umkehrung}\textit{Umkehrung.} Diese Bedingungen sind nöthig und hinreichend.
Denn besitzt $f$ den Factor $\alpha_x$ dreifach, so ist zunächst
\[
a_x^2(a\alpha)^4=0.
\]

Multipliciren wir anderntheils $(k\alpha)^3k_x$ mit $\alpha_x^4$, so erhalten wir:
\[
(k\alpha)^3k_x\cdot\alpha_x^4=\frac{(ab)^4}{2}\{(a\alpha)^2(b\alpha)b_x+(b\alpha)^2(a\alpha)a_x\}\cdot\alpha_x^4,
\]
oder, weil beide Terme rechts gleich sind:
\[
\begin{aligned}
(k\alpha)^3k_x\cdot\alpha_x^4&=(ab)^4(a\alpha)^2(b\alpha)b_x\cdot\alpha_x^4\\
&=(a\alpha)^2(b\alpha)b_x\cdot\{b_x(a\alpha)-a_x(b\alpha)\}^4.
\end{aligned}
\]

Entwickelt man rechts nach dem binomischen Lehrsatz und führt die Multiplication aus, so besitzt jedes Glied den Factor
\[
(a\alpha)^4a_x^2=(b\alpha)^4b_x^2=0.
\]
\Folio{310}Es verschwindet demnach auch die linke Seite; folglich besitzt $k$ und mit ihm $\Delta$ den Factor $\alpha_x$ quadratisch. Daraus ergiebt sich endlich unmittelbar, dass
\[
(l\alpha)^2=(m\alpha)^2=(n\alpha)^2=0.
\]
Denn es ist:
\[
(l,\alpha^2)^2=(ak)^4(a\alpha)^2,
\]
also
\[
\alpha^4(l\alpha)^2=(a\alpha)^2\{k_x(a\alpha)-a_x(k\alpha)\}^4=0,
\]
weil
\[
(k\alpha)^3k_x=0,\quad (a\alpha)^4a_x^2=0.
\]
Ferner ist:
\[
(m,\alpha^2)^2=(kl)^2(k\alpha)^2,
\]
also
\[
\alpha^2(m\alpha)^2=(k\alpha)^2\{k_x(l\alpha)-l_x(k\alpha)\}^2=0,
\]
weil
\[
(k\alpha)^3k_x=0,\quad (l\alpha)^2=0.
\]
Endlich ist:
\[
(n\alpha)^2=(km)^2(k\alpha)^2,
\]
also
\[
\alpha^2(n\alpha)^2=(k\alpha)^2\{k_x(m\alpha)-m_x(k\alpha)\}^2=0,
\]
weil
\[
(k\alpha)^3k_x=0,\quad (m\alpha)^2=0.
\]

Die drei quadratischen Formen $l$, $m$, $n$ besitzen also in der That einen gemeinsamen Factor $\alpha$ und es ist demnach $R=0$, $A_{\nu\nu}=0$.

\Art{286}{286}{286. Zweiter Fall; zweite Unterabtheilung}\textit{Zweiter Fall; zweite Unterabtheilung.} Die Resultante von $l$ und $m$ verschwindet aber auch, wenn $l$ und $m$ \gesperrt{zwei} lineare Factoren gemeinschaftlich haben, d.\,h. wenn
\weq{1}{m=\varrho\cdot l,}
wo $\varrho$ eine Proportionalitätsconstante. In diesem Falle ist aber auch $n$ nur bis auf eine Constante von $l$ und $m$ verschieden. Denn
\[
n=(k,m)^2=\varrho(k,l)^2,
\]
und da $(k,l)^2=m$, so hat man:
\[
n=\varrho\cdot m=\varrho^2\cdot l.
\]

Unter diesen Voraussetzungen aber gilt zunächst der Satz:
\begin{quote}
\glqq Sind die drei quadratischen Covarianten $l$, $m$, $n$ einander proportional und von null verschieden, so kann $A_{ll}$ nicht verschwinden.\grqq{}
\end{quote}

Wir beweisen diesen Satz indirect. Wäre nämlich $A_{ll}=0$, also $l$ und damit auch $n$ und $m$ ein volles Quadrat, so hätte man zunächst
\weq{2}{A_{ll}=2C+\frac{AB}{3}=0\ (\text{vgl.\ Nr.~\XR{267}}).}
\Folio{311}Anderntheils war (vgl.\ Nr.~\XR{266}):
\weq{3}{
\left.\begin{aligned}
(f,n)^2&=-\frac{C}{3}k+\frac{B}{3}\Delta+lm\\
(f,l)^2&=\phantom{-}\frac{A}{3}k+2\Delta
\end{aligned}\right\}.
}
Demnach ist
\[
\begin{aligned}
\Big(f,n-\frac{B}{6}l\Big)^2&=-\frac{C}{3}k+\frac{B}{3}\Delta+lm-\frac{B}{6}\Big(\frac{A}{3}k+2\Delta\Big)\\
&=lm-\frac{1}{6}\Big(2C+\frac{AB}{3}\Big)k,
\end{aligned}
\]
oder wegen (2)
\weq{4}{\Big(f,n-\frac{B}{6}l\Big)^2=lm=\varrho l^2.}

Weil aber $n=\varrho^2l$, so ist auch
\weq{5}{\Big(f,n-\frac{B}{6}l\Big)^2=\Big(\varrho^2-\frac{B}{6}\Big)(f,l)^2}
und also durch Comparation
\[
(f,l)^2=\frac{6\varrho}{6\varrho^2-B}l^2.
\]

Nun soll aber $l$ das Quadrat einer linearen Form $\alpha_x$ sein; demnach können wir die letzte Gleichung auch schreiben:
\[
(f,\alpha^2)^2=(a\alpha)^2a_x^4=\frac{6\varrho}{6\varrho^2-B}\alpha_x^4=\text{Const.}\times\alpha_x^4.
\]

Durch einmalige Ueberschiebung dieser Gleichung über $\alpha_x$ folgt:
\[
(a\alpha)^3a_x^3=0,
\]
d.\,h. $f$ besitzt den Factor $\alpha_x$ vierfach.

Dann ist aber auch $k$ das Biquadrat von $\alpha$. Denn in der Gleichung
\[
\alpha^4(k,\alpha)=(ab)^4\alpha^4\cdot a_xb_x^2(a\alpha)=(a\alpha)a_xb_x^2\{(a\alpha)b_x-(b\alpha)a_x\}^4
\]
verschwindet wegen $(a\alpha)^3a_x^3=(b\alpha)^3b_x^3=0$ die ganze rechte Seite und es ist sonach
\[
(k,\alpha)=0,\quad\text{also}\quad k=\text{Const.}\times\alpha^4.
\]

Bilden wir daher die Covariante $l$, also die vierte Ueberschiebung von $f$ über $k$, so ist diese vierte Ueberschiebung null, weil sowohl $f$ als $k$ den linearen Factor $\alpha_x$ vierfach besitzen. Es wäre demnach unter der Annahme $A_{ll}=0$
\[
(f,k)^4=l=0,
\]
das ist aber gegen die Voraussetzung, und sonach muss $A_{ll}\gtrless 0$ sein.

\Art{287}{287}{287. Schärfere Formulirung unserer Voraussetzungen}\textit{Schärfere Formulirung unserer Voraussetzungen.} Wir können nun unsere Bedingungen schärfer abgrenzen. Sind die drei quadratischen Formen einander proportional, so muss $l$, wegen $A_{ll}\gtrless 0$, zwei von einander verschiedene lineare Factoren besitzen, d.\,h. es muss sein:
\[
\FolioM{312}m=\varrho\cdot l=\varrho\cdot\alpha\cdot\beta\quad\text{und}\quad n=\varrho^2\cdot\alpha\cdot\beta,
\]
wo $\alpha$ und $\beta$ die beiden linearen Factoren sind. Es ist demnach
\weq{1}{
\begin{aligned}
(l\alpha)^2&=0,\quad (m\alpha)^2=0,\quad (n\alpha)^2=0\\
(l\beta)^2&=0,\quad (m\beta)^2=0,\quad (n\beta)^2=0.
\end{aligned}
}
Da aber:
\[
m=\varrho\cdot\alpha\cdot\beta=(k,l)^2=\varrho(k,\alpha\beta)^2
\]
ist, so erhalten wir hieraus:
\weq{$2_{\mathrm{a}}$}{
\left.\begin{aligned}
((k,\alpha\beta)^2,\alpha^2)^2&=(k,\alpha^3\beta)^4=0\\
\text{und ebenso:}\qquad (k,\alpha\beta^3)^4&=0
\end{aligned}\right\}.
}

Ebenso folgen aus diesen Gleichungen (1) für die Form $\Delta$ die beiden Relationen:
\weq{$2_{\mathrm{b}}$}{
\left.\begin{aligned}
(\Delta,\alpha^3\beta)&=0\\
(\Delta,\alpha\beta^3)&=0
\end{aligned}\right\},
}
wie man erkennt, wenn man diese Ueberschiebungen mit $(\alpha\beta)^2$ multiplicirt, und alsdann $(\alpha\beta)^2(kk_1)^2$ nach dem Identitätssatze entwickelt.
Nun sind die zweiten Ueberschiebungen von $f$ über $l$ und $m$ lineare Functionen von $k$, $\Delta$ und $l^2$. Wenn wir daher $(f,l)^2$ und $(f,m)^2$ noch viermal über $\alpha^3\cdot\beta$ schieben, so verschwinden die so entstehenden Invarianten, d.\,h. es ist:
\weq{3}{
\left.\begin{aligned}
(f,\alpha^4\beta^2)^6&=0\\
(f,\alpha^2\beta^4)^6&=0
\end{aligned}\right\}.
}

In die Relationen $(2_{\mathrm{a}})$ können wir noch die Symbole von $f$ einführen. Es ist:
\[
(k,\alpha^3\beta)^4=(ab)^4(a_x^2b_x^2,\alpha_x^3\beta_x)^4=(ab)^4(a\alpha)^2(b\alpha)(b\beta)=0.
\]

Multipliciren wir diesen Ausdruck mit $(\alpha\beta)^4$, und wenden auf $(ab)^4(\alpha\beta)^4$ den Identitätssatz an, so kommt:
\[
0=(ab)^4(\alpha\beta)^4(a\alpha)^2(b\alpha)(b\beta)=(a\alpha)^2(b\alpha)(b\beta)\{(a\alpha)(b\beta)-(b\alpha)(b\beta)\}^4.
\]

Entwickelt man die rechte Seite nach dem binomischen Lehrsatz, so findet man, dass alle Glieder bis auf das erste wegen der Relationen (3) für sich allein verschwinden. Es muss sonach das erste Glied selbst null sein, d.\,h. wir haben statt der Relationen (1) die beiden folgenden:
\weq{4}{
\left.\begin{aligned}
(a\alpha)^6\cdot(a\alpha)(a\beta)^5&=0\\
(a\beta)^6\cdot(a\beta)(a\alpha)^5&=0
\end{aligned}\right\},
}
wobei die zweite aus der ersten durch Vertauschung von $\alpha$ mit $\beta$ gewonnen wurde. Hiezu treten die beiden Relationen (3), welche wir schreiben können:
\weq{5}{
\left.\begin{aligned}
(a\alpha)^4(a\beta)^2&=0\\
(a\beta)^4(a\alpha)^2&=0
\end{aligned}\right\}.
}
\Folio{313}Die vier Gleichungen (4) und (5) müssen also zusammen bestehen, wenn $m = \varrho \cdot l = \varrho \cdot \alpha \cdot \beta$ und $n = \varrho^2 \cdot \alpha \cdot \beta$ ist.

Nun kann das erste Gleichungspaar (4) aus drei verschiedenen Ursachen verschwinden. Es kann sein\GNoteText{Der Fall $(a\beta)^6=0,\ (a\alpha)(a\beta)^5=0$ ist nicht verschieden von (1); denn er entsteht durch Vertauschung von $\alpha$ mit $\beta$.}
\begin{gather*}
(a\alpha)^6=0,\quad (a\beta)(a\alpha)^5=0\GMark \tag{1}\\
(a\alpha)^6=0,\quad (a\beta)^6=0 \tag{2}\\
(a\alpha)(a\beta)^5=0,\quad (a\beta)(a\alpha)^5=0. \tag{3}
\end{gather*}
Demnach spaltet sich der Fall
\[ n = \varrho\, m = \varrho^2\, l \]
in drei Gruppen, deren jede wir nun einzeln untersuchen wollen.

\Art{288}{288}{288. Erste Gruppe von Bedingungen}\textit{Erste Gruppe von Bedingungen.} Es sei:
\begin{gather*}
(a\alpha)^6=0, \tag{1}\\
(a\alpha)^5(a\beta)=0, \tag{2}
\end{gather*}
und hiezu
\begin{gather*}
(a\alpha)^4(a\beta)^2=0, \tag{3}\\
(a\beta)^4(a\alpha)^2=0. \tag{4}
\end{gather*}

Sondert man von den ersten drei Bedingungen einen Moment den Factor $(a\alpha)^4$, ab, so sind die übrigbleibenden Factoren
\[ (a\alpha)^2,\quad (a\alpha)(a\beta),\quad (a\beta)^2 \]
die Coefficienten von $\alpha_x$ und $\beta_x$ in der Entwicklung
\[ (\alpha\beta)^2 a_x^2 = \{(a\beta)\alpha_x - (a\alpha)\beta_x\}^2. \]

Multiplicirt man demnach diese Relation wieder mit $(a\alpha)^4$, so kommt:
\[ (a\alpha)^4 a_x^2 (\alpha\beta)^2 = (a\alpha)^4(a\beta)^2\alpha_x^2 - 2(a\alpha)^5(a\alpha) a_x\beta_x + (a\alpha)^6\beta_x^2 = 0. \]
Es ist daher:
\[ (a\alpha)^4 a_x^2 = 0,\ \text{d.\,h.} \]
\begin{quote}
\glqq der Factor $\alpha_x$ ist ein cubischer Factor von $f$\grqq{}.
\end{quote}
Dieser Fall führt also zu dem nämlichen Resultaten wie der bereits vorhin behandelte:
\[ l = \alpha r,\quad m = \alpha s,\quad n = \alpha t. \]

\Art{289}{289}{289. Zweite Gruppe von Bedingungen}\textit{Zweite Gruppe von Bedingungen.} Es möge ferner stattfinden:
\weq{II}{\left.\begin{aligned}
(a\alpha)^6&=0, & (a\beta)^6&=0\\
(a\alpha)^4(a\beta)^2&=0, & (a\beta)^4(a\alpha)^2&=0
\end{aligned}\right\}.}

Versucht man die Form $f$ mit Hilfe der linearen Factoren $\alpha_x$ und $\beta_x$ darzustellen, so erhält man aus der binomischen Entwicklung
\[ \FolioM{314}\{(\alpha\beta) a_x\}^6 = \{(a\beta)\alpha_x - (a\alpha)\beta_x\}^6 \]
unter Anwendung der Relationen (II) das Resultat:
\[ (\alpha\beta)^6 a_x^6 = -\,6(a\beta)(a\alpha)\alpha_x\beta_x \left\{ (a\beta)^4\alpha_x^4 + \frac{10}{3}(a\beta)^2(a\alpha)^2\alpha_x^2\beta_x^2 + (a\alpha)^4\beta_x^4 \right\}, \]
d.\,h. die Form sechsten Grades zerfällt in das Product einer biquadratischen Form $\Psi$, multiplicirt in die Covariante $l=\alpha\beta$. Die Gleichung sechsten Grades kann also in diesem Falle durch Division mit der bekannten Covariante $l$ auf eine biquadratische reducirt werden. Der biquadratische Factor steht aber noch in engerem Zusammenhange mit $l$. Untersucht man nämlich wie bisher auch die Ueberschiebungen von $k$ über Potenzen von $\alpha$ und $\beta$, so zeigt sich, dass die vierte Ueberschiebung von $k$ über $\alpha^3\beta$ und über $\beta^3\alpha$ verschwindet. Denn man erhält, wenn man um auf die Bedingungen zu gelangen,
\[ (k\alpha)^3(k\beta) = 2(ab)^4(a\alpha)^2(b\alpha)(b\beta) \]
mit $(\alpha\beta)^4$ multiplicirt:
\[
\begin{aligned}
(ab)^4(\alpha\beta)^4(a\alpha)^2(b\alpha)(b\beta) &= (a\alpha)^2(b\alpha)(b\beta)\{(b\beta)(a\alpha) - (a\beta)(b\alpha)\}^4\\
&= (a\alpha)^6(b\alpha)(b\beta)^5 - 4(b\beta)^4(b\alpha)^2(a\alpha)^5(a\beta) + 6(a\alpha)^4(a\beta)^2(b\alpha)^3(b\beta)^3\\
&\quad - 4(b\alpha)^4(b\beta)^2(a\alpha)^3(a\beta)^3 + (a\beta)^4(a\alpha)^2(b\alpha)^5(b\beta) = 0.
\end{aligned}
\]
Es ist also in der That
\[ (k,\ \alpha^3\beta)^4 = 0 \quad \text{und ebenso} \quad (k,\ \beta^3\alpha)^4=0, \]
und deshalb auch [vgl. Nr.~\XR{287} $(2_a)$ und $(2_b)$]
\[ (\Delta,\ \alpha^3\beta)^4 = 0 \quad \text{und} \quad (\Delta,\ \beta^3\alpha)^4=0. \]
Will man also $k$ oder $\Delta$ durch $\alpha$ und $\beta$ darstellen, so verschwinden aus diesem Grunde die Coefficienten der \gesperrt{ungeraden} Potenzen von $\alpha_x$ und $\beta_x$, d.\,h. $k$ sowohl als $\Delta$ werden dadurch in die Normalform transformirt. Demnach sind $\alpha$ und $\beta$ gemäss der Theorie der biquadratischen Formen (vgl. Nr.~\XR{179}) nichts anderes, als die linearen Factoren einer der drei irrationalen quadratischen Covarianten, in welche die Form $t$ von $k$ sich spalten lässt, d.\,h.
\begin{quote}
\glqq Die Form $f$ ist das Product einer biquadratischen Form in einer ihrer irrationalen quadratischen Covarianten.\grqq{}
\end{quote}

\Art{290}{290}{290. Dritte Gruppe von Bedingungen}\textit{Dritte Gruppe von Bedingungen.} Ist endlich:
\[
\begin{aligned}
(a\alpha)\,(a\beta)^5&=0,\quad (a\beta)(a\alpha)^5=0,\\
(a\alpha)^4(a\beta)^2&=0,\quad (a\beta)^4(a\alpha)^2=0,
\end{aligned}
\]
\Folio{315}so reducirt sich
\[ \{(\alpha\beta) a_x\}^6 = \{(a\beta)\alpha_x - (a\alpha)\beta_x\}^6 \]
auf die drei Glieder:
\[ (\alpha\beta)^6 a_x^6 = (a\beta)^6\alpha_x^6 - 20(\alpha\beta)^3(a\alpha)^3\alpha_x^3\beta_x^3 + (a\alpha)^6\beta_x^6, \]
d.\,h. $f=0$ reducirt sich durch die Substitution $\alpha_x^3=x_1$, $\beta_x^3=x_2$ auf eine quadratische Gleichung. Untersucht man überdies die Ueberschiebungen von $k$ über $\alpha$ und $\beta$, so findet sich, dass nicht nur
\[ (k,\ \alpha^3\beta)^4=0 \quad \text{und} \quad (k,\ \alpha\beta^3)^4=0, \]
sondern auch, dass
\[ (k\alpha)^4=0 \quad \text{und} \quad (k\beta)^4=0, \]
wovon man sich leicht auf dem nun schon öfters eingeschlagenen Wege überzeugen kann. Daraus geht aber hervor, dass $k$ das Quadrat von $l$ ist; denn in der binomischen Entwicklung
\[ k_x^4(\alpha\beta)^4 = \{(k\beta)\alpha_x - (k\alpha)\beta_x\}^4 \]
verschwinden alle Glieder bis auf das Glied $(k\alpha)^2(k\beta)^2\alpha_x^2\beta_x^2$.

\Art{291}{291}{291. Zusammenfassung der Resultate}\textit{Zusammenfassung der Resultate.} Wir haben demnach folgende Sätze: Ist
\[ m = \varrho \cdot l = \varrho \cdot \alpha \cdot \beta, \]
so ist

\begin{enumerate}
\item[1)] entweder $\alpha_x$ ein cubischer Factor von $f$, und $\alpha_x$ ergiebt sich rational nach der Methode für Aufsuchung des grössten gemeinschaftlichen Theilers von $f$ und $l$,
\item[2)] oder $f$ zerfällt in eine biquadratische Form und die Covariante $l$, welche zugleich Factor der Form $t$ von jener Form $k$ ist,
\item[3)] oder endlich $f$ lässt sich durch die Substitution
\[ x_1 = \alpha_x^3,\quad x_2 = \beta_x^3 \]
auf eine quadratische Gleichung reduciren.
\end{enumerate}

\Art{292}{292}{292. Zweiter Fall; dritte Unterabtheilung}\textit{Zweiter Fall; dritte Unterabtheilung.} Die Resultante $A_{\nu\nu}$ verschwindet endlich auch, wenn eine der quadratischen Formen $l$ oder $m$ null ist. Verschwindet $l$, so ist $m$ a priori null, da ja $m=(k,l)^2$ ist. Man kann aber auch beweisen, dass, wenn $m=0$, nothwendig auch $l$ verschwinden muss. Nehmen wir nämlich an, $l$ sei $\gtrless 0$, wenn $m=0$, dann ist wegen
\[
\begin{aligned}
0 &= (\Delta,\ m)^2 = \frac{B}{6}\, m + \frac{C}{3}\, l \quad \text{(vgl. Nr.~\XR{265}, \XR{2})},\\
\frac{C}{3}\, l &= 0,\quad \text{also}\quad C=0,
\end{aligned}
\]
und demnach, da ja $A_{lm}=(l,m)^2=0=\tfrac{2}{3}(B^2+AC)$ auch $B=0$.

\Folio{316}Es ist aber
\[ 2C + \frac{AB}{3} = A_{ll} \]
und somit verschwindet auch $A_{ll}$.

Nun ist (vgl. Nr.~\XR{266}, \XR{5})
\[ 0 = (f,\ m)^2 = \frac{l^2}{2} + \frac{B}{3}\, k + \frac{A}{3}\, \Delta, \]
also
\[ 0 = \frac{l^2}{2} + \frac{A}{3}\, \Delta. \]
Schieben wir anderntheils $(f,\ m)^2$ zweimal über $f$, so erhalten wir
\[
\begin{aligned}
\big((f,\ m)^2,\ f\big)^2 &= \frac{1}{2}(l^2,\ f)^2 + \frac{A}{3}(\Delta,\ f)^2\\
&= \frac{1}{2}\left\{\Big(2\Delta + \frac{A}{3}\, k\Big) l - \frac{1}{3} A_{ll} f\right\} + \frac{A}{3}\left\{\frac{lk}{2} + \frac{B}{6} f\right\}\\
&= l\Delta + \frac{lkA}{3}.
\end{aligned}
\]
Dieser Ausdruck ist null, da $(f,\ m)^2$ verschwindet; da aber $l$ nach Annahme von null verschieden sein soll, so ist
\[ \Delta + \frac{A}{3}\, k = 0. \]
Schieben wir diesen Ausdruck zweimal über $k$, so kommt
\[ (\Delta,\ k)^2 + \frac{A}{3}\, \Delta = 0 = \frac{B}{6}\, f + \frac{A}{3}\, \Delta. \]
Daher ist:
\[ \frac{A}{3}\, \Delta = 0. \]
Es müsste also auch wegen
\[ \frac{l^2}{2} + \frac{A}{3}\, \Delta = 0 \]
$l^2=0$ sein, was gegen unsere Annahme ist.

Wenn also \gesperrt{eine} der drei quadratischen Formen verschwindet, so verschwinden auch die beiden andern.

Nehmen wir nun an
\[ (1)\ l=0,\quad (2)\ k \lessgtr 0. \]
Dann ist, wegen $(f,\ l)^2 = 2\Delta + \tfrac{A}{3} k = 0$
\[ \Delta = \varrho \cdot k, \]
d.\,h. nach der Theorie der biquadratischen Formen: $k$ ist entweder ein volles Quadrat, etwa
\[ k = \alpha^2 \cdot \beta^2 \]
\Folio{317}oder auch $k$ ist ein Biquadrat, etwa
\[
k = \alpha^4.
\]
Im ersten Falle, in welchem $(\alpha\beta)\lessgtr 0$, ist also nach Voraussetzung
\[
l = (f, k)^4 = 0.
\]
Weil aber nach Nr.~\XR{253} (1) in jedem Falle $(f, k)^3$ gleich null ist, so hat man auch:
\[
(ak)^3 a_x^3 k_y = 0,
\]
da die Elementarcovarianten rechts verschwinden. Ersetzen wir links $k$ durch $\alpha^2\beta^2$, so erhalten wir
\[
a_x^3 (a\alpha)(a\beta)\{\alpha_y(a\beta) + \beta_y(a\alpha)\} = 0.
\]
Nun sind $\alpha$ und $\beta$ von einander verschieden und da diese Relation für jeden Werth von $y$ gilt, so müssen die Coefficienten von $\alpha_y$ und $\beta_y$ einzeln verschwinden, d.\,h. es muss sein:
\[
\begin{aligned}
a_x^3(a\alpha)(a\beta)^2 &= 0\\
a_x^3(a\alpha)^2(a\beta) &= 0.
\end{aligned}
\]
Multipliciren wir die erste Gleichung mit $\alpha_x$, die zweite mit $-\beta_x$ und addiren, so kommt:
\[
a_x^3(a\alpha)(a\beta)\{(a\beta)\alpha_x - (\alpha a)\beta_x\} = a_x^4(a\alpha)(a\beta)(\alpha\beta) = 0,
\]
also:
\[
a_x^4(a\alpha)(a\beta) = 0.
\]
Versucht man daher $a_x^6$ vermittelst der Identität
\[
a_x^6(\alpha\beta)^6 = \{(\alpha\beta)\alpha_x - (a\alpha)\beta_x\}^6
\]
darzustellen, so reducirt sich die binomische Entwicklung in diesem Falle auf
\[
a_x^6(a\beta)^6 = (a\beta)^6\alpha_x^6 - (a\alpha)^6\beta_x^6,
\]
d.\,h. \glqq Die Form $f$ reducirt sich auf eine binomische Gleichung, wenn
\[
R=0,\quad l=0,\quad k=\alpha^2\beta^2.\text{\grqq}
\]
Ist aber neben $l=0$ die Form $k$ ein Biquadrat, also
\weq{1}{k = \alpha^4,}
dann ist immer noch:
\[
(f, k)^3 = 0,
\]
also wegen (1)
\[
a_x^3(a\alpha)^3 = 0,
\]
d.\,h. \glqq Die Form $f$ besitzt den linearen Factor $\alpha$ vierfach.\grqq{}

Umgekehrt: Besitzt $f$ einen vierfachen linearen Factor $\alpha$, so ist $k$ ein Biquadrat und $l$ identisch null. Denn es ist dann:
\[
\FolioM{318}\begin{aligned}
\alpha^4(k\alpha) &= (ab)^4\alpha^4\cdot(a\alpha)\alpha_x\beta_x^2\\
&= (a\alpha)a_xb_x^2\{(a\alpha)b_x - (b\alpha)a_x\}^4\\
&= 0, \quad \text{wegen } a_x^3(a\alpha)^3 = 0.
\end{aligned}
\]
Also: $(k, \alpha) = 0$, d.\,h. $k = \alpha_x^4$.

Deshalb ist aber auch $(f, k)^4 = 0$, d.\,h. $l = 0$, wie behauptet wurde.

\textit{Anmerkung.} Ist $k$ identisch null, dann ist $f$ entweder eine Octaederform und kann nach der in Nr.~\XR{195} gegebenen Methode aufgelöst werden, oder $f$ besitzt einen linearen Factor $\alpha_x$ mindestens fünffach [vgl. § 19, über die Formen, für welche $(f,f)^4=0$].

\Art{293}{293}{293. Dritter Fall}\textit{Dritter Fall}: $A=0$, $C=0$. Wir wollen endlich noch zwei Fälle erwähnen, in welchen die Invariantenrelationen zwar nicht auf algebraisch, so doch mit Hilfe elliptischer Functionen lösbare Gleichungen herführen. (Vgl. Clebsch § 114 der \glqq Binären Formen\grqq{}.) Bildet man nämlich das Formensystem der \Example{55}Modulargleichung (Jacobi, \glqq Fundamenta\grqq{}, S. 27) mit dem einen Parameter $u$:
\weq{1}{v^6 + 4u^5v^5 + 5u^2v^4 - 5u^4v^2 - 4uv - u^6 = 0}
für die Transformation fünfter Ordnung\GNote{Zur Erklärung möge hier beigefügt werden: Ist $k$ der Modul des \Example{21}elliptischen Integrals $\int\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}}$, $\lambda$ der Modul des neuen Integrals, das aus ihm durch eine Transformation fünfter Ordnung hervorgeht, dann besteht zwischen $\sqrt[4]{k}=u$ und $\sqrt[4]{\lambda}=v$ die Gleichung (1).}, so zeigt sich, dass die Invarianten $A$ und $C$ identisch verschwinden. Umgekehrt hat dann Clebsch (a. a. O.) gezeigt, dass $f = a_x^6$ sich durch eine lineare Transformation in die Form
\weq{2}{\varphi = \xi^6 + 5\xi^4\eta^2 + 15\xi^2\eta^4 - 4Z\xi\eta^5 - 5\eta^6}
mit dem einen Parameter $Z$, welche aus (1) durch die Substitution
\[
v = u\,\frac{\dfrac{\xi}{\eta} + u^4}{1 - u^4\dfrac{\xi}{\eta}}
\]
hervorgeht, stets überführen lässt, sobald ihre Invarianten $A$ und $C$ verschwinden. In diesem Falle besitzen die beiden quadratischen Covarianten $l$ und $\mu$ einen gemeinsamen Factor und
\[
\frac{\eta}{\xi} = \frac{l\sqrt{-BD}}{2\mu}
\]
ist die erwähnte lineare Transformation der Form $f$ in $\varphi$.

\NextFolio{319}\Art{294}{294}{294. Vierter Fall}\textit{Vierter Fall}: $B=\tfrac{7}{50}A^2$, $C=-\tfrac{9}{500}A^3$. Eine zweite Gleichungsgattung mit einem einzigen Parameter repräsentirt die \Example{56}Multiplicatorgleichung von Brioschi:
\weq{3}{z^6 - 4z^5 + 256k^2k'^2(z+1) = 0, \quad (k'^2 = 1 - k^2),}
auf welche die Frage nach dem Multiplicator $M$ führt, vermöge welchem die Beziehung besteht:
\[
\frac{dy}{\sqrt{(1-y^2)(1-\lambda^2y^2)}} = \frac{1}{M}\cdot\frac{dx}{\sqrt{(1-x^2)(1-\varkappa^2x^2)}}.
\]
Dieser Multiplicator $M$ hängt mit $v$ in (1) durch die Gleichung
\[
M = \frac{v(1-uv^3)}{v-u^5}
\]
und mit $z$ in (3) durch
\[
M = \frac{1}{z+1}
\]
zusammen. Setzt man in (3) $z=\lambda\cdot\tfrac{\xi}{\eta}$, so kann man sie nach Clebsch in der Form schreiben:
\weq{4}{a_0\xi^6 + 6a_1\xi^5\eta + 6a_5\xi\eta^5 + a_6\eta^6 = 0,}
wobei
\[
\begin{aligned}
a_0 &= \varrho\cdot\lambda^6, \quad a_1 = -\frac{2}{3}\varrho\lambda^5,\\
a_5 &= \frac{128}{3}\varrho\cdot\lambda k^2k'^2, \quad a_6 = 256\varrho\cdot k^2k'^2
\end{aligned}
\]
und
\[
a_0a_6 + 9a_1a_5 = 0.
\]
Für diese Gleichung (4) findet man nun durch directe Rechnung die beiden sie charakterisirenden Invarianteneigenschaften:
\[
B = \frac{7}{50}A^2, \quad C = -\frac{9}{500}A^3,
\]
und umgekehrt sind dieselben genügend, um die allgemeine Form $f$ durch die aus
\[
-8(a_1^3a_6^2 + a_0^2a_5^3)\xi\cdot\eta = m - \frac{A}{10}l
\]
sich ergebende Transformation in die Form (4) überzuführen.

\textit{Anmerkung} 1. Die Modulargleichung (1) wurde von Hermite zur Auflösung der Gleichung fünften Grades benutzt. Er fand, dass diese Gleichung sechsten Grades eine Resolvente fünften Grades besitzt, für welche $C=0$ ist, die sich also in die Form bringen lässt:
\[
t^5 - t - \frac{1}{5\sqrt[4]{z}} = 0.
\]
\Folio{320}Brioschi dagegen ging von der Multiplicatorgleichung (3) aus und kam von dieser auf dieselbe Resolvente wie Hermite. (Vgl. die diesbezüglichen interessanten historischen Entwicklungen in: Klein, \glqq Vorlesungen über das Ikosaeder\grqq{}, insbesondere § 3, S. 144.)

\textit{Anmerkung} 2. Ich erwähne hier noch der Vollständigkeit halber die beiden Brill'schen Normalformen der Gleichung sechsten Grades
\[
\begin{aligned}
&x^6 + 2px^5 + 3qx^4 + 4rx^3 + 3x^2 + 2px + q = 0\\
&x^6 + ax^4 + bx^3 + cx^2 + 1 = 0,
\end{aligned}
\]
in welche sich \gesperrt{jede} Gleichung sechsten Grades nach Adjunction einer Wurzel einer Gleichung fünften Grades (vgl. Nr.~\XR{273}--\XR{276}) linear transformiren lässt. Die Discriminante dieser Gleichungen zerfällt in zwei rationale Factoren (vgl. Math. Annalen, Bd. XX, S. 330).

\SecMark{Simultanes System einer quadratischen und cubischen Form}\GSec{31}{Simultanes System einer quadratischen und cubischen Form.}

\Art{295}{295}{295. Allgemeine Betrachtungen}\textit{Allgemeine Betrachtungen.} Die simultanen Systeme \gesperrt{mehrerer} binärer Formen spielen in vielen Problemen der Mathematik eine hervorragende Rolle. Ich erinnere nur an die Lösung der Gleichung neunten Grades, welcher die neun Wendepunkte einer Curve dritter Ordnung genügen, an die Dreitheilung elliptischer und hyperelliptischer Functionen, an die Reduction elliptischer Integrale erster Gattung auf die Normalform, an die Theorie rationaler Curven, an die Untersuchungen über apolare und involutorische Systeme etc. Es erscheint daher angezeigt, an Beispielen zu zeigen, in welcher Weise derartige Systeme aufgestellt werden. Die einfachsten und sofort allgemein zu behandelnden derartigen Systeme sind simultane Systeme von $n$ linearen Formen, die aus den $n$ Formen selbst und den $\tfrac{n(n-1)}{2}$ Determinanten $(ab)$ bestehen; ferner das simultane System von $n$ quadratischen Formen, das wir bereits früher aufgestellt haben. Es bietet auch wenig Schwierigkeiten, die Formen des vollständigen Systemes zu ermitteln, das entsteht, wenn ein bereits bekanntes volles System mit dem vollen System von $n$ linearen oder $n$ quadratischen Formen überschoben werden soll. Dagegen werden die Untersuchungen bereits complicirter, sobald es sich auch nur um das simultane System von zwei Formen handelt, von denen keine quadratisch oder linear ist. Wir werden demnach im Folgenden zwei Beispiele ins Auge fassen; in dem ersten wird eine der Grundformen eine quadratische Form sein, die andere cubisch; im zweiten werden beide Formen den dritten Grad besitzen. Wir wenden uns nun dazu, das simultane System einer quadratischen und cubischen Form zu studiren.

\NextFolio{321}\Art{296}{296}{296. Disposition der Aufgabe}\textit{Disposition der Aufgabe.} Die beiden gegebenen Formen seien
\[
f = a_x^2, \quad \varphi = \alpha_x^3;
\]
das volle System von $f$ besteht aus den zwei Formen
\[
f, \quad A_{ff},
\]
das von $\varphi$ aus den vier Formen
\weq{2}{\varphi, \quad \Delta, \quad Q, \quad R = A_{\Delta\Delta}.}
Durch Ueberschiebung vollständiger Systeme entstehen wieder vollständige Systeme. Das volle simultane System von $f$ und $\varphi$ erhalten wir also, wenn wir Producte
\[
U = f^\varrho \cdot A_{ff}^\sigma
\]
mit Producten
\[
V = \varphi^\varkappa \cdot \Delta^\lambda \cdot Q^\mu \cdot A_{\Delta\Delta}^\nu
\]
überschieben, d.\,h. mit einander multipliciren und auf alle möglichen Arten zur Faltung bringen. Da bei der Faltung Invarianten nicht betheiligt sind, und da ferner $Q$ Functionaldeterminante von $\varphi$ und $\Delta$ ist, so können wir in diesen Producten von Factoren $A_{ff}$ und $A_{\Delta\Delta}$ absehen und höhere Potenzen von $Q$ nach der Relation
\[
Q^2 = -\frac{1}{2}\{\Delta^3 + A_{\Delta\Delta}\varphi^2\}
\]
durch $\varphi$ und $\Delta$ ersetzt denken. Unsere Aufgabe reducirt sich daher darauf:
\begin{quote}
\glqq Alle jene nicht zerfallenden Formen zu finden, die aus den Faltungen
\[
(U, \; V)^\alpha = (f^\varrho, \; \varphi^\varkappa \cdot \Delta^\lambda \cdot Q)^\alpha
\]
hervorgehen, wenn $\varrho, \varkappa, \lambda, \alpha$ alle möglichen Werthe annehmen.\grqq{}
\end{quote}

Wir gehen hiebei, wie früher, schrittweise vor, indem wir zunächst solche Producte $V$ mit $f^\varrho$ falten, die nur eine Form $\varphi^\mu$, oder $\Delta^\mu$, oder $Q$ enthalten. Erst in zweiter Linie werden Faltungen mit Producten $V$ untersucht, die mehr als eine der drei Formen zu Factoren haben.

\Art{297}{297}{297. Erste Gruppe von Ueberschiebungen}\textit{Erste Gruppe von Ueberschiebungen.} Wir haben demnach zunächst zu untersuchen: Zu welchen Formen geben die Ueberschiebungen
\[
(f^\varrho, \; \Delta^\mu)^\alpha, \quad (f^\varrho, \; \varphi^\mu)^\alpha, \quad (f^\varrho, \; Q)^\alpha
\]
Veranlassung? Aus dem ersten Operationsymbol ergeben sich nur zwei Formen:
\[
(f, \; \Delta) \text{ und } (f, \; \Delta)^2 = A_{f\Delta},
\]
\Folio{322}wie aus der Theorie zweier quadratischer Formen bekannt ist. Das zweite Operationssymbol führt zunächst zu folgenden sechs Formen:
\[
(f, \; \varphi), \quad (f, \; \varphi)^2, \quad (f^2, \; \varphi)^3, \quad (f^2, \; \varphi^2)^4, \quad (f^3, \; \varphi^2)^5, \quad (f^3, \; \varphi^2)^6.
\]
Von diesen sind aber die vierte und fünfte Form reducibel. Denn
\[
\begin{array}{@{}l@{\quad}l@{\ }c@{\ }l@{}}
 & (f^2, \; \varphi^2)^4 & \text{enthält das \Example{90}zerfallende Glied} & (f, \; \varphi)^2 \cdot (f, \; \varphi)^2\\
\text{und} & (f^3, \; \varphi^2)^5 & \text{\quotedblbase\qquad\quotedblbase\qquad\quotedblbase\qquad\quotedblbase} & (f, \; \varphi)^2 \cdot (f^2, \; \varphi)^3.
\end{array}
\]
Die vier anderen Formen weisen dagegen keine zerfallenden Glieder auf. Höhere Potenzen von $f$ und $\varphi$ brauchen nicht mehr überschoben zu werden. Denn jede solche Ueberschiebung $(f^\varrho, \; \varphi^\mu)^\alpha$ würde a priori ein Glied besitzen, welches zerfällt, nämlich das Glied
\[
(f^3, \; \varphi^2)^6 \cdot (f^{\varrho-3}, \; \varphi^{\mu-2})^{\alpha-6}.
\]
Das dritte Operationssymbol endlich liefert überhaupt nur drei Formen
\[
(Q, \; f), \quad (Q, \; f)^2, \quad (Q, \; f^2)^3,
\]
von denen die erste als Functionaldeterminante einer Functionaldeterminante reducibel ist, während die beiden anderen Formen in das System aufgenommen werden müssen.

\Art{298}{298}{298. Zweite Gruppe von Ueberschiebungen}\textit{Zweite Gruppe von Ueberschiebungen.} Wir überschieben nun Producte $V$ über $f^\varrho$ von der Form
\[
V = \Delta\varphi, \quad \Delta Q, \quad \Delta\varphi Q, \quad \varphi Q.
\]
Allein da die drei ersten Producte den Factor $\Delta$ besitzen, so wird jede der Ueberschiebungen
\[
(f^\varrho, \; \Delta\varphi)^\alpha, \quad (f^\varrho, \; \Delta Q)^\alpha, \quad (f^\varrho, \; \Delta\varphi Q)^\alpha
\]
ein Glied enthalten, welches eine Potenz von $A_{f\Delta}$ zum Factor hat, also zerfällt. Es erübrigt daher nur noch, die Ueberschiebungen
\[
(f^\varrho, \; \varphi Q)^\alpha
\]
zu untersuchen. Hiebei muss $\alpha$ a priori grösser als 3 und demnach $\varrho$ mindestens gleich 2 sein. Wir haben somit zunächst die drei Formen:
\[
(f^2, \; \varphi Q)^4, \quad (f^3, \; \varphi Q)^5, \quad (f^3, \; \varphi Q)^6.
\]
Nur die letzte derselben, eine Invariante, enthält kein zerfallendes Glied; die erste dagegen enthält das Glied $(f, \; \varphi)^2 \cdot (f, \; Q)^2$, die zweite das Glied $(f, \; \varphi)^2 \cdot (f^2, \; Q)^3$. Weitere Ueberschiebungen zu untersuchen ist überflüssig; sie besitzen stets Glieder, welche die Invariante $(f^3, \; \varphi Q)^6$ zum Factor haben.

\Art{299}{299}{299. Zusammenfassung der Resultate}\textit{Zusammenfassung der Resultate.} Das simultane vollständige System von $f$ und $\varphi$ besteht demnach aus folgenden 15 Formen:
\begin{center}
\Folio{323}\begin{tabular}{@{}l@{ }c@{\qquad}l@{}}
Drei cubische & Covarianten: & $\varphi, \; Q, \; (f, \; \varphi) = \vartheta$ \\
Drei quadratische & \quotedblbase & $f, \; \Delta, \; (f, \; \Delta) = \Theta$ \\
Vier lineare & \quotedblbase & $(f, \; \varphi)^2, \; (f^2, \; \varphi)^3, \; (f, \; Q)^2, \; (f^2, \; Q)^3$ \\
\multicolumn{2}{@{}l@{\qquad}}{Fünf Invarianten:} & $A_{ff}, \; A_{\Delta\Delta}, \; A_{f\Delta}, \; (f^3, \; \varphi^2)^6, \; (f^3, \; \varphi \cdot Q)^6.$ \\
\end{tabular}
\end{center}

Zwischen den fünf Invarianten muss eine Relation bestehen. Denn die beiden Formen $f$ und $\varphi$ besitzen nur sieben Constante, von denen drei durch lineare Transformation zum Verschwinden gebracht werden können: demnach können nur vier von einander unabhängig sein.

\Art{300}{300}{300. Einführung einfacherer Symbole für die Formen des Systemes}\textit{Einführung einfacherer Symbole für die Formen des Systemes.} Für die symbolische Rechnung ist es wiederum vortheilhaft, jene Formen des Systemes, die noch nicht durch ein einfaches symbolisches Product dargestellt sind, durch eines ihrer Glieder zu ersetzen. Solche Formen sind die beiden linearen Covarianten $(f, \; Q)^2$ und $(f^2, \; Q)^3$ und die beiden Invarianten $(f^3, \; \varphi^2)^6$, $(f^3, \; \varphi \cdot Q)^6$. Setzen wir nämlich
\[
\begin{aligned}
(f, \; \varphi)^2 &= (a\alpha)^2 \alpha_x = p\\
(f^2, \; \varphi)^3 &= (a\alpha)^2 (b\alpha) b_x = q = (f, \; p),
\end{aligned}
\]
so lassen sich an Stelle der beiden andern linearen Covarianten $(f, \; Q)^2$ und $(f^2, \; Q)^3$ die Formen:
\weq{1}{(p, \; \Delta) = (p\Delta)\Delta_x = r}
resp.:
\weq{2}{(\Theta, \; p) = (\Theta p)\Theta_x = s}
und an Stelle der beiden erwähnten Invarianten die Formen
\weq{3}{(f, \; p^2)^2 = (ap)^2 = F}
resp.
\weq{4}{(\Theta, \; p)^2 = (sp) = -M}
einführen.

Denn es ist:
\[
(f, \; Q)^2 = (a_x^2, \; (\alpha\Delta)\Delta_x \alpha_x^2)^2
\]
und $(\alpha\Delta)(a\alpha)^2\Delta_x = (p, \; \Delta) = r$ ist ein Glied dieser Ueberschiebung. Es ist ferner:
\[
(f^2, \; Q)^3 = (a_x^2 b_x^2, \; (\alpha\Delta)\Delta_x \alpha_x^2)^3.
\]
Greifen wir auch hier das Glied heraus, das durch Faltung der Factoren $a_x^2$ mit $\alpha_x^2$, $b_x$ mit $\Delta_x$ entsteht, so können wir dasselbe durch:
\[
(a\alpha)^2(\alpha\Delta)(b\Delta)b_x = (p\Delta)(b\Delta)b_x
\]
darstellen. Das symbolische Product $(p\Delta)(b\Delta)b_x$ ist aber ein Glied der Ueberschiebung $(p, \; (b\Delta)b_x\Delta_x) = (p, \; \Theta)$, und demnach lässt sich in der That $(f^2, \; \Theta)^3$ durch $(\Theta, \; p) = -(p, \; \Theta)$ ersetzen.

\Folio{324}Des weitern besitzt die Invariante $(f^3, \; \varphi^2)^6$ das Glied
\[
(a\alpha)^2(b\beta)^2(c\alpha)(c\beta) = (f, \; p^2)^2 = (ap)^2 = F
\]
und endlich die Invariante $(f^3, \; \varphi \cdot Q)^6 = (a_x^2 b_x^2 c_x^2, \; \alpha_x^3 \cdot (\beta\Delta)\Delta_x \beta_x^2)^6$ das Glied:
\[
(\beta\Delta) \cdot (a\alpha)^2(b\alpha) \cdot (b\Delta)(c\beta)^2 = -((b\Delta)b_x\Delta_x, \; p^2)^2 = -(\Theta, \; p)^2.
\]
Die Tabelle des simultanen Formensystemes wird demnach nach Einführung dieser neuen Symbole:
\[
\begin{array}{@{}r@{\quad}r@{}l@{\quad}r@{}l@{\quad}r@{}l@{}}
1) & \varphi & {}= a_x^3, & Q & {}= (\alpha\Delta)a_x^2\Delta_x, & \vartheta & {}= (a\alpha)a_x\alpha_x^2;\\
2) & f & {}= a_x^2, & \Delta & {}= (\alpha\beta)^2\alpha_x\beta_x, & \Theta & {}= (a\Delta)a_x\Delta_x;\\
3) & p & {}= (a\alpha)^2\alpha_x, & q & {}= (ap)a_x, & r & {}= (p\Delta)\Delta_x,\\
 & & & s & {}= (\Theta p)\Theta_x;\\
4) & A_{ff} & {}= (ab)^2, & A_{\Delta\Delta} & {}= (\Delta\Delta_1)^2, & A_{f\Delta} & {}= (a\Delta)^2,\\
 & F & {}= (ap)^2, & M & {}= -(\Theta p)^2.
\end{array}
\]

Die Ueberschiebungen dieser Formen geben zu zahlreichen Relationen Veranlassung, welche bei den verschiedenen Aufgaben, in denen gerade dieses simultane System eine Rolle spielt, von Wichtigkeit werden. Wir gelangen zu diesen Relationen einmal, indem wir frühere allgemeine Theorien über simultane Systeme oder Functionaldeterminanten benutzen, dann durch directes Ueberschieben, insbesondere der quadratischen über die linearen Formen, und der linearen unter sich, endlich aber auch, indem wir versuchen, ein und dieselbe Form auf mehrere Arten darzustellen. Jedem dieser drei Wege entsprechend, wollen wir nun eine Reihe von Relationen ermitteln.

\Art{301}{301}{301. Erste Reihe von Relationen}\textit{Erste Reihe von Relationen.} Das simultane System von $f$ und $\Delta$, welches aus den sechs Formen
\[
f, \quad \Delta, \quad \Theta, \quad A_{ff}, \quad A_{\Delta\Delta}, \quad A_{f\Delta}
\]
besteht, liefert sofort eine Reihe von Relationen, die wir schon in der Theorie simultaner quadratischer Formen aufgestellt haben. Wir erhielten damals (vgl. Nr.~\XR{127}):
\begin{gather*}
\left.\begin{aligned} 2A_{\Theta\Theta} &= A_{ff}A_{\Delta\Delta} - A_{f\Delta}^2 \\ A_{f\Theta} &= 0, \quad A_{\Delta\Theta} = 0 \end{aligned}\right\} \tag{I}\\
\left.\begin{aligned} (1) &\quad 2(\Theta, \; f) = A_{ff}\Delta - A_{f\Delta}f \\ (2) &\quad 2(\Delta, \; \Theta) = A_{\Delta\Delta}f - A_{f\Delta}\Delta \\ (3) &\quad -2\Theta^2 = A_{ff}\Delta^2 - 2A_{f\Delta}f\Delta + A_{\Delta\Delta}f^2 \end{aligned}\right\}. \tag{II}
\end{gather*}
Die letzte dieser Relationen liefert sofort die in Nr.~\XR{299} erwähnte Invarianten-Beziehung; denn ersetzen wir in ihr $x$ durch $p$ und setzen einstweilen
\[
(\Delta p)^2 = L,
\]
\Folio{325}so kommt:
\weq{III}{-\,2\,M^2 = A_{ff}L^2 - 2\,A_{f\Delta}F\cdot L + A_{\Delta\Delta}F^2.}
Wie wir hier das Quadrat der beiden schiefen Formen $\Theta$ und $M$ durch
gerade Formen dargestellt haben, so können wir auch die Quadrate der drei
anderen schiefen Formen, $q$, $r$, $s$ des Systemes durch gerade Formen
darstellen. Man findet nämlich in einfacher Weise
\weq{IV}{\left.\begin{aligned}
(1)&\quad q^2 = f\cdot F - \tfrac{1}{2}\,p^2\,A_{ff}\\[6pt]
(2)&\quad r^2 = \Delta\cdot L - \tfrac{1}{2}\,p^2\,A_{\Delta\Delta}\\[6pt]
(3)&\quad -\,s^2 = \Theta\cdot M + \tfrac{1}{2}\,p^2\,A_{\Theta\Theta}
\end{aligned}\right\},}
indem man entweder die früher aufgestellten Sätze über
Functionaldeterminanten zu Grunde legt, oder noch kürzer, indem man
Identitäten wie $p_x\,(ab) = a_x\,(bp) - b_x\,(ap)$ und die beiden analogen
quadrirt.

\Art{302}{302}{302. Zweite Reihe von Relationen}\textit{Zweite Reihe von Relationen.} Wir können ferner
Formenbeziehungen aufstellen durch directe Ueberschiebung der Formen $p$,
$q$, $r$, $s$ unter sich oder über die Formen $f$, $\Delta$, $\Theta$. Sie
sind durchwegs leicht zu berechnen, und wir können uns daher auf solche
Beispiele beschränken, die wir später bei der typischen Darstellung von $f$
und $\varphi$ verwenden werden. Das sind zunächst die Ueberschiebungen von
$f$ über die linearen Covarianten. Man findet:\GNoteText{In Clebsch, \glqq Binäre Formen\grqq{} ist $(f,\
r) = +\,s$.}
\weq{V}{\left.\begin{aligned}
(f,\ p) &= \phantom{-}q \quad \text{(vgl. Nr.~\XR{300})}\\[6pt]
(f,\ q) &= -\tfrac{1}{2}\,A_{ff}\,p\\[6pt]
(f,\ r) &= -\,s + \tfrac{1}{2}\,A_{f\Delta}\,p\GMark \\[6pt]
(f,\ s) &= +\tfrac{1}{2}\left\{A_{f\Delta}\,q + A_{ff}\,r\right\}
\end{aligned}\right\}.}
Zur Verification der drei letzten Relationen dieser Gruppe mögen die
Entwicklungen dienen:
\[
\begin{aligned}
(f,\ q) &= (f,\ (f,\ p)) = (ab)(bp)a_x = \tfrac{1}{2}\,(ab)\left\{(bp)a_x -
(ap)b_x\right\}\\
&= -\tfrac{1}{2}\,(ab)^2\cdot p\\
(f,\ r) &= (f,\ (p,\ \Delta)) = (p\Delta)(a\Delta)a_x\,;\quad
(a\Delta)a_x\Delta_y = \Theta_x\Theta_y + \tfrac{1}{2}\,A_{f\Delta}(xy)\\
&\quad\text{[vgl. Nr.~\XR{125} (2)]}\\
(f,\ s) &= ((f,\ (\Theta,\ p)) = (\Theta p)(a\Theta)a_x = -((\Theta,f),p) =
-\tfrac{1}{2}(A_{ff}\Delta - A_{f\Delta}f,\ p).
\end{aligned}
\]

\Folio{326}Wir fügen hinzu:
\weq{VI}{\left.\begin{aligned}
(qp) &= ((f,\ p),\ p) = (ap)^2 = F\\
(rp) &= -\,((\Delta,\ p),\ p) = -\,(\Delta p)^2 = -\,L\\
(sp) &= ((\Theta,\ p),\ p) = (\Theta p)^2 = -\,M\\
(qr) &= ((f,\ p),\ (p,\ \Delta)) = (-(f,\ \Delta),\ p^2)^2 = -\,(\Theta p)^2 = +\,M\\
(qs) &= ((f,\ p),\ (\Theta,\ p)) = ((f,\ \Theta),\ p^2)^2 = -\tfrac{1}{2}\left\{A_{ff}L - A_{f\Delta}F\right\}\\
(rs) &= ((\Delta,\ p),\ (\Theta,\ p)) = ((\Delta,\ \Theta),\ p^2)^2 = -\tfrac{1}{2}\left\{A_{f\Delta}L - A_{\Delta\Delta}F\right\}
\end{aligned}\right\}.}
Mit Hilfe dieser beiden Gruppen (V) und (VI) von Relationen lassen sich nun
auch sofort die Werthe jener Invarianten anschreiben, welche entstehen,
wenn wir die Form $f$ zweimal über irgend ein Product zweier linearer
Covarianten schieben. Man findet unmittelbar:
\weq{VII}{\left.\begin{aligned}
(f,\ pq)^2 &= (q,\ q) = 0\\
(f,\ pr)^2 &= (q,\ r) = +\,M\\
(f,\ ps)^2 &= (q,\ s) = -\tfrac{1}{2}\left\{A_{ff}L - A_{f\Delta}F\right\}\\
(f,\ qr)^2 &= -\tfrac{1}{2}\,A_{ff}(p,\ r) = -\tfrac{1}{2}\,A_{ff}L\\
(f,\ qs)^2 &= -\tfrac{1}{2}\,A_{ff}(p,\ s) = -\tfrac{1}{2}\,A_{ff}M\\
(f,\ rs)^2 &= \left(-\,s + \tfrac{1}{2}\,A_{f\Delta}p,\ s\right) = \tfrac{1}{2}\,A_{f\Delta}M
\end{aligned}\right\}.}

\Art{303}{303}{303. Dritte Reihe von Relationen}\textit{Dritte Reihe von Relationen.} Die dritte Reihe von Relationen
hat ihren Ursprung in der \gesperrt{Fundamentalrelation} dieses simultanen Systemes
\weq{VIII}{\Theta = (f,\ \Delta) = (\varphi,\ p).}
Wir beweisen dieselbe, indem wir die Form
\[
\Theta = (a\Delta)\,a_x\,\Delta_x = (\alpha\beta)^2(a\alpha)\,a_x\,\beta_x
\]
mit Hilfe des Identitätssatzes umformen. Man hat nämlich
\[
\begin{aligned}
\Theta &= (\alpha\beta)^2(a\alpha)\,a_x\,\beta_x = (a\alpha)(\alpha\beta)\,\beta_x\left\{\alpha_x(a\beta) - \beta_x(a\alpha)\right\}\\
&= (a\alpha)(a\beta)(\alpha\beta)\,\alpha_x\,\beta_x - (a\alpha)^2(\alpha\beta)\,\beta_x^2\\
&= -\,(a\alpha)^2(\alpha\beta)\,\beta_x^2,
\end{aligned}
\]
da das erste Glied rechts identisch verschwindet. Führen wir aber in
$(a\alpha)^2(\alpha\beta)\,\beta_x$ das Symbol $p_x = (a\alpha)^2\alpha_x$
ein, so kommt:
\[
\Theta = -\,(p\beta)\,\beta_x^2 = (\varphi,\ p).
\]
Aus dieser fundamentalen Relation (VIII) gehen insbesondere folgende
wichtige Beziehungen hervor:
\weq{IX}{\FolioM{327}\left.\begin{aligned}
s &= (\Theta,\ p) = ((\varphi,\ p),\ p) = (\varphi,\ p)^2 = (\alpha p)^2\alpha_x\\
M &= -\,(s,\ p) = -\,((\varphi,\ p)^2,\ p) = -\,(\alpha p)^3\\
-\,r &= (\Delta p)\,\Delta_x = (\alpha\beta)^2(\beta p)\,\alpha_x^2 = (\alpha_x^3,\ (\beta p)\,\beta_x)^2 = (\varphi,\ \Theta)^2\\
L &= (\Delta p)^2 = (\alpha\beta)^2(\alpha p)(\beta p) = ((\alpha p)\,\alpha_x^2,\ (\beta p)\,\beta_x^2) = A_{\Theta\Theta}\\
&= \tfrac{1}{2}\left\{A_{ff}A_{\Delta\Delta} - A_{f\Delta}^2\right\}\\
(\Theta,f) &= p^2 + (\varphi,\ q)
\end{aligned}\right\}.}
Was die letzte dieser Relationen betrifft, so ergiebt sich ihre
Richtigkeit aus folgender Entwicklung. Es ist
\[
\begin{aligned}
(\Theta,\ f) &= ((\varphi,\ p),\ f) = ((\alpha p)\,\alpha_x,\ a_x^2) = (\alpha p)(\alpha a)\,\alpha_x\,a_x\\
&= (\alpha a)\,\alpha_x\left\{\alpha_x(ap) + p_x(\alpha a)\right\}\\
&= (\alpha q)\,\alpha_x^2 + p_x^2 = (\varphi,\ q) + p^2.
\end{aligned}
\]
Wir wollen damit die Untersuchungen über die Covariantenbeziehungen des
simultanen Systemes von $f$ und $\varphi$ beschliessen und nun zu einigen
Anwendungen übergehen.

\Art{304}{304}{304. Typische Darstellung}\textit{Typische Darstellung.} Die beiden Formen $f$ und $\varphi$
lassen sich mit Hilfe zweier ihrer vier simultanen linearen Invarianten
typisch darstellen. Gehen wir zu dem Zwecke wiederum von Identitäten wie
\[
\begin{aligned}
(pq)^2\,a_x^2 &= \left\{(aq)\,p_x - (ap)\,q_x\right\}^2\\
(pq)^3\,\alpha_x^3 &= \left\{(\alpha q)\,p_x - (\alpha p)\,q_x\right\}^3
\end{aligned}
\]
aus, so ergeben sich für die erste derselben die Werthe der typischen
Coefficienten unmittelbar aus den Relationen in Nr.~\XR{302}. Man hat
beispielsweise:
\[
\begin{aligned}
F^2\cdot f &= (aq)^2\cdot p_x^2 - 2\,(ap)(aq)\,p_x\,q_x + (ap)^2\,q_x^2\\
&= (f,\ q)^2\cdot p_x^2 - 2\,(f,\ pq)\,p_x\,q_x + (f,\ p)^2\cdot q_x^2\\
&= \tfrac{1}{2}\,A_{ff}F\cdot p_x^2 + F\cdot q_x^2
\end{aligned}
\]
oder
\[
F\cdot f = \tfrac{1}{2}\,A_{ff}\,p_x + q_x^2,
\]
ein Resultat, das wir auch schon an anderer Stelle (Nr.~\XR{301}, IV) ermittelt
haben.

Die typischen Coefficienten für die zweite Identität
\[
-\,F^3\cdot\varphi = (\alpha q)^3\,p_x^3 - 3\,(\alpha q)^2(\alpha p)\,p_x^2\,q_x + 3\,(\alpha q)(\alpha p)^2\,p_x\,q_x^2 - (\alpha p)^3\,q_x^3
\]
berechnet man mit Hilfe der in Nr.~\XR{303} entwickelten Relationen:
\[
\begin{aligned}
\Theta &= (\varphi,\ p)\ = (\alpha p)\,\alpha_x^2\\
s &= (\varphi,\ p)^2 = (\alpha p)^2\,\alpha_x.
\end{aligned}
\]

\Folio{328}Aus diesen ergiebt sich sofort:
\[
\begin{aligned}
(\alpha p)^3 &= (sp) = -\,M\\
(\alpha p)^2(\alpha q) &= (sq) = \tfrac{1}{2}\left\{A_{ff}L - A_{f\Delta}F\right\}\\
(\alpha p)(\alpha q)^2 &= (\Theta,\ q^2)^2 = \left(\Theta,\ F\cdot f - \tfrac{1}{2}\,A_{ff}p^2\right)^2 = -\tfrac{1}{2}\,A_{ff}(\Theta p)^2 = \tfrac{M}{2}\cdot A_{ff}\\
(\alpha q)^3 &= \left((\alpha q)\,\alpha_x^2,\ q^2\right)^2 = \left((\alpha q)\,\alpha_x^2,\ Ff - \tfrac{1}{2}\,A_{ff}p^2\right)^2\\
&= F\cdot(\alpha q)(\alpha a)^2 - \tfrac{1}{2}\,A_{ff}\cdot(\alpha q)(\alpha p)^2 = F\cdot(pq) - \tfrac{1}{2}\,A_{ff}(sq).
\end{aligned}
\]
In ebenso einfacher Weise würden sich die typischen Coefficienten
berechnen lassen, wenn wir $f$ und $\varphi$ durch irgend zwei andere
lineare Covarianten hätten darstellen wollen.

\Art{305}{305}{305. Ausnahmefälle für typische Darstellung}\textit{Ausnahmefälle für typische Darstellung.} Die typische
Darstellung wird unmöglich, sobald die beiden Invarianten
\[
\begin{aligned}
F &= (ap)^2\\
L &= (\Delta p)^2
\end{aligned}
\]
gleichzeitig identisch verschwinden; denn in diesem Falle verschwinden
auch alle Invarianten
\[
(pq),\ (pr),\ (ps),\ (qr),\ (qs),\ (rs),
\]
wie ein Blick auf die Relationen (VI) Nr.~\XR{302} lehrt, und demnach sind die
vier linearen Covarianten nicht mehr von einander unabhängig.

Das Verschwinden von $F$ und $L$ sagt aber nichts anderes aus, als dass
$f$ und $\Delta$ den gemeinsamen Factor $p$ besitzen. In diesem Falle muss
aber $\varphi$ den linearen Factor $p$ quadratisch enthalten. Denn
multipliciren wir
\weq{1}{(ap)\,\Delta_x - (\Delta p)\,a_x = (a\Delta)\,p_x}
mit
\weq{2}{a_y\,\Delta_x + \Delta_y\,a_x = 2\,(a_x\,\Delta_x)_y,}
so kommt:
\[
\bigl((ap)\,\Delta_x - (Ap)\,a_x\bigr)\,\bigl(a_y\,\Delta_x + \Delta_y\,a_x\bigr) = 2\,\bigl((a\Delta)\,a_x\,\Delta_x\bigr)_y\,p_x\,.
\]
Ersetzen wir aber hierin $y$ durch $p$, so erhalten wir
\[
(ap)^2\,\Delta_x^2 - (\Delta p)^2\,a_x^2 = 2\,p_x\,(\Theta,\ p).
\]
Die linke Seite ist null wegen $F = L = 0$; also ist auch
\[
(\Theta,\ p) = (\alpha p)^2\,\alpha_x = 0,
\]
d.\,h. $\varphi$ besitzt den Factor $p$ im zweiten Grade.

Ebenso findet man umgekehrt, dass, wenn $\varphi$ einen linearen Factor
von $f$ quadratisch besitzt, $F$ und $L$ verschwinden müssen und sonach
$p$, $q$, $r$, $s$ einander proportional sind.

\Folio{329}$F$ und $L$ verschwinden auch, wenn $\Delta$ proportional $f$ ist, also
wenn $\Theta = 0$; dann kann aber überhaupt nicht mehr von einem simultanen
System von $f$ und $\varphi$ die Rede sein.

\Art{306}{306}{306. Resultante von f und φ}\textit{Resultante von f und $\varphi$.} Um die Resultante von $f$ und
$\varphi$ aufzustellen, benutzen wir die nämlichen Principien, wie wir sie
beim Aufsuchen der Discriminanten der Form fünfter und sechster Ordnung
verwendeten. Es möge $\lambda$ der gemeinsame Factor von $f$ und $\varphi$
sein. Diesen Factor besitzt alsdann insbesondere auch die erste
Ueberschiebung von $\varphi$ über $\lambda$. Sei $\mu$ der zweite lineare
Factor von $f$, $\nu$ der zweite von $(\varphi, \lambda)$, so können wir
unsere Bedingungen formuliren:
\[
a_x^2 = \lambda\mu, \quad \alpha_x^2(\alpha\lambda) = \lambda\nu.
\]
Versuchen wir auf Grund dieser Annahmen die Invarianten des Systemes zu
berechnen, so wird sich zwischen denselben eine Relation ergeben, die
gemäss der Voraussetzung und nach dem Grade in den Coefficienten nur die
Resultante von $f$ und $\varphi$ sein kann.

Wir berechnen zunächst die Invariante $F = (ap)^2$. Die Form $p$ war
dargestellt durch:
\[
\begin{aligned}
p &= (\alpha a)^2 \alpha_x, \quad \text{oder weil } a_x^2 = \lambda\mu,\\
p &= (\alpha\lambda)(\alpha\mu)\alpha_x = ((\alpha\lambda)\alpha_x^2, \mu) = (\lambda\nu, \mu).
\end{aligned}
\]
Nun ist:
\[
(\lambda\nu, \mu) = \frac{1}{2}\nu(\lambda\mu) + \frac{1}{2}\lambda(\nu\mu).
\]
Da aber
\[
\nu(\lambda\mu) = (\nu\mu)\lambda + (\lambda\nu)\mu,
\]
so kommt:
\[
(\lambda\nu, \mu) = \lambda(\nu\mu) + \frac{1}{2}\mu(\lambda\nu) = p.
\]
Bilden wir somit die zweite Ueberschiebung $(ap)^2 = F$, so erhalten wir
\[
F = \left(a_x^2, \ \lambda^2(\nu\mu)^2 + \lambda\cdot\mu(\nu\mu)(\lambda\nu) + \frac{1}{4}\mu^2(\lambda\nu^2)\right)^2,
\]
oder weil $a_x^2 = \lambda\cdot\mu$, und demnach das erste und dritte
Ueberschiebungsglied gleich null, so wird:
\weq{1}{F = (a_x^2, \ b_x^2(\nu\mu)(\lambda\nu))^2 = (\nu\mu)(\lambda\nu)\cdot A_{ff}.}
Berechnen wir sodann die simultane Invariante $A_{f\Delta}$, so findet man:
\[
A_{f\Delta} = (\Delta\lambda)(\Delta\mu) = (\alpha\beta)^2(\beta\lambda)(\alpha\mu).
\]
Der Ausdruck rechts ist nichts anderes als die zweite Ueberschiebung
\[
((\beta\lambda)\beta_x^2, \ (\alpha\mu)\alpha_x^2)^2 = (\lambda\nu, \ (\alpha\mu)\alpha_x^2)^2 = (\alpha\lambda)(\alpha\nu)(\alpha\mu).
\]

\Folio{330}Nun ist aber:
\[
(\alpha\lambda)(\alpha\nu)(\alpha\mu) = ((\alpha\lambda)\alpha_x^2, \ \mu\nu)^2 = (\lambda\nu, \ \mu\nu) = \frac{1}{2}(\nu\mu)(\lambda\nu),
\]
somit:
\weq{2}{2A_{f\Delta} = (\nu\mu)(\lambda\nu).}
Setzen wir den Werth von $(\nu\mu)(\lambda\nu)$ in die Relation (1) ein, so
kommt:
\[
F - 2A_{f\Delta}\cdot A_{ff} = 0.
\]

Diese Relation besteht also unter der Voraussetzung, dass $f$ und $\varphi$
einen gemeinsamen Factor haben. Sie ist überdies vom Grade $2 + 3 = 5$ in
den Coefficienten, und ihre linke Seite darf somit als Resultante von $f$
und $\varphi$ betrachtet werden.

\SecMark{Das simultane System zweier cubischer Formen}\GSec{32}{Das simultane System zweier cubischer Formen.}

\Art{307}{307}{307. Erste Formulirung der Aufgabe}\textit{Erste Formulirung der Aufgabe.} Das vollständige System einer
cubischen Form besteht aus den vier Formen:
\[
a_x^3 = f, \quad (f,f)^2 = \Delta, \quad (f,\Delta) = Q, \quad (\Delta,\Delta)^2 = A_{\Delta\Delta}.
\]

Es sei $\varphi$ eine zweite cubische Form; die Formen ihres vollen
Systemes wollen wir bezeichnen mit
\[
\alpha_x^3 = \varphi, \quad (\varphi,\varphi)^2 = \nabla, \quad (\varphi,\nabla) = K, \quad (\nabla,\nabla)^2 = A_{\nabla\nabla}.
\]

Wir stellen uns die Aufgabe, das simultane System der beiden Formen $f$ und
$\varphi$ zu ermitteln. Nach den allgemeinen Sätzen, § 38, erhalten wir
dasselbe, wenn wir die beiden Producte
\[
\begin{aligned}
U &= f^{\lambda_1}\cdot Q^{\lambda_2}\cdot \Delta^{\lambda_3}\\
V &= \varphi^{\mu_1}\cdot K^{\mu_2}\cdot \nabla^{\mu_3}
\end{aligned}
\]
über einander schieben, d.\,h. also mit einander multipliciren und das
Product $U\cdot V$ auf alle möglichen Arten in bekannter Weise falten.
Enthält eine solche Ueberschiebung
\[
F = (U,V)^{\varrho} = (f^{\lambda_1}\cdot Q^{\lambda_2}\cdot \Delta^{\lambda_3}, \ \varphi^{\mu_1}\cdot K^{\mu_2}\cdot \nabla^{\mu_3})^{\varrho}
\]
kein zerfallendes Glied, so liefert sie eine Form des Systemes.

\Art{308}{308}{308. Reduction der Aufgabe}\textit{Reduction der Aufgabe.} Die Zahl der zu faltenden Producte
$U\cdot V$ lässt sich von vornherein reduciren, insofern sich bis auf
wenige Ausnahmen leicht erkennen lässt, welche derselben auf
Ueberschiebungen mit zerfallenden Gliedern führen.

Erstens: Producte, welche höhere als die zweite Potenz von $\Delta$ resp.
$\nabla$ enthalten, bleiben unberücksichtigt, wegen der bekannten Relation:
\[
\Delta^3 + 2Q^2 + A_{\Delta\Delta}f^2 = 0.
\]

Zweitens: Enthält $U$ eine Form $\Delta$ und gleichzeitig $V$ eine Form
$\nabla$, so sind höhere Faltungen als die zweite ausgeschlossen, da stets
Glieder mit dem Factor $A_{\Delta\nabla} = (\Delta,\nabla)^2$ gebildet
werden können.

\Folio{331}Drittens: Bei Ueberschiebungen, welche den Grad 3 übersteigen, kann $U$ nur
Einen Factor $f$ oder $Q$, und $V$ nur Einen Factor $\varphi$ oder $K$
enthalten, da diese Formen von gleichem Grade sind und somit stets Glieder
auftreten würden, welche die dritten Ueberschiebungen $(f,\varphi)^3$,
$(f,K)^3$, $(\varphi,Q)^3$ zum Factor haben. Bei niedrigeren
Ueberschiebungen ist aber ohnehin der Fall ausgeschlossen, dass $U$ oder
$V$ aus mehr als aus einem Factor besteht, wenn dieser dritten Grades ist.

Viertens: Ueberschiebungen einer Potenz von $f$, oder $Q$, über eine Potenz
von $\nabla$, bleiben unberücksichtigt, da schon $(f^2,\nabla^2)^4$, oder
$(Q^2,\nabla^2)^4$ Glieder enthalten, welche Producte früherer
Ueberschiebungen sind, nämlich: $(f,\nabla)^2\cdot(f,\nabla)^2$ oder
$(Q,\nabla)^2\cdot(Q,\nabla)^2$.

Von allen Producten $U\cdot V$ sind also nur jene zu falten, in welchen
\begin{enumerate}
\item[1)] sowohl $U$ als $V$ nur \gesperrt{eine} Form enthält,
\item[2)] $U$ (oder $V$) eine Form, $V$ (oder $U$) eine zweite Potenz von $\nabla$ (resp. $\Delta$).
\end{enumerate}

\Art{309}{309}{309. Aufstellung der einzelnen Formen}\textit{Aufstellung der einzelnen Formen.} Wir bilden nun die
einzelnen Ueberschiebungen:
\GTag{1)}{U = f, \quad V = \varphi.}
Ihre Ueberschiebung liefert drei Formen:
\begin{gather*}
(f,\varphi) = \vartheta, \quad (f,\varphi)^2 = \Theta, \quad (f,\varphi)^3 = J.\\
U = f, \quad V = \nabla, \quad \text{oder} \quad U = \Delta, \quad V = \varphi. \tag*{2)}
\end{gather*}

Wir erhalten sechs Formen:
\begin{gather*}
\begin{aligned}
&(f,\nabla), \ (f,\nabla)^2, \ (f,\nabla^2)^3\\
&(\varphi,\Delta), \ (\varphi,\Delta)^2, \ (\varphi,\nabla^2)^3.
\end{aligned}\\
U = \Delta, \quad V = \nabla. \tag*{3)}
\end{gather*}

Es entstehen die zwei Formen:
\begin{gather*}
(\Delta,\nabla) \quad \text{und} \quad (\Delta,\nabla)^2.\\
U = Q \quad \text{und} \quad V \tag*{4)}
\end{gather*}
sei irgend eine Form des zweiten Systems. Als erste Ueberschiebungen
treten die Formen auf:
\[
(Q,\varphi), \ (Q,\nabla); \ (Q,K),
\]
und entsprechend
\[
(K,f), \ (Q,\Delta);
\]
sie sind als Functionaldeterminanten von Functionaldeterminanten
reducibel.

Als zweite Ueberschiebungen erhält man:
\[
\begin{aligned}
&(Q,\varphi)^2, \ (Q,\nabla)^2, \ (Q,K)^2\\
&(K,f)^2, \ (Q,\Delta)^2.
\end{aligned}
\]

\Folio{332}Von diesen ist $(Q,K)^2$ reducibel; denn falten wir das Product
\[
a_x^2\Delta_x(a\Delta)\cdot \alpha_x^2\nabla_x(\alpha\nabla)
\]
zweimal, und bilden insbesondere das Glied
\[
G = a_x\alpha_x(a\nabla)(\alpha\nabla)(a\Delta)(\alpha\Delta),
\]
so lässt sich auf dasselbe der Productsatz unmittelbar anwenden und man
findet
\[
\begin{aligned}
G &= \alpha_x\alpha_x(a\nabla)(\alpha\nabla)(a\Delta)(\alpha\Delta)\\
&= \frac{1}{2}a_x\alpha_x\{(\nabla\alpha)^2(\Delta a)^2 + (\nabla a)^2(\Delta\alpha)^2 - (\nabla\Delta)^2(a\alpha)^2\}.
\end{aligned}
\]

Das erste Glied rechts ist wegen $(\Delta a)^2$ oder $(\nabla\alpha)^2$
null. [Vergl. Nr.~\XR{145}, (I).] Das zweite ist $(f,\nabla)^2\cdot(\varphi,\Delta)^2$,
das dritte $(\nabla,\Delta)^2\cdot(f,\varphi)^2$. Es ist somit das Glied
$G$ reducibel, folglich $(Q,K)^2$ selbst.

Als dritte Ueberschiebungen erhält man endlich:
\[
\begin{aligned}
&(Q,\varphi)^3, \ (Q,f)^3, \ (Q,K)^3\\
&(Q,\nabla^2)^3, \ (K,\nabla^2)^3.
\end{aligned}
\]

Von diesen Ueberschiebungen sind die beiden letzten reducibel. Es ist nur
nöthig, dies von $(K,\Delta^2)^3$ zu zeigen; für die Form $(Q,\nabla^2)^3$
folgt die Reducibilität aus der entsprechenden Bedeutung der Formen $Q$
und $\nabla$. Die dritte Polare von $K$ ist:
\[
K_{y^3} = (\alpha\nabla)\alpha_y^2\nabla_y,
\]
ferner die dritte Polare von $\Delta_x^4$
\[
\Delta_{y^3}^2 = \Delta_{y^2}\Delta_{1y}\Delta_{1x}.
\]

Indem wir das Product
\[
(\alpha\nabla)\alpha_y^2\nabla_y\cdot \Delta_{y^2}\Delta_{1y}\Delta_{1x}
\]
auf alle möglichen Arten dreimal falten, erhalten wir die Ueberschiebung
\[
(K,\Delta^2)^3 = \frac{1}{3}(\alpha\nabla)(\alpha\Delta)^2(\nabla\Delta_1)\Delta_{1x} + \frac{2}{3}(\alpha\nabla)(\alpha\Delta_1)(\nabla\Delta)(\alpha\Delta).
\]

Die Differenz dieser beiden Glieder ist aber null, da sie den Factor
$(\alpha\nabla)^2$ enthält (vergl. Nr.~\XR{145}), folglich sind beide einander
gleich, und wir erhalten:
\[
(K,\Delta^2)^3 = (\alpha\nabla)(\alpha\Delta)^2(\nabla\Delta_1)\Delta_{1x}.
\]

Ersetzen wir hier $\Delta_1$ durch $(ab)^2a_xb_x$, so kommt:
\[
\begin{aligned}
(K,\Delta^2)^3 &= (ab)^2(\alpha\Delta)^2(\alpha\nabla)(\nabla a)b_x\\
&= (\alpha\nabla)(\nabla a)b_x\{(b\Delta)(a\alpha) - (a\Delta)(b\alpha)\}^2.
\end{aligned}
\]

Entwickelt man rechts nach dem binomischen Lehrsatz, so ist das erste und
letzte Glied null wegen des Factors $(b\Delta)^2$. Es reducirt sich also:
\[
\FolioM{333}\begin{aligned}
(K, \Delta^2)^3 &= -2(\alpha\nabla)(\nabla a)(a\alpha)(b\alpha)(a\Delta)(b\Delta)b_x\\
&= -2(\alpha\nabla)(a\Delta)(b\Delta)(a\alpha)b_x\{(\nabla b)(a\alpha)-(ab)(\nabla\alpha)\}\\
&= -2(a\alpha)^2(\alpha\nabla)(\nabla b)(a\Delta)(b\Delta)b_x.
\end{aligned}
\]

Da rechts der Klammerfactor $(a\alpha)^2$ auftritt, so suchen wir diesen
Ausdruck mittelst der Reihenentwicklung
\[
(a\alpha)^2 a_y\alpha_x = \Theta_x\Theta_y + \frac{1}{2}J(yx)
\]
umzuformen. Ersetzt man nämlich in ihr $y$ durch $\Delta$, $x$ durch $\nabla$,
so kommt:
\[
(a\alpha)^2(a\Delta)(\alpha\nabla) = (\Theta\nabla)(\Theta\Delta) + \frac{1}{2}J(\Delta\nabla).
\]

Tragen wir dies in $(K, \Delta^2)^3$ ein, so erhalten wir:
\[
\begin{aligned}
(K, \Delta^2)^3 &= -2b_x(b\Delta)(\nabla b)\{(\Theta\nabla)(\Theta\Delta)+\frac{1}{2}J(\Delta\nabla)\}\\
&= +2b_x(b\Delta)(\Theta\Delta)(b\nabla)(\Theta\nabla) + J(\Delta\nabla)(b\Delta)(b\nabla)b_x.
\end{aligned}
\]

Für das erste Glied liefert der Productsatz:
\[
(b\Delta)(\Theta\Delta)(b\nabla)(\Theta\nabla) = \frac{1}{2}\{(b\Delta)^2(\Theta\nabla)^2+(\Theta\Delta)^2(b\nabla)^2-(\Delta\nabla)^2(b\Theta)^2\}.
\]

Das erste Glied in dieser Summe ist null wegen $(b\Delta)^2$. Man erhält
also:
\[
(K, \Delta^2)^3 = (\Theta, \Delta)^2\cdot(f, \nabla)^2 - (\Delta, \nabla)^2\cdot(f, (f, \varphi))^2 + J\cdot(f, (\Delta, \nabla))^2.
\]

Die beiden Covarianten $(K\Delta^2)^3$ und $(Q\nabla^2)^3$ sind somit
reducibel und das ganze Formensystem der zwei cubischen Formen $f$ und
$\varphi$ besteht also aus 26 Formen.

Eine biquadratische:
\[
(f, \varphi) = (a\alpha)a_x^2\alpha_x^2 = \vartheta.
\]

Sechs cubische:
\[
f,\ \varphi,\ Q,\ K,\ (f, \nabla),\ (\varphi, \Delta).
\]

Sechs quadratische:
\[
\Delta,\ \nabla,\ (f, \varphi)^2 = \Theta,\ (\Delta, \nabla),\ (Q, \varphi)^2,\ (K, f)^2.
\]

Sechs lineare:
\[
(f, \nabla)^2,\ (\varphi, \Delta)^2,\ (f, \nabla^2)^3,\ (\varphi, \Delta^2)^3,\ (Q, \nabla)^2,\ (K, \Delta)^2.
\]

Sieben Invarianten:
\[
A_{\Delta\Delta},\ A_{\nabla\nabla},\ A_{\Delta\nabla},\ (f, \varphi)^3 = J,\ (Q, K)^3,\ (Q, \varphi)^3,\ (Q, f)^3.
\]
Von den linearen Formen erhalten zwei eine besondere Bezeichnung.
Wir setzen
\[
\begin{aligned}
(f, \nabla)^2 &= (a\nabla)^2a_x = \pi_x = \pi\\
(\varphi, \Delta)^2 &= (\alpha\Delta)^2\alpha_x = p_x = p.
\end{aligned}
\]

\NextFolio{334}\Art{310}{310}{310. Exposition der folgenden Aufgaben}\textit{Exposition der folgenden Aufgaben.} Nachdem wir im
Vorhergehenden die Formen ermittelt haben, aus denen das vollständige
System von $f$ und $\varphi$ bestehen muss, wird unser nächstes Ziel nach
den Beziehungen und Relationen gerichtet sein, welche, sei es zwischen
den Formen des Systemes selbst, sei es zwischen deren Ueberschiebungen
bestehen. Die allgemeinen Wege, welche dazu führen, sowie die hiebei
sich einstellende Nothwendigkeit der Einführung neuer gleich
berechtigter Formen an Stelle alter Formen, haben wir wiederholt an
den geeigneten Stellen klar gelegt. Wir greifen hier indes der
systematischen Methode vor, indem wir uns zunächst, in Folge der
Wichtigkeit der sich hiebei einstellenden Resultate, mit den linearen
Covarianten $p$ und $\pi$ beschäftigen, deren erste Ueberschiebung über
$f$ und $\varphi$ sowohl, als deren Quadrate wir vor allem berechnen
wollen. Hiebei ist es, wie überhaupt bei allen kommenden
Untersuchungen, stets hinreichend, die Berechnungen für eine je zweier
gleich berechtigter Formen $(f, p)$ und $(\varphi, \pi)$, oder $(f, \pi)$
und $(\varphi, p)$, oder $p^2$ und $\pi^2$ durchzuführen, da die
Resultate für die andere der beiden Formen einfach durch Vertauschung
von $a$ mit $\alpha$ gewonnen werden.

\Art{311}{311}{311. Die ersten Ueberschiebungen von f und φ über p und π}\textit{Die ersten Ueberschiebungen von $f$ und $\varphi$ über $p$
und $\pi$.} Die erste Ueberschiebung von $f$ über $p$ ist dargestellt
durch:
\[
(f, p) = a_x^2(a\alpha)(\alpha\Delta)^2.
\]

Subtrahiren wir auf der rechten Seite die Grösse
\[
0 = (a\alpha)(a\Delta)^2\alpha_x^2,
\]
so erhalten wir
\[
\begin{aligned}
(f, p) &= (a\alpha)\{a_x^2(\alpha\Delta)^2 - \alpha_x^2(a\Delta)^2\}\\
&= (a\alpha)\{a_x(\alpha\Delta) + \alpha_x(a\Delta\}\,\{a_x(a\Delta) - \alpha_x(a\Delta)\}.
\end{aligned}
\]

Der letzte Factor rechts ist aber gleich $-(a\alpha)\Delta_x$ gemäss dem
Identitätssatze. Folglich ist:
\[
(f, p) = -(a\alpha)^2\Delta_x\{a_x(\alpha\Delta) + \alpha_x(a\Delta)\},
\]
oder:
\weq{1}{(f, p) = -2\big((a\alpha)\big)^2a_x\alpha_x, \Delta\big) = -2(\Theta, \Delta).}
Also ebenso:
\weq{2}{(\varphi, \pi) = -2(\Theta, \nabla).}
Es ist ferner:
\[
(f, \pi) = a_x^2(ab)(b\nabla)^2.
\]

Vertauscht man wegen des Factors $(ab)$ das Symbol $a$ mit $b$ und
nimmt die halbe Summe, so kommt:
\[
\begin{aligned}
(f, \pi) &= \frac{1}{2}(ab)\{a_x^2(b\nabla)^2 - b_x^2(a\nabla)^2\}\\
&= -\frac{1}{2}(ab)^2\nabla_x\{a_x(b\nabla) + b_x(a\nabla)\},
\end{aligned}
\]
\Folio{335}oder:
\weq{3}{(f, \pi) = -\big((ab)^2a_xb_x, \nabla\big) = -(\Delta, \nabla).}
Also auch:
\weq{4}{(\varphi, p) = -(\nabla, \Delta).}

Diese beiden Ueberschiebungen sind also bis aufs Vorzeichen einander
gleich, und man gewinnt daher aus (3) und (4) die
\gesperrt{Fundamentalrelation}:
\weq{5}{(f, \pi) + (\varphi, p) = 0.}

\Art{312}{312}{312. Eine Untersuchung über die Fundamentalrelation (f, π)+(φ, p)=0}\textit{Eine Untersuchung über die Fundamentalrelation
$(f, \pi)+(\varphi, p)=0$.} Ehe wir dazu übergehen, die Quadrate von $p$
und $\pi$ zu berechnen, wollen wir uns die Frage vorlegen, ob nicht die
Formen $p$ und $\pi$ bereits durch die Relation
\weq{1}{(f, \pi) + (\varphi, p) = 0}
vollständig definirt sind. Die zu stellende Frage können wir in der
Form aussprechen: Für welche Werthe von $y$ und $z$ wird die Summe der
beiden Polaren
\[
f_y + \varphi_z
\]
identisch null? So lange $f$ und $\varphi$ Formen beliebiger Ordnung
sind, wird es nicht möglich sein, wenn nicht anderweitige Bedingungen
stattfinden, solche Werthe zu bestimmen. Nur in dem Falle, wo $f$ und
$\varphi$ quadratische Formen, giebt es unendlich viele Werthe. Bei
Formen dritter Ordnung findet man nur ein einziges Werthsystem, bei
biquadratischen überhaupt keines, wenn nicht eine bestimmte simultane
Invariante verschwindet. Dies lehrt schon eine einfache
Constantenabzählung.

Wenn wir nun hier für cubische Formen die Frage beantworten wollen, so
verlangt zunächst die Identität:
\[
f_y + \varphi_z = 0,
\]
da sie unabhängig von $x$ erfüllt sein soll, dass die Coefficienten
von $x_1^2, 2x_1x_2, x_2^2$ für sich allein verschwinden. Das liefert
drei Gleichungen ersten Grades für die Verhältnisse der vier Grössen
$y_1\ y_2\ z_1\ z_2$, nämlich:
\[
\begin{aligned}
\bar a_0y_1 + \bar a_1y_2 + \bar\alpha_0z_1 + \bar\alpha_1z_2 &= 0\\
\bar a_1y_1 + \bar a_2y_2 + \bar\alpha_1z_1 + \bar\alpha_2z_2 &= 0\\
\bar a_2y_1 + \bar a_3y_2 + \bar\alpha_2z_1 + \bar\alpha_3z_2 &= 0.
\end{aligned}
\]

Gemäss der Theorie der Auflösung linearer Gleichungen (vergl. Bd. I,
Nr.~111) sind also die Werthe von $y_1\ y_2\ z_1\ z_2$ proportional den
einzelnen Determinanten der Matrix
\[
V = \begin{vmatrix} \bar a_0 & \bar a_1 & \bar\alpha_0 & \bar\alpha_1 \\ \bar a_1 & \bar a_2 & \bar\alpha_1 & \bar\alpha_2 \\ \bar a_2 & \bar a_3 & \bar\alpha_2 & \bar\alpha_3 \end{vmatrix}.
\]
\Folio{336}Es ist:
\[
\varrho y_1 = \begin{vmatrix} \bar a_1 & \bar\alpha_0 & \bar\alpha_1 \\ \bar a_2 & \bar\alpha_1 & \bar\alpha_2 \\ \bar a_3 & \bar\alpha_2 & \bar\alpha_3 \end{vmatrix} = \begin{vmatrix} a_1^2a_2 & \alpha_1^3 & \beta_1^2\beta_2 \\ a_1a_2^2 & \alpha_1^2\alpha_2 & \beta_1\beta_2^2 \\ a_2^3 & \alpha_1\alpha_2^2 & \beta_2^3 \end{vmatrix} = a_2\alpha_1\beta_2(a\alpha)(a\beta)(\alpha\beta).
\]

Vertauscht man rechts $\alpha$ mit $\beta$ und nimmt die halbe Summe,
so kommt:
\[
\varrho y_1 = \frac{1}{2}a_2(\alpha\beta)^2(a\alpha)(a\beta)
\]
oder:
\[
\varrho y_1 = \frac{1}{2}a_2(a\nabla)^2 = \frac{1}{2}\bar\pi_2.
\]
Ebenso:
\[
\begin{aligned}
\varrho y_2 &= -\frac{1}{2}a_1(a\nabla)^2 = -\frac{1}{2}\bar\pi_1\\
\varrho z_1 &= \frac{1}{2}\alpha_2(\alpha\Delta)^2 = \frac{1}{2}\bar p_2\\
\varrho z_2 &= -\frac{1}{2}\alpha_1(\alpha\Delta)^2 = -\frac{1}{2}\bar p_1.
\end{aligned}
\]

Man erkennt, $p$ und $\pi$ sind die einzigen Werthe, für welche die
Identität (1) besteht, und sie sind demnach durch sie vollständig
definirt.

Bei quadratischen Formen wäre die Matrix $V$ nur zweizeilig gewesen;
zwei lineare homogene Gleichungen mit vier Unbekannten werden aber
durch unendlich viele Werthe befriedigt; bei biquadratischen
Gleichungen aber wäre die Matrix $V$ vierzeilig gewesen, und die
Bedingung, dass vier lineare homogene Gleichungen mit vier Unbekannten
durch ein bestimmtes Werthsystem derselben befriedigt werden können,
ist gerade durch das Verschwinden dieser Determinante $V$ ausgedrückt.

\Art{313}{313}{313. Berechnung von p\^{}2 und π\^{}2}\textit{Berechnung von $p^2$ und $\pi^2$.} Unsere nächste Aufgabe
ist, $p^2$ als lineare Function quadratischer Covarianten
darzustellen. Es war
\[
p = (\beta\Delta)^2\beta_x = (\alpha\Delta)^2\alpha_x.
\]
Führen wir für $\Delta$ seinen Werth $(ab)^2a_xb_x$ ein, so wird:
\[
p = (ab)^2(a\beta)(b\beta)\beta_x.
\]
Multipliciren wir die beiden so erhaltenen Werthe für $p$, so kommt:
\[
p^2 = (\alpha\Delta)^2\alpha_x(ab)^2(a\beta)(b\beta)\beta_x.
\]

Hierin fordern die beiden quadratischen Klammerfactoren zur Benutzung
der Identität auf:
\[
(\alpha\Delta)^2(ab)^2 = \{(a\alpha)(b\Delta) - (b\alpha)(a\Delta)\}^2.
\]

Wegen der rechts auftretenden Factoren $(b\Delta)^2$, $(a\Delta)^2$
reducirt sich also der Werth von $p^2$ nach Einführung dieses Werthes
von
\Folio{337}$(a\Delta)^2(ab)^2$ auf:
\[
p^2 = -2(a\alpha)(b\alpha)(a\beta)(b\beta)(a\Delta)(b\Delta)\alpha_x\beta_x.
\]
Diesen Ausdruck wird man wegen der vier ersten Factoren mit Hilfe des Productsatzes umformen. Man erhält:
\[
p^2 = -(a\Delta)(b\Delta)\alpha_x\beta_x\left\{(a\alpha)^2(b\beta)^2+(a\beta)^2(b\alpha)^2-(ab)^2(\alpha\beta)^2\right\}.
\]
Die beiden ersten Glieder rechts gehen durch Vertauschung von $a$ mit $b$ in einander über, sind also einander gleich; daher:
\weq{6}{p^2 = (ab)^2(\alpha\beta)^2(a\Delta)(b\Delta)\alpha_x\beta_x - 2(a\alpha)^2(b\beta)^2(a\Delta)(b\Delta)\alpha_x\beta_x.}
Der erste Term rechts ist nichts anderes als das Product
\weq{7}{(ab)^2(a\Delta)(b\Delta)(\alpha\beta)^2\alpha_x\beta_x = A_{\Delta\Delta}\cdot \nabla.}
Um den zweiten Term umzuformen, benutzen wir wegen des Factors $(a\alpha)^2$ die Reihenentwicklung:
\weq{8}{(a\alpha)^2 a_y \alpha_x = \Theta_x\Theta_y + \frac{1}{2}J(yx).}

Denken wir uns in ihr $y$ durch $\Delta$ ersetzt und alsdann den Werth von $(a\alpha)^2(a\Delta)\alpha_x$ in den zweiten Term (6) eingetragen, so wird derselbe:
\[
-2(a\alpha)^2(a\Delta)\alpha_x\cdot(b\beta)^2(b\Delta)\beta_x = -2(b\beta)^2(b\Delta)\beta_x\left\{\Theta_x(\Theta\Delta)+\frac{1}{2}J\Delta_x\right\}.
\]

Transformiren wir die Factoren vor der Klammer nochmals durch dieselbe Reihenentwicklung (8), so kommt:
\weq{9}{\begin{aligned}
&-2(a\alpha)^2(a\Delta)\alpha_x\cdot(b\beta)^2(b\Delta)\beta_x\\
&= -2\Theta_x(\Theta\Delta)\cdot\left\{\Theta'_x(\Theta'\Delta)+\frac{1}{2}J\Delta_x\right\} - J\Delta_x\left\{\Theta_x(\Theta\Delta)+\frac{1}{2}J\Delta_x\right\}\\
&= -2(\Theta\Delta)\Theta_x(\Theta'\Delta)\Theta'_x - 2J\Delta_x(\Theta\Delta)\Theta_x - \frac{J^2}{2}\Delta\\
&= -2(\Theta\Delta)(\Theta'\Delta)\Theta_x\Theta'_x - 2J(\Theta,\Delta) - \frac{J^2}{2}\Delta.
\end{aligned}}

Das erste Glied rechts ist aber nach dem Productsatze:
\weq{10}{\begin{aligned}
2(\Theta\Delta)(\Theta'\Delta)\Theta_x\Theta'_x &= \left\{(\Theta\Delta)^2\Theta' + (\Theta'\Delta)^2\Theta - (\Theta\Theta')^2\Delta\right\}\\
&= 2A_{\Theta\Delta}\cdot\Theta - A_{\Theta\Theta}\cdot\Delta.
\end{aligned}}

Es wird also, wenn wir die in (7), (9) und (10) berechneten Werthe in (6) eintragen und überdies $-2(\Theta,\Delta)$ durch $(f,p)$ ersetzen [vergl. Nr.~\XR{310}, (1)]
\weq{11}{p^2 = A_{\Delta\Delta}\nabla - 2A_{\Theta\Delta}\Theta + \left(A_{\Theta\Theta}-\frac{J^2}{2}\right)\Delta + J(f,p),}
und demgemäss, da $J$ bei Vertauschung von $a$ mit $\alpha$ das Zeichen wechselt:
\weq{12}{\pi^2 = A_{\nabla\nabla}\Delta - 2A_{\Theta\nabla}\Theta + \left(A_{\Theta\Theta}-\frac{J^2}{2}\right)\nabla - J(\varphi,\pi).}

\NextFolio{338}\Art{314}{314}{314. Exposition der folgenden Aufgaben}\textit{Exposition der folgenden Aufgaben.} Die vorausgegangenen Abschnitte dienten dazu, uns über einige Eigenschaften jener beiden linearen Covarianten $p$ und $\pi$ zu instruiren, die im ganzen System eine so hervorragende Rolle spielen. Wir können nun wiederum zu einer systematischen Methode zurückkehren, die uns über die Beziehungen der Formen des Systemes Aufschluss verschaffen soll. Indem wir diese Relationen zu ermitteln streben, werden wir uns gleichzeitig veranlasst sehen, gewisse Ueberschiebungen des Systemes durch ein geeignetes ihrer Glieder zu ersetzen. Wir beginnen damit, die Ueberschiebungen der einzelnen Covariantengruppen des Systemes der Reihe nach zu studiren, so weit sie für uns Interesse haben. Daran schliessen sich die Untersuchungen über die Relationen zwischen den Invarianten des Systemes, deren nothwendig zwei existiren müssen, da zwei cubische Formen nur $8-3=5$ unabhängige Constante besitzen, während doch 7 Invarianten im Systeme auftraten.

\Art{315}{315}{315. Die biquadratische Covariante ϑ}\textit{Die biquadratische Covariante $\vartheta$.} Die einzige Form vierter Ordnung, die im simultanen System von $f$ und $\varphi$ auftritt, ist die schiefe Covariante: $\vartheta = (f,\varphi) = (a\alpha)a_x^2\alpha_x^2$.

Von den Ueberschiebungen dieser Form über andere besprechen wir hier vier, die ein allgemeineres Interesse haben, nämlich die dritte Ueberschiebung über $f$ und $\varphi$, die erste über $p$ und $\pi$. Es ist:
\[
\begin{aligned}
(\vartheta,f)^3 &= \left((a\alpha)a_x^2\alpha_x^2,\, b_x^3\right)^3 = \frac{1}{2}(a\alpha)\left\{(ab)^2(\alpha b)\alpha_x + (\alpha b)^2(ab)a_x\right\}\\
&= \frac{1}{2}(a\alpha)(ab)(\alpha b)\left\{(ab)\alpha_x + (\alpha b)a_x\right\}.
\end{aligned}
\]

Das letzte Glied $(\alpha b)a_x$ in der Klammer kann durch $\frac{1}{2}(ab)\alpha_x$ ersetzt werden, da die Identität besteht:
\[
(\alpha b)a_x + (a\alpha)b_x = (ab)\alpha_x
\]
und $(\alpha b)a_x$ hier mit $(a\alpha)b_x$ gleichbedeutend ist. Man erhält also:
\[
(\vartheta,f)^3 = \frac{3}{4}(a\alpha)(ab)^2(\alpha b)\alpha_x,
\]
oder, da $\Delta = (ab)^2a_xb_x$:
\weq{1}{(\vartheta,f)^3 = \frac{3}{4}(\Delta\alpha)(\alpha\Delta)\alpha_x = -\frac{3}{4}(\varphi,\Delta)^2 = -\frac{3}{4}p.}

Folglich auch, da $\vartheta$ durch Vertauschung von $a$ mit $\alpha$ sein Zeichen ändert:
\[
(\vartheta,\varphi)^3 = +\frac{3}{4}\pi.
\]

Zur Berechnung der ersten Ueberschiebung von $\vartheta$ über $p$ und $\pi$ gehen wir aus von der Fundamentalrelation Nr.~\XR{310}, (5)
\[
a_x^2(a\pi) + \alpha_x^2(\alpha p) = 0.
\]

\Folio{339}Schieben wir diese Relation einmal über $f$, so kommt:
\weq{2}{0 = (ab)(a\pi)a_xb_x^2 + (\alpha b)(\alpha p)\alpha_xb_x^2.}

Das zweite Glied geht aus der Reihe
\[
(a\alpha)a_x^2\alpha_x\alpha_y = \vartheta_y - \frac{1}{2}\Theta(yx)
\]
hervor, wenn wir in ihr $a$ durch $b$ und $y$ durch $p$ ersetzen; es folgt dann
\weq{3}{(\alpha b)(\alpha p)\alpha_xb_x^2 = -(\vartheta,p) + \frac{1}{2}\Theta p.}

Vertauschen wir im ersten Glied der Relation (2) $a$ mit $b$ und nehmen die halbe Summe, so erhalten wir:
\weq{4}{(ab)(a\pi)a_xb_x^2 = \frac{1}{2}(ab)a_xb_x\left\{(a\pi)b_x - (b\pi)a_x\right\} = \frac{1}{2}(ab)^2a_xb_x\cdot\pi.}

Tragen wir diese Werthe der beiden Glieder aus (3) und (4) in (2) ein, so erhalten wir:
\[
0 = \frac{\pi\Delta}{2} - (\vartheta,p) + \frac{1}{2}\Theta p,
\]
oder:
\weq{5}{(\vartheta,p) = \frac{1}{2}\left\{\Delta\pi + \Theta p\right\},}
und demgemäss:
\weq{6}{(\vartheta,\pi) = -\frac{1}{2}\left\{\nabla p + \Theta \pi\right\}.}

\Art{316}{316}{316. Die cubischen und quadratischen Covarianten}\textit{Die cubischen und quadratischen Covarianten.} Die Formen dritter Ordnung, welche das simultane System aufweist, wollen wir genau so beibehalten, wie sie der Faltungsprocess bei Aufstellung des Systemes geliefert hat. Es sind sechs an der Zahl:
\[
f,\ \varphi,\ Q,\ K,\ (f,\nabla),\ (\varphi,\Delta).
\]

Zu weitern Untersuchungen von Ueberschiebungen derselben über einander oder über andere Formen haben wir hier keine Veranlassung.

Von den sechs quadratischen Formen, die im Systeme auftreten, wollen wir drei durch andere ersetzen, nämlich die drei Formen $(\Delta,\nabla)$, $(Q,\varphi)^2$ und $(K,f)^2$. Die Gründe, die uns hiezu bewegen, sind rein praktischer Natur. Clebsch hatte dieselben ersetzt durch die drei Functionaldeterminanten der drei andern quadratischen Formen $\Delta$, $\nabla$, $\Theta$. Wir wollen an ihrer Stelle einführen: $(f,\pi)$, $(f,p)$, $(\varphi,\pi)$, also Ueberschiebungen über lineare Formen. Dass wir $(\Delta,\nabla)$ durch $(f,\pi)$ ersetzen können, geht aus Nr.~\XR{311}, (3) hervor.

Berechnet man ferner die zweite Ueberschiebung von $Q$ über $\varphi$, so findet man Folgendes. Die zweite Polare von $Q$ ist [vgl. Nr.~\XR{146}, (2)]:
\[
Q_xQ_y^2 = (a\Delta)a_y^2\Delta_x,
\]
\Folio{340}Ersetzen wir darin $y$ durch $\alpha$, und multipliciren mit $\alpha_x$, so kommt:
\[
(Q,\varphi)^2 = (a\Delta)(a\alpha)^2\Delta_x\alpha_x.
\]

Der Ausdruck rechts entsteht aber aus $(a\alpha)^2a_y\alpha_x$, wenn wir darin $y$ durch $\Delta$ ersetzen und mit $\Delta_x$ multipliciren. Wir erhalten [vergl. Nr.~\XR{313}, (8)] daher:
\[
(Q,\varphi)^2 = (\Theta,\Delta) + \frac{J}{2}\Delta,
\]
also wegen Nr.~\XR{311}, (1)
\weq{1}{(Q,\varphi)^2 = -\frac{1}{2}(f,p) + \frac{1}{2}J\Delta.}

Man darf also in der That $(Q,\varphi)^2$ durch $(f,p)$ ersetzen und demgemäss auch $(K,f)^2$ durch $(\varphi,\pi)$. Die sechs quadratischen Formen sind also:
\[
\Delta,\ \Theta,\ \nabla,\ (f,p),\ (\varphi,\pi),\ (f,\pi) = -(\varphi,p).
\]

\Art{317}{317}{317. Die sechs linearen Formen}\textit{Die sechs linearen Formen.} Von den sechs linearen Formen des Systemes behalten wir die beiden Formen $p$ und $\pi$ im Folgenden bei. Dagegen ersetzen wir die vier übrigen durch
\[
(\Delta,p),\ (\Delta,\pi),\ (\nabla,p),\ (\nabla,\pi).
\]

Dass dies gestattet ist, kann man leicht zeigen. Denn da die zweite Polare von $Q$, wie schon erwähnt, sich auf $(a\Delta)a_y^2\Delta_x$ reducirt, so wird
\[
(Q,\nabla)^2 = (a\Delta)(a\nabla)^2\Delta_x.
\]
Nun ist aber die lineare Form
\[
\pi_x = (a\nabla)^2a_x,
\]
also
\weq{1}{(Q,\nabla)^2 = \left((a\nabla)^2a_x,\, \Delta\right) = (\pi,\Delta)}
und ebenso
\weq{2}{(K,\Delta)^2 = \left((\alpha\Delta)^2\alpha_x,\, \nabla\right) = (p,\nabla).}
Man erhält ferner:
\[
(\varphi,\Delta^2)^3 = (\alpha\Delta)^2(\alpha\Delta_1)\Delta_{1x},
\]
oder, weil:
\begin{gather*}
(\alpha\Delta)^2\alpha_x = p,\\
(\varphi,\Delta^2)^3 = \left((\alpha\Delta)^2\alpha_x,\, \Delta_1\right) = (p,\Delta), \tag{3}
\end{gather*}
und ebenso
\weq{4}{(f,\nabla^2)^3 = \left((a\nabla)^2a_x,\, \nabla_1\right) = (\pi,\nabla).}

Die sechs linearen Covarianten des Systemes sind also:
\[
p,\ \pi,\ (\Delta,p),\ (\Delta,\pi),\ (\nabla,p),\ (\nabla,\pi).
\]

\Art{318}{318}{318. Weitere lineare Covarianten}\textit{Weitere lineare Covarianten.} Den eben besprochenen sechs Formen, insbesondere den beiden Ueberschiebungen von $f$ und $\varphi$ über
\Folio{341}$\nabla$, resp. $\Delta$, sehr nahe liegend sind auch die beiden Ueberschiebungen
von $f$ und $\varphi$ über die andere quadratische Form $\Theta$, nämlich
$(f, \Theta)^2$ und $(\varphi, \Theta)^2$. Wir erhalten:
\[
\begin{aligned}
(\Theta, f)^2 &= (a\alpha)^2(ab)(\alpha b)\,b_x\\
&= \frac{1}{2}\{(a\alpha)^2(ab)(\alpha b)\,b_x + (b\alpha)^2(ba)(\alpha a)\,a_x\}\\
&= \frac{1}{2}(a\alpha)(ab)(\alpha b)\{(a\alpha)\,b_x + (\alpha b)\,a_x\}\\
&= \frac{1}{2}(a\alpha)(ab)^2(\alpha b)\,\alpha_x = -\frac{1}{2}(a\alpha)(b\alpha)(ab)^2\alpha_x,
\end{aligned}
\]
oder, weil $(ab)^2a_xb_x = \Delta$ und nach Nr.~\XR{309}, $(\varphi, \Delta)^2 = p$,
\weq{1}{(f, \Theta)^2 = -\frac{1}{2}(\Delta, \varphi)^2 = -\frac{1}{2}\,p,}
also auch
\weq{2}{(\varphi, \Theta)^2 = -\frac{1}{2}(\nabla, f)^2 = -\frac{1}{2}\,\pi.}

Wir haben damit auch für die beiden wichtigen linearen Covarianten $p$ und
$\pi$ einen neuen Ausdruck gefunden.

Eine zweite Reihe einfach zu berechnender verwandter linearer Covarianten
ergiebt sich aus den Ueberschiebungen von $f$ und $\varphi$ über Producte
und Potenzen von $p$ und $\pi$, also die Covarianten:
\[
(f, p^2)^2, \ (f, p\pi)^2, \ (f, \pi^2)^2; \quad (\varphi, p^2), \ (\varphi, p\pi)^2, \ (\varphi, \pi^2)^2.
\]

Da wir die Werthe von $p^2$ und $\pi^2$ bereits als lineare Functionen
quadratischer Formen ermittelt haben, so hat die Berechnung dieser
Covarianten keine weitere Schwierigkeit. Wir schieben die Relation
\[
p^2 = A_{\Delta\Delta}\,\nabla- 2A_{\Theta\Delta}\,\Theta + \left(A_{\Theta\Theta} - \frac{J^2}{2}\right)\Delta + J(f, p)
\]
zweimal über $f$ und erhalten:
\[
\begin{aligned}
(f, p^2)^2 = (ap)^2a_x &= A_{\Delta\Delta}(f,\nabla)^2 - 2A_{\Theta\Delta}(f,\Theta)^2 + \left(A_{\Theta\Theta} - \frac{J^2}{2}\right)(f,\Delta)^2\\
&\quad + J(f, (ap)a_x^2)^2\\
&= A_{\Delta\Delta}\pi + A_{\Theta\Delta}p + J(ab)^2(ap)b_x,
\end{aligned}
\]
weil ja die Ueberschiebung $(f, \Delta)^2 = 0$ ist. Es ist aber
\[
(ab)^2(ap)b_x = (\Delta, p),
\]
somit
\weq{3}{(f, p^2)^2 = A_{\Delta\Delta}\pi + A_{\Theta\Delta}p + J(\Delta, p),}
und ebenso
\weq{4}{(\varphi, \pi^2)^2 = A_{\nabla\nabla}p + A_{\Theta \nabla}\pi - J(\nabla, \pi).}

Ferner ergiebt sich:
\[
\begin{aligned}
(\varphi, p^2)^2 = (\alpha p)^2\alpha_x &= A_{\Delta\Delta}(\varphi,\nabla)^2 - 2A_{\Theta\Delta}(\varphi,\Theta)^2 + \left(A_{\Theta\Theta} - \frac{J^2}{2}\right)(\varphi,\Delta)^2\\
&\quad + J(\varphi, (ap)a_x^2)^2.
\end{aligned}
\]

\Folio{342}In dieser Relation ist einestheils $(\varphi, \nabla)^2 = 0$, und anderntheils:
\[
\begin{aligned}
(\varphi, (ap)a_x^2)^2 = (ap)(\alpha a)^2\alpha_x &= (a\alpha)^2\{a_x(p\alpha) + p_x(a\alpha)\}\\
&= (a\alpha)^3p + (a\alpha)^2(p\alpha)a_x.
\end{aligned}
\]
Da aber wegen der Fundamentalrelation $(f, \pi) + (\varphi, p) = 0$:
\[
(\alpha a)^2(p\alpha)a_x = ((p\alpha)\alpha_x^2, a_x^3)^2 = ((b\pi)b_x^2, a_x^3)^2 = (ab)^2(b\pi)a_x = (\Delta,\pi),
\]
so erhalten wir:
\[
(\varphi, (ap)a_x^2)^2 = Jp + (\Delta,\pi).
\]
Es wird sonach, unter Berücksichtigung dieser Werthe der einzelnen Glieder,
und wegen Nr.~\XR{318}, (2):
\weq{5}{(\varphi, p^2)^2 = A_{\Theta\Delta}\pi + \left(A_{\Theta\Theta} + \frac{J^2}{2}\right)p + J(\Delta,\pi),}
also auch
\weq{6}{(f, \pi^2)^2 = A_{\Theta \nabla}p + \left(A_{\Theta\Theta} + \frac{J^2}{2}\right)\pi - J(\nabla,p).}

Nun kann man die Ueberschiebung $(\varphi, p^2)^2$ auch schreiben:
\[
((\varphi, p), p);
\]
weil aber $(\varphi, p) = -(f, \pi)$, so ist auch
\[
(\varphi, p^2)^2 = -((f, \pi), p)^2 = -(f, \pi\cdot p)^2,
\]
und ebenso
\[
(f, \pi^2)^2 = -((\varphi, p), \pi)^2 = -(\varphi, p\cdot\pi)^2.
\]

Diese beiden letzten linearen Covarianten haben sonach dieselben Werthe,
die wir bereits in (5) und (6) berechnet haben.

\Art{319}{319}{319. Die Invarianten des simultanen Systems}\textit{Die Invarianten des simultanen Systems.} Von den sieben
Invarianten, auf welche wir durch Aufstellung des Systemes geführt wurden,
behalten wir folgende vier bei: $J$, $A_{\Delta\Delta}$, $A_{\nabla\nabla}$,
$A_{\Delta \nabla}$. Die drei übrigen: $(f, K)^3$, $(\varphi, Q)^3$, $(Q, K)^3$
ersetzen wir durch andere, indem wir die übrigen Invarianten des
simultanen Systemes $\Delta$, $\nabla$, $\Theta$ zu Hilfe nehmen. Es ist
nämlich:
\weq{1}{(f, K)^3 = (\alpha \nabla)(a\alpha)^2(a\nabla) = ((a\alpha)^2a_x\alpha_x, \nabla)^2 = (\Theta, \nabla)^2 = A_{\Theta \nabla},}
und ebenso
\[
(\varphi, Q)^3 = A_{\Theta\Delta}.
\]

Ferner ist ein Glied der Ueberschiebung $(Q, K)^3$ dargestellt durch:
\[
G = (a\Delta)(\alpha \nabla)(a\alpha)^2(\Delta \nabla).
\]

Die rechte Seite geht aus der schon mehrmals benutzten
Reihenentwicklung hervor:
\[
(a\alpha)^2a_y\alpha_x = \Theta_x\Theta_y + \frac{1}{2}J(yx),
\]
wenn wir in ihr $y$ durch $\Delta$, $x$ durch $\nabla$ ersetzen und mit
$(\Delta \nabla)$ multipliciren. Wir erhalten:
\[
\FolioM{343}\begin{aligned}
G &= (\Delta \nabla)\left\{(\Theta \nabla)(\Theta\Delta) + \frac{1}{2}J(\Delta \nabla)\right\}\\
&= (\Delta \nabla)(\Theta \nabla)(\Theta\Delta) + \frac{1}{2}J A_{\Delta \nabla}.
\end{aligned}
\]

Man kann somit $(Q, K)^3$ ersetzen durch das erste Glied rechts
\weq{2}{\Omega = (\Delta \nabla)(\Theta \nabla)(\Theta\Delta),}
welches nichts anderes ist, als die simultane Invariante der drei
quadratischen Formen $\Delta$, $\nabla$ und $\Theta$.

Diese Form $\Omega$ lässt sich auch noch auf eine andere Weise
darstellen. Wir hatten gefunden [vergl. Nr.~\XR{311}, (1)]
\[
(f, p) = (ap)a_x^2 = 2(\Delta, \Theta) = 2(\Delta\Theta)\Delta_x\Theta_x.
\]
Aus dem Ausdrucke rechts geht aber $\Omega$ hervor, wenn man diese
Relation zweimal über $\nabla$ schiebt; man erhält also:
\[
((ap)a_x^2, \nabla)^2 = 2((\Delta\Theta)\Delta_x\Theta_x, \nabla)^2,
\]
oder
\[
(a\nabla)^2(ap) = -2\Omega.
\]
Es ist aber
\[
(a\nabla)^2(ap) = ((a\nabla)^2a_x, p) = (\pi, p);
\]
also ist
\[
2\Omega = (p, \pi).
\]

Es erübrigt noch, den Werth der nicht zum System gehörigen Invariante
$A_{\Theta\Theta}$ zu bestimmen. Zu dem Zwecke ersetzen wir in der
Reihenentwicklung
\[
(a\alpha)^2a_y\alpha_x = \Theta_x\Theta_y + \frac{1}{2}J(yx)
\]
$y$ durch $b$ und $x$ durch $\beta$ und multipliciren die Entwicklung
mit $(b\beta)^2$; dann erhalten wir:
\weq{3}{
\begin{aligned}
(a\alpha)^2(ab)(\alpha\beta)(b\beta)^2 &= (b\beta)^2\left\{(\Theta\beta)(\Theta b) + \frac{J}{2}(b\beta)\right\}\\
&= \left(\Theta, (b\beta)^2b_x\beta_x\right) + \frac{J^2}{2}\\
&= A_{\Theta\Theta} + \frac{J^2}{2}.
\end{aligned}
}

Um den Ausdruck links umzuformen beachte man, dass wegen des Factors
$(ab)$ es vortheilhaft ist, $a$ mit $b$ zu vertauschen und die halbe
Summe zu nehmen; dann wird:
\[
\begin{aligned}
(a\alpha)^2(b\beta)^2(ab)(\alpha\beta) &= \frac{1}{2}(ab)(\alpha\beta)\{(a\alpha)^2(b\beta)^2 - (b\alpha)^2(a\beta)^2\}\\
&= \frac{1}{2}(ab)(\alpha\beta)\{(a\alpha)(b\beta) + (b\alpha)(a\beta)\}\\
&\quad \{(a\alpha)(b\beta) - (b\alpha)(a\beta)\}\\
&= \frac{1}{2}(ab)^2(\alpha\beta)^2\{(a\alpha)(b\beta) + (b\alpha)(a\beta\}.
\end{aligned}
\]

\Folio{344}Die beiden Terme rechts stimmen überein; also ist:
\weq{4}{(a\alpha)^2(b\beta)^2(ab)(\alpha\beta) = (ab)^2(\alpha\beta)^2(a\alpha)(b\beta) = (\Delta \nabla)^2 = A_{\Delta \nabla}.}
Substituirt man daher (4) in (3), so erhält man:
\weq{5}{A_{\Theta\Theta} = A_{\Delta \nabla} - \frac{J^2}{2}.}

Fassen wir wiederum die sieben Invarianten des Systemes zusammen, so
sind dieselben repräsentirt durch:
\[
A_{\Delta\Delta}, \ A_{\nabla\nabla}, \ J, \ A_{\Delta \nabla}, \ A_{\Delta\Theta}, \ A_{\nabla\Theta}, \ \Omega = R_{\Delta \nabla\Theta}.
\]

Zwischen diesen sieben Invarianten müssen, wie schon früher erwähnt,
zwei Relationen bestehen. Wir wollen sie im Folgenden berechnen.

\Art{320}{320}{320. Invariantenrelation für Ω\^{}2}\textit{Invariantenrelation für $\Omega^2$.} Zunächst weiss man aus
der Theorie der quadratischen Formen, dass das Quadrat der schiefen
Invariante $\Omega$ sich darstellen lässt durch [vgl. Nr.~\XR{134}, (2)
$\beta$)] die Determinante:
\[
2\Omega^2 = \begin{vmatrix}
A_{\Delta\Delta}, & A_{\Theta\Delta}, & A_{\nabla\Delta} \\
A_{\Delta\Theta}, & A_{\Theta\Theta}, & A_{\nabla\Theta} \\
A_{\Delta \nabla}, & A_{\Theta \nabla}, & A_{\nabla\nabla}
\end{vmatrix}.
\]

Wir bezeichnen diese Determinante mit $U$ und ihre Unterdeterminanten mit
$U_{ik}$. Diese Unterdeterminanten $U_{ik}$ sind nach der Theorie der
quadratischen Formen nichts anderes als die zweiten Ueberschiebungen von
Functionaldeterminanten der drei Formen $\Delta$, $\nabla$, $\Theta$. Denn
ersetzen wir die dort [vgl. Nr.~\XR{134}, (1) $\beta$) und $\gamma$)] mit
$f$, $\varphi$, $\psi$ bezeichneten quadratischen Formen durch $\Delta$,
resp. $\Theta$, $\nabla$ und demnach $\vartheta_1 = (\varphi,\psi)$,
$\vartheta_2 = (\psi,f)$, $\vartheta_3 = (f,\varphi)$ durch $(\Theta,\nabla)$,
resp. $(\nabla,\Delta)$, $(\Delta\Theta)$, so erhalten wir unmittelbar die
folgenden sechs Relationen:
\[
\begin{aligned}
2A_{\vartheta_1\vartheta_1} &= 2((\Theta,\nabla),(\Theta,\nabla))^2 = A_{\Theta\Theta}A_{\nabla\nabla} - A_{\nabla\Theta}^2 = +U_{11}\\
2A_{\vartheta_2\vartheta_2} &= 2((\nabla,\Delta),(\nabla,\Delta))^2 = A_{\nabla\nabla}A_{\Delta\Delta} - A_{\nabla\Delta}^2 = +U_{22}\\
2A_{\vartheta_3\vartheta_3} &= 2((\Delta,\Theta),(\Delta,\Theta))^2 = A_{\Delta\Delta}A_{\Theta\Theta} - A_{\Delta\Theta}^2 = +U_{33}\\
2A_{\vartheta_1\vartheta_2} &= 2((\Theta,\nabla),(\nabla,\Delta))^2 = A_{\nabla\Delta}A_{\nabla\Theta} - A_{\nabla\nabla}A_{\Delta\Theta} = -U_{12}\\
2A_{\vartheta_1\vartheta_3} &= 2((\Theta,\nabla),(\Delta,\Theta))^2 = A_{\Theta\Delta}A_{\nabla\Theta} - A_{\Theta\Theta}A_{\Delta \nabla} = +U_{13}\\
2A_{\vartheta_2\vartheta_3} &= 2((\nabla,\Delta),(\Delta,\Theta))^2 = A_{\Delta\Theta}A_{\Delta \nabla} - A_{\Delta\Delta}A_{\Theta \nabla} = -U_{23}.
\end{aligned}
\]

Diese Unterdeterminanten spielen bei der typischen Darstellung von
$\Delta$, $\nabla$ und $\Theta$ eine besondere Rolle. Denn sie sind es, welche
die typischen Coefficienten liefern. Sie dienen ferner dazu, die
Relation, welche das Product $\Omega J$ mit den andern fundamentalen
Invarianten bildet, in einfacher Weise darzustellen.

\NextFolio{345}\Art{321}{321}{321. Invariantenrelation für Ω· J}\textit{Invariantenrelation für $\Omega\cdot J$.} Man hat für das
Product dieser beiden Invarianten den symbolischen Ausdruck:
\[
2J\cdot\Omega=(a\alpha)^3\cdot(p\pi),
\]
oder, indem wir den Identitätssatz benutzen:
\[
\begin{aligned}
2J\cdot\Omega&=(a\alpha)^2\{(ap)(\alpha\pi)-(a\pi)(\alpha p)\}\\
&=(a\alpha)^2(ap)(\alpha\pi)-(a\alpha)^2(a\pi)(\alpha p)\\
&=((ap)a_x^2,(\alpha\pi)\alpha_x^2)^2-((a\pi)a_x^2,(\alpha p)\alpha_x^2)^2\\
&=((f,p),(\varphi,\pi))^2-((f,\pi),(\varphi,p))^2.
\end{aligned}
\]

Nun bestehen aber nach dem Früheren die Beziehungen:
\weq{I}{\left.\begin{aligned}
(f,\pi)&=-(\Delta,\nabla)\\
(\varphi,p)&=-(\nabla,\Delta)\\
(f,p)&=-2(\Theta,\Delta)\\
(\varphi,\pi)&=-2(\Theta,\nabla)
\end{aligned}\right\}.}

Demnach wird die Relation für $2J\cdot\Omega$:
\[
\begin{aligned}
2J\cdot\Omega&=4((\Theta,\Delta),(\Theta,\nabla))^2-((\Delta,\nabla),(\nabla,\Delta))^2\\
&=((\nabla,\Delta),(\nabla,\Delta))^2-4((\Theta,\nabla),(\Delta,\Theta))^2,
\end{aligned}
\]
oder:
\[
4J\cdot\Omega=U_{22}-4U_{13}.
\]

Hiemit seien die Untersuchungen über die Relationen der Formen des
Systems von $f$ und $\varphi$ beschlossen.

\Art{322}{322}{322. Zusammenfassung}\textit{Zusammenfassung.} Ehe wir zu Anwendungen der bisherigen
theoretischen Untersuchungen übergehen, dürfte es angezeigt sein, eine
tabellarische Uebersicht über die gewonnenen Resultate zu entwerfen.

Die 26 Formen des simultanen Systemes von $f$ und $\varphi$ sind durch
folgende Symbole dargestellt:
\[
\begin{gathered}
\vartheta=(a\alpha)a_x^2\alpha_x^2,\\
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{\qquad}l@{}}
f=a_x^3, & \Delta=(ab)^2a_xb_x, & \pi=(a\nabla)^2a_x, & A_{\Delta\Delta}\\
\varphi=\alpha_x^3, & \nabla=(\alpha\beta)^2\alpha_x\beta_x, & p=(\alpha\Delta)^2\alpha_x, & A_{\nabla\nabla}\\
Q=(a\Delta)a_x^2\Delta_x, & \Theta=(a\alpha)^2a_x\alpha_x, & (\Delta,p), & A_{\Delta \nabla}\\
K=(\alpha \nabla)\alpha_x^2\nabla_x, & (f,p), & (\Delta,\pi), & A_{\Delta\Theta}\\
(f,\nabla), & (\varphi,\pi), & (\nabla,p), & A_{\nabla\Theta}\\
(\varphi,\Delta), & (f,\pi)=-(\varphi,p), & (\nabla,\pi), & J=(a\alpha)^3
\end{array}\\
\Omega=(\Delta \nabla)(\nabla\Theta)(\Delta\Theta).
\end{gathered}
\]
Zwischen den Ueberschiebungen dieser Formen bestehen insbesondere
folgende Relationen:
\begin{gather*}
\FolioM{346}\left.\begin{aligned}
(f,\Theta)^2&=-\frac{1}{2}p, & (\vartheta,f)^3&=-\frac{3}{4}p\\[6pt]
(\varphi,\Theta)^2&=-\frac{1}{2}\pi, & (\vartheta,\varphi)^3&=+\frac{3}{4}\pi
\end{aligned}\right\} \tag{I}\\
\left.\begin{aligned}
(f,p)&=-2(\Theta,\Delta), & (\vartheta,p)&=\phantom{-}\frac{1}{2}\{\Delta\pi+\Theta p\}\\[6pt]
(\varphi,\pi)&=-2(\Theta,\nabla), & (\vartheta,\pi)&=-\frac{1}{2}\{\nabla p+\Theta\pi\}
\end{aligned}\right\} \tag{II}\\
\left.\begin{aligned}
(f,\pi)&=-(\Delta,\nabla)\\
(\varphi,p)&=-(\nabla,\Delta)
\end{aligned}\right\},\quad\text{daher: }(f,\pi)+(\varphi,p)=0 \tag{III}\\
\left.\begin{aligned}
p^2&=A_{\Delta\Delta}\nabla-2A_{\Theta\Delta}\Theta+\left(A_{\Theta\Theta}-\frac{J^2}{2}\right)\Delta+J(f,p)\\[6pt]
\pi^2&=A_{\nabla\nabla}\Delta-2A_{\Theta \nabla}\Theta+\left(A_{\Theta\Theta}-\frac{J^2}{2}\right)\nabla-J(\varphi,\pi)
\end{aligned}\right\} \tag{IV}\\
\left.\begin{aligned}
(f,p^2)^2&=A_{\Delta\Delta}\pi+A_{\Theta\Delta}p+J(\Delta,p)\\
(\varphi,\pi^2)^2&=A_{\nabla\nabla}p+A_{\Theta \nabla}\pi-J(\nabla,\pi)\\
(\varphi,p^2)^2&=A_{\Theta\Delta}\pi+\left(A_{\Theta\Theta}+\frac{J^2}{2}\right)p+J(\Delta,\pi)=-(f,\pi p)^2\\[9pt]
(f,\pi^2)^2&=A_{\Theta \nabla}p+\left(A_{\Theta\Theta}+\frac{J^2}{2}\right)\pi-J(\nabla,p)=-(\varphi,\pi p)^2
\end{aligned}\right\} \tag{V}\\
A_{\Theta\Theta}=A_{\nabla\Delta}-\dfrac{J^2}{2} \tag{VI}\\
2\Omega=(p\pi),\qquad 2\Omega^2=(A_{\Delta\Delta}A_{\Theta\Theta}A_{\nabla\nabla}). \tag{VII}
\end{gather*}
Die Unterdeterminanten $U_{ik}$ dieser Determinante
$(A_{\Delta\Delta}A_{\Theta\Theta}A_{\nabla\nabla})$ sind den sechs Invarianten,
die zum simultanen System der drei Functionaldeterminanten $(\Theta,\nabla)$,
$(\nabla,\Delta)$, $(\Delta,\Theta)$ gehören, proportional. (Vergl. Nr.~\XR{320}.)
Endlich ist:
\weq{VIII}{4\Omega J=U_{22}-4U_{13}.}
\SecMark{Anwendungen des simultanen Formensystems zweier cubischer Formen}\GSec{33}{Anwendungen des simultanen Formensystems zweier cubischer Formen.}
\Art{323}{323}{323. Typische Darstellung der quadratischen Covarianten Δ, Θ, ∇}\textit{Typische Darstellung der quadratischen Covarianten
$\Delta$, $\Theta$, $\nabla$.} Die ersten Anwendungen, die wir von den im
vorhergegangenen Paragraphen gewonnenen Resultaten machen, beziehen
sich auf typische Darstellungen von Formen des Systemes unter
Zugrundelegung der beiden linearen Covarianten $p$ und $\pi$. Um eine
der drei quadratischen Covarianten $\Delta$, $\nabla$ oder $\Theta$, etwa
die Covariante $\Delta$, typisch darzustellen, gehen wir wiederum aus
von der Identität
\[
(p\pi)\Delta_x=(\Delta\pi)p_x-(\Delta p)\pi_x.
\]

\Folio{347}Wir erheben sie auf die zweite Potenz und erhalten:
\[
4\Omega^2\Delta=(\Delta\pi)^2p^2-2(\Delta p)(\Delta\pi)p\pi+(\Delta p)^2\pi.
\]

Für die typischen Coefficienten $(\Delta\pi)^2$, $(\Delta p)(\Delta\pi)$,
$(\Delta p)^2$ ergeben sich aber unmittelbar die Werthe:
\[
\begin{aligned}
(\Delta p)^2&=2U_{33}=2\{A_{\Delta\Delta}A_{\Theta\Theta}-A_{\Delta\Theta}^2\}\\
(\Delta p)(\Delta\pi)&=U_{23}=A_{\Theta \nabla}A_{\Delta\Delta}-A_{\Theta\Delta}A_{\nabla\Delta}\\
(\Delta\pi)^2&=\dfrac{1}{2}U_{22}=\dfrac{1}{2}\{A_{\Delta\Delta}A_{\nabla\nabla}-A_{\nabla\Delta}^2\}.
\end{aligned}
\]
Denn es ist (vergl. Nr.~\XR{320} und \XR{322}):
\[
\begin{aligned}
2U_{33}&=4((\Delta,\Theta),(\Delta,\Theta))^2=((f,p),(f,p))^2=(ab)^2(ap)(bp)=(\Delta p)^2\\
U_{23}&=2((\nabla,\Delta),(\Theta,\Delta))^2=((f,p),(f,\pi))^2=(ab)^2(ap)(b\pi)=(\Delta p)(\Delta\pi)\\
\dfrac{1}{2}U_{22}&=((\Delta,\nabla),(\Delta,\nabla))^2=((f,\pi),(f,\pi))^2=(ab)^2(a\pi)(b\pi)=(\Delta\pi)^2.
\end{aligned}
\]

In derselben Weise gelangt man zu den typischen Coefficienten von $\nabla$
und $\Theta$. Man braucht nur die Ueberschiebungen:
\[
\begin{gathered}
((\varphi,\pi),(\varphi,\pi))^2,\quad ((\varphi,\pi),(\varphi,p))^2,\quad ((\varphi,p),(\varphi,p))^2\\
((f,p),(\varphi,p))^2,\quad ((f,\pi),(\varphi,p))^2,\quad ((f,\pi),(\varphi,\pi))^2
\end{gathered}
\]
zu berechnen.

\Art{324}{324}{324. Die typischen Coefficienten von f und φ}\textit{Die typischen Coefficienten von $f$ und $\varphi$.} Ebenso
bietet, nachdem wir die Ueberschiebungen
\[
\begin{gathered}
(f,p^2)^2,\quad (f,p\pi)^2,\quad (f,\pi^2)^2\\
(\varphi,p^2)^2,\quad (\varphi,p\pi)^2,\quad (\varphi,\pi^2)^2
\end{gathered}
\]
bereits berechnet haben, die typische Darstellung von $f$ und $\varphi$
mit Hilfe der linearen Covarianten $p$ und $\pi$ keine Schwierigkeiten
mehr. Wir haben die für diese Ueberschiebungen gegebenen Relationen
(vgl. Nr.~\XR{322}) nur noch einmal über die Formen $p$ und $\pi$ zu
schieben und hiebei die sich aus den Betrachtungen in Nr.~\XR{323}
ergebenden Werthe für $(\Delta p)^2$, $(\Delta\pi)^2$ etc. zu benutzen.

Sind auf diese Weise die typischen Coefficienten berechnet, so ist die
typische Darstellung von $f$ und $\varphi$ wieder durch die
Identitäten:
\[
\begin{aligned}
(p\pi)^3a_x^3&=\{(a\pi)p_x-(ap)\pi_x\}^3\\
(p\pi)^3\alpha_x^3&=\{(\alpha\pi)p_x-(\alpha p)\pi_x\}^3
\end{aligned}
\]
unmittelbar gegeben.

Die leicht auszuführende Rechnung ergiebt, dass $f$ und $\varphi$ in
der typischen Darstellung bis auf einen Invariantenfactor als die
beiden
\Folio{348}ersten Differentialquotienten einer gewissen Form vierten Grades
erscheinen, nämlich der Form:
\[
\begin{aligned}
F&=-8\Omega^3\{f\pi+\varphi p\}\\
&=Ap^4+4Bp^3\pi+3Cp^2\pi^2+4Dp\pi^3+E\pi^4.
\end{aligned}
\]

Diese Eigenschaft hat \gesperrt{Clebsch} für das Problem der
Transformation dritter Ordnung in der Theorie der elliptischen
Functionen ausgebeutet. Da sie auch noch anderweitig interessante
Beziehungen bietet, so wollen wir bei Betrachtung dieser Form $F$ noch
ein wenig verweilen.

\Art{325}{325}{325. Die ersten Polaren der Form F nach p und π}\textit{Die ersten Polaren der Form $F$ nach $p$ und $\pi$.} Wir
werden zunächst noch in anderer Weise zeigen, dass, wenn
\[
F=f\pi+\varphi p
\]
ist, die ersten Differentialquotienten von $F$ nach $p$ und $\pi$,
oder was dasselbe ist, die ersten Polaren nach $p$ und $\pi$
proportional sind den Formen $f$ resp. $\varphi$.

Setzen wir nämlich etwa
\[
F=r_x^4,
\]
so ist:
\[
4(F,\pi)=4r_x^3(r\pi);
\]
und wegen der Voraussetzung auch
\[
\begin{aligned}
4(F,\pi)&=3(f,\pi)\pi+(\pi,\pi)f+3(\varphi,\pi)p+\varphi(p,\pi)\\
&=3(a\pi)a_x^2\pi_x+3(\alpha\pi)\alpha_x^2p_x+\varphi(p,\pi).
\end{aligned}
\]

Berücksichtigen wir, dass $(f,\pi)=-(\varphi,p)$, so wird
\[
\begin{aligned}
4r_x^3(r\pi)&=-3(\alpha p)\alpha_x^2\pi_x+3(\alpha\pi)\alpha_x^2p_x+\varphi(p\pi)\\
&=3\alpha_x^2\{(\alpha\pi)p_x-(\alpha p)\pi_x\}+\varphi(p\pi)\\
&=4\varphi(p\pi)=8\Omega\varphi.
\end{aligned}
\]
Demnach ist:
\weq{1}{r_x^3(r\pi)=2\Omega\varphi,}
und ebenso findet sich:
\weq{2}{r_x^3(rp)=-2\Omega f.}

\Art{326}{326}{326. Das System der Form F}\textit{Das System der Form $F$.} Dasselbe besteht bekanntlich aus
den Formen:
\[
\Delta_F=(F,F)^2,\quad t_F=(F,\Delta_F),\quad i_F=(F,F)^4,\quad j_F=(F,\Delta_F)^4.
\]
Mit Hilfe der Relationen (1) und (2) können wir dasselbe leicht durch
die simultanen Formen von $f$ und $\varphi$ ausdrücken.

Ueberschiebt man nämlich diese beiden Relationen dreimal übereinander,
so kommt:
\[
(rr_1)^3(r\pi)(r_1p)=4\Omega^2J.
\]
\Folio{349}Vertauscht man links $r$ mit $r_1$ und nimmt die halbe Summe, so kommt:
\[
-\frac{1}{2}(rr_1)^4(p\pi) = 4\Omega^2J,
\]
oder, da $(p\pi)=2\Omega$:
\weq{1}{i_F = -4\Omega J.}
Ebenso findet man durch einmalige Ueberschiebung von (1) und (2):
\[
(rr_1)(r\pi)(r_1p)r_x^2r_{1x}^2 = -4\Omega^2(\varphi,f) = 4\Omega^2\vartheta.
\]
Vertauscht man wieder $r$ mit $r_1$ und nimmt die halbe Summe, so kommt:
\[
-\Omega\Delta_F = 4\Omega^2\vartheta,
\]
oder
\weq{2a}{\Delta_F = -4\Omega\vartheta.}

Zur Berechnung von $t_F$ und $j_F$ benutzen wir die in Nr.~\XR{322} aufgestellten vier Relationen:
\weq{2b}{\left.
\begin{aligned}
(\vartheta,f)^3 &= -\frac{3}{4}p, & (\vartheta,\varphi)^3 &= +\frac{3}{4}\pi\\
(\vartheta,p) &= \frac{1}{2}(\Delta\pi+\Theta p), & (\vartheta,\pi) &= -\frac{1}{2}(\nabla p+\Theta\pi)
\end{aligned}
\right\}}
Es ist dann:
\[
\begin{aligned}
j_F &= (F,-4\Omega\vartheta)^4 = -4\Omega(f\pi+\varphi p,\vartheta)^4\\
&= -4\Omega\{(\vartheta,f\pi)^4+(\vartheta,fp)^4\}\\
&= -4\Omega\{((\vartheta,f)^3,\pi)+((\vartheta,\varphi),p)\}\\
&= -4\Omega\left\{-\frac{3}{4}(p\pi)+\frac{3}{4}(\pi p)\right\},
\end{aligned}
\]
also:
\weq{3}{j_F = +12\Omega^2.}

Ferner geht mit Rücksicht auf die Formeln (2a) und (2b) und (1) und (2) Nr.~\XR{325} aus der Identität:
\[
(F,\Delta_F)(p,\pi) = (F,p)(\Delta_F,\pi) - (F,\pi)(\Delta_F,p)
\]
die Relation hervor:
\[
\begin{aligned}
t_F\cdot 2\Omega &= (-2\Omega f)\left(-4\Omega\cdot-\frac{1}{2}\{\nabla p+\Theta\pi\}\right)\\
&\quad -(+2\Omega\varphi)\left(-4\Omega\cdot\frac{1}{2}(\Delta\pi+\Theta p)\right),
\end{aligned}
\]
oder:
\weq{4}{t_F = 2\Omega\cdot\{\varphi(\Delta\pi+\Theta p)-f(\nabla p+\Theta\pi)\}.}

Die eben angestellten Berechnungen zeigen einen merkwürdigen Zusammenhang zwischen den drei Formen $F$, $p$, $\pi$ einerseits und den beiden Formen $f$ und $\varphi$ andererseits. Sind die Coefficienten einer biquadratischen Form so beschaffen, dass die Invariante $j$ proportional der Invariante $(p\pi)$, dass also die Relation (3)
\[
12\Omega^2 = j_F
\]
\Folio{350}besteht, so stimmt das simultane System von $F$, $p$, $\pi$ überein mit dem simultanen System zweier cubischen Formen $f$ und $\varphi$, welche $p$ und $\pi$ zu linearen Covarianten haben. In der That reducirt sich auch durch die Relation (3) die Zahl 9 der Constanten von $F$, $p$ und $\pi$ auf 8 willkürliche, was mit der Zahl der unabhängigen Coefficienten von $f$ und $\varphi$ übereinstimmt.

\Art{327}{327}{327. Resultante von f und φ}\textit{Resultante von $f$ und $\varphi$.} Die Resultante zweier Formen $F_1$ und $F_2$, also $R_{F_1,F_2}$, ist bis auf den Factor $(p\pi)^3$ gleich der Resultante der beiden Formen $\pi_2F_1-\pi_1F_2$ und $p_2F_1-p_1F_2$, d.\,h. es ist:
\[
(p\pi)^3R_{F_1,F_2} = R_{\pi_2F_1-\pi_1F_2,\,p_2F_1-p_1F_2}, \quad (\text{vgl. Bd. I Nr.~256}),
\]
wenn $F_1$ und $F_2$ Formen dritten Grades in $x$ sind. Sind nun $F_1$ und $F_2$ die ersten Differentialquotienten von $F$, so ist einestheils $R_{F_1,F_2}$ gleich der Discriminante $R$ von $F$ und anderntheils ist wegen der Relationen (1) und (2) Nr.~\XR{325}
\[
R_{\pi_2F_1-\pi_1F_2,\,p_2F_1-p_1F_2} = R_{2\Omega\varphi,\,-2\Omega f},
\]
also bis auf einen Zahlenfactor gleich
\[
\Omega^6R_{f,\varphi}.
\]

Man hat also die Relation (von einem Zahlenfactor abgesehen):
\[
\Omega^3R = \Omega^6R_{f,\varphi},
\]
oder weil, wiederum von numerischen Factoren abgesehen,
\[
R = 6j_F^2 - i_F^3 = 6\cdot12^2\Omega^4 - 64\Omega^3\cdot J^3,
\]
so ist:
\[
R_{f,\varphi} = 32\{27\Omega - 2J^3\}.
\]

\Art{328}{328}{328. Fälle, in denen die typische Darstellung unmöglich ist}\textit{Fälle, in denen die typische Darstellung unmöglich ist.} Sind alle sechs linearen Formen
\[
\begin{gathered}
p,\quad (\Delta,p),\quad (\nabla,p)\\
\pi,\quad (\Delta,\pi),\quad (\nabla,\pi)
\end{gathered}
\]
einander proportional, so kann eine typische Darstellung durch lineare Formen nicht mehr geleistet werden. In diesem Falle verschwindet zunächst jedenfalls $\Omega=(p\pi)$. Dies kann eine Folge des Verschwindens aller Unterdeterminanten $U_{ik}$ sein oder nicht, und je nachdem werden entweder alle linearen Covarianten identisch verschwinden, oder alle einander proportional sein, oder bei nicht verschwindenden $U_{ik}$ zwei von einander verschiedene lineare Formen existiren. Wir wollen daher der Reihe nach folgende zwei Fragen untersuchen:

\begin{enumerate}
\item[1)] Welche Eigenschaften haben $f$ und $\varphi$, wenn $\Omega=0$, $U_{ik}\lessgtr0$?
\item[2)] Welche Eigenschaften haben $f$ und $\varphi$, wenn $U_{ik}=0$, und also auch $\Omega=0$?
\end{enumerate}

\Art{329}{329}{329. Beantwortung der ersten Frage}\textit{Beantwortung der ersten Frage.} Wir setzen voraus:
\[
\Omega=0,\quad U_{ik}\gtrless0.
\]
\Folio{351}Wenn $\Omega$ verschwindet, also immer $p$ für einen bestimmten Werth von $\lambda$ mit $\lambda\cdot\pi$ übereinstimmt, so muss wegen der Relation:
\[
(f,\pi)+(\varphi,p)=0
\]
die Ueberschiebung:
\[
(f,\pi)+\lambda\cdot(\varphi,p)=(f+\lambda\varphi,\pi)
\]
identisch verschwinden. Das Verschwinden der Functionaldeterminante
\[
(f+\lambda\varphi,\pi)=0
\]
lehrt aber, dass $f+\lambda\varphi$ eine Potenz von $\pi$ sein muss. Wir haben also in diesem Falle:
\[
f+\lambda\varphi = c\cdot\pi^3,
\]
d.\,h. es giebt eine Combination der beiden Formen $f$ und $\varphi$, welche ein vollständiger Cubus ist.

Umgekehrt: Ist $f+\lambda\varphi$ ein vollständiger Cubus, also
\[
f+\lambda\varphi = r_x^3,
\]
dann ist die zweite Ueberschiebung von $f+\lambda\varphi$ über $\nabla$, wegen $(\varphi,\nabla)^2=0$:
\weq{1}{p = r(\nabla r)^2}
und ferner ist die zweite Ueberschiebung über $\Delta$, wegen $(f,\Delta)^2=0$:
\weq{2}{\lambda\pi = r(\Delta r)^2}
Aus der Comparation von (1) mit (2) folgt:
\[
p = \lambda\cdot\frac{(\nabla r)^2}{(\Delta r)^2}\cdot\pi = \varrho\cdot\pi
\]
und demnach:
\[
\Omega = \frac{(p\pi)}{2} = 0.
\]

\Art{330}{330}{330. Beantwortung der zweiten Frage}\textit{Beantwortung der zweiten Frage.} Wir setzen voraus:
\[
U_{ik}=0,\quad\text{und demnach}\quad \Omega=0,\quad i\text{ und }k=1,2,3.
\]
In diesem Falle sind aber auch $p$ und $\pi$ identisch null. Um diesen Lehrsatz zu beweisen, haben wir nur zu zeigen, dass $\Delta$, resp. $\nabla$ identisch verschwindet; dann ist auch
\[
(\varphi,\Delta)^2 = p = 0,\quad\text{und}\quad (f,\nabla)^2 = \pi = 0.
\]
Nun ist (vgl. Nr.~\XR{323})
\[
U_{33} = \frac{1}{2}(\Delta p)^2.
\]
Da aber $U_{33}=0$, so folgt
\[
(\Delta p)^2 = 0
\]
und ebenso
\[
(\nabla p)^2 = 0,\quad (\Theta p)^2 = 0\ \text{etc.}
\]

Diese Relationen lehren, dass $\Delta$, $\nabla$, $\Theta$ den Factor $p$ im ersten Grade besitzen. Nun ist aber:
\[
\FolioM{352}\begin{aligned}
\Theta_x^2(\Delta p)^2 - \Delta_x^2(\Theta p)^2 &= (\Theta_x(\Delta p)+\Delta_x(\Theta p))(\Theta_x(\Delta p)-\Delta_x(\Theta p))\\
&= (\Theta_x(\Delta p)+\Delta_x(\Theta p))(\Delta\Theta)p_x\\
&= ((\Delta\Theta)\Delta_x\Theta_x,p)p\\
&= ((\Delta,\Theta),p)p.
\end{aligned}
\]
Die linke Seite ist null; folglich auch, wenn $p\gtrless0$ ist:
\[
((\Delta,\Theta),p) = 0.
\]
Es ist aber (vgl. Nr.~\XR{322}):
\[
(\Delta,\Theta) = \frac{1}{2}(f,p) = \frac{1}{2}(ap)a_x^2,
\]
also
\[
(ap)^2a_x = 0
\]
und ebenso
\[
(\alpha p)^2\alpha_x = 0,
\]
d.\,h. die cubischen Formen $f$ und $\varphi$ besitzen $p$ als quadratischen Factor. Daraus folgt nach der Theorie der cubischen Formen, dass auch $\Delta$ und $\nabla$ ihn quadratisch enthalten. Ebenso aber auch $\Theta$. Denn wenn $f$ und $\varphi$ den Factor $p$ quadratisch enthalten, so besitzt ihn auch $f+\lambda\varphi$ und demnach auch die Hesse'sche $\Delta_{f+\lambda\varphi}$ dieser Form. Nun ist
\[
\Delta_{f+\lambda\varphi} = \Delta + 2\lambda\Theta + \lambda^2\nabla.
\]
Hierin besitzen $\Delta_{f+\lambda\varphi}$, $\Delta$, $\nabla$ den Factor $p$ quadratisch, also auch $\Theta$. Wenn aber $\Delta$, $\nabla$, $\Theta$ diesen Factor quadratisch enthalten, so ist
\[
(\Delta p)\Delta_x = 0,\quad (\nabla p)\nabla_x = 0,\quad (\Theta p)\Theta_x = 0.
\]
Bilden wir also:
\[
\begin{aligned}
\Theta_x^2(\Delta p)\Delta_x - \Delta_x^2(\Theta p)\Theta_x &= \Theta_x\Delta_x\{(\Delta p)\Theta_x-(\Theta p)\Delta_x\}\\
&= p\cdot(\Delta\Theta)\Theta_x\Delta_x = p\cdot(\Delta,\Theta),
\end{aligned}
\]
so ist, da die linke Seite verschwindet und $p$ von Null verschieden sein soll:
\[
(\Delta,\Theta) = (f,p) = a_x^2(ap) = 0,
\]
d.\,h. $f$ besitzt den Factor $p$ im dritten Grade, und also ebenso auch $\varphi$. Wenn aber $f$ und $\varphi$ reine Cuben sind, dann verschwinden ihre Hesse'schen Formen und folglich ist, wie behauptet wurde:
\[
(\varphi,\Delta)^2 = p = 0,\quad (f,\nabla)^2 = \pi = 0.
\]

\Art{331}{331}{331. Folgerungen für f und φ}\textit{Folgerungen für $f$ und $\varphi$.} Wir setzen also voraus
\[
p=0,\quad \pi=0.
\]
Wenn $p$ und $\pi$ identisch verschwinden, so müssen ihre Coefficienten $p_1$ $p_2$ $\pi_1$ $\pi_2$ einzeln null sein, d.\,h. (vgl. Nr.~\XR{312}) es müssen die Determinanten der Matrix
\[
\FolioM{353}V = \begin{vmatrix}
\bar a_0 & \bar a_1 & \bar \alpha_0 & \bar \alpha_1 \\
\bar a_1 & \bar a_2 & \bar \alpha_1 & \bar \alpha_2 \\
\bar a_2 & \bar a_3 & \bar \alpha_2 & \bar \alpha_3
\end{vmatrix}
\]
verschwinden. Es mögen hiebei zunächst wenigstens die \Example{52}Minoren dieser Determinanten von null verschieden sein. Wir multipliciren alsdann mit dieser Matrix Zeile für Zeile die Determinante
\[
\begin{vmatrix}
x_1 & x_2 & 0 & 0 \\
\Delta_1 & -\Delta_2 & 0 & 0 \\
0 & 0 & x_1 & x_2 \\
0 & 0 & \nabla_2 & -\nabla_1
\end{vmatrix}.
\]
Das Product ist einerseits Null, da alle Determinanten von $V$ verschwinden. Andererseits ist es dargestellt durch die Matrix:
\[
\begin{vmatrix}
f_{11} & Q_{11} & \varphi_{11} & K_{11} \\
f_{12} & Q_{12} & \varphi_{12} & K_{12} \\
f_{22} & Q_{22} & \varphi_{22} & K_{22}
\end{vmatrix}.
\]
Sie verschwindet, d.\,h. ihre einzelnen Determinanten sind null, nicht aber deren Minoren. Greifen wir nun etwa die erste Determinante heraus
\weq{1}{
\begin{vmatrix}
f_{11} & Q_{11} & \varphi_{11} \\
f_{12} & Q_{12} & \varphi_{12} \\
f_{22} & Q_{22} & \varphi_{22}
\end{vmatrix} = 0.
}
Da die Minoren nicht verschwinden, so muss $\varphi$ eine lineare Function von $f$ und $Q$ sein. Denn die Determinante (1) lässt sich schreiben:
\[
\begin{vmatrix}
\bar a_0\,x_1 + \bar a_1\,x_2, & \bar Q_0\,x_1 + \bar Q_1\,x_2, & \bar \alpha_0\,x_1 + \bar \alpha_1\,x_2 \\
\bar a_1\,x_1 + \bar a_2\,x_2, & \bar Q_1\,x_1 + \bar Q_2\,x_2, & \bar \alpha_1\,x_1 + \bar \alpha_2\,x_2 \\
\bar a_2\,x_1 + \bar a_3\,x_2, & \bar Q_2\,x_1 + \bar Q_3\,x_2, & \bar \alpha_2\,x_1 + \bar \alpha_3\,x_2
\end{vmatrix} = 0.
\]
Zerlegt man diese Determinante in ihre 8 Summanden und fasst gleiche Potenzen von $x$ zusammen, so müssen die Coefficienten von $x^\lambda$ einzeln verschwinden. Nun ist z.\,B. der Coefficient von $x_1{}^3$
\[
\begin{vmatrix}
\bar a_0 & \bar Q_0 & \bar \alpha_0 \\
\bar a_1 & \bar Q_1 & \bar \alpha_1 \\
\bar a_2 & \bar Q_2 & \bar \alpha_2
\end{vmatrix} = 0,
\]
d.\,h. es müssen die Gleichungen bestehen:
\[
\begin{aligned}
k\bar a_0 + \lambda \bar Q_0 + \varrho\bar \alpha_0 &= 0 \\
k\bar a_1 + \lambda \bar Q_1 + \varrho\bar \alpha_1 &= 0 \\
k\bar a_2 + \lambda \bar Q_2 + \varrho\bar \alpha_2 &= 0.
\end{aligned}
\]
\Folio{354}Daraus geht aber die Richtigkeit der Behauptung direct hervor, dass $\varphi = \alpha_x^3$ eine lineare Function $f = a_x^3$ und $Q = Q_x^3$ ist.

Wenn also $p$ und $\pi$ identisch null sind, so ist $\varphi$ keine selbstständige Form, sondern eine Covariante $f + \mu Q$. Dies gilt, so lange die Minoren der Determinanten $\gtrless 0$ sind. Verschwinden auch diese identisch, die, in so weit sie aus den beiden ersten resp. aus den beiden letzten Colonnen von $V$ entnommen sind, nichts anderes als die Coefficienten von $\Delta$ und $\nabla$ darstellen, so sind $f$ und $\varphi$ vollständige Cuben, da $\Delta$ und $\nabla$ in diesem Falle null sind.

Wir haben demnach folgende Resultate:
\begin{quote}
\glqq Ist $\Omega = 0$, aber $U_{ik}$ im Allgemeinen von null verschieden, so existirt eine lineare Combination $f + \lambda\varphi$, welche dem Cubus der linearen Form $\pi$ proportional ist.\grqq{}
\end{quote}
\begin{quote}
\glqq Ist $U_{ik} = 0$, $i$ und $k = 1, 2, 3$ und daher $\Omega = 0$, so ist entweder $\varphi = \mathrm{Const.}\,(f + \mu Q)$, oder $f$ und $\varphi$ sind vollständige Cuben; in diesen beiden Fällen ist eine typische Darstellung durch $p$ und $\pi$ unmöglich.\grqq{}
\end{quote}

\SecMark{Die Schwesterformen}\GSec{34}{Die Schwesterformen.}

\Art{332}{332}{332. Einleitende Bemerkungen}\textit{Einleitende Bemerkungen.} Wir haben uns bisher mit der Aufstellung des Systemes jener Grundformen beschäftigt, welche die Eigenschaft haben, dass alle Co- und Invarianten, die eine bestimmte Form besitzt, \gesperrt{rationale} und \gesperrt{ganze} Functionen derselben sind.

Einem solchen System gegenüber steht nun eine Reihe anderer Systeme von Formen von der Eigenschaft, dass sämmtliche Co- und Invarianten von $f = a_x^n$ zwar noch \gesperrt{rationale} Functionen derselben sind, aber nicht mehr \gesperrt{ganze}. Dies ist von vornherein einzusehen. Denn die Form $f$ besitzt zunächst $(n+1)$ Constante. Vier derselben können durch lineare Transformationen bestimmte Zahlenwerthe annehmen; die ursprüngliche Form hängt alsdann von den $n - 3$ transformirten Constanten und der Transformationsdeterminante ab, d.\,i. von $n - 2$ Parametern. Es muss also bereits zwischen $n - 1$ Invarianten der Form $f$ eine Relation bestehen. Nehmen wir die beiden Variabeln $x_1$ und $x_2$ als zwei weitere Parameter hinzu, so hängt jede Covariante der Form $f$ von $n$ willkürlichen Grössen ab; demnach sind auch stets $n + 1$ Covarianten von $f$ durch eine Relation verknüpft, deren Coefficienten nur numerische Constante sind. Wenn nun das \gesperrt{vollständige} System von $f$ aus $s$ Formen besteht, so müssen zwischen denselben $s - n$ Relationen existiren. Jede Covariante lässt sich aber durch die $s$ Formen rational und ganz darstellen. Eliminirt man ver\Folio{355}möge der $s - n$ Relationen aus jeder solchen Darstellung $s - n$ bestimmte Formen, ein Process, der immer rational ausführbar ist, aber im Allgemeinen zu einer \Example{32}gebrochenen Function führt, so ist jede Covariante durch eine rationale und gebrochene Function von $n$ bestimmten Covarianten dargestellt. Diese $n$ ausgewählten Covarianten bilden in diesem Sinne ein System, und die Aufgabe, ein solches System von Formen herzustellen, ist auf unendlich mannigfaltige Weisen lösbar, da ja auch die $s$ Formen des vollständigen Systemes nicht a priori fest sind, sondern stets durch andere ersetzt werden können. Der einfachste Fall eines solchen Systemes von $n$ Formen ist jener, in welchem der Nenner dieser rationalen Functionen eine Potenz von $f$ ist, während die Zähler Aggregate von Producten ganz bestimmter Covarianten sind.

Wir werden uns hier nur mit diesem einfachsten Falle beschäftigen und verweisen wegen der allgemeinen Untersuchungen auf Clebsch: \glqq Binäre Formen\grqq{}, siebenter Abschnitt. Hier sei nur noch erwähnt, dass die Aufgabe, jene Formen zu ermitteln, durch welche sich alle Formen des Systems rational ausdrücken lassen, im innigsten Zusammenhange steht mit der typischen Darstellung von Formen, sowie mit der Aufgabe, Covariantenrelationen herzustellen, wie auch aus diesen einleitenden Betrachtungen hervorgehen mag (vgl. auch Nr.~\XR{335}).

\Art{333}{333}{333. Jedes symbolische Product ist gleich einer rationalen Function von Covarianten, deren Nenner eine Potenz von f ist}\textit{Jedes symbolische Product ist gleich einer rationalen Function von Covarianten, deren Nenner eine Potenz von $f$ ist.} Um ein beliebiges symbolisches Product $P$ durch eine rationale Function von Formen darzustellen, deren Nenner eine Potenz von $f$ ist, können wir auf folgende Weise verfahren. Wir denken uns zunächst dasselbe in Symbolen von $f = a_x^n = b_x^n = c_x^n$ etc. allein dargestellt und erinnern uns, dass wir früher gesetzt hatten:
\[
\begin{aligned}
f_1 &= a_x^{n-1}a_1 = \frac{1}{n}\frac{\partial f}{\partial x_1}\\
f_2 &= a_x^{n-2}a_2 = \frac{1}{n}\frac{\partial f}{\partial x_2}.
\end{aligned}
\]
Es ist dann in Analogie mit $a_x = a_1x_1 + a_2x_2$ auch $f_x = f_1x_1 + f_2x_2$, und anderntheils ist $f_1x_1 + f_2x_2$ nach dem Euler'schen Satze auch identisch mit $f = a_x^n$. Jeder Klammerfactor $(ab)$, $(cd)$ etc. des symbolischen Products lässt sich aber nach dem Identitätssatze ersetzen durch
\weq{1}{
(ab) = \frac{b_x(af) - a_x(bf)}{f_x}.
}
Enthält das symbolische Product $P$ $\nu$ solcher Klammerfactoren, so geht
\Folio{356}dasselbe durch Substitution ihrer Werthe (1) in einen Quotienten über, dessen Nenner eine Potenz von $f$ ist, und dessen Zähler ein Aggregat von Producten ist, die sich aus Factoren $a_x, b_x, c_x \ldots$ erster Art, und Klammerfactoren $(af), (bf), (cf) \ldots$ etc. zusammensetzen, während Klammerfactoren vom Typus $(ab), (ac), (bc) \ldots$ etc. nicht mehr vorkommen. Das Symbol $a$ kann also beispielsweise nur mehr in einer Form vorkommen wie:
\weq{2}{
\psi_k = a_x^{n-k}(af)^k,
}
deren unsymbolische Bedeutung die folgende Untersuchung klar legen soll.

\Art{334}{334}{334. Alle Formen ψ haben die Form f als Factor}\textit{Alle Formen $\psi$ haben die Form $f$ als Factor.} Zunächst wollen wir zeigen, dass jede Form $\psi$ in die Factoren $f \cdot u$ zerfällt, wo $u$ ein Aggregat von symbolischen Producten ist. Dies ist für $k = 0$ und $k = 1$ von vornherein ersichtlich. Denn für $k = 0$ hat man
\[
\psi_0 = a_x^{n-0}(af)^0 = a_x^n = f \cdot u, \text{ wo } u_0 = 1;
\]
für $k = 1$ folgt
\[
\begin{aligned}
\psi_1 = a_x^{n-1}(af)^1 &= a_x^{n-1}\{a_1b_2b_x^{n-1} - a_2b_1b_x^{n-1}\} \\
&= (ab)\,a_x^{n-1}b_x^{n-1} = 0 = f \cdot u_1, \text{ wo } u_1 = 0.
\end{aligned}
\]
Wir setzen nun voraus, der Satz gelte bereits für $k = \varrho$, und zeigen, dass er alsdann auch für $k = \varrho + 1$ giltig ist. Es sei demnach:
\[
\psi_\varrho = a_x^{n-\varrho}(af)^\varrho = f \cdot U_\varrho.
\]
Die erste Polare von $\psi_\varrho$ wird:
\[
\begin{aligned}
&(n - \varrho)\,a_x^{n-\varrho-1}a_y(af)^\varrho + \varrho\,a_x^{n-\varrho}(af)^{\varrho-1}\cdot(n-1)b_x^{n-2}b_y(ab) \\
&= nf_y + \mathrm{Const.}\times f\cdot U_{\varrho y}.
\end{aligned}
\]
Ersetzen wir hierin $y_1$ durch $f_2$ und $y_2$ durch $-f_1$, so erhalten wir, wenn wir jene Grösse, die dadurch aus $U_{\varrho y}$ wird, mit $M$ bezeichnen:
\weq{3}{
\begin{aligned}
&(n - \varrho)\,a_x^{n-\varrho-1}(af)^{\varrho+1} + \varrho(n-1)\,a_x^{n-\varrho}(ab)b_x^{n-2}(af)^{\varrho-1}(bf) \\
&= 0 + \mathrm{Const.}\times f \cdot M.
\end{aligned}
}

In dieser Identität ist das erste Glied links eine Form $\psi$ und zwar gerade die nächstfolgende Form $\psi_{\varrho+1}$ (vom Factor $n - \varrho$ abgesehen). Das zweite Glied rechts besitzt den Factor $f$; können wir also zeigen, dass der zweite Term links ebenfalls diesen Factor enthält, so ist der zu führende Beweis erbracht. Nun ist aber:
\[
\begin{aligned}
a_x^{n-\varrho}b_x^{n-2}(ab)(bf)(af)^{\varrho-1} &= a_x^{n-\varrho}b_x^{n-\varrho}\cdot(ab)(bf)(af)^{\varrho-1}b_x^{\varrho-2} \\
&= a_x^{n-\varrho}b_x^{n-\varrho}(ab)(bf)(af)\cdot b_x^{\varrho-2}(af)^{\varrho-2} \\
&= \frac{1}{2}a_x^{n-\varrho}b_x^{n-\varrho}(ab)(bf)(af)\cdot\{(af)^{\varrho-2}b_x^{\varrho-2} - (bf)^{\varrho-2}a_x^{\varrho-2}\}.
\end{aligned}
\]
\Folio{357}Die in der Klammer stehende Differenz besitzt den Factor
\[
(af)\,b_x - (bf)\,a_x = f_x\,(ab) = f\cdot (ab).
\]
Es besitzt daher in der That der zweite Term links in (3) den Factor
$f$ und damit auch der erste Term, was zu beweisen war.

\Art{335}{335}{335. Definition der Schwesterformen}\textit{Definition der \Example{77}Schwesterformen.} Jede Form $\psi_k$ zerfällt also
in das Product $u_k\cdot f$; die Formen
\[
u_k = \frac{a_x^{n-k}(af)^k}{f}
\]
nennen wir \glqq \gesperrt{Schwesterformen}\grqq{} (formes associées) der Form $f$. Die
Anzahl der Schwesterformen einer Form $f$ ist $n$, oder wenn wir $f$ mit
einschliessen gleich $n+1$, denn $k$ kann nur die Werthe $0, 1, 2, \dots n$
annehmen. Indess ist, wie wir schon oben gesehen haben, $u_0=1$,
$u_1=0$.

Es ist ferner:
\[
u_2 = \frac{1}{2}(f,f)^2 = \frac{1}{2}H.
\]
Denn man hat:
\[
\begin{aligned}
a_x^{n-2}(af)^2 &= a_x^{n-2}(af)\cdot(ab)\,b_x^{n-1}\\
&= \frac{1}{2}\,a_x^{n-2}b_x^{n-2}(ab)\,\{(af)\,b_x - a_x(bf)\}\\
\text{oder}\qquad (af)^2 a_x^{n-2} &= \frac{1}{2}\,a_x^{n-2}b_x^{n-2}(ab)^2\cdot f = \frac{1}{2}(f,f)^2\cdot f.
\end{aligned}
\]

Hieraus erhält man $u_3$, wenn man von dieser Gleichung die erste
Polare bildet und wie in Nr.~\XR{334} (3) $y$ durch $f_2$, $y_2$ durch
$-f_1$ ersetzt. Dann kommt:
\[
(n-2)a_x^{n-3}(af)^3+2a_x^{n-2}(af)\cdot(n-1)(bf)b_x^{n-2}(ab)=(n-2)f\cdot((f,f)^2,f).
\]
Der zweite Term links verschwindet, da er durch Vertauschung von
$a$ mit $b$ nur sein Zeichen ändert; demnach wird:
\[
\begin{aligned}
a_x^{n-3}(af)^3 &= f\cdot((f,f)^2,f) = f\cdot T\\
u_3 &= T = ((f,f)^2,f).
\end{aligned}
\]
Auf analoge Weise findet man der Reihe nach:
\[
\begin{aligned}
u_4 &= \frac{1}{2}(f,f)^4\cdot f^2 - \frac{3}{4}\left\{(f,f)^2\right\}^2\\
u_5 &= (f,f)^4\cdot f^3 - (f,f)^2\cdot((f,f),f)\\
u_6 &= \frac{1}{2}(f,f)^6\cdot f^4 - \frac{15}{4}(f,f)^4\cdot(f,f)^2\cdot f^2\\
&\quad + \frac{45}{8}\left\{(f,f)^2\right\}^3 + 10\left\{((f,f)^2,f)\right\}^2 \qquad \text{u.\,s.\,w.}
\end{aligned}
\]
Diese Formen $u_\varrho$ sind es also, durch welche sich jede Covariante von
$f$ rational darstellen lässt. Insbesondere bilden sie die \gesperrt{typischen}
\Folio{358}Coefficienten, wenn die Form $f$ selbst durch sie ausgedrückt werden
soll. Zu dem Zwecke hat man nur $f(y)$ durch die lineare Substitution
\[
\begin{aligned}
\xi &= f_1y_1+f_2y_2 = f_y\\
\eta &= -x_2y_1+x_1y_2 = (xy)
\end{aligned}
\]
vom Modul $\Delta = f_1x_1+f_2x_2=f$ zu transformiren und erhält dann
\[
f^{n-1}\cdot f(y) = u_0\xi^n+\binom{n}{1}u_1\xi^{n-1}\eta+\binom{n}{2}u_2\xi^{n-2}\eta^2+\cdots u_n\eta^n.
\]
So erhält man beispielsweise für $n=4$
\[
\begin{aligned}
f^3\cdot f(y) &= u_0\xi^4+4u_1\xi^3\eta+6u_2\xi^2\eta^2+4u_3\xi\eta^3+u_4\eta^4\\
&= \xi^4+3H\xi^2\eta^2+4T\xi\eta^3+\left(\frac{i}{2}f^2-\frac{3}{4}H^2\right)\eta^4.
\end{aligned}
\]
Will man nun irgend eine Covariante $P$ von $f$ durch die
Schwesterformen $u_0u_1\dots u_n$ darstellen, so genügt bereits deren
\Example{2}Anfangsglied, das im Falle einer Invariante mit dieser zusammenfällt.
Man ersetzt alsdann im Anfangsglied die ursprünglichen Coefficienten
$\bar a_0\,\bar a_1\dots\bar a_n$ durch die typischen $u_0=1$, $u_1=0$,
$u_2=\frac{H}{2}$ etc. und dividirt mit einer passenden Potenz von $f$.
So ist in unserm Beispiele $n=4$ die Form $j$ keine Schwesterform.
Wenn wir daher in der Determinante
\[
j = 6\begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 \\ \bar a_1 & \bar a_2 & \bar a_3 \\ \bar a_2 & \bar a_3 & \bar a_4 \end{vmatrix}
\]
die Coefficienten $\bar a_i$ durch die Schwesterformen $u_i$ ersetzen und
mit $f^3$ dividiren, so kommt:
\[
j = \frac{1}{f^3}\left\{\frac{3}{2}\,iHf^2 - 3H^3 - 6T^2\right\}.
\]
Man erkennt zugleich in dieser Gleichung jene einzige Relation, welche
zwischen den fünf Covarianten von $f=a_x^4$ bestehen muss. (Vgl. auch
Nr.~\XR{162} und Clebsch, a.\,a.\,O., 7. Abschnitt.)

\Art{336}{336}{336. Stellung der Schwesterformen zum vollständigen System von f}\textit{Stellung der Schwesterformen zum vollständigen System von $f$.}
Betrachtet man die Nr.~\XR{335} gegebenen Darstellungen der Schwesterformen
$u_0, u_1, u_2, u_3, u_4, u_5, u_6$ genauer, so sieht man, dass diese sieben
Formen ganze und rationale Functionen von $f$, von Ueberschiebungen
zweiten Grades $(f,f)^{2k}$ in den Coefficienten von $f$ und von Ueberschiebnngen dritten Grades $((f,f)^{2k},f)$ sind. Nachdem nun bereits
Hermite im Jahre 1854, Crelle's Journ. Bd.\,52 seine grundlegenden
Gedanken über \Example{5}associirte Formen und typische Darstellung
veröffentlicht hatte, unterwarf später Clebsch diese Begriffe einer
allgemeinen
\Folio{359}Untersuchung und fragte sich insbesondere auch, welche Stellung das
einfachste System von associirten Formen $u_0u_1\dots u_n$ zum vollen
System von $f$ einnehme. Dabei zeigte sich, dass, was eben die ersten
sieben Formen schon vermuthen lassen, jede Form $u_i$ eine \gesperrt{ganze} und
\gesperrt{rationale} Function
\begin{enumerate}
\item[1)] der Form $f$ selbst,
\item[2)] der Formen $(f,f)^{2k}=G_{2k}$,
\item[3)] der Functionaldeterminanten $((f,f)^{2k},f)=H_{2k}$
\end{enumerate}
ist. Die Anzahl dieser Formen $f$, $G_{2k}$, $H_{2k}$, $k=1,2\dots n$ ist in
der That gleich der Anzahl der Schwesterformen $u_0u_1\dots u_n$ und es
handelt sich nur, Recursionsformeln herzustellen, welche die Formen
$f$, $G_{2k}$, $H_{2k}$ einerseits mit den Formen $u_\varrho$ andererseits in
Beziehung setzen. Bestätigt sich die eben aufgestellte Behauptung, so
können wir folgenden Satz aussprechen:
\begin{quote}
\glqq Jede Covariante und Invariante von $f$ ist eine rationale
gebrochene Function der $(n+1)$ Formen $f$, $G_{2k}$, $H_{2k}$, deren
Nenner eine Potenz von $f$ ist.\grqq{}
\end{quote}

\Art{337}{337}{337. Recursionsformeln für G2k und H2k}\textit{Recursionsformeln für $G_{2k}$ und $H_{2k}$.} Um die gesuchten
Beziehungen aufzustellen, verfahren wir ganz nach der schon im
Eingange dieses Paragraphen gegebenen allgemeinen Methode. Wir
ersetzen in den Formen
\[
\begin{aligned}
G_{2k} &= (ab)^{2k}a_x^{n-2k}b_x^{n-2k}\\
H_{2k} &= (ab)^{2k}(a_x^{n-2k}b_x^{n-2k},\,c_x^n)\\
&= \frac{1}{2}(ab)^{2k}\big(b_x^{n-2k}a_x^{n-2k-1}c_x^{n-1}(ac)+a_x^{n-2k}b_x^{n-2k-1}(bc)c_x^{n-1}\\
&= (ab)^{2k}(ac)a_x^{n-2k-1}b_x^{n-2k}c_x^{n-1}
\end{aligned}
\]
den Klammerfactor $(ab)$ durch $\dfrac{b_x(af)-a_x(bf)}{f}$, und die Grösse
$(ac)c_x^{n-1}$ durch $(af)$. Dann erhalten wir:
\[
\begin{aligned}
G_{2k}\cdot f^{2k} &= a_x^{n-2k}b_x^{n-2k}\big((af)\,b_x-(bf)\,a_x\big)^{2k}\\
H_{2k}\cdot f^{2k} &= a_x^{n-2k-1}b_x^{n-2k}(af)\big((af)\,b_x-(bf)\,a_x\big)^{2k}.
\end{aligned}
\]
Entwickelt man rechts nach dem binomischen Lehrsatze und ersetzt
sofort $(af)^\varrho a_x^{n-\varrho}$ durch $f\cdot u_\varrho$, so kommt:
\begin{gather*}
\begin{aligned}
G_{2k}\cdot f^{2k} &= u_{2k}\cdot f^2 - \binom{2k}{1}u_{2k-1}\cdot u_1f^2+\binom{2k}{2}u_{2k-2}\cdot u_2\cdot f^2\\
&\quad -\cdots(-1)^k\binom{2k}{k}u_k^2\cdot f^2\cdots-\binom{2k}{1}u_1\cdot u_{2k-1}\cdot f^2+u_{2k}\cdot f^2;
\end{aligned}\\
\FolioM{360}\begin{aligned}
H_{2k}\cdot f^{2k} &= u_{2k+1}\cdot f^2 - \binom{2k}{1}u_{2k}\cdot u_1\cdot f^2+\binom{2k}{2}u_{2k-1}u_2\cdot f^2\\
&\quad -\cdots(-1)^k\binom{2k}{k}u_{k+1}\cdot u_k\cdot f^2\cdots-\binom{2k}{1}u_{2k-1}\cdot u_2\cdot f^2+u_{2k}u_1\cdot f^2.
\end{aligned}
\end{gather*}
Dividirt man die beiden Gleichungen mit $f^2$, führt in sie sodann die
Werthe $u_0=1$, $u_1=0$ ein, und zieht endlich je zwei gleichwerthige
Glieder zusammen, so kommt:
\[
\begin{aligned}
G_{2k}\cdot f^{2k-2} &= 2\left\{u_{2k}u_0+\binom{2k}{2}u_{2k-2}u_2-\binom{2k}{3}u_{2k-3}u_3-\cdots\frac{1}{2}(-1)^k\binom{2k}{k}u_k^2\right\}\\
H_{2k}\cdot f^{2k-2} &= u_{2k+1}u_0 + \frac{2k(2k-3)}{2!}u_{2k-1}u_2\\
&\qquad -\frac{2k(2k-1)(2k-5)}{3!}u_{2k-2}u_3\cdots(-1)^k\binom{2k}{k}u_{k+1}u_k.
\end{aligned}
\]
Dies sind die beiden Recursionsformeln, aus denen sich successive jede
Schwesterform $u_\varrho$ als rationale und ganze Function der $G_\varrho$ und
$H_\varrho$ berechnen lässt. So erhält man z.\,B.
\[
\begin{aligned}
G_2 &= (f,f)^2 = 2u_2,\\
G_4\cdot f^2 &= (f,f)^4\cdot f^2 = 2\{u_4+3u_2^{\,2}\},\\
G_6\cdot f^4 &= (f,f)^6\cdot f^4 = 2\{u_6+15u_4u_2-10u_3^{\,2}\};\\
H_2 &= ((f,f)^2,f) = u_3,\\
H_4\cdot f^2 &= ((f,f)^2,f)\cdot f^2 = u_5+2u_2u_3,\\
H_6\cdot f^4 &= ((f,f)^6,f)\cdot f^4 = u_7+9u_2u_5-5u_3u_4,\quad \text{u.\,s.\,w.}
\end{aligned}
\]
Bestimmt man hieraus die Werthe von $u_2, u_3, u_4\dots u_7$, so erhält
man genau dieselben Functionen in $H$ und $G$, welche wir bereits
früher auf anderm Wege ermittelt haben. Eine independente
Darstellung der Schwesterform $u_\varrho$ ist bis jetzt noch nicht geliefert
worden.

\GOrnament

\clearpage\endgroup
\begingroup\renewcommand{\Here}{en}\renewcommand{\Other}{de}\renewcommand{\HereName}{English}\renewcommand{\OtherName}{German}
\bookmark[dest=\BookName en-title,level=0]{English AI translation}
\selectlanguage{english}\setcounter{footnote}{0}\setcounter{GorPart}{0}\FrontTitle{\vspace*{1.5\baselineskip}
{\large D\textsc{r}. PAUL GORDAN'S LECTURES}\\[1.1em]
{\scriptsize ON}\\[1.1em]
{\LARGE INVARIANT THEORY.}\\[1.5em]
\rule{3em}{0.4pt}\\[1.5em]
{\small EDITED}\\[0.9em]
{\scriptsize\bfseries BY}\\[0.9em]
{\bfseries D{\footnotesize R}. GEORG KERSCHENSTEINER.}\\[1.5em]
\rule{3em}{0.4pt}\\[1.5em]
{\small SECOND VOLUME:}\\[0.7em]
\gesperrt{BINARY FORMS.}
\vfill
\vfill
\gesperrt{LEIPZIG,}\\[0.5em]
{\scriptsize\bfseries\gesperrt{PRINTED AND PUBLISHED BY B. G. TEUBNER.}}\\[0.5em]
1887.}
\FrontHeading{preface}{III}{Preface.}
I have already spoken in the first volume of the relation of these lectures to the works on invariants hitherto published in German, as well as of the contents and aims of the present edition. Yet I may perhaps emphasize this one point once more: it is Gordan's theorem on the finiteness of the system of forms upon which the whole work is founded. I have always sought to preserve this common foundation, although in preparing the edition I allowed myself, for various reasons, to make fundamental changes in the arrangement, systematization, and division of the material.

Anyone who has ever undertaken to penetrate more deeply into a field as abstract as the theory of invariants, a field in which the unyielding character of the material sometimes presents no small difficulties for an attractive exposition, has perhaps felt more keenly than usual the need to grasp quickly the essential methods, their scope, and their inner connection. And anyone already at home in the field might expect from a new work, above all, a clear account of the growth of its several parts and of the boundaries that recent research in each has reached. I have sought to meet both needs.

Accordingly I brought together, in a first, self-contained group, the processes for invariant formations; in a second, the investigations on forms of the second, third, and fourth orders; and in a third, the theories that develop in particular from the fundamental theorem mentioned above.

I do not deny that, with this arrangement, the first part may in places present greater difficulties for study than the second or even the third, and I grant that in an oral exposition the teacher might begin with quadratic forms and, moving outward in concentric circles, might at the appropriate points
\Folio{IV}gradually develop the general theories. But a textbook allows related parts of one and the same field to be explored not only \gesperrt{in succession}, but also \gesperrt{side by side}; in particular, the study of the second part may here go hand in hand with that of the first as soon as the fundamental processes are understood in the simpler cases. Moreover, at every point I have sought, by a variety of examples and applications, to prepare the way for the theory or at least to elucidate it afterwards.

For me, however, the close kinship between the processes of forming invariants was too important for me to treat them in separate places at the cost of destroying the picture of their inner connection. For it is only by setting each theory and method against kindred theories and methods that one avoids overestimating or underestimating its proper significance. Here, then, the \gesperrt{process of convolution} appears as the fundamental operation out of which both the process of transvection and the Omega process are composed, the latter of which I should like to describe as a process of transvection for forms with \gesperrt{several} sets of variables; in the same way Aronhold's process is seen to be a process of polarization, except that the coefficients and the variables exchange their roles at the moment the process is applied.

By presenting the processes for invariant formations in their connection with one another, however, I also gave the other parts greater inner unity. To mention only a few examples, I was able to treat the complete theory of quadratic forms, as far as it is now known, in a single connected account, and the proof of the finiteness of the system of forms could now be given concisely and precisely, without extraneous intermediate theorems. For all the freedom of the exposition, I have nevertheless always confined myself to the material supplied by Gordan himself, with a few exceptions relating to the very latest work of other investigators. May this work, then, go before the mathematical world as a faithful reflection of his lectures and of his writings on the subject. In contrast to the tendency towards \gesperrt{generalization} that seems at present to pervade that world, may the many new results offered here in a familiar field also rekindle the desire for \gesperrt{deeper study} of a discipline.

\gesperrt{Nuremberg}, July 1887.

\noindent\hspace*{\fill}\textbf{Georg Kerschensteiner.}

\FrontHeading{contents}{V}{Contents.}
\InhKopf{Paragraph}{Page}
\InhTheil{First Part.}{Processes for invariant formations.}
\InhPar{1}{Linear transformation and the process of convolution.}
\Inh{1}{1--2}{Introduction of the symbolism}{1}
\Inh{3}{3}{Linear transformation}{3}
\Inh{4}{4}{Cogredience and contragredience}{4}
\Inh{5}{5}{Definition of invariants}{5}
\Inh{6}{6}{Definition of covariants}{6}
\Inh{7}{7}{Examples of simultaneous invariants and covariants}{7}
\Inh{8}{8}{Properties of invariants and covariants that can be read directly from the symbolic product}{8}
\Inh{9}{9}{Definition of the process of convolution}{10}
\Inh{10}{10}{Connection between the products arising by convolution}{11}
\Inh{11}{11}{The identity and product theorems}{12}
\Inh{12}{12}{An example of symbolic calculation}{14}
\InhPar{2}{Process of polarization.}
\Inh{13}{13}{Definition of the polar of simple forms}{17}
\Inh{14}{14--19}{Non-symbolic methods for polarization}{18}
\Inh{20}{20}{The Omega process}{22}
\Inh{21}{21--23}{Polars of a product of forms}{24}
\Inh{24}{24--25}{Adjacent terms of polars of a product of two forms}{25}
\Inh{26}{26--27}{Examples}{27}
\Inh{28}{28}{Non-symbolic method of polarization for more than two forms}{30}
\Inh{29}{29}{Examples}{30}
\Inh{30}{30}{Adjacent terms of polars of a product of more than two forms}{31}
\Inh{31}{31}{Polars with more than two sets of cogredient variables}{32}
\InhPar{3}{The process of transvection.}
\Inh{32}{32}{Definition}{33}
\Inh{33}{33}{The Omega process and the transvectant}{34}
\Inh{34}{34}{Transvectant of the polars of two forms}{35}
\Inh{35}{35}{Non-symbolic expression for the transvectant of two forms}{35}
\Inh{36}{36--37}{Examples}{37}
\NextFolio{VI}\Inh{38}{38}{Transvectants of products}{39}
\Inh{39}{39}{Examples}{40}
\Inh{40}{40--41}{Transvectants of the polars of products of forms}{41}
\Inh{42}{42--43}{Adjacent terms}{43}
\Inh{44}{44}{Difference between the transvectant and one of its terms}{47}
\Inh{45}{45--46}{Representation of a symbolic product as a sum of transvectants}{48}
\InhPar{4}{The simplest transvectants.}
\Inh{47}{47--48}{The Jacobian of two forms}{50}
\Inh{49}{49}{The Jacobian of the second polars of three forms}{53}
\Inh{50}{50}{Relations among three and among four binary forms}{54}
\Inh{51}{51}{The Jacobian $(f, \varphi)$ and the first polar $(f\cdot\varphi)_y$}{55}
\Inh{52}{52--53}{Jacobians of Jacobians}{56}
\Inh{54}{54--55}{The Hessian covariant}{58}
\InhPar{5}{Aronhold's process.}
\Inh{56}{56--57}{Definition of Aronhold's process for independent forms}{60}
\Inh{58}{58--59}{Examples}{62}
\Inh{60}{60--61}{Representation of the action of Aronhold's process on a symbolic product}{64}
\Inh{62}{62}{Aronhold's process when $f$ and $\varphi$ are covariant}{66}
\Inh{63}{63--64}{Example}{68}
\InhPar{6}{Combinants.}
\Inh{65}{65}{Definition of the combinant}{70}
\Inh{66}{66}{Combinants of a system of independent forms}{70}
\Inh{67}{67}{Example}{71}
\Inh{68}{68}{On a formal property of combinants}{72}
\Inh{69}{69}{Combinants of dependent forms}{73}
\Inh{70}{70--73}{Proofs of their combinant property $J_{f+\lambda\varphi} = u\,i$}{75}
\InhPar{7}{Process of series expansion.}
\Inh{74}{74}{Symbolic representation of forms $F$ with two sets of variables}{78}
\Inh{75}{75}{The elementary covariants of $F$.}{80}
\Inh{76}{76}{Relation of $F$ to its elementary covariants}{81}
\Inh{77}{77--81}{Series expansion of $F$ in powers of $(xy)$}{81}
\Inh{82}{82}{Examples}{86}
\Inh{83}{83--84}{Generalization of the series expansion}{87}
\Inh{85}{85}{Alternating and symmetric forms}{88}
\Inh{86}{86--87}{Inversion of the series}{89}
\InhPar{8}{Applications of the process of series expansion.}
\Inh{88}{88}{Purpose of the series expansion}{90}
\Inh{89}{89}{Transvectants of the form $f = a_x^4$ with its covariant $\Delta = (ab)^2\,a_x^2\,b_x^2$}{91}
\Inh{90}{90--92}{The asyzygetic covariants of degree three in the coefficients of $f = a_x^5$}{93}
\Inh{93}{93}{Hermite's law of reciprocity}{97}
\Inh{94}{94--97}{Representation by a symbolic product of a covariant expressed in the roots of $\varphi = A_x^m$}{98}
\NextFolio{VII}\Inh{98}{98}{On a property of certain covariants of degree three in the coefficients of $f = a_x^m$}{105}
\Inh{99}{99}{On Cayley's or Bézout's method of forming the discriminant}{108}
\InhPar{9}{Proof that every invariant and covariant can be represented by a symbolic product.}
\Inh{100}{100}{Statement of the problem for binary forms}{110}
\Inh{101}{101}{Rewriting the defining equation of an invariant}{111}
\Inh{102}{102}{First proof.}{112}
\Inh{103}{103}{Second proof}{113}
\Inh{104}{104--106}{Generalization of the second proof}{114}
\InhPar{10}{Partial differential equations for covariants and invariants.}
\Inh{107}{107}{Setting up the differential equations satisfied by the invariant $i$ of a single form}{119}
\Inh{108}{108}{The system of differential equations is complete}{122}
\Inh{109}{109--110}{Differential equations for simultaneous covariants and invariants}{123}
\Inh{111}{111}{Concept of the evectant}{127}
\Inh{112}{112}{Example}{127}
\Inh{113}{113}{Symbolic representation of the evectant process}{128}
\Inh{114}{114}{Transformation of the differential equations}{128}
\Inh{115}{115}{Evectants of combinants}{129}
\Inh{116}{116}{Second method of setting up the differential equations}{130}
\Inh{117}{117}{On an application of the evectant process}{132}
\InhTheil{Second Part.}{Forms of the second, third, and fourth orders.}
\InhPar{11}{The form of the second order: system of one form and of two simultaneous forms.}
\Inh{118}{118}{Overview of the investigations that follow}{135}
\Inh{119}{119}{System of a quadratic form}{136}
\Inh{120}{120}{Solution of the quadratic equation}{137}
\Inh{121}{121}{Discriminant of the quadratic form}{138}
\Inh{122}{122--126}{Construction of the simultaneous system of two quadratic forms}{138}
\Inh{127}{127}{Table of the relations between the forms of this system}{143}
\Inh{128}{128}{Condition for two quadratic forms to be proportional}{143}
\Inh{129}{129}{Condition for two quadratic forms to have a common linear factor}{144}
\Inh{130}{130}{Canonical form of two simultaneous quadratic forms}{145}
\InhPar{12}{The forms of the second order: system of three or more simultaneous forms.}
\Inh{131}{131--133}{The simultaneous system of three quadratic forms}{147}
\Inh{134}{134--135}{Relations between the forms of the system}{151}
\Inh{136}{136}{The simultaneous system of $n$ quadratic forms}{155}
\NextFolio{VIII}\InhPar{13}{Special quadratic forms.}
\Inh{137}{137}{Conjugate quadratic forms}{156}
\Inh{138}{138}{Canonical form of three conjugate forms (octahedron)}{156}
\Inh{139}{139--141}{The four quadratic forms of the cube}{158}
\Inh{142}{142}{a) Relations between the four forms}{161}
\InhSub{b) The six quadratic forms of the icosahedron}{163}
\InhPar{14}{The form of the third order.}
\Inh{143}{143}{Introductory remarks}{167}
\Inh{144}{144--147}{The reducents of this system}{168}
\Inh{148}{148}{Table of the forms of the system and the values of their transvectants}{172}
\Inh{149}{149}{The system of forms of $Q + \lambda f$}{173}
\Inh{150}{150}{Examples}{173}
\Inh{151}{151}{The discriminant}{174}
\Inh{152}{152--154}{Solution of cubic equations}{175}
\InhPar{15}{The system of forms of the quartic.}
\Inh{155}{155}{The fundamental invariants and covariants}{178}
\Inh{156}{156--161}{Proof of the finiteness of this system of covariants}{179}
\Inh{162}{162}{The fundamental relation between the five forms of the system}{182}
\Inh{163}{163--168}{The transvectants of $t$ with itself and with $f$ and $\Delta$}{183}
\InhPar{16}{Application of Aronhold's process to the system of forms of the quartic.}
\Inh{169}{169}{Effect of the process on the ground forms}{186}
\Inh{170}{170}{The combinants of $\varphi = kf + \lambda\Delta$}{188}
\Inh{171}{171}{Calculation of $\Delta_\varphi$}{188}
\Inh{172}{172}{Calculation of $i_\varphi$ and $j_\varphi$}{189}
\InhPar{17}{The quartic equation.}
\Inh{173}{173}{The discriminant}{191}
\Inh{174}{174--175}{Cayley's solution of the quartic equation}{192}
\Inh{176}{176}{Condition for $f = a_x^4 = 0$ to have three equal roots}{195}
\Inh{177}{177}{Condition for $f = a_x^4 = 0$ to be a perfect square}{196}
\InhPar{18}{Normal form of $f = a_x^4$; transformation to the normal form.}
\Inh{178}{178}{The system of forms of the normal form}{198}
\Inh{179}{179}{Transformation to the normal form $x_1^4 + 6\,m\,x_1^2x_2^2 + x_2^2$\,\footnote{Translator's note: The last term should be the fourth power of the second variable, not its square. The normal form in no.~178 is homogeneous of order four.}}{199}
\Inh{180}{180}{Calculation of the parameter $m$ of the normal form}{200}
\Inh{181}{181}{Calculation of the modulus of the transformation from the parameter $m$}{201}
\Inh{182}{182}{Rational transformation of the quartic form}{202}
\Inh{183}{183}{The cross-ratio of the four roots of $a_x^4 = 0$}{203}
\InhPar{19}{On the forms for which $(f, f)^4 = 0$.}
\Inh{184}{184}{Introductory remarks}{204}
\Inh{185}{185}{The coefficient relations arising from $(f, f)^4 = 0$}{204}
\Inh{186}{186--187}{Forms with multiple roots}{206}
\NextFolio{IX}\Inh{188}{188}{Forms $f$ without multiple roots}{209}
\Inh{189}{189}{The forms of the tetrahedron and octahedron}{210}
\Inh{190}{190}{The icosahedral form}{212}
\Inh{191}{191}{General considerations on regular solids}{213}
\Inh{192}{192}{The octahedral irrationality}{214}
\Inh{193}{193}{The tetrahedral irrationality}{215}
\Inh{194}{194}{Solution of the octahedral equation}{216}
\Inh{195}{195}{Solution of the equation of the fourth degree}{217}
\InhTheil{Third Part.}{Systems of single and simultaneous forms of higher order.}
\InhPar{20}{Transvection of systems.}
\Inh{196}{196}{Concept of a system in general}{221}
\Inh{197}{197--198}{Transvection of two systems}{221}
\Inh{199}{199}{Theorem on the system which arises by transvection of two \gesperrt{finite} systems}{223}
\Inh{200}{200}{Concept of a complete system}{224}
\Inh{201}{201}{Theorem on the system which arises by transvection of two \gesperrt{complete} systems}{225}
\Inh{202}{202}{Concept of a relatively complete system}{227}
\Inh{203}{203--204}{Two theorems on \gesperrt{relatively complete} systems}{227}
\InhPar{21}{Proof of the finiteness of the system of forms of a binary form.}
\Inh{205}{205}{Outline of the proof}{231}
\Inh{206}{206}{Construction of the auxiliary systems $(B^{(k)})$}{232}
\Inh{207}{207}{Property of these systems}{233}
\Inh{208}{208}{Summary of the concepts}{235}
\Inh{209}{209}{Proof of finiteness}{235}
\InhPar{22}{The system of forms of the quintic.}
\Inh{210}{210}{Construction of the systems $(A^{(k)})$ and $(B^{(k)})$}{236}
\Inh{211}{211--212}{Transvection of these systems}{237}
\Inh{213}{213}{Table of the 23 forms of the system}{240}
\Inh{214}{214}{Inherited forms}{241}
\Inh{215}{215}{Definition of the form $j$}{242}
\Inh{216}{216--220}{Replacement of the forms of the system by one of their terms}{243}
\Inh{221}{221}{Table of the symbolic products now introduced for certain forms of the system}{247}
\InhPar{23}{Relations between the forms of the system.}
\Inh{222}{222}{The squares of the four linear covariants $\alpha$, $\beta$, $\gamma$, $\delta$}{247}
\Inh{223}{223}{The six simultaneous invariants $M$, $N$, $P$, $R$, etc.\ of these covariants}{248}
\Inh{224}{224}{Calculation of $N$}{249}
\NextFolio{X}\Inh{225}{225}{Proof of the relation $(f, \tau)^2 = -\left\{\frac{2}{3}\,Aj + i\alpha\right\}$}{249}
\Inh{226}{226}{Calculation of $M$}{250}
\Inh{227}{227}{The transvectants of the quadratic forms $i$, $\tau$, $\vartheta$ with one another}{251}
\Inh{228}{228}{The transvectants of $\vartheta$ with $\alpha$, $\beta$, $\gamma$, $\delta$}{252}
\InhPar{24}{Typical representation of the quintic.}
\Inh{229}{229}{Concept of typical representation}{253}
\Inh{230}{230}{The transvectants $(f, \alpha^\varrho)^\varrho$}{254}
\Inh{231}{231}{Calculation of the typical coefficients}{255}
\Inh{232}{232}{Typical representation of the form $j$}{256}
\Inh{233}{233}{Representation of $f = a_x^5$ by three fifth powers}{257}
\Inh{234}{234--235}{Typical representation of the form $f$ when $C = 0$}{258}
\Inh{236}{236--237}{The invariant $C$ is equal to the resultant of $j$ and $i$}{260}
\Inh{238}{238}{Typical representation of $f$ when $B = 0$}{263}
\Inh{239}{239}{Proof of the auxiliary theorem for this case: $(f, \gamma) = \frac{3}{2}\,\tau^2 + B\cdot(f, j)^2$}{263}
\Inh{240}{240}{Calculation of the typical coefficients when $B = 0$}{265}
\InhPar{25}{The discriminant and the solution of the quintic equation.}
\Inh{241}{241--242}{Two methods for calculating the discriminant}{266}
\Inh{243}{243}{Solution of special quintic equations}{269}
\Inh{244}{244}{First case: $R = 0$, $M \gtrless 0$, $N \gtrless 0$}{270}
\Inh{245}{245--246}{Second case: $R = 0$, $M = 0$, $N = 0$, hence also $\alpha = 0$}{270}
\Inh{247}{247}{Third case: $A = 0$, $B = 0$, $C = 0$, $\alpha = 0$, $j \gtrless 0$}{273}
\Inh{248}{248}{Fourth case: $B = 0$, $C = 0$, $\alpha = 0$, $j = 0$, $A \gtrless 0$}{273}
\Inh{249}{249}{Fifth case: $A = 0$, $B = 0$, $C = 0$, $\alpha = 0$, $j = 0$}{274}
\InhPar{26}{The system of forms of the sextic.}
\Inh{250}{250}{Construction of the systems $(A^{(i)})$ and $(B^{(i)})$}{275}
\Inh{251}{251}{Method of transvecting the two systems}{275}
\Inh{252}{252--257}{The reducents}{276}
\Inh{258}{258}{Review}{279}
\Inh{259}{259--260}{Determination of the forms of the complete system}{280}
\Inh{261}{261}{Table of the forms of the system}{283}
\InhPar{27}{Relations between forms of the system.}
\Inh{262}{262}{Introduction of terms of transvectants in place of the transvectants themselves}{283}
\Inh{263}{263}{The six quadratic forms of the system}{284}
\Inh{264}{264}{The five invariants of the system}{286}
\Inh{265}{265}{The second transvectants of $\Delta$ and $k$ with the quadratic forms $l$, $m$, $n$}{286}
\Inh{266}{266}{The transvectants of $f$ with products of $l$, $m$, $n$}{287}
\Inh{267}{267}{The invariants of the simultaneous system $l$, $m$, $n$}{290}
\Inh{268}{268}{The relation for the skew invariant}{291}
\NextFolio{XI}\InhPar{28}{The discriminant of the sextic and irrational relations.}
\Inh{269}{269--271}{Calculation of the discriminant}{291}
\Inh{272}{272}{Irrational relations among combinants}{295}
\Inh{273}{273--276}{As an example, the Jacobian of order six for two quartic forms $f$ and $\varphi$}{296}
\Inh{277}{277}{Concluding remarks}{301}
\InhPar{29}{Typical representation of the sextic.}
\Inh{278}{278--280}{Typical representation in the general case}{302}
\Inh{281}{281}{The special case $R = 0$}{304}
\InhPar{30}{Solution of special equations of the sixth degree.}
\Inh{282}{282}{Overview}{306}
\Inh{283}{283}{First case: $R = 0$, $A_{\nu\nu} \gtrless 0$}{307}
\Inh{284}{284--292}{Second case: $R = 0$, $A_{\nu\nu} = 0$}{308}
\Inh{293}{293}{Third case: $A = 0$, $C = 0$}{318}
\Inh{294}{294}{Fourth case: $B = \frac{7}{50}\,A^2$, $C = -\frac{9}{500}\,A^3$}{319}
\InhPar{31}{Simultaneous system of a quadratic and a cubic form.}
\Inh{295}{295}{General considerations}{320}
\Inh{296}{296--299}{Construction of the simultaneous system of $f = a_x^2$ and $\varphi = \alpha_x^3$}{321}
\Inh{300}{300}{Introduction of terms of transvectants in place of the forms of the system}{323}
\Inh{301}{301--303}{Relations between the forms of the system}{324}
\Inh{304}{304}{Typical representation: General case}{327}
\Inh{305}{305}{Typical representation: Exceptional cases}{328}
\Inh{306}{306}{Resultant of $f$ and $\varphi$}{329}
\InhPar{32}{Simultaneous system of two cubic forms.}
\Inh{307}{307--309}{Construction of the system}{330}
\Inh{310}{310--314}{The linear forms $p$ and $\pi$ of the system}{334}
\Inh{315}{315}{The quartic covariant $\vartheta$}{338}
\Inh{316}{316}{The cubic and quadratic covariants}{339}
\Inh{317}{317}{The four linear forms $(\Delta, p)$, $(\Delta, \pi)$, $(\nabla, p)$, $(\nabla, \pi)$}{340}
\Inh{318}{318}{Further linear forms}{340}
\Inh{319}{319}{The invariants}{342}
\Inh{320}{320--321}{The relation among invariants for $2\,\Omega^2$ and $\Omega\cdot J$}{344}
\Inh{322}{322}{Summary}{345}
\InhPar{33}{Applications of the simultaneous system of two cubic forms.}
\Inh{323}{323}{Typical representation of the quadratic covariants $\Delta$, $\Theta$, $\nabla$}{346}
\Inh{324}{324}{The typical coefficients of $f$ and $\varphi$}{347}
\Inh{325}{325--326}{The typical representations of $f$ and $\varphi$ are given by the partial derivatives of $F = -8\,\Omega^3(f\pi + \varphi p)$}{348}
\NextFolio{XII}\Inh{327}{327}{The resultant of $f$ and $\varphi$}{350}
\Inh{328}{328--331}{Cases in which the typical representation is impossible}{350}
\InhPar{34}{The associated forms.}
\Inh{332}{332}{Introductory remarks}{354}
\Inh{333}{333}{Every symbolic product is equal to a rational function of covariants, with a power of $f$ as denominator}{355}
\Inh{334}{334}{The forms $\Psi_k = a_x^{n-k}(af)$ have $f$ as a factor\footnote{Translator's note: The bracket should be raised to the power \textit{k}. It is linear in the first symbol and must supply the \textit{k} occurrences of that symbol missing from the preceding factor.}}{356}
\Inh{335}{335}{Definition of the associated forms $u_k$}{357}
\Inh{336}{336--337}{Place of the associated forms in the complete system}{358}
\begin{center}
\rule{4em}{0.4pt}
\end{center}
\InhEnd

\NextFolio{1}\GTheil{First Part.}{Processes for invariant formations.}
\SecMark{Linear transformation and the process of convolution}\GSec{1}{Linear transformation and the process of convolution.}
\Art{1}{1}{1. Introduction of the symbolism}\textit{Introduction of the symbolism.} Every homogeneous algebraic expression of the $n^{\text{th}}$ order in two variables $x_1$ and $x_2$ is called a ``\Example{8}binary form''. The general expression for such a binary form is:
\weq{1}{f(x) = ax_1{}^n + bx_1{}^{n-1}x_2 + cx_1{}^{n-2}x_2{}^2 + \cdots + qx_2{}^n.}
In many investigations it is more convenient to replace the ordinary coefficients $a$, $b$, $c \ldots$ etc. by quantities multiplied by binomial coefficients, thus writing $f(x)$ in the form:\footnote{Translator's note: In (2) the first coefficient should be \ensuremath{\bar a_0}, as in the \Example{80}symbolic correspondence below.}
\weq{2}{f(x) = a_0x_1{}^n + \binom{n}{1}\bar a_1x_1{}^{n-1}x_2 + \binom{n}{2}\bar a_2x_1{}^{n-2}x_2{}^2 + \cdots \bar a_nx_2{}^n.}
One can go a step further. The algebraic expression on the right recalls in more than one respect the binomial expansion
\weq{3}{(a_1x_1+a_2x_2)^n = a_1{}^nx_1{}^n + \binom{n}{1}a_1{}^{n-1}a_2x_1{}^{n-1}x_2 + \binom{n}{2}a_1{}^{n-2}a_2{}^2x_1{}^{n-2}x_2{}^2 + \ldots a_2{}^nx_2{}^n,}
which has in common with the representation (2) its homogeneity in $x_1$ and $x_2$, the number and dimensions of its terms, and the binomial coefficients. If we further stipulate that the $(n+1)$ constants of the form $f(x)$ are to be characterized by the $(n+1)$ products $a_1{}^n$, $a_1{}^{n-1}a_2$, $a_1{}^{n-2}a_2{}^2\ldots a_2{}^n$, then the binary form $f(x)$ is also completely defined by the symbolic expression:
\[
f(x) = (a_1x_1 + a_2x_2)^n = a_x{}^n,
\]
under which the following convention
\[
\begin{array}{lcccl}
a_1{}^n & \text{as a} & \text{symbol} & \text{for} & \bar a_0 \\
a_1{}^{n-1}a_2 & \text{\quotedblbase } & \text{\quotedblbase } & \text{\quotedblbase } & \bar a_1 \\
a_1{}^{n-2}a_2{}^2 & \text{\quotedblbase } & \text{\quotedblbase } & \text{\quotedblbase } & \bar a_2 \\
\hdotsfor{5} \\
a_2{}^n & \text{as a} & \text{symbol} & \text{for} & \bar a_n
\end{array}
\]
is to hold.

\NextFolio{2}\Art{2}{2}{2. Several symbols for one and the same form f}\textit{Several symbols for one and the same form $f$.} This single set of symbols
\[
a_1{}^{n-k}a_2{}^k = \bar a_k
\]
does not suffice, however, to represent an arbitrary combination of the coefficients of $f$ symbolically in such a way that, conversely, the actual expression can be recovered uniquely from the symbolic one. For example, the product $\bar a_2\cdot\bar a_3$ would be represented symbolically by
\[
\bar a_2\cdot\bar a_3 = a_1{}^{n-2}a_2{}^2\cdot a_1{}^{n-3}a_2{}^3 = a_1{}^{2n-5}a_2{}^5
\]
but conversely, from the expression $a_1{}^{2n-5}a_2{}^5$ the product of the actual coefficients can no longer be determined uniquely. The same expression can also serve as a symbol for $\bar a_0\cdot\bar a_5$ and $\bar a_1\cdot\bar a_4$. This ambiguity can be avoided, however, if alongside the one set of symbols $a_1{}^{n-k}a_2{}^k$ one introduces as many further sets of symbols $b_1{}^{n-k}b_2{}^k$, $c_1{}^{n-k}c_2{}^k$, \ldots\ etc., as there are non-symbolic factors $\bar a_k$ in the term in question of the expression in the coefficients. In this case the symbolic expressions\footnote{Translator's note: In the first display, read \ensuremath{b_2^3} for \ensuremath{b_3} and \ensuremath{c_2^2} for \ensuremath{c_2}. The monomial for a coefficient of index \ensuremath{k} has total degree \ensuremath{n} in its own set of symbols and exponent \ensuremath{k} on the second component.}
\[
\begin{aligned}
\bar a_2\cdot\bar a_3 &= a_1{}^{n-2}a_2{}^2\cdot b_1{}^{n-3}b_3 = c_1{}^{n-2}c_2\cdot d_1{}^{n-3}d_2{}^3 = \text{etc.}\\
\bar a_4{}^3 &= a_1{}^{n-4}a_2{}^4\cdot b_1{}^{n-4}b_2{}^4\ c_1{}^{n-4}c_2{}^4 = \text{etc.}\,,
\end{aligned}
\]
can be interpreted in only one way in either direction, whatever the order of the symbolic factors on the right. The form $f$ itself is then represented equally well by each of the symbolic products
\[
f = a_x^n = b_x^n = c_x^n = d_x^n = \text{etc.}
\]

This symbolism, which we shall now use in most of our investigations, was first introduced by Aronhold (Crelle's Journal, vols. 39 and 55) and systematically developed by Clebsch (Crelle's Journal, vol. 59). Somewhat earlier than these two, Cayley had developed another symbolic method, which is set out in volume 30 of Crelle's Journal, 1846. Both methods prove equally fruitful for the investigations of invariant theory.

\textit{Example.} The quadratic binary form
\[
f(x) = \bar a_0x_1{}^2 + 2\bar a_1x_1x_2 + \bar a_2x_2{}^2
\]
is represented symbolically by
\[
f = a_1{}^2x_1{}^2 + 2a_1a_2x_1x_2 + a_2{}^2x_2{}^2 = a_x{}^2 = b_x{}^2 = c_x{}^2 = \text{etc.}
\]
Its discriminant, as is well known (see also vol. I, no.~182), is
\[
\Delta_f = \bar a_0\,\bar a_2 - \bar a_1{}^2.
\]
\Folio{3}On introducing the symbolic coefficients, this expression in the coefficients becomes
\[
\Delta_f = a_1{}^2b_2{}^2 - a_1a_2b_1b_2,
\]
or again
\[
\Delta_f = b_1{}^2a_2{}^2 - b_1b_2a_1a_2.
\]
By adding these two expressions one obtains
\[
2\Delta_f = (a_1b_2 - b_1a_2)^2 = (ab)^2 \quad \text{(see also vol. I, no.~18)}
\]
as a simple symbolic representation of the discriminant of $f$.

\Art{3}{3}{3. Linear transformation}\textit{\Example{50}Linear transformation.} We shall first investigate how a linear transformation changes the symbolic expression of a binary form, and for this purpose confine ourselves to a simple example. We subject the quadratic form
\weq{1}{f(x) = a_x{}^2 = \bar a_0x_1{}^2 + 2\bar a_1x_1x_2 + \bar a_2x_2{}^2}
to the linear transformation:
\weq{I}{\left.\begin{aligned}
x_1 &= \xi_1y_1 + \eta_1y_2 \\
x_2 &= \xi_2y_1 + \eta_2y_2.
\end{aligned}\right\}}
We call the determinant
\[
\Delta = \begin{vmatrix} \xi_1 & \eta_1 \\ \xi_2 & \eta_2 \end{vmatrix} = (\xi\eta)
\]
of the coefficients of the substitution the ``modulus'' of the transformation. Substitution of (I) in (1) gives:\footnote{Translator's note: The unbarred \ensuremath{a_1} in the first line of the expansion should be \ensuremath{\bar a_1}, the coefficient used in (1) and in the collected terms below.}
\[
\begin{aligned}
\varphi(y) &= \bar a_0(\xi_1y_1+\eta_1y_2)^2 + 2a_1(\xi_1y_1+\eta_1y_2)(\xi_2y_1+\eta_2y_2)
\\
&\quad + \bar a_2(\xi_2y_1+\eta_2y_2)^2 \\
&= y_1{}^2(\bar a_0\xi_1{}^2 + 2\bar a_1\xi_1\xi_2 + \bar a_2\xi_2{}^2) \\
&\quad + 2y_1y_2(\bar a_0\xi_1\eta_1 + \bar a_1(\xi_2\eta_1+\xi_1\eta_2) + \bar a_2\xi_2\eta_2) \\
&\quad + y_2{}^2(\bar a_0\eta_1{}^2 + 2\bar a_1\eta_1\eta_2 + \bar a_2\eta_2{}^2).
\end{aligned}
\]
If in this expansion we set\footnote{Translator's note: In the middle line of (II), read \ensuremath{\bar a_0\xi_1\eta_1} for \ensuremath{\bar a_0\xi_1y_1}. The first term in the coefficient of \ensuremath{2y_1y_2} comes from the cross term of \ensuremath{\bar a_0(\xi_1y_1+\eta_1y_2)^2}.}
\weq{II}{\left.\begin{aligned}
\bar a_0\xi_1{}^2 + 2\bar a_1\xi_1\xi_2 + \bar a_2\xi_2{}^2 &= \bar A_0 \\
\bar a_0\xi_1y_1 + \bar a_1(\xi_2\eta_1+\xi_1\eta_2) + \bar a_2\xi_2\eta_2 &= \bar A_1
\\
\bar a_0\eta_1{}^2 + 2\bar a_1\eta_1\eta_2 + \bar a_2\eta_2{}^2 &= \bar A_2
\end{aligned}\right\}}
then the transformation (I) takes $f(x)$ into
\weq{2}{\varphi(y) = \bar A_0y_1{}^2 + 2\bar A_1y_1y_2 + \bar A_2y_2{}^2.}
If we now introduce into $f(x)$, for the \Example{87}non-symbolic coefficients $\bar a_0$, $\bar a_1$, $\bar a_2$, the symbols $a_1{}^2$, $a_1a_2$, $a_2{}^2$, and similarly introduce, for the coefficients $\bar A_0$, $\bar A_1$, $\bar A_2$ of the transformed form $\varphi(y)$, the symbols $A_1{}^2$, $A_1A_2$, $A_2{}^2$, then the relations (II) take the form:
\[
\FolioM{4}\begin{aligned}
(a_1\xi_1+a_2\xi_2)^2 &= a_\xi{}^2 = A_1{}^2 = \bar A_0 \\
(a_1\xi_1+a_2\xi_2)(a_1\eta_1+a_2\eta_2) &= a_\xi a_\eta = A_1A_2 = \bar A_1 \\
(a_1\eta_1+a_2\eta_2)^2 &= a_\eta{}^2 = A_2{}^2 = \bar A_2.
\end{aligned}
\]
In the same way, for the coefficients $\bar A_2$\footnote{Translator's note: Read \ensuremath{\bar A_k}. The relations that follow hold for every coefficient.} of the transformed form $\varphi = A_y^n$ obtained from a form $f = a_x^n$, we get the relations:
\[
\bar A_k = A_1{}^{n-k}A_2{}^k = (a_1\xi_1+a_2\xi_2)^{n-k}(a_1\eta_1+a_2\eta_2)^k = a_\xi{}^{n-k}a_\eta^k.
\]
From this we recognize the following law:
\begin{quote}
``If the original form is denoted by $f = a_x^n$ and the transformed form by $\varphi = A_y^n$, then the symbolic coefficients $A_1$, $A_2$ are obtained from the symbolic coefficients $a_1$, $a_2$ by the transformation:
\weq{III}{\left.\begin{aligned}
A_1 &= \xi_1a_1+\xi_2a_2 = a_\xi \\
A_2 &= \eta_1a_1+\eta_2a_2 = a_\eta
\end{aligned}\right\}}
a transformation which has the same modulus $\Delta$ as (I) and differs from the original transformation (I) only in that the rows and columns of its coefficients are interchanged.''
\end{quote}

\Art{4}{4}{4. Cogredience and contragredience}\textit{Cogredience and \Example{14}contragredience.} The quantities $a_i$ on the one hand and the quantities $x_i$ on the other are brought by the transformation into a certain relation, which has been called \gesperrt{contragredience}. For while the quantities $x_i$ pass by substitution (I) into the new variables $y_i$, the quantities $a_i$ are transformed by substitution (III) into the new quantities $A_i$. Substitutions (I) and (III) are called contragredient substitutions, and for this very reason the quantities $a_i$ and $x_i$ are called \gesperrt{contragredient} quantities.

Quantities which undergo the same substitutions are called \gesperrt{\Example{11}cogredient} quantities. Thus in the next section we shall meet forms with two sets of variables $x$ and $y$, which we shall have to call cogredient.

In the case of \gesperrt{binary} forms, however, cogredient and contragredient quantities are not essentially different. For if we solve the substitutions (III) for $a_1$ and $a_2$, we find
\[
\begin{aligned}
(-a_2)\cdot\Delta &= \xi_1(-A_2) + \eta_1A_1 \\
a_1\cdot\Delta &= \xi_2(-A_2) + \eta_2A_1.
\end{aligned}
\]
Thus for $-a_2$ and $a_1$ the transformation is exactly the same as for $x_1$ and $x_2$; or, in other words, $x_1$ and $x_2$ are cogredient with $-a_2$ and $a_1$. --- We shall often make use of this property later, when in symbolic products we replace, in accordance with this cogredience, $x_1$ by $-a_2$ and $x_2$ by $a_1$.

\NextFolio{5}\Art{5}{5}{5. Definition of invariants}\textit{Definition of \Example{43}invariants.} If we now consider two sets of symbolic coefficients $A$ and $B$, namely
\[
\begin{array}{ll}
A_1 = a_1\xi_1 + a_2\xi_2 & B_1 = b_1\xi_1+b_2\xi_2\\
A_2 = a_1\eta_1+a_2\eta_2, & B_2 = b_1\eta_1+b_2\eta_2
\end{array}
\]
and form from them the determinant
\[
\begin{vmatrix} A_1 & A_2\\ B_1 & B_2 \end{vmatrix} = (AB),
\]
then by the multiplication law for determinants (vol.\,I, no.~70)
\weq{1}{(AB) = \Delta\,.\,(ab),}
where $\Delta$ is the modulus of transformation (I) in no.~\XR{3}.

If, therefore, we have any product of such determinants $(AB)$, say $(AB)^\mu(AC)^\nu(BC)^\varrho$, the following relation always holds:
\weq{2}{(AB)^\mu(AC)^\nu(BC)^\varrho = \Delta^{\mu+\nu+\varrho}\cdot(ab)^\mu(ac)^\nu(bc)^\varrho.}
It tells us:
\begin{quote}
``An arbitrary product of determinants $(ab)\ldots$ formed from symbolic coefficients $a, b, c\ldots$ does not change [apart from the factor $\Delta^\lambda$ arising from the modulus of the substitution] when the form
\[
f = a_x^n = b_x^n = c_x^n = \text{etc.}
\]
is transformed linearly. For the same product formed from the coefficients of the transformed form
\[
\varphi = A_y^n = B_y^n = C_y^n = \text{etc.}
\]
differs in value from the former only by a known power of the modulus, as relation (1) shows.''
\end{quote}
One sees that such symbolic products of determinants are algebraic expressions unchanged by linear transformations. They always represent combinations of the actual coefficients of $f$, provided only that each symbol $a, b, c$ occurs to a power equal to the order of the form $f$ in $x$. Thus for every form $f$ there exist certain further algebraic forms in its coefficients which remain unchanged under a linear transformation.

We call these ``invariants'' of $f$, and every symbolic product
\weq{3}{i = (ab)^\mu(ac)^\nu(bc)^\varrho\ldots}
represents such an invariant, provided that the sum of all the exponents of $a$, and likewise of $b, c$ etc., is equal to $n$, where $n$ denotes the order of $f$ in $x$.

\Folio{6}The equation\footnote{Translator's note: The exponent of \ensuremath{\Delta} is the sum of all the bracket exponents present: \ensuremath{\mu+\nu+\varrho+\cdots} if the product continues beyond the three factors shown. This power of \ensuremath{\Delta} is followed by a single multiplication dot, as in (2).}
\weq{4}{(AB)^\mu(AC)^\nu(BC)^\varrho\ldots = \Delta^{\mu+\nu+\varrho}\cdot\cdot(ab)^\mu(ac)^\nu(bc)^\varrho\ldots}
is therefore the defining equation for invariants. It says:
\begin{quote}
``An invariant is a combination of the coefficients of $f$ which has the property of remaining unchanged in value apart from a known factor $\Delta^\lambda$, whether it is formed from the coefficients of the original form or from those of the transformed form.''
\end{quote}

\textit{Remark.} We have seen in no.~\XR{3} that under a linear transformation the symbol $a_1$ passes into $a_\xi$ and the symbol $a_2$ into $a_\eta$. If, then, in the non-symbolic expression for the invariant $i$ we replace the coefficient $\bar a_0=a_1{}^n$ by $a_\xi{}^n$, $\bar a_1=a_1{}^{n-1}a_2$ by $a_\xi{}^{n-1}a_\eta$, etc., we obtain the corresponding invariant $I$ of the transformed form. But since, by the defining equation (4), the relation
\[
I = \Delta^\lambda\,.\,i
\]
must hold, it follows by the same reasoning that we used in vol.\,I, no.~141, in examining the resultant of two forms, that every invariant is \gesperrt{\Example{40}homogeneous} and \gesperrt{\Example{47}isobaric}, of \Example{33}weight $\lambda$.

\Art{6}{6}{6. Definition of covariants}\textit{Definition of \Example{15}covariants.} The \Example{66}symbolic product $i$ (no.~\XR{5}, (3)) retains this invariant property even when we multiply it by symbolic factors $a_x, b_x, c_x\ldots$. For a linear transformation merely carries such a linear factor into another linear factor. Indeed, if one multiplies the first of the relations (III),
\[
\begin{aligned}
A_1 &= \xi_1 a_1 + \xi_2 a_2\\
A_2 &= \eta_1 a_1 + \eta_2 a_2
\end{aligned}
\]
by $y_1$, the second by $y_2$, and adds, one obtains:
\[
A_1y_1 + A_2y_2 = a_1(\xi_1y_1+\eta_1y_2) + a_2(\xi_2y_1+\eta_2y_2)
\]
or
\[
A_y = a_x.
\]
A symbolic product of this kind which, besides the determinants $(ab), (bc), \ldots$ etc.\ldots,---which we shall henceforth call factors of the second kind or \gesperrt{\Example{49}bracket factors},---also contains factors $a_x, b_x, c_x, \ldots$ etc., i.e. \gesperrt{factors of the \Example{24}first kind}, is called a \gesperrt{covariant}.

Hence the defining equation for covariants is:
\weq{5}{(AB)^\mu(AC)^\nu(BC)^\varrho\ldots A_y^\sigma B_y^\tau C_y^\varkappa\ldots = \Delta^{\mu+\nu+\varrho\cdot\cdot}\cdot(ab)^\mu(ac)^\nu(bc)^\varrho\ldots a_x^\sigma b_x^\tau c_x^\varkappa\ldots}
\Folio{7}It says: ``A covariant is a combination of the coefficients and variables of $f$ which has the property, when $f$ is transformed linearly, of changing only by a factor $\Delta^\lambda$.''

Here too, if the symbolic product is to be an actual covariant of the $n^{\text{th}}$-order form $f=a_x^n$, every symbol must occur to a power equal to $n$, i.e. we must have:
\weq{6}{\left.\begin{aligned}
\mu+\nu+\sigma\ldots &= n\\
\mu+\varrho+\tau\ldots &= n\\
\nu+\varrho+\varkappa\ldots &= n
\end{aligned}\right\}.}

\Art{7}{7}{7. Examples of simultaneous invariants}\textit{Examples of \Example{78}simultaneous invariants.} A symbolic product such as (4) or (5) can also represent a combination of the coefficients of different forms
\[
f = a_x^n, \quad \varphi = b_x^m, \quad \psi = c_x^r\ldots
\]
and we then call it a ``\gesperrt{simultaneous} invariant or covariant'' of these forms, as the case may be. In this case we must of course have:
\weq{7}{\left.\begin{aligned}
\mu+\nu+\sigma\ldots &= n\\
\mu+\varrho+\tau\ldots &= m\\
\nu+\varrho+\varkappa\ldots &= r
\end{aligned}\right\}.}
The \Example{76}resultant of two forms is, for example, such a simultaneous invariant. (See vol.\,I, no.~147.) The bracket factor $(a\alpha)$ can likewise be regarded as a simultaneous invariant of the two linear forms
\[
\begin{aligned}
f &= a_1x_1 + a_2x_2\\
\varphi &= \alpha_1x_1 + \alpha_2x_2
\end{aligned}
\]

The determinant of the coefficients of three quadratic forms
\[
\begin{aligned}
f &= \bar a_0x_1{}^2+2\bar a_1x_1x_2+\bar a_2x_2{}^2\\
\varphi &= \bar b_0x_1{}^2+2\bar b_1x_1x_2+\bar b_2x_2{}^2\\
\psi &= \bar c_0x_1{}^2+2\bar c_1x_1x_2+\bar c_2x_2{}^2
\end{aligned}
\]
is likewise a simultaneous invariant. For if one introduces the symbolic coefficients into the determinant
\[
R = \begin{vmatrix}
\bar a_0 & \bar a_1 & \bar a_2\\
\bar b_0 & \bar b_1 & \bar b_2\\
\bar c_0 & \bar c_1 & \bar c_2
\end{vmatrix}
\]
it becomes
\[
R = \begin{vmatrix}
a_1{}^2 & a_1a_2 & a_2{}^2\\
b_1{}^2 & b_1b_2 & b_2{}^2\\
c_1{}^2 & c_1c_2 & c_2{}^2
\end{vmatrix}.
\]
\Folio{8}This determinant has the value (see vol.\,I, no.~40, Remark)
\[
R = (ab)(bc)(ac).
\]
The function $R$ can therefore be represented by a symbolic product and is consequently an invariant.

\textit{Examples of invariants and covariants of individual forms.} The cubic form
\[
f(x) = a_x{}^3 = b_x{}^3 = c_x{}^3 = d_x{}^3 = \ldots =
\bar a_0x_1{}^3+3\bar a_1x_1{}^2x_2+3\bar a_2x_1x_2{}^2+\bar a_3x_2{}^3
\]
has a covariant $(ab)^2a_xb_x$. Its non-symbolic form is obtained by replacing the symbolic coefficients in the product\footnote{Translator's note: In the factored line the last term of the second factor should be \ensuremath{a_2b_2x_2^2}, since it comes from multiplying the two terms in \ensuremath{x_2}. In the coefficient of \ensuremath{x_1x_2}, the second term should be \ensuremath{-2a_1^2a_2b_1b_2^2}, from multiplying \ensuremath{-2a_1a_2b_1b_2} by \ensuremath{a_1b_2}. In the coefficient of \ensuremath{x_2^2}, the last term should be \ensuremath{a_2^3b_1^2b_2}, from multiplying \ensuremath{b_1^2a_2^2} by \ensuremath{a_2b_2}.}
\[
\begin{aligned}
\Pi &= (a_1b_2-b_1a_2)^2(a_1x_1+a_2x_2)(b_1x_1+b_2x_2)\\
&= (a_1{}^2b_2{}^2-2a_1a_2b_1b_2+b_1{}^2a_2{}^2)(a_1b_1x_1{}^2+(a_1b_2+b_1a_2)x_1x_2+a_2b_2x_2)\\
&= (a_1{}^3b_1b_2{}^2-2a_1{}^2a_2b_1{}^2b_2+a_1a_2{}^2b_1{}^3)x_1{}^2\\
&\quad + (a_1{}^3b_2{}^3-2a_1{}^2a^2b_1b_2{}^2+a_1a_2{}^2b_1{}^2b_2+\cdots)x_1x_2\\
&\quad + (a_2a_1{}^2b_2{}^3-2a_1a_2{}^2b_1b_2{}^2+a_1{}^2a_2b_1{}^2b_2)x_2{}^2
\end{aligned}
\]
by the non-symbolic coefficients.

One obtains:
\[
\tfrac{1}{2}\Pi = (a_0a_2-a_1{}^2)x_1{}^2+(a_0a_3-a_1a_2)x_1x_2+(a_1a_3-a_2{}^2)x_2{}^2.
\]
For the quartic form\footnote{Translator's note: The first and last terms of the coefficient expansion should be \ensuremath{a_0x_1^4} and \ensuremath{a_4x_2^4}, the two pure fourth-power terms of the homogeneous quartic.}
\[
f = a_x{}^4 = b_x{}^4 = \text{etc.} =
a_0x^4+4a_1x_1{}^3x_2+6a_2x_1{}^2x_2{}^2+4a_3x_1x_2{}^3+a_4
\]
there exists an invariant $(ab)^4$. Its non-symbolic form is obtained from the binomial expansion\footnote{Translator's note: The last term should be \ensuremath{a_2^4b_1^4}, the fourth power of \ensuremath{-b_1a_2}.}
\[
\begin{aligned}
\Pi_1 = (a_1b_2-b_1a_2)^4 &= a_1{}^4b_2{}^4-4a_1{}^3a_2b_1b_2{}^3\\
&\quad + 6a_1{}^2a_2{}^2b_1{}^2b_2{}^2-4a_1a_2{}^3b_1{}^3b_2+a_2b_1{}^4
\end{aligned}
\]
by again replacing the symbolic coefficients by the actual coefficients. One obtains:
\[
\Pi = a_0a_4-4a_1a_3+6a_2{}^2-4a_3a_1+a_4a_0,
\]
or
\[
\Pi = (ab)^4 = 2(a_0a_4-4a_1a_3+3a_2{}^2).
\]

\Art{8}{8}{8. Properties of invariants and covariants that can be read directly from the symbolic product}\textit{Properties of invariants and covariants that can be read directly from the symbolic product.} From the preceding developments it is clear that all symbolic products, provided only that they contain the symbols in the appropriate numbers, represent invariants or covariants of binary forms. It follows that these invariants and covariants, insofar as they can be represented by such products, are \gesperrt{\Example{31}integral} and \gesperrt{rational} functions of the coefficients of the original forms. They are moreover \gesperrt{homogeneous} in the variables
\Folio{9}as well as in the coefficients; the order in the variables is given by the number of factors of the first kind, and the \Example{36}degree in the coefficients by the number of different symbols occurring in the product. Since the factors of the first kind pass into themselves under transformation, the exponent of the modulus $\Delta$ in the factor acquired by the covariant on transformation is equal to the total number of bracket factors.

Now the defining equation for invariants, $I = \Delta^\varrho \cdot i$, also shows that the invariant is \gesperrt{isobaric} of weight $\varrho$, as we saw in no.~\XR{5}. But since the exponent of the modulus is equal to the number of bracket factors, this number always gives the weight of the invariant as well, whereas the weight of the covariant is the number $\varrho$ of bracket factors plus the order $m$ of the covariant in the variables $x$. If $\varrho$ is even, we also call the form in question a form of \Example{26}even character (forme droite); examples are the invariant $(ab)^4$ and the covariant $(ab)^2 a_x b_x$ calculated in no.~\XR{7}. If, on the other hand, $\varrho$ is odd, we call the form a form of odd character (forme gauche), or a \Example{44}skew invariant or covariant, respectively; an example is the simultaneous invariant $(ab)(bc)(ac)$ calculated in no.~\XR{7}. We shall see later that the squares of skew forms can be expressed in terms of forms of even character.

A symbolic product $\Pi$ may, however, give an expression which vanishes identically when the symbolic coefficients are replaced by the actual coefficients. This happens, among other cases, whenever interchanging two equivalent symbols changes \gesperrt{only} its sign. For the interchange of two symbols representing the same form cannot change the actual covariant $C$, since it is immaterial whether I represent, for example, $\bar a_3\cdot\bar a_5$ by $a_1^{n-3}a_2^3 \cdot b_1^{n-5}b_2^5$ or by $b_1^{n-3}b_2^3 \cdot a_1^{n-5}a_2^5$. Now before the interchange we have
\[
C = \Pi,
\]
and after it
\[
C = -\Pi,
\]
consequently:
\[
2C = 0, \quad \text{hence} \quad C = 0.
\]
Thus, for example, for the quadratic form $f = a_x^2 = b_x^2$ the covariant $(ab) a_x b_x$ is identically zero; for the cubic form $\varphi = a_x^3 = b_x^3$ the invariant $(ab)^3$ likewise vanishes. The fact that covariants and invariants are rational integral and homogeneous functions of the coefficients of a form $f = a_x^n$ also shows that they must be symmetric functions of the roots $a_i$ of $f = 0$. If we denote by $\alpha_{ix}$ the
\Folio{10}$n$ \gesperrt{linear} factors of $f = 0$, we may also say: Every covariant or invariant of $f$ is a \gesperrt{simultaneous} covariant\GNote{See also no.~\XR{39} and no.~\XR{94}.} or invariant of the $n$ linear forms $\alpha_{ix}$, symmetric in the symbols $\alpha_i$; and conversely, every simultaneous covariant, symmetric in $\alpha_i$, of the $n$ linear forms $\alpha_{ix}$ is a covariant of
\[
f = \alpha_{1x} \,.\, \alpha_{2x} \,.\, \alpha_{3x} \dots \alpha_{nx} = a_x^n.
\]
The question now arises: how can a covariant given in the symbolic coefficients of $f = a_x^n = b_x^n = $ etc. be expressed in terms of the roots of $f = 0$, and conversely, how can a simultaneous symmetric covariant of the $\alpha_{ix}$ be reduced to a symbolic product in the coefficients of $f$? Although it is not our purpose to calculate with roots, we shall nevertheless give, at the appropriate place (see no.~\XR{39} and no.~\XR{94}), at least a general method for answering both questions.

We shall see later (\S\,9) how to prove that \gesperrt{every} covariant or invariant can in fact be represented by a symbolic product or by a sum of such products. Until then, however, I shall make no use of this theorem.

\Art{9}{9}{9. Definition of the process of convolution}\textit{Definition of the process of \Example{25}convolution.} From a symbolic product
\[
P = (ab)^\mu (ac)^\nu (bc)^\varrho \, \dots\dots \, a_x^\sigma b_x^\tau c_x^\varkappa
\]
one can derive a number of others by a very simple operation. One selects two factors of the first kind with \gesperrt{different} symbols, say $a_x$ and $b_x$, and puts the bracket factor $(ab)$ in their place. Gordan calls this operation \gesperrt{convolving}, and the process itself the ``process of convolution''.
Conversely, one can also \gesperrt{undo the convolution} of the product by replacing a bracket factor $(ab)$ in $P$ by $a_x b_x$. The process of convolution is a purely symbolic process. No meaning can be assigned to it that would find expression in an actual operation of calculation. One can perform several convolutions at once, precisely as many as there are distinct pairs of factors of the first kind that can be grouped simultaneously in the product.

I shall here derive by convolution some invariants and covariants of the cubic form. Let
\[
f = a_x^3 = b_x^3 = c_x^3 = d_x^3 = \text{etc.}
\]

\Folio{11}1) By convolving the product
\[
\Pi = a_x^3 \,.\, b_x^3
\]
twice, one obtains the covariant
\[
\Delta = (ab)^2 a_x b_x.
\]
The forms $(ab) a_x^2 b_x^2$, $(ab)^3$, which are obtained from it
by one and three convolutions respectively, are identically zero by
the remarks at the end of no.~\XR{8}.

2) From the product
\[
\Delta^2 = (ab)^2 a_x b_x \,.\, (cd)^2 c_x d_x
\]
one obtains by two convolutions either
\[
R = (ab)^2 (cd)^2 (ac) (bd)
\]
or
\[
R_1 = (ab)^2 (cd)^2 (bc) (ad) .
\]
Both products evidently represent the same invariant; for the second
is obtained from the first by the permissible interchange of $b$ with $a$.

3) From the product
\[
\Delta \,.\, f = (ab)^2 a_x b_x \,.\, c_x^3
\]
one obtains by a single convolution either
\[
Q = (ab)^2 (ac) b_x c_x^2
\]
or
\[
Q_1 = (ab)^2 (bc) a_x c_x^2 ,
\]
and here again $Q_1 = Q$, as one sees by interchanging $a$ with $b$.

\Art{10}{10}{10. Connection between the products arising by convolution}\textit{Connection between the products arising by convolution.}
The process of convolution has come to be of decisive importance for
all later investigations, especially for the formation of systems.
(Cf. also Camille Jordan, Liouville's Journal, ser. 3,
vols. 2 and 5.) All the new products arising by this process from a
product $A$---which we shall call the \gesperrt{parent product}---are
closely connected, at least symbolically. They have from the outset a
common symbolic factor, namely the bracket factors already present in
the parent product, on which the process of convolution has no effect.
These bracket factors may be important inasmuch as they can
characterize a whole group of symbolic products which may be excluded
from certain considerations. (Cf. also ``Reducents'' in no.~\XR{123}.)

\Folio{12}A given number of convolutions can of course be performed on a product
in various ways, as was already apparent from the last examples in
no.~\XR{9}. If, in particular, $A_1$ and $A_2$ are two products obtained
from $A$ by $\mu$ convolutions such that $A_1$ becomes $A_2$ by \gesperrt{a single interchange in two symbolic factors} of the equivalent symbols
$a$ and $b$, or $a$ and $c$, $b$ and $c$, etc., then $A_1$ and $A_2$
are called \gesperrt{\Example{7}adjacent} symbolic products. Thus
\[
\left.\begin{aligned}
A_1 &= (ac)\, b_x \,.\, Q \\
A_2 &= (ab)\, c_x \,.\, Q
\end{aligned}\right\}
\]
on the one hand, and
\[
\left.\begin{aligned}
A_1 &= (ad)\, (bc) \,.\, Q \\
A_2 &= (cd)\, (ba) \,.\, Q
\end{aligned}\right\}
\]
on the other, are pairs of adjacent products, where $Q$
denotes the factors common to the products $A_1$ and $A_2$. It is
clear that all the symbolic products arising from $A$ by $\mu$
convolutions can always be arranged so that each is adjacent to the
next. If we have a series of symbolic products
\[
A_1, \ A_2, \ A_3 \dots A_m,
\]
which are all homogeneous in the coefficients of the same forms $f$,
$\varphi$, $\psi \dots$, and hence also in their symbols $a$, $b$,
$c \dots$, $\alpha$, $\beta$, $\gamma \dots$, and homogeneous in the
variables $x_1$, $x_2$, we may always regard them as arising from one
and the same parent product by $\mu$ convolutions. Accordingly, if
they are not adjacent, it is always possible to insert between any two
of them, $A_i$ and $A_k$, a series of products
\[
M_1 M_2 \dots M_r; \ N_1, N_2 \dots N_s; \ \dots.
\]
so that $A_1$ is connected with $A_m$ by a chain of adjacent terms.
This will be important in some fundamental investigations, and I shall
therefore illustrate the remarks just made by an example at the end of
this \S{}.

\Art{11}{11}{11. The identity and product theorems}\textit{The identity and \Example{67}product theorems.} The problem very often
arises of transforming symbolic products obtained by convolution from
a parent product into other products. For this purpose the identity\GNoteText{We showed that this identity holds in vol.\,I, no.~34.
It can also be verified easily by taking the determinant
\[
\begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_x & b_x & c_x \end{vmatrix} ,
\]
and subtracting from the third row the first row multiplied by $x_1$
and the second row multiplied by $x_2$.}
\weq{I}{a_x(bc) + b_x(ca) + c_x(ab) = 0\GMark }
\Folio{13}is used to great advantage among other aids. We may also write it, by
replacing $x_1$ by $d_2$ and $x_2$ by $-d_1$, in the form
\weq{II}{(ad)(bc) + (bd)(ca) + (cd)(ab) = 0,}
or again, if in (I)
we replace $c_1$ by $y_2$ and $c_2$ by $-y_1$, in the form
\weq{III}{a_xb_y - b_xa_y = (ab)(xy).}
With the aid of this third form of the \Example{41}identity theorem we can, for
example, show directly that a symbolic product which does not vanish
identically and whose \gesperrt{most frequently} occurring bracket factor has \gesperrt{equivalent} symbols and occurs to an odd power can always be
transformed into other products in which that bracket factor occurs to
an \gesperrt{even} power. For if we suppose that the highest power of a bracket
factor occurring in the product $P$ is $(ab)^{2\mu+1}$, then $P$ has
the form
\[ P = (ab)^{2\mu+1}\cdot Q \]
and $Q$ in general still contains the symbols $a$ and $b$---at least
once if $P\gtrless 0$---in other combinations, which we may denote,
if $\xi, \eta, \zeta, \tau \ldots$ are \gesperrt{arbitrary} quantities, by
$a_\xi, b_\eta, a_\zeta, b_\tau \ldots$, etc. We then have
\[ P = (ab)^{2\mu+1} a_\xi b_\eta a_\zeta b_\tau \ldots \times \overline{Q}, \]
where $\overline{Q}$ now contains neither a symbol $a$ nor a symbol $b$.
For each pair of factors $a_\xi b_\eta, a_\zeta b_\tau \ldots$ we can
write
\[ \tfrac{1}{2}\{(a_\xi b_\eta + b_\xi a_\eta) + (a_\xi b_\eta - b_\xi a_\eta)\}, \ldots \]
or, by (III),
\[ \tfrac{1}{2} (a_\xi b_\eta + b_\xi a_\eta) + \tfrac{1}{2} (ab)(\xi\eta), \text{ etc.,} \]
so that, if there are $\varrho$ such pairs of factors, $P$ becomes
\[
P = \frac{(ab)^{2\mu+1}}{2^\varrho}\{a_\xi b_\eta + b_\xi a_\eta\}\cdot
\{a_\zeta b_\tau + b_\zeta a_\tau\}\ldots \times \overline{Q}
+ \frac{(ab)^{2\mu+1}}{2^\varrho}\sum \bar Q_i.
\]
The first term on the right is zero, since it merely changes sign
when $a$ is interchanged with $b$. Each term $\bar Q_i$ in the
sum in the second
\Folio{14}term, however, contains at least \gesperrt{one} factor $(ab)$, and
thus we have indeed
\[ P = \frac{1}{2^\varrho}\cdot (ab)^{2\mu+2}\sum \overline{\overline{Q}}_i. \]

We shall always refer to each of the three relations (I), (II), (III)
above simply as the ``\gesperrt{identity theorem}''. From the first of
them we derive another identity, also frequently to be used, by
transferring $c_x (ab)$ to the right-hand side and then squaring.
A simple rearrangement gives
\weq{IV}{a_xb_x(ac)(bc) = \tfrac{1}{2}\{(bc)^2a_x^2 + (ac)^2b_x^2 - (ab)^2c_x^2\}}
or, for $x_1 = -d_2$, $x_2 = d_1$,
\weq{V}{(ad)(bd)(ac)(bc) = \tfrac{1}{2}\{(bc)^2(ad)^2 + (ac)^2(bd)^2 - (ab)^2(cd)^2\}.}
We give these two identities the name ``\gesperrt{product theorem}''.

\Art{12}{12}{12. An example of symbolic calculation}\textit{An example of symbolic calculation.} I will conclude the
general considerations on symbolism in this § by illustrating in a
single example some of the notions developed so far. We set ourselves
the problem of transforming any relation between symbolic products
$A_i$, that is, a rational integral function
\[ F(A_i) = 0, \]
which is homogeneous in the coefficients and variables and whose
individual terms $G_i$ neither vanish identically nor cancel one
another, so that it takes the form
\weq{VI}{F(A_i) = \sum_1^\lambda \{(bc)a_x + (ca)b_x + (ab)c_x\}\varphi_\lambda = 0}
from which the identical vanishing of the function $F(A_i)$ is
directly apparent. This transformation is possible because of the
relation which, by the identity theorem, holds between two adjacent
terms of the function $F(A_i)$\GNote{We shall give a rigorous proof
of relation (VI) later. (\S~10.)}. For if $G_\lambda$ and $G_\mu$
are two adjacent terms
\[
\begin{aligned}
G_\lambda &{}= (ac)b_x\cdot Q &&\text{or} &&{}= (ad)(bc)Q\\
G_\mu &{}= (ab)c_x\cdot Q &&\text{or} &&{}= (cd)(ba)Q,
\end{aligned}
\]
then by applying the identity theorem we can represent their difference
as follows\footnote{Translator's note: In the second line of (1), the
right-hand side should be negated for the printed order of the
difference. After cancellation it is
\ensuremath{\{(ad)(bc)+(cd)(ab)\}Q}, which equals
\ensuremath{G_\lambda-G_\mu} because \ensuremath{(ba)=-(ab)}. In the same line read \ensuremath{(ad)} for \ensuremath{(\alpha d)}.}:
\weq{1}{\left.\begin{aligned}
G_\mu - G_\lambda &{}= \{(ab)c_x + (bc)a_x + (ca)b_x\}Q - a_x(bc)\cdot Q\\
\text{or}\quad G_\mu - G_\lambda &{}= \{(\alpha d)(bc) + (bd)(ca) + (cd)(ab)\}Q - (ca)(bd)Q
\end{aligned}\right\}}
\Folio{15}Here $Q$ always denotes the symbolic factors common to $G_\mu$ and
$G_\lambda$.

But if $G_\varkappa$ and $G_\varrho$ are not adjacent terms, we can
nevertheless represent their difference in the form
\weq{2}{\left.\begin{aligned}
G_\varkappa - G_\varrho &{}= \sum_1^\lambda \{(bc)a_x + b_x(ca) + (ab)c_x\}Q_\lambda + \sum_1^\lambda r_x(pq)\cdot Q_\lambda\\
&{}+ \sum_1^\lambda \{(ad)(bc)+(bd)(ca)+(cd)(ab)\}Q'_\lambda+\sum_1^\lambda (rs)(pq)\cdot Q'_\lambda
\end{aligned}\right\}}
where $p, q, r, s$ stand for any combination of the symbols $a, b, c, d$.
For, by the assumed homogeneity in the coefficients and variables,
we can insert between $G_\varkappa$ and $G_\varrho$ a series of terms
\[ M_1, \ M_2, \ M_3 \ldots M_s \]
so that in the series
\[ G_\varkappa \ M_1 \ M_2 \ M_3 \ldots G_\varrho \]
each term is adjacent to the one that follows it. But then
\[ G_\varkappa - G_\varrho = (G_\varkappa - M_1) + (M_1 - M_2) + (M_2 - M_3) + \ldots (M_s - G_\varrho) \]
and for each difference on the right we can now substitute an
expression from formula (1), thereby arriving at formula (2).

I will show by the following example how these two identities (1)
and (2) are used to bring any relation $F(A_i) = 0$ into the form
\[ \sum \{(bc)a_x + (ca)b_x + (ab)c_x\}\varphi_\lambda = 0 \]
I shall return to this in the general treatment in § 10.

Let $f = a_x^3 = b_x^3$ and $\varphi = \alpha_x^3 = \beta_x^3$ be two
cubic forms. Then between the two simultaneous covariants
\[
\begin{aligned}
G_1 &{}= (\alpha\beta)^2 (ab)(a\alpha)(a\beta)b_x^2\\
G_2 &{}= (ab)^2 (\alpha\beta)(\alpha a)(\alpha b)\beta_x^2
\end{aligned}
\]
there holds the relation
\[ F(G_i) = G_1 + G_2 = 0. \quad \text{(Cf. also no.~\XR{312}, \XR{5}.)} \]

The problem now is to represent $F(G_i)$ as a sum whose individual
summands are differences of adjacent terms. For this purpose it
suffices here to interchange, in $G_1$, $a$ with $b$, and in $G_2$,
$\alpha$ with $\beta$. The sum of the two terms thus obtained, which
we shall denote by
\[
\FolioM{16}\begin{aligned}
-G_1' &{}= (\alpha\beta)^2 (ba)(b\alpha)(b\beta)a_x^2\\
-G_2' &{}= (ab)^2 (\beta\alpha)(\beta a)(\beta b)a_x^2
\end{aligned}
\]
is then again equal to $F(G_i)$\footnote{Translator's note: In the
formula for \ensuremath{-G_2'}, the last factor should be
\ensuremath{\alpha_x^2}. Interchanging \ensuremath{\alpha} with
\ensuremath{\beta} in \ensuremath{G_2} changes the last factor
\ensuremath{\beta_x^2} to \ensuremath{\alpha_x^2}.}, and consequently
\weq{3}{2F(G_i) = G_1 - G_1' + G_2 - G_2'.}
On the other hand, the symbolic products
\[
\begin{aligned}
M_1 &{}= (\alpha\beta)^2 (ab)(a\alpha)(b\beta)a_xb_x\\
M_2 &{}= (ab)^2 (\alpha\beta)(\alpha a)(\beta b)\alpha_x\beta_x
\end{aligned}
\]
are adjacent to $G_1$ and $+G_1'$, and to $G_2$ and $+G_2'$,
respectively. If we therefore put equation (3) in the form
\weq{4}{2F(G_i) = (G_1 - M_1) + (M_1 - G_1') + (G_2 - M_2) + (M_2 - G_2')}
then the individual differences on the right are differences of
adjacent terms.

By use of equation (1), relation (4) therefore takes the following
form\footnote{Translator's note: The four pairs of terms on the right
expand the negatives of the differences in (4). For example, the first
pair simplifies to \ensuremath{M_1-G_1}; the next three simplify to
\ensuremath{G_1'-M_1}, \ensuremath{M_2-G_2}, and
\ensuremath{G_2'-M_2}, with the last factor of \ensuremath{-G_2'}
corrected as above. The entire right-hand side should therefore be
negated, as should the right-hand side of the subsequent two-term
expression for \ensuremath{F(G_i)}. The conclusion that it vanishes
is unaffected.}:
\[
\begin{aligned}
2F(G_i) &{}= \{(b\beta)a_x + (\beta a)b_x + (ab)\beta_x\}(\alpha\beta)^2(ab)(a\alpha)b_x\\
&{}\quad - (\alpha\beta)^2(ab)^2(a\alpha)b_x\beta_x\\
&{}\quad + \{(b\alpha)a_x + (\alpha a)b_x + (ab)\alpha_x\}(\alpha\beta)^2(ab)(b\beta)a_x\\
&{}\quad - (\alpha\beta)^2(ab)^2(b\beta)a_x\alpha_x\\
&{}\quad - \{(b\beta)\alpha_x + (\beta\alpha)b_x + (\alpha b)\beta_x\}(ab)^2(\alpha\beta)(\alpha a)\beta_x
\\
&{}\quad + (\alpha\beta)^2(ab)^2(a\alpha)b_x\beta_x\\
&{}\quad - \{(a\beta)\alpha_x + (\beta\alpha)a_x + (\alpha a)\beta_x\}(ab)^2(\alpha\beta)(\beta b)\alpha_x\\
&{}\quad + (\alpha\beta)^2(ab)^2(b\beta)a_x\alpha_x.
\end{aligned}
\]
The last terms of the four lines cancel one another. The first terms,
however, are equal in pairs: the first term of the second line is
obtained from that of the first by interchanging the equivalent
symbols $\alpha$ and $\beta$, and the first term of the third from
that of the fourth by interchanging $a$ with $b$. Thus we have indeed
\[
\begin{aligned}
F(G_i) &{}= \{(b\beta)a_x + (\beta a)b_x + (ab)\beta_x\}(\alpha\beta)^2(ab)(a\alpha)b_x\\
&{}\quad - \{(b\beta)\alpha_x + (\beta\alpha)b_x + (\alpha b)\beta_x\}(ab)^2(\alpha\beta)(\alpha a)\beta_x = 0
\end{aligned}
\]
or
\weq{I}{F(G_i) = \sum \{(rs)p_x + (sp)r_x + (pr)s_x\}\varphi_\lambda = 0.}
In a similar way any relation can be brought into the form (I).
(See the evectant process.)

\NextFolio{17}\SecMark{Process of polarization}\GSec{2}{Process of \Example{63}\Example{65}polarization.}

\Art{13}{13}{13. Definition of the polar of simple forms}\textit{Definition of the polar of simple forms.} We can perform
the following symbolic operation on the binary form $f=a_x^n$.
We set apart $\mu$ factors $a_x$ from $a_x^n$ and replace them by
an equal number of factors $a_y$. The resulting form
\weq{1}{f_{y^\mu} = a_x^{n-\mu}a_y^\mu}
we call the $\mu^{\text{th}}$ \gesperrt{polar} of the form $a_x^n$, and the
simple process just described the \gesperrt{process of polarization}. One sees
that every form of the $n^{\text{th}}$ order has $n+1$ polars, by
assigning to the number $\mu$ all values from 0 to $n$. Any polar
of $f$ higher than the $n^{\text{th}}$ is always identically zero.
The $(n-\mu)^{\text{th}}$ polar is
\weq{2}{f_{y^{n-\mu}} = a_x^\mu a_y^{n-\mu}.}
One sees that the two polars (1) and (2) are obtained from each other
by interchanging $x$ with $y$. The fact that all polars whose order
is $>\tfrac{n}{2}$ are obtained from the preceding ones by
interchanging $x$ with $y$ will be important later in calculating
the polars of more complicated forms.

I will formulate this very simple process in somewhat more detail for
the sake of later considerations. To form $f_{y^\mu}$, one may for
the moment think of the $n$ factors $a_x$ of $f$ as replaced by
$n$ linear factors
\[ r_{1x},\ r_{2x},\ r_{3x}\ldots r_{nx} \]
The resulting product is then polarized $\mu$ times by taking, in
all combinations, sets of $\mu$ factors $r_{kx}$ and replacing them
by the $\mu!$ permutations of an equal number of corresponding factors
$r_{ky}$. This gives $\binom{n}{\mu}\mu! = n(n-1)(n-2)\ldots(n-\mu+1)$
terms, exactly as many as there are variations of $n$ elements in the
$k^{\text{th}}$ class.\footnote{Translator's note: The class here
should be indexed by \ensuremath{\mu}, not \ensuremath{k}, since
\ensuremath{\mu} factors are chosen and ordered.} If one forms their
sum, divides it by this number, and then replaces all the symbols $r_k$
by $a$ once more, one obtains precisely the product
$a_x^{n-\mu}a_\mu^y$.\footnote{Translator's note: This product should
read \ensuremath{a_x^{n-\mu}a_y^\mu}, since \ensuremath{\mu} of the
factors have been replaced by factors \ensuremath{a_y}.} Thus we
have\footnote{Translator's note: The left-hand side should read
\ensuremath{f_{y^\mu}}, as in (1). The multiplier of the sum should
be \ensuremath{1/(\binom{n}{\mu}\mu!)}, since the sum is divided by
the number of ordered selections.}:
\[
\begin{aligned}
f_{y^{n-\mu}} &= a_x^{n-\mu}a_y^\mu\\
&= \binom{n}{\mu}\mu!\cdot\sum r_{i_1y}r_{i_2y}\ldots r_{i_\mu y}\cdot\frac{f}{r_{i_1x}r_{i_2x}\ldots r_{i_\mu x}}.
\end{aligned}
\]

But the process of polarization is not, like the process of
convolution, purely symbolic in nature. Rather, it can be replaced in
several ways
\Folio{18}by operations of calculation, which we shall now examine.

\Art{14}{14}{14. Method of differentiation}\textit{Method of differentiation.} If we form the two first
derivatives of $f=a_x^n$ with respect to $x_1$ and $x_2$, we obtain
\begin{gather*}
\frac{\partial f}{\partial x_1} = na_1a_x^{n-1} = nf_1 \tag{1}\\
\frac{\partial f}{\partial x_2} = na_2a_x^{n-1} = nf_2. \tag{2}
\end{gather*}
If one multiplies the first of these equations by $y_1$, the second
by $y_2$, and adds the resulting products, one obtains
\[ y_1f_1+y_2f_2 = (a_1y_1+a_2y_2)a_x^{n-1} = a_ya_x^{n-1} = f_y. \]

The first polar of $f=a_x^n$ is therefore also defined by the equation
\weq{3}{f_y = y_1f_1+y_2f_2 = \frac{1}{n}\left(y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}\right).}
If we likewise form the second derivatives
\begin{gather*}
\frac{\partial^2 f}{\partial x_1^2} = n(n-1)a_1^2a_x^{n-2} = n(n-1)f_{11} \tag{4}\\
\frac{\partial^2 f}{\partial x_1\partial x_2} = n(n-1)a_1a_2a_x^{n-2} = n(n-1)f_{12} \tag{5}\\
\frac{\partial^2 f}{\partial x_2^2} = n(n-1)a_2^2a_x^{n-2} = n(n-1)f_{22}, \tag{6}
\end{gather*}
then multiply the first equation by $y_1^2$, the second by $2y_1y_2$,
and the third by $y_2^2$, and add, we obtain
\[
\begin{aligned}
y_1^2f_{11}+2y_1y_2f_{12}+y_2^2f_{22} &= (a_1^2y_1^2+2a_1a_2y_1y_2+a_2^2y_2^2)a_x^{n-2}\\
&= a_y^2a_x^{n-2} = f_{y^2}.
\end{aligned}
\]
The second polar is therefore defined by the equation
\[ f_{y^2} = y_1^2f_{11}+2y_1y_2f_{12}+y_2^2f_{22} \]
or
\weq{7}{f_{y^2} = \frac{1}{n(n-1)}\left\{y_1^2\frac{\partial^2 f}{\partial x_1^2}+2y_1y_2\frac{\partial^2 f}{\partial x_1\partial x_2}+y_2^2\frac{\partial^2 f}{\partial x_2^2}\right\}.}
If one proceeds in this way, one arrives at all the polars in
succession. But the right-hand sides of these equations (3) and (7)
are nothing other than the total differentials of $f=a_x^n$, with the
increments $dx_1$, $dx_2$ simply replaced by $y_1$ and $y_2$,
respectively. Hence the theorem:

``The $\mu^{\text{th}}$ polar $a_x^{n-\mu}a_y^\mu$ is obtained by
differentiating $a_x^n$ $\mu$ times totally, replacing the increments
by $y_1$ and $y_2$, respectively, and finally multiplying by
\Folio{19}$\dfrac{1}{n(n-1)\ldots(n-\mu+1)}$''; thus, in a readily
intelligible form\footnote{Translator's note: Equation (8) should read
\ensuremath{f_{y^k}=\frac{(n-k)!}{n!}
\bigl(y_1\frac{\partial}{\partial x_1}+y_2\frac{\partial}{\partial x_2}\bigr)^k f}.
Successive differentiation in the direction \ensuremath{y} supplies the factor
\ensuremath{n(n-1)\ldots(n-k+1)}, whose reciprocal is
\ensuremath{(n-k)!/n!}. The power denotes iteration of the differential
operator, not the ordinary power of the first differential.}:
\weq{8}{f_{y^k} = \frac{(m-k)!}{k!}\left\{\frac{\partial f}{\partial x_1}y_1+\frac{\partial f}{\partial x_2}y_2\right\}^k.}

By this method one readily verifies the following theorems:

1) The polar of a sum of forms is equal to the sum of the polars of
those forms; thus
\[ \left\{\sum f^{(i)}\right\}_{y^k} = \sum f^{(i)}{}_{y^k}. \]

2) The polar of a product of two factors, one of which is a constant
$c$, is equal to the product of that constant and the polar of the
other factor; thus
\[ \{c\cdot f\}_{y^k} = c\cdot f_{y^k}. \]

3) The $\nu^{\text{th}}$ polar of a form of the $n^{\text{th}}$ order
is identically zero if $\nu>n$.

It makes no difference whether one takes the $\nu^{\text{th}}$ total
differential with respect to $x$ of the $\mu^{\text{th}}$ polar or the
$\mu+\nu^{\text{th}}$ total differential of the zeroth polar, that is,
of the form $f$ itself; nor whether one differentiates the original
form $k$ times totally with respect to $x$ and replaces the increments
by $y$, or differentiates the $(\varrho+k)^{\text{th}}$ polar of $f$
$\varrho$ times with respect to $y$ and again introduces the variable
$x$ in place of the increments. One readily verifies this by
calculation and thus sees the truth of the theorem:

4) \gesperrt{Polars of polars are themselves polars of the original form.}

\Art{15}{15}{15. Example}\textit{Example.} We form the first polar of the quadratic form
\[ f = a_x^2 = \bar a_0x_1^2+2\bar a_1x_1x_2+\bar a_2x_2^2 \]
first by the original symbolic method, then by the method of
differentiation, and obtain
\[
\begin{aligned}
f_y = a_xa_y &= (a_1x_1+a_2x_2)(a_1y_1+a_2y_2)\\
&= (a_1^2x_1+a_1a_2x_2)y_1+(a_1a_2x_1+a_2^2x_2)y_2\\
&= (\bar a_0x_1+\bar a_1x_2)y_1+(\bar a_1x_1+\bar a_2x_2)y_2.
\end{aligned}
\]

Similarly one finds\footnote{Translator's note: The first derivative in
the following display should be
\ensuremath{\partial f/\partial x_1}, as in (3). The expression
multiplying \ensuremath{y_1} in the expanded differential is the
derivative with respect to \ensuremath{x_1}, not
\ensuremath{x_2}.}
\[
\begin{aligned}
f_y &= \frac{1}{2}\left(y_1\frac{\partial f}{\partial x_2}+y_2\frac{\partial f}{\partial x_2}\right) = \frac{1}{2}\left\{y_1(2\bar a_0x_1+2\bar a_1x_2)+y_2(2\bar a_1x_1+2\bar a_2x_2)\right\}\\
&= (\bar a_0x_1+\bar a_1x_2)y_1+(\bar a_1x_1+\bar a_2x_2)y_2.
\end{aligned}
\]

\Art{16}{16}{16. Method of binomial expansion}\textit{Method of binomial expansion.} The second operation of
calculation which leads to polars is based on the binomial theorem.
If, in the symbol $a_x$, one replaces the variables
\[
\begin{aligned}
x_1 &\ \text{by}\ x_1+\lambda y_1\\
x_2 &\ \text{by}\ x_2+\lambda y_2,
\end{aligned}
\]
\Folio{20}then this linear factor becomes $a_x+\lambda a_y$, and hence $a_x^n$
becomes\footnote{Translator's note: The last term of the expansion
should be \ensuremath{\lambda^n a_y^n}: it is obtained by choosing
\ensuremath{\lambda a_y} in each of the \ensuremath{n} factors.}:
\[ (a_x+\lambda a_y)^n = a_x^n+\binom{n}{1}\lambda a_x^{n-1}a_y+\binom{n}{2}\lambda^2a_x^{n-2}a_y^2+\cdots+a_y^n = f(x+\lambda y). \]

From this one sees that:
\begin{quote}
``The $\mu^{\text{th}}$ polar of $a_x^n$ is obtained by taking the
coefficient of $\lambda^\mu$ in the binomial expansion of
$(a_x+\lambda a_y)^n$ and dividing it by $\binom{n}{\mu}$.''
\end{quote}

\textit{Example.} To obtain the second polar of the form $f=a_x^3$,
we accordingly calculate, in
\[
\begin{aligned}
f(x+\lambda y) &= \bar a_0(x_1+\lambda y_1)^3+3\bar a_1(x_1+\lambda y_1)^2(x_2+\lambda y_2)\\
&\quad+3\bar a_2(x_1+\lambda y_1)(x_2+\lambda y_2)^2+\bar a_3(x_2+\lambda y_2)^3
\end{aligned}
\]
the term multiplied by $\lambda^2$. We obtain
\[
\begin{aligned}
\binom{3}{2}\lambda^2f_{y^2} &= 3\lambda^2\bar a_0x_1y_1^2+3\bar a_1\lambda^2y_1^2x_2+6\bar a_1\lambda^2x_1y_1y_2+6\bar a_2\lambda^2x_2y_2y_1\\
&\quad+3\bar a_2\lambda^2x_1y_2^2+3\bar a_3x_2y_2^2\lambda^2\\
&= 3\lambda^2\left\{(\bar a_0x_1+\bar a_1x_2)y_1^2+2y_1y_2(\bar a_1x_1+\bar a_2x_2)+y_2^2(\bar a_2x_1+\bar a_3x_2)\right\}.
\end{aligned}
\]
If we divide this equation by $\binom{3}{2}\lambda^2$, it follows that
\[ f_{y^2} = (\bar a_0x_1+\bar a_1x_2)y_1^2+2y_1y_2(\bar a_1x_1+\bar a_2x_2)+y_2^2(\bar a_2x_1+\bar a_3x_2). \]

\Art{17}{17}{17. Method of transformation}\textit{Method of transformation.} We saw already in no.~\XR{3} that
by the transformation
\weq{I}{x_1 = \xi_1y_1+\eta_1y_2,\quad x_2 = \xi_2y_1+\eta_2y_2}
with modulus $\Delta=(\xi\eta)$ the form $f=a_x^n$ passes into the form
\[ F = A_y^n = (a_\xi y_1+a_\eta y_2)^n, \]
so that we have the relations
\[ \bar A_k = A_1^{n-k}A_2^k = a_\xi^{n-k}a_\eta^k. \]

The $\bar A_k$ are the actual coefficients of the transformed
form; $a_\xi^{n-k}a_\eta^k$, however, is a polar of $f$, merely written
in the coefficients of the transformation. Hence the theorem:
\begin{quote}
``The coefficients in $y$ of the transformed form are the polars
of the original form, merely written in the coefficients of the
substitution $\xi$ and $\eta$.''
\end{quote}

We can also formulate this theorem in another way. For if we multiply
the transformation equations (I) by $a_1$ and $a_2$, respectively,
and add the results, we obtain
\weq{1}{a_x = a_\xi y_1+a_\eta y_2.}

\Folio{21}On the other hand, by the identity theorem we have:
\weq{2}{a_x = a_\xi\,\frac{(x\eta)}{(\xi\eta)} + a_\eta\,\frac{(\xi x)}{(\xi\eta)}.}
By comparing these two equations we obtain
\weq{3}{y_1 = \frac{(x\eta)}{(\xi\eta)}, \quad y_2 = \frac{(\xi x)}{(\xi\eta)}.}
If, however, we raise the identity (2) to the $n^{\text{th}}$ power, we obtain:
\[
a_x^n \cdot (\xi\eta)^n = \{a_\xi(x\eta) + a_\eta(\xi x)\}^n
\]
and this equation, in conjunction with (3), shows that:
\begin{quote}
``If one multiplies the form $f = a_x^n$ by the $n^{\text{th}}$ power of the modulus of the transformation, then the coefficients of $(x\eta)^{n-k}(\xi x)^k = (\xi\eta)^n y_1^{n-k} y_2^k$, divided by the corresponding binomial coefficient, are the $k^{\text{th}}$ polars of the original form.''
\end{quote}

\Art{18}{18}{18. Extension of the concept of a polar}\textit{Extension of the concept of a polar.} In the broader sense, forms which contain more than two sets of variables, such as
\[
a_x^{n-k-\lambda}a_y^k a_z^\lambda, \quad a_x^{n-k-\lambda-\mu}a_y^k a_z^\lambda a_u^\mu, \text{ etc.,}
\]
are also called polars of the form $f$. The process of forming them is defined as follows.\footnote{Translator's note: In the following directions read \ensuremath{k} for \ensuremath{\varkappa} throughout. The number of factors \ensuremath{a_y} in the displayed polar is \ensuremath{k}, the index also used in the differentiation rule below.} First set apart $\varkappa+\lambda+\mu$ factors from the product $a_x^n$ and replace $\varkappa$ of them by $a_y$, $\lambda$ factors by $a_z$, and $\mu$ factors by $a_u$; or proceed as follows: first remove $\varkappa+\lambda+\mu$ factors $a_x$ and replace them by factors $a_y$; set apart $\lambda+\mu$ of these and replace them by quantities $a_z$; then in place of $\mu$ factors $a_z$ put $\mu$ factors $a_u$.

One can also obtain the polars defined in this way by calculation. Thus the method of differentiation would require the following operations: take the total differential of the form $f$ $k+\lambda+\mu$ times with respect to $x$, and replace the increments by $y$.
Next differentiate $\lambda+\mu$ times with respect to $y$, replace the new increments by $z$, and finally differentiate $\mu$ times totally with respect to $z$ and replace the increments by $u$.

\Art{19}{19}{19. Differential equation of the polars}\textit{Differential equation of the polars.} The polars are therefore forms with several sets of \gesperrt{cogredient} variables. But the manner of their formation shows that they are very special forms of this kind. Indeed, they satisfy a definite differential equation which is easily set up. If we denote the polar by $U$, writing
\[
U = a_x^{n-\lambda}a_y^\lambda,
\]
then we have:\footnote{Translator's note: In the second formula \ensuremath{a_y} should have the exponent \ensuremath{\lambda}, as in the first.}
\[
\begin{aligned}
\frac{\partial U}{\partial x_1} &= (n-\lambda)\,a_x^{n-\lambda-1}a_y^\lambda a_1\\
\frac{\partial U}{\partial x_2} &= (n-\lambda)\,a_x^{n-\lambda-1}a_ya_2,
\end{aligned}
\]
\Folio{22}and hence:\footnote{Translator's note: Both right-hand sides lack the factor \ensuremath{\lambda}, which the differentiation of \ensuremath{a_y^\lambda} supplies.}
\[
\left.\begin{aligned}
\frac{\partial^2 U}{\partial x_1\partial y_2} &= (n-\lambda)\,a_x^{n-\lambda-1}a_y^{\lambda-1}a_1a_2 \\
\frac{\partial^2 U}{\partial x_2\partial y_1} &= (n-\lambda)\,a_x^{n-\lambda-1}a_y^{\lambda-1}a_2a_1
\end{aligned}\right\}
\]
therefore:
\weq{I}{\frac{\partial^2 U}{\partial x_1\partial y_2} - \frac{\partial^2 U}{\partial x_2\partial y_1} = 0.}

This is the partial differential equation which every polar satisfies; we shall see later, conversely, that every rational integral function of $x$ and $y$ which satisfies this equation is indeed a polar.

If the polar has more than two sets of variables, further equations formed in the same way are added to equation (I). With $n$ sets of variables their number rises to $N$, where $N$ denotes the number of combinations without repetition of $n$ elements taken two at a time. These equations are of course not all independent.

\Art{20}{20}{20. The Omega process}\textit{The \Example{60}Omega process.} The differential equation (I) also defines a process which, like convolution and polarization, is an invariant process. When we wish to apply it to a form $f$ which has in $x$ the order $m$ and in $y$ the order $n$, we generally write it in the form:
\[
\Omega(f) = \frac{1}{m\cdot n}\left\{\frac{\partial^2 f}{\partial x_1\partial y_2} - \frac{\partial^2 f}{\partial x_2\partial y_1}\right\}
\]
and accordingly call it the Omega process. It can be represented by
\[
\Omega(f) = \begin{vmatrix} x_1 & x_2 \\ y_1 & y_2 \end{vmatrix}
\]

That this process does not destroy the invariant property of a symbolic product is evident from the fact that the operation again produces only symbolic products from it.

For if we first apply the Omega process to the symbolic product
\[
P = a_x^m b_y^n
\]
we obtain:\footnote{Translator's note: Both numerators should read \ensuremath{\partial^2 P}. Each expression is obtained by differentiating once in each set of variables.}
\[
\begin{aligned}
\frac{\partial P}{\partial x_1\partial y_2} &= n\cdot m\cdot a_1\,a_x^{m-1}b_2b_y^{n-1}\\
\frac{\partial P}{\partial x_2\partial y_1} &= n\cdot m\cdot a_2\,a_x^{m-1}b_1b_y^{n-1}.
\end{aligned}
\]
\Folio{23}By subtraction the two equations give:\footnote{Translator's note: The two numerators in the difference should again read \ensuremath{\partial^2 P}, since the terms being subtracted are mixed second derivatives.}
\[
\frac{\partial P}{\partial x_1\partial y_2} - \frac{\partial P}{\partial x_2\partial y_1} = n\cdot m\cdot a_x^{m-1}b_y^{n-1}\{a_1b_2 - b_1a_2\} = n\cdot m\cdot(ab)\,a_x^{m-1}b_y^{n-1},
\]
therefore:
\weq{I}{\Omega(P) = (ab)\,a_x^{m-1}b_y^{n-1}.}
If we subject this relation once more to the same process\footnote{Translator's note: The denominator of the prefactor should be \ensuremath{(m-1)\cdot(n-1)}, and the two numerators in braces should read \ensuremath{\partial^2\Omega(P)}. After one application the orders in the two sets are \ensuremath{m-1} and \ensuremath{n-1}, and the second application again takes mixed second derivatives.}
\[
\Omega^2(P) = \Omega(\Omega(P)) = \frac{1}{m-1\cdot n-1}\left\{\frac{\partial\Omega(P)}{\partial x_1\partial y_2} - \frac{\partial\Omega(P)}{\partial y_1\partial x_2}\right\},
\]
we obtain:
\[
\Omega^2(P) = (ab)^2 a_x^{m-2}b_y^{n-2}\,, \text{ and so on.}
\]
This operation therefore always yields symbolic products from symbolic products, and the example shows the close connection between the Omega process and the process of convolution. All the symbolic products derived from an original product $P_x\cdot Q_x$ by repeatedly convolving one linear factor of $P_x$ with one of $Q_x$ also arise from $P_x\cdot Q_y$, or $Q_x\cdot P_y$, by the Omega process.

Its invariant property is further confirmed by a certain relation which connects it with polarization.

For if we polarize the product
\[
P = a_x^m b_y^n
\]
with respect to $x$ in the direction of $y$, we obtain
\[
P_y = a_x^{m-1}a_y b_y^n.
\]
If from this we form in turn the first polar with respect to $y$ in the direction of $x$, the method of differentiation gives:\footnote{Translator's note: Omit the prefactor \ensuremath{n+1} on the left. The sum by itself gives the right-hand side by the product rule; it must be divided by \ensuremath{n+1} to give the normalized first polar.}
\[
(n+1)\sum\frac{\partial P_y}{\partial y_i}x_i = a_x^m b_y^n + n\,a_x^{m-1}a_y b_x b_y^{n-1}.
\]
Subtracting\footnote{Translator's note: In the next formula the first \ensuremath{b_y} should have the exponent \ensuremath{n}.}
\[
(n+1)P = a_x^m b_y + n\,a_x^m b_y^n
\]
from both sides gives the relation:\footnote{Translator's note: Inside the braces the sum should be divided by \ensuremath{n+1}. The subtraction gives the difference between \ensuremath{(n+1)P} and the unnormalized derivative sum, not \ensuremath{n+1} times the difference between \ensuremath{P} and that sum.}
\[
(n+1)\left\{P - \sum\frac{\partial P_y}{\partial y_i}x_i\right\} = n(ab)(xy)\,a_x^{m-1}b_y^{n-1} = n\,(xy)\cdot\Omega(P),
\]
or:
\weq{II}{P = (P_y)_x + \frac{n}{n+1}(xy)\,\Omega(P).}
Clebsch used this relation to expand the form $P$ into a series proceeding in powers of $(xy)$, whose coefficients are polars of certain forms (Clebsch, Theory of Binary Forms, § 7. --- See also nos.~\XR{25} and \XR{28} of this section).

\NextFolio{24}\Art{21}{21}{21. Polars of a product of several forms}\textit{Polars of a product of several forms.} In most cases one has to form the polar not of a single form but of a product of forms. To determine it I first use the method developed at the close of no.~\XR{13}. Let the symbolic product whose polar is to be calculated be:
\[
\Pi = (ab)(ac)(bc)\dots a_x^\varrho b_x^\sigma c_x^\tau \dots.
\]
The bracket factors remain unaffected by the process of polarization, as a constant $C$. We again replace the factors of the first kind, of which there are $\lambda$, by $\lambda$ linear factors $r_{ix}$, and thus form the polar of
\[
F = C\,r_{1x}r_{2x}r_{3x}\dots r_{\lambda x}.
\]
I then obtain from this the $k^{\text{th}}$ polar by taking, from the $\lambda$ elements, all possible combinations without repetition of $k$ elements $r_{ix}$, and replacing them in each case by the $k!$ permutations of the corresponding elements $r_{iy}$. The sum of all these terms, divided by their number $\binom{\lambda}{k}k!$, gives the polar of $F$. We can therefore write it as follows:\footnote{Translator's note: Omit \ensuremath{C} from the prefactor in (I). Each summand already contains it through \ensuremath{F}, which includes the bracket factors.}
\weq{I}{F_{y^k} = \frac{C}{k!\binom{\lambda}{k}}\sum_{i_1i_2\dots i_k} r_{i_1y}r_{i_2y}\dots r_{i_ky}\,\frac{F}{r_{i_1x}\dots r_{i_kx}}.}
If in this expression we now replace the symbols\footnote{Translator's note: The replacements in the three rows should be by \ensuremath{a_y}, \ensuremath{b_y}, and \ensuremath{c_y}, respectively, because these are the factors whose argument has been changed. The second block ends at \ensuremath{\varrho+\sigma}; the third begins at \ensuremath{\varrho+\sigma+1}, continues with \ensuremath{\varrho+\sigma+2}, and ends at \ensuremath{\varrho+\sigma+\tau}. The exponents in the original product give the sizes of the blocks, not their cumulative endpoints.}
\[
\begin{gathered}
r_{1y}, r_{2y}\dots r_{\varrho y} \text{ by } a_x\\
r_{\varrho+1,\,y}\dots r_{\sigma y} \text{ by } b_x\\
r_{\sigma+1,\,y},\, r_{\sigma+2,\,y}\dots r_{\tau y} \text{ by } c_x \text{ etc.,}
\end{gathered}
\]
then the result represents the $k^{\text{th}}$ polar of $\Pi$.

\Art{22}{22}{22. Representation of this process of polarization by binomial expansion}\textit{Representation of this process of polarization by binomial expansion.} We can now replace this symbolic method by calculation, and for this purpose we choose binomial expansion. I shall begin with a product of two forms. Let
\[
F = a_x^m\cdot b_x^n = p_x^{m+n}.
\]
The polar of $F$
\[
F_{y^k} = p_x^{m+n-k}p_y^k
\]
then arises when in $F$ we replace the variable $x_i$ by $x_i+\lambda y_i$ and take the coefficient of $\binom{m+n}{k}\lambda^k$ in the expansion of $p(x+\lambda y)^{m+n}$.

We obtain this coefficient as follows. We have:
\[
\FolioM{25}\begin{aligned}
(a_x+\lambda a_y)^m &= \binom{m}{0}a_x^m+\binom{m}{1}\lambda a_x^{m-1}a_y+\binom{m}{2}\lambda^2 a_x^{m-2}a_y^2+\binom{m}{3}\lambda^3 a_x^{m-3}a_y^3+\cdots\\
(b_x+\lambda b_y)^n &= \binom{n}{0}b_x^n+\binom{n}{1}\lambda a_x^{n-1}a_y+\binom{n}{2}\lambda^2 a_x^{n-2}a_y^2+\binom{n}{3}\lambda^3 a_x^{n-3}a_y^3+\cdots
\end{aligned}
\]

By multiplying the two expansions\footnote{Translator's note: In the second expansion, from the second \Example{34}term on, read \ensuremath{b} for \ensuremath{a}.} one obtains as the coefficient of $\lambda^k$:\footnote{Translator's note: In the last term read \ensuremath{b_x^n} for \ensuremath{b_x^m}. The factor accompanying the zeroth power of the expansion parameter in the second binomial is \ensuremath{b_x^n}.}
\[
\begin{aligned}
\binom{m+n}{k}F_{y^k} &= \binom{m+n}{k}p_x^{m+n-k}p_y^k\\
&= \binom{m}{0}\binom{n}{k}a_x^m b_x^{n-k}b_y^k+\binom{m}{1}\binom{n}{k-1}a_x^{m-1}a_y b_x^{n-k+1}b_y^{k-1}\\
&\quad+\binom{m}{2}\binom{n}{k-2}a_x^{m-2}a_y^2 b_x^{n-k+2}b_y^{k-2}+\cdots\\
&\quad\cdots+\binom{m}{k}\binom{n}{0}a_x^{m-k}a_y^k b_x^m.
\end{aligned}
\]
The right-hand side of this equation, divided by $\binom{m+n}{k}$, therefore represents the $k^{\text{th}}$ polar of $a_x^m\cdot b_x^n$.

\Art{23}{23}{23. Relation between the coefficients of the polar}\textit{Relation between the coefficients of the polar.} In the expansion just obtained we introduce the following abbreviations. We put:
\[
c_0=\frac{\binom{m}{0}\binom{n}{k}}{\binom{m+n}{k}},\quad c_1=\frac{\binom{m}{1}\binom{n}{k-1}}{\binom{m+n}{k}},\quad\cdots,\quad c_\varrho=\frac{\binom{m}{\varrho}\binom{n}{k-\varrho}}{\binom{m+n}{k}},
\]
and further:\footnote{Translator's note: In \ensuremath{G_1} read \ensuremath{b_x^{n-k+1}b_y^{k-1}} for \ensuremath{b_y^{n-k-1}}, as in the expansion above.}
\[
G_0=a_x^m b_x^{n-k}b_y^k,\ G_1=a_x^{m-1}a_y b_y^{n-k-1},\ \cdots,\ G_\varrho=a_x^{m-\varrho}a_y^\varrho b_x^{n-k+\varrho}b_y^{k-\varrho},
\]
then:
\begin{gather*}
F_{y^k}=c_0G_0+c_1G_1+c_2G_2+\cdots c_\varrho G_\varrho\cdots c_kG_k\\
F_{y^k}=\sum_0^k c_\varrho G_\varrho. \tag{I}
\end{gather*}
We call the quantities $G_\varrho$ simply ``terms'' of the polar; the term $G_0$ is called the ``initial term''. As one sees at once, every term has the property of passing directly into $F$ as soon as one replaces $y$ by $x$. Since, on the other hand, $F_{y^k}$ itself passes into $F$ under this substitution, the identity follows from (I):
\[
F=c_0F+c_1F+c_2F+\cdots c_kF
\]
or, on division by $F$,
\weq{II}{1=c_0+c_1+c_2+\cdots c_k,}
i.e. ``the sum of the coefficients in the polar $F_{yk}$ is always equal to unity.''\footnote{Translator's note: Read \ensuremath{F_{y^k}} for \ensuremath{F_{yk}}, the notation for the polar used in (I).}

\Art{24}{24}{24. Adjacent terms}\textit{Adjacent terms.} Each term $G_\varrho$ can be thought of as arising symbolically in the following way: one writes down $m$ factors $a_x$ and $n$ factors $b_x$, removes any $\varrho$ ($\varrho\leqq k$) factors, and
\Folio{26}replaces them by the corresponding factors $a_y$ or $b_y$, respectively.\footnote{Translator's note: The number removed altogether is \ensuremath{k}, not \ensuremath{\varrho}. The term just defined calls for selecting \ensuremath{\varrho} of the \ensuremath{a_x} factors and \ensuremath{k-\varrho} of the \ensuremath{b_x} factors, as the two binomial coefficients also show.} The numerator of the corresponding coefficient $c_\varrho$ always gives the number of ways in which this operation can be performed by taking different selections of factors, namely $\binom{m}{\varrho}\binom{n}{k-\varrho}$ times. Two successive terms $G_\varrho$ and $G_{\varrho+1}$
\[
\begin{aligned}
G_\varrho &= a_x^{m-\varrho}a_y^\varrho b_x^{n-k+\varrho}b_y^{k-\varrho}\\
G_{\varrho+1} &= a_x^{m-\varrho-1}a_y^{\varrho+1}b_x^{n-k+\varrho+1}b_y^{k-\varrho-1}
\end{aligned}
\]
differ only in that the product $a_xb_y$ of two factors has been replaced by the product $a_yb_x$, i.e. the preceding term has one more factor $a_x$ and one more factor $b_y$ than the following one. We call two terms which differ only in two such linear factors ``\gesperrt{adjacent terms}''. (See also no.~\XR{10}.) Their difference is:
\[
G_\varrho-G_{\varrho+1}=a_x^{m-\varrho-1}a_y^\varrho b_x^{n-k+\varrho}b_y^{k-\varrho-1}(a_xb_y-b_xa_y).
\]
But by the identity theorem, no.~\XR{11}, (III), we have:
\[
(a_xb_y-b_xa_y)=(ab)(xy).
\]
Hence:
\[
G_\varrho-G_{\varrho+1}=(ab)(xy)\cdot a_x^{m-\varrho-1}a_y^\varrho\cdot b_x^{n-k+\varrho}b_y^{k-\varrho-1},\ \text{i.e.}
\]
\begin{quote}
``The difference of any two adjacent terms of a polar always contains the factor $(ab)(xy)$.''
\end{quote}

\Art{25}{25}{25. Generalization of this theorem}\textit{Generalization of this theorem.} This theorem also holds, however, for the difference of any two terms
\[
G_\varrho-G_\sigma.
\]
For we have:
\[
G_\varrho-G_\sigma=G_\varrho-G_{\varrho+1}+G_{\varrho+1}-G_{\varrho+2}+G_{\varrho+2}-\cdots+G_{\sigma-1}-G_\sigma,
\]
where on the right the terms in each difference are adjacent. Finally, the theorem also holds for the difference
\[
F_{y^k}-G_\varrho.
\]
For if we multiply equation (II) of no.~\XR{23} by $G_\varrho$ and subtract it from equation (I), we obtain
\[
F_{y^k}-G_\varrho=c_0(G_0-G_\varrho)+c_1(G_1-G_\varrho)+\cdots+c_k(G_k-G_\varrho).
\]
Hence the theorem:
\begin{quote}
``\gesperrt{The difference between a polar and one of its terms always contains the factor} $(ab)(xy)$.''
\end{quote}

We shall pursue this fundamental theorem a little further. The other factor which, together with $(ab)(xy)$, makes up the difference $F_{y^k}-G_\varrho$ consists of a sum of terms $H_\sigma$ which are one order lower in
\Folio{27}$x$ and likewise in $y$. If we multiply the sum through by the factor $(ab)$, each term
\[
(ab)\,H_\sigma
\]
can be regarded as a term of a certain polar which is one degree lower than the original polar. Moreover, unlike $F_{y^k}$, this $(k-1)^{\text{th}}$ polar is not formed from the product
\[
f\cdot\varphi=a_x^m b_x^n
\]
of the two original forms, but---precisely on account of the bracket factor $(ab)$---from a form which arises from it by a single convolution. If we denote this form by
\[
(f,\varphi)^1,
\]
its polar by:
\[
(f,\varphi)_{y^{k-1}}
\]
and a term of that polar by
\[
G_{(f,\varphi)_{y^{k-1}}},
\]
we can put the theorem just obtained into the algebraic form
\weq{I}{G_\varrho=F_{y^k}+(xy)\sum c_iG_{(f,\varphi)_{y^{k-1}}}.}
The iteration suggests itself. Following this same rule, I replace the individual terms in the sum in (I) by their corresponding $(k-1)^{\text{th}}$ polars and a sum of other terms $K$, which again acquire the factor $(ab)(xy)$ and therefore belong to $(k-2)^{\text{th}}$ polars of forms obtained by two convolutions from $f\cdot\varphi$. The expression (I) then becomes:\footnote{Translator's note: In the subscript of the final \ensuremath{K}-term read \ensuremath{y^{k-2}} for \ensuremath{y^{k-1}}. Two convolutions have been made and the polar index has been lowered twice, as in (II).}
\[
G_\varrho=F_{y^k}+(xy)\sum c_i(f,\varphi)_{y^{k-1}}+(xy)^2\sum c_i^{(1)}K_{(f,\varphi)^2_{y^{k-1}}}
\]
If one repeats this process until one finally comes to zeroth polars of forms obtained from $f\cdot\varphi$ by $k$ convolutions, one arrives at the result:
\weq{II}{G_\varrho=F_{y^k}+(xy)\sum c_i(f,\varphi)_{y^{k-1}}+(xy)^2\sum c_i^{(1)}(f,\varphi)^2_{y^{k-2}}+\cdots+(xy)^k\sum c_i^{k-1}(f,\varphi)^k_{y^0}\,,\ \text{i.e.}}
\begin{quote}
``\gesperrt{Every term of a polar can be expanded into a sum of polars multiplied by powers of} $(xy)$. \gesperrt{The first term of this sum is the original polar itself and has coefficient unity}.''
\end{quote}

For the simple case considered here we shall give the series expansion later ($\S~8$), with the coefficients specified.

\Art{26}{26}{26. Example}\textit{Example.} I shall verify the results obtained thus far by an example. Let the given product be
\[
F=f\cdot\varphi=a_x^3\cdot b_x^3=r_{1x}r_{2x}r_{3x}\cdot r_{4x}r_{5x}r_{6x}.
\]

\Folio{28}According to the original definition (no.~\XR{21}), the second polar of this product is represented by:
\[
\begin{aligned}
F_{y^2}&=\frac{1}{2!\binom{6}{2}}\sum r_{i_1y}r_{i_2y}\cdot\frac{F}{r_{i_1x}r_{i_2x}}\\
&=\begin{aligned}[t]\frac{2!\,1}{2!\,15}\Big\{
&r_{1y}r_{2y}\,r_{3x}r_{4x}r_{5x}r_{6x}+r_{1y}r_{3y}\,r_{2x}r_{4x}r_{5x}r_{6x}+r_{1y}r_{4y}\,r_{2x}r_{3x}r_{5x}r_{6x}\\
&+r_{1y}r_{5y}\,r_{2x}r_{3x}r_{4x}r_{6x}+r_{1y}r_{6y}\,r_{2x}r_{3x}r_{4x}r_{5x}+r_{2y}r_{3y}\,r_{1x}r_{4x}r_{5x}r_{6x}\\
&+r_{2y}r_{4y}\,r_{1x}r_{3x}r_{5x}r_{6x}+r_{2y}r_{5y}\,r_{1x}r_{3x}r_{4x}r_{6x}+r_{2y}r_{6y}\,r_{1x}r_{3x}r_{4x}r_{5x}\\
&+r_{3y}r_{4y}\,r_{1x}r_{2x}r_{5x}r_{6x}+r_{3y}r_{5y}\,r_{1x}r_{2x}r_{4x}r_{6x}+r_{3y}r_{6y}\,r_{1x}r_{2x}r_{4x}r_{5x}\\
&+r_{4y}r_{5y}\,r_{1x}r_{2x}r_{3x}r_{6x}+r_{4y}r_{6y}\,r_{1x}r_{2x}r_{3x}r_{5x}+r_{5y}r_{6y}\,r_{1x}r_{2x}r_{3x}r_{4x}
\Big\}.
\end{aligned}
\end{aligned}
\]
If in this expression we replace the symbols $r_1r_2r_3$ by $a$ and the symbols $r_4r_5r_6$ by $b$, we obtain:\footnote{Translator's note: The last term of the first line should be \ensuremath{a_yb_ya_x^2b_x^2}. In the corresponding term of the preceding display, one of the two polarized factors comes from each group of three.}
\[
\begin{aligned}
F_{y^2}=\frac{1}{15}\Big\{
&a_y^2a_xb_x^3+a_y^2a_xb_x^3+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2+a_y^2b_ya_x^2b_x^2\\
&+a_y^2a_xb_x^3+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2\\
&+a_yb_ya_x^2b_x^2+a_yb_ya_x^2b_x^2+b_y^2a_x^3b_x+b_y^2a_x^3b_x+b_y^2a_x^3b_x
\Big\}.
\end{aligned}
\]
Collecting all like terms, we obtain:
\[
F_{y^2}=\frac{1}{5}\Big\{a_y^2a_xb_x^3+3a_yb_ya_x^2b_x^2+b_y^2a_x^3b_x\Big\}.
\]
We arrive at the same result by the binomial expansion of no.~\XR{22}. By that method:
\[
\begin{aligned}
F_{y^2}&=\frac{1}{\binom{6}{2}}\Big\{\binom{3}{2}a_x^3b_xb_y^2+\binom{3}{1}\binom{3}{1}a_x^2a_yb_x^2b_y+\binom{3}{2}a_xa_y^2b_x^3\Big\}\\
&=\frac{1}{5}\Big\{a_x^3b_xb_y^2+3a_x^2a_yb_x^2b_y+a_xa_y^2b_x^3\Big\}.
\end{aligned}
\]
Let us now form the difference between the polar and the second term. We obtain:\footnote{Translator's note: The second term on the second line, and the corresponding term in braces in the next display, should be subtracted. The second parenthesis on the first line contains the factor \ensuremath{a_yb_x-a_xb_y=-(ab)(xy)}.}
\[
\begin{aligned}
F_{y^2}-\frac{5}{5}a_x^2a_yb_x^2b_y &=\frac{1}{5}(a_x^3b_xb_y^2-a_x^2a_yb_x^2b_y)+\frac{1}{5}(a_xa_y^2b_x^3-a_x^2a_yb_x^2b_y)\\
&=\frac{1}{5}(ab)a_x^2b_xb_y(xy)+\frac{1}{5}(ab)a_xa_yb_x^2(xy)
\end{aligned}
\]
or
\[
F_{y^2}-a_x^2a_yb_x^2b_y=\frac{(xy)}{5}\Big\{(ab)a_x^2b_xb_y+(ab)a_xa_yb_x^2\Big\}.
\]
Each of the two terms in the second factor on the right represents a term of the first polar of a form which arises from $a_x^3b_x^3$ by convolution, namely the form:
\[
\Phi=(ab)a_x^2b_x^2.
\]
But the first polar of this form is precisely
\[
\Phi_y=\frac{1}{2}\Big\{(ab)a_x^2b_xb_y+(ab)a_xa_yb_x^2\Big\}.
\]
\Folio{29}Consequently we have\footnote{Translator's note: The preceding sign correction requires the right-hand side to read \ensuremath{F_{y^2}-\frac{1}{5}(ab)^2(xy)^2a_xb_x}. In the corrected difference the factor \ensuremath{a_xb_y-a_yb_x=(ab)(xy)} occurs a second time, rather than the two terms combining into \ensuremath{\Phi_y}.}
\[
a_x^2 b_x^2 a_y b_y = F_{y^2} - \frac{2}{5} (xy)\, \Phi_y.
\]

\Art{27}{27}{27. Example}\textit{Example.} Let us similarly calculate the fourth polar of
\[
P = a_x^6 b_x^4 .
\]
If we again imagine linear factors $r_{ix}$ introduced, the polar is represented by
\[
\binom{10}{4} P_{y^4} = \sum r_{1y} r_{2y} r_{3y} r_{4y} \cdot \frac{P}{r_{1x} r_{2x} r_{3x} r_{4x}} .
\]
From the 6 factors $a_x$ we can make $\binom{6}{4}$ groups of 4 factors $r_{ix}$ each.
Hence the initial term together with its coefficient is
\[
c_0 G_0 = \binom{6}{4} \binom{4}{0} a_y^4 a_x^2 b_x^4 .
\]
They can likewise be combined in $\binom{6}{3}$ ways into groups of 3 factors $r_{ix}$ each. Each of these combinations can occur multiplied by one factor $b_x$; consequently
\[
c_1 G_1 = \binom{6}{3} \binom{4}{1} a_y^3 b_y a_x^3 b_x^3 .
\]
In the same way one finds the other three terms and thus obtains\footnote{Translator's note: In the last term of the first display read \ensuremath{b_y^4} for \ensuremath{b_x^4}. This term is obtained by replacing all four of the \ensuremath{b_x} factors by \ensuremath{b_y}, as in the second display.}
\[ \binom{10}{4} P_{y^4} = \binom{6}{4} \binom{4}{0} a_y^4 a_x^2 b_x^4 + \binom{6}{3} \binom{4}{1} a_y^3 b_y a_x^3 b_x^3 + \binom{6}{2} \binom{4}{2} a_y^2 b_y^2 a_x^4 b_x^2 + \binom{6}{1} \binom{4}{3} a_y b_y^3 a_x^5 b_x + \binom{6}{0} \binom{4}{4} b_x^4 a_x^6 \]
or:
\[
P_{y^4} = \frac{1}{210} \left\{ 15 a_y^4 a_x^2 b_x^4 + 80 a_y^3 b_y a_x^3 b_x^3 + 90 a_y^2 b_y^2 a_x^4 b_x^2 + 24 a_y b_y^3 a_x^5 b_x + b_y^4 a_x^6 \right\} .
\]
One sees first that the sum of all the coefficients is unity. If we now subtract from $P_{y^4}$ the term
\[
G_2 = \frac{1}{210} \left\{ 15 a_y^2 b_y^2 a_x^4 b_x^2 + 80 a_y^2 b_y^2 a_x^4 b_x^2 + 90 a_y^2 b_y^2 a_x^4 b_x^2 + 24 a_y^2 b_y^2 a_x^4 b_x^2 + a_y^2 b_y^2 a_x^4 b_x^2 \right\} ,
\]
we obtain:
\[
P_{y^4} - G_2 = \frac{1}{210} \left\{ 15 (G_0 - G_2) + 80 (G_1 - G_2) + 24 (G_3 - G_2) + G_4 - G_2 \right\} .
\]
Now
\[
\begin{aligned}
G_1 - G_2 &= (ab)(yx)\, a_y^2 b_y a_x^3 b_x^2\\
G_3 - G_2 &= (ab)(xy)\, a_y b_y^2 a_x^4 b_x
\end{aligned}
\]
and consequently:\footnote{Translator's note: In the last display the monomials after the common factor \ensuremath{(ab)(xy)} should read \ensuremath{b_y^3 a_x^5} and \ensuremath{a_y b_y^2 a_x^4 b_x}, respectively. The first is the quotient for \ensuremath{G_4-G_3}; the second is the quotient already given for \ensuremath{G_3-G_2}.}
\[
\begin{aligned}
G_0 - G_2 &= G_0 - G_1 + G_1 - G_2 = (ab)(yx)\, a_y^3 a_x^2 b_x^3 + (ab)(yx)\, a_y^2 b_y a_x^3 b_x^2\\
G_4 - G_2 &= G_4 - G_3 + G_3 - G_2 = (ab)(xy)\, b_y^3 a_x^5 b_x + (ab)(xy)\, a_y b_y^2 a_x^2 b_x.
\end{aligned}
\]
\Folio{30}Consequently:\footnote{Translator's note: In the second monomial within the parentheses multiplied by \ensuremath{-15}, read \ensuremath{b_x^3} for \ensuremath{b_x}. This monomial comes from \ensuremath{G_0-G_1}; the cube is already present in the collected expression on the next line.}
\[
\begin{aligned}
P_{y^4} - G_2 &= \frac{(ab)(xy)}{210} \left\{ -15 \left( a_y^2 b_y a_x^3 b_x^2 + a_y^3 a_x^2 b_x \right) - 80 a_y^2 b_y a_x^3 b_x^2 + 24 a_y b_y^2 a_x^4 b_x + b_y^3 a_x^5 + a_y b_y^2 a_x^4 b_x \right\}\\
&= \frac{(ab)(xy)}{210} \left\{ -15 a_y^3 a_x^2 b_x^3 - 95 a_y^2 b_y a_x^3 b_x^2 + 25 a_y b_y^2 a_x^4 b_x + b_y^3 a_x^5 \right\} .
\end{aligned}
\]
Accordingly:
\[
G_2 = P_{y^4} + (xy) \left\{ \frac{1}{14} (ab)\, a_y^3 a_x^2 b_x^3 + \frac{19}{42} (ab)\, a_y^2 b_y a_x^3 b_x^2 - \frac{5}{42} (ab)\, a_y b_y^2 a_x^4 b_x - \frac{1}{210} (ab)\, b_y^3 a_x^5 \right\} .
\]
The terms within the braces on the right are all terms of the third polar of
\[
Q = (ab)\, a_x^5 b_x^3 .
\]
They could therefore be replaced in turn by $Q_{y^3}$ plus a sum of terms of second polars, and so forth.

\Art{28}{28}{28. Polars of an arbitrary product of forms}\textit{Polars of an arbitrary product of forms.} In no.~\XR{21} we have already defined the process by which the polar of a product of more than two forms is obtained. It remains to give operations of calculation by which this symbolic process can be replaced. The simplest course is again to use binomial expansion. Let $F$ now be the product of $\tau$ forms
\[
f = a_x^m, \quad \varphi = b_x^n, \quad \psi = c_x^p, \quad \ldots \ \text{etc.}
\]
Then the $k^{\text{th}}$ polar of $F$ is defined by the following quantity. In $F$ we replace $x_i$ by $x_i + \lambda y_i$, form the binomial expansions of the forms\footnote{Translator's note: The third power in this list should have exponent \ensuremath{p}, not \ensuremath{n}, because the third form is \ensuremath{\psi=c_x^p}.}
\[
(a_x + \lambda a_y)^m, \quad (b_x + \lambda b_y)^n, \quad (c_x + \lambda c_y)^n, \quad \ldots \ \text{etc.}
\]
and multiply the sums thus obtained. The coefficient of $\lambda^k$, divided by
\[
\binom{m+n+p+\cdots s}{k} ,
\]
gives the $k^{\text{th}}$ polar of $F$. The coefficients of this polar therefore have the form\footnote{Translator's note: In the last binomial coefficient of the numerator read \ensuremath{i_\tau} for \ensuremath{i_k}. There is one index per factor of the product; \ensuremath{k} is the sum of the selected indices, not the number of factors. For the same reason the lower \ensuremath{s} of the denominator should be \ensuremath{k}.}
\[
\frac{\binom{m}{i_1}\binom{n}{i_2}\binom{p}{i_3}\cdots\binom{s}{i_k}}{\binom{m+n+p+\cdots s}{s}}
\]
and their sum is again equal to unity, as is immediately evident from the original definition in no.~\XR{21}.

\Art{29}{29}{29. Examples}\textit{Examples.} We calculate the third polar of the product:
\[
F = a_x^3 b_x^2 c_x.
\]

\Folio{31}We have:\footnote{Translator's note: In the expansion of the square, the middle term should be \ensuremath{\binom{2}{1}\lambda b_x b_y}: it takes one factor from each of the two summands being squared.}
\[
\begin{aligned}
(a_x + \lambda a_y)^3 &= \binom{3}{0} a_x^3 + \binom{3}{1} \lambda a_x^2 a_y + \binom{3}{2} \lambda^2 a_x a_y^2 + \binom{3}{3} \lambda^3 a_y^3\\
(b_x + \lambda b_y)^2 &= \binom{2}{0} b_x^2 + \binom{2}{1} \lambda b_x^2 b_y + \binom{2}{2} \lambda^2 b_y^2\\
c_x + \lambda c_y &= \binom{1}{0} c_x + \binom{1}{1} \lambda c_y.
\end{aligned}
\]
The third polar is therefore:\footnote{Translator's note: In the braces, the second term should contain \ensuremath{a_x a_y^2} in place of \ensuremath{a_x^2 a_x}, and the last term should contain \ensuremath{c_y}, not \ensuremath{c_x}. The term \ensuremath{\binom{1}{1}\binom{2}{0}\binom{3}{2}\,a_x a_y^2 b_x^2 c_y} is missing. These are the corrections obtained by collecting the coefficient of \ensuremath{\lambda^3} in the product of the three expansions.}
\[
\begin{aligned}
F_{y^3} &= \frac{1}{\binom{6}{3}} \Big\{ \binom{1}{0}\binom{2}{0}\binom{3}{3}\, a_y^3 b_x^2 c_x + \binom{1}{0}\binom{2}{1}\binom{3}{2}\, a_x^2 a_x b_y b_x c_x\\
&\quad {}+ \binom{1}{0}\binom{2}{2}\binom{3}{1}\, a_y b_y^2 a_x^2 c_x + \binom{1}{1}\binom{2}{1}\binom{3}{1}\, a_y b_y c_y a_x^2 b_x\\
&\quad {}+ \binom{1}{1}\binom{2}{2}\binom{3}{0}\, a_x^3 b_y^2 c_x \Big\} .
\end{aligned}
\]
I should also like to call attention here to the number of terms in this polar. It is equal to the number of arrangements with repetition of the 4 elements $(0, 1, 2, 3)$ that have sum 3. This can be seen directly in this simple example; for in the coefficients of the individual terms\footnote{Translator's note: The list also needs \ensuremath{\binom{1}{1}\binom{2}{0}\binom{3}{2}}, for the missing triple \ensuremath{(1,0,2)}. In this count the three entries are bounded by 1, 2, and 3 respectively, the orders of the corresponding factors. With those bounds there are six triples of sum 3.}
\[
\binom{1}{0}\binom{2}{0}\binom{3}{3}, \quad \binom{1}{0}\binom{2}{1}\binom{3}{2}, \quad \binom{1}{0}\binom{2}{2}\binom{3}{1}, \quad \binom{1}{1}\binom{2}{1}\binom{3}{1}, \quad \binom{1}{1}\binom{2}{2}\binom{3}{0}
\]
it is precisely the lower rows of numbers that represent the arrangements just mentioned. This rule, which follows immediately from this method of calculating polars, holds in general as well.

Concerning the number of these arrangements, Cayley laid down the following law in 1856, Phil. Trans. vol. 146:
\begin{quote}
``If a number $p$ is represented as the sum of $\varrho$ numbers from the series
$0, 1, 2, \ldots$, the coefficient of $x^p z^{\varrho}$
in the expansion in ascending powers of $z$ of the
function
\[
\Phi = \frac{1}{(1-z)(1-xz)(1-x^2 z) \ldots (1-x^{\varrho} z)}
\]
gives the number of such representations.\footnote{Translator's note: As printed, the product counts unordered representations using entries no greater than \ensuremath{\varrho}, since each geometric factor counts the copies of one entry. For the unrestricted series in the statement the product must run over all nonnegative indices, or at least through \ensuremath{p} for the coefficient in question. For example, the printed product misses the one-term representation of 2 when \ensuremath{p=2} and \ensuremath{\varrho=1}.} (See also Faà di Bruno, Theory of Binary Forms, translated by Walter, p.~124.)
\end{quote}

\Art{30}{30}{30. Adjacent terms}\textit{Adjacent terms.} Here again, in polars of a product of forms, two terms are adjacent when they agree except for \gesperrt{one} pair of factors $q_x \cdot r_y$ (where $r$ and $q$ stand for any of the symbols $a, b, c, d, \ldots$, etc.). The difference of two adjacent terms again has the pair $(qr)(xy)$ as factors. If one then forms the difference of two arbitrary terms, or the difference between the polar and one of its terms, this difference has, in the first place, the factor $(xy)$. The second factor breaks up
\Folio{32}into a series of sums, each multiplied by one of the bracket factors $(qr)$. Each such partial sum is therefore an aggregate of terms belonging to $(k-1)^{\text{th}}$ polars of forms obtained from $F$ by convolution. The following theorem thus still holds:
\begin{quote}
``Every term of a polar of $F$ can be represented by the polar itself plus a sum of terms which in turn belong to lower polars of forms obtained from $F$ by convolution.''
\end{quote}

If one applies the same theorem to these terms of lower polars and repeats the procedure until all the terms have been replaced by polars, one sees the correctness of the following theorem:
\begin{quote}
``Every term of a polar, and hence every symbolic product with two \Example{72}sets of variables $x$ and $y$, can be expanded into a sum of polars proceeding in powers of $(xy)$.''
\end{quote}

\Art{31}{31}{31. Polars with more than two sets of cogredient variables}\textit{Polars with more than two sets of cogredient variables.} We have already extended the concept of the polar of \gesperrt{one} form in no.~\XR{18} by defining the following symbolic product also as a polar:
\[
f_{y^k z^{\lambda}} = a_x^{n-k-\lambda} a_y^k a_z^{\lambda} .
\]
In the same way we can polarize any symbolic product with respect to several sets of variables $y, z, u, v \ldots$, etc. In the symbolic product
\[
F = f \cdot \varphi \cdot \psi \ldots,
\]
which may be of order $m + n + p + \cdots = s$ in $x$, we replace the variables $x_i$ by $x_i + \varrho_1 y_i + \varrho_2 z_i + \cdots$, expand the individual factors $f, \varphi, \psi \ldots$ by the multinomial theorem, and multiply the sums thus obtained. Any polar, for instance the polar $F_{y^k z^{\lambda} u^{\nu}}$, is then given by the coefficient of $\varrho_1^k \varrho_2^{\lambda} \varrho_3^{\nu}$ divided by the multinomial coefficient:
\[
\frac{s!}{k! \, \lambda! \, \nu! \, (s-k-\lambda-\nu)!} .
\]
We again call it a \gesperrt{\Example{64}mixed} polar, and all the theorems established for simple polars and their terms carry over to these polars and their terms. In particular, the following theorem holds:
\begin{quote}
``Every symbolic product with arbitrarily many sets of cogredient variables $x, y, z, u \ldots$ can be expanded into a sum of polars multiplied by powers of $(xy), (yz), (xz) \ldots$, etc.
\end{quote}

\NextFolio{33}\SecMark{The process of transvection}\GSec{3}{The process of transvection.}

\Art{32}{32}{32. Definition}\textit{Definition.} The simplest symbolic products $u$ are
those which contain only two symbols:
\[
u = (ab)^k a_x^{m-k} b_x^{n-k}.
\]

They are called ``\Example{84}transvectants'', and the process by which they
arise is the process of convolution: the product
\[
P = a_x^m \cdot b_x^n
\]
of the two forms $f = a_x^m$, $\varphi = b_x^n$ is convolved $k$ times.
In what follows we shall also very often represent such a $k^{\text{th}}$
transvectant by
\[
U = (f, \varphi)^k
\]
If $n < m$, then $k$ can take all values from 0 to $n$.
In particular we have:
\[
\begin{aligned}
(f, \varphi)^0 &= f \cdot \varphi = a_x^m \cdot b_x^n\\
(f, \varphi)^n &= (ab)^n a_x^{m-n}.
\end{aligned}
\]
Every transvectant higher than the $n^{\text{th}}$ then vanishes
identically.

The transvectant is a form that can also be expressed without symbols,
a simultaneous covariant of $f$ and $\varphi$. Thus the purely symbolic
process of convolution here gives a result otherwise obtained by
calculation alone. (See no.~\XR{35}.) From the definition of the transvectant
as the result of the convolution of a product $f \cdot \varphi$ one
sees at once the validity of the following relations:
\weq{$\alpha$}{(c \cdot f, \varphi)^k = c \cdot (f, \varphi)^k, \quad \text{i.e.:}}
\begin{quote}
``The transvectant of a product $c \cdot f$, where $c$ is a constant,
with a form $\varphi$ is equal to the product of the transvectant
$(f, \varphi)^k$ and the constant $c$.''
\end{quote}
\weq{$\beta$}{(f + c_1 \cdot \psi,\ \varphi + c_2 \cdot \chi)^k = (f, \varphi)^k + c_1 \cdot (\psi, \varphi)^k + c_2 (f, \chi)^k + c_1 \cdot c_2 \cdot (\psi, \chi)^k, \quad \text{i.e.:}}
\begin{quote}
``The transvectant of linear systems of individual forms is equal
to a linear system of the transvectants of those forms.''
\end{quote}
\weq{$\gamma$}{(\varphi, f)^k = (ba)^k b_x^{n-k} a_x^{m-k} = (-1)^k \cdot (f, \varphi)^k, \quad \text{i.e.:}}
\begin{quote}
``The $k^{\text{th}}$ transvectant, on interchanging $f$ and $\varphi$,
retains or changes its sign according as $k$ is even or odd.''
\end{quote}

With a view to later investigations I shall also carry out, in a more
roundabout way, the convolutions by which a transvectant arises. Let us
for a moment suppose
\Folio{34}the $m$ symbolic factors of $f$ and the $n$ factors of $\varphi$ to be
distinct, say:
\[
\begin{aligned}
f &= r_{1x} r_{2x} r_{3x} \cdots r_{mx} = a_x^m\\
\varphi &= s_{1x} s_{2x} s_{3x} \cdots s_{nx} = b_x^n.
\end{aligned}
\]
The transvectant $(f, \varphi)^k$ then arises if we convolve the product
\[
P = f \cdot \varphi = r_{1x} r_{2x} \cdots r_{mx} \times s_{1x} s_{2x} \cdots s_{nx}
\]
$k$ times and afterwards replace $r_k$ by $a$ and $s_k$ by $b$ again.
But in order not to single out any of the individual factors, we shall
perform these $k$ convolutions in all possible ways, form the sum of all
the symbolic products thus obtained, and, in order that after reintroducing
the original symbols $a$ and $b$ we may recover the single product
$(ab)^k a_x^{m-k} b_x^{n-k}$, divide that sum by the total number of terms.
This number is in general equal to the product\footnote{Translator's note: The second binomial coefficient should be \ensuremath{\binom{n}{k}}.}
\[
\binom{m}{k} k! \times \binom{n}{m} k! = m(m-1) \cdots (m-k+1) \cdot n(n-1) \cdots (n-k+1),
\]
since, if we are to proceed in a wholly symmetrical manner, each
arrangement without repetition of $m$ elements of the $k^{\text{th}}$
class, paired with each arrangement without repetition of $n$ elements,
gives rise to a convolution. We therefore have:\footnote{Translator's note: In the last denominator read \ensuremath{s_{l_1x}} for \ensuremath{s_{k_1x}}.}
\[
\begin{aligned}
(f, \varphi)^k ={}& \frac{1}{m(m-1) \cdots (m-k+1)} \cdot \frac{1}{n(n-1) \cdots (n-k+1)}\\
&\cdot \sum (r_{i_1} s_{l_1}) \cdots (r_{i_k} s_{l_k}) \cdot \frac{f\,.\,\varphi}{r_{i_1 x} r_{i_2 x} \cdots s_{k_1 x} \cdots s_{l_k x}},
\end{aligned}
\]
and the expression on the right reduces to\footnote{Translator's note: The exponent of \ensuremath{b_x} should be \ensuremath{n-k}.}
\[
(f, \varphi)^k = (ab)^k a_x^{m-k} b_x^k,
\]
when we replace $r_k$ by $a$ and $s_k$ by $b$.

\Art{33}{33}{33. The Omega process and the transvectant}\textit{The Omega process and the transvectant.} The same result
that we obtained here by $k$ successive convolutions of the two forms $f$
and $\varphi$ also arises from $k$ applications of the Omega process,
if we first interchange $x$ with $y$ in one of the two forms and, after
performing the operation, replace $y$ by $x$ again. This can be seen
from the expansions in no.~\XR{20}, in which the Omega process, applied to
the product
\[
P = a_x^m b_y^n
\]
gave the results:
\[
\begin{aligned}
\Omega(P) &= (ab)\, a_x^{m-1} b_y^{n-1}\\
\Omega^2(P) &= (ab)^2\, a_x^{m-2} b_y^{n-2} \quad \text{etc.}
\end{aligned}
\]

\Folio{35}We therefore have the further defining equation:
\weq{III}{(f, \varphi)^k = \{\Omega^k (f_x \cdot \varphi_y)\}_{y=x}.}

\Art{34}{34}{34. Transvectant of the polars}\textit{Transvectant of the polars.} According to the original
definition, the transvectant was formed by replacing pairs of factors
$a_x b_x$ by the bracket factor $(ab)$.

We may introduce into this process a seemingly superfluous intermediate
operation, which we shall at once recognize, however, as fundamental
to the formation of the transvectant. For if in the product
\[
P = a_x^m \cdot b_x^n
\]
we first replace the $k$ pairs of factors $a_x b_x$ by $k$ pairs of
factors $a_y b_y$, and only then convolve $k$ times with respect to $y$,
we again obtain
\[
U = (ab)^k a_x^{m-k} b_x^{n-k}.
\]
But the intermediate operation was nothing other than polarization,
which had converted $P$ into the form
\[
f_{y^k} \cdot \varphi_{y^k} = a_x^{m-k} a_y^k \cdot b_x^{n-k} b_y^k
\]

The transvectant arose from this by convolution of the polars with
respect to $y$. We thus see the following theorem, which is of importance
especially for more complicated forms $f$ and $\varphi$:
\begin{quote}
``\gesperrt{The $k^{\text{th}}$ transvectant of the $k^{\text{th}}$
polars is equal to the $k^{\text{th}}$ transvectant of the forms,}''
or:
\end{quote}
\weq{IV}{U = (f, \varphi)^k = (f_{y^k}, \varphi_{y^k})^k.}

In this transvectant of the polars the variables $x$ are regarded as
constant, and the transvectant is taken to the full order in the variables
$y$, i.e.\ the operation yields a simultaneous \gesperrt{invariant} of the polars
with respect to the $y$.

\Art{35}{35}{35. Non-symbolic expression for the transvectant of two simple forms f and φ}\textit{Non-symbolic expression for the transvectant of two simple
forms $f$ and $\varphi$.} Let us now denote the $k^{\text{th}}$ polar
of $f$ by
\[
r_y^k = a_x^{m-k} a_y^k,
\]
and likewise the $k^{\text{th}}$ polar of $\varphi$ by
\[
s_y^k = b_x^{n-k} b_y^k,
\]
then the $k^{\text{th}}$ transvectant of these two forms $f$ and
$\varphi$ is denoted by:
\[
(rs)^k = (f_{y^k}, \varphi_{y^k})^k = (f, \varphi)^k = a_x^{m-k} b_x^{n-k} (ab)^k.
\]

\Folio{36}But $r_y^k = r$, regarded as a function of $y$, is given without
symbols by:
\[
r = \bar r_0 y_1^k + \binom{k}{1} \bar r_1 y_1^{k-1} y_2 + \binom{k}{2} \bar r_2 y_1^{k-2} y_2^2 + \cdots + \bar r_k y_2^k
\]
and likewise
\[
s = \bar s_k y_2^k + \binom{k}{1} \bar s_{k-1} y_2^{k-1} y_1 + \binom{k}{2} \bar s_{k-2} y_2^{k-2} y_1^2 + \cdots + \bar s_0 y_1^k.
\]

Here the non-symbolic coefficients $r_i$, $\bar s_i$ are in general functions
of $x$.\footnote{Translator's note: The first coefficient should be written \ensuremath{\bar r_i}, with a bar, as in the expansion of \ensuremath{r} above.} If, on the other hand, we express $r$ and $s$ symbolically,
putting
\[
\begin{aligned}
r &= (r_1 y_1 + r_2 y_2)^k\\
s &= (s_1 y_1 + s_2 y_2)^k;
\end{aligned}
\]
then the invariant in symbolic notation is
\weq{I}{(rs)^k = r_1^k s_2^k - \binom{k}{1} r_1^{k-1} r_2 s_2^{k-1} s_1 + \binom{k}{2} r_1^{k-2} r_2^2 s_2^{k-2} s_1^2 + \cdots \pm r_2^k s_1^k.}

But if one replaces the symbolic coefficients\footnote{Translator's note: The third entries should be \ensuremath{r_1^{k-2}\cdot r_2^2} and \ensuremath{s_1^{k-2}\cdot s_2^2}, respectively: the terms in \ensuremath{y_1^{k-2}y_2^2} take two copies of the second symbol and \ensuremath{k-2} of the first.}
\[
\begin{gathered}
r_1^k, \quad r_1^{k-1} \cdot r_2, \quad r_2^{k-2} \cdot r_2^2, \quad \ldots\\
s_1^k, \quad s_1^{k-1} \cdot s_2, \quad s_2^{k-2} \cdot s_2^2, \quad \ldots
\end{gathered}
\]
by the actual coefficients
\[
\begin{gathered}
\bar r_0, \quad \bar r_1, \quad \bar r_2, \quad \ldots\\
\bar s_0, \quad \bar s_1, \quad \bar s_2, \quad \ldots,
\end{gathered}
\]
one obtains, as the non-symbolic expression for the transvectant
$(f, \varphi)^k$, the invariant of the polars:
\weq{II}{(rs)^k = \bar r_0 \bar s_k - \binom{k}{1} \bar r_1 \bar s_{k-1} + \binom{k}{2} \bar r_2 \bar s_{k-2} - + \cdots \pm \bar r_k \bar s_0.}

This expression is a simultaneous covariant of $f$ and $\varphi$.
It gives directly the bilinear invariant of the two forms whenever
$m = n = k$, i.e.\ when the order of both forms agrees with the index
of the transvectant.

Now the coefficients of the polar are nothing other than the quantities
\[
\frac{(m-k)!}{m!} \frac{\partial^k f}{\partial x_1^{k-\varrho} \cdot \partial x_2^\varrho} \quad \text{(see no.~\XR{14}, (8)).}
\]

If we accordingly replace them in (I)\footnote{Translator's note: The formula meant is (II), in which these coefficients occur.} by these differential coefficients,
we obtain as the expression for the $k^{\text{th}}$ transvectant
\[
\begin{aligned}
(f, \varphi)^k &= (rs)^k = \frac{(m-k)!}{m!} \frac{(n-k)!}{n!} \left\{ \frac{\partial^k f}{\partial x_1^k} \cdot \frac{\partial^k \varphi}{\partial x_2^k} \right.\\
&\quad \left. - \binom{k}{1} \frac{\partial^k f}{\partial x_1^{k-1} \partial x_2} \cdot \frac{\partial^k \varphi}{\partial x_2^{k-1} \partial x_1} + \cdots \pm \frac{\partial^k f}{\partial x_2^k} \frac{\partial^k \varphi}{\partial x_1^k} \right\},
\end{aligned}
\]
\Folio{37}or, in a shorter and readily intelligible notation:\GNoteText{Equation (III) shows that $(f, \varphi)^k = 0$ is a linear
differential equation for determining the form $\varphi$ as soon as $f$
is assumed known.}
\weq{III}{(f, \varphi)^k = \frac{(m-k)!}{m!}\,\frac{(n-k)!}{n!}\left\{\frac{\partial f}{\partial x_1}\frac{\partial \varphi}{\partial x_2} - \frac{\partial f}{\partial x_2}\cdot\frac{\partial \varphi}{\partial x_1}\right\}^k.\GMark }
If we compare this expression with that for the $k^{\text{th}}$ polar
of $f=a_x^m$, no.~\XR{14} (8),
\[
f_{y^k} = \frac{(m-k)!}{m!}\left\{\frac{\partial f}{\partial x_1}y_1+\frac{\partial f}{\partial x_2}y_2\right\}^k,
\]
we see that the process of transvection can also be formulated as follows:
\begin{quote}
``The $k^{\text{th}}$ transvectant of $f$ with $\varphi$ is obtained
by replacing, in the $k^{\text{th}}$ polar of $f$, $y_1$ by $b_2$ and $y_2$
by $-b_1$, and adjoining as a factor the corresponding $(n-k)^{\text{th}}$
power of the symbol $b_x$ of $\varphi$.''
\end{quote}

\Art{36}{36}{36. Examples of simultaneous covariants and invariants}\textit{Examples of simultaneous covariants and invariants.} I shall
now actually form a series of transvectants. As already mentioned, one
obtains the simultaneous bilinear invariant of two forms of the same
order directly from relation (II).

If, for example,
\[
\begin{aligned}
f&=a_x^2=\bar a_0x_1^2+2\bar a_1x_1x_2+\bar a_2x_2^2\\
\varphi&=b_x^2=\bar b_0x_1^2+2\bar b_1x_1x_2+\bar b_2x_2^2,
\end{aligned}
\]
then
\weq{1}{(f,\varphi)^2=(a_y^2,b_y^2)^2=(ab)^2=\bar a_0\bar b_2-2\bar a_1\bar b_1+\bar a_2\bar b_0.}

Likewise, if $f=a_x^3$ and $\varphi=b_x^3$, we have:
\weq{2}{(ab)^3=\bar a_0\bar b_3-3\bar a_1\bar b_2+3\bar a_2\bar b_1-\bar a_3\bar b_0.}
Let us also calculate the second transvectant of the two forms $f$ and
$\varphi$. The second polar of $f$ is given without symbols by\footnote{Translator's note: In this display and in the display obtained below by substitution and multiplication, read \ensuremath{\bar a_3x_2} for \ensuremath{\bar a_3x_3}. The corresponding term of the polar comes from the cubic term in the second variable, and the ensuing expansion already uses \ensuremath{x_2}.}
\[
f_{y^2}=a_y^2a_x=(\bar a_0x_1+\bar a_1x_2)y_1^2+2(\bar a_1x_1+\bar a_2x_2)y_1y_2+(\bar a_2x_1+\bar a_3x_3)y_2^2.
\]

If one replaces in this expression
\[
\begin{aligned}
y_1 &\ \text{by}\ \ b_2\\
y_2 &\ \text{by}\ -b_1
\end{aligned}
\]
and multiplies by $b_x$, one obtains
\[
(ab)^2a_xb_x=(\bar a_0x_1+\bar a_1x_2)b_2^2b_x-2(\bar a_1x_1+\bar a_2x_2)b_1b_2b_x+(\bar a_2x_1+\bar a_3x_3)b_1^2b_x,
\]
or, on replacing $b_x$ by $b_1x_1+b_2x_2$:
\[
\begin{aligned}
(ab)^2a_xb_x={}&(\bar a_0x_1+\bar a_1x_2)(b_1b_2^2x_1+b_2^3x_2)-2(\bar a_1x_1+\bar a_2x_2)(b_1^2b_2x_1+b_1b_2^2x_2)\\
&+(\bar a_2x_1+\bar a_3x_2)(b_1^3x_1+b_1^2b_2x_2).
\end{aligned}
\]

If one here substitutes the actual coefficients for the symbolic
coefficients $b_1^3, b_1^2, b_2$, etc.,\footnote{Translator's note: The comma between \ensuremath{b_1^2} and \ensuremath{b_2} separates what should be the single product \ensuremath{b_1^2b_2}, the cubic monomial corresponding to \ensuremath{\bar b_1}.} and arranges the result by the
powers of the variables $x$, one obtains:\footnote{Translator's note: In (3) on printed page 38, the last sign within the parentheses multiplying \ensuremath{x_1x_2} should be minus. The product of \ensuremath{\bar a_3x_2} and \ensuremath{b_1^3x_1} in the preceding display contributes \ensuremath{+\bar a_3\bar b_0} to the coefficient of \ensuremath{x_1x_2}, and the parentheses have a minus sign in front.}
\weq{3}{\FolioM{38}
\begin{aligned}
(ab)^2a_xb_x={}&(\bar a_0\bar b_2-2\bar a_1\bar b_1+\bar a_2\bar b_0)x_1^2 - (\bar a_1\bar b_2+\bar a_2\bar b_1-\bar a_0\bar b_3+\bar a_3\bar b_0)x_1x_2\\
&+(\bar a_1\bar b_3-2\bar a_2\bar b_2+\bar a_3\bar b_1)x_2^2.
\end{aligned}
}

\Art{37}{37}{37. Examples of covariants and invariants of one form}\textit{Examples of covariants and invariants of one form.} In the
account of the process of transvection, $f$ and $\varphi$ were arbitrary
forms. We may now choose as the form $\varphi$ the form $f$ itself and
thus obtain covariants and invariants of a single form by taking its
transvectants with itself.

Thus example (2) in no.~\XR{36} gives, for the cubic form\footnote{Translator's note: In the last term of the expansion below, read \ensuremath{-\bar a_3\bar a_0}. In specializing (2), the coefficient \ensuremath{\bar b_0} is replaced by \ensuremath{\bar a_0}.}
\[
\begin{aligned}
f&=a_x^3=b_x^3\\
(ab)^3&=\bar a_0\bar a_3-3\bar a_1\bar a_2+3\bar a_2\bar a_1-\bar a_3a_0=0,
\end{aligned}
\]
i.e.\ the third transvectant of $f$ with itself vanishes, as follows
a priori from the symbolic product $(ab)^3$. (See no.~\XR{8}.)

Likewise, by example (3) in no.~\XR{36}, we have
\weq{4}{(ab)^2a_xb_x=2\left[(\bar a_0\bar a_2-\bar a_1^2)x_1^2+(\bar a_0\bar a_3-\bar a_1\bar a_2)x_1x_2+(\bar a_1\bar a_3-\bar a_2^2)x_2^2\right].}

If one denotes this covariant of $f$ by $\Delta_x^2$, and accordingly
its coefficients by $\bar\Delta_0, \bar\Delta_1, \bar\Delta_2$, one can
form its first transvectant with $f$ and then its second transvectant
with itself in the following way. We have:
\[
(f, \Delta)=(a\Delta)a_x^2\Delta_x=\frac{1}{2}\cdot\frac{1}{3}\left\{\frac{\partial f}{\partial x_1}\frac{\partial \Delta}{\partial x_2} - \frac{\partial f}{\partial x_2}\frac{\partial \Delta}{\partial x_1}\right\}.
\]

One thus obtains\footnote{Translator's note: In the second line of this display read \ensuremath{\bar\Delta_1} for \ensuremath{\Delta_1}, and in the third \ensuremath{2\bar a_2x_1x_2} for \ensuremath{2\bar a_2x_2}. The symbolic product \ensuremath{\Delta_2\Delta_x} has coefficients \ensuremath{\Delta_1\Delta_2} and \ensuremath{\Delta_2^2}, which represent the actual coefficients with those bars.}
\[
\begin{aligned}
(a\Delta)a_x^2\Delta_x={}&(\bar a_0x_1^2+2\bar a_1x_1x_2+\bar a_2x_2^2)\Delta_2\Delta_x-(\bar a_1x_1^2+2\bar a_2x_1x_2+\bar a_3x_2^2)\Delta_1\Delta_x\\
={}&(\bar a_0x_1^2+2\bar a_1x_1x_2+\bar a_2x_2^2)(\Delta_1x_1+\bar\Delta_2x_2)\\
&-(\bar a_1x_1^2+2\bar a_2x_2+\bar a_3x_2^2)(\bar\Delta_0x_1+\bar\Delta_1x_2).
\end{aligned}
\]

If one now replaces the coefficients of $\Delta$ by their values,
namely:\footnote{Translator's note: In the value of \ensuremath{\bar\Delta_2}, the last term inside the parentheses should be \ensuremath{-\bar a_2^2}, as is seen from the coefficient of \ensuremath{x_2^2} in (4).}
\[
\begin{aligned}
\bar\Delta_0 &\ \text{by}\ \ 2(\bar a_0\bar a_2-\bar a_1^2)\\
\bar\Delta_1 &\ \text{by}\ \ (\bar a_0\bar a_3-\bar a_1\bar a_2)\\
\bar\Delta_2 &\ \text{by}\ \ 2(\bar a_1\bar a_3-a_2^2),
\end{aligned}
\]
and arranges the result in descending powers of $x_1$, one obtains:
\weq{5}{
\begin{aligned}
(a\Delta)a_x^2\Delta_x={}&(\bar a_0^2\bar a_3-3\bar a_0\bar a_1\bar a_2+2\bar a_1^3)x_1^3+3(\bar a_0\bar a_1\bar a_3-2\bar a_0\bar a_2^2+\bar a_1^2\bar a_2)x_1^2x_2\\
&-3(\bar a_0\bar a_2\bar a_3-2\bar a_1^2\bar a_3+\bar a_1\bar a_2^2)x_1x_2^2-(\bar a_0\bar a_3^2-3\bar a_1\bar a_2\bar a_3+2\bar a_2^3)x_2^3.
\end{aligned}
}

Finally, the second transvectant of the quadratic form $\Delta$ with
itself gives
\[
\FolioM{39}\begin{aligned}
(\Delta, \Delta)^2&=(\Delta \Delta^{(1)})^2=(\Delta_1^2\Delta_2^{(1)2}-2\Delta_1\Delta_2^{(1)}\Delta_2\Delta_1^{(1)}+\Delta_2^2\Delta_1^{(1)2})=2(\bar\Delta_0\bar\Delta_2-\bar\Delta_1^2)\\
&=2\left\{4(\bar a_0\bar a_2-\bar a_1^2)(\bar a_1\bar a_3-\bar a_2^2)-(\bar a_0\bar a_3-\bar a_1\bar a_2)^2\right\},
\end{aligned}
\]
or\footnote{Translator's note: The letters with subscripts in (6) stand for the actual coefficients \ensuremath{\bar a_i}. The bars used in the preceding line are omitted throughout (6); restoring them gives precisely the expansion of that line.}
\weq{6}{(\Delta, \Delta)^2=2\left\{6a_0a_1a_2a_3-4a_2^3a_0-4a_1^3a_3+3a_1^2a_2^2-a_0^2a_3^2\right\}.}

By simple processes of transvection we have thus obtained an invariant
of the $4^{\text{th}}$ degree in the coefficients, a covariant of the
$3^{\text{rd}}$ degree in the coefficients and of the same order in
the variables, and further a covariant of the $2^{\text{nd}}$ order,
all belonging to the cubic form $f$. We shall see later that these three
forms are the only \gesperrt{independent} covariants of $f$, i.e.\ that
all the others can be expressed rationally and integrally in terms of
$f$ and these three.

\Art{38}{38}{38. Transvectants of products of forms}\textit{Transvectants of products of forms.} We now pass to the more
complicated case of the process of transvection, in which each of the
two forms to be transvected is a product of simple forms. The transvectant
is then no longer represented, as in the preceding case, by a
\gesperrt{single} symbolic product, but by a whole series of them,
which we shall now determine.

Let $F$ be the product of the forms
\[
f_1=a_x^m,\quad f_2=b_x^n,\quad\cdots f_k=k_x^p;
\]
and let $\Phi$ be the product of the forms
\[
\varphi_1=\alpha_x^\mu,\quad \varphi_2=\beta_x^\nu,\quad\cdots \varphi_\varkappa=\varkappa_x^\pi.
\]

For the linear symbolic factors of the forms $f_i$ we introduce in order
the factors $r_{ix}$; their number $s$ is therefore equal to the sum of
the orders of all the forms, that is,
\[
s=m+n+\cdots+p.
\]

We likewise replace the linear factors of the forms $\varphi$ by the
factors $\varrho_{ix}$; their number $\sigma$ is then
\[
\sigma=\mu+\nu+\cdots+\pi.
\]

The $k^{\text{th}}$ transvectant of the two forms $F$ and $\Phi$ is then
obtained if we convolve the product
\[
\Pi=r_{1x}r_{2x}\cdots r_{sx}\cdot\varrho_{1x}\varrho_{2x}\cdots\varrho_{\sigma x}
\]
$k$ times in all possible ways, joining different arrangements of $k$
factors $r_{ix}$ with fresh arrangements of $k$ factors $\varrho_{\lambda x}$
to form $k$ bracket factors. The sum of all the symbolic products thus
obtained, divided by their number, gives the transvectant of $F$ with
$\Phi$. This number is therefore
\Folio{40}equal to the product of the number of arrangements of $s$ elements
of the $k^{\text{th}}$ class and the number of arrangements of $\sigma$
elements of the $k^{\text{th}}$ class. The transvectant is therefore
defined by the equation:
\weq{I}{
\begin{aligned}
(F, \Phi)^k={}&\frac{(s-k)!}{s!}\cdot\frac{(\sigma-k)!}{\sigma!}\\
&\cdot\sum(r_{i_1}\varrho_{\lambda_1})(r_{i_2}\varrho_{\lambda_2})\cdots(r_{i_k}\varrho_{\lambda_k})r_{i_{k+1}x}\cdots r_{i_sx}\cdot\varrho_{\lambda_{k+1}x}\cdots\varrho_{\lambda_\sigma x}.
\end{aligned}
}

If one replaces in this sum
\[
\begin{aligned}
r_{1x},\ r_{2x},\ \cdots r_{mx} &\ \text{by}\ \ a_x\\
r_{m+1,x},\ \cdots r_{m+n,x} &\ \text{by}\ \ b_x\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
\varrho_{1x},\ \varrho_{2x},\ \cdots \varrho_{\mu x} &\ \text{by}\ \ \alpha_x\\
\varrho_{\mu+1,x},\ \cdots \varrho_{\mu+\nu,x} &\ \text{by}\ \ \beta_x,\ \text{etc.}
\end{aligned}
\]
and collects like \Example{35}terms, one obtains the transvectant expressed in the
original symbols of $F$ and $\Phi$. The sum of all the coefficients in
this sum is equal to unity, as follows directly from the definition of
the transvectant. (See also no.~\XR{32}.)

\textit{Remark.} It may also be observed that in the actual calculation
of such transvectants it is not necessary to combine every arrangement
of the elements $r_k$ with every arrangement of the elements $\varrho_k$.
It suffices, rather, to convolve each \gesperrt{combination} of $k$
factors $r_{kx}$ with each arrangement of $k$ factors $\varrho_{kx}$,
since this already gives all the genuinely distinct ways of joining
them. The number of terms is then equal to that mentioned above divided
by $k!$. If I performed more convolutions than necessary in the expansion
given above, it was partly to preserve the symmetry and partly to bring
out the agreement of the numerical coefficient
\[
\frac{(s-k)!}{s!}\ \frac{(\sigma-k)!}{\sigma!}
\]
with that given in no.~\XR{35} (III).

\Art{39}{39}{39. Example}\textit{Example} 1. I shall illustrate this expression for the
process of transvection by a simple example already treated in no.~\XR{37}.
We there calculated the second transvectant of the quadratic covariant
of a cubic form with itself, and for this purpose introduced the new
symbol $\Delta$ for it. If we now form directly the second transvectant
of this form
\[
\Delta=(ab)^2a_xb_x=(cd)^2c_xd_x=\text{etc.}
\]
with itself, we obtain from the preceding expansions
\[
\begin{aligned}
\left((ab)^2a_xb_x,\ (cd)^2c_xd_x\right)^2&=(ab)^2(cd)^2(a_xb_x,\ c_xd_x)^2\\
&=\frac{1}{2}\left\{(ab)^2(cd)^2(ac)(bd)+(ab)^2(cd)^2(ad)(bc)\right\}.
\end{aligned}
\]
\Folio{41}The two terms are equal to one another, for they pass into one another
by the interchange of the equivalent symbols $a$ and $b$, or $c$
and $d$. Their sum can therefore be replaced by twice the first term,
and thus this invariant $(\Delta,\ \Delta)^2$ is also represented by
\[
(\Delta,\ \Delta)^2 = (ab)^2(cd)^2(ac)(bd) = (ab)^2(cd)^2(ad)(bc).
\]

\textit{Example} 2. We set ourselves the further problem of expressing
a covariant or invariant of a form $f$, given as a symbolic product,
in terms of the differences of the roots of that form. I shall develop
the method by an example. Let the form $f = a_x^4$ be given; it possesses
an invariant $i = (ab)^4$. To express it in terms of the roots $\alpha_1$, $\alpha_2$, $\alpha_3$, $\alpha_4$ of $f$, we first form this
invariant by taking the fourth transvectant of $a_x^4$ with
\[
f = \alpha_{1x}\ \alpha_{2x}\ \alpha_{3x}\ \alpha_{4x}
\]
and obtain by no.~\XR{38} (I):
\weq{1}{i = (ab)^4 = (a\alpha_1)(a\alpha_2)(a\alpha_3)(a\alpha_4);}
in this way one symbol $b$ has already been replaced by the roots $\alpha_1\alpha_2\alpha_3\alpha_4$.
For the symbol $a$, therefore, the roots $\alpha_i$ still have to be
introduced. To this end we replace $a$ in (1) by $z$ and take the
fourth transvectant of the polar $b_z^4 = \alpha_{1z}\alpha_{2z}\alpha_{3z}\alpha_{4z}$ with the
polar $a_z^4 = \alpha_{1z}\alpha_{2z}\alpha_{3z}\alpha_{4z}$. We thus obtain
by no.~\XR{38} (I) and the Remark:
\[
\begin{aligned}
(a_z^4,\ b_z^4)^4 &= (ab)^4 = (\alpha_{1z}\cdot\alpha_{2z}\cdot\alpha_{3z}\cdot\alpha_{4z},\ \alpha_{1z}\alpha_{2z}\alpha_{3z}\alpha_{4z})^4\\
&= \frac{1}{4!}\sum (\alpha_{i_1}\alpha_1)(\alpha_{i_2}\alpha_2)(\alpha_{i_3}\alpha_3)(\alpha_{i_4}\alpha_4),
\end{aligned}
\]
or, omitting those terms of the sum which vanish identically on account
of factors $(\alpha_{i_1}\alpha_{i_1}) = 0$:\footnote{Translator's note:
Let \ensuremath{A,B,C} be the three bracket products in braces, in
the order printed. The expression for the invariant should read
\ensuremath{i=(A^2+B^2+C^2)/12}. The three permutations consisting of
two transpositions contribute \ensuremath{A^2+B^2+C^2}; the six
four-cycles contribute \ensuremath{2AB+2BC-2AC}. Since
\ensuremath{A-B+C=0}, the sum is \ensuremath{2(A^2+B^2+C^2)} before
division by \ensuremath{4!}.}
\[
(ab)^4 = i = \frac{1}{4!}\left\{(\alpha_1\alpha_2)(\alpha_3\alpha_4) + (\alpha_1\alpha_3)(\alpha_2\alpha_4) + (\alpha_1\alpha_4)(\alpha_2\alpha_3)\right\}^2.
\]

One proceeds in exactly the same way in general. One first replaces a
symbol of the covariant by $y$ and forms the $n^{\text{th}}$ transvectant
of this polar with the polar $f_{y^n} = \alpha_{1y}\alpha_{2y}\cdots\alpha_{ny}$.
One thus obtains an aggregate of terms containing one symbol fewer.
In each of these terms one again replaces a symbol by $z$ and in turn
takes its $n$-fold transvectant with
$f_{z^n} = \alpha_{1z}\alpha_{2z}\cdots\alpha_{nz}$, etc. The number of symbols is thereby reduced by 2,
and one continues the process in this way.

\Art{40}{40}{40. Representation of a transvectant by transvecting polars. First case}\textit{Representation of a transvectant by transvecting polars.
First case.} In calculating a transvectant to be taken of two products
of forms, one can now, however,
\Folio{42}also make use again of the theorem already proved in no.~\XR{34}.
The theorems on the properties of polars can then be transferred to
transvectants. In the following developments, however, I shall restrict
myself to the case in which $F$ and $\Phi$ are assumed to be products of
only two forms each, since the generalization merely requires repeated
application of the operations of the particular case and calls for no
new considerations. Let it further be assumed for the moment that the
order of the two products in $x$ is equal to the index $k$ of the
transvectant, and hence that, when
\[
\begin{aligned}
F &= f\cdot\varphi = a_x^m\cdot b_x^n\\
\Phi &= \psi\cdot\chi = \alpha_x^\mu\cdot\beta_x^\nu
\end{aligned}
\]
the exponent of the transvectant
\[
U = (F,\ \Phi)^k
\]
satisfies the relation
\[
k = m+n = \mu+\nu.
\]

On this assumption the $k^{\text{th}}$ polar of $F$ consists of the single term
\[
F_{y^k} = a_y^m\cdot b_y^n
\]
and similarly
\[
\Phi_{y^k} = \alpha_y^\mu\cdot\beta_y^\nu.
\]

If one convolves the product $F_{y^k}\cdot \Phi_{y^k}$ in all possible ways,
for example by temporarily denoting the linear factors of the one polar
by $r_{ix}$ and those of the other by $\varrho_{kx}$, and then joining by
convolution the single combination of the $r_{ix}$ with all permutations
of the $\varrho_{ix}$, the sum of all these terms, divided by their
number, gives the $k^{\text{th}}$ transvectant of $F$ with $\Phi$.
If one now replaces $r_{ix}$ and $\varrho_{ix}$ in the appropriate
manner by the original factors $a_x$ $b_x$ $\alpha_x$ $\beta_x$,
and then collects all like terms into a single term $L_s$, the
transvectant is represented by
\[
(F,\ \Phi)^k = \sum q_s L_s,
\]
where $L_s$ is of the form $(a\alpha)^{\nu_1}(b\beta)^{\nu_2}(a\beta)^{\nu_3}(b\beta)^{\nu_4}$, $\nu_1+\nu_2+\nu_3+\nu_4=k$,
and the $q_s$ are constant coefficients whose sum is equal to
one.\footnote{Translator's note: The last factor in the displayed
form of \ensuremath{L_s} should be \ensuremath{(b\alpha)^{\nu_4}}.
Each convolution pairs one of \ensuremath{a,b} with one of
\ensuremath{\alpha,\beta}; the other three pairings are already listed.}

\Art{41}{41}{41. Second case}\textit{Second case.} If now the order of the product $F$ and that
of the product $\Phi$ are both greater than the index of the transvectant,
or if at most one of the two products is of order equal to that index,
then the $k^{\text{th}}$ polar of $F$ (cf. no.~\XR{22})\footnote{Translator's note:
The binomial terms in the expansion of \ensuremath{F_{y^k}} are to be
divided by \ensuremath{\binom{m+n}{k}}, and those in the expansion of
\ensuremath{\Phi_{y^k}} on the next page by \ensuremath{\binom{\mu+\nu}{k}}. In the second term of the latter read \ensuremath{\beta_y^{k-1}} for \ensuremath{\beta_y}. At \ensuremath{y=x} the unnormalized sums multiply the original forms
by these binomial coefficients, by Vandermonde's identity, whereas a
normalized polar then equals the original form.} is
\[
F_{y^k} = \binom{m}{0}\binom{n}{k} a_x^m b_x^{n-k} b_y^k + \binom{m}{1}\binom{n}{k-1} a_x^{m-1} a_y b_x^{n-k+1} b_y^{k-1} + \cdots = \sum c_i G_i
\]
and similarly
\[
\FolioM{43}\Phi_{y^k} = \binom{\mu}{0}\binom{\nu}{k} \alpha_x^\mu \beta_x^{\nu-k} \beta_y^k + \binom{\mu}{1}\binom{\nu}{k-1} \alpha_x^{\mu-1} \alpha_y \beta_x^{\nu-k+1} \beta_y + \cdots = \sum p_\varrho H_\varrho.
\]

The transvectant is obtained by convolving the product
\[
F_{y^k}\cdot \Phi_{y^k} = \sum c_i G_i \cdot \sum p_\varrho H_\varrho
\]
in all possible ways with respect to the factors linear in $y$. It is
therefore represented by the sum
\weq{I}{(F,\ \Phi)^k = \sum\sum c_i\cdot p_\varrho (G_i,\ H_\varrho)^k,}
where the term $(G_i,\ H_\varrho)^k$ is obtained by taking any pair
of terms of the $k^{\text{th}}$ polars and applying the process
of convolution to them $k$ times. The transvectant of the two forms
$F$ and $\Phi$ is thus reduced to a sum of transvectants of forms $G_i$ and $H_\varrho$
whose order in $y$ agrees exactly with the index of the transvectant.
By no.~\XR{40} each such transvectant is represented by
\[
(G_i,\ H_\varrho)^k = \sum q_s L_s.
\]

Substituting these in (I), one obtains:
\[
\begin{aligned}
(F,\ \Phi)^k &= \sum\sum c_i p_\varrho \sum q_s L_s = \sum\sum\sum c_i p_\varrho q_s L_s\\
&= \sum \lambda_{i\varrho s}(a\alpha)^{\nu_1}(b\beta)^{\nu_2}(a\beta)^{\nu_3}(b\beta)^{\nu_4}\, a_x^{m-(\nu_1+\nu_3)}\, b_x^{n-(\nu_2+\nu_4)}\, \alpha_x^{\mu-(\nu_1+\nu_3)}\, \beta_x^{\nu-(\nu_2+\nu_4)}.
\end{aligned}
\]

Here\footnote{Translator's note: The fourth bracket factor should
again be \ensuremath{(b\alpha)^{\nu_4}}. This pairing uses \ensuremath{\nu_4} occurrences each of \ensuremath{b} and \ensuremath{\alpha}. The exponent of \ensuremath{\alpha_x} should therefore be \ensuremath{\mu-(\nu_1+\nu_4)}, and that of \ensuremath{\beta_x} should be \ensuremath{\nu-(\nu_2+\nu_3)}.} the sum
of the coefficients $\lambda_{i\varrho s}$ is equal to one. For
\[
\left.\begin{aligned}
\sum c_i &= 1\\
\sum p_\varrho &= 1
\end{aligned}\right\}\ \text{by no.~\XR{23}}
\]
and likewise
\[
\sum q_s = 1 \quad \text{by no.~\XR{40},}
\]
and consequently
\[
\sum c_i \cdot \sum p_\varrho \cdot \sum q_s = \sum \lambda_{i\varrho s} = 1.
\]

\Art{42}{42}{42. Adjacent terms of a transvectant}\textit{Adjacent terms of a transvectant.} As in the case of
polars, one speaks here of adjacent terms. The ways in which terms may
be adjacent have, however, become more numerous. Thus two terms may be
adjacent if, in one of them, in place of
\weq{1}{a_x (b\alpha)\ \text{there stands}\ b_x (a\alpha),}
or in place of
\weq{2}{\alpha_x (a\beta)\ \text{there stands}\ \beta_x (a\alpha),}
while all the other factors agree. In the first case the difference
of the terms in question has the factor
\[
\FolioM{44}a_x(b\alpha) - b_x(a\alpha) = a_x(ab),
\]
in the second case the factor
\[
\alpha_x(a\beta) - \beta_x(a\alpha) = a_x(\alpha\beta),
\]
as follows from the identity theorem in no.~\XR{11}.\footnote{Translator's note:
The right-hand side of the first display should be
\ensuremath{-\alpha_x(ab)}. The identity theorem gives
\ensuremath{a_x(b\alpha)+b_x(\alpha a)+\alpha_x(ab)=0}, and
\ensuremath{(\alpha a)=-(a\alpha)}.}
The difference of two terms adjacent in this way therefore always has
one of the two factors
\[
(ab)\quad\text{or}\quad(\alpha\beta).
\]

The adjacency of two terms may, however, also be determined solely by
bracket factors. In place of
\weq{3}{(a\alpha)(b\beta)\ \text{the product}\ (a\beta)(b\alpha)}
may stand; then, by the identity theorem, the difference of these two
terms
\[
\begin{aligned}
G_1 - G_2 &= \bar{G}\left\{(a\alpha)(b\beta) - (a\beta)(b\alpha)\right\}\\
&= \bar{G}(ab)(\alpha\beta)
\end{aligned}
\]
has the factor $(ab)(\alpha\beta)$.
\begin{quote}
``In all three cases, then, these differences have at least \gesperrt{one} bracket factor which arises by convolution among the forms of $F$ \gesperrt{alone}, or among those of $\Phi$ \gesperrt{alone}, and not by convolving $F$ with $\Phi$.''
\end{quote}

Thus, for example, in the transvectant we have already calculated
several times,
\[
\begin{aligned}
U &= \left((ab)^2 a_x b_x,\ (cd)^2 c_x d_x\right)^2\\
&= \frac{(ab)^2(cd)^2}{2}\left\{(ac)(bd) + (ad)(bc)\right\}
\end{aligned}
\]
the difference of the two terms is represented by
\[
\begin{aligned}
G_1 - G_2 &= (ab)^2(cd)^2\left\{(ac)(bd) - (ad)(bc)\right\}\\
&= (ab)^3(cd)^3.
\end{aligned}
\]

The right-hand side vanishes for reasons already known if $a$,
$b$, $c$, $d$ are symbols of the cubic form $f = a_x^3$. Then
\[
G_1 = G_2,
\]
and consequently
\[
U = \frac{1}{2}\cdot 2 G_1 = (ab)^2(cd)^2(ac)(bd),
\]
as we have already shown in another way. (Cf. no.~\XR{39}.)

The property just discussed for the difference of adjacent terms
can also be proved for the difference of any two terms
$L_i$ and $L_p$. For
\[
L_i - L_p = (L_i - L_{i+1}) + (L_{i+1} - L_{i+2}) + \cdots + (L_{p-1} - L_p).
\]

\Folio{45}Every difference on the right has the factor $(ab)$ or $(\alpha\beta)$;
the difference on the left can therefore be represented by an aggregate
of terms which have either the factor $(ab)$ or the factor $(\alpha\beta)$,
or both.

\Art{43}{43}{43. Applications}\textit{Applications.} Interesting applications can be made of these
theorems, which will be of importance to us in what follows. If we
conceive of a covariant $A_i$ of the form $f_n=a_x^n$, we can form
exactly the same covariant $B_i$ of the form $\varphi=\alpha_x^m$ when
$m\geqq n$, by performing on the power $\varphi^\varrho$ the same
convolutions that we performed on $f^\varrho$ to obtain the form $A_i$.
For simplicity, let us call $A_i$ the model and $B_i$ the image.
If, in particular,\footnote{Translator's note: Read
\ensuremath{n-2\mu} for \ensuremath{n-\mu} here, in the displayed
power below, and in the subsequent choices of factors for
convolution. The bracket power \ensuremath{(ab)^{2\mu}} already uses
\ensuremath{2\mu} occurrences of each symbol, leaving
\ensuremath{n-2\mu} linear factors of each.}
\[
\varphi=(ab)^{2\mu}a_x^{n-\mu}b_x^{n-\mu}=(aa_1)^{2\mu}a_x^{n-\mu}a_{1x}^{n-\mu},
\]
that is, if this is an even transvectant of the form $f$ with itself,
then by means of the property of adjacent terms we can derive a series
of theorems for images $B_i$ formed from this form on the models $A_i$.

In this case one can in fact construct from the power
\[
\varphi^\varrho=(aa_1)^{2\mu}a_x^{n-\mu}a_{1x}^{n-\mu}\cdot(bb_1)^{2\mu}b_x^{n-\mu}b_{1x}^{n-\mu}\cdots(rr_1)^{2\mu}r_x^{n-\mu}r_{1x}^{n-\mu}
\]
a number of images $B_i$ on the model $A_i$, according to how one
carries out in $\varphi^\varrho$ the convolutions prescribed by $A_i$
for the power
\[
f^\varrho=a_x^n\cdot b_x^n\cdot c_x^n\cdots r_x^n
\]
i.e. according as in $\varphi^\varrho$ one performs the corresponding
convolutions on $a_x^{n-\mu}b_x^{n-\mu}$, or on
$a_x^{n-\mu}b_{1x}^{n-\mu}$, or on $a_{1x}^{n-\mu}b_x^{n-\mu}$, or
finally on $a_{1x}^{n-\mu}b_{1x}^{n-\mu}$.

We then again call two images $B_i$ and $B_i'$ \gesperrt{adjacent} images if
they pass into one another by interchanging $a$ with $a_1$ in two
of their symbolic factors. Their difference then always has one more
factor $(aa_1)=(bb_1)=(cc_1)$ than an individual image has.

If, for example,
\[
\begin{aligned}
B_i&=(ab)(a_1b_1)G_i\\
B_i'&=(a_1b)(ab_1)G_i,
\end{aligned}
\]
then:
\[
\begin{aligned}
B_i-B_i'&=G_i\{(ab)(a_1b_1)-(a_1b)(ab_1)\}\\
&=G_i(aa_1)(bb_1);
\end{aligned}
\]
or, if
\[
\begin{aligned}
B_i&=a_x(a_1b)G_i\\
B_i'&=a_{1x}(ab)G_i,
\end{aligned}
\]
then\footnote{Translator's note: The last expression should read
\ensuremath{-G_i(aa_1)b_x}. The cyclic identity gives
\ensuremath{a_x(a_1b)+a_{1x}(ba)+b_x(aa_1)=0}.}
\[
B_i-B_i'=G_i\{a_x(a_1b)-a_{1x}(ab)\}=G_i(aa_1)b_x.
\]

\Folio{46}Just as before, one therefore sees that the difference of any two
images $B_i$ and $\bar B_i$ can likewise be represented by an
aggregate of terms, each of which has one more factor $(aa_1)$ than
an individual image has. Since an image already has at least $(aa_1)^{2\mu}$
as a factor, one sees the correctness of the assertion:
\begin{quote}
``The difference of two images $B_i$ is equal to an aggregate
of terms which have the bracket factor $(ab)^{2\mu+1}$ or, by no.~\XR{12},
$(ab)^{2\mu+2}$.''
\end{quote}

One can also put it thus:
\begin{quote}
``The difference of two images is zero, apart from terms with
the factor $(ab)^{2\mu+2}$.''
\end{quote}

We shall call a characteristic factor of this kind, composed of bracket factors, a \gesperrt{modulus}, and accordingly put this theorem in the algebraic
form:
\weq{1}{\bar B_i-B_i\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2}.}

If now one has three symbolic products $A$ such that
\[
\begin{aligned}
A_1&=a_x(bc)\psi\\
A_2&=b_x(ca)\psi\\
A_3&=c_x(ab)\psi,
\end{aligned}
\]
then their sum vanishes identically by the identity theorem. The same holds for the \gesperrt{first kind} among the four images mentioned above,
\[
\begin{aligned}
B_1&=a_x(bc)\psi'\\
B_2&=b_x(ca)\psi'\\
B_3&=c_x(ab)\psi',
\end{aligned}
\]
which, besides other bracket factors, contain precisely the same ones
as the models $A_i$.

If, accordingly, one takes three \gesperrt{arbitrary} images $\bar B_1\ \bar B_2\
\bar B_3$, then by equation (1)
\[
\sum_1^3\bar B_i-\sum_1^3 B_i\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2},
\]
but since $\sum B_i=0$, one obtains
\weq{2}{\sum_1^3\bar B_i\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2}.}
This result, however, enables us to prove a very important theorem:

\begin{quote}
``If $F(A_i)$ is an integral function of symbolic products $A_i$ of
such a kind that its terms are neither individually zero nor
\Folio{47}cancel one another, then, \gesperrt{if this function} $F$ \gesperrt{nevertheless vanishes identically}, the corresponding function of images, that is, of
symbolic products $B_i$ of the form $\varphi=(f,f)^{2\mu}$, satisfies
\[
F(\bar B_i)\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2}.\text{''}
\]
\end{quote}
For one can write (cf.\ \S\,1, no.~\XR{12}, and \S\,10, no.~\XR{117})
\[
F(A_i)=0=\sum\{(bc)a_x+(ca)b_x+(ab)c_x\}\varphi
\]
and accordingly, for the exactly corresponding images (of the first kind),
\[
F(B_i)=\sum\{(bc)a_x+(ca)b_x+(ab)c_x\}\varphi'=0.
\]
If then $\bar B_i$ are arbitrary images, we have
\[
F(\bar B_i)-F(B_i)\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2};
\]
and therefore, since the subtrahend on the left vanishes,
\weq{3}{F(\bar B_i)\equiv 0\ \mathrm{mod}\ (ab)^{2\mu+2}.}
We shall later make a notable application of this theorem.

\Art{44}{44}{44. Difference between the transvectant itself and one of its terms}\textit{Difference between the transvectant itself and one of its
terms.}
The property that we have proved for the difference of any two terms
of a transvectant is possessed also by the difference between a term
and the whole transvectant. For since the sum of all coefficients in
the transvectant is one, subtraction of the two equations
\[
\begin{aligned}
U&=\sum\lambda_{i\varrho s}L_s\\
L_q&=L_q\sum\lambda_{i\varrho s}
\end{aligned}
\]
yields the equation
\[
L_q=U+\sum_{i,\varrho,s}\lambda_{i\varrho s}(L_q-L_s)
\]
or, if on the left we separate out in the differences the factors $(ab)$ or $(\alpha\beta)$, respectively:\footnote{Translator's note: The differences stand on the right. The condition should read
\ensuremath{\varepsilon_1,\varepsilon_2\in\{0,1\},\ \varepsilon_1+\varepsilon_2\geq 1}.
The factors belong inside the sum, with the exponents chosen term by
term after resolving each difference into adjacent differences.
The second kind of adjacency in no.~\XR{42} can give
\ensuremath{(\alpha\beta)} alone, and the third gives both factors.}
\weq{I}{L_q=U+(ab)^{\varepsilon_1}(\alpha\beta)^{\varepsilon_2}\sum\lambda_{i\varrho s}P_s,\quad (\varepsilon_1\ \mathrm{and}\ \varepsilon_2=0\ \mathrm{or}\ 1)\ \varepsilon_1\gtrless\varepsilon_2=0.}

Now the symbolic products $(ab)^{\varepsilon_1}(\alpha\beta)^{\varepsilon_2}P_s$
are terms which have one fewer bracket factor of the kind that the
transvectant $U$ would involve, but in its place at least one additional
factor which is foreign to this transvectant $U$, inasmuch as it can
arise only by convolving the forms of $F$ among themselves, or the
forms of $\Phi$ among themselves. From this we learn two things:
first, these terms in the
\Folio{48}sums on the right belong to transvectants whose index $k-1$ is lower by at least \gesperrt{one} unit than that of the transvectant $U$; second, these transvectants are of forms of lower order which have
arisen by convolution either from $F$ or from $\Phi$.

We thus obtain first the theorem:
\begin{quote}
``Every term of a transvectant can be represented by the
transvectant itself plus a sum of terms which belong to lower
transvectants of forms of lower order.''
\end{quote}

If now, by virtue of this theorem, we again replace the terms
\[
(ab)^{\varepsilon_1}(\alpha\beta)^{\varepsilon_2}P_i
\]
by their transvectants, and continue this process until we reach
zeroth transvectants of forms that have arisen from $F$ or $\Phi$
by repeated convolution, we are finally led to the theorem:
\begin{quote}
``\gesperrt{Every term of a transvectant can be represented by a sum of transvectants},''
\end{quote}
or
\weq{II}{L=U+\sum c_i^{(1)}U_i^{(1)}+\sum c_i^{(2)}U_i^{(2)}+\cdots+\sum c_i^{(k)}U_i^{(k)}.}
Here the quantities $c_i^{(\varrho)}$ are constants, and the quantities
$U_i^{(\varrho)}$ are, in succession, the $(k-1)^{\mathrm{th}}$,
$(k-2)^{\mathrm{th}}$, down to the zeroth transvectants of forms that
have arisen from $F$ or $\Phi$ by one, two, up to $k$ convolutions,
respectively.

These two theorems (I) and (II) correspond to the analogous theorems
(I) and (II) of no.~\XR{25} on polars.

\Art{45}{45}{45. Every symbolic product can be reduced to a sum of simple transvectants of two forms}\textit{Every symbolic product can be reduced to a sum of simple
transvectants of two forms.} The last theorem can be generalized
further by extending it to any symbolic product, without regard to
whether it has the meaning of an actual binary form or not. The
principle that enables us to represent such a symbolic product by
a sum of simple transvectants lies in the repeated introduction of
new symbols, which is continued until only two symbols remain in
each term of the resulting sum. (Cf.\ also Camille Jordan,
Liouville's Journal, ser.\,3, vols.\,2 and 5.) For the sake of clarity
I shall give an example first.

Let the symbolic product be given:
\[
P=(ab)^2(ac)^2(bc)^2 a_x b_x c_x.
\]
\Folio{49}If in it we retain the two symbols $a$ and $b$, but replace the symbol
$c$ by a variable $y$, then $P$, apart from the factor $(xy)$, becomes
the expression:
\[
G_\varrho = (ab)^2\,a_y^2\,b_y^2\,a_x\,b_x.
\]
This represents nothing other than a term of the fourth polar of a form:
\[
\alpha_x^6 = (ab)^2\,a_x^3\,b_x^3.
\]
This term can be expanded into the polar $(\alpha_x^6)_{y^4}$ plus a sum
of polars of forms of lower order that arise from $\alpha_x^6$ by
convolution. We can derive the result of the expansion directly from
the example in no.~\XR{26}. In the equation
\[
a_x^2\,b_x^2\,a_y\,b_y = F_{y^2} - \frac{2}{5}\,(xy)\,\Phi_y
\]
we interchange $x$ with $y$ and multiply by $(ab)^2$; this
gives\footnote{Translator's note: For the product
\ensuremath{F=a_x^3b_x^3}, expansion of the normalized second polar
shows that the quantity to subtract from \ensuremath{F_{y^2}}
in the preceding equation is \ensuremath{(ab)^2(xy)^2a_xb_x/5}.
Interchanging the variables and multiplying as indicated gives
\ensuremath{G_\varrho=(\alpha_x^6)_{y^4}-\tfrac15(xy)^2(\gamma_x^2)_{y^2}},
where \ensuremath{\gamma_x^2=(ab)^4a_xb_x}. The correction thus
involves a second polar, not the third polar printed here.}
\[
(ab)^2\,a_y^2\,b_y^2\,a_x\,b_x = (\alpha_x^6)_{y^4} + \frac{2}{5}\,(xy)\,(\beta_x^4)_{y^3},
\]
where $\beta_x^4$ denotes the form $(ab)^3\,a_x^2\,b_x^2$. If we now
replace $y_1$ by $c_2$ and $y_2$ by $-c_1$, and multiply by the factor
which this substitution restores from the suppressed factor $(xy)$,
namely $c_x$, we obtain:\footnote{Translator's note: With the corrected
polar expansion the result is
\ensuremath{P=(\alpha_x^6,\,c_x^5)^4-\tfrac15(\gamma_x^2,\,c_x^5)^2}.
Under the substitution the squared determinant gives
\ensuremath{c_x^2}; together with the restored factor
\ensuremath{c_x} this supplies \ensuremath{c_x^3}, the power remaining
in the second transvectant.}
\[
P = (ab)^2\,(ac)^2\,(bc)^2\,a_x\,b_x\,c_x = (\alpha_x^6,\, c_x^5)^4 + \frac{2}{5}\,(\beta_x^4,\, c_x^5)^3.
\]
The symbolic product $P$ is thus represented by a fourth and a third
transvectant.

\Art{46}{46}{46. General representation}\textit{General representation.} In order, then, to represent a
symbolic product (with arbitrarily many series of symbols)
\[
\begin{array}{c}
a,\ b,\ c \dots \text{etc.} \\
\alpha,\ \beta,\ \gamma \dots \text{etc.} \\
\mathfrak{a},\ \mathfrak{b},\ \mathfrak{c} \dots \text{etc.} \\
\cdot\ \ \cdot\ \ \cdot\ \ \cdot\ \ \cdot\ \ \cdot\ \ .
\end{array}
\]
by a sum of transvectants, we proceed as follows. We retain one series
of symbols, say the symbols $a, b, c \dots$ etc., replace all the others
by variables $y, z, u, v \dots$ etc., and set aside for a moment the
identical covariants $(xy), (xz), (xu), (xv) \dots$ that thereby arise
from factors of the first kind. The expression thus obtained is nothing
other than a term of a polar of a form which we shall denote by $f$.
This term, however, can be expanded, by nos.~\XR{24} and \XR{31}, into a series
of polars belonging to forms which we may denote by
\[
\varphi = A_x^\mu, \quad \psi = B_x^\nu, \quad \chi = C_x^\varrho \dots \text{etc.}
\]
\Folio{50}If now in this series one replaces the forms $\varphi, \psi, \chi \dots$
etc. by the symbols $A, B, C$ etc. assigned to them, then substitutes
for the variables $y, z, u \dots$ the original symbols
\[
\begin{array}{c}
\alpha,\ \beta,\ \gamma,\ \dots \text{etc.} \\
\mathfrak{a},\ \mathfrak{b},\ \mathfrak{c},\ \dots \text{etc.}
\end{array}
\]
and multiplies by the factors $(xy), (xz) \dots$ previously set aside,
i.e. by
\[
\begin{array}{c}
\alpha_x,\ \beta_x,\ \gamma_x \dots \\
\mathfrak{a}_x,\ \mathfrak{b}_x,\ \mathfrak{c}_x \dots,
\end{array}
\]
then the original product $P$ appears on the left. On the right, by
contrast, we obtain a sum of symbolic products, \gesperrt{each} of which contains,
in place of the entire series of symbols
\[
a,\ b,\ c,\ \dots
\]
only a \gesperrt{single} symbol, whether it be the symbol $A$ of the form $\varphi$,
or the symbol $B$ of the form $\psi, \dots$ etc. Such a term therefore
contains \gesperrt{fewer} symbols than before, and in each of them we can now
reduce the number of symbols in precisely the same way as in $P$ itself.

In this way we finally arrive at a sum of terms, each of which now
contains only two symbols. But we have defined such symbolic products
as simple transvectants, and we are thus entitled to state the theorem:
\begin{quote}
``\gesperrt{Every symbolic product can be represented by a sum of simple transvectants}.''
\end{quote}

\SecMark{The simplest transvectants}\GSec{4}{The simplest transvectants.}

\Art{47}{47}{47. The Jacobian}\textit{The \Example{28}Jacobian.} Among the transvectants two in particular are
of outstanding importance. They are precisely the two simplest
transvectants of two forms, namely the first and the second. The
first is known by the name ``functional determinant'' or
also ``Jacobian determinant'' (cf. vol. I \S~9). If
\[
f = a_x^m, \quad \varphi = b_x^n
\]
are the two forms, it is represented by
\[
(f, \varphi) = a_x^{m-1}\,b_x^{n-1}\,(ab),
\]
and differs from the function defined in the first volume, \S~9, only
by the factor $m \cdot n$. One sees this immediately from the
non-symbolic notation of this form (cf. no.~\XR{35}, III)
\weq{I}{\FolioM{51}(f, \varphi) = \begin{vmatrix} f_1, & f_2 \\ \varphi_1, & \varphi_2 \end{vmatrix},}
where
\[
f_i = \frac{1}{m}\,\frac{\partial f}{\partial x_i}, \quad \varphi_i = \frac{1}{n}\cdot\frac{\partial \varphi}{\partial x_i}.
\]

This determinant may also be written as a three-rowed determinant, which is more convenient for the considerations that follow. Indeed, as the theory of determinants shows (cf. vol. I, no.~40, Remark), the symbolic product
\[
(ab)\,a_x\,b_x = (a_1b_2 - b_1a_2)(a_1x_1 + a_2x_2)(b_1x_1 + b_2x_2)
\]
has the following matrix when written as a determinant:\footnote{Translator's note: The last entry of the bottom row should be \ensuremath{x_1^2}, not \ensuremath{x_2^2}. With that entry, expansion along the bottom row gives \ensuremath{(ab)a_xb_x}.}
\[
\begin{vmatrix} a_1^2, & a_1a_2, & a_2^2 \\ b_1^2, & b_1b_2, & b_2^2 \\ x_2^2, & -x_1x_2, & x_2^2 \end{vmatrix} = (ab)\,a_x\,b_x.
\]

If one multiplies the first row here by $a_x^{m-2}$ and the second by $b_x^{n-2}$, and takes account of the fact that
\[
\begin{array}{ll}
a_1^2\,a_x^{m-2} = f_{11}, & b_1^2\,b_x^{n-2} = \varphi_{11} \\
a_1a_2\,a_x^{m-2} = f_{12}, & b_1b_2\,b_x^{n-2} = \varphi_{12} \\
a_2^2\,a_x^{m-2} = f_{22}, & b_2^2\,b_x^{n-2} = \varphi_{22},
\end{array}
\]
one obtains the following three-rowed determinant for the Jacobian:
\weq{II}{(f, \varphi) = (ab)\,a_x^{m-1}\,b_x^{n-1} = \begin{vmatrix} f_{11}, & f_{12}, & f_{22} \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22} \\ x_2^2, & -x_1x_2, & x_1^2 \end{vmatrix}.}

\Art{48}{48}{48. The Jacobian as a form of odd character}\textit{The Jacobian as a form of odd character.} Since the Jacobian has only a single bracket factor, it is a form of odd character (forme gauche). We can show that its square must be expressible as an integral function of forms of even character, a property it shares with all skew covariants and invariants. (Cf. no.~\XR{8}.)

Indeed, if in (II) of no.~\XR{47} we interchange the first and last columns and multiply the second column by $-2$, we obtain:\footnote{Translator's note: The bottom row should read \ensuremath{(x_1^2,+2x_1x_2,x_2^2)}. The stated interchange swaps the two end entries of the bottom row of (II), and multiplication by \ensuremath{-2} gives the middle entry shown.}
\[
+2\,(f, \varphi) = \begin{vmatrix} f_{22}, & -2f_{12}, & f_{11} \\ \varphi_{22}, & -2\varphi_{12}, & \varphi_{11} \\ x_2^2, & +2x_1x_2, & x_1^2 \end{vmatrix}.
\]

\Folio{52}If we now form the product of this determinant with the original one, we obtain:\footnote{Translator's note: The bottom rows of the first and second determinants should read \ensuremath{(x_2^2,-x_1x_2,x_1^2)} and \ensuremath{(x_1^2,2x_1x_2,x_2^2)}, respectively. For instance, pairing the first row of the original determinant with the corrected bottom row of the second gives \ensuremath{f_{11}x_1^2+2f_{12}x_1x_2+f_{22}x_2^2=f}, as in the product.}
\[
\begin{aligned}
2\,(f, \varphi)\cdot(f, \varphi) &= \begin{vmatrix} f_{11}, & f_{12}, & f_{22} \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22} \\ x_1^2, & -x_1x_2, & x_2^2 \end{vmatrix} \cdot \begin{vmatrix} f_{22}, & -2f_{12}, & f_{11} \\ \varphi_{22}, & -2\varphi_{12}, & \varphi_{11} \\ x_2^2, & 2x_1x_2, & x_1^2 \end{vmatrix} \\
&= \begin{vmatrix} 2(f_{11}f_{22} - f_{12}^2), & f_{22}\varphi_{11} - 2f_{12}\varphi_{12} + f_{11}\varphi_{22}, & f \\ f_{22}\varphi_{11} - 2f_{12}\varphi_{12} + f_{11}\varphi_{22}, & 2(\varphi_{22}\varphi_{11} - \varphi_{12}^2), & \varphi \\ f, & \varphi, & 0 \end{vmatrix}.
\end{aligned}
\]
Here, by no.~\XR{45}, (III),\footnote{Translator's note: The formula meant is no.~\XR{35}, (III).}
\[
\begin{array}{l}
f_{11}\varphi_{22} - 2f_{12}\varphi_{12} + f_{22}\varphi_{11} = (f, \varphi)^2 \\
2(f_{11}f_{22} - f_{12}^2) = (f, f)^2 \\
2(\varphi_{11}\varphi_{22} - \varphi_{12}^2) = (\varphi, \varphi)^2.
\end{array}
\]
Accordingly, for the square of the Jacobian $J = (f, \varphi)$ we obtain the expression
\[
J^2 = \frac{1}{2} \begin{vmatrix} (f, f)^2, & (f, \varphi)^2, & f \\ (f, \varphi)^2, & (\varphi, \varphi)^2, & \varphi \\ f, & \varphi, & 0 \end{vmatrix}
\]
or
\weq{I}{J^2 = -\frac{1}{2}\left\{(f, f)^2\cdot\varphi^2 - 2(f, \varphi)^2 f\cdot\varphi + (\varphi, \varphi)^2\cdot f^2\right\}.}

Both the forms $f$ and $\varphi$ and their second transvectants are, however, forms of even character; for $f$ and $\varphi$ have no bracket factors and their second transvectants have two, and hence under a transformation they go over into themselves up to an \gesperrt{even} power of the modulus $\Delta$.

In exactly the same way one can also express the product of two \gesperrt{different} Jacobians. One obtains\footnote{Translator's note: Here too the bottom rows of the first and second determinants should read \ensuremath{(x_2^2,-x_1x_2,x_1^2)} and \ensuremath{(x_1^2,+2x_1x_2,x_2^2)}, respectively. It is with these rows that the pairings with the other rows give \ensuremath{f,\varphi,\chi,\psi} in the product determinant.}
\[
\begin{aligned}
2\,(f, \varphi)\cdot(\chi, \psi) &= \begin{vmatrix} f_{11}, & f_{12}, & f_{22} \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22} \\ x_1^2, & -x_1x_2, & x_2^2 \end{vmatrix} \cdot \begin{vmatrix} \chi_{22}, & -2\chi_{12}, & \chi_{11} \\ \psi_{22}, & -2\psi_{12}, & \psi_{11} \\ x_2^2, & +2x_1x_2, & x_1^2 \end{vmatrix} \\
&= \begin{vmatrix} (f, \chi)^2, & (\varphi, \chi)^2, & \chi \\ (f, \psi)^2, & (\varphi, \psi)^2, & \psi \\ f, & \varphi, & 0 \end{vmatrix}
\end{aligned}
\]
or
\weq{II}{(f, \varphi)\cdot(\chi, \psi) = -\frac{1}{2}\left\{(f, \chi)^2\varphi\cdot\psi - (f, \psi)^2\varphi\cdot\chi - (\varphi, \chi)^2 f\cdot\psi + (\varphi, \psi)^2 f\cdot\chi\right\}.}

\NextFolio{53}\Art{49}{49}{49. The Jacobian of the second polars of three forms}\textit{The Jacobian of the second polars of three forms.} If we form, from the three forms
\[
f = a_x^m, \quad \varphi = b_x^n, \quad \psi = c_x^p
\]
the second polars
\[
\begin{aligned}
f_{y^2} &= f_{11}y_1{}^2 + 2f_{12}y_1y_2 + f_{22}y_2{}^2 \\
\varphi_{y^2} &= \varphi_{11}y_1{}^2 + 2\varphi_{12}y_1y_2 + \varphi_{22}y_2{}^2 \\
\psi_{y^2} &= \psi_{11}y_1{}^2 + 2\psi_{12}y_1y_2 + \psi_{22}y_2{}^2,
\end{aligned}
\]
then in Sylvester's sense (cf. vol. I, no.~143) we may regard the resultant of the three forms quadratic in $y$ as a Jacobian, and obtain, apart from a factor of 2, the following determinant as its expression:
\weq{I}{
\begin{aligned}
U &= \begin{vmatrix} f_{11}, & f_{12}, & f_{22} \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22} \\ \psi_{11}, & \psi_{12}, & \psi_{22} \end{vmatrix}
= a_x^{m-2}b_x^{n-2}c_x^{p-2} \begin{vmatrix} a_1{}^2, & a_1a_2, & a_2{}^2 \\ b_1{}^2, & b_1b_2, & b_2{}^2 \\ c_1{}^2, & c_1c_2, & c_2{}^2 \end{vmatrix} \\
&= (ab)(ac)(bc)\,a_x^{m-2}b_x^{n-2}c_x^{p-2}.
\end{aligned}
}

The same determinant is also obtained from $J = (f, \varphi)$, no.~\XR{47} (II), if we replace $x_1$ by $-\psi_2$ and $x_2$ by $\psi_1$.

This covariant $U$ is likewise a form of odd character, and we can express it by forms of even character in just the same way as the Jacobian $J$. Indeed, if we multiply it by
\[
2\,U = \begin{vmatrix} f_{22}, & -2f_{12}, & f_{11} \\ \varphi_{22}, & -2\varphi_{12}, & \varphi_{11} \\ \psi_{22}, & -2\psi_{12}, & \psi_{11} \end{vmatrix},
\]
we obtain:
\weq{II}{
2\,U^2 = \begin{vmatrix} (f,\,f)^2, & (f,\,\varphi)^2, & (f,\,\psi)^2 \\ (f,\,\varphi)^2, & (\varphi,\,\varphi)^2, & (\varphi,\,\psi)^2 \\ (f,\,\psi)^2, & (\varphi,\,\psi)^2, & (\psi,\,\psi)^2 \end{vmatrix}.
}

The determinant on the right is a covariant which, as we shall see later, belongs to the class of combinants. Its entries are the coefficients with respect to $\lambda$ in the second transvectant
\[
(F,\,F)^2
\]
of the form
\[
F = \lambda_1 f + \lambda_2 \varphi + \lambda_3 \psi,
\]
with itself. For if we form the second polar
\[
F_{y^2} = \lambda_1 f_{y^2} + \lambda_2 \varphi_{y^2} + \lambda_3 \psi_{y^2},
\]
\Folio{54}we obtain the transvectant from it by convolving twice with respect to $y$ all the terms that arise on multiplying out the product
\[
\{\lambda_1 f_{y^2} + \lambda_2 \varphi_{y^2} + \lambda_3 \psi_{y^2}\}\{\lambda_1 f_{y^2} + \lambda_2 \varphi_{y^2} + \lambda_3 \psi_{y^2}\}
\]
Since we have here simple forms of second \Example{61}order in $y$, this can be done in only one way, and we obtain:
\[
(F,\,F)^2 = \lambda_1{}^2(f,\,f)^2 + \lambda_2{}^2(\varphi,\,\varphi)^2 + \cdots + 2\lambda_1\lambda_2(f,\,\varphi)^2 + \cdots
\]

\Art{50}{50}{50. Relations among three and among four binary forms}\textit{Relations among three and among four binary forms.} We shall make further use of the principle already used several times in this section, that of obtaining relations by multiplication of determinants, to establish relations among arbitrary forms.

We obtain a relation among the three arbitrary forms $f, \varphi$ and $\psi$ if we multiply together the two determinants of value zero\footnote{Translator's note: For the multiplication giving (III), the last rows in (I) and (II) should read \ensuremath{(x_2{}^2,-x_1x_2,x_1{}^2,0)} and \ensuremath{(x_1{}^2,+2x_1x_2,x_2{}^2,0)}, respectively. With these rows, the pairings with the other rows give the entries \ensuremath{f,\varphi,\psi} in (III), as in no.~\XR{48}.}
\weq{I}{
D = \begin{vmatrix} f_{11}, & f_{12}, & f_{22}, & 0 \\ \varphi_{11}, & \varphi_{12}, & \varphi_{22}, & 0 \\ \psi_{11}, & \psi_{12}, & \psi_{22}, & 0 \\ x_1{}^2, & -x_1x_2, & x_2{}^2, & 0 \end{vmatrix}
}
and
\weq{II}{
2\,D = \begin{vmatrix} f_{22}, & -2f_{12}, & f_{11}, & 0 \\ \varphi_{22}, & -2\varphi_{12}, & \varphi_{11}, & 0 \\ \psi_{22}, & -2\psi_{12}, & \psi_{11}, & 0 \\ x_2{}^2, & +2x_1x_2, & x_1{}^2, & 0 \end{vmatrix}
}
The result of the multiplication is:
\weq{III}{
0 = \begin{vmatrix} (f,\,f)^2, & (f,\,\varphi)^2, & (f,\,\psi)^2, & f \\ (f,\,\varphi)^2, & (\varphi,\,\varphi)^2, & (\varphi,\,\psi)^2, & \varphi \\ (f,\,\psi)^2, & (\varphi,\,\psi)^2, & (\psi,\,\psi)^2, & \psi \\ f, & \varphi, & \psi, & 0 \end{vmatrix} = \Delta.
}

Expanding it in the entries of the last row and column and denoting the second-order minors by $A_{\GInd{4k}{4i}}$ (cf. vol. I, no.~64 and Example 65), we obtain\footnote{Translator's note: The sum in the first line extends over \ensuremath{k} and \ensuremath{i} from 1 to 3. Symmetry then gives the six terms in the second line.}
\[
\begin{aligned}
\Delta &= -\sum a_{4i}\,a_{k4}\,A_{\GInd{4k}{4i}} \\
&= -\left\{A_{\GInd{41}{41}}f^2 + A_{\GInd{42}{42}}\varphi^2 + A_{\GInd{43}{43}}\psi^2 + 2A_{\GInd{41}{42}}f\cdot\varphi + 2A_{\GInd{41}{43}}f\cdot\psi + 2A_{\GInd{42}{43}}\varphi\cdot\psi\right\},
\end{aligned}
\]
or, in an evident abbreviation:
\[
\Delta = -(A_1f + A_2\varphi + A_3\psi)^2 = 0.
\]

\Folio{55}If we again replace $x_1$ by $\chi_2$ and $x_2$ by $-\chi_1$ in the two determinants (I) and (II), then by multiplying them together we obtain the relation:
\[
\begin{vmatrix}
(f,\,f)^2, & (f,\,\varphi)^2, & (f,\,\psi)^2, & (f,\,\chi)^2 \\
(f,\,\varphi)^2, & (\varphi,\,\varphi)^2, & (\varphi,\,\psi)^2, & (\varphi,\,\chi)^2 \\
(f,\,\psi)^2, & (\psi,\,\varphi)^2, & (\psi,\,\psi)^2, & (\psi,\,\chi)^2 \\
(f,\,\chi)^2, & (\chi,\,\varphi)^2, & (\chi,\,\psi)^2, & (\chi,\,\chi)^2
\end{vmatrix} = 0,
\]
and this determinant gives a relation among covariants of four arbitrary forms. We shall make frequent use of the relations developed thus far, especially in the theory of quadratic forms.

\Art{51}{51}{51. The Jacobian (f, φ) and the first polar (f·φ)y}\textit{The Jacobian $(f, \varphi)$ and the first polar $(f\cdot\varphi)_y$.} The Jacobian also gives rise in another way to relations of particular use in symbolic calculation. Among these is its relation to the polar $(f\cdot\varphi)_y$. For when $f = a_x^m = b_x^m\cdots$ and $\varphi = \alpha_x^n = \beta_x^n\cdots$, this polar is represented by:
\weq{1}{
(f\cdot\varphi)_y = \frac{m}{m+n}\cdot a_x^{m-1}a_y\alpha_x^n + \frac{n}{m+n}a_x^m\alpha_x^{n-1}\alpha_y = c_0G_0 + c_1G_1 \text{ (cf. no.~\XR{22}).}
}

The difference of the two terms is:\footnote{Translator's note: In the notation and order of the terms in (1), the left-hand side should read \ensuremath{G_0-G_1}. The expression on the right subtracts the second symbolic term of (1) from the first.}
\[
G_1 - G_2 = a_x^{m-1}\alpha_x^{n-1}(a_y\alpha_x - \alpha_ya_x) = a_x^{m-1}\alpha_x^{n-1}(a\alpha)(yx),
\]
or
\weq{2}{
(yx)\cdot(f,\varphi) = a_x^{m-1}a_y\alpha_x^n - a_x^m\alpha_x^{n-1}\alpha_y.
}

If from equations (1) and (2) we eliminate first the first term on the right and then the second, we obtain:
\weq{I}{\left.\begin{aligned}
(f\cdot\varphi)_y - \frac{m}{m+n}(yx)\cdot(f,\varphi) &= a_x^m\alpha_x^{n-1}\alpha_y = f\cdot\varphi_y \\
(f\cdot\varphi)_y + \frac{n}{m+n}(yx)\cdot(f,\varphi) &= a_x^{m-1}a_y\alpha_x^n = f_y\cdot\varphi
\end{aligned}\right\}.}

These two equations, the second of which can also be obtained from the first by interchanging $f$ and $\varphi$, relate the polar $(f\cdot\varphi)_y$ to the Jacobian $(f,\varphi)$ and the polars $f_y$ and $\varphi_y$.

In doing this we have not assumed that $f$ and $\varphi$, taken in their non-symbolic sense, are actual binary forms. Relations (I) thus hold also if in them we replace $f$ by $a_x^{m-1}$ and $\varphi$ by $\alpha_x^{n-1}$ and afterwards multiply by $(a\alpha)$. But then
\[
(f\cdot\varphi)_y \text{ becomes } (a\alpha)\cdot(a_x^{m-1}\cdot\alpha_x^{n-1})_y = (f,\varphi)_y,
\]
\Folio{56}and further:
\[
(f,\varphi) \text{ becomes } (a\alpha)(a_x^{m-1},\,\alpha_x^{n-1}) = (a\alpha)^2a_x^{m-2}\alpha_x^{n-2} = (f,\varphi)^2.
\]
Accordingly, from relations (I) we can obtain the following two new ones:
\weq{II}{\left.\begin{aligned}
(f,\varphi)_y - \frac{m-1}{m+n-2}(yx)\cdot(f,\varphi)^2 &= (a\alpha)\,a_x^{m-1}\alpha_y\alpha_x^{n-2} \\
(f,\varphi)_y + \frac{n-1}{m+n-2}(yx)\cdot(f,\varphi)^2 &= (a\alpha)\,a_x^{m-2}a_y\alpha_x^{n-1}
\end{aligned}\right\}.}

In them the expressions on the right are the terms of the polar $(f,\varphi)_y$; thus relations (I) and (II) are nothing other than the representation given in no.~\XR{25} of a term by its polar and the polars of lower forms.

\Art{52}{52}{52. The Jacobian of (f,φ) and either f or φ}\textit{The Jacobian of $(f,\varphi)$ and either $f$ or $\varphi$.} A special part in later investigations is played by Jacobians of Jacobians, that is, by the first transvectant of $(f,\varphi)$ with a third form $\psi$, which we denote symbolically by
\[
((f,\varphi),\psi) = U.
\]

These forms have the property that they can always be represented by an aggregate of lower forms. Let us first suppose that $\psi$ is one of the two forms $f$ or $\varphi$ itself. The first transvectant $U = ((f,\varphi),f)$ is obtained by replacing, in the polar $(f,\varphi)_y$, the variables $y_1$ by $b_2$ and $y_2$ by $-b_1$ (cf. no.~\XR{35}), and multiplying by $b_x^{m-1}$. From the second of relations (II) we accordingly obtain:
\[
((f,\varphi),f) = (a\alpha)(ab)a_x^{m-2}b_x^{m-1}\alpha_x^{n-1} - \frac{n-1}{m+n-2}(f,\varphi)^2\cdot b_x\cdot b_x^{m-1}.
\]

Here the second term on the right is already the product of two simpler forms, $(f,\varphi)^2$ and $b_x^m = f$. The first term $G_1$ can be transformed into a similar product by means of the identity theorem. Indeed, if we interchange in it the equivalent symbols $a$ and $b$, the term
\[
G_1 = (a\alpha)(ab)a_x^{m-2}b_x^{m-1}\alpha_x^{n-1}
\]
takes the form
\[
G_1 = -(b\alpha)(ab)b_x^{m-2}a_x^{m-1}\alpha_x^{n-1}.
\]
On adding we obtain:
\[
2G_1 = (ab)a_x^{m-2}b_x^{m-2}\alpha_x^{n-1}\{(a\alpha)b_x - (b\alpha)a_x\},
\]
or, since by the identity theorem the difference in braces is equal to $(ab)\alpha_x$,
\[
G_1 = \frac{1}{2}(ab)^2a_x^{m-2}b_x^{m-2}\alpha_x^n = \frac{1}{2}(f,f)^2\cdot\varphi.
\]
\Folio{57}The Jacobian $((f,\ \varphi),\ f)$ is therefore represented by:
\weq{I}{((f,\ \varphi),\ f) = \frac{1}{2}(f,f)^2\cdot\varphi - \frac{n-1}{m+n-2}\cdot(f,\ \varphi)^2\cdot f.}
It is of course assumed here that both forms $f$ and $\varphi$ are of order greater than one in $x$.

If in relation (I) we interchange $f$ and $\varphi$, the other first transvectant $((\varphi,\ f),\ \varphi) = -((f,\ \varphi),\ \varphi)$ is also represented by the equation:
\weq{II}{((f,\ \varphi),\ \varphi) = -\frac{1}{2}(\varphi,\ \varphi)^2\cdot f + \frac{m-1}{m+n-2}(f,\ \varphi)^2\cdot\varphi.}

\Art{53}{53}{53. The Jacobian of (f, φ) and ψ}\textit{The Jacobian of $(f,\ \varphi)$ and $\psi$.} Now if $\psi = r_x^p$ is a form different from $f$ and $\varphi$ (it may itself in turn be a Jacobian), we can express the first transvectant
\[
U = ((f,\ \varphi),\ \psi)
\]
in terms of forms of lower degree in the following way. In the second of the two relations (II) of no.~\XR{51} we first replace $y$ by $r$ again, i.e. $y_1$ by $r_2$ and $y_2$ by $-r_1$, and obtain, after multiplication by $r_x^{n-1}$:\footnote{Translator's note: The multiplier should be \ensuremath{r_x^{p-1}}, as in (1). The form \ensuremath{\psi=r_x^p} contributes one factor to the bracket of the first transvectant, leaving \ensuremath{p-1} linear factors.}
\weq{1}{((f,\ \varphi),\ \psi) = (a\alpha)(ar)a_x^{m-2}\alpha_x^{n-1}r_x^{p-1} - \frac{n-1}{m+n-2}(f,\ \varphi)^2\cdot\psi.}
To transform the first term we use the product theorem\footnote{Translator's note: In the middle term in braces, \ensuremath{(ar)_x^2} should read \ensuremath{(ar)^2}. The identity follows by squaring \ensuremath{(a\alpha)r_x-(ar)\alpha_x=-(\alpha r)a_x}.}
\[
(a\alpha)(ar)\alpha_x r_x = \frac{1}{2}\left\{(a\alpha)^2 r_x^2 + (ar)_x^2\alpha_x^2 - (\alpha r)^2 a_x^2\right\}.
\]
If we substitute this value of $(\alpha a)(ar)\alpha_x r_x$ in (1), we obtain:\footnote{Translator's note: In the expression being substituted, the first bracket should be \ensuremath{(a\alpha)}, as in (1) and the product theorem; reversing the bracket changes its sign. In the first line below, the last term in braces should read \ensuremath{-(\alpha r)^2\alpha_x^{n-2}r_x^{p-2}\cdot f}. It comes from the negative square in the product theorem, with \ensuremath{a_x^2} absorbed into \ensuremath{f=a_x^m} and \ensuremath{\alpha_x^{n-2}} left over from the factors of \ensuremath{\varphi}.}
\[
\begin{aligned}
((f,\ \varphi),\ \psi) &= \frac{1}{2}\left\{(a\alpha)^2 a_x^{m-2}\alpha_x^{n-2}\cdot\psi + (ar)^2 a_x^{m-2}r_x^{p-2}\cdot\varphi - (ar)^2\alpha_x^{m-2}r_x^{p-2}\cdot f\right\}\\
&\quad {}- \frac{n-1}{m+n-2}(f,\ \varphi)^2\cdot\psi\\
&= \frac{1}{2}(f,\ \varphi)^2\cdot\psi + \frac{1}{2}(f,\ \psi)^2\cdot\varphi - \frac{1}{2}(\varphi,\ \psi)^2\cdot f - \frac{n-1}{m+n-2}(f,\ \varphi)^2\cdot\psi,
\end{aligned}
\]
or finally:
\weq{III}{((f,\ \varphi),\ \psi) = \frac{m-n}{2(m+n-2)}(f,\ \varphi)^2\cdot\psi + \frac{1}{2}\left\{(f,\ \psi)^2\cdot\varphi - (\varphi,\ \psi)^2\cdot f\right\}.}
We are thus entitled to state the theorem:
\begin{quote}
``The Jacobian of a form $\psi$ with another Jacobian can always be expressed by products of lower forms, provided all the forms are of order greater than one in $x$.''
\end{quote}

Relation (III) of course gives the two earlier relations (I) and (II) on replacing $\psi$ by $f$ or $\varphi$, respectively.

\NextFolio{58}\Art{54}{54}{54. The second transvectant of a form f with itself}\textit{The second transvectant of a form $f$ with itself.} As a second example of a simple transvectant we shall consider the covariant $(ab)^2 a_x^{m-2}b_x^{m-2}$. This form was first discovered by Hesse as a covariant of a form $f = a_x^m = b_x^m$ (Crelle's Journal, vol. 28), and bears his name as the Hessian determinant or Hessian form. It is represented symbolically by
\[
(f,\ f)^2 = (ab)^2 a_x^{m-2}b_x^{m-2} = H,
\]
and in non-symbolic form by:
\[
H = \frac{2}{m^2(m-1)^2}
\begin{vmatrix}
\dfrac{\partial^2 f}{\partial x_1{}^2}, & \dfrac{\partial^2 f}{\partial x_1\,\partial x_2} \\[2ex]
\dfrac{\partial^2 f}{\partial x_1\,\partial x_2}, & \dfrac{\partial^2 f}{\partial x_2{}^2}
\end{vmatrix}.
\]
It can also be regarded as the Jacobian of the two first derivatives $\dfrac{\partial f}{\partial x_1}$ and $\dfrac{\partial f}{\partial x_2}$. We have already met with this covariant in several examples. Thus the discriminant of the quadratic form $f = a_x^2 = b_x^2$ is nothing other than the Hessian form
\[
H = (ab)^2 = 2(\bar a_0\bar a_2 - \bar a_1{}^2),
\]
and likewise the covariant of degree two of a cubic form calculated in no.~\XR{37} was the \Example{39}Hessian covariant\footnote{Translator's note: The \ensuremath{a_1} in the coefficient of \ensuremath{x_1x_2} should be \ensuremath{\bar a_1}. In the normalized Hessian determinant, the coefficient of \ensuremath{x_1x_2} in \ensuremath{f_{11}f_{22}-f_{12}^2} is \ensuremath{\bar a_0\bar a_3-\bar a_1\bar a_2}.}
\[
H = (ab)^2 a_x b_x = 2\left\{(\bar a_0\bar a_2 - \bar a_1{}^2)x_1{}^2 + (\bar a_0\bar a_3 - a_1\bar a_2)x_1 x_2 + \cdots\right\}.
\]

\Art{55}{55}{55. Hesse's theorem}\textit{Hesse's theorem.} For this covariant Hesse had stated and proved the general theorem:
\begin{quote}
``If the determinant
\[
H =
\begin{vmatrix}
\dfrac{\partial^2 f}{\partial x_1{}^2}, & \dfrac{\partial^2 f}{\partial x_1\,\partial x_2}, & \dfrac{\partial^2 f}{\partial x_1\,\partial x_3} & \cdots & \dfrac{\partial^2 f}{\partial x_1\,\partial x_n} \\[9pt]
\dfrac{\partial^2 f}{\partial x_1\,\partial x_2}, & \dfrac{\partial^2 f}{\partial x_2{}^2}, & \dfrac{\partial^2 f}{\partial x_2\,\partial x_3} & \hdotsfor{2} \\[9pt]
\hdotsfor{5} \\[9pt]
\dfrac{\partial^2 f}{\partial x_1\,\partial x_n}, & \dfrac{\partial^2 f}{\partial x_2\,\partial x_n}, & \hdotsfor{2} & \dfrac{\partial^2 f}{\partial x_n{}^2}
\end{vmatrix}
\]
of the second derivatives of a function $f$ in $n$ variables is identically zero, then the dimension of the form $f$ is reduced by one.''
\end{quote}

In 1876, however, Gordan and Nöther showed that the theorem is not correct in this generality.

When the Hessian vanishes, binary forms do indeed reduce to pure powers of a linear expression, forms in \gesperrt{three} variables, i.e. \gesperrt{ternary} forms, to binary ones, and quaternary forms to ternary ones; on the other hand, there already exist quinary forms whose $H$
\Folio{59}vanishes identically, but which can by no means be reduced to quaternary forms.

We give here the proof of the theorem stated by Hesse for binary forms, formulating it as follows.
\begin{quote}
``If the covariant $(ab)^2 a_x^{m-2}b_x^{m-2}$ of the form $f(x_1 x_2)$ is identically zero, then $f(x_1 x_2)$ is a pure power: $(\bar a_1 x_1 + \bar a_2 x_2)^n$.''\footnote{Translator's note: The exponent of the pure power should be \ensuremath{m}, not \ensuremath{n}. The form has order \ensuremath{m}, and the proof below gives that exponent as \ensuremath{\varrho=m}.}
\end{quote}

To prove this, we first express the hypothesis
\weq{1}{H = (ab)^2 a_x^{m-2}b_x^{m-2} = 0}
by another relation. We multiply equation (1) by $\tfrac{(xy)^2}{2}$ and may then write:\footnote{Translator's note: The first term in parentheses in the second line should be \ensuremath{a_x{}^2 b_y{}^2}. It is the square of the first term, \ensuremath{a_x b_y}, in the preceding binomial.}
\[
\begin{aligned}
\frac{(xy)^2}{2}(ab)^2 a_x^{m-2}b_x^{m-2} &= \frac{1}{2}(a_x b_y - b_x a_y)^2 a_x^{m-2}b_x^{m-2}\\
&= \frac{1}{2}(a_x{}^2 b_x{}^2 - 2a_x b_y b_x a_y + b_x{}^2 a_y{}^2)a_x^{m-2}b_x^{m-2},
\end{aligned}
\]
or, since $a_x^m\cdot b_y^2 b_x^{n-2} = b_x^m a_y^2 a_x^{m-2} = f\cdot f_{y^2}$,\footnote{Translator's note: The factor \ensuremath{b_x^{n-2}} should be \ensuremath{b_x^{m-2}}. The second polar of \ensuremath{f=b_x^m} is \ensuremath{b_y^2b_x^{m-2}}.}
\weq{2}{\frac{(xy)^2}{2}H = f\cdot f_{y^2} - f_y{}^2 = 0.}
To hypothesis (2) is added a second one, namely that every form $f(x)$ has at least one linear factor $\alpha_x$ (cf. the fundamental theorem of algebra, vol. I, \S~12), or, to state it quite generally, that $f$ is of the form:\GNoteText{We may assume $\varrho > 1$. For $\varrho = 1$ the proof is carried out in exactly the same way.}
\weq{3}{f = \alpha_x^{\varrho}\cdot\psi_x^{\sigma} = \alpha_x^{\varrho}\cdot\psi\,,\GMark \quad(\sigma + \varrho = m).}
Here $\alpha_x$ is an actual multiple factor of $f$, $\varrho$ its exponent, and $\psi$ the product of all the other factors. Under these two hypotheses the assertion is then:

\[
\varrho = m.
\]
We now form the first and second polars of $f = \alpha_x^{\varrho}\cdot\psi$, and obtain, by no.~\XR{22}:\footnote{Translator's note: The final factor in (5) should be \ensuremath{\psi_y{}^2}, not \ensuremath{\psi_y}. In that term both polarizations act on \ensuremath{\psi_x^\sigma}, and the result must be quadratic in \ensuremath{y}.}
\begin{gather*}
m\cdot f_y = \varrho\cdot\alpha_x^{\varrho-1}\alpha_y\cdot\psi + \sigma\cdot\alpha_x^{\varrho}\cdot\psi_x^{\sigma-1}\psi_y \tag{4}\\
m(m-1)f_{y^2} = \varrho(\varrho-1)\alpha_x^{\varrho-2}\alpha_y{}^2\cdot\psi + 2\varrho\cdot\sigma\alpha_x^{\varrho-1}\alpha_y\psi_x^{\sigma-1}\psi_y + \sigma(\sigma-1)\alpha_x^{\varrho}\cdot\psi_x^{\sigma-2}\psi_y. \tag{5}
\end{gather*}
If, then, we square expression (4) for the first polar and
\Folio{60}subtract $(m-1)$ times this square from $m$ times the product of the form $f$ and expression (5), we obtain:
\[
\begin{aligned}
m^2(m-1)\{f\cdot f_{y^2} - f_y{}^2\} &= \{m\varrho(\varrho-1) - (m-1)\varrho^2\}\alpha_x^{2\varrho-2}\alpha_y{}^2\cdot\psi^2\\
&\quad {}+ \{2m\varrho\sigma - 2\varrho\sigma(m-1)\}\alpha_x^{2\varrho-1}\alpha_y\cdot\psi_y\cdot\psi\\
&\quad {}+ \{m\sigma(\sigma-1)\psi\cdot\psi_{y^2} - (m-1)\sigma^2\psi_y{}^2\}\alpha_x^{2\varrho} = 0.
\end{aligned}
\]
Since in this identity the later terms on the right contain the factor $\alpha_x$ to a higher power than the first term, the numerical coefficient of the first term must vanish by itself, i.e. we must have:
\[
m\varrho(\varrho-1) = (m-1)\varrho^2
\]
or
\[
m = \varrho,
\]
which was to be proved.

\SecMark{Aronhold's process}\GSec{5}{\Example{4}Aronhold's process.}

\Art{56}{56}{56. Problem}\textit{Problem.} Many questions of algebra and geometry require the solution of the following problem: a form $f$ and one of its invariants (covariants) $i$ are given; a form $\varphi$ of the same order in $x$ as the form $f$ is also given. The linear system $f + \lambda\varphi$ then has a corresponding simultaneous invariant $J$, which arises from $i$ when for the coefficients $\bar a_i$ of $f$ in it the coefficients $\bar a_i + \lambda\bar\alpha_i$ of $f + \lambda\varphi$ are substituted\GNote{If $\varphi$ is a form of higher than $n^{\text{th}}$ order, one forms the appropriate polar and may then put the same question for the form $f + \lambda\varphi_{yk}$.\footnote{Translator's note: The polar subscript should read \ensuremath{y^k}, as in the notation for the second polars above. Here \ensuremath{k} is the excess of the order of \ensuremath{\varphi} over \ensuremath{n}; taking the \ensuremath{k}-th polar leaves order \ensuremath{n} in \ensuremath{x}.}}. This invariant $J$ can be arranged in powers of $\lambda$, and the coefficients of the powers of $\lambda$ will then themselves be simultaneous invariants of $f$ and $\varphi$. The problem we set ourselves is to give, if possible, an independent expression for the coefficients of $\lambda^k$. It will be seen that, as long as $f$ and $\varphi$ are independent of one another, a process closely related to polarization can always be given by which each of these coefficients can be obtained directly from the invariant $i$; in the other case one obtains recurrence formulas for them.

To fix ideas, suppose that:\footnote{Translator's note: In the coefficient expansion of \ensuremath{\varphi}, the first term should be \ensuremath{\bar\alpha_0 x_1^n} and the third \ensuremath{\binom{n}{2}\bar\alpha_2 x_1^{n-2}x_2{}^2}. The two forms have the same order, and their coefficient expansions use the same monomials in the same order.}
\[
\begin{aligned}
f &= a_x^n = b_x^n = \cdots \text{ etc.}\\
&= \bar a_0 x_1^n + \binom{n}{1}\bar a_1 x_1^{n-1}x_2 + \binom{n}{2}\bar a_2 x_1^{n-2}x_2{}^2 + \cdots,\\
\varphi &= \alpha_x^n = \beta_x^n = \cdots \text{ etc.}\\
&= \bar\alpha_0 x^n + \binom{n}{1}\bar\alpha_1 x_1^{n-1}x_2 + \binom{n}{2}\bar\alpha_2 x_1^{n-2}x_2 + \cdots,
\end{aligned}
\]
\Folio{61}and the invariant of degree $\nu$ in the coefficients of $f$
\[
i = \psi (\bar a_0,\ \bar a_1,\ \bar a_2,\ \ldots \bar a_n).
\]
Then
\[
f + \lambda\varphi = (\bar a_0 + \lambda \bar\alpha_0)x_1^n + \binom{n}{1}(\bar a_1+\lambda\bar\alpha_1)x_1^{n-1}x_2 + \cdots
\]
and consequently
\[
J = \psi (\bar a_0+\lambda\bar\alpha_0,\ \bar a_1+\lambda\bar\alpha_1,\ \ldots \bar a_n+\lambda\bar\alpha_n).
\]

If we arrange this invariant $J$ in ascending powers of
$\lambda$, and denote the coefficients of the first through the $\nu^{\text{th}}$ power in order
by $\delta i,\ \delta^2 i \ldots \delta^\nu i$, then $J$ takes the form
\weq{I}{J = \lambda^0 i + \lambda^1 \delta i + \lambda^2 \delta^2 i + \lambda^3 \delta^3 i + \cdots \lambda^\nu \delta^\nu i.}
That the coefficient of $\lambda^0$ is the invariant $i$ follows from the fact
that for $\lambda = 0$ the form $f+\lambda\varphi$ must reduce to $f$, and hence $J$ to $i$.

\Art{57}{57}{57. Definition of Aronhold's process}\textit{Definition of Aronhold's process.} \gesperrt{First case}: $\varphi$ \gesperrt{is independent of} $f$. To determine the values of the quantities $\delta^k i$,
we make use for a moment of a new kind of symbolic representation for
the invariant $i$. Since $i$, as an invariant, is a homogeneous function
of the $\nu^{\text{th}}$ degree in the coefficients $a_k$, it can be
represented symbolically by
\[
i = (\bar a_0 p_0 + \bar a_1 p_1 + \bar a_2 p_2 + \cdots \bar a_n p_n)^\nu = p_a^\nu.
\]

Here the coefficients $p_i$ are to be regarded merely as symbols for numerical
quantities; i.e. the numerical coefficient---zero not excluded---of any term $\bar a_{i_0}^{\mu_0}\bar a_{i_1}^{\mu_1}\ldots\bar a_{i_\nu}^{\mu_\nu}$ of the invariant is represented by
\[
\frac{\nu!}{\mu_0!\,\mu_1!\ldots}p_{i_0}^{\mu_0}p_{i_1}^{\mu_1}\cdots p_{i_\nu}^{\mu_\nu},\ \text{where}\ \mu_0+\mu_1+\cdots\mu_\nu = \nu.
\]
In general, when $i$ is a covariant, these quantities $p_i$ may also be
functions of $x$.

Now, since $J$ was obtained from $i$ by putting in place of $\bar a_i$ the
quantity $\bar a_i + \lambda\bar\alpha_i$, the analogous symbol for $J$ is
\[
J = (\bar a_0 p_0+\bar a_1 p_1+\cdots+\lambda\bar\alpha_0 p_0+\lambda\bar\alpha_1 p_1+\cdots)^\nu = (p_a+\lambda p_\alpha)^\nu.
\]
This expression can, however, be expanded by the binomial theorem, giving
\weq{II}{J = p_a^\nu + \binom{\nu}{1}p_a^{\nu-1}p_\alpha\lambda + \binom{\nu}{2}p_a^{\nu-2}p_\alpha^2\lambda^2 + \cdots \lambda^\nu p_\alpha^\nu.}

Comparing this expansion with expansion (I) of no.~\XR{56},
one obtains in general:\footnote{Translator's note: Read \ensuremath{\delta^k i} for \ensuremath{\delta_i^k}.}
\weq{I}{\delta_i^k = \binom{\nu}{k}p_a^{\nu-k}p_\alpha^k.}
\Folio{62}But apart from a numerical coefficient the expression on the right is
simply the $k^{\text{th}}$ polar of $p_a^\nu$\,\footnote{Translator's note: In the last expression the increments should be \ensuremath{\bar\alpha_j}, not \ensuremath{\bar a_j}. The power denotes the repeated application of the operator \ensuremath{\sum_j\bar\alpha_j\,\partial/\partial\bar a_j} to \ensuremath{i}, as the mixed partial derivatives in the next display show.}
\[
p_a^{\nu-k}p_\alpha^k = (p_a^\nu)_{\alpha^k} = \frac{1}{\nu(\nu-1)\cdots(\nu-k+1)}\left(\frac{\partial i}{\partial \bar a_0}\bar a_0+\frac{\partial i}{\partial \bar a_1}\bar a_1+\cdots\frac{\partial i}{\partial \bar a_n}\bar a_n\right)^k.
\]
Hence
\[
\delta^k i = \binom{\nu}{k}\ \frac{1}{\nu(\nu-1)\cdots(\nu-k+1)}\sum\frac{\partial^k i}{\partial\bar a_{i_1}\cdots\partial\bar a_{i_k}}\ \bar\alpha_{i_1}\bar\alpha_{i_2}\ldots\bar\alpha_{i_k}
\]
or
\weq{II}{\delta^k i = \frac{1}{k!}\sum\frac{\partial^k i}{\partial\bar a_{i_1}\partial\bar a_{i_2}\cdots\partial\bar a_{i_k}}\ \bar\alpha_{i_1}\bar\alpha_{i_2}\cdots\bar\alpha_{i_k}.}
We thus obtain the solution:
\begin{quote}
``The quantity $\delta^k i$, apart from a numerical coefficient, is
the $k^{\text{th}}$ polar of $i$ with respect to the coefficients $\bar a_i$,
the increments being replaced in each case by $\bar\alpha_i$.''
\end{quote}

By the properties of polars, therefore, $\delta^2 i$ arises from
$\delta i$ in the same way as $\delta i$ arises from $i$; or, more generally, one obtains $\delta^k i$ by differentiating $\delta^{k-1}i$
with respect to each coefficient, replacing the increments by $\bar\alpha_i$, and
summing all the expressions thus obtained.\footnote{Translator's note: The sum in this rule must be divided by \ensuremath{k}. By (II), applying the operator to \ensuremath{\delta^{k-1}i} gives \ensuremath{k\,\delta^k i}, since the increments are held fixed and the normalizing factorial changes from \ensuremath{(k-1)!} to \ensuremath{k!}.} The process expressed by
\[
\delta i = \frac{\partial i}{\partial \bar a_0}\bar\alpha_0 + \frac{\partial i}{\partial \bar a_1}\bar\alpha_1 + \cdots + \frac{\partial i}{\partial \bar a_n}\bar\alpha_n
\]
is thus an iterative process, provided always that the coefficients $\bar\alpha_i$
are independent of the coefficients $\bar a_i$. We call it \gesperrt{Aronhold}'s process,
and use the verb ``to delta'' for its application to an invariant or covariant.
Here the forms $f$ and $\varphi$ are regarded as linear functions of the
variables $a_i$, $b_i$, while the powers $x^m$, $x^{m-1}$, $\ldots x^0$
are regarded as constants. In this sense the two forms have the same
coefficients but different variables, and $i$ is then a covariant of the
$\nu^{\text{th}}$ degree of the form $f$.

\Art{58}{58}{58. Example}\textit{Example.} 1) The quadratic form
\[
f = \bar a_0 x_1^2 + 2\bar a_1 x_1 x_2 + \bar a_2 x_2^2
\]
possesses the invariant\footnote{Translator's note: With the normalization of the mixed second transvectant used below, this determinant is \ensuremath{\tfrac12(f,f)^2}. In the expression for the mixed transvectant, setting the two forms equal gives twice the determinant.}
\[
i = \bar a_0 \bar a_2 - \bar a_1^2 = (f,\,f)^2.
\]
If now $\varphi$ is a second quadratic form
\[
\varphi = \bar\alpha_0 x_1^2 + 2\bar\alpha_1 x_1 x_2 + \bar\alpha_2 x_2^2,
\]
then the invariant corresponding to the form $i$ for $f+\lambda\varphi$ is\footnote{Translator's note: The last term of the coefficient of \ensuremath{\lambda} should be \ensuremath{\bar a_2\bar\alpha_0}, with bars.}
\[
\begin{aligned}
J &= (\bar a_0+\lambda\bar\alpha_0)(\bar a_2+\lambda\bar\alpha_2)-(\bar a_1+\lambda\bar\alpha_1)^2\\
&= (\bar a_0\bar a_2-\bar a_1^2) + \lambda(\bar a_0\bar\alpha_2-2\bar a_1\bar\alpha_1+a_2\alpha_0) + \lambda^2(\bar\alpha_0\bar\alpha_2-\bar\alpha_1^2)
\end{aligned}
\]
\Folio{63}We obtain the same result if we form the first and second
polars of $i$ and insert the values given by
\[
\begin{aligned}
2p_a\,p_\alpha &= \delta i\\
p_\alpha^2 &= \delta^2 i.
\end{aligned}
\]
in the expansion
\[
J = i + \lambda\,\delta i + \lambda^2\,\delta^2 i
\]
For we have:
\[
\begin{aligned}
p_a\,p_\alpha &= \frac{1}{2}\left(\frac{\partial i}{\partial \bar a_0}\bar\alpha_0+\frac{\partial i}{\partial \bar a_1}\bar\alpha_1+\frac{\partial i}{\partial \bar a_2}\bar\alpha_2\right) = \frac{1}{2}(\bar a_2\bar\alpha_0-2\bar a_1\bar\alpha_1+\bar\alpha_2\bar a_0)\\
&= \frac{1}{2}(f,\,\varphi)^2 \ \text{(cf. no.~\XR{36}, (1))}
\end{aligned}
\]
and likewise (cf. no.~\XR{14}, \XR{8})\footnote{Translator's note: The square here means two applications of the differentiation operator with fixed increments. The determinant obtained is \ensuremath{\tfrac12(\varphi,\varphi)^2}, rather than \ensuremath{(\varphi,\varphi)^2}, by the same normalization as for the determinant of the first quadratic.}
\[
p_\alpha^2 = \frac{1}{2}\left(\frac{\partial i}{\partial \bar a_0}\bar\alpha_0+\frac{\partial i}{\partial \bar a_1}\bar\alpha_1+\frac{\partial i}{\partial \bar a_2}\bar\alpha_2\right)^2 = (\bar\alpha_0\bar\alpha_2-\bar\alpha_1^2) = (\varphi,\,\varphi)^2.
\]
Thus\footnote{Translator's note: The coefficient of \ensuremath{\lambda^2} in this expression for \ensuremath{J} should accordingly read \ensuremath{\tfrac12(\varphi,\varphi)^2}, in agreement with the direct expansion in no.~\XR{58}.}
\[
J = i + \lambda(f,\,\varphi)^2 + \lambda^2(\varphi,\,\varphi)^2.
\]

\Art{59}{59}{59. Example}\textit{Example} 2. The quartic form $f=a_x^4$ possesses an invariant
of the third degree in the coefficients, which arises by taking the fourth
transvectant of the Hessian $(f,\,f)^2=(ab)^2a_x^2b_x^2$ with $f=c_x^4$
itself, namely the invariant
\[
j = (ab)^2(ac)^2(bc)^2 = ((f,\,f)^2,\,f)^4.
\]
If the symbolic coefficients are here replaced by the ordinary ones,
one finds (cf. also no.~\XR{155} of this volume), apart from the factor 6,
\[
j = \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2\\ \bar a_1 & \bar a_2 & \bar a_3\\ \bar a_2 & \bar a_3 & \bar a_4 \end{vmatrix}
\]
or\footnote{Translator's note: The term \ensuremath{-a_2^3} should read \ensuremath{-\bar a_2^3}, since it comes from the three entries on the opposite diagonal of the determinant.}
\[
\begin{aligned}
j &= \bar a_0\bar a_2\bar a_4 + 2\bar a_1\bar a_2\bar a_3 - a_2^3 - \bar a_0\bar a_3^2 - \bar a_1^2\bar a_4
\\
&= \{p_0\bar a_0+p_1\bar a_1+p_2\bar a_2+p_3\bar a_3+p_4\bar a_4\}^3 = p_a^3.
\end{aligned}
\]
The corresponding invariant $J$ of $f+\lambda\varphi$, where $\varphi=\alpha_x^4$, becomes
\[
J = j + \lambda\,\delta j + \lambda^2\,\delta^2 j + \lambda^3\,\delta^3 j
\]
and the coefficients $\delta j$, $\delta^2 j$, $\delta^3 j$ are respectively equal to the polars:
\[
3(p_a^3)_\alpha,\quad 3(p_a^3)_{\alpha^2},\quad (p_a^3)_{\alpha^3}.
\]

If for brevity we denote the above determinant by its diagonal term
$(\bar a_0\,\bar a_2\,\bar a_4)$, then the corresponding expressions for the three
polars\footnote{Translator's note: With \ensuremath{j} taken as the determinant, the last equality in the third polar needs a factor \ensuremath{1/6} before the transvectant: by (1) below, the bracket invariant is six times the determinant.} will be
\[
\FolioM{64}\begin{aligned}
(p_a^3)_\alpha &= \frac{1}{3}\sum\frac{\partial j}{\partial\bar a_k}\bar\alpha_k = \frac{1}{3}\left\{(\bar\alpha_0\bar a_2\bar a_4)+(\bar a_0\bar\alpha_2\bar a_4)+(\bar a_0\bar a_2\bar\alpha_4)\right\}\\
(p_a^3)_{\alpha^2} &= \frac{1}{3\cdot 2}\sum\frac{\partial j}{\partial\bar a_k\partial\bar a_\lambda}\bar\alpha_k\bar\alpha_\lambda = \frac{2}{6}\left\{(\bar\alpha_0\bar\alpha_2\bar a_4)+(\bar\alpha_0\bar a_2\bar\alpha_4)+(\bar a_0\bar\alpha_2\bar\alpha_4)\right\}\\
(p_a^3)_{\alpha^3} &= \frac{1}{3\cdot 2\cdot 1}\sum\frac{\partial j}{\partial\bar a_k\partial\bar a_\lambda\partial\bar a_\nu}\cdot\bar\alpha_k\bar\alpha_\lambda\bar\alpha_\nu = (\bar\alpha_0\bar\alpha_2\bar\alpha_4) = ((\varphi,\,\varphi)^2,\,\varphi)^4
\end{aligned}
\]
respectively. Consequently we obtain\footnote{Translator's note: In the determinant normalization of these polar formulas, the constant and cubic terms of this expansion require a factor \ensuremath{1/6} before their transvectants. Alternatively, in the full bracket normalization both middle determinant sums must be multiplied by 6. The expansion as printed mixes the two normalizations. The first term in the coefficient of \ensuremath{\lambda} should be \ensuremath{(\bar\alpha_0\bar a_2\bar a_4)}.}
\[
\begin{aligned}
J = ((f,\,f)^2,\,f)^4 &+ \lambda\left\{(\bar a_0\bar\alpha_2\bar a_4)+(\bar a_0\bar\alpha_2\bar a_4)+(\bar a_0\bar a_2\bar\alpha_4)\right\}\\
&+ \lambda^2\left\{(\bar\alpha_0\bar\alpha_2\bar a_4)+(\bar\alpha_0\bar a_2\bar\alpha_4)+(\bar a_0\bar\alpha_2\bar\alpha_4)\right\} + \lambda^3((\varphi,\,\varphi)^2,\,\varphi)^4.
\end{aligned}
\]
Here the two middle coefficients are also invariants, whose
symbolic representation we shall now obtain.

\Art{60}{60}{60. Representation of the action of Aronhold's process δ i on a symbolic product}\textit{Representation of the action of Aronhold's process $\delta i$ on a
symbolic product.} The last example has already led us to the
question: How does Aronhold's process act on a symbolic product?
I shall first illustrate the answer by the same example. The given invariant\footnote{Translator's note: The parenthesis after \ensuremath{\bar a_4} in (1) is superfluous.}
\weq{1}{j = (ab)^2(bc)^2(ac)^2 = 6\left\{\bar a_0\bar a_2\bar a_4+2\bar a_1\bar a_2\bar a_3-\bar a_2^3-\bar a_0\bar a_3^2-\bar a_1^2\bar a_4)\right\}}
is of the third degree in the coefficients. If accordingly we represent
the quartic form $f=r_x^4$ for a moment in terms of ordinary coefficients in three ways,\footnote{Translator's note: The coefficient in the third row should be \ensuremath{4\bar c_1}, and the unbarred \ensuremath{r_i} to the right of the brace should be \ensuremath{\bar r_i}. All three rows represent the same form in the ordinary coefficient notation used below.}
\[
\left.
\begin{aligned}
f &= \bar a_0 x_1^4+4\bar a_1 x_1^3x_2+\cdots \bar a_4 x_2^4\\
f &= \bar b_0 x_1^4+4\bar b_1 x_1^3x_2+\cdots \bar b_4 x_2^4\\
f &= \bar c_0 x_1^4+4c_1 x_1^3x_2+\cdots \bar c_4 x_2^4
\end{aligned}
\right\}\ r_i = \bar a_i = \bar b_i = \bar c_i,
\]
then from the symbolic product $j=(ab)^2(bc)^2(ac)^2$ we can obtain another
representation $\bar j$ of $j$ in terms of ordinary coefficients, different from
that given in (1), if we replace the series of symbols
\[
\begin{aligned}
a_1^4,\ a_1^3a_2,\ a_1^2a_2^2\ldots &\ \text{by}\ \bar a_0\bar a_1\bar a_2\ldots\\
\text{and likewise:}\quad b_1^4,\ b_1^3b_2,\ b_1^2b_2^2\ldots &\ \text{by}\ \bar b_0\bar b_1\bar b_2\ldots\\
c_1^4,\ c_1^3c_2,\ c_1^2c_2^2\ldots &\ \text{by}\ \bar c_0\bar c_1\bar c_2\ldots
\end{aligned}
\]
The expression $\bar j$ thus obtained is now linear in the
quantities $\bar a_i$, $\bar b_i$, $\bar c_i$, and for $\bar a_i=\bar b_i=\bar c_i=\bar r_i$ it reduces to the expression
given in (1). The partial derivative of $\bar j$ with respect to $\bar r_i$ is
consequently given by
\weq{2}{\frac{\partial\bar j}{\partial\bar r_i} = \frac{\partial\bar j}{\partial\bar a_i} + \frac{\partial\bar j}{\partial\bar b_i} + \frac{\partial\bar j}{\partial\bar c_i}}
\Folio{65}and Aronhold's process takes the analytic form
\weq{3}{\begin{aligned}
\partial \bar j &= \sum_0^4 \frac{\partial \bar j}{\partial \bar r_i}\,\bar\alpha_i\\
&= \sum_0^4 \frac{\partial \bar j}{\partial \bar a_i}\,\bar\alpha_i + \sum_0 \frac{\partial \bar j}{\partial \bar b_i}\,\bar\alpha_i + \sum \frac{\partial \bar j}{\partial \bar c_i}\,\bar\alpha_i.
\end{aligned}}
Now by the first of the three operations on the right, in the expression linear in $\bar\alpha_i$, namely $\bar j$,\footnote{Translator's note: Before this operation the expression is linear in \ensuremath{\bar a_i}; it is the result of the replacement that is linear in \ensuremath{\bar\alpha_i}, as the first sum in (3) shows.}
the coefficient $\bar a_i$ is replaced by the coefficient $\bar\alpha_i$; that is, in $j$ the symbol $a_1^{4-i}a_2^{\,i}$ is replaced by the symbol $\alpha_1^{4-i}\alpha_2^{\,i}$. If, therefore, one returns to the symbolic product, one obtains in place of $(ab)^2(bc)^2(ac)^2$ simply $(\alpha b)^2(bc)^2(\alpha c)^2$.
Similarly, the second and third operations on the right in (3) give
\[
(a\alpha)^2(\alpha c)^2(ac)^2, \quad (ab)^2(b\alpha)^2(a\alpha)^2.
\]
But since all three results are identical, we have:\footnote{Translator's note: The middle transvectant needs the prefactor 3. On its own it represents just one of the three identical replacement terms. The last transvectant has one parenthesis too many.}
\[
\delta j = 3(ab)^2(b\alpha)^2(a\alpha)^2 = \big((ab)^2a_x^2b_x^2,\ \alpha_x^4\big)^4 = 3\big((f,f)^2,\varphi)\big)^4.
\]

\Art{61}{61}{61. Representation of the action of Aronhold's process on a symbolic product}In the same way one finds:\footnote{Translator's note: The last expression in the first line should read \ensuremath{3\big((\varphi,\varphi)^2,f\big)^4}. There are three choices of two symbol families to replace.}
\[
\begin{aligned}
\delta^2 j &= 3(a\alpha)^2(\alpha\beta)^2(a\beta)^2 = \big((\varphi,\varphi)^2,f\big)^4\\
\delta^3 j &= (\alpha\beta)^2(\alpha\gamma)^2(\beta\gamma)^2 = \big((\varphi,\varphi)^2,\varphi\big)^4.
\end{aligned}
\]
For in equation (3) the three terms on the right are linear, respectively, in the quantities $\bar\alpha_i, \bar b_i, \bar c_i$; $\bar\alpha_i, \bar a_i, \bar c_i$; $\bar\alpha_i, \bar a_i, \bar b_i$. If now for simplicity we set
\[
\begin{aligned}
\sum \frac{\partial \bar j}{\partial \bar a_i}\,\bar\alpha_i &= k_a\\
\sum \frac{\partial \bar j}{\partial \bar b_i}\,\bar\alpha_i &= k_b\\
\sum \frac{\partial \bar j}{\partial \bar c_i}\,\bar\alpha_i &= k_c
\end{aligned}
\]
and again apply Aronhold's process to the quantities $k_a$, $k_b$, $k_c$, then, corresponding to equation (3), we obtain
\[
\begin{aligned}
\delta k_a &= \sum_0^4 \frac{\partial k_a}{\partial \bar b_\varkappa}\,\bar\beta_\varkappa + \sum_0^4 \frac{\partial k_a}{\partial \bar c_\varkappa}\,\bar\beta_\varkappa\\
\delta k_b &= \sum_0^4 \frac{\partial k_b}{\partial \bar a_\varkappa}\,\bar\beta_\varkappa + \sum \frac{\partial k_b}{\partial \bar c_\varkappa}\,\bar\beta_\varkappa\\
\delta k_c &= \sum_0^4 \frac{\partial k_c}{\partial \bar a_\varkappa}\,\bar\beta_\varkappa + \sum \frac{\partial k_c}{\partial \bar b_\varkappa}\,\bar\beta_\varkappa.
\end{aligned}
\]
\Folio{66}If in these three equations we replace $k_a$ by $\displaystyle\sum \frac{\partial \bar j}{\partial \bar a_i}\,\bar\alpha_i$, and similarly for the others, and add, we obtain:
\[
\sum_{a,\ b,\ c} \delta k_r = 2\left\{ \sum \frac{\partial \bar j}{\partial \bar a_i\,\partial \bar b_\varkappa}\,\bar\alpha_i\bar\beta_\varkappa + \sum \frac{\partial \bar j}{\partial \bar a_i\,\partial \bar c_\varkappa}\,\bar\alpha_i\bar\beta_\varkappa + \sum \frac{\partial \bar j}{\partial \bar b_i\,\partial \bar c_\varkappa}\,\bar\alpha_i\bar\beta_\varkappa \right\}.
\]
The three sums on the right are linear, respectively, in $\bar\alpha_i\bar\beta_\varkappa\bar c_\lambda$, $\bar\alpha_i\bar\beta_\varkappa\bar b_\lambda$, $\bar\alpha_i\bar\beta_\varkappa\bar a_\lambda$, and hence, as before, they lead uniquely back to the symbolic products $(\alpha\beta)^2(\alpha c)^2(\beta c)^2$, respectively $(\alpha\beta)^2(\alpha b)^2(\beta b)^2$, $(\alpha\beta)^2(\alpha a)^2(\beta b)^2$, which all three have the same meaning.\footnote{Translator's note: The last product should end in \ensuremath{(\beta a)^2}, since only the original family \ensuremath{a} remains in the third sum.} Consequently
\[
\sum_{a,\ b,\ c} \partial k_r = 6(a\alpha)^2(a\beta)^2(\alpha\beta)^2.
\]
But we have\footnote{Translator's note: Omit the factor 2 before the double sum over the coefficient indices. Differentiation with respect to the common coefficients already includes both orders of each pair of distinct symbol families. By (II) of no.~\XR{57}, this double sum is twice the second Taylor coefficient.}
\[
\sum_{a,\ b,\ c} \partial k_r = 2\sum \frac{\partial j}{\partial \bar r_i\,\partial \bar r_k}\,\bar\alpha_i\bar\alpha_k
\]
and thus, by the definition of Aronhold's process,\footnote{Translator's note: The last transvectant in this display needs the prefactor 3: it gives one symbolic product, not the sum over the three pairs of families.}
\[
\delta^2 j = \frac{1}{2}\sum \partial k_r = 3(a\alpha)^2(a\beta)^2(\alpha\beta)^2 = \big((\alpha\beta)^2\alpha_x^2\beta_x^2,\ a_x^4\big)^4.
\]
Similarly one finds:\footnote{Translator's note: For the single ordering of \ensuremath{a,b,c} displayed, omit the prefactor \ensuremath{1/(3\cdot 2)}. It cancels the six orders of differentiation only if all six are included in the sum. The last transvectant also needs the superscript 4, since it contracts two quartics to give an invariant.}
\[
\delta^3 j = \frac{1}{3\cdot 2}\sum \frac{\partial \bar j}{\partial \bar a_i\,\partial \bar b_k\,\partial \bar c_\lambda}\,\bar\alpha_i\bar\beta_k\bar\gamma_\lambda = (\alpha\beta)^2(\alpha\gamma)^2(\beta\gamma)^2 = \big((\alpha\beta)^2\alpha_x^2\beta_x^2,\ \gamma_x^4\big).
\]
The invariant to be computed in the last example therefore has the form\footnote{Translator's note: The last term should be multiplied by \ensuremath{\lambda^3}, since it is obtained by replacing all three coefficient families in the cubic invariant.}
\[
J = \big((f,f)^2,f\big)^4 + 3\lambda\big((f,f)^2,\varphi\big)^4 + 3\lambda^2\big((\varphi,\varphi)^2,f\big)^4 + \big((\varphi,\varphi)^2,\varphi\big)^4.
\]
We can proceed in the general case in just the same way as we have here studied, in a particular example, the action of Aronhold's process on a symbolic product. We then find:\footnote{Translator's note: The subscripts of the coefficients in this schematic summand must be summed independently within each selected family, not held fixed at \ensuremath{1,2,3,\ldots}. The \ensuremath{n} in the rule below counts symbol families, hence is the coefficient degree denoted by \ensuremath{\nu} in no.~\XR{57}. The factorial accounts for ordering these selections.}
\[
\delta^\varrho i = \frac{1}{\varrho!}\sum \frac{\partial i}{\partial \bar a_1\,\partial \bar b_2\,\partial \bar c_3\cdots \partial \bar m_\varrho}\cdot \bar\alpha_1\bar\beta_2\bar\gamma_3\cdots \bar\mu_\varrho,
\]
where the sum extends over all \gesperrt{arrangements} of $n$ elements in the $\varrho^{\text{th}}$ class without repetition. Expressed in words, this formula reads:
\begin{quote}
``One deltas a symbolic product $\varrho$ times by replacing $\varrho$ symbols $a$, $b$, $c\dots$ at a time by $\varrho$ symbols $\alpha$, $\beta$, $\gamma\dots$, in as many ways as $n$ elements can be \gesperrt{combined} in the $\varrho^{\text{th}}$ class, and then forming the sum of all the products thus obtained.''
\end{quote}

\Art{62}{62}{62. Second case: The two forms f and φ are not independent of one another}\textit{Second case: The two forms $f$ and $\varphi$ are not independent of one another.} We have hitherto assumed that $f$ and $\varphi$, as regards their coefficients, stand in no relation
\Folio{67}to one another. As soon as there is a relation of dependence between the two forms $f$ and $\varphi$, for instance one in which the coefficients of $\varphi$ are functions of the coefficients of $f$, Aronhold's process is no longer an iterative process, i.e. $\delta^2 i$ is not obtained from $\delta i$ in the same way as $\delta i$ from $i$. For if we apply Aronhold's process in this case to $\delta i$, we obtain:\footnote{Translator's note: The term containing the mixed derivative with respect to \ensuremath{\bar a_0,\bar a_2} must have the multiplier \ensuremath{\bar\alpha_0\bar\alpha_2}, not \ensuremath{\bar\alpha_1\bar\alpha_2}. Each index comes from one application of the differentiation operator.}
\[
\begin{aligned}
\delta\{\delta i\} &= \delta\left\{ \frac{\partial i}{\partial \bar a_0}\bar\alpha_0 + \frac{\partial i}{\partial \bar a_1}\bar\alpha_1 + \frac{\partial i}{\partial \bar a_2}\bar\alpha_2 + \cdots + \frac{\partial i}{\partial \bar a_n}\bar\alpha_n \right\}\\
&= \frac{\partial^2 i}{\partial \bar a_0^{\,2}}\bar\alpha_0^{\,2} + \frac{\partial^2 i}{\partial \bar a_1^{\,2}}\bar\alpha_1^{\,2} + \cdots + 2\frac{\partial^2 i}{\partial \bar a_0\,\partial \bar a_1}\bar\alpha_0\bar\alpha_1 + 2\frac{\partial^2 i}{\partial \bar a_0\,\partial \bar a_2}\bar\alpha_1\bar\alpha_2 + \cdots
\\
&\quad \cdots + \frac{\partial i}{\partial \bar a_0} \left\{ \frac{\partial \bar\alpha_0}{\partial \bar a_0}\bar\alpha_0 + \frac{\partial \bar\alpha_0}{\partial \bar a_1}\bar\alpha_1 + \cdots + \frac{\partial \bar\alpha_0}{\partial \bar a_n}\bar\alpha_n \right\} + \cdots\\
&\quad \cdots + \frac{\partial i}{\partial \bar a_n} \left\{ \frac{\partial \bar\alpha_n}{\partial \bar a_0}\bar\alpha_0 + \frac{\partial \bar\alpha_n}{\partial \bar a_1}\bar\alpha_1 + \cdots + \frac{\partial \bar\alpha_n}{\partial \bar a_n}\bar\alpha_n \right\},
\end{aligned}
\]
or\footnote{Translator's note: The second term should be \ensuremath{\sum_{k=0}^n(\partial i/\partial\bar a_k)\sum_{\sigma=0}^n(\partial\bar\alpha_k/\partial\bar a_\sigma)\bar\alpha_\sigma}. The inner sum differentiates the increment attached to the outer index; it cannot use that same index as its summation index.}
\[
\delta\{\delta i\} = \sum_{\substack{k=0\\ \sigma=0}}^{\substack{\sigma=n\\ k=n}} \frac{\partial^2 i}{\partial \bar a_k\,\partial \bar a_\sigma}\cdot \bar\alpha_k\bar\alpha_\sigma + \sum_0^n \frac{\partial i}{\partial \bar a_k}\sum_0^n \frac{\partial \bar\alpha_i}{\partial \bar a_k}\bar\alpha_k.
\]

Now by equation (II) of no.~\XR{57} the first term on the right is identical with $2!\,\delta^2 i$, and on the other hand, by the definition of Aronhold's process, we have:\footnote{Translator's note: In the barred coefficient notation, the right side should read \ensuremath{\delta\bar\alpha_i}; it is the coefficient \ensuremath{\bar\alpha_i} that the operator differentiates.}
\[
\sum_0^n \frac{\partial \bar\alpha_i}{\partial \bar a_k}\bar\alpha_k = \delta\alpha_i.
\]
Consequently one obtains:
\[
2!\,\delta^2 i = \delta(\delta i) - \sum_0^n \frac{\partial i}{\partial \bar a_k}\,\delta\bar\alpha_k.
\]

In the same way one further finds:\footnote{Translator's note: In the three displayed correction sums the numerators should be \ensuremath{\partial^2 i}, \ensuremath{\partial^3 i}, and \ensuremath{\partial^{k-1}i}, respectively. All coefficient indices run independently from 0 to \ensuremath{n}, including in the second sum, where the upper limit is printed as \ensuremath{u}. In the first sum read \ensuremath{\delta\bar\alpha_i}. The product rule differentiates one of the increment factors in each correction term and leaves the existing partial derivative of \ensuremath{i} unchanged.}
\[
\begin{aligned}
3!\,\delta^3 i &= \delta(2!\,\delta^2 i) - 2\sum_0^n \frac{\partial i}{\partial \bar a_k\,\partial \bar a_i}\bar\alpha_k\,\delta\alpha_i\\
4!\,\delta^4 i &= \delta(3!\,\delta^3 i) - 3\sum_0^u \frac{\partial i}{\partial \bar a_k\,\partial \bar a_i\,\partial \bar a_\varrho}\bar\alpha_k\bar\alpha_i\,\delta\bar\alpha_\varrho\\
&\ \ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
k!\,\delta^k i &= \delta\big((k-1)!\,\delta^{k-1}i\big) - (k-1)\sum_0^n \frac{\partial i}{\partial \bar a_{i_1}\,\partial \bar a_{i_2}\cdots \partial \bar a_{i_{k-1}}}\bar\alpha_{i_1}\bar\alpha_{i_2}\cdots \delta\bar\alpha_{i_{k-1}}.
\end{aligned}
\]

This is the recurrence formula for the coefficients $\delta^k i$ in the expansion
\[
J = i + \lambda\delta i + \lambda^2\delta^2 i + \cdots \lambda^\nu \delta^\nu i,
\]
\Folio{68}when the two forms $f$ and $\varphi$ stand in a covariant relation to one another. I shall return to this recurrence formula in greater detail in the next section, no.~\XR{72}. Here I shall add only one example by way of illustration, to show the action of Aronhold's process on a symbolic product in this case as well.

\Art{63}{63}{63. Example}\textit{Example.} In no.~\XR{37} we became acquainted with those three covariants of a cubic form $f=a_x^3$ by means of which, together with $f$, all the others can be expressed rationally and integrally. They were (cf. also nos.~\XR{9} and \XR{39}):
\[
\begin{aligned}
f &= a_x^3\\
\Delta &= (f,f)^2 = (ab)^2a_xb_x\\
Q &= \big(f,(f,f)^2\big) = (c\Delta)c_x^2\Delta_x = (ab)^2(cb)c_x^2a_x\\
R &= (\Delta,\Delta)^2 = (ab)^2(cd)^2(ac)(bd).
\end{aligned}
\]

Like $f$, the covariant $Q$ is of the third order in the variables, and one can accordingly again set oneself the problem of calculating any one of these three covariants for the form
\[
F = f + \lambda Q
\]
say the form $Q_{f+\lambda Q}$ itself. It will then be represented by
\weq{I}{Q_{f+\lambda Q} = Q + \lambda\delta Q + \lambda^2\delta^2 Q + \lambda^3\delta^3 Q.}

The coefficients $\delta Q$, $\delta^2 Q$, $\delta^3 Q$ can be calculated by the recurrence formulas just established. For this purpose it is necessary first to determine the values of
\[
\delta f,\ \delta\Delta,\ \delta Q,\ \delta R
\]
By nos.~\XR{60} and \XR{61} one obtains\footnote{Translator's note: In (2), the two replacements of a symbol in \ensuremath{\Delta} give \ensuremath{2(f,Q)^2}, not \ensuremath{(f,Q)^2}. This factor of 2 is also needed when \ensuremath{\Psi} is eliminated from (3) and in the ensuing expression for \ensuremath{\delta Q}; it does not affect the result because (5) gives \ensuremath{(f,Q)^2=0}. In the last line of (3), the final term should be \ensuremath{\big((f,\Delta),\Delta\big)}, since \ensuremath{Q=(f,\Delta)}.}
\begin{gather*}
\delta f = \sum \frac{\partial f}{\partial \bar a_i}\bar Q_i = Q \tag{1}\\
\delta\Delta = \delta\{(ab)^2a_xb_x\} = 2(aQ)^2a_xQ_x = (f,Q)^2 = \Psi \tag{2}\\
\begin{aligned}
\delta Q &= \delta\{(c\Delta)c_x^2\Delta_x\} = (c\Psi)c_x^2\Psi_x + (Q\Delta)Q_x^2\Delta_x = \big(f,(f,Q)^2\big) + (Q,\Delta)\\
&= \big(f,(f,Q)^2\big) + (f,\Delta),\Delta),
\end{aligned} \tag{3}
\end{gather*}
or, since for the Jacobian we have
\[
\big((f,\Delta),\Delta\big) = -\frac{1}{2}(\Delta,\Delta)^2\cdot f + \frac{2}{3}(f,\Delta)^2\cdot\Delta,
\]
[cf. no.~\XR{52} (II)], we finally obtain, on account of $(\Delta,\Delta)^2=R$,
\[
\delta Q = \big(f,(f,Q)^2\big) - \frac{1}{2}R\cdot f + \frac{2}{3}\cdot(f,\Delta)^2\cdot\Delta.
\]

Furthermore:\footnote{Translator's note: In (4) the last transvectant must have the superscript 2, like \ensuremath{(\Delta,\Psi)^2}. With \ensuremath{\Psi=\delta\Delta=2(f,Q)^2} from the corrected (2), its prefactor is 4.}
\weq{4}{\delta R = \delta(\Delta,\Delta)^2 = 2(\Delta,\Psi)^2 = 2\big(\Delta,(f,Q)^2\big).}

\Folio{69}Now, however, as we shall see in the theory of cubic forms [cf. no.~\XR{145} (I) and no.~\XR{146} (II)], or as one can readily verify by direct calculation in terms of ordinary coefficients, we have:
\weq{5}{
(f,\, Q)^2 = 0 \quad \text{and} \quad (f,\, \Delta)^2 = 0.
}
Hence Aronhold's process gives:
\weq{II}{
\left.\begin{aligned}
\delta f &= Q\\
\delta \Delta &= 0\\
\delta Q &= -\frac{1}{2}\,R\cdot f\\
\delta R &= 0
\end{aligned}\right\} .
}

\Art{64}{64}{64. Example}We now obtain the coefficients $\delta^2 Q$ and $\delta^3 Q$ in (I) by the following considerations. By no.~\XR{62} we have:
\[
2!\,\delta^2 Q = \delta(\delta Q) - \sum \frac{\partial Q}{\partial \bar a_k}\,\delta \bar Q_k.
\]

But since $\delta Q = -\tfrac{1}{2}\,R\,.\,f$, and consequently $\delta \bar Q_k = -\tfrac{1}{2}\,R \cdot \bar a_k$ must hold, the last equation becomes:
\[
2!\,\delta^2 Q = -\frac{1}{2}\,R \cdot \delta f - \frac{1}{2}\,f \cdot \delta R + \frac{R}{2} \sum \frac{\partial Q}{\partial \bar a_k}\, \bar a_k.
\]

By equations (II), $\delta f = Q$, $\delta R = 0$, and by Euler's theorem, since $Q$ is of the third degree in the coefficients $\bar a_k$, we have:
\[
\sum \frac{\partial Q}{\partial \bar a_k}\, \bar a_k = 3\,Q .
\]
It follows that:
\weq{III}{
\delta^2 Q = -\frac{1}{4}\,R \cdot Q + \frac{3}{4}\,R \cdot Q = \frac{1}{2}\,R \cdot Q .
}

If, finally, we insert these values of $2!\,\delta^2 Q$ and $\delta \bar Q_k$ in the equation\footnote{Translator's note: The numerator of the mixed partial derivative should be \ensuremath{\partial^2 Q} here and in the first line of the next display. In this recurrence the last factor should be \ensuremath{\delta\bar Q_i}, since it corresponds to the coefficient index \ensuremath{i}; this gives the factor \ensuremath{\bar a_i} used in the substitution below.}
\[
3!\,\delta^3 Q = \delta(2!\,\delta^2 Q) - 2 \sum \frac{\partial Q}{\partial \bar a_k \partial \bar a_i}\, \bar Q_k\, \delta \bar Q_k
\]
we obtain:
\[
\begin{aligned}
3!\,\delta^3 Q &= \delta(R \cdot Q) + R \sum \frac{\partial Q}{\partial \bar a_k \partial \bar a_i}\, \bar Q_k \cdot \bar a_i\\[4pt]
&= -\frac{R^2}{2}\cdot f + R \sum \frac{\partial\!\left(\dfrac{\partial Q}{\partial \bar a_k}\right)}{\partial \bar a_i}\, \bar a_i \cdot \bar Q_k.
\end{aligned}
\]

But $\dfrac{\partial Q}{\partial \bar a_k}$ is of the second degree in the coefficients, and hence by Euler's theorem:
\[
\FolioM{70}\sum \frac{\partial\!\left(\dfrac{\partial Q}{\partial \bar a_k}\right)}{\partial \bar a_i}\, a_i \cdot \bar Q_k = 2 \sum \frac{\partial Q}{\partial \bar a_k}\, \bar Q_k = 2\,\delta Q = -R f,
\]
whence\footnote{Translator's note: In the preceding Euler identity read \ensuremath{\bar a_i} for \ensuremath{a_i}. The multiplier is the same ordinary coefficient with respect to which the derivative is taken.}
\[
\delta^3 Q = -\frac{1}{4}\,R^2 f.
\]

The cubic covariant of the form $f + \lambda Q$ therefore has the form:
\weq{IV}{
Q_{f+\lambda Q} = Q - \frac{R}{2}\,f \lambda + \frac{R}{2}\,Q \lambda^2 - \frac{R^2}{4}\,f \lambda^3 ,
}
or
\weq{V}{
Q_{f+\lambda Q} = \left(1 + \frac{R}{2}\cdot \lambda^2\right)\left(Q - \frac{R}{2}\,f \cdot \lambda\right) .
}

\SecMark{The combinants}\GSec{6}{The \Example{12}combinants.}

\Art{65}{65}{65. Definition of the combinant}\textit{Definition of the combinant.} Aronhold's process, which we have just considered, has also acquired importance because it can be used to characterize a class of simultaneous covariants $i$ of a system of forms $f, \varphi, \psi \ldots$ of the \gesperrt{same} order in $x$, which play a prominent part in many investigations, particularly in geometry. These are the forms known as \gesperrt{combinants}, which we may define as follows:
\begin{quote}
``If $f, \varphi, \psi \ldots$ are any forms of the $n^{\text{th}}$ order, then a simultaneous covariant $i$ of these forms is a combinant if it vanishes identically on application of Aronhold's process.''
\end{quote}

Thus, if for simplicity we assume only a system of two forms $f = a_x^n$ and $\varphi = \alpha_x^n$, the combinants satisfy the differential equation
\weq{I}{
\delta i = \frac{\partial i}{\partial \bar a_0}\, \bar \alpha_0 + \frac{\partial i}{\partial \bar a_1}\, \bar \alpha_1 + \cdots + \frac{\partial i}{\partial \bar a_n}\, \bar \alpha_n = 0 .
}

\Art{66}{66}{66. Property of the combinant when the given system f, φ, ψ … consists of independent forms}\textit{Property of the combinant when the given system $f, \varphi, \psi \ldots$ consists of independent forms.} If now the given forms $f$ and $\varphi$ are wholly independent of one another, an important property of combinants follows at once from this definition. It can be stated in the following theorem:
\begin{quote}
``The combinant $i$ of $f$ and $\varphi$ does not change when one replaces $f$ by $f + \lambda \varphi$, i.e. if $J$ is the corresponding form of $f + \lambda \varphi$ and $f$, then the following equation holds:\footnote{Translator's note: The last \ensuremath{f} in the pair defining \ensuremath{J} should read \ensuremath{\varphi}. The substitution changes only the first argument; the second is kept fixed by the differentiation in no.~\XR{65}.}
\[
i = J.\text{''}
\]
\end{quote}

\Folio{71}For in this case $J$ is a function of the quantities $\bar a, \bar \alpha, \lambda$, which enter in the combination $\bar a_k + \lambda \bar \alpha_k$. If, therefore, one applies Aronhold's process to $J$ by differentiating $J$ with respect to $\bar a_k + \lambda \bar \alpha_k$ and replacing the increments by $\bar \alpha_k$, then by definition $J$ must satisfy the differential equation:
\[
\frac{\partial J}{\partial(\bar a_0 + \lambda \bar \alpha_0)}\, \bar \alpha_0 + \frac{\partial J}{\partial(\bar a_1 + \lambda \bar \alpha_1)}\, \bar \alpha_1 + \cdots = \delta J = 0 .
\]

But the left-hand side of this equation is nothing other than the derivative of $J$ with respect to $\lambda$; hence $\dfrac{\partial J}{\partial \lambda} = 0$, i.e. $J$ is independent of $\lambda$. If, then, as in the preceding section one expands $J$ in powers of $\lambda$
\weq{II}{
J = i + \lambda\,\delta i + \lambda^2\,\delta^2 i + \cdots + \lambda^\nu\,\delta^\nu i,
}
the coefficients of the powers of $\lambda$ must vanish individually. Given the independence of $f$ and $\varphi$, this could also have been inferred directly from $\delta i = 0$. Equation (II) thus reduces to $J = i$, as asserted.

\Art{67}{67}{67. Examples}\textit{Examples.} Such combinants are all the \gesperrt{odd} transvectants of two forms
\[
f = a_x^n, \quad \varphi = \alpha_x^n,
\]
i.e. the covariants
\[
\pi = (a\alpha)\, a_x^{n-1}\, \alpha_x^{n-1}, \quad (a\alpha)^3\, a_x^{n-3}\, \alpha_x^{n-3}, \quad \cdots \quad (a\alpha)^{2\nu+1}\, a_x^{n-(2\nu+1)}\, \alpha_x^{n-(2\nu+1)} .
\]
For the process $\delta \pi$ gives:
\[
\begin{aligned}
\delta \pi &= \delta\!\left[(a\alpha)^{2\nu+1}\, a_x^{n-(2\nu+1)}\, \alpha_x^{n-(2\nu+1)}\right]\\
&= (\beta\alpha)^{2\nu+1}\, \beta_x^{n-(2\nu+1)}\, \alpha_x^{n-(2\nu+1)} .
\end{aligned}
\]

This symbolic product, however, vanishes identically, since interchanging the equivalent symbols $\alpha$ and $\beta$ merely changes its sign. For the same reasons it follows that the even transvectants $(f, \varphi)^{2\mu}$ cannot be combinants.

The totality of the combinants of two forms $f = a_x^n$ and $\varphi = \alpha_x^n$ is obtained, as Gordan showed in vol. V of the Math. Annalen, from the single form
\[
P = f(x)\,\varphi(y) - \varphi(x)\,f(y) = \begin{vmatrix} a_x^n, & \alpha_x^n \\ a_y^n, & \alpha_y^n \end{vmatrix} .
\]

He called it the ``fundamental combinant'' of $f$ and $\varphi$. That it is indeed a combinant is immediately apparent when we write $P$ in the form:
\[
\FolioM{72}\begin{aligned}
P &= \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 & \ldots & \bar a_n \\ \bar \alpha_0 & \bar \alpha_1 & \bar \alpha_2 & \ldots & \bar \alpha_n \end{vmatrix} \cdot \begin{vmatrix} x_1^n, & \binom{n}{1} x_1^{n-1} x_2, & \ldots & x_2^n \\[4pt] y_1^n, & \binom{n}{1} y_1^{n-1} y_2, & \ldots & y_2^n \end{vmatrix}\\
&= \sum \binom{n}{1}\binom{n}{k} (\bar a_i\, \bar \alpha_k) \left\{ x_x^{n-k} x_2^i\, y_x^{n-i}\, y_2^k - x_1^{n-k} x_2^k\, y_1^{n-i}\, y_2^i \right\},
\end{aligned}
\]
a representation such as we gave in vol. I, no.~151.\footnote{Translator's note: In the sum, the first binomial coefficient should be \ensuremath{\binom{n}{i}}, and the first monomial in braces should be \ensuremath{x_1^{n-i}x_2^i\,y_1^{n-k}y_2^k}. The first product of the minor on columns \ensuremath{i,k} takes the \ensuremath{x}-entry from column \ensuremath{i} and the \ensuremath{y}-entry from column \ensuremath{k}.} For Aronhold's process transforms the determinants $(\bar a_i\, \bar \alpha_k)$ into the vanishing determinants $(\bar \alpha_i\, \bar \alpha_k)$. In the next section we shall see how this form $P$ can be expanded in powers of $(xy)$, with precisely the odd transvectants $(f, \varphi)^{2\nu+1}$ mentioned above as coefficients.

In the same way Gordan showed, in the paper cited, that the \Example{29}fundamental combinant of $p$ forms $f_1, f_2, \ldots f_p$ is represented by:
\[
P = \begin{vmatrix}
f_1(x), & f_2(x), & f_3(x) & \ldots & f_p(x) \\
f_1(y), & f_2(y), & f_3(y) & \ldots & f_p(y) \\
f_1(z), & f_2(z), & \hdotsfor{3} \\
\hdotsfor{5} \\
f_1(u), & \hdotsfor{3} & f_p(u)
\end{vmatrix} .
\]

If, for example, $f = a_x^2$, $\varphi = b_x^2$, $\psi = c_x^2$ are three quadratic forms, then their fundamental combinant is\footnote{Translator's note: The last line should read \ensuremath{2(ab)(ac)(bc)\cdot(xy)(xz)(yz)}. Each determinant gives a product of brackets on the three pairs of rows, and the middle column of the second determinant supplies an extra factor of 2.}
\[
\begin{aligned}
P &= \begin{vmatrix} a_x^2, & b_x^2, & c_x^2 \\ a_y^2, & b_y^2, & c_y^2 \\ a_z^2, & b_z^2, & c_z^2 \end{vmatrix}
= \begin{vmatrix} a_1^2, & a_1 a_2, & a_2^2 \\ b_1^2, & b_1 b_2, & b_2^2 \\ c_1^2, & c_1 c_2, & c_2^2 \end{vmatrix} \cdot
\begin{vmatrix} x_1^2, & 2 x_1 x_2, & x_2^2 \\ y_1^2, & 2 y_1 y_2, & y_2^2 \\ z_1^2, & 2 z_1 z_2, & z_2^2 \end{vmatrix}\\
&= (ab)(ac)(bc) \cdot (xy)(xy)(yz) .
\end{aligned}
\]

Apart from the identical covariants $(xy)$, $(xz)$, $(yz)$, three quadratic forms therefore possess only \gesperrt{one} combinant, the form already calculated (see no.~\XR{7})
\[
R = (ab)(ac)(bc) .
\]
It was likewise shown in the paper cited that for three forms of the third order $f = a_x^3$, $\varphi = b_x^3$, $\psi = c_x^3$ the fundamental combinant $P$ reduces to the single form
\[
Q = (ab)(ac)(bc)\, a_x\, b_x\, c_x
\]
All covariants of $Q$ are then, of course, combinants of $f$, $\varphi$ and $\psi$.

\Art{68}{68}{68. On a formal property of all combinants}\textit{On a formal property of all combinants.} From the condition $\delta i = 0$, which a simultaneous covariant must satisfy in order to be a combinant, one can infer that these combinants
\Folio{73}are distinguished from the other covariants in their non-symbolic form as well. For this condition is certainly satisfied, for example, by all those covariants of two forms $f=a_x^n$, $\varphi=\alpha_x^n$ in which their coefficients $\overline a_i$, $\overline\alpha_i$ occur only in the determinants of order two $(\overline a_i\ \overline\alpha_k)$; these covariants are therefore always combinants. The resultant $R_{f,\varphi}$ of these two forms is thus also a combinant, since in its Bézout determinant form it is expressed precisely as a function of the quantities $(\overline a_i\ \overline\alpha_k)$. Indeed, in the first volume we proved for it the property resulting from $\delta i=0$, namely $J=i$, by showing there (see § 11, no.~\XR{146}) that $R_{f,\varphi}=R_{f+\lambda\varphi,\varphi}$.

In the same way we conclude that the simultaneous covariants of $p$ forms $f_1, f_2, \cdots f_p$, which involve their coefficients only in the determinants of order $p$ $(\overline a_{i_1}^{(1)}\overline a_{i_2}^{(2)}\overline a_{i_3}^{(3)}\cdots\overline a_{i_p}^{(n)})$,
must be combinants.\footnote{Translator's note: The final superscript in the determinant should be \ensuremath{(p)}, not \ensuremath{(n)}. It labels the last of the \ensuremath{p} forms, as in the theorem below.} For Aronhold's process gives each of these determinants two equal rows or columns; consequently they all vanish, and with them the invariant or covariant in question.

If, however, we combine these inferences with Gordan's theorem that from the fundamental combinant
\[
P = (a_{1x}^n,\ a_{2y}^n,\ a_{3z}^n,\ \dots)
\]
all combinants of $p$ forms $f_i$ can be derived, a theorem for whose proof I must refer to the paper in vol. V of the Math. Ann. already cited several times, we obtain:
\begin{quote}
``Every combinant of $p$ binary forms $f_i$ of the same order in $x$ is a function of the actual coefficients of $f_i$ which involves them only in the determinant combinations $(\overline a_{i_1}^{(1)}\overline a_{i_2}^{(2)}\overline a_{i_3}^{(3)}\cdots\overline a_{i_p}^{(p)})$.''
\end{quote}

\Art{69}{69}{69. Covariants with the combinant property for mutually dependent binary forms}\textit{Covariants with the combinant property for mutually dependent binary forms.} If the given forms are not independent of one another, as we have hitherto assumed, but are, for example, covariant with one another, then those covariants and invariants $i$ that satisfy the equation $\delta i=0$ are indeed still combinants of the given forms; but they no longer have the property $J=i$. In this case we cannot at present discuss their properties in general.

Only one special case has hitherto been investigated in the binary as in the ternary domain. This is the case of the combinants of a form $f$ and its covariant of the same order $\varphi$, when, with $M$ an
\Folio{74}invariant of $f$, the two forms stand in the reciprocal relation:
\weq{I}{\left.\begin{aligned}
\delta f &= \varphi\\
\delta \varphi &= M\cdot f
\end{aligned}\right\}.}

I have already given an example of this in expounding Aronhold's process. The form $f=a_x^3$ has a covariant of the same order $Q=(ab)^2(cb)a_x c_x^2$, and we saw then that
\[
\begin{aligned}
\delta f &= Q\\
\delta Q &= -\frac{R}{2}\cdot f,
\end{aligned}
\]
where $R$ is the invariant $(\Delta,\Delta)^2$ of the form $f$. Similarly, in dealing with forms of the fourth order, we shall find in the form $f=a_x^4$ and its Hessian $H=(ab)^2a_x^2b_x^2$ two covariant forms standing in the same reciprocal relation, namely
\[
\begin{aligned}
\delta f &= H\\
\delta H &= \frac{i}{3}\cdot f,
\end{aligned}
\]
where $i$ denotes the invariant $(ab)^4$ of $f$.

If in such a case $f$ has an invariant or covariant $i$ such that $\delta i=0$, then the conditions before us, if not exactly the same, are at least analogous to those we originally assumed in defining a combinant. We accordingly ask the analogous question: How is the corresponding invariant $J$ of $f+\lambda\varphi$ related to the original $i$ of $f$?

In the first of the examples just given we already recognized the Hessian $\Delta$ of $f=a_x^3$ as a form for which $\delta\Delta=0$ (see no.~\XR{63}, II). But here we no longer have, as with combinants in the strict sense, $\Delta_{f+\lambda\varphi}=\Delta$; instead we obtain:
\[
\Delta_{f+\lambda\varphi} = \Delta + \lambda\,\delta\Delta + \lambda^2\delta^2\Delta,
\]
or, since $\delta\Delta=0$ and hence (see no.~\XR{62})
\[
\begin{aligned}
2\,\delta^2\Delta &= \delta(\delta\Delta) - \sum \frac{\partial\Delta}{\partial\overline a_k}\,\delta\overline\alpha_k\\
&= \frac{R}{2}\sum \frac{\partial\Delta}{\partial\overline a_k}\,\overline a_k = R\cdot\Delta,
\end{aligned}
\]
we get:
\weq{II}{\Delta_{f+\lambda\varphi} = \left(1 + \frac{R}{2}\,\lambda^2\right)\cdot\Delta.}

What has been obtained here in the special example can also be proved in general once the conditions stated above
\Folio{75}in (I) are satisfied, namely the equation:
\[
J_{f+\lambda\varphi} = u\cdot i,
\]
where $u$ is a function of the parameter $\lambda$ and of the invariants obtained from $M$ by repeated application of the delta process.

\Art{70}{70}{70. Proof of the relation Jf+λφ=u· i}\textit{Proof of the relation $J_{f+\lambda\varphi}=u\cdot i$.} We can prove in two ways this property which results from the conditions (I) in no.~\XR{69}. I shall first derive it directly by calculation. As we have already mentioned in no.~\XR{56} (I), we have:
\weq{I}{J_{f+\lambda\varphi} = i + \lambda\delta i + \lambda^2\delta^2 i + \cdots + \lambda^\nu \delta^\nu i,}
where for the coefficients the recurrence formula of no.~\XR{62} holds:\footnote{Translator's note: The numerator of the mixed derivative in the sum should be \ensuremath{\partial^{k-1}i}, since its denominator specifies \ensuremath{k-1} coefficient differentiations.}
\[
\delta^k i = \frac{(k-1)!}{k!}\,\delta(\delta^{k-1}i) - \frac{k-1}{k!}\sum \frac{\partial i}{\partial\overline a_{i_1}\partial\overline a_{i_2}\cdots\partial\overline a_{i_{k-1}}}\cdot \overline\alpha_{i_1}\overline\alpha_{i_2}\cdots \delta\overline\alpha_{i_{k-1}}.
\]

But since by hypothesis $\delta\varphi = M\cdot f$, and hence
\[
\delta\overline\alpha_{i_k} = M.\overline a_{i_k},
\]
we obtain:\footnote{Translator's note: The inner derivative in the first line below and the derivative in the second line each have numerator \ensuremath{\partial^{k-2}i}: they differentiate in the first \ensuremath{k-2} coefficient slots.}
\[
\begin{aligned}
\delta^k i &= \frac{1}{k}\,\delta(\delta^{k-1}i) - \frac{(k-1)M}{k!}\sum \overline\alpha_{i_1}\overline\alpha_{i_2}\cdots\overline\alpha_{i_{k-2}}\cdot \frac{\partial\left(\dfrac{\partial i}{\partial\overline a_{i_1}\partial\overline a_{i_2}\cdots\partial\overline a_{i_{k-2}}}\right)}{\partial\overline a_{i_{k-1}}}\cdot \overline a_{i_{k-1}}\\
&= \frac{1}{k}\,\delta(\delta^{k-1}i) - \frac{(\nu-k+2)\cdot(k-1)M}{k!}\sum \frac{\partial i}{\partial\overline a_{i_1}\partial\overline a_{i_2}\cdots\partial\overline a_{i_{k-2}}}\cdot \overline\alpha_{i_1}\overline\alpha_{i_2}\cdots\overline\alpha_{i_{k-2}}\\
&= \frac{1}{k}\,\delta(\delta^{k-1}i) - \frac{(\nu-k+2)(k-1)M\cdot(k-2)!}{k!}\,\delta^{k-2}i,
\end{aligned}
\]
or finally:
\weq{II}{\delta i^k = \frac{1}{k}\,\delta(\delta^{k-1}i) - \frac{\nu-k+2}{k}\,M\cdot\delta^{k-2}i.}
Giving the quantity $k$ in succession all the values $1, 2, 3\dots$, etc., we obtain:\footnote{Translator's note: The left-hand side of (II) should be \ensuremath{\delta^k i}, the coefficient of \ensuremath{\lambda^k} in (I). The recurrence starts at \ensuremath{k=2}; the first line of the list is the hypothesis.}
\[
\begin{aligned}
\delta i &= 0\\
\delta^2 i &= \frac{1}{2}\,\delta(\delta i) - \frac{\nu}{2}\,M\delta^0 i = -\frac{\nu}{2}\,M\cdot i\\
\delta^3 i &= \frac{1}{3}\,\delta(\delta^2 i) - \frac{\nu-1}{3}\,M\delta i = -\frac{\nu}{6}\,i\cdot \delta M\\
\delta^4 i &= \frac{1}{4}\,\delta(\delta^3 i) - \frac{\nu-2}{4}\,M\delta^2 i = -\frac{\nu}{24}\,i\cdot \delta^2 M + \frac{\nu(\nu-2)}{8}\,M^2\cdot i, \quad \text{etc.}
\end{aligned}
\]

One sees that the factor $i$ always occurs again on the right, precisely because $\delta i=0$. The coefficient of each power of $\lambda$ therefore contains this factor.\footnote{Translator's note: In the last line of the display, read \ensuremath{\delta^2 M} as \ensuremath{\delta(\delta M)}, not as a divided Taylor coefficient. The recurrence applies the derivation to the preceding coefficient, which contains \ensuremath{\delta M}.}

\Folio{76}Equation (I) can therefore indeed be brought to the form:
\[
J_{f+\lambda\varphi} = u\cdot i,
\]
where $u$ is a function of the quantities $\lambda$, $M$ and of the invariants into which $H$ passes under Aronhold's process.\footnote{Translator's note: Read \ensuremath{M} for \ensuremath{H} here. The recurrence gives the successive derivatives of the multiplier \ensuremath{M}, not those of the quartic Hessian from the earlier example.}

\Art{71}{71}{71. Second proof of this relation}\textit{Second proof of this relation.} The property $J_{f+\lambda\varphi}=u\cdot i$ also follows directly from the differential equation $\partial i=0$\footnote{Translator's note: Read \ensuremath{\delta i=0}, the differential equation being transformed in no.~\XR{72}.} by integration, provided we first put the equation in a suitable form. To this end, however, we must first ask ourselves: What becomes of the covariant $\varphi$ of $f$ when $f$ passes into $f+\lambda\varphi$, or in other words: What is $\varphi_{f+\lambda\varphi}$?

The answer to the question is again given by the identity
\weq{I}{\varphi_{f+\lambda\varphi} = \varphi + \lambda\delta\varphi + \lambda^2\delta^2\varphi + \cdots + \lambda^\varrho\delta^\varrho\varphi.}

The coefficients $\delta^k\varphi$ are obtained from the recurrence formula
\[
\delta^k\varphi = \frac{1}{k}\,\delta(\delta^{k-1}\varphi) - \frac{\varrho-k+2}{k}\,M\delta^{k-2}\varphi
\]
which I developed in no.~\XR{70}. If we replace $k$ in it by $2, 3, \dots \varrho$, then, since
\[
\delta\varphi = M.f,
\]
we obtain in succession:\footnote{Translator's note: As in no.~\XR{70}, the recurrence gives \ensuremath{\delta(\delta M)} where the display writes \ensuremath{\delta^2 M}. It differentiates the term containing \ensuremath{\delta M} in the preceding coefficient.}
\[
\begin{aligned}
\delta^2\varphi &= \frac{1}{2}\,f\cdot\delta M + \frac{1-\varrho}{2}\,M\cdot\varphi\\
\delta^3\varphi &= \frac{1}{6}\,f\cdot\{\delta^2 M + 3(1-\varrho)M^2\} + \frac{2-\varrho}{6}\,\delta M\cdot\varphi., \quad \text{etc.}
\end{aligned}
\]

It follows that each coefficient $\delta^k\varphi$ is a \gesperrt{linear} function of the two forms $f$ and $\varphi$, as might have been seen a priori, since by Aronhold's process $f$ is transformed into $\varphi$ and $\varphi$ into $f$. The above identity (I) can therefore be written in the form [see no.~\XR{64} (IV)]
\[
\varphi_{f+\lambda\varphi} = A\cdot f + B\cdot\varphi
\]
in which $A$ and $B$ are functions of the parameter $\lambda$, the invariant $M$, and the forms obtained from it by applying the delta process. If, then, $f$ is replaced by $f+\lambda\varphi$, under the hypotheses $\delta f=\varphi$, $\delta\varphi=M\cdot f$, the covariant $\varphi$ of $f$ passes into a form of the same pencil $f+\lambda\varphi$, and the same relation that a covariant or invariant $i$ of $f$ bears to the forms $f$ and $\varphi$ is borne also by $J$ to $f+\lambda\varphi$ and $\varphi_{f+\lambda\varphi}=Af+B\varphi$.

If, for the sake of homogeneity, we henceforth write in place of $f+\lambda\varphi$ the expression $\lambda_1 f+\lambda_2\varphi$, this form has the coefficients
\[
\overline a_k\lambda_1 + \overline\alpha_k\lambda_2;
\]
correspondingly, $\varphi_{\lambda_1 f+\lambda_2\varphi}$ has the coefficients:
\[
\overline a_k A + \overline\alpha_k B.
\]

\NextFolio{77}\Art{72}{72}{72. Transformation of the differential equation δ i=0}\textit{Transformation of the differential equation $\delta i=0$.} If now $i$ is either itself a rational combinant of $f$ and $\varphi$, or merely a covariant rational in the coefficients of $f$ with the property that $\delta i=0$ (as in the example in no.~\XR{69}, for the form $\Delta$), then the corresponding form $J$ of $\lambda_1 f+\lambda_2\varphi$ also satisfies the differential equation
\[
\overline{\partial} J=0,
\]
provided that the process $\overline{\partial} J$ is likewise carried out in the corresponding form:
\[
\overline{\partial} J=\frac{\partial J}{\partial(\lambda_1\bar a_0+\lambda_2\bar \alpha_0)}\cdot(A\bar a_0+B\bar \alpha_0)+\frac{\partial J}{\partial(\lambda_1\bar a_1+\lambda_2\bar \alpha_1)}\cdot(A\bar a_1+B\bar \alpha_1)+\cdots
\]
If one writes the right-hand side of this equation in the form:
\[
\begin{aligned}
&A\left\{\frac{\partial J}{\partial(\lambda_1\bar a_0+\lambda_2\bar \alpha_0)}\cdot\bar a_0+\frac{\partial J}{\partial(\lambda_1\bar a_1+\lambda_2\bar \alpha_2)}\cdot\bar a_1+\cdots\right\}+\\
&B\left\{\frac{\partial J}{\partial(\lambda_1\bar a_0+\lambda_2\bar \alpha_0)}\cdot\bar \alpha_0+\frac{\partial J}{\partial(\lambda_1\bar a_1+\lambda_2\bar \alpha_1)}\cdot\bar \alpha_1+\cdots\right\},
\end{aligned}
\]
one recognizes the factors of $A$ and $B$ as the partial derivatives $\dfrac{\partial J}{\partial\lambda_1}$, $\dfrac{\partial J}{\partial\lambda_2}$.\footnote{Translator's note: In the second denominator in the braces multiplying \ensuremath{A}, the term \ensuremath{\lambda_2\bar \alpha_2} should be \ensuremath{\lambda_2\bar \alpha_1}. Both braces differentiate with respect to the same coefficient in the slot of index 1.} The differential equation $\overline{\partial J}=0$ can therefore also be written as
\weq{II}{A\frac{\partial J}{\partial\lambda_1}+B\frac{\partial J}{\partial\lambda_2}=0}
Aronhold had already recognized this differential equation as the one satisfied by the combinants of two forms $f$ and $\varphi$ when $\varphi$ is a covariant of $f$. That was why Gordan called the delta process \gesperrt{Aronhold's process}. From this equation we can now derive directly the combinant property
\[
J=u\cdot i
\]

\Art{73}{73}{73. Proofs of their combinant property Jf+λφ = u i}For if $g$ is any particular solution of this equation
\[
A\frac{\partial\psi}{\partial\lambda_1}+B\frac{\partial\psi}{\partial\lambda_2}=0,
\]
then, according to the theory of differential equations, the general solution $J$ must be an integral function
\[
J=F(g)
\]
of this particular solution $g$.

To find such a solution $g$, we start from any combinant of $f$ and $\varphi$, say the Jacobian $\vartheta=(f,\varphi)$. We then have
\[
\begin{aligned}
\vartheta_{\lambda_1 f+\lambda_2\varphi}&=(\lambda_1 f+\lambda_2\varphi,\ Af+B\varphi)\\
&=(f,\varphi)\cdot\{\lambda_1 B-\lambda_2 A\}.
\end{aligned}
\]

\Folio{78}The form $\vartheta_{\lambda_1 f+\lambda_2\varphi}$ is homogeneous in $\lambda_1$ and $\lambda_2$. The form $\lambda_1 B-\lambda_2 A$ is therefore homogeneous as well, while $(f,\varphi)$ is entirely independent of these parameters; and since $\vartheta_{\lambda_1 f+\lambda_2\varphi}$ as a combinant satisfies the above differential equation, the particular form
\[
g=\lambda_1 B-\lambda_2 A.
\]
satisfies it as well.

By Euler's theorem, we have here:\footnote{Translator's note: The divisor in each displayed derivative is the order of homogeneity of \ensuremath{g} in the parameters. With \ensuremath{\varrho} as in no.~\XR{71} (I), it should be \ensuremath{\varrho+1}, not \ensuremath{\varrho}: the first argument of the Jacobian contributes one degree in the parameters in addition to the \ensuremath{\varrho} from the second.}
\[
\begin{aligned}
A&=-g_2=-\frac{1}{\varrho}\,\frac{\partial g}{\partial\lambda_2},\\
B&=\ \ g_1=\ \ \ \frac{1}{\varrho}\,\frac{\partial g}{\partial\lambda_1}.
\end{aligned}
\]
Now $J$ is always homogeneous in $\lambda_1$ and $\lambda_2$; hence in the equation
\[
J=F(g)
\]
the right-hand side must also be homogeneous, i.e. $F$ must reduce to a power of the particular solution $g$. We therefore have
\[
J=g^\mu\cdot\mathrm{Const.}
\]

To determine the constant, we put $\lambda_1=1$, $\lambda_2=0$; then $J$ passes into $i$, and because $\vartheta_{\lambda_1 f+\lambda_2\varphi}$ passes into $\vartheta$, $g$ passes into 1 as well. Thus
\[
i=1^\mu\cdot\mathrm{Const.}
\]
and consequently:
\[
J=g^\mu\cdot i,
\]
as was to be shown. [See the example in no.~\XR{69} (II).]

\SecMark{Binary forms with two or more sets of cogredient variables. (Process of series expansion.)}\GSec{7}{Binary forms with two or more sets of cogredient variables. (Process of series expansion.)}

\Art{74}{74}{74. Symbolic representation of these forms}\textit{Symbolic representation of these forms.} We have hitherto confined ourselves in general to the investigation of forms with a single set of variables $x_1$ and $x_2$. The simple polars of these forms, however, already led us to forms with two sets of variables $x_1x_2$, $y_1y_2$, while the mixed polars brought even forms with more than two sets of cogredient variables within the scope of our inquiry. In view of the importance of these forms for the whole of invariant theory, it now becomes necessary to examine them in detail and in particular to establish their chief property: that all covariants and invariants of forms with several sets of cogredient variables can be represented in terms of the covariants and invariants of forms with only one set of variables. This holds even when the variables $x$ and $y$ are not directly cogredient but are related in an arbitrary way; for then there exist linear
\Folio{79}functions $z$ of the $y$ which are cogredient with the variables $x$. Here, however, we confine ourselves to cogredient variables $x$ and $y$.

Let the form $F=F(x;y)$ be a rational integral and homogeneous function of the two cogredient sets of variables $x$ and $y$, homogeneous in $x$ of order $m$ and in $y$ of order $n$. Apart from a coefficient, each term of this function has the form
\weq{1}{x_1^{m-k}x_2^k\cdot y_1^{n-\lambda}y_2^\lambda.}
The number of terms is $(n+1)(m+1)$, since each of the $(n+1)$ terms of a general function of the $m^{\text{th}}$ order in $x$ can be multiplied by a different function of the $n^{\text{th}}$ order in $y$.\footnote{Translator's note: The second occurrence of \ensuremath{n+1} in this sentence should be \ensuremath{m+1}. In (1) the exponent of \ensuremath{x_2} runs from 0 to \ensuremath{m}, and the exponent of \ensuremath{y_2} from 0 to \ensuremath{n}; the total count as printed is correct.}

To represent such a form symbolically, one also needs \gesperrt{two sets} of coefficients, one to characterize a term with respect to the factors $x$, the other to characterize it with respect to the factors $y$. We shall accordingly choose as the symbolic coefficient of the term (1) the expression
\weq{2}{r_1^{m-k}r_2^k\cdot s_1^{n-\lambda}s_2^\lambda.}

The symbols $r$ and $s$ belong inseparably together, and the entire coefficient has non-symbolic meaning only when the sum of the exponents of $r_1$ and $r_2$ is $m$, and that of $s_1$ and $s_2$ is $n$. We shall represent a power of such a coefficient by a product of expressions (2), in which each set of factors belonging together is distinguished from the others by superscripts. Thus the third power of the coefficient (2) is represented by:\footnote{Translator's note: In the third factor read \ensuremath{s_1^{(3)n-\lambda}} for \ensuremath{s_1^{(2)n-\lambda}}. The four symbols of each factor must all have the same copy index.}
\[
r_1^{(1)m-k}r_2^{(1)k}s_1^{(1)n-\lambda}s_2^{(1)\lambda}\cdot r_1^{(2)m-k}r_2^{(2)k}s_1^{(2)n-\lambda}s_2^{(2)\lambda}\cdot r_1^{(3)m-k}r_2^{(3)k}s_1^{(2)n-\lambda}s_2^{(3)\lambda}.
\]

Multiplying the expressions (1) and (2) together, then supplying them with the product of the binomial coefficients
\weq{3}{\binom{m}{k}\binom{n}{\lambda}}
and summing all the terms which arise from this one by giving the quantities $k$ and $\lambda$ all their admissible values, one obtains the symbolic representation
\[
F=(r_1x_1+r_2x_2)^m(s_1y_1+s_2y_2)^n=r_x^m s_y^n
\]
of a form $F$ with two sets of cogredient variables. Thus only the combination of $r$ and $s$ has an actual meaning in this representation, although the case in which $F$ splits into the two actual factors $r_x^m$ and $s_y^n$ need not be excluded.

\NextFolio{80}\Art{75}{75}{75. The elementary covariants of F}\textit{The \Example{20}elementary covariants of $F$.} Our task is now to investigate the covariants of such a function with two sets of variables. They certainly include the symbolic products formed:

$\alpha$) from the factors of the first kind:
\[
r_x,\ r_x^{(1)},\ \dots,\ s_x,\ s_x^{(1)},\ \dots;\quad r_y,\ r_y^{(1)},\ \dots,\ s_y,\ s_y^{(1)},
\]

$\beta$) from the bracket factors:
\[
(rs),\ (r^{(1)}r),\ (rs^{(1)}),\ (ss^{(1)}),\ \dots
\]
If the symbolic product is to have non-symbolic meaning, the symbols $r^{(i)}$ must occur in $m$ factors and the symbols $s^{(i)}$ in $n$ factors.

The \gesperrt{simplest} of these covariants are represented by those symbolic products that contain only a single pair of symbols, i.e. those whose coefficients are \gesperrt{linear} functions of the coefficients of the ground form. This case did not occur for forms with only one set of variables, since the simplest covariants there were the transvectants $(ab)^k a_x^{m-k}b_x^{n-k}$, which are already of degree 2 in the coefficients.

A covariant of $F$ of this kind is represented by the product:
\weq{4}{(rs)^\lambda r_x^g r_y^h s_x^k s_y^l,}
where
\[
\begin{aligned}
\lambda+g+h&=m\\
\lambda+k+l&=n
\end{aligned}
\]
Among these covariants the simplest in turn are those in which $k=l=0$, i.e. those containing only a single set of variables.\footnote{Translator's note: The condition should be \ensuremath{h=l=0}. In (4) the exponents of the two factors involving \ensuremath{y} are \ensuremath{h} and \ensuremath{l}; setting these to zero leaves precisely the displayed symbol for the elementary covariant.} Their symbol is:
\[
E=(rs)^\lambda r_x^{m-\lambda}s_x^{n-\lambda}=(\overline{rs})^\lambda.
\]

We shall call them hereafter: \gesperrt{elementary covariants} of the form $F$. Every form $F$ has $n+1$ such elementary covariants if $n$ is the smaller of the two exponents $m$ and $n$, namely the $n$ forms:\footnote{Translator's note: Read \ensuremath{n+1} forms: the displayed list runs from exponent 0 through exponent \ensuremath{n}, inclusive.}
\[
\begin{aligned}
(\overline{rs})^0&=r_x^m s_x^n\\
(\overline{rs})^1&=(rs)\,r_x^{m-1}s_x^{n-1}\\
(\overline{rs})^2&=(rs)^2\,r_x^{m-2}s_x^{n-2}\\
&\ \cdots\cdots\cdots\cdots\\
(\overline{rs})^n&=(rs)^n\,r_x^{m-n}.
\end{aligned}
\]
They arise by convolution from the two factors $r_x^m$ and $s_x^n$.

\NextFolio{81}\Art{76}{76}{76. Relation of the original form to its elementary covariants}\textit{Relation of the original form to its elementary covariants.} These last-mentioned forms bear this name because they play the most important part among all the covariants of $F$. The following theorem holds:
\begin{quote}
``\gesperrt{The form} $F$ \gesperrt{is a simultaneous covariant of its elementary covariants}.''
\end{quote}

All the invariant forms of $F$ are thereby reduced to the simultaneous forms of these elementary covariants. Since the latter contain only one set of variables, the theory of a form with several sets of cogredient variables agrees with that of simultaneous forms in a single set of variables.

We prove the theorem in a more general form by showing that every product
\[ P = (rs)^\lambda r_x^{m-\lambda} s_y^{n-\lambda}, \quad \lambda = 0, 1, 2, \cdots n, \]
which arises from no.~\XR{75} (4) for $r=k=0$,\footnote{Translator's note: Read \ensuremath{h=k=0}, the exponents of \ensuremath{r_y} and \ensuremath{s_x} in (4).} is a \gesperrt{linear function} of the products of powers of $(xy)$ with polars of the elementary covariants $E$. The form $F = r_x^m s_y^n$ is then the first of these products $P$, for $\lambda = 0$. Each product of $(xy)^\nu$ with such a polar of the elementary covariant $E$,
\[ E_{y^\mu}(xy)^\nu = (\overline{rs})_{y^\mu}^\lambda (xy)^\nu \]
must agree in order in $x$ and $y$ with $F$ if $F$ is to be represented in the stated way, i.e. we must have:
\[ m+n-2\lambda-\mu+\nu = m \]
and further
\[ \mu+\nu = n. \]

If the form $P$ is then a linear function of these forms $(xy)^\nu E_{y^\mu}$, it is thereby also a simultaneous covariant of them.

\Art{77}{77}{77. Proof that F is a linear function of the polars Ey\^{}μ}\textit{Proof that $F$ is a linear function of the polars $E_{y^\mu}$.} We shall first prove the fundamental theorem stated in the preceding paragraph without calculation, proceeding at each step just as in the theory of polars.

We may regard the form
\[ P = (rs)^\lambda r_x^{m-\lambda} s_y^{n-\lambda} \]
as a term of the $(n-\lambda)^{\text{th}}$ polar of the elementary covariant
\[ E = (\overline{rs})^\lambda = (rs)^\lambda r_x^{m-\lambda} s_x^{n-\lambda}. \]

By the theorems of the theory of polars, $P$ can then be expressed as
\Folio{82}the polar of the elementary covariant $E$ plus a sum of terms of the form
\[ G = (xy)(rs)^{\lambda+1} r_x^g r_y^h s_x^k s_y^l. \]

Besides the factor $(xy)$, these terms contain one more bracket factor $(rs)$ than the covariant $E = (\overline{rs})^\lambda$. They may therefore be regarded as terms of a polar of
\[ E_1 = (rs)^{\lambda+1} r_x^{m-\lambda-1} s_x^{n-\lambda-1} \]
and indeed of a polar of lower order than the one just considered. All these terms can again be expressed as the polar of the elementary covariant $E_1$ plus a sum of still simpler products, which in turn have an additional factor $(xy)$ and an additional factor $(rs)$. This procedure can be continued until we reach the zeroth polar of the $(n+1)^{\text{st}}$ elementary covariant, which is the desired result. The form $P$ is then expressed as a linear function of the polars of its elementary covariants, proceeding in ascending powers of $(xy)$.

In some investigations it is desirable to replace one of the polars $E_{y^\mu}$ in this series in turn by one of its terms and lower polars. The outward form of the series remains unchanged, since the lower polars can be combined with those already present; only the numerical coefficients of the series are expressed differently.

This expansion was independent of the value of $\lambda$; it therefore holds also for $\lambda = 0$, i.e. for the form
\[ F = r_x^m s_y^n. \]
It remains only to determine independently the coefficients of the individual terms for this simplest form with two sets of variables.

\Art{78}{78}{78. The series expansion of F is unique}\textit{The \Example{73}series expansion of $F$ is unique.} Before proceeding to calculate the coefficients, however, we shall show that $F$ can be expanded in such a series in only one way. For if there were two expansions of $F$ which did not agree,
\[ F = \sum C'_\mu \cdot E_{y^\mu} \cdot (xy)^\nu \]
and
\[ F = \sum C''_\mu \cdot E_{y^\mu} \cdot (xy)^\nu, \]
their difference would give an expansion of zero:
\[ 0 = \sum (C'_\mu - C''_\mu)\, E_{y^\mu} . (xy)^\nu. \]

\Folio{83}Suppose now that $C'_{\mu_i} - C''_{\mu_i}$ is the first nonvanishing difference in this expansion. After dividing the expansion by the lowest power of $(xy)$, we may set $x=y$ in it. Then, on account of the factor $(xy)$, all terms except the first vanish. We should therefore have
\[ 0 = C'_{\mu_i} - C''_{\mu_i}, \ \text{or} \ C'_{\mu_i} = C''_{\mu_i}. \]

Thus the two expansions cannot differ.

\Art{79}{79}{79. Effect of the Ω process on a product φ · ψ of two forms}\textit{Effect of the $\Omega$ process on a product $\varphi \cdot \psi$ of two forms.} To determine the coefficients $C_\mu$ of the expansion, we must first establish an auxiliary formula which shows how the product $\varphi \cdot \psi$ of two forms with two sets of cogredient variables is altered by the Omega process.

We have:
\[ \begin{aligned} \dfrac{\partial(\varphi\cdot\psi)}{\partial x_1} &= \varphi\,\dfrac{\partial\psi}{\partial x_1} + \psi\,\dfrac{\partial\varphi}{\partial x_1} \\ \dfrac{\partial(\varphi\cdot\psi)}{\partial x_2} &= \varphi\,\dfrac{\partial\psi}{\partial x_2} + \psi\,\dfrac{\partial\varphi}{\partial x_2}, \end{aligned} \]
and hence:\footnote{Translator's note: The second term on the right of (2) should read \ensuremath{\frac{\partial\varphi}{\partial y_1}\frac{\partial\psi}{\partial x_2}}. It comes from differentiating the factor \ensuremath{\varphi} in \ensuremath{\varphi\,\frac{\partial\psi}{\partial x_2}} with respect to \ensuremath{y_1}.}
\begin{gather*}
\dfrac{\partial^2(\varphi\cdot\psi)}{\partial x_1\partial y_2} = \varphi\,\dfrac{\partial^2\psi}{\partial x_1\partial y_2} + \dfrac{\partial\varphi}{\partial y_2}\dfrac{\partial\psi}{\partial x_1} + \dfrac{\partial\psi}{\partial y_2}\dfrac{\partial\varphi}{\partial x_1} + \psi\,\dfrac{\partial^2\varphi}{\partial x_1\partial y_2} \tag{1}\\
\dfrac{\partial^2(\varphi\cdot\psi)}{\partial x_2\partial y_1} = \varphi\,\dfrac{\partial^2\psi}{\partial x_2\partial y_1} + \dfrac{\partial\varphi}{\partial y_2}\dfrac{\partial\psi}{\partial x_1} + \dfrac{\partial\psi}{\partial y_1}\dfrac{\partial\varphi}{\partial x_2} + \psi\,\dfrac{\partial^2\varphi}{\partial x_2\partial y_1}. \tag{2}
\end{gather*}

If we put, for brevity,
\[ \dfrac{\partial\varphi}{\partial y_2}\dfrac{\partial\psi}{\partial x_1} - \dfrac{\partial\varphi}{\partial y_1}\dfrac{\partial\psi}{\partial x_2} = (\varphi\overset{\smile}{,}\psi), \quad \dfrac{\partial\psi}{\partial y_2}\dfrac{\partial\varphi}{\partial x_1} - \dfrac{\partial\psi}{\partial y_1}\dfrac{\partial\varphi}{\partial x_2} = (\psi\overset{\smile}{,}\varphi), \]
then, if $\varrho$ and $\mu$ denote the orders in $x$ of $\varphi$ and $\psi$, respectively, and $\sigma$ and $\nu$ the orders in $y$ of $\varphi$ and $\psi$, respectively, we obtain from (1) and (2) by subtraction:
\weq{I}{(\varrho+\mu)(\sigma+\nu)\Omega(\varphi\cdot\psi) = \mu\cdot\nu\cdot\varphi\,\Omega(\psi) + (\varphi\overset{\smile}{,}\psi) + \varrho\cdot\sigma\cdot\psi\,\Omega(\varphi) + (\psi\overset{\smile}{,}\varphi).}

If, in particular, $\psi = (xy)^\lambda$, we have
\[ \lambda^2\Omega(xy)^\lambda = 2\lambda(xy)^{\lambda-1} + \lambda(\lambda-1)(xy)^{\lambda-1} = \lambda(\lambda+1)(xy)^{\lambda-1}, \]
and further
\[
\begin{aligned}
(\varphi\overset{\smile}{,}(xy)^\lambda) &= \dfrac{\partial\varphi}{\partial y_2}\lambda(xy)^{\lambda-1}y_2 + \dfrac{\partial\varphi}{\partial y_1}\lambda(xy)^{\lambda-1}y_1\\
((xy)^\lambda\overset{\smile}{,}\varphi) &= \lambda(xy)^{\lambda-1}x_1\dfrac{\partial\varphi}{\partial x_1} + \lambda(xy)^{\lambda-1}x_2\dfrac{\partial\varphi}{\partial x_2},
\end{aligned}
\]
hence, by Euler's theorem:
\[ (\varphi\overset{\smile}{,}\psi) + (\psi\overset{\smile}{,}\varphi) = \lambda(\varrho+\sigma)(xy)^{\lambda-1}\varphi. \]

Thus from equation (I), for $\psi = (xy)^\lambda$, we obtain:
\weq{II}{(\varrho+\lambda)(\sigma+\lambda)\Omega(\varphi\cdot(xy)^\lambda) = \varrho\cdot\sigma\cdot(xy)^\lambda\Omega(\varphi) + \lambda(\varrho+\sigma+\lambda+1)(xy)^{\lambda-1}\cdot\varphi.}

\NextFolio{84}\Art{80}{80}{80. Calculation of the coefficients Cμ}\textit{Calculation of the coefficients $C_\mu$.} We now use the formula just obtained to determine the coefficients of the series
\weq{III}{(rs)^\lambda r_x^{m-\lambda} s_y^{n-\lambda} = \sum C_{\lambda,k} (\overline{rs})_{y^{n-k}}^k (xy)^{k-\lambda}, \quad k \geqq \lambda}
We have already shown in nos.~\XR{76} and \XR{77} that the individual terms on the right must have the form given here. Their order in $y$ is
\[ n-k+k-\lambda = n-\lambda, \]
and their order in $x$ is
\[ m+n-2k-(n-k)+k-\lambda = m-\lambda, \]
as is also required by the left-hand side of relation (III).

First, for $\lambda=k$, we obtain the initial coefficient $C_{k,k}$ by setting $x=y$. The left-hand side then becomes the elementary covariant
\weq{1}{E = (\overline{rs})^\lambda = (rs)^\lambda r_x^{m-\lambda} s_x^{n-\lambda}}
while the right-hand side reduces to its first term
\weq{2}{C_{k,k}\left[(\overline{rs})_{y^{n-\lambda}}^\lambda\right]_{y=x} = C_{k,k}(\overline{rs})^\lambda}
By comparing (1) with (2) we obtain
\[ C_{k,k} = 1. \]

To find the remaining coefficients, we apply the $\Omega$ process to both sides of relation (III), which is always permissible because the relation is an identity. Formula (II) of no.~\XR{79} facilitates the calculation. In it we need only replace $\varphi$ by the polar $(\overline{rs})_{y^{n-k}}^k$, and $\lambda$ by the exponent $k-\lambda$; likewise we must replace its order $\varrho$ in $x$ by $m-\lambda$, and its order $\sigma$ in $y$ by $n-\lambda$.\footnote{Translator's note: The values to substitute for \ensuremath{\varrho} and \ensuremath{\sigma} in (II) are \ensuremath{m-k} and \ensuremath{n-k}, the orders of the polar alone. The printed values are the orders of the entire term, after multiplication by \ensuremath{(xy)^{k-\lambda}}.}

But the $\Omega$ process applied to a polar gives zero (cf. no.~\XR{19}). Only the terms arising from the second term of formula (II) therefore remain under the summation sign on the right, namely:
\[ (k-\lambda)(m+n-k-\lambda+1)(xy)^{k-\lambda-1}\cdot(\overline{rs})_{y^{n-k}}^k. \]

Now if we take into account that, by no.~\XR{20} (I),
\[ (m-\lambda)(n-\lambda)\Omega\!\left((rs)^\lambda r_x^{m-\lambda} s_y^{n-\lambda}\right) = (m-\lambda)(n-\lambda)(rs)^{\lambda+1} r_x^{m-\lambda-1} s_y^{n-\lambda-1}, \]
the $\Omega$ process applied to series (III) gives
\weq{IV}{\begin{aligned}
&(m-\lambda)(n-\lambda)(rs)^{\lambda+1} r_x^{m-\lambda-1} s_y^{n-\lambda-1}\\
&\quad= \sum C_{\lambda,k}(k-\lambda)(m+n-k-\lambda+1)(xy)^{k-\lambda-1}(\overline{rs})_{y^{n-k}}^k.\end{aligned}}

\Folio{85}On the other hand, if in relation (III) we replace
\[
\lambda \text{ by } \lambda + 1,
\]
we obtain a second expansion for the left-hand side of relation (IV):\footnote{Translator's note: In (V), \ensuremath{\sum_{\lambda+1,\,k}} should read \ensuremath{\sum C_{\lambda+1,\,k}}. Replacing \ensuremath{\lambda} by \ensuremath{\lambda+1} in (III) changes the first index of the coefficient but does not remove the coefficient.}
\weq{V}{(rs)^{\lambda+1} r_x^{m-\lambda-1} s_y^{n-\lambda-1} = \sum_{\lambda+1,\,k} (\overline{rs})^k_{y^{n-k}} (xy)^{k-\lambda-1}.}
If we multiply this expansion by $(m-\lambda)(n-\lambda)$ and compare (IV) with (V), we obtain the recurrence relation for the coefficients
\weq{VI}{(m-\lambda)(n-\lambda)\,C_{\lambda+1,\,k}=C_{\lambda,\,k}(k-\lambda)(m+n-k-\lambda+1),}
where
\[
C_{k,\,k}=1.
\]

\Art{81}{81}{81. Series expansion of F in powers of (xy)}This gives us a means of calculating the coefficients one by one. If we put $k-\lambda=\varrho$, and hence $\lambda=k-\varrho$, the substitutions
\[
\varrho=1,\ \varrho=2,\ \dots\ \varrho=\varrho
\]
in the formula
\[
(m-k+\varrho)(n-k+\varrho)\,C_{k+1-\varrho,\,k}=C_{k-\varrho,\,k}(m+n-2k+\varrho+1)\,\varrho
\]
give the following equations in succession:\footnote{Translator's note: In the third line, \ensuremath{C_{\lambda-3,\,k}} should read \ensuremath{C_{k-3,\,k}}. The first index on the right is \ensuremath{k-\varrho}, and this line is the substitution \ensuremath{\varrho=3}.}
\[
\begin{aligned}
(m-k+1)(n-k+1)\cdot 1 &= C_{k-1,\,k}(m+n-2k+2)\\
(m-k+2)(n-k+2)\,C_{k-1,\,k} &= C_{k-2,\,k}(m+n-2k+3)\cdot 2\\
(m-k+3)(n-k+3)\,C_{k-2,\,k} &= C_{\lambda-3,\,k}(m+n-2k+4)\cdot 3\\
\cdots\cdots\cdots\cdots &\cdots\cdots\cdots\cdots\\
\cdots\cdots\cdots\cdots &\cdots\cdots\cdots\cdots\\
(m-k+\varrho)(n-k+\varrho)\,C_{k-\varrho+1,\,k} &= C_{k-\varrho,\,k}(m+n-2k+\varrho+1)\,\varrho.
\end{aligned}
\]

Multiplying these equations together, we obtain:
\[
\begin{aligned}
&(m-k+1)(m-k+2)\cdots(m-k+\varrho)(n-k+1)(n-k+2)\cdots(n-k+\varrho)\\
&= C_{k-\varrho,\,k}\cdot \varrho!\,(m+n-2k+2)(m+n-2k+3)\cdots(m+n-2k+\varrho+1),
\end{aligned}
\]
or:
\weq{1}{\frac{(m-k+\varrho)!}{(m-k)!}\cdot\frac{(n-k+\varrho)!}{(n-k)!}=C_{k-\varrho,\,k}\cdot \varrho!\,\frac{(m+n-2k+\varrho+1)!}{(m+n-2k+1)!}.}

But we have:
\[
\frac{(m-k+\varrho)!}{(m-k)!}=\binom{m-k+\varrho}{\varrho}\cdot \varrho\,!
\]
and analogous relations hold for the other two quotients. If, then, in (1) we substitute these values for the respective quotients, we obtain, after division by $(\varrho!)^2$:
\weq{VII}{\binom{m-k+\varrho}{\varrho}\binom{n-k+\varrho}{\varrho}=C_{k-\varrho,\,k}\binom{m+n-2k+\varrho+1}{\varrho}.}

We need formula (VII) not in this generality, but only for the series expansion of
\[
F=r_x^m s_y^n,
\]
\Folio{86}that is, for the case
\[
\lambda=0,\ \text{i.e.}\ k=\varrho.
\]
We then obtain:
\[
\binom{m}{k}\binom{n}{k}=C_{0,\,k}\binom{m+n-k+1}{k},
\]
and hence:
\[
F=r_x^m s_y^n=\sum C_{0,\,k}(\overline{rs})^k_{y^{n-k}}(xy)^k,
\]
or
\weq{VIII}{r_y^m s_y^n=\sum \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n-k+1}{k}}\,(\overline{rs})^k_{y^{n-k}}(xy)^k.}

This expansion\footnote{Translator's note: The left-hand side of (VIII) should read \ensuremath{r_x^m s_y^n}, the form obtained by setting \ensuremath{\lambda=0} in (III), as in the preceding display.} was discovered simultaneously by Clebsch and Gordan, and we have given it here by the method followed by Clebsch. It thus proves the following:
\begin{quote}
``Every form with two sets of cogredient variables is a simultaneous covariant of its elementary covariants, and thus of forms with only one set of variables.''
\end{quote}

\Art{82}{82}{82. Example of the Clebsch–Gordan series expansion}\textit{Example of the Clebsch--Gordan series expansion.} We shall expand the form
\[
F=r_x^2 s_y
\]
in a series and verify by a simple calculation that the expansion is identical with the original form. We have:
\[
F=r_x^2 s_y=\sum \frac{\binom{2}{k}\binom{1}{k}}{\binom{4-k}{k}}\,(\overline{rs})^k_{y^{n-k}}(xy)^k,
\]
or
\[
r_x^2 s_y=(\overline{rs})^0_y+\frac{2}{3}(\overline{rs})^1(xy).
\]
Thus:
\[
\begin{aligned}
F&=\frac{1}{3}\left\{r_x^2 s_y+2r_x s_x r_y\right\}+\frac{2}{3}(rs)r_x(xy)\\
&=\frac{1}{3}F+\frac{2}{3}r_x\left\{s_x r_y+(rs)(xy)\right\}.
\end{aligned}
\]

But we have:
\[
(rs)(xy)=r_x s_y - s_x r_y.
\]
Hence:
\[
\begin{aligned}
F&=\frac{1}{3}F+\frac{2}{3}r_x\left\{s_x r_y+r_x s_y-s_x r_y\right\}\\
&=\frac{1}{3}F+\frac{2}{3}r_x^2 s_y=F.
\end{aligned}
\]

\Folio{87}\textit{Further examples.} When the forms are linear in $y$, we have for $F$
\[
\begin{aligned}
r_x s_y&=(\overline{rs})^0_y+\frac{1}{2}(\overline{rs})^1(xy)\\
r_x^2 s_y&=(\overline{rs})^0_y+\frac{2}{3}(\overline{rs})^1(xy)\\
r_x^m s_y&=(\overline{rs})^0_y+\frac{m}{m+1}(\overline{rs})^1(xy).
\end{aligned}
\]
Similarly, when the forms are quadratic in $y$, we obtain for $F$
\[
\begin{aligned}
r_x^2 s_y^2&=(\overline{rs})^0_{y^2}+(\overline{rs})^1_y(xy)+\frac{1}{3}(\overline{rs})^2(xy)^2\\
r_x^4 s_y^2&=(\overline{rs})^0_{y^2}+\frac{4}{3}(\overline{rs})^1_y(xy)+\frac{3}{5}(\overline{rs})^2(xy)^2\\
r_x^m s_y^2&=(\overline{rs})^0_{y^2}+\frac{2m}{m+2}(\overline{rs})^1_y(xy)+\frac{m-1}{m+1}(\overline{rs})^2(xy)^2.
\end{aligned}
\]
Finally, if we expand a form quartic in $y$, say $r_x^4 s_y^4$, we obtain:
\[
r_x^4 s_y^4=(\overline{rs})^0_{y^4}+2(\overline{rs})^1_{y^3}(xy)+\frac{12}{7}(\overline{rs})^2_{y^2}(xy)^2+\frac{4}{5}(\overline{rs})^3_y(xy)^3+\frac{1}{5}(\overline{rs})^4(xy)^4.
\]

\Art{83}{83}{83. Generalization of the series expansion}\textit{Generalization of the series expansion.} We may extend the series expansion just obtained to somewhat more complicated forms. The first forms $F$ to consider are represented by the symbolic product:\footnote{Translator's note: The exponent on \ensuremath{s_y} in this display should be \ensuremath{n}, as in the next display and in (IX). Here \ensuremath{m} is used for the total number of factors belonging to \ensuremath{r}, with \ensuremath{\lambda=m-\varrho}.}
\[
r_x^\lambda s_y^m r_y^\varrho=F.
\]
To obtain the series for this form, we need only differentiate formula (VIII) $\varrho$ times with respect to $x$ and replace the increments by $y$; we then obtain:
\[
\begin{aligned}
&m(m-1)(m-2)\dots(m-\varrho+1)\,r_x^{m-\varrho}s_y^n r_y^\varrho\\
&\quad=\sum \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n-k+1}{k}}(m-k)(m-k+1)\dots(m-k-\varrho+1)(xy)^k(\overline{rs})^k_{y^{n-k+\varrho}}.
\end{aligned}
\]
Here $\varrho$ must be less than $(m-k)$.\footnote{Translator's note: In the preceding display the second factor of the product beginning with \ensuremath{m-k} should be \ensuremath{m-k-1}, not \ensuremath{m-k+1}. Differentiation in the direction of \ensuremath{y} leaves the bracket unchanged and lowers the polar's order in \ensuremath{x} by one at each step. The case \ensuremath{\varrho=m-k} is also allowed: it uses the last remaining factor in \ensuremath{x}. Larger values give zero for that term.}
After dividing the equation by the coefficient on the left, we obtain
\weq{1}{\begin{aligned}
r_x^{m-\varrho} s_y^n r_y^\varrho&=\sum \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n-k+1}{k}}\cdot\frac{(m-k)\dots(m-k-\varrho+1)}{m(m-1)\dots(m-\varrho+1)}\\
&\quad\cdot(xy)^k(\overline{rs})^k_{y^{n-k+\varrho}}.
\end{aligned}}
But we have
\[
\begin{aligned}
\binom{m}{k}\cdot\frac{(m-k)\dots(m-k-\varrho+1)}{m(m-1)\dots(m-\varrho+1)}&=\frac{m(m-1)\dots(m-\varrho+1)(m-\varrho)\dots(m-\varrho-k+1)}{m(m-1)\dots(m-\varrho+1)\,.\,1\,.\,2\,.\,3\,.\,.\,k}\\
&=\binom{m-\varrho}{k}.
\end{aligned}
\]
\Folio{88}If, then, we put $m-\varrho=\lambda$, (1) becomes:
\weq{IX}{r_x^\lambda s_y^n r_y^\varrho=\sum \frac{\binom{\lambda}{k}\binom{n}{k}}{\binom{\lambda+\varrho+n-k+1}{k}}\cdot(\overline{rs})^k_{y^{n-k+\varrho}}(xy)^k.}

\Art{84}{84}{84. F is a product of four or more factors}\textit{$F$ is a product of four or more factors.} Thus, while the coefficients of the series expansion of a binary form $F$ with two sets of variables can still be given in general when $F$ is represented by three factors, this is no longer possible when the number of factors exceeds three. The figurate numbers no longer suffice to establish a general rule for the coefficients. The series must then be calculated in each particular case. In the case of four factors we may proceed, for example, as follows. Let
\[
F=r_x^\lambda r_y^\varrho s_y^\sigma s_x^\mu
\]
and let $\mu$ be the least of the exponents. If we raise the identity
\[
r_y s_x=\{r_x s_y-(rs)(xy)\}
\]
to the $\mu^{\text{th}}$ power, expand the right-hand side by the binomial theorem, and then multiply by $r_y^{\varrho-\mu}r_x^\lambda s_y^\sigma$, we obtain a series in which only factors such as $r_x^k s_y^\lambda$ occur alongside powers of $(xy)^k$ and polars of the elementary covariants. We then expand these two factors of the individual terms by series (VIII) and thus obtain the general representation.

Another method is the following. Set
\[
r_x^\lambda s_x^\mu\cdot r_y^\varrho s_y^\sigma=R_x^{\lambda+\mu}\cdot S_y^{\varrho+\sigma}.
\]
We now expand $R_x^{\lambda+\mu}\cdot S_y^{\varrho+\sigma}$ by series (VIII), then replace $R$ and $S$ in it, in the appropriate manner, by $r_x^\lambda s_x^\mu$ and $r_y^\varrho s_y^\sigma$, and apply expansion (VIII) again to the new terms thus obtained.

\Art{85}{85}{85. Symmetric and alternating forms}\textit{Symmetric and alternating forms.} These series expansions are simpler throughout whenever $F$ is a symmetric or an alternating form, which of course presupposes from the outset that $m=n$. In the first case $F=r_x^m s_y^m$ is unchanged when $x$ and $y$, or equivalently $r$ and $s$, are interchanged. But interchanging $r$ and $s$ changes the sign of all the odd elementary covariants, that is, of the forms
\[
E=(\overline{rs})^{2\lambda+1},
\]
and since the function $F$ itself remains
\Folio{89}unchanged, they must be identically zero. The series thus reduces to half its terms.

In the second case the even elementary covariants vanish for the same reason, that is, the forms
\[
E = (rs)^{2\lambda},
\]
which are unchanged when $r$ and $s$ are interchanged, whereas $F$, as an alternating function, changes sign. Among the alternating forms is the fundamental combinant established in no.~\XR{67}:
\[
f(x)\varphi(y) - \varphi(x)f(y) = P.
\]

\Art{86}{86}{86. Inversion of the series (VIII)}\textit{I\Example{86}nversion of the series (VIII).} If we replace the quantities $m$ and $n$ in series (VIII) by $m-\nu$, $n-\nu$, respectively, and multiply both sides by $(rs)^\nu \cdot (xy)^\nu$, we obtain:
\[
(rs)^\nu r_x^{m-\nu} s_y^{n-\nu} (xy)^\nu = \sum \frac{\binom{m-\nu}{k}\binom{n-\nu}{k}}{\binom{m+n-2\nu-k+1}{k}} (\overline{rs})_{y^{n-(\nu+k)}}^{\nu+k} (xy)^{k+\nu}.
\]
If we give $\nu$ all possible values from $\nu = 0$ to $\nu = n$, we obtain $(n+1)$ equations in which only the $(n+1)$ polars of the $(n+1)$ elementary covariants $(rs)^k$ occur in linear combination on the right. As $\nu$ increases, the expansion on the right begins with an elementary covariant of successively higher index. Consequently, if we solve these $(n+1)$ equations by the method of determinants, the denominator determinant has the value \gesperrt{one}, since all entries on its main diagonal are 1 and all entries to their left are 0. Hence no denominator occurs in solving the equations for these polars, and the value of a polar can accordingly be written in the form:
\weq{1}{(\overline{rs})^k_{y^{n-k}} (xy)^k = \sum C_{k,\,\nu} (rs)^\nu r_x^{m-\nu} s_y^{n-\nu} (xy)^\nu.}
The terms under the summation sign on the right, apart from the factor $C_{k,\,\nu} (xy)^\nu$, arise from $F = r_x^m s_y^n$ by the $\Omega$ process (cf. no.~\XR{20}).

This series expansion is likewise unique, as follows by the same reasoning by which we established the uniqueness of series (VIII). We may therefore again apply the $\Omega$ process to determine the coefficients. We restrict ourselves, however, to the case $k=0$; the other case follows from this by merely taking suitably different values for $m$ and $n$.

\Art{87}{87}{87. Calculation of the coefficients}\textit{Calculation of the coefficients.} For $k=0$, $\nu = k$, relation (1) becomes
\weq{2}{(rs)^0_{y^n} = (r_x^m s_x^n)_{y^n} = \sum C_k (rs)^k r_x^{m-k} s_y^{n-k} (xy)^k.}
\Folio{90}Since there is a polar on the left, the $\Omega$ process gives zero on that side. On the right, by formula (II) of no.~\XR{79}, we obtain two sums, one of which we transpose to the left. Then, since $\varrho = (m-k)$ and $\sigma = (n-k)$, we have the relation:
\weq{X}{\left.\begin{aligned}
&-\sum_{0}^{n} C_k\,(m-k)(n-k)(rs)^{k+1} r_x^{m-k-1} s_y^{n-k-1}(xy)^k\\
&\quad= \sum_{0}^{n} C_k\,k\,(m+n-k+1)(rs)^k r_x^{m-k} s_y^{n-k}(xy)^{k-1}
\end{aligned}\right\}.}
Since the first term of the sum on the right vanishes, we may replace $k$ on that side by $k+1$, and obtain:
\[
\begin{aligned}
&-\sum C_k\,(m-k)(n-k)(rs)^{k+1} r_x^{m-k-1} s_y^{n-k-1}(xy)^k\\
&\quad= \sum C_{k+1}\,(k+1)(m+n-k)(rs)^{k+1} r_x^{m-k-1} s_y^{n-k-1}(xy)^k.
\end{aligned}
\]
Comparing like powers, we obtain
\weq{3}{-C_k\,(m-k)(n-k) = C_{k+1}\,(k+1)(m+n-k).}
But from series (2) we have, for $k=0$, $C_0 = 1$. Hence we obtain from (2), by giving $k$ all values from 0 to $k$:\footnote{Translator's note: The recurrence used here is (3), not (2), and its index ranges from \ensuremath{0} to \ensuremath{k-1}. In the first equation the left-hand side should be \ensuremath{-m\cdot n}: at index \ensuremath{0}, (3) with \ensuremath{C_0=1} gives \ensuremath{-m\cdot n=C_1\,(m+n)}.}
\[
\begin{aligned}
m \cdot n &= C_1\,(m+n) \\
- C_1\,(m-1)(n-1) &= C_2\,(m+n-1)\cdot 2 \\
- C_2\,(m-2)(n-2) &= C_3\,(m+n-2)\cdot 3 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
- C_{k-1}\,(m-k+1)(n-k+1) &= C_k\,(m+n-k+1)\,k.
\end{aligned}
\]
Multiplying these equations together, we obtain:
\[
(-1)^k \cdot \binom{m}{k} k! \binom{n}{k} k! = C_k \cdot k!\,k! \binom{m+n}{k}
\]
or
\[
C_k = (-1)^k \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n}{k}}.
\]
Substituting this value of $C_k$ in relation (2), we obtain:
\weq{XI}{(r_x^m s_x^n)_{y^n} = \sum (-1)^k \frac{\binom{m}{k}\binom{n}{k}}{\binom{m+n}{k}} (rs)^k r_x^{m-k} s_y^{n-k}(xy)^k.}

\SecMark{Applications of the process of series expansion}\GSec{8}{Applications of the process of series expansion.}

\Art{88}{88}{88. Purpose of the series expansions}\textit{Purpose of the series expansions.} Series expansions serve primarily to reduce complicated symbolic products to simple ones, or to express unknown forms in terms of known ones.
\Folio{91}They thus become the most important aid to symbolic calculation, particularly in determining the linearly independent covariants and invariants of a form of the $n^{\mathrm{th}}$ order. The formulas developed here also offer considerable advantages when linear relations between transvectants are to be established. In his programme ``On the Form System of Binary Forms'' (Teubner, 1875), Gordan derived several further formulas from the principal formula (VIII) by differentiation and simple substitutions; these give such relations between transvectants with three series of symbols in full generality.

In what follows we shall show, by a series of applications, in what respect the series expansions become such an effective aid to symbolic calculation. We shall meet with numerous special examples in the second and third parts of this volume.

\Art{89}{89}{89. The transvectants of the form f = ax\^{}4 with its Hessian covariant Δ = (ab)\^{}2 ax\^{}2 bx\^{}2}\textit{The transvectants of the form $f = a_x^4$ with its Hessian covariant $\Delta = (ab)^2 a_x^2 b_x^2$.}
As a first application I shall here calculate the four transvectants $(f,\Delta)^k$, $k=4,3,2,1$, using series expansions wherever this is advantageous.

The calculation of $(f,\Delta)^4$ is the simplest. No series expansion is needed here; rather, from the fourth polar
\[
\Delta_{y^4} = (ab)^2 a_y^2 b_y^2,
\]
by replacing, according to the theory given in no.~\XR{35}, $y_1$ by $c_2$ and $y_2$ by $-c_1$, we obtain directly the value:
\weq{1}{(\Delta, f)^4 = (ab)^2(ac)^2(bc)^2 = j.}
To calculate $(f,\Delta)^3$, we expand a term of the third polar of $\Delta$ by means of series (IX) of no.~\XR{83}. Since $k$ can take only the values 0 and 1, we obtain:\footnote{Translator's note: Before the vanishing of the odd elementary covariant is used, the bracket contributed at \ensuremath{k=1} is \ensuremath{(ba)} if \ensuremath{(xy)} is retained, since \ensuremath{b_xa_y-a_xb_y=(ba)(xy)}. The second term in the evaluated line should accordingly read \ensuremath{\frac{2}{4}[(ab)^2(ba)a_xb_x]_{y^2}(xy)}. Its polar index is \ensuremath{2-k+1=2}. This term vanishes for the quartic under consideration.}
\[
\begin{aligned}
(ab)^2 b_x a_y^2 b_y &= (ab)^2 \sum \frac{\binom{1}{k}\binom{2}{k}}{\binom{1+1+2-k+1}{k}} \cdot (\overline{ab})^{k}_{y^{2-k+1}} (xy)^k \\
&= \left[(ab)^2 a_x^2 b_x^2\right]_{y^3} + \frac{2}{4}\left[(ab)^3 a_x b_x\right](xy).
\end{aligned}
\]
Since, however, $(ab)^3 a_x b_x$ is identically zero and $(ab)^2 a_x^2 b_x^2 = \Delta$, we have
\weq{I}{(ab)^2 b_x a_y^2 b_y = \Delta_{y^3} = \Delta_x \Delta_y^3.}
If we again replace $y_1$ by $c_2$ and $y_2$ by $-c_1$, and multiply by $c_x$, we obtain:
\weq{2}{(ab)^2 (ac)^2 (bc)\, b_x c_x = (\Delta, f)^3 = 0,}
\Folio{92}because the left-hand side merely changes sign when $b$ and $c$ are interchanged. If one interchanges $y$ and $x$ in (I), this third polar of $\Delta$ gives the first, and by the same substitution we then obtain the first transvectant instead of the third transvectant $(\Delta, f)^3$:
\weq{3}{(ab)^2 (bc)\, a_x^2 b_x c_x^3 = (\Delta, f) = t.}
It does not vanish and thus yields a covariant of order six for $f = a_x^4$.

It remains only to calculate the second transvectant of $f$ with $\Delta$. For this purpose we could again expand a term of the second polar of $\Delta$ into a series. It is more advantageous, however, to apply this process to a term of the third polar of $(f,f)$, namely the term $(ab)a_x^3 b_y^3$. Since both this form $(f,f)$ and $(f,f)^3$ vanish identically, in the expansion prescribed by formula (VIII)\footnote{Translator's note: The barred elementary covariant in the sum should carry the superscript \ensuremath{k}, giving \ensuremath{(\overline{ab})^{k}_{y^{3-k}}}. Its bracket power, together with the factor outside the sum, is then \ensuremath{k+1}, which accounts for the two surviving terms.}
\[
(ab)\,a_x^3 b_y^3 = (ab) \sum \frac{\binom{3}{k}\binom{3}{k}}{\binom{7-k}{k}} (\overline{ab})_{y^{3-k}} (xy)^k
\]
the first and third elementary covariants are zero, and the expansion therefore reduces to the terms obtained for $k=1$ and $k=3$:
\[
\begin{aligned}
(ab)\,a_x^3 b_y^3 &= \frac{3}{2}\left\{(ab)^2 a_x^2 b_x^2\right\}_{y^2} (xy) + \frac{1}{4}(ab)^4 (xy)^3 \\
&= \frac{3}{2}\Delta_{y^2}\cdot (xy) + \frac{1}{4}(ab)^4 (xy)^3.
\end{aligned}
\]
If in this we replace $y_1$ by $-c_2$ and $y_2$ by $+c_1$, and multiply by $c_x$, we obtain:
\[
-(ab)(bc)^3 a_x^3 c_x = \frac{3}{2}(\Delta, f)^2 + \frac{i}{4} \cdot f,
\]
where, as before, we denote the invariant $(ab)^4$ of $f$ by $i$. If one interchanges $b$ and $c$ on the left, takes half the sum of the resulting symbolic products, and takes into account that
\[
(ab)c_x - (ac)b_x = -(bc)a_x,
\]
one obtains finally
\[
\frac{i}{2} f = \frac{3}{2}(\Delta, f)^2 + \frac{i}{4} f,
\]
or:
\weq{4}{(\Delta, f)^2 = \frac{i}{6} \cdot f.}
We thus obtain the result:
\[
(\Delta, f) = t, \quad (\Delta, f)^2 = \frac{i}{6} \cdot f, \quad (\Delta, f)^3 = 0, \quad (\Delta, f)^4 = j.
\]
\Folio{93}It may be remarked here that the five forms
\[
f,\ t,\ \Delta,\ i,\ j
\]
are in fact the only independent covariants of the form $f$ (as we shall prove later), in terms of which all the others can be expressed rationally and integrally.

\Art{90}{90}{90. The asyzygetic covariants of degree three in the coefficients of f=ax\^{}5}\textit{The \Example{6}asyzygetic covariants of degree three in the coefficients of $f=a_x^5$.} We next set ourselves the task of calculating all the \gesperrt{asyzygetic}, i.e. linearly independent, covariants of degree three in the coefficients of a form of order five. They must in any event be representable by symbolic products of the form:
\weq{I}{P = (ab)^\mu (bc)^\varkappa (ca)^\lambda a_x^{\varkappa_1} b_x^{\lambda_1} c_x^{\mu_1}}
where the exponents must satisfy the equations
\[
5 = \lambda + \mu + \varkappa_1 = \mu + \varkappa + \lambda_1 = \varkappa + \lambda + \mu_1
\]

Every such product $P$, however, can be represented by transvectants of forms of degree two in the coefficients with forms of degree one, as is clear from our general considerations in nos.~\XR{45} and \XR{46}. But the only form of degree one is the original form $f=a_x^5$ itself, and the forms of degree two are the nonvanishing covariants obtained from $(f, f)^\varrho$ for $\varrho = 2$ and 4:
\[
\varphi = (ab)^2 a_x^3 b_x^3,\ \ i = (ab)^4 a_x b_x.
\]
Every form $P$ must therefore, apart from $P = f^3 = a_x^5 b_x^5 c_x^5$, be representable by a sum of the form
\weq{II}{P = \sum m_i \cdot (f,\ \varphi)^\varrho + \sum n_i (f,\ i)^\sigma,}
where $m_i$, $n_i$ are constants still to be determined. We arrive at such sums if, following the methods already given, we first replace the symbol $c$ in $P$ by $y$ and then expand the resulting form $P_y$ into a series. The coefficients of the powers of $(xy)$ are then polars of $\varphi$ or $i$. Now, since no exponent in (I) can exceed 4 for reasons already known, there are only finitely many linear relations (II). From these we eliminate as many of the forms of degree three $P$, $(f,\ \varphi)^\varrho$, $(f,\ i)^\sigma$ as possible, and thus arrive at the linearly independent forms of degree three in the coefficients.

\Art{91}{91}{91. The asyzygetic covariants of degree three in the coefficients of f = ax\^{}5}In our case, however, we can recognize a priori the asyzygetic forms of degree three; hence the series expansions that in more general cases are needed to form the relations (II)
\Folio{94}are here reduced to a minimum. For since the six forms
\[
f^3,\ f\cdot\varphi,\ (f,\ \varphi),\ f\cdot i,\ (f,\ i),\ (f,\ i)^2
\]
are of distinct orders 15, 11, 9, 7, 5, 3 in the variables, there can be no \gesperrt{linear} relations among them. Our task, therefore, is only to show that there are in fact no further forms with the property mentioned.

For the purpose of this proof we proceed gradually from the simplest products $P$ to the calculation of more complicated ones, assigning greater and greater numerical values to the exponents $\mu$, $\varkappa$, $\lambda$ of the bracket factors of $P$. We can specify in advance a bound beyond which these quantities $\mu$, $\varkappa$, $\lambda$ cannot increase. Let us suppose---as the symmetry in the symbols $a$, $b$, $c$ always permits---that
\[
P = (ab)^\mu (bc)^\varkappa (ca)^\lambda a_x^{\varkappa_1} b_x^{\lambda_1} c_x^{\mu_1}
\]
is arranged in such a way that\footnote{Translator's note: The first inequality should be non-strict: \ensuremath{\mu\geqq\varkappa\geqq\lambda}. Relabelling can sort the exponents but cannot make tied exponents unequal. No. 92 expressly includes cases with equal largest exponents.}
\[
\mu > \varkappa \geqq \lambda,
\]
then, if
\[
\mu + \varkappa + \lambda > 6
\]
holds, $\mu$ must have at least the value 3. But every symbolic product $P$ with the factor $(ab)^3$ can always be reduced (cf. no.~\XR{11}) to one with the factor $(ab)^4$. By our general theorems on transvectants, such a form $P$ of degree three can then be represented linearly by transvectants of $i = (ab)^4 a_x b_x$ with a form of degree one, hence with the form $f$, i.e. $P$ can be expressed linearly in terms of $i\cdot f$, $(i,\ f)$, $(i,\ f)^2$, and is consequently not asyzygetic with these three.

The sum $\mu + \varkappa + \lambda$ of the three exponents can therefore, in the most favorable case, reach the value 6, and none of $\mu$, $\varkappa$, or $\lambda$ can exceed 4.

\Art{92}{92}{92. The asyzygetic covariants of degree three in the coefficients of f = ax\^{}5}We shall now examine the possibilities remaining under these restrictions.

1) Let $\mu + \varkappa + \lambda = 0$, i.e. $\mu = \varkappa = \lambda = 0$. Then
\[
P_0 = a_x^5 b_x^5 c_x^5 = f^3.
\]

2) If $\mu + \varkappa + \lambda = 1$, then a symbolic product $P_1$ belonging to this case can always be reduced (cf. no.~\XR{11}) to a product $P_2$ for which
\GTag{3)}{\mu + \varkappa + \lambda = 2,}
\Folio{95}with $\mu = 2$, $\varkappa = \lambda = 0$. In this case
\[
P_2 = (ab)^2 a_x^3 b_x^3 c_x^5 = \varphi \cdot f.
\]

4) If $\mu + \varkappa + \lambda = 3$, then either\footnote{Translator's note: Read \ensuremath{\varkappa} for \ensuremath{k} here and in the two clauses of case 5 with \ensuremath{\mu>2}. These cases enumerate the three bracket exponents of (I).}
\[
\mu = k = \lambda = 1
\]
or
\[
\mu = 2,\ \varkappa = 1,\ \lambda = 0
\]
or
\[
\mu = 3,\ \varkappa = \lambda = 0.
\]
The form to be constructed in the last of the three cases is identically zero. The form in the first case, on the other hand, can be reduced to that of the second case, for which
\[
P_3 = (ab)^2 (bc) a_x^3 b_x^2 c_x^4.
\]
If, following the general method, we replace $c$ here by $y$ and then expand $P_{3y}$ into a series, we obtain:
\[
(ab)^2 a_x^3 b_x^2 b_y = [(ab)^2 a_x^3 b_x^3]_y + \text{Const.} \times [(ab)^3 a_x^2 b_x^2] (xy) .
\]
The second elementary covariant on the right is identically zero, and the first is $\varphi$; thus, when we replace $y$ by $c$ again, we obtain:
\[
P_3 = (\varphi,\ f).
\]

5) If, further, $\mu + \varkappa + \lambda = 4$, then either
\[
\begin{aligned}
\mu > 2,\quad \text{or}\quad \mu &= 2,\ \varkappa = \lambda = 1\\
\mu &= 2,\ \varkappa = 2.
\end{aligned}
\]
In the first case, either $P$ is directly equal to $f \cdot i$, when $\mu = 4$, $k = \lambda = 0$,
or, when $\mu = 3$, $k = 1$, $\lambda = 0$:
\[
P_4 = (ab)^3 (ac) a_x b_x^2 c_x^4.
\]
If one interchanges $a$ and $b$ and takes half the sum, one obtains:\footnote{Translator's note: The expression in braces should be \ensuremath{(ac)b_x-(bc)a_x}. The interchange changes \ensuremath{(ab)^3} to its negative and replaces \ensuremath{(ac)b_x} by \ensuremath{(bc)a_x}. The corrected brace is \ensuremath{(ab)c_x} by the identity on p.~92, giving the stated final value.}
\[
\begin{aligned}
P_4 &= \tfrac{1}{2} (ab)^3 a_x b_x c_x^4 \{(ac) b_x - c_x (ab)\}\\
&= \tfrac{1}{2} f \cdot i.
\end{aligned}
\]
In the second case we have:
\[
\begin{aligned}
P_5 &= (ab)^2 (ac) (bc) a_x^2 b_x^2 c_x^3\\
&= \tfrac{1}{3} a_x^2 b_x^2 c_x^2 (ab)(ac)(bc) \{c_x (ab) + a_x (bc) + b_x (ca)\} = 0.
\end{aligned}
\]
In the third case
\[
P_6 = (ab)^2 (ac)^2 a_x b_x^3 c_x^3.
\]
To express this form by transvectants, we expand $(ac) a_y^3 a_x c_x^4$ into a series and obtain:
\[
(ac) a_y^3 a_x c_x^4 = [(ac) a_x^4 c_x^4]_{y^3} + c_1 [(ac)^2 a_x^3 c_x^3]_{y^2} (yx) + c_2 [(ac)^3 a_x^2 c_x^2]_y (yx)^2 + c_3 [(ac)^4 a_x c_x] (yx)^3.
\]
\Folio{96}Here the first and third terms on the right vanish identically. If, therefore, we replace $y$ by $b$ in this series, we obtain
\[
(ab)^3 (ac) a_x b_x^2 c_x^4 = c_1 (\varphi,\ f)^2 + c_3 \cdot i \cdot f.
\]
The left-hand side is $P_4 = \tfrac{1}{2} f \cdot i$; the first term on the right, however, is, up to a numerical factor, $P_6 = (ab)^2 (ac)^2 a_x b_x^3 c_x^3$. For the polar
\[
[(ac)^2 a_x^3 c_x^3]_{y^2} = \varphi_{y^2} = \frac{3}{\binom{6}{2}} \left\{ 2 (ac)^2 c_x^3 a_x a_y^2 + 3 (ac)^2 a_x^2 c_x^2 a_y c_y \right\}
\]
passes by the substitution $y_1 = b_2$, $y_2 = -b_1$ into the transvectant:
\[
\begin{aligned}
(\varphi,\ f)^2 &= \frac{1}{5} \left\{ 2 (ac)^2 c_x^3 a_x (ab)^2 b_x^3 + 3 (ac)^2 a_x^2 c_x^2 (ab)(cb) b_x^3 \right\}\\
&= \frac{1}{5} \{ 2 P_6 + 3 P_5 \},\ \text{or, since } P_5 = 0,\\
&= \frac{2}{5} P_6.
\end{aligned}
\]
Consequently:
\[
P_6 = \varrho \cdot (f,\ \varphi)^2 = k \cdot i \cdot f,
\]
where $\varrho$ and $k$ are numerical coefficients. There is thus a linear relation between the two transvectants $(f,\ \varphi)^2$ and $i \cdot f$.

6) Suppose further that
\[
\mu + \varkappa + \lambda = 5,
\]
then either:
\[
\mu = 5,\ \varkappa = 0,\ \lambda = 0,\ \text{hence}\ P_7 = (ab)^5 c_x^5 = 0
\]
or
\[
\mu = 4,\ \varkappa = 1,\ \lambda = 0,\ \text{hence}\ P_8 = (ab)^4 (ac) b_x c_x^4 = (i,\ f)
\]
or
\[
\mu = 3,\ \varkappa = 1,\ \lambda = 1,\ \text{hence}\ P_9 = (ab)^3 (ac) (bc) a_x b_x c_x^3 = 0,
\]
since $P_9$ changes sign when $a$ and $b$ are interchanged,

or
\[
\mu = 3,\ \varkappa = 2,\ \lambda = 0,\ \text{hence}\ P_{10} = (ab)^3 (ac)^2 b_x^2 c_x^3.
\]
If one interchanges $b$ and $c$ in this product and takes half the sum, it passes into the product\footnote{Translator's note: The stated half-sum does not give \ensuremath{P_{11}}. With \ensuremath{D=(ab)^2(ac)^2 b_x^2c_x^2}, it gives \ensuremath{\tfrac12D\{(ab)c_x+(ac)b_x\}}, whereas the half-difference gives \ensuremath{-\tfrac12D(bc)a_x=-\tfrac12P_{11}}. The reduction that excludes a new covariant is \ensuremath{P_{10}=P_8}: averaging under the interchange of \ensuremath{a} and \ensuremath{b} gives \ensuremath{\tfrac12(ab)^4c_x^4\{(ac)b_x+(bc)a_x\}}, whose two terms are equivalent.}
\[
P_{11} = (ab)^2 (ac)^2 (bc) b_x^2 c_x^2 a_x
\]
which corresponds to the system of values $\mu = 2$, $\varkappa = 2$, $\lambda = 1$. The form $P_{11}$, however, vanishes identically, since it merely changes sign when $b$ and $c$ are interchanged.

7) Finally, if
\[
\mu + \varkappa + \lambda = 6,
\]
then the only possible cases are:
\[
\begin{aligned}
\mu &= 4,\ \varkappa = 1,\ \lambda = 1,\ \text{hence}\ P_{12} = (ab)^4 (ac) (bc) c_x^3 = (i,\ f)^2\\
\mu &= 3,\ \varkappa = 2,\ \lambda = 1,\ \text{hence}\ P_{13} = (ab)^3 (ac)^2 (bc) b_x c_x^2\\
\mu &= 2,\ \varkappa = 2,\ \lambda = 2,\ \text{hence}\ P_{14} = (ab)^2 (ac)^2 (bc)^2 a_x b_x c_x.
\end{aligned}
\]
\Folio{97}The two forms $P_{13}$ and $P_{14}$ lead to the same transvectant $(i,f)^2$ as $P_{12}$. For if one interchanges $a$ and $b$ in $P_{13}$ and takes half the sum, one obtains:\footnote{Translator's note: The last expression should be \ensuremath{\frac12(i,f)^2}, since the bracket product preceding it is \ensuremath{P_{12}}, the second transvectant.}
\[
P_{13}=\frac{1}{2}(ab)^3(ac)(bc)c_x^2\{(ac)b_x-(bc)a_x\}=\frac{1}{2}(ab)^4(ac)(bc)c_x^3=\frac{1}{2}(i,f).
\]

If, however, one interchanges $b$ and $c$ in $P_{13}$, addition of the two products gives:\footnote{Translator's note: The last equality in this half-sum needs a minus sign, since \ensuremath{(ab)c_x-(ac)b_x=-(bc)a_x}. The next line should therefore read \ensuremath{P_{14}=-2P_{13}=-(i,f)^2=(ab)^2(ac)^2(bc)^2a_xb_xc_x}.}
\[
P_{13}=\frac{1}{2}(ab)^2(ac)^2(bc)b_xc_x\{(ab)c_x-(ac)b_x\}=\frac{1}{2}(ab)^2(ac)^2(bc)^2a_xb_xc_x,
\]
or
\[
P_{14}=2P_{13}=(i,f)=(ab)^2(ac)^2(bc)^2a_xb_xc_x.
\]

We have reached the end of the calculation. The six forms $f^3$, $i\cdot f$, $(i,f)$, $(i,f)^2$, $\varphi\cdot f$, $(\varphi,f)$ are indeed the only asyzygetic covariants of $f$ of degree three in the coefficients.

\Art{93}{93}{93. Hermite's law of reciprocity}\textit{Hermite's \Example{69}law of reciprocity.} It is now very noteworthy that to each asyzygetic system of covariants $P_i$ of a form $f$ there always corresponds an equally asyzygetic system of covariants $Q_i$ of a certain other form $\varphi$. According to Hermite, the correspondence is defined by the following law:
\begin{quote}
``If the form of the $n^{\mathrm{th}}$ order $f=a_x^n$ has a covariant $P_i$ of degree $m$ in the coefficients, then the form of the $m^{\mathrm{th}}$ order $\varphi=A_x^m$ has a corresponding covariant $Q_i$ of degree $n$ in the coefficients, and both covariants have the same order $\lambda$ in $x$.''
\end{quote}

Thus to the six asyzygetic forms $P_i$ just determined, of degree three in the coefficients,\footnote{Translator's note: The point after \ensuremath{f\cdot i} should be a comma, separating the fourth and fifth forms of the list.}
\[
f^3,\ f\cdot\varphi,\ (f,\varphi),\ f\cdot i.\ (f,i),\ (f,i)^2
\]
of the form $f=a_x^5$ there likewise correspond six asyzygetic forms $Q_i$ of degree five
in the coefficients:
\[
\varphi^5,\ \varphi^3\cdot\Delta,\ \varphi^2\cdot Q,\ \varphi\cdot\Delta^2,\ Q\cdot\Delta,\ \varphi\cdot R
\]
of the form $\varphi=A_x^3$, where, as we saw earlier (cf. no.~\XR{37}),
\[
\Delta=(AB)^2A_xB_x,\quad Q=(A\Delta)A_x^2\Delta_x,\quad R=(\Delta,\Delta)^2.
\]

The proof of this law of reciprocity may be given in the following way.

Let $P$ be a covariant of degree $m$ in the coefficients of $f=a_x^n=b_x^n=$ etc. and of order $\lambda$ in the variables $x$. Let further $\varphi=A_x^m$ be a form of the $m^{\mathrm{th}}$ order in $x$, having the $m$ roots $\alpha^{(k)}=\dfrac{\alpha_1^{(k)}}{\alpha_2^{(k)}}$. It can accordingly also be written in the form (apart from a constant factor):
\[
\FolioM{98}\varphi=(\alpha_2^{(1)}x_1-\alpha_1^{(1)}x_2)(\alpha_2^{(2)}x_1-\alpha_1^{(2)}x_2)\cdots(\alpha_2^{(m)}x_1-\alpha_1^{(m)}x_2),
\]
or
\[
\varphi=\alpha_{1x}\cdot\alpha_{2x}\cdot\alpha_{3x}\cdots\alpha_{mx}=A_x^m.
\]
If we then replace in the symbolic product $P$ the symbol $a$ by $\alpha_1$, $b$ by $\alpha_2$, \dots, $m$ by $\alpha_m$, then $P$ is thereby transformed first into a \gesperrt{simultaneous covariant} $\overline{Q}$ of the $m$ linear factors $\alpha_{kx}$. Now $P$ is unchanged if we interchange any two equivalent symbols $a$ and $b$ in it. If we accordingly permute all the roots $\bar \alpha_k$ in $\overline{Q}$, each $\overline{Q}$ still belongs to the same form $P$. But the sum of all these $\mu!$ forms $\overline{Q}$ is now a symmetric function of the roots $\bar \alpha_k$ and can therefore be expressed \gesperrt{rationally} in the coefficients of $\varphi$.\footnote{Translator's note: The factorial should be \ensuremath{m!}, the number of permutations of the \ensuremath{m} roots.} On the other hand, since every term $\overline{Q}$ had the covariant property by virtue of its derivation, the sum must also have it, i.e.
\[
Q=\sum\overline{Q}
\]
is a rational covariant of $\varphi=A_x^m$, of order $\lambda$ in $x$ because the number of factors of the first kind was left unaltered by these operations, and of degree $n$ in the coefficients of $\varphi$ because each root $\bar \alpha_k$ occurs equally often in every $\overline{Q}$, namely $n$ times. (Cf. Salmon, Linear Transformations, arts. 57 and 58, on the degree and weight of symmetric functions of the roots.) Thus to every form $P$ of $f$ there does correspond a form $Q$ of $\varphi$, and in particular to an asyzygetic system $P_i$ there again corresponds an asyzygetic system $Q_i$. For example, to the invariant
\[
j=(ab)^2(ac)^2(bc)^2
\]
of degree three in the coefficients of the form $f=a_x^4$ there corresponds the invariant
\[
R=(\alpha_1\alpha_2)^2(\alpha_1\alpha_3)^2(\alpha_2\alpha_3)^2,
\]
which is of degree four in the coefficients of the form
\[
\varphi=\alpha_{1x}\alpha_{2x}\alpha_{3x}=A_x^3
\]
whose three roots have the values $\alpha^{(1)}=\dfrac{\alpha_1^{(1)}}{\alpha_2^{(1)}}$, $\alpha^{(2)}=\dfrac{\alpha_1^{(2)}}{\alpha_2^{(2)}}$, $\alpha^{(3)}-\dfrac{\alpha_1^{(3)}}{\alpha_2^{(3)}}$.\footnote{Translator's note: The minus sign before the third fraction should be an equals sign, as in the preceding two root formulas.}

\Art{94}{94}{94. Representation by a symbolic product of a covariant expressed in the roots of φ=Ax\^{}m; Example}\textit{Representation by a symbolic product of a covariant expressed in the roots of $\varphi=A_x^m$; Example.} We have already pointed out in \S~1, no.~\XR{8}, that every symmetric simultaneous covariant of the $m$ linear factors $\alpha_{ix}$ of $\varphi$ is also a \gesperrt{rational} covariant of the form $\varphi$, and we have just given the simple proof of this fact. The series expansions for forms with
\Folio{99}several sets of cogredient variables enable us to transform a covariant thus expressed in the roots directly into a symbolic product. One could, it is true, also achieve this, by the theory of symmetric functions, in a roundabout way through the non-symbolic representation of the covariant. Before developing the method in general, I shall prepare the way by an example, using for this purpose the simultaneous symmetric invariant already given above,
\[
R=(\alpha_1\alpha_2)^2(\alpha_1\alpha_3)^2(\alpha_2\alpha_3)^2
\]
of the three linear factors $\alpha_{kx}$ of
\[
\varphi=\alpha_{1x}\alpha_{2x}\alpha_{3x}=A_x^3=B_x^3=\text{etc.}
\]

We know that $\varphi$ has only one invariant of degree four, namely the discriminant (cf. nos.~\XR{37} and \XR{39})
\[
R_1=(\Delta,\Delta)^2=(AB)^2(DC)^2(BC)(AD),
\]
and we shall now show how $R$ can be transformed step by step into $R_1$. For this purpose we first put:
\weq{1}{\alpha_{2x}\alpha_{3x}=p_x^2=p}
and thus obtain an auxiliary quadratic form whose invariant is represented by
\weq{2}{(pp_1)^2=(\alpha_{2x}\alpha_{3x},\ \alpha_{2x}\alpha_{3x})^2=-\frac{1}{2}(\alpha_2\alpha_3)^2}
Using these values (1) and (2), we obtain:
\begin{gather*}
\varphi=p_x^2\alpha_{1x}=A_x^3, \tag{3}\\
R=-2(pp_1)^2(\alpha_1\alpha_2)^2(\alpha_1\alpha_3)^2. \tag{4}
\end{gather*}

If we also transvect $p$ twice with $\alpha_{1x}$, we obtain:
\weq{5}{(p\alpha_1)^2=(\alpha_1\alpha_2)(\alpha_1\alpha_3)}
and accordingly equation (4) can also be written:
\weq{6}{R=-2(pp_1)^2(p_2\alpha_1)^2(p_3\alpha_1)^2.}

We can now introduce successively into this expression the symbols $A$, $B$, etc. of the form $\varphi$. For if we transvect equation (3) twice with $\alpha_{1x}$, we obtain:
\weq{7}{(p_2\alpha_1)^2\alpha_{1x}=3(A\alpha_1)^2A_x,}
and if in this we replace $x$ by $p_3$:
\weq{8}{(p_2\alpha_1)^2(\alpha_1p_3)=3(A\alpha_1)^2(Ap_3);}
hence:
\weq{9}{R=6(pp_1)^2(p_3\alpha_1)(A\alpha_1)^2(Ap_3).}

A first reduction of $R$ has thereby been effected. We now wish to eliminate the symbol $p_3$ and accordingly form the first
\Folio{100}transvectant of $p_x^2\alpha_{1x}$ with $\alpha_{1x}$:
\weq{10}{2p_x(p\alpha_1)\alpha_{1x}=3A_x^2(A\alpha_1)=3B_x^2(B\alpha_1).}
If in this we replace $x$ by $A$, we obtain:
\[
2(Ap)(p\alpha_1)(A\alpha_1)=3(AB)^2(B\alpha_1),
\]
and accordingly:
\[
R=9(pp_1)^2(A\alpha_1)(AB)^2(B\alpha_1),
\]
or, since $\Delta_x^2=(AB)^2A_xB_x$, and thus $(\Delta\alpha_1)^2=(AB)^2(A\alpha_1)(B\alpha_1)$, we have:
\[
R=9(pp_1)^2(\Delta\alpha_1)^2.
\]

But since, by the identity theorem,
\[
\begin{aligned}
\{(pp_1)(\Delta\alpha_1)\}^2&=\{(p\Delta)(p_1\alpha_1)-(p_1\Delta)(p\alpha_1)\}^2\\
&=2(p\Delta)^2(p_1\alpha_1)^2-2(p\Delta)(p_1\Delta)(p\alpha_1)(p_1\alpha_1),
\end{aligned}
\]
we obtain finally:
\weq{11}{R=18(p\Delta)^2(p_1\alpha_1)^2-18(p\Delta)(p_1\Delta)(p\alpha_1)(p_1\alpha_1).}
We can now establish two relations for the terms on the right, by means of which we shall attain the desired end. Namely, the first term arises from $p_y^2\alpha_{1x}$ if in it we replace $y$ by $\Delta$ and $x$ by $p_1$, and multiply by $(\alpha_1p_1)$. Now we have\footnote{Translator's note: The subscript \ensuremath{y2} should read \ensuremath{y^2}; the term is the second polar, of order two in \ensuremath{y}.}
\[
p_y^2\alpha_{1x}=\{p_x^2\alpha_{1x}\}_{y2}+\frac{2}{3}\{(p\alpha_1)p_x\}_y(yx)
\]
by formula (VIII) of no.~\XR{81}, with only $x$ and $y$ interchanged; and since by hypothesis $p_x^2\alpha_x=B_x^3$,\footnote{Translator's note: The factor \ensuremath{\alpha_x} should read \ensuremath{\alpha_{1x}}. By equation (3), this is the linear factor that, with \ensuremath{p_x^2}, gives the cubic denoted here by \ensuremath{B_x^3}.} we obtain, on carrying out the indicated substitution:
\[
(p\Delta)^2(p_1\alpha_1)^2=(B\Delta)^2(Bp_1)(\alpha_1p_1)+\frac{2}{3}(p\alpha_1)(p_1\alpha_1)(p\Delta)(p_1\Delta).
\]

Here the first term on the right is identically zero, since by the theory of cubic forms every symbolic product with the bracket factor $(B\Delta)^2$ vanishes. [Cf. no.~\XR{63}, (5), and no.~\XR{145}, (I).] We therefore have:
\weq{12}{(p\Delta)^2(p_1\alpha_1)^2=\frac{2}{3}(p\alpha_1)(p_1\alpha_1)(p\Delta)(p_1\Delta)}
and this is the first of the relations sought. To obtain a second, we observe that the second term in equation (11) arises from $p_y(p\alpha_1)\alpha_{1x}$ if in it we replace $y$ by $\Delta$ and $x$ by $p_1$, and multiply by $(p_1\Delta)$. Now we have
\[
(p\alpha_1)p_y\alpha_{1x}=\{(p\alpha_1)p_x\alpha_{1x}\}_y+\frac{1}{2}\{(p\alpha_1)^2(yx)\}
\]
by formula (VIII) of no.~\XR{81}, and since by equation (10) the form $(p\alpha_1)p_x\alpha_{1x}$ is equal to $\frac{3}{2}(B\alpha_1)B_x^2$, we obtain after carrying out the substitution
\[
\FolioM{101}-(p_1\Delta)(p\alpha_1)(p\Delta)(p_1\alpha_1) = \frac{3}{2}(B\alpha_1)(B\Delta)(Bp_1)(p_1\Delta) - \frac{1}{2}(p\alpha_1)^2(p_1\Delta)^2,
\]
or, if we substitute for the second term on the right its value from (12):
\weq{13}{(p\alpha_1)(p_1\alpha_1)(p\Delta)(p_1\Delta) = -\frac{9}{4}(B\alpha_1)(B\Delta)(Bp_1)(p_1\Delta).}

The right-hand side of this equation is obtained from the series expansion\footnote{Translator's note: The coefficient in this expansion should be \ensuremath{\frac13}, not \ensuremath{\frac12}: the first polar of the cubic averages over its three linear factors. Under the substitutions for \ensuremath{x} and \ensuremath{y}, the coefficient of \ensuremath{(B\Delta)^2(\alpha_1p_1)(p_1B)} in the next display is therefore \ensuremath{+\frac13}. This term still vanishes.}
\[
\alpha_{1x}p_{1x}p_{1y} = \{\alpha_{1x}p_{1x}^2\}_y + \frac{1}{2}\{(\alpha_1p_1)p_{1x}\}(xy),
\]
by replacing $x$ by $B$ and $y$ by $\Delta$, and multiplying by $(B\Delta)$. If one also takes into account that $p_{1x}^2\alpha_{1x} = C_x^3 = \varphi$, one obtains:
\[
(B\alpha_1)(Bp_1)(p_1\Delta)(B\Delta) = (BC)^2(B\Delta)(C\Delta) - \frac{1}{2}(B\Delta)^2(\alpha_1p_1)(p_1B).
\]

Here again the second term on the right vanishes on account of $(B\Delta)^2$; if we substitute in (13) the resulting value $(BC)^2(B\Delta)(C\Delta)$ for the left-hand side, which is nothing other than $(\Delta,\Delta)^2$, we obtain as a second relation:
\weq{14}{(p\alpha_1)(p_1\alpha_1)(p\Delta)(p_1\Delta) = -\frac{9}{4}(\Delta,\Delta)^2,}
thus, by (12):
\[
(p\Delta)^2(p_1\alpha_1)^2 = -\frac{3}{2}(\Delta,\Delta)^2,
\]
and accordingly, by (11):
\weq{15}{R = +\frac{27}{2}(\Delta,\Delta)^2 = (\alpha_1\alpha_2)^2(\alpha_1\alpha_3)^2(\alpha_2\alpha_3)^2,}
which completes our task.

\Art{95}{95}{95. General case}\textit{General case.} Even this simple example shows that the problem of transforming a covariant given in symmetric functions of the differences of the roots directly into a symbolic product is of a complicated nature. The situation is incomparably more difficult in more general cases. Nevertheless we shall settle this question, at least theoretically, for it is of interest in other respects as well. Let
\[
Q = \sum \overline{Q}
\]
be the given covariant of the form of the $(n+1)^{\text{th}}$ order in $x$
\[
\varphi = \alpha_{1x}\cdot\alpha_{2x}\cdot\alpha_{3x}\cdots\alpha_{n+1,x} = A_x^{n+1} = B_x^{n+1} = \text{etc.}
\]
Here each term $\overline{Q}$ of the sum on the right is a product of the shape\footnote{Translator's note: The exponents of the linear factors in this schematic product should have separate labels, for example \ensuremath{\nu_1,\nu_2,\nu_3,\ldots}. It is the total degree in each root, counting both bracket and linear factors, that must be the same.}
\[
\overline{Q} = (\alpha_i\alpha_k)^{\lambda_1}(\alpha_i\alpha_\mu)^{\lambda_2}\cdots\alpha_{ix}^{\lambda_1}\alpha_{kx}^{\lambda_2}\alpha_{\mu x}^{\lambda_3}\cdots,
\]
where every root $\alpha_i$ occurs in the same degree. We shall single out any one of the terms
\Folio{102}$\overline{Q}$ as a representative on which to show the transformation. The task is then to displace the quantities $\alpha_i$ in $\overline{Q}$ by introducing successively more and more symbols $A, B, C\ldots$. For this purpose we use, as in the example, the auxiliary form of the $n^{\text{th}}$ order
\[
p = \alpha_{2x}\alpha_{3x}\alpha_{4x}\cdots\alpha_{n+1,x} = a_x^n = b_x^n = \text{etc.},
\]
which differs from $\varphi$ only by the factor $\alpha_{1x}$. If we imagine for a moment that in $Q = \sum \overline{Q}$ the root $\alpha_1$ is replaced by $y$, the resulting form is in any case a covariant of $p$; and we may assume that the problem which we wish to solve for forms of the $(n+1)^{\text{th}}$ order has already been settled for forms of the $n^{\text{th}}$ order, i.e. that we can represent all covariants of the form $p = p_x^n$ of lower order which are given in symmetric functions of the roots by means of the symbols $a, b, c\cdots$ of $p$. If we then replace $y$ once more by $\alpha_1$, $Q = \sum \overline{Q}$ is now expressed in $\alpha_1$ and the symbols $a, b, c$, i.e. $Q$ is represented as a simultaneous covariant of the forms $\alpha_{1x}$ and $p_x^n$. The assumption just made is permissible, for we can always verify it at once for forms of the first order.

\Art{96}{96}{96. Representation by a symbolic product of a covariant expressed in the roots of φ = Ax\^{}m}The task is now, by means of the identity
\weq{1}{A_x^{n+1} = a_x^n \cdot \alpha_{1x}}
to replace the symbols $a, b, c$ by symbols $A$, thereby eliminating the quantity $\alpha_1$ itself step by step. For this purpose, by the theorem given in no.~\XR{46}, we first represent the representative $\overline{Q}$ by a sum of transvectants
\weq{2}{\overline{Q} = \sum (L,\,M)^\nu,}
where the forms $L$ contain only $\alpha_1$ and the symbol $a$, and therefore have the shape
\weq{3}{L = (a\alpha_1)^k a_x^{n-k} \alpha_{1x}^\varrho}
while the forms $M$ denote any covariants of $p$ with the symbols $b, c, d,\ldots$. If $L$ actually possesses factors of the first kind $\alpha_{1x}$, i.e. if $\varrho > 0$, then by transvecting (1) successively $k$ times with $\alpha_{1x}$ we obtain:
\weq{4}{(n-k+1)(a\alpha_1)^k a_x^{n-k} \alpha_{1x} = (n+1)(A\alpha_1)^k A_x^{n-k+1},}
or, if we multiply by $\alpha_{1x}^{\varrho-1}$ and compare with (3):
\[
L = \frac{n+1}{n-k+1}(A\alpha_1)^k A_x^{n-k+1}\alpha_{1x}^{\varrho-1}.
\]

\Folio{103}This is a \gesperrt{first} reduction formula for all those terms of equation (2) which arise by transvecting forms $L$ that possess factors of the first kind $\alpha_{1x}$. By this formula the exponent in $\alpha_{1x}^\varrho$ is diminished by 1, and at the same time the symbol $A$ is introduced in place of $a$. If, on the other hand, such a form $L$ possesses no factors of the first kind $\alpha_{1x}$, in which case we shall for the present call it one of the \gesperrt{\Example{58}normalized} forms $L$, formula (4) cannot serve as a reduction formula for it; we shall reduce these normalized forms $L$ later. All terms $G_i$ of the sum (2), on the other hand, which could be reduced by formula (4), can now be represented, again by the theorem already cited in no.~\XR{46}, in the shape\footnote{Translator's note: A varying superscript, as in \ensuremath{(\bar Q_1,\,A_x^{n+1})^\nu}, is understood on the transvectants; the decomposition by no.~\XR{46}, as in (2), is not restricted to the first transvectant.}:
\[
G_i = \sum (\bar Q_1,\, A_x^{n+1}),
\]
where $\bar Q_1$ again denotes simultaneous covariants of the type $\overline{Q}$, whose forms $L$, however, contain one factor $\alpha_{1x}$ fewer and are also of lower degree in the coefficients of $p$. We then reduce these forms $\bar Q_1$ in the same way as the $\overline{Q}$; and by repeating this process again and again, we introduce more and more symbols $A, B, C,\ldots$ into the terms in question, while at the same time their degree is successively reduced, until finally no factors of the first kind $\alpha_{1x}$ occur at all in the forms $L$ obtained at each new step.

\Art{97}{97}{97. Representation by a symbolic product of a covariant expressed in the roots of φ = Ax\^{}m}The further reduction then coincides with the reduction of those terms in (2) which can be formed by transvecting normalized forms $L$. For these the reduction is effected in the following way. If symbols $A, B, C\ldots$ already occur in the representative $\overline{Q}$, we first represent it as a sum of transvectants formed by transvecting forms $\bar Q_1$, which contain only $\alpha_1$ and symbols $a, b, c\ldots$, with covariants of $\varphi = A_x^{n+1}$. In the forms $\bar Q_1$ we then again separate $\alpha_1$ and the symbols $a, b, c, \ldots$ into two groups: a first which comprises $\alpha_1$ and the symbols $a$ and $b$, and a second for the remaining symbols $c, d, e,\ldots$. Then $\bar Q_1$ can be represented in the shape:
\[
\bar Q_1 = \sum (N,\, R)^\nu,
\]
where the forms $N$ are now of the type\footnote{Translator's note: Read \ensuremath{b_x^{n-\mu}} for \ensuremath{b^{n-\mu}}. The factor is the remaining power of the linear form in \ensuremath{x}, as in the substitution on the next page.}
\[
N = (ab)^\mu (a\alpha_1)^k a_x^{n-k-\mu} b^{n-\mu}, \quad k > 1
\]
while the forms $R$ denote any covariants of $p$. Just as we gave a reduction formula for the forms $L$ above, we now develop one for $N$. For the form $N$
\Folio{104}arises, apart from the factor $(-1)^{\mu+1}$, from $b_y\alpha_{1y}b_x^{n-\mu}$\,\footnote{Translator's note: The first factor should be \ensuremath{b_y^\mu}, as in the next display: it supplies the \ensuremath{\mu} brackets between \ensuremath{b} and \ensuremath{a}.} if we replace $y$ in it by $a$ and multiply by $(a\alpha_1)^{k-1}a_x^{n-k-\mu}$. But by (VIII), no.~\XR{81}, we have:
\[
b_y^\mu \alpha_{1y} b_x^{n-\mu} = \{b_x^n \alpha_{1x}\}_{y^{\mu+1}} + \frac{n-\mu}{n+1}(b\alpha_1)(xy)b_x^{n-\mu-1}b_y^\mu.
\]
If we replace the first elementary covariant in this expression by its symbol $A_x^{n+1}$ according to (1), no.~\XR{96}, and carry out the substitution, we obtain:
\[
\begin{aligned}
(-1)^{\mu+1} N &= (Aa)^{\mu+1}(a\alpha_1)^{k-1} A_x^{n-\mu} a_x^{n-k-\mu} \\
&\quad - \frac{n-\mu}{n+1}(b\alpha_1)(a\alpha_1)^{k-1}(ba)^\mu b_x^{n-\mu-1} a_x^{n-k-\mu+1}.
\end{aligned}
\]

The first term on the right has one factor $(a\alpha_1)$ fewer than $N$, and has the symbol $A$ in place of the symbol $b$; it is therefore reduced in comparison with the form $N$. This is not the case for the second term on the right, which must rather be called more complicated. This second term, however, which, apart from the factor $-\frac{n-\mu}{n+1}$, we shall denote by $N_1$, arises from $(a\alpha)^{k-1} a_y^\mu a_x^{n-k-\mu+1}\alpha_y$\footnote{Translator's note: Read \ensuremath{\alpha_1} for \ensuremath{\alpha} in the bracket and \ensuremath{\alpha_{1y}} for \ensuremath{\alpha_y}, as in the following display. The indicated substitution gives \ensuremath{(-1)^{\mu+1}N_1}: it gives \ensuremath{(ab)^\mu(\alpha_1 b)} in place of \ensuremath{(ba)^\mu(b\alpha_1)}.} if we replace $y$ in it by $b$ and multiply by $b_x^{n-\mu-1}$. But by (VIII), no.~\XR{81}, we have\footnote{Translator's note: In the braces read \ensuremath{\alpha_{1x}} for \ensuremath{a_{1x}}. The denominator \ensuremath{n-k+3} should be \ensuremath{n-k+2}. In the preceding application of (VIII), the exponent \ensuremath{n} of the repeated linear factor is now replaced by \ensuremath{n-k+1}.}:
\[
\begin{aligned}
(a\alpha_1)^{k-1} a_y^\mu \alpha_{1y} a_x^{n-k-\mu+1} &= \{(a\alpha_1)^{k-1} a_x^{n-k+1} a_{1x}\}_{y^{\mu+1}}\\
&\quad + \frac{n-k-\mu+1}{n-k+3}(a\alpha_1)^k a_y^\mu a_x^{n-k-\mu}(xy).
\end{aligned}
\]

If we replace the first elementary covariant in this expression by $\frac{n+1}{n-k}(A\alpha_1)^{k-1}A_x^{n-k}$\,\footnote{Translator's note: With \ensuremath{k-1} in place of \ensuremath{k}, no.~\XR{96}, (4) gives \ensuremath{\frac{n+1}{n-k+2}(A\alpha_1)^{k-1}A_x^{n-k+2}}. Both occurrences of \ensuremath{n-k} in the printed replacement should be \ensuremath{n-k+2}.} by means of equation (4), and then carry out the substitution, the left-hand side becomes $N_1$ and the second term on the right becomes $N$. Transferring this term to the left-hand side, we obtain\footnote{Translator's note: Under the substitution for \ensuremath{y}, the left side of the preceding display gives \ensuremath{(-1)^{\mu+1}N_1} and \ensuremath{(xy)} gives \ensuremath{-b_x}. In (1) the term in \ensuremath{N} on the left should thus be \ensuremath{+\frac{n-k-\mu+1}{n-k+2}N}. On the right the denominator is \ensuremath{n-k+2} and the exponent on \ensuremath{A_x} is \ensuremath{n-k-\mu+1}, by taking the polar of order \ensuremath{\mu+1} of the preceding replacement.}:
\weq{1}{(-1)^{\mu+1} N_1 - \frac{n-k-\mu+1}{n-k+3} N = \frac{n+1}{n-k}(A\alpha_1)^{k-1}(Ab)^{\mu+1} b_x^{n-\mu-1} A_x^{n-k-\mu}.}
Along with this we had\footnote{Translator's note: In (2) the term in \ensuremath{N_1} on the left should have a plus sign. On the right, read \ensuremath{(Aa)^{\mu+1}(a\alpha_1)^{k-1}A_x^{n-\mu}a_x^{n-k-\mu}}. The earlier display for \ensuremath{(-1)^{\mu+1}N} gives precisely this equation when its second term on the right is moved to the left.}:
\weq{2}{(-1)^{\mu+1} N - \frac{n-\mu}{n+1} N_1 = (Ab)^{\mu+1}(b\alpha_1)^{k-1} A_x^{n-\mu} b_x^{n-k-\mu},}
and these two equations together do indeed yield a reduction for the forms $N$ and $N_1$. By repeating this procedure one successively diminishes not only the number of bracket factors that contain $\alpha_1$, but also the number of symbols $a, b, c,\ldots$.

These two reduction formulas (1) and (2) thus lead at last, besides terms already expressed wholly in the symbols $A, B, C,\ldots$, to terms that, in addition to the symbols $A, B, C,\ldots$,
\Folio{105}contain only one symbol $a$ and the root $\alpha_1$ \gesperrt{once}, and may therefore be thought of as arising by transvecting forms
\weq{3}{L = (a\alpha_1)\,a_x^{n-1}}
with symbolic products in the symbols $A, B, C, \dots$ Equations (1) and (2) can no longer be applied to them, since these equations presuppose the simultaneous presence of at least two symbols $a$ and $b$. But these terms vanish identically (compare also the example). To see this theoretically, one need only suppose that the remaining terms $\bar Q$ are treated in the same way as the representative $\bar Q$. Then at last the covariant
\[
Q = \sum \bar Q
\]
separates into two parts, the first of which now contains only symbolic products in $A, B, C$ and is therefore itself symmetric in the roots $\alpha_i$, while the second contains all the transvectants with forms $L$ of type (3). But since $Q$ itself is symmetric, this part too must be symmetric in the roots $\alpha_i$, and therefore cannot change its value when two roots are interchanged. If we now replace, in this part
\[
\sum (L, M)^\nu = \sum \big((a\alpha_1)\,a_x^{n-1}, M\big)^\nu
\]
$a_x^n$ by its value $\alpha_{2x}\,\alpha_{3x}\,\alpha_{4x}\cdots\alpha_{n+1\,x}$, we obtain:
\[
\sum (L, M)^\nu = \sum \Big( \sum (\alpha_2\alpha_1)\,\alpha_{3x}\,\alpha_{4x}\cdots, M \Big)^\nu.
\]

The right-hand side, however, changes its value when $\alpha_2$ is interchanged with $\alpha_1$, i.e. it can only be a vanishing symmetric function. In the third volume we shall see an extension of the expansions given here to \Example{81}ternary forms.

\Art{98}{98}{98. On covariants of the third degree in the coefficients of a form f = ax\^{}n}\textit{On covariants of the third degree in the coefficients of a
form $f = a_x^n$.} Already in the first section of these lectures we showed that a symbolic product whose bracket factor occurring to the highest power is $(ab)^{2\mu-1}$ can always be represented by a sum of other products that possess the factor $(ab)^{2\mu}$. It is now very remarkable, however, that there are also a number of symbolic products with the factor $(ab)^{2\mu}$ which can be expanded into a sum of other products, all of which contain at least $(ab)^{2\mu+2}$ as a factor. Among these are all the even transvectants:
\[
U = \big((f,f)^{2\mu}, f\big)^{2\mu+\varrho} = \big((ab)^{2\mu}\,a_x^{n-2\mu}\,b_x^{n-2\mu},\, c_x^n\big)^{2\mu+\varrho}, \]
\Folio{106}when $\varrho \geqq 0$, $\mu \leqq \tfrac{n}{4}$. Only in one special case, namely when $n = 4\mu$ and $\varrho = 2\mu$, does this expansion become impossible. The transvectant $U$ is then an invariant $j = (ab)^{2\mu}(ac)^{2\mu}(bc)^{2\mu}$. By showing that the expansions of $U$ just mentioned are possible in the general case, we shall obtain the somewhat more general theorem:
\begin{quote}
``Symbolic products with the factor $(ab)^{2\mu}(ac)^{2\mu}$ can always be expanded, apart from any terms with the factor
\[
j = (ab)^{2\mu}(ac)^{2\mu}(bc)^{2\mu}
\]
into a sum of other products which possess at least the factor $(ab)^{2\mu+2}$.''
\end{quote}

The proof can be given by series expansion in the following way. The first term of the transvectant $U$ is
\[
G_0 = (ab)^{2\mu}(ac)^{2\mu+\varrho}\,a_x^{n-4\mu-\varrho}\,b_x^{n-2\mu}\,c_x^{n-2\mu-\varrho}.
\]
It arises from the term of the polar $(ab)^{2\mu}\,a_y^{2\mu+\varrho}\,a_x^{n-4\mu-\varrho}\,b_x^{n-2\mu}$ by the substitution $y_1 = c_2$, $y_2 = -c_1$; but if we expand that term in series (VIII), we obtain:
\[
\begin{aligned}
\bar G_0 &= (ab)^{2\mu}\,a_y^{2\mu+\varrho}\,a_x^{n-4\mu-\varrho}\,b_x^{n-2\mu} \\
&= (f,f)^{2\mu}_{y^{2\mu+\varrho}} + \text{Const.}\times (f,f)^{2\mu+1}_{y^{2\mu+\varrho-1}}(yx) + \cdots,
\end{aligned}
\]
or, since all the odd elementary covariants on the right vanish:
\[
\bar G_0 = (f,f)^{2\mu}_{y^{2\mu+\varrho}} + \text{Const.}\times (f,f)^{2\mu+2}_{y^{2\mu+\varrho-2}}(yx)^2 + \cdots
\]

Every term on the right, apart from the first, contains the factor $(ab)^{2\mu+2}$, which is also retained if we now replace $y_1$ by $+c_2$ and $y_2$ by $-c_1$ and multiply by $c_x^{n-2\mu-\varrho}$. With reference to the notion of a modulus explained in no.~\XR{43}, we can therefore write this last equation, after carrying out the substitution, as follows:
\[
(ab)^{2\mu}(ac)^{2\mu+\varrho}\,a_x^{n-4\mu-\varrho}\,b_x^{n-2\mu}\,c_x^{n-2\mu-\varrho}
\equiv \text{Const.}\times \big((f,f)^{2\mu}, f\big)^{2\mu+\varrho}\ \mathrm{mod.}\ (ab)^{2\mu+2}.
\]

If now $\varrho > 0$, and is thus at least equal to 1, then by the theorem given in no.~\XR{11} the term on the left also contains the factor $(ab)^{2\mu+2}$, and accordingly we have as a first result:
\weq{I}{\big((f,f)^{2\mu}, f\big)^{2\mu+\varrho} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \quad \mu < \dfrac{n}{4}, \quad \varrho > 0.}

But this equation still holds when $\varrho = 0$, provided only that $n > 4\mu$, say $n = 4\mu + \lambda$. For the proof we then start from the symbolic product $(ab)^{2\mu-1}\,a_y^{n-2\mu+1}\,b_x^{n-2\mu+1} = (ab)^{2\mu-1}\,a_y^{2\mu+\lambda+1}\,b_x^{2\mu+\lambda+1}$\,\footnote{Translator's note: The starting product for (II) should be \ensuremath{(ab)^{2\mu-1}a_y^{2\mu+1}a_x^\lambda b_x^{n-2\mu+1}}. The first surviving summand takes one \ensuremath{y} into \ensuremath{(yx)}, leaving a polar of order \ensuremath{2\mu} in \ensuremath{y}. The printed starting product instead leaves order \ensuremath{2\mu+\lambda}.}
\Folio{107}and expand it in series (VIII). Here again all the odd transvectants on the right vanish, while the elementary covariants $(f,f)^{2\mu+2k}$, $k > 0$, are different from 0. If we then once more replace $y_1$ by $c_2$ and $y_2$ by $-c_1$ and multiply by $c_x^{n-2\mu-1}$, we obtain\footnote{Translator's note: The corrected starting product gives the left-hand side \ensuremath{(ab)^{2\mu-1}(ac)^{2\mu+1}a_x^\lambda b_x^{2\mu+\lambda+1}c_x^{n-2\mu-1}}; the printed left-hand side has degree \ensuremath{n+\lambda} in \ensuremath{c}, not \ensuremath{n}.}:
\[
(ab)^{2\mu-1}(ac)^{2\mu+\lambda+1}\,b_x^{2\mu+\lambda+1}\,c_x^{n-2\mu-1}
\equiv \text{Const.}\times \big((f,f)^{2\mu}, f\big)^{2\mu}\ \mathrm{mod.}\ (ab)^{2\mu+2},
\]
or, since the term on the left, on account of $(ac)^{2\mu+1}$, is itself $\equiv\ \mathrm{mod.}\ (ab)^{2\mu+2}$,\footnote{Translator's note: A \ensuremath{0} is missing after \ensuremath{\equiv}; the term is congruent to zero, as asserted in (II).} we have:
\weq{II}{\big((f,f)^{2\mu}, f\big)^{2\mu} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \quad \mu < \dfrac{n}{4}.}

This equation also holds when $n = 4\mu$, i.e. when $\lambda = 0$. The only question now is whether equation (I) also holds for $n = 4\mu$. In this case no factor $(ac)^{2\mu+\varrho}$ occurs beside $(ab)^{2\mu}$, and to decide the question we can no longer start from the term $\bar G_0$ used there. Instead we now use the symbolic product:
\[
P = (ab)^{2\mu-1}(ac)^{2\mu+1}(bc)^\varrho\,b_x^{2\mu-1-\varrho}\,c_x^{2\mu-1-\varrho},
\]
which arises from the term of the polar $\overline{\overline{G}}_0 = (ab)^{2\mu-1}\,a_y^{2\mu+1}\,b_y^\varrho\,b_x^{2\mu+1-\varrho}$ for $y_1 = c_2$,
$y_2 = -c_1$.\footnote{Translator's note: In \ensuremath{P} and on the left of the congruence below, the exponent of \ensuremath{b_x} should be \ensuremath{2\mu+1-\varrho}, as in the polar term. Substituting for \ensuremath{y} does not change this exponent; the printed exponent gives total degree \ensuremath{4\mu-2} in \ensuremath{b} instead of \ensuremath{4\mu}.} The series expansion gives:
\[
\begin{aligned}
\overline{\overline{G}}_0 &= (f,f)^{2\mu-1}_{y^{2\mu+\varrho+1}} + \text{Const.}\,(f,f)^{2\mu}_{y^{2\mu+\varrho}}(yx) \\
&\qquad + \text{Const.}\times (f,f)^{2\mu+1}_{y^{2\mu+\varrho-1}}(yx)^2 + \cdots
\end{aligned}
\]

From this, after carrying out the substitution, we obtain:
\[
(ab)^{2\mu-1}(ac)^{2\mu+1}(bc)^\varrho\,b_x^{2\mu-1-\varrho}\,c_x^{2\mu-1-\varrho}
\equiv \text{C.}\,\big((f,f)^{2\mu}, f\big)^{2\mu+\varrho}\ \mathrm{mod.}\ (ab)^{2\mu+2}.
\]

This equation holds as long as $\varrho \leqq 2\mu - 1$, and accordingly under this condition one always has:
\weq{III}{\big((f,f)^{2\mu}, f\big)^{2\mu+\varrho} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \quad n = 4\mu.}

But if $\varrho = 2\mu$, no symbolic product $P$ exists; in this case, however, $\big((f,f)^{2\mu}, f\big)^{4\mu}$ is the invariant $j$, which therefore cannot be transformed into any other symbolic product. If we now include this invariant among the moduli, however, we can combine the three equations (I), (II), (III) into one:
\weq{IV}{U = \big((f,f)^{2\mu}, f\big)^{2\mu+\varrho} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \; j,}
where now $n \geqq 4\mu$, and $\varrho \leqq 2\mu$ is possible.

Now every transvectant $U$ possesses a term
\[
G = (ab)^{2\mu}(ac)^{2\mu}\cdot Q,
\]
where $Q$ contains the remaining symbolic factors. On the other hand, by no.~\XR{44} every term of $U$ can be represented by $U$ itself and by transvectants
\Folio{108}of forms which arise by convolution from $(f,f)^{2\mu} = (ab)^{2\mu}\,a_x^{n-2\mu}\,b_x^{n-2\mu}$ or from
$f = c_x^n$. But convolution of $c_x^n$ gives 0, while convolution of $(f,f)^{2\mu}$ gives a further bracket factor $(ab)$. Accordingly:
\[
G - U \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2},
\]
or, since $U$ itself is $\equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}$, $j$,
\[
G \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \; j.
\]
But all symbolic products with the factor $(ab)^{2\mu}(ac)^{2\mu}$ may be thought of as arising from $G$ by convolution with other forms. Hence we can finally assert:
\[
(ab)^{2\mu}(ac)^{2\mu}\cdot R \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \; j,
\]
where $R$ is now a product of any symbolic factors. The theorem stated at the outset is thus proved. The transvectants $\big((f,f)^{2\mu}, (f,f)^{2\mu}\big)^{2\mu}$ in particular yield symbolic products $G$ of this kind; and accordingly:
\[
U_1 = \big((f,f)^{2\mu}, (f,f)^{2\mu}\big)^{2\mu} \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}, \; j,
\]
since here, as before, $G - U_1 \equiv 0\ \mathrm{mod.}\ (ab)^{2\mu+2}$.

\Art{99}{99}{99. On Cayley's or Bézout's method of forming the discriminant}\textit{On Cayley's or Bézout's method of
forming the discriminant.} As is well known (compare also vol. I, no.~173), the discriminant of a form of the $n^{\text{th}}$ order is equal, up to a numerical factor, to the resultant of the two first partial derivatives of the form. But instead of forming the resultant directly from these two forms of the $(n-1)^{\text{th}}$ order, as Sylvester did, Bézout and Cayley reduced the two equations of the $(n-1)^{\text{th}}$ order to $(n-1)$ equations of the $(n-2)^{\text{th}}$ order and thus appreciably lowered the order of the elimination determinant. (Compare vol. I, nos.~150--152.) We shall now carry out this reduction by symbolic means as well, in order to make use of it later in forming the discriminants of forms of the fourth, fifth, and sixth orders.

Suppose that the given form $f = a_x^n$ has the double root $\alpha$. Then $f$ as well as $f_1$ and $f_2$ vanish for $x = \alpha$, i.e.:
\begin{gather*}
(a\alpha)^n = 0 \tag{1}\\
(a\alpha)^{n-1}\,a_x = 0. \tag{2}
\end{gather*}

From the second of these equations the third also follows\footnote{Translator's note: The right-hand side of (3) should read \ensuremath{\lambda\alpha_x^2}. The conclusion is proportionality to the square of the linear form, as stated on the next page.}:
\weq{3}{(a\alpha)^{n-2}\,a_x^2 = \lambda \alpha^2.}
For if one forms the Jacobian of this quadratic form $(a\alpha)^{n-1}\,a_x^2 = c_x^2$ with the linear form $\alpha_x$,\footnote{Translator's note: The quadratic is \ensuremath{(a\alpha)^{n-2}a_x^2}, as in (3). In the next display the last product should be \ensuremath{(a\alpha)^{n-1}a_x}: taking the Jacobian creates one bracket and leaves one linear factor from the quadratic. Its vanishing is then (2).} one obtains:
\[
(c_x^2, \alpha_x) = \big((a\alpha)^{n-2}\,a_x^2, \alpha_x\big) = (a\alpha)^{n-1}\,\alpha_x = 0,
\]
\Folio{109}i.e. this Jacobian vanishes identically. From this identity $(c\alpha)c_x = 0$ it follows immediately by comparing coefficients:
\[
\bar{c}_0\alpha_2 - \bar{c}_1\alpha_1 = 0 \quad \text{and} \quad \bar{c}_1\alpha_2 - \bar{c}_2\alpha_1 = 0,
\]
or\footnote{Translator's note: The \ensuremath{c_i} in these ratios should carry bars: solving the preceding two coefficient equations gives ratios of the coefficients \ensuremath{\bar c_i}.}:
\[
\frac{c_1}{c_0} = \frac{\alpha_2}{\alpha_1}, \quad \frac{c_2}{c_0} = \frac{\alpha_2^2}{\alpha_1^2},
\]
and with this the fact stated in (3) is established, that the quadratic form $c_x^2$ is proportional to the square of the linear form $\alpha_x$.

Any two of the three equations (1), (2), (3) thus give the conditions for $\alpha$ to be a double root of $f$; in particular, from identity (2) there arise two equations of the $(n-1)^{\text{th}}$ order in $\alpha$, which, following Cayley and Bézout, we shall now reduce to $(n-1)$ equations of the $(n-2)^{\text{th}}$ order. For this purpose we replace $x$ in (2) by $b$ and $\alpha$ by $y$, then multiply by $b_x^{n-1}$ and expand the resulting form in series (VIII). Since all the odd transvectants in it vanish, we obtain\footnote{Translator's note: Read \ensuremath{\binom{n-1}{3}^{\,2}} for the numerator \ensuremath{\left(\frac{n-1}{3}\right)^2}. This summand uses the binomial coefficient for choosing three factors on each side, after the initial bracket has been taken out.}:
\[
(ab)\,a_y^{n-1}b_x^{n-1} = \frac{n-1}{2}(f,f)^2_{y^{n-2}}(yx) + \frac{\left(\dfrac{n-1}{3}\right)^2}{\dbinom{2n-4}{3}}(f,f)^4_{y^{n-4}}(yx)^3 + \cdots
\]

If we now replace $y$ by $\alpha$ again, the left-hand side of this equation vanishes by (2). We then divide the equation by $\alpha_x$ and replace the first of the transvectants on the right by its first term, regarding the transvectant as expanded into this term and lower transvectants. We combine the latter with the corresponding transvectants already present on the right, while transferring the first term of $((f,f)^2, \alpha_x^{n-2})^{n-2}$ to the left-hand side; we thus obtain\footnote{Translator's note: Read \ensuremath{6} for \ensuremath{\sigma}. The inner transvectants proceed through the even orders, and with \ensuremath{\alpha_x^{n-6}} the second term on the right has the required order \ensuremath{n-2} in \ensuremath{x} only if \ensuremath{\sigma=6}.}:
\[
(ab)^2(a\alpha)^{n-2}b_x^{n-2} = c_0\left((f,f)^4,\alpha_x^{n-4}\right)^{n-4}\alpha_x^2 + c_1\left((f,f)^\sigma,\alpha_x^{n-6}\right)^{n-6}\cdot\alpha_x^4 + \cdots,
\]
where $c_0, c_1, \ldots$ now differ from the constants above. But this last identity represents $(n-1)$ equations of the $(n-2)^{\text{th}}$ order in $\alpha$, and the desired reduction has thus been effected. The determinant of these $(n-1)$ homogeneous equations for the $(n-1)$ unknowns $\alpha^{n-2}, \alpha^{n-3}, \ldots \alpha^2, \alpha, 1$ vanishes identically, and since it is of degree $2(n-1)$ in the coefficients, it can differ from the discriminant only by a numerical factor.

\NextFolio{110}\SecMark{Proof that every invariant and covariant can be represented by a symbolic product}\GSec{9}{Proof that every invariant and covariant can be represented by a symbolic product.}

\Art{100}{100}{100. Statement of the problem for a binary form}\textit{Statement of the problem for a binary form.} We have already seen in \S~1 of this volume that every symbolic product, provided only that it contains the symbols in the proper numbers, represents a simultaneous invariant or covariant, as the case may be, of several given forms. This sufficed for the investigations up to this point. But the investigations that now follow require the converse theorem to hold: every invariant and covariant of a form or of a simultaneous system of forms can be represented by a symbolic product. We shall now prove this theorem in two different ways, not only for binary forms but also for forms with any number of variables. In the proof we may restrict ourselves to invariants of a single form. For on the one hand it will be seen that the assumption of a simultaneous invariant of several forms would change the proof only quantitatively, not qualitatively; and on the other hand, as regards the corresponding proof for covariants, it follows immediately from that for invariants by reason of the cogredience of the series of symbols $a_2, -a_1; b_2, -b_1;$ etc., with the series of variables $x_1,
x_2$ (compare no.~\XR{4}). For if $\Phi$ is a simultaneous covariant of the $m^{\text{th}}$ order in $x$ of the forms
$f, \varphi, \psi, \chi \ldots$, and $g = g_1x_1 + g_2x_2$ is any linear form, then the transvectant $(\Phi, g^m)^m$ is an invariant. If this invariant can now be represented by a symbolic product, the covariant, which is obtained from it again by the substitution $x_1 = -g_2, x_2 = g_1$, has the analogous symbolic product as its representative.\footnote{Translator's note: With the transvectant in the stated order, the printed substitution recovers the covariant up to the factor \ensuremath{(-1)^m}: a bracket with \ensuremath{g} gives \ensuremath{a_1g_2-a_2g_1}. For exact recovery without this factor the relation is \ensuremath{x_1=g_2,\ x_2=-g_1}. The representability argument is unchanged.}

Let now $i$ be an invariant of the $\mu^{\text{th}}$ degree in the coefficients of the form
\[
\begin{aligned}
f &= \bar{a}_0x_1^n + \binom{n}{1}\bar{a}_1x_1^{n-1}x_2 + \binom{n}{2}\bar{a}_2x_1^{n-2}x_2^2 + \cdots + \bar{a}_nx_2^n\\
&= a_x^n = b_x^n = c_x^n = \ldots \text{etc.}
\end{aligned}
\]

Under the transformation
\[
x_1 = \xi_1y_1 + \eta_1y_2, \quad x_2 = \xi_2y_1 + \eta_2y_2
\]
with modulus
\[
\Delta = (\xi\eta)
\]
this form $f$ passes into the form\footnote{Translator's note: In the term with \ensuremath{\bar{A}_2}, read \ensuremath{y_1^{n-2}y_2^2}. The transformed form is homogeneous of order \ensuremath{n}, and this is the term with two factors of \ensuremath{y_2} in the binomial expansion.}
\[
\begin{aligned}
F &= \bar{A}_0y_1^n + \binom{n}{1}\bar{A}_1y_1^{n-1}y_2 + \binom{n}{2}\bar{A}_2y_1^{n-2}y_2 + \cdots + \bar{A}_ny_2^n\\
&= (a_\xi y_1 + a_\eta y_2)^n = (b_\xi y_1 + b_\eta y_2)^n = \ldots \text{etc.},
\end{aligned}
\]
\Folio{111}and we know (cf. no.~\XR{3}) that the relation between the transformed actual
and symbolic coefficients is
\[
\bar{A}_k = a_\xi^{n-k}a_\eta^k
\]
just as the relation between the coefficients of the original form is
\[
\bar{a}_k = a_1^{n-k}a_2^k.
\]
If now the invariant of the original form $f$ has the expression
\[
i = \chi(\bar{a}),
\]
then, by the definition of an invariant, the expression formed from the
coefficients $\bar{A}$ of $F$,
\[
J = \chi(\bar{A})
\]
must agree with the original expression up to a power of the modulus of
the transformation; i.e. the condition that $i$ be an invariant is
expressed by the equation
\weq{I}{J = i\cdot\Delta^\varrho = i\cdot(\xi\eta)^\varrho.}

We now assert: ``The function thus defined,
\[
i = \chi(a)
\]
can be represented by a symbolic product or a sum of such products.''\footnote{Translator's note: In the notation of the preceding definition, this should read \ensuremath{i=\chi(\bar{a})}; the arguments of \ensuremath{\chi} are the actual coefficients.}

\Art{101}{101}{101. Rewriting the defining equation (I) of an invariant}\textit{Rewriting the defining equation (I) of an invariant.} It follows
first from the identity (I) that $i$, as a function of the coefficients
$\bar{a}$, must be homogeneous and isobaric of weight $\varrho$.
(Cf. no.~\XR{8}.) If, therefore, into this homogeneous integral function $i$
of the coefficients $\bar{a}$ one introduces the symbolic coefficients
\[
\bar{a}_k = a_1^{n-k}a_2^k = b_1^{n-k}b_2^k = c_1^{n-k}c_2^k \ldots
\]
then $i$ is a sum of terms $G_k$, each of the form
\[
G_k = \lambda_k \cdot a_1^{n-k}a_2^k \cdot b_1^{n-k}b_2^k \cdots r_1^{n-\pi}r_2^\pi \cdot t_1^{n-\pi}t_2^\pi \cdots s_1^{n-\nu}s_2^\nu \cdots \text{etc.}
\]
Here $\lambda_k$ is a definite numerical coefficient. If in this expression
we now replace $a_1, b_1, r_1, t_1 \ldots$ etc. by $a_\xi, b_\xi, r_\xi t_\xi \ldots$ etc.\footnote{Translator's note: Read \ensuremath{r_\xi, t_\xi} in the replacement list. They are separate entries, corresponding to \ensuremath{r_1} and \ensuremath{t_1}.}
and likewise $a_2,
b_2, r_2, t_2 \ldots$ etc. by $a_\eta, b_\eta, r_\eta, t_\eta \ldots$ etc., we obtain the corresponding term
\weq{1}{\bar{G}_k = \lambda_k a_\xi^{n-k}a_\eta^k \cdot b_\xi^{n-k}b_\eta^k \cdots r_\xi^{n-\pi}r_\eta^\pi \cdot t_\xi^{n-\pi}t_\eta^\pi \cdots s_\xi^{n-\nu}s_\eta \cdots \text{etc.}}
of the invariant $J$.\footnote{Translator's note: In (1), read \ensuremath{s_\xi^{n-\nu}s_\eta^\nu} for the last factor shown. Replacing \ensuremath{s_2} by \ensuremath{s_\eta} leaves the exponent \ensuremath{\nu} unchanged.}
It contains $\varrho$ factors linear in $\xi$ and as many linear in $\eta$;
we can therefore write it more briefly as\footnote{Translator's note: With the numerical coefficient kept separate, the shorthand should read \ensuremath{\bar{G}_k=\lambda_k m^\varrho_{k,\xi}n^\varrho_{k,\eta}}, as required by (1) and the sum in (2).}
\[
\bar{G}_k = m^\varrho_{k,\xi}\,n^\varrho_{k,\eta}.
\]

\Folio{112}The invariant $J$ itself is then represented by
\weq{2}{J = \sum_1^s \lambda_k m^\varrho_{k,\xi}\cdot n^\varrho_{k,\eta}.}

The sum on the right is a homogeneous function of two sets of variable
parameters $\xi$ and $\eta$, and we can always represent it symbolically
by\footnote{Translator's note: The second parenthesis in (2a) should read \ensuremath{(\nu_1n_\eta^{(1)}+\nu_2n_\eta^{(2)}+\cdots+\nu_sn_\eta^{(s)})}. It is a sum like the first parenthesis, as the formulas for \ensuremath{q_1} and \ensuremath{q_2} in no.~\XR{102} also show.}
\weq{2a}{p^\varrho_\xi q^\varrho_\eta = (\mu_1m_\xi^{(1)} + \mu_2m_\xi^{(2)} + \cdots + \mu_sm_\xi^{(s)})^\varrho(\nu_1n_\eta^{(1)} + \nu_2n_\eta^{(2)} \cdots \nu_sn_\eta^{(s)})^\varrho}

provided only that we determine the numerical quantities $\mu_i$ and $\nu_i$
occurring on the right, in conjunction with the resulting multinomial
coefficients, in such a way that their respective products agree with the
numerical quantities $\lambda_k$ in (2).

If one substitutes this expression $p^\varrho_\xi q^\varrho_\eta$ for $J$ in identity
(I) of no.~\XR{100}, one obtains:
\weq{II}{p^\varrho_\xi q^\varrho_\eta = i\cdot(\xi\eta)^\varrho.}

With the identity thus transformed we can now give the desired proof in two
ways: first by applying the series expansion to the left-hand side of (II),
and secondly by applying the $\Omega$ process. The first proof cannot be
generalized further, but it is more instructive in that it shows how the
symbolic representation of an invariant follows directly from the series
expansion. The second proof, on the other hand, can be extended to the case
of arbitrarily many variables.

\Art{102}{102}{102. First proof}\textit{First proof.} In no.~\XR{81} we obtained, for a form $F$ with two
sets of cogredient variables, the series expansion
\[
F = r_x^m s_y^n = \sum C_{0k}(\overline{rs})^k_{y^{n-k}}(xy)^k
\]
Applying it to the left-hand side of identity (II) gives:
\weq{III}{p^\varrho_\xi q^\varrho_\eta = \sum_{k=0}^{k=\varrho} \frac{\binom{\varrho}{k}\binom{\varrho}{k}}{\binom{2\varrho-k+1}{k}}(\overline{pq})^k_{\eta^{\varrho-k}}(\xi\eta)^k.}

This series is unique; hence if we substitute the value of $p^\varrho_\xi q^\varrho_\eta$
from (III) into (II), the two sides must agree term by term. But since all of
the first $\varrho-1$ terms vanish on the right,\footnote{Translator's note: Read ``the first \ensuremath{\varrho} terms.'' The sum in (III) starts at \ensuremath{k=0}, and all terms with \ensuremath{0\leq k<\varrho} are absent on the right.}
the equation
\[
\sum \frac{\binom{\varrho}{k}\binom{\varrho}{k}}{\binom{2\varrho-k+1}{k}}\cdot(\overline{pq})^k_{\eta^{\varrho-k}}(\xi\eta)^k = i\cdot(\xi\eta)^\varrho
\]
gives at once:
\[
\FolioM{113}\frac{\binom{\varrho}{\varrho}\binom{\varrho}{\varrho}}{\binom{\varrho+1}{\varrho}}\,(\overline{pq})^\varrho\,(\xi\,\eta)^\varrho = i\,(\xi\,\eta)^\varrho,
\]
or
\[
\frac{1}{\varrho+1}(pq)^\varrho = i.
\]

The invariant $i$ is thus represented in the first instance by the symbolic
product $(pq)^\varrho$. But by equation (2a) of no.~\XR{101} we have:
\[
\begin{aligned}
p_1 &= \mu_1 m_1^{(1)} + \mu_2 m_1^{(2)} + \cdots + \mu_s m_1^{(s)}\\
p_2 &= \mu_1 m_2^{(1)} + \mu_2 m_2^{(2)} + \cdots + \mu_s m_2^{(s)}\\
q_1 &= \nu_1 n_1^{(1)} + \nu_2 n_1^{(2)} + \cdots + \nu_s n_1^{(s)}\\
q_2 &= \nu_1 n_2^{(1)} + \nu_2 n_2^{(2)} + \cdots + \nu_s n_2^{(s)}.
\end{aligned}
\]

If, therefore, one replaces in $(pq)$ the quantities $p_1\,p_2\,q_1\,q_2$ by
their values in terms of $m^{(k)}$ and $n^{(k)}$, $(pq)$ becomes
$\sum \mu_k \nu_\lambda (mn)$, and hence:
\[
(pq)^\varrho = \left\{\sum \mu_k \nu_\lambda (mn)\right\}^\varrho = \sum c_i \cdot (m_{k_1} n_{\lambda_1})^{\varrho_1} (m_{k_2} n_{\lambda_2})^{\varrho_2} \cdots -,
\]
where $\varrho_1 + \varrho_2 + \varrho_3 + \cdots = \varrho$.

Each product in the sum on the right represents a $\varrho^{\text{th}}$
transvectant of a product of $\varrho$ \gesperrt{linear} factors $a_\xi, b_\xi \ldots$
with a product of $\varrho$ linear factors $a_\eta, b_\eta\ldots$.
But such a transvectant can be represented, by no.~\XR{38} (I), by aggregates
of symbolic products, and hence the same holds for the form
$(pq)^\varrho = (\varrho + 1) \cdot i$.

\textit{Remark.} We have given this proof for the case in which $i$ is an
invariant of $f$ alone. One sees, however, that the assumption that $i$ is a
simultaneous invariant of $f$, $\varphi$, $\psi$ etc. cannot alter the
argument in any way, since it merely increases the number of symbols, on
which the proof just given does not depend. Hence every simultaneous
invariant can also be represented by a symbolic product.

\Art{103}{103}{103. Second proof}\textit{Second proof.} The form $p_\xi^\varrho q_\eta^\varrho$, like
the determinant $(\xi\eta)$, is a form in two sets of variable binary
parameters. If we now apply to identity (II) of no.~\XR{101} the process
\[
\Omega(f) = \frac{\partial^2 f}{\partial \xi_1 \partial \eta_2} - \frac{\partial^2 f}{\partial \eta_1 \partial \xi_2}
\]
then, on differentiating the right-hand side, we obtain by equation (II)
derived in no.~\XR{79}:\footnote{Translator's note: With \ensuremath{\Omega} as defined here, the left member should read \ensuremath{i\,\Omega((\xi\eta)^\varrho)}. The operator acts on the whole power, and direct differentiation gives the right member without any additional prefactor.}
\[
\varrho^2 i \Omega(\xi\eta)^\varrho = i \varrho (\varrho + 1) (\xi\eta)^{\varrho - 1},
\]
\Folio{114}and on subjecting the left-hand side to the same process we obtain:\footnote{Translator's note: The first member should read \ensuremath{\Omega(p_\xi^\varrho q_\eta^\varrho)} without the prefactor \ensuremath{\varrho^2}, since the two differentiations themselves supply that factor.}
\[
\begin{aligned}
\varrho^2 \cdot \Omega(p_\xi^\varrho q_\eta^\varrho) &= \varrho^2 p_1 q_2 \cdot p_\xi^{\varrho-1} q_\eta^{\varrho-1} - \varrho^2 p_2 q_1 \cdot p_\xi^{\varrho-1} q_\eta^{\varrho-1}\\
&= \varrho^2 (pq) p_\xi^{\varrho-1} q_\eta^{\varrho-1}.
\end{aligned}
\]

Thus identity (II) becomes:
\[
(\varrho + 1) \varrho \cdot (\xi\eta)^{\varrho-1} i = \varrho^2 (pq) p_\xi^{\varrho-1} q_\eta^{\varrho-1}.
\]
If one repeatedly subjects this new identity to the same process, one obtains:
\[
\begin{aligned}
(\varrho + 1) \varrho \cdot \varrho (\varrho - 1) \cdot (\xi\eta)^{\varrho-2} \cdot i &= \varrho^2 \cdot (\varrho - 1)^2 (pq)^2 p_\xi^{\varrho-2} q_\eta^{\varrho-2}\\
(\varrho + 1) \varrho (\varrho - 1) \cdot \varrho (\varrho - 1) (\varrho - 2) \cdot (\xi\eta)^{\varrho-3} \cdot i &= \varrho^2 (\varrho - 1)^2 (\varrho - 2)^2 (pq)^3 p_\xi^{\varrho-3} q_\eta^{\varrho-3}\\
&\quad \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ .
\end{aligned}
\]
and finally, after $\varrho$ applications of the $\Omega$ process,
\[
(\varrho + 1)!\, \varrho!\, i = (\varrho!)^2 \cdot (pq)^2,
\]
or
\[
i = \frac{1}{\varrho + 1} (p\varrho)^\varrho,
\]
a result which agrees with that obtained in the preceding proof.\footnote{Translator's note: In the first of these last two displays, read \ensuremath{(pq)^\varrho} for \ensuremath{(pq)^2}, since each application of \ensuremath{\Omega} contributes one bracket factor. Cancelling the factorials then gives \ensuremath{i=(pq)^\varrho/(\varrho+1)}, with \ensuremath{q}, not \ensuremath{\varrho}, as the second letter of the bracket.}

\Art{104}{104}{104. Generalization of the second proof; preliminary investigations}\textit{Generalization of the second proof; preliminary investigations.}
As already mentioned, the second proof can be extended to any number of
variables. It will suffice to extend it to the quinary case, since the line
of reasoning and the calculation follow the proof just given for binary
forms very closely and are exactly the same in the general case. Let then
\[
f = a_x^n = (a_1 x_1 + a_2 x_2 + a_3 x_3 + a_4 x_4 + a_5 x_5)^n = b_x^n = \text{etc.}
\]
be the symbolic expression for an integral homogeneous form in five
variables, and let $i = \chi(\bar a)$ be any invariant of it, expressed in
the actual coefficients $\bar a$ of $f$.

If we apply to $f$ the substitutions
\weq{I}{
\left.\begin{aligned}
x_1 &= \xi_1 y_1 + \eta_1 y_2 + \zeta_1 y_3 + \lambda_1 y_4 + \tau_1 y_5\\
x_2 &= \xi_2 y_1 + \eta_2 y_2 + \zeta_2 y_3 + \lambda_2 y_4 + \tau_2 y_5\\
&\quad\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
x_5 &= \xi_5 y_1 + \eta_5 y_2 + \zeta_5 y_3 + \lambda_5 y_4 + \tau_5 y_5
\end{aligned}\right\},
}
then the original function $f$ passes into the form\footnote{Translator's note: The parenthesized linear expression should be raised to the power \ensuremath{n}, since (I) is being substituted into \ensuremath{a_x^n}.}
\[
\begin{aligned}
F &= (y_1 a_\xi + y_2 a_\eta + y_3 a_\zeta + y_4 a_\lambda + y_5 a_\tau) = A_y^n\\
&= B_y^n = C_y^n = \text{etc.}
\end{aligned}
\]

If, then, in $f$ the actual coefficients $\bar a$ were represented by
\[
\FolioM{115}a_{k\varrho\mu\nu\sigma} = a_1^{n-k} a_2^\varrho a_3^\mu a_4^\nu a_5^\sigma, \quad k = \varrho + \mu + \nu + \sigma,
\]
then in the transformed form $F$ the corresponding coefficient is
\[
A_{k\varrho\mu\nu\sigma} = a_\xi^{n-k} a_\eta^\varrho a_\zeta^\mu a_\lambda^\nu a_\tau^\sigma.
\]
Moreover, since the modulus of the transformation is given by the
determinant with five rows
\[
(\xi\eta\zeta\lambda\tau) =
\begin{vmatrix}
\xi_1 & \xi_2 & \xi_3 & \xi_4 & \xi_5\\
\eta_1 & \eta_2 & \eta_3 & \hdotsfor{2}\\
\zeta_1 & \hdotsfor{4}\\
\hdotsfor{5}\\
\tau_1 & \tau_2 & \tau_3 & \ldots & \tau_5
\end{vmatrix}
= \Delta
\]
the analytical expression for the definition of an invariant in the quinary
case becomes:
\weq{I}{J = i (\xi\eta\zeta\lambda\tau)^\varrho.}
Here $i$ is precisely the same homogeneous function of the sets of symbols
$a_1 a_2 \ldots a_5$; $b_1 b_2 \ldots b_5$; $\ldots$ etc., that $J$ is of the
sets of symbols $a_\xi a_\eta a_\zeta a_\lambda a_\tau$;
$b_\xi b_\eta b_\zeta b_\lambda b_\tau$; $\ldots$ etc. Each individual
term $\bar G_k$ of $J$ is homogeneous of the $\varrho^{\text{th}}$
order in each of the five sets of variables $\xi\eta\zeta\lambda\tau$,
and we can therefore represent it symbolically as before by
\[
\bar G_k = \lambda_k\, r_\xi^\varrho\, s_\eta^\varrho\, t_\zeta^\varrho\, u_\lambda^\varrho\, v_\tau^\varrho,
\]
where $\lambda_k$ is a numerical coefficient.

Hence the sum of all these terms, i.e. the invariant, can also be represented
in the first instance by the symbolic expression
\[
J = p_\xi^\varrho\, q_\eta^\varrho\, m_\zeta^\varrho\, n_\lambda^\varrho\, k_\tau^\varrho
\]
Identity (I) can therefore also be written in the form:
\weq{II}{p_\xi^\varrho\, q_\eta^\varrho\, m_\zeta^\varrho\, n_\lambda^\varrho\, k_\tau^\varrho = i (\xi\eta\zeta\lambda\tau)^\varrho.}

\Art{105}{105}{105. The Ω process for a form in any number of variables}\textit{The $\Omega$ process for a form in any number of variables.}
We now apply the $\Omega$ process to the identity last obtained. Apart from
a numerical factor, this process can be represented symbolically, for five
sets of quinary variables, by the determinant
\[
\Omega(f) =
\begin{vmatrix}
\dfrac{\partial f}{\partial \xi_1} & \dfrac{\partial f}{\partial \xi_2} & \dfrac{\partial f}{\partial \xi_3} & \dfrac{\partial f}{\partial \xi_4} & \dfrac{\partial f}{\partial \xi_5}\\[14pt]
\dfrac{\partial f}{\partial \eta_1} & \dfrac{\partial f}{\partial \eta_2} & \hdotsfor{3}\\[9pt]
\hdotsfor{5}\\[6pt]
\hdotsfor{5}\\[9pt]
\dfrac{\partial f}{\partial \tau_1} & \dfrac{\partial f}{\partial \tau_2} & \dfrac{\partial f}{\partial \tau_3} & \ldots & \dfrac{\partial f}{\partial \tau_5}
\end{vmatrix}
\]
\Folio{116}just as we were able to characterize it for forms with two sets of binary
variables by
\[
\Omega(f) =
\begin{vmatrix}
\dfrac{\partial f}{\partial \xi_1} & \dfrac{\partial f}{\partial \xi_2}\\[14pt]
\dfrac{\partial f}{\partial \eta_1} & \dfrac{\partial f}{\partial \eta_2}
\end{vmatrix}
\]
Here, as in the binary case, a term of the determinant is to be understood
not as a product of five first derivatives, but as a single fifth partial
derivative. The question now is how identity (II) is altered when we subject
its two sides to the process $\Omega$ as thus defined. We answer this
question step by step. For this purpose we first subject identity (II) to
the operations $\dfrac{\partial^2}{\partial \xi_1 \partial \eta_2}$ and
$\dfrac{\partial^2}{\partial \xi_2 \partial \eta_1}$, regarding all the other
variables as constant.

From the left-hand side the first operation gives:
\weq{1}{\frac{\partial^2}{\partial \xi_1 \partial \eta_2} (J_{\xi\eta}) = \varrho^2 \cdot p_\xi^{\varrho-1} q_\eta^{\varrho-1}\, m_\zeta^\varrho n_\lambda^\varrho k_\tau^\varrho \cdot p_1 q_2;}
whereas the right-hand side, apart from the factor $i$, becomes
\[
\frac{\partial^2}{\partial \xi_1 \partial \eta_2} (\xi\eta\zeta\lambda\tau)^\varrho = \frac{\partial\left[\varrho \cdot \Delta^{\varrho-1} \cdot \dfrac{\partial \Delta}{\partial \xi_1}\right]}{\partial \eta_2},
\]
hence\footnote{Translator's note: In (2), the coefficient \ensuremath{\varphi} of the second term should be \ensuremath{\varrho}; it is the prefactor in the preceding display and remains unchanged when the derivative falls on \ensuremath{\partial\Delta/\partial\xi_1}. Compare (3).}
\weq{2}{\frac{\partial^2 (\Delta^\varrho)}{\partial \xi_1 \partial \eta_2} = \varrho \cdot (\varrho - 1) \cdot \Delta^{\varrho-2} \cdot \frac{\partial \Delta}{\partial \xi_1} \cdot \frac{\partial \Delta}{\partial \eta_2} + \varphi \cdot \Delta^{\varrho-1} \cdot \frac{\partial^2 \Delta}{\partial \xi_1 \partial \eta_2}.
}

In just the same way, differentiation gives
\weq{3}{\frac{\partial^2 (\Delta^\varrho)}{\partial \xi_2 \partial \eta_1} = \varrho (\varrho - 1) \Delta^{\varrho-2} \cdot \frac{\partial \Delta}{\partial \xi_2} \cdot \frac{\partial \Delta}{\partial \eta_1} + \varrho \cdot \Delta^{\varrho-1} \cdot \frac{\partial^2 \Delta}{\partial \xi_2 \partial \eta_1},}
while the same operation performed on the left-hand side yields the result:
\weq{4}{\frac{\partial^2 (J_{\xi\eta})}{\partial \xi_2 \partial \eta_1} = \varrho^2 \cdot p_\xi^{\varrho-1} \cdot q_\eta^{\varrho-1}\, m_\zeta^\varrho n_\lambda^\varrho k_\tau^\varrho \cdot p_2 q_1}
Subtracting the fourth equation from the first, we obtain:
\weq{5}{\Omega(J_{\xi\eta}) = \varrho^2 p_\xi^{\varrho-1} q_\eta^{\varrho-1} m_\zeta^\varrho n_\lambda^\varrho k_\tau^\varrho (p_1 q_2 - q_1 p_2).}
Similarly, subtracting the third equation from the second gives
\weq{6}{\begin{aligned}
\Omega(\Delta^\varrho) &= \varrho (\varrho - 1) \Delta^{\varrho-2} \cdot \left\{\frac{\partial \Delta}{\partial \xi_1} \cdot \frac{\partial \Delta}{\partial \eta_2} - \frac{\partial \Delta}{\partial \xi_2} \cdot \frac{\partial \Delta}{\partial \eta_1}\right\}\\
&\quad + \varrho \cdot \Delta^{\varrho-1} \left\{\frac{\partial^2 \Delta}{\partial \xi_1 \partial \eta_2} - \frac{\partial^2 \Delta}{\partial \xi_2 \partial \eta_1}\right\}.
\end{aligned}}
\Folio{117}Now $\dfrac{\partial \Delta}{\partial \xi_i}$, $\dfrac{\partial \Delta}{\partial \eta_i}$,
$\dfrac{\partial^2 \Delta}{\partial \xi_i\, \partial \eta_k}$ are nothing other
than minors of the first or second order, respectively, of $\Delta$,
corresponding to the elements $\xi_i$, $\eta_i$, or to the product
$\xi_i \eta_k$, respectively; and we know from the theory of determinants,
first, that
\[
\frac{\partial^2 \Delta}{\partial \xi_2\, \partial \eta_1} = -\, \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2}
\]
and likewise that $\dfrac{\partial \Delta}{\partial \xi_1} \cdot \dfrac{\partial \Delta}{\partial \eta_2} - \dfrac{\partial \Delta}{\partial \xi_2} \cdot \dfrac{\partial \Delta}{\partial \eta_1}$
is nothing other than the minor of the $n - 2 = 3^{\text{rd}}$ order of the
adjoint determinant of $\Delta$, and that the value of this expression
is therefore given by (cf. no.~88, vol. I)
\[
\Delta \cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2}.
\]
If one inserts the values thus obtained in (6), the expression reduces to:
\[
\Omega(\Delta^{\varrho}) = \varrho(\varrho - 1)\cdot \Delta^{\varrho-1}\cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2} + 2\varrho \cdot \Delta^{\varrho-1}\cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2},
\]
or:
\weq{7}{\Omega(\Delta^{\varrho}) = \varrho(\varrho + 1)\cdot \Delta^{\varrho-1}\cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2}.}
Comparing equation (7), multiplied by $i$, with equation (5), we accordingly obtain
\weq{I}{\varrho^2\, p_{\xi}^{\varrho-1} \cdot q_{\eta}^{\varrho-1} m_{\zeta}^{\varrho} n_{\lambda}^{\varrho} k_{\tau}^{\varrho} \cdot (pq) = i \cdot \varrho\, (\varrho + 1)\, \Delta^{\varrho-1}\cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2}.}

\Art{106}{106}{106. We now investigate further the effect of the Ω process when the variable ζ is also brought in}\textit{We now investigate further the effect of the $\Omega$ process
when the variable $\zeta$ is also brought in}, with only $\eta$ and $\tau$ now regarded as constant.\footnote{Translator's note: The constant sets of variables here are \ensuremath{\lambda} and \ensuremath{\tau}, not \ensuremath{\eta} and \ensuremath{\tau}. The operations already involve \ensuremath{\xi} and \ensuremath{\eta}, and now also involve \ensuremath{\zeta}.}
For this purpose we differentiate the equations (I) of no.~\XR{105} partially
with respect to $\zeta_3$ and obtain on the left-hand side:
\weq{8}{\varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho}\, (p_1 q_2 - q_1 p_2) \cdot m_3,}
and on the right-hand side:
\weq{9}{i \cdot \varrho \cdot (\varrho + 1)(\varrho - 1) \cdot \Delta^{\varrho-2} \cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2} \cdot \frac{\partial \Delta}{\partial \zeta_3} + i \cdot \varrho \cdot (\varrho + 1) \cdot \Delta^{\varrho-1} \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}.}
By cyclic permutation of the numbers 1, 2, 3 we first obtain from the product (8)
\weq{10}{\varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho}\, (p_2 q_3 - q_2 p_3)\, m_1,}
and
\weq{11}{\varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho}\, (p_3 q_1 - q_3 p_1)\, m_2.}
In expression (9) the value of the second term is unchanged by this
permutation, since $\dfrac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}$,
$\dfrac{\partial^3 \Delta}{\partial \xi_2\, \partial \eta_3\, \partial \zeta_1}$,
$\dfrac{\partial^3 \Delta}{\partial \xi_3\, \partial \eta_1\, \partial \zeta_2}$
represent identical subdeterminants, signs included.

\Folio{118}In the first term, \gesperrt{before} making the cyclic permutation, I replace the product
\[
\Delta \cdot \frac{\partial^2 \Delta}{\partial \xi_1\, \partial \eta_2} \cdot \frac{\partial \Delta}{\partial \zeta_3}
\]
in accordance with the laws for minors of adjoint determinants
(cf. vol. I, § 7, nos.~87 and 88) by:
\weq{12}{\left(\frac{\delta \Delta}{\partial \xi_1} \cdot \frac{\delta \Delta}{\partial \eta_2} - \frac{\delta \Delta}{\partial \xi_2} \cdot \frac{\delta \Delta}{\partial \eta_1}\right) \cdot \frac{\delta \Delta}{\partial \zeta_3},}
from which cyclic permutation gives the expressions:
\begin{gather*}
\left(\frac{\delta \Delta}{\partial \xi_2} \cdot \frac{\delta \Delta}{\partial \eta_3} - \frac{\delta \Delta}{\partial \xi_3} \cdot \frac{\delta \Delta}{\partial \eta_2}\right) \cdot \frac{\delta \Delta}{\partial \zeta_1} \tag{13}\\
\left(\frac{\delta \Delta}{\partial \xi_3} \cdot \frac{\delta \Delta}{\partial \eta_1} - \frac{\delta \Delta}{\partial \xi_1} \cdot \frac{\delta \Delta}{\partial \eta_3}\right) \cdot \frac{\delta \Delta}{\partial \zeta_2}. \tag{14}
\end{gather*}
If we now add the results (8), (10), (11) obtained for the left-hand side by
cyclic permutation, we obtain:
\[
\Omega(J_{\xi\eta\zeta}) = \varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho} \cdot
\begin{vmatrix}
p_1 & p_2 & p_3\\
q_1 & q_2 & q_3\\
m_1 & m_2 & m_3
\end{vmatrix}.
\]
On the right-hand side, after the addition, we have in the first place three
times the second term of (9), and then, as the factor of
$i \cdot \varrho \cdot (\varrho+1)(\varrho-1)\, \Delta^{\varrho-3}$, the determinant
\[
\begin{vmatrix}
\dfrac{\partial \Delta}{\partial \xi_1} & \dfrac{\partial \Delta}{\partial \xi_2} & \dfrac{\partial \Delta}{\partial \xi_3}\\[14pt]
\dfrac{\partial \Delta}{\partial \eta_1} & \dfrac{\partial \Delta}{\partial \eta_2} & \dfrac{\partial \Delta}{\partial \eta_3}\\[14pt]
\dfrac{\partial \Delta}{\delta \zeta_1} & \dfrac{\partial \Delta}{\delta \zeta_2} & \dfrac{\partial \Delta}{\delta \zeta_3}
\end{vmatrix},
\]
which, as a minor of the second order of the adjoint determinant of
$\Delta$, has the value
\[
\Delta^2 \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}.
\]
If, therefore, one substitutes this value and equates the two sides, one
obtains finally:
\[
\begin{aligned}
\Omega(J_{\xi\eta\zeta}) &= \varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho} \cdot (pqm)\\
&= i \cdot \varrho \cdot (\varrho + 1)(\varrho - 1)\, \Delta^{\varrho-1} \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}\\
&\quad + i \cdot \varrho \cdot (\varrho + 1) \cdot 3\, \Delta^{\varrho-1} \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}
\end{aligned}
\]
or:
\weq{II}{\varrho^3 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho}\, k_{\tau}^{\varrho}\, (pqm) = i \cdot \varrho \cdot (\varrho + 1)(\varrho + 2) \cdot \Delta^{\varrho-1} \cdot \frac{\partial^3 \Delta}{\partial \xi_1\, \partial \eta_2\, \partial \zeta_3}}
\Folio{119}From result (I) of no.~\XR{105} and (II) just obtained, the law governing the
effect of the $\Omega$ process on a form in any number of variables is
now sufficiently clear. One sees that, when extended to all five variables,
it is given by the expression:
\weq{III}{\begin{aligned}
&\varrho^5 \cdot p_{\xi}^{\varrho-1}\, q_{\eta}^{\varrho-1}\, m_{\zeta}^{\varrho-1}\, n_{\lambda}^{\varrho-1}\, k_{\tau}^{\varrho-1}\, (pqmnk)\\
&\quad= i \cdot \varrho\, (\varrho + 1)(\varrho + 2)(\varrho + 3)(\varrho + 4)\, (\xi\eta\zeta\lambda\tau)^{\varrho-1}.
\end{aligned}}
If one now subjects (III) once more to the $\Omega$ process, one obtains:
\[
\begin{aligned}
&\varrho^5 \cdot (\varrho - 1)^5 \cdot p_{\xi}^{\varrho-2}\, q_{\eta}^{\varrho-2}\, m_{\zeta}^{\varrho-2}\, n_{\lambda}^{\varrho-2}\, k_{\tau}^{\varrho-2}\, (pqmnk)^2\\
&\quad= i \cdot \varrho \cdot (\varrho - 1) \cdot (\varrho + 1) \cdot \varrho \cdot (\varrho + 2)(\varrho + 1) \dots (\xi\eta\zeta\lambda\tau)^{\varrho-2}.
\end{aligned}
\]
If, therefore, one repeats the process $\varrho$ times, one finally obtains
the identity:
\[
(\varrho\,!)^5 \cdot (pqmnk)^{\varrho} = \varrho\, ! \, \frac{(\varrho+1)!}{1!}\, \frac{(\varrho+2)!}{2!}\, \frac{(\varrho+3)!}{3!}\, \frac{(\varrho+4)!}{4!}\, i
\]
or, quite generally for $m$ arbitrary variables,
\weq{IV}{(\varrho\,!)^m\, (pqmnk\dots)^{\varrho} = \varrho\, ! \, \frac{(\varrho+1)!}{1!}\, \frac{(\varrho+2)!}{2!} \dots \frac{(\varrho+m-1)!}{(m-1)!}\, i.}
This proves that the invariant $i$ of a function in any number of variables
can be represented symbolically by a product of bracket factors or a sum of
such products. The proof also holds if $i$ is a simultaneous invariant of
several forms in any number of variables.

\SecMark{Partial differential equations for covariants and invariants}\GSec{10}{Partial \Example{62}differential equations for covariants and invariants.}

\Art{107}{107}{107. Setting up the differential equations satisfied by an invariant i of a single form f = ax\^{}n}\textit{Setting up the differential equations satisfied by an invariant
$i$ of a single form $f = a_x^n$.} In § 1 we set up as the defining equation
of an invariant the equation:
\weq{I}{J = (\xi\eta)^{\varrho} \cdot i.}
Here $\varrho$ was the weight of the form $i$, and $J$ was precisely the
same integral and homogeneous function of the coefficients
\[
\bar A_k = a_{\xi}^{n-k} a_{\eta}^k
\]
of the linearly transformed form $F = A_y^n$ that $i$ was of the coefficients
\[
\bar a_k = a_1^{n-k} a_2^k
\]
of the original form $f = a_x^n$. This defining equation (I)
\Folio{120}must accordingly be the source of the differential equations to be
determined. Its right-hand side also indicates at once the path we are to
follow. For while $i$ is entirely independent of the four arbitrary
parameters of the transformation $\xi_1\, \xi_2\, \eta_1\, \eta_2$, the
other factor $\Delta^{\varrho} = (\xi\eta)^{\varrho}$ is a completely known
function of them, for which we can very easily set up differential
equations. For, as one sees at once, we have:
\weq{A}{\left.
\begin{aligned}
\frac{\partial \Delta}{\partial \xi_1}\, \xi_1 + \frac{\partial \Delta}{\partial \xi_2}\, \xi_2 &= \Delta\\
\frac{\partial \Delta}{\partial \xi_1}\, \eta_1 + \frac{\partial \Delta}{\partial \xi_2}\, \eta_2 &= 0\\
\frac{\partial \Delta}{\partial \eta_1}\, \xi_1 + \frac{\partial \Delta}{\partial \eta_2}\, \xi_2 &= 0\\
\frac{\partial \Delta}{\partial \eta_1}\, \eta_1 + \frac{\partial \Delta}{\partial \eta_2}\, \eta_2 &= \Delta
\end{aligned}
\right\}}
And these four equations now show us, as mentioned, the direction we have
to take in setting up our differential equation. For if we now subject
the defining equation (I) to the processes defined by these four equations,
then, using the results obtained under (A), we have:
\weq{I}{\left.
\begin{aligned}
\frac{\partial J}{\partial \xi_1}\, \xi_1 + \frac{\partial J}{\partial \xi_2}\, \xi_2 &= \varrho \cdot J\\
\frac{\partial J}{\partial \xi_1}\, \eta_1 + \frac{\partial J}{\partial \xi_2}\, \eta_2 &= 0\\
\frac{\partial J}{\partial \eta_1}\, \xi_1 + \frac{\partial J}{\partial \eta_2}\, \xi_2 &= 0\\
\frac{\partial J}{\partial \eta_1}\, \eta_1 + \frac{\partial J}{\partial \eta_2}\, \eta_2 &= \varrho \cdot J
\end{aligned}
\right\}.}
But $J$ contains the quantities $\xi$ and $\eta$ only in the fixed
combinations:
\weq{B}{\left.
\begin{aligned}
\bar A_0 &= a_{\xi}^n\\
\bar A_1 &= a_{\xi}^{n-1} a_{\eta}\\
\bar A_2 &= a_{\xi}^{n-2} a_{\eta}^2\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
\bar A_k &= a_{\xi}^{n-k} a_{\eta}^k\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}
\right\}}
and accordingly, in the system of equations (I), the differentiations must
first be carried out with respect to the quantities $A_k$, and hence this
system can also be written in the form:
\weq{II}{\FolioM{121}
\left.\begin{aligned}
\sum_{k=0}^{k=n} \frac{\partial J}{\partial \bar A_k}\left(\frac{\partial \bar A_k}{\partial \xi_1}\,\xi_1 + \frac{\partial \bar A_k}{\partial \xi_2}\,\xi_2\right) &= \varrho J\\
\sum \frac{\partial J}{\partial \bar A_k}\left(\frac{\partial \bar A_k}{\partial \xi_1}\,\eta_1 + \frac{\partial \bar A_k}{\partial \xi_2}\,\eta_2\right) &= 0\\
\sum \frac{\partial J}{\partial \bar A_k}\left(\frac{\partial \bar A_k}{\partial \eta_1}\,\xi_1 + \frac{\partial \bar A_k}{\partial \eta_2}\,\xi_2\right) &= 0\\
\sum \frac{\partial J}{\partial \bar A_k}\left(\frac{\partial \bar A_k}{\partial \eta_1}\,\eta_1 + \frac{\partial \bar A_k}{\partial \eta_2}\,\eta_2\right) &= \varrho J
\end{aligned}\right\}.
}
But since relations (B) give, partly by direct application of Euler's theorem and partly by a very simple calculation,
\[
\begin{aligned}
\frac{\partial \bar A_k}{\partial \xi_1}\,\xi_1 + \frac{\partial \bar A_k}{\partial \xi_2}\,\xi_2 &= (n-k)\,\bar A_k\\
\frac{\partial \bar A_k}{\partial \xi_1}\,\eta_1 + \frac{\partial \bar A_k}{\partial \xi_2}\,\eta_2 &= (n-k)\,\bar A_{k+1}\\
\frac{\partial \bar A_k}{\partial \eta_1}\,\xi_1 + \frac{\partial \bar A_k}{\partial \eta_2}\,\xi_2 &= k\,\bar A_{k-1}\\
\frac{\partial \bar A_k}{\partial \eta_1}\,\eta_1 + \frac{\partial \bar A_k}{\partial \eta_2}\,\eta_2 &= k\,\bar A_k,
\end{aligned}
\]
equations (II) immediately take the form:
\weq{II$_a$}{
\left.\begin{aligned}
\sum (n-k)\cdot \bar A_k\ \ \frac{\partial J}{\partial \bar A_k} &= \varrho J\\
\sum (n-k)\cdot \bar A_{k+1}\,\frac{\partial J}{\partial \bar A_k} &= 0\\
\sum k\cdot \bar A_{k-1}\,\frac{\partial J}{\partial \bar A_k} &= 0\\
\sum k\cdot \bar A_k\ \ \frac{\partial J}{\partial \bar A_k} &= \varrho J
\end{aligned}\right\}.
}
They hold for every value of $\xi$ and $\eta$; hence also for $\xi_1 = \eta_2 = 1$, $\xi_2 = \eta_1 = 0$.
For these values, however, $\bar A_k$ becomes $\bar a_k$ and consequently $J$ becomes $i$, giving finally the differential equations sought in the form:
\weq{III}{
\left.\begin{aligned}
n\,\frac{\partial i}{\partial \bar a_0}\,\bar a_0 + (n-1)\,\frac{\partial i}{\partial \bar a_1}\,\bar a_1 + (n-2)\,\frac{\partial i}{\partial \bar a_2}\,\bar a_2 + \cdots &= \varrho i\\
n\,\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + (n-1)\,\frac{\partial i}{\partial \bar a_1}\,\bar a_2 + (n-2)\,\frac{\partial i}{\partial \bar a_2}\,\bar a_3 + \cdots &= 0\\
1\,\frac{\partial i}{\partial \bar a_1}\,\bar a_0 + \phantom{(n{-}1)}2\,\frac{\partial i}{\partial \bar a_2}\,\bar a_1 + \phantom{(n{-}2)}3\,\frac{\partial i}{\partial \bar a_3}\,\bar a_2 + \cdots &= 0\\
1\,\frac{\partial i}{\partial \bar a_1}\,\bar a_1 + \phantom{(n{-}1)}2\,\frac{\partial i}{\partial \bar a_2}\,\bar a_2 + \phantom{(n{-}2)}3\,\frac{\partial i}{\partial \bar a_3}\,\bar a_3 + \cdots &= \varrho i
\end{aligned}\right\}.
}
\Folio{122}This system of partial differential equations, which every invariant
$i$ of a form $f = a_x^n$ satisfies, was already given by Cayley in vol.~47
of Crelle's Journal.

\textit{Remark.} Adding the first and fourth equations of system (III), one obtains:
\[
\frac{2\varrho i}{n} = \bar a_0\,\frac{\partial i}{\partial \bar a_0} + \bar a_1\,\frac{\partial i}{\partial \bar a_1} + \bar a_2\,\frac{\partial i}{\partial \bar a_2} + \cdots \bar a_n\,\frac{\partial i}{\partial \bar a_n}.
\]
On the other hand, by Euler's theorem, if $\mu$ is the degree of the
invariant $i$ in the coefficients of $f$, then
\[
\mu i = \bar a_0\,\frac{\partial i}{\partial \bar a_0} + \bar a_1\,\frac{\partial i}{\partial \bar a_1} + \bar a_2\,\frac{\partial i}{\partial \bar a_2} + \cdots \bar a_n\,\frac{\partial i}{\partial \bar a_n}.
\]
Hence for the weight $\varrho$ of the invariant $i$ we obtain the relation:
\[
\varrho = \frac{\mu \cdot n}{2}.
\]
Since $\varrho$ is always an integer, this equation shows moreover
that forms $f$ of odd order in $x$ can have only invariants $i$ of even
degree in the coefficients of $f$.

\Art{108}{108}{108. The system of differential equations is complete}\textit{The system of differential equations is complete.} If we denote
these four equations (III), after moving the quantity $\varrho i$ to the
right-hand side in equations (1) and (4),\footnote{Translator's note: Read ``to the left-hand side.'' The term must be subtracted from the left-hand expression to put the equations in the indicated form with zero on the right.}
by $A_1 = 0$,
$A_2 = 0$, $A_3 = 0$, $A_4 = 0$, we can show, as Clebsch first observed,
that this system of differential equations is complete, i.e. that applying
the differential equations to one another in the manner indicated, for example, by
\[
A_1(A_2) - A_2(A_1) = 0
\]
leads to no new differential equations, but only to linear combinations
of those already present. It will suffice to show this by an example, taking
$i$ to be, say, a power of the discriminant $\bar a_0 \bar a_2 - \bar a_1{}^2$
of a quadratic form. We then have:\footnote{Translator's note: The displayed term \ensuremath{-2i} is for the first power of the discriminant. For its \ensuremath{m}th power it reads \ensuremath{-2mi}, since the diagonal derivative gives twice the discriminant on the first power and obeys the product rule.}
\[
\begin{aligned}
A_1 &= 2\,\frac{\partial i}{\partial \bar a_0}\,\bar a_0 + \frac{\partial i}{\partial \bar a_1}\,\bar a_1 - 2i = 0\\
A_2 &= 2\,\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + \frac{\partial i}{\partial \bar a_1}\,\bar a_2 \phantom{{}-2i{}} = 0.
\end{aligned}
\]
Consequently we have
\[
\FolioM{123}\begin{aligned}
0 = {}& A_1(A_2) - A_2(A_1)\\
= {}& 2\bar a_0\,\frac{\partial\left[2\dfrac{\partial i}{\partial \bar a_0}\,\bar a_1 + \dfrac{\partial i}{\partial \bar a_1}\,\bar a_2\right]}{\partial \bar a_0} + \bar a_1\,\frac{\partial\left[2\dfrac{\partial i}{\partial \bar a_0}\,\bar a_1 + \dfrac{\partial i}{\partial \bar a_1}\,\bar a_2\right]}{\partial \bar a_1} - 2i\left[2\,\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + \frac{\partial i}{\partial \bar a_1}\,\bar a_2\right]\\
& - 2\bar a_1\,\frac{\partial\left[2\dfrac{\partial i}{\partial \bar a_0}\,\bar a_0 + \dfrac{\partial i}{\partial \bar a_1}\,\bar a_1 - 2i\right]}{\partial \bar a_0} - \bar a_2\cdot\frac{\partial\left[2\dfrac{\partial i}{\partial \bar a_0}\,\bar a_0 + \dfrac{\partial i}{\partial \bar a_1}\,\bar a_1 - 2i\right]}{\partial \bar a_1}\\
= {}& 4\bar a_0\bar a_1\,\frac{\partial^2 i}{\partial \bar a_0{}^2} + 2\bar a_0\bar a_2\,\frac{\partial^2 i}{\partial \bar a_0 \partial \bar a_1} + 2\bar a_1{}^2\,\frac{\partial^2 i}{\partial \bar a_0 \partial \bar a_1} + \bar a_1\bar a_2\,\frac{\partial^2 i}{\partial \bar a_1{}^2}\\
& - 4\bar a_1 i\,\frac{\partial i}{\partial \bar a_0} - 2\bar a_2 i\,\frac{\partial i}{\partial \bar a_1}\\
& - 4\bar a_0\bar a_1\,\frac{\partial^2 i}{\partial \bar a_0{}^2} - 2\bar a_0\bar a_2\,\frac{\partial^2 i}{\partial \bar a_0 \partial \bar a_1} - 2\bar a_1{}^2\,\frac{\partial^2 i}{\partial \bar a_0 \partial \bar a_1} - \bar a_1\bar a_2\,\frac{\partial^2 i}{\partial \bar a_1{}^2}\\
& + 4\bar a_1\,\frac{\partial i}{\partial \bar a_0} + 2\bar a_2\,\frac{\partial i}{\partial \bar a_1}\\
= {}& -2i\left\{2\,\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + \frac{\partial i}{\partial \bar a_1}\,\bar a_2\right\} + 2\left\{\frac{\partial i}{\partial \bar a_0}\,\bar a_1 + \frac{\partial i}{\partial \bar a_1}\,\bar a_2\right\}.
\end{aligned}
\]
One sees that the whole right-hand side reduces to\footnote{Translator's note: Merely collecting the preceding printed terms would require a factor \ensuremath{2} in the first term of the second brace. In the operator calculation itself, the multiplier \ensuremath{-2i} must be \ensuremath{-2}, and the derivatives of the coefficient factors must also be retained. The latter contribute in all \ensuremath{-2\bar a_1\,\partial i/\partial\bar a_0-\bar a_2\,\partial i/\partial\bar a_1}. The second derivatives and the constant-multiplier terms cancel. The commutator on \ensuremath{i} thus gives \ensuremath{0=-A_2}, not the printed reduction.}
\[
0 = -2i\,A_2 + 2A_2 = 2A_2\cdot(1-i),
\]
i.e. the differential equation $A_1(A_2) - A_2(A_1) = 0$ is the same as
$A_2 = 0$.

Clebsch gave the general proof on p.~310 of his ``Binary Forms''.

\textit{Remark.} New differential equations are added to the four only
when it is a question of characterizing particular invariants. Thus Brioschi
set up additional special differential equations to characterize
discriminants and resultants.
(See also Nöther's investigations in Faà di Bruno, translated by Walter,
p.~275.)

\Art{109}{109}{109. Differential equations for simultaneous invariants and covariants}\textit{Differential equations for simultaneous invariants and covariants.}
There is now no difficulty in writing down directly a system of differential
equations for simultaneous invariants $i$. For if
$i$ is a simultaneous invariant of the $s$ forms
\[
f_1,\ f_2,\ f_3,\ \cdots f_s
\]
of orders $n_1$, $n_2$, $n_3$, $\ldots n_s$ in $x$, with the respective coefficients
\[
\FolioM{124}a_k^{(1)},\quad a_k^{(2)},\quad \bar a_k^{(3)},\quad \cdots a_k^{(s)}
\]
then it follows directly from the derivation of these differential equations
that in this case they must take the form:\footnote{Translator's note: The coefficient list should carry a bar in every set, and the third row of (IV) should have \ensuremath{\bar a_0^{(\lambda)}} and \ensuremath{\bar a_1^{(\lambda)}}. The coefficients are the same normalized coefficients as in (III). Also, in the first two rows the order in the \ensuremath{\lambda}th summand is \ensuremath{n_\lambda}, not a fixed \ensuremath{n}, since (III) is applied separately to each form.}
\weq{IV}{
\left.\begin{aligned}
\sum_{\lambda=1}^{\lambda=s}\left(n\cdot\frac{\partial i}{\partial \bar a_0{}^{(\lambda)}}\,\bar a_0^{(\lambda)} + (n-1)\,\frac{\partial i}{\partial \bar a_1{}^{(\lambda)}}\,\bar a_1^{(\lambda)} + (n-2)\,\frac{\partial i}{\partial \bar a_2{}^{(\lambda)}}\,\bar a_2^{(\lambda)}\ldots\right) &= \varrho\cdot i\\
\sum_{\lambda=1}^{\lambda=s}\left(n\cdot\frac{\partial i}{\partial \bar a_0{}^{(\lambda)}}\,\bar a_1^{(\lambda)} + (n-1)\,\frac{\partial i}{\partial \bar a_1{}^{(\lambda)}}\,\bar a_2^{(\lambda)} + \cdots\cdots\cdots\cdots\right) &= 0\\
\sum_{\lambda=1}^{\lambda=s}\left(1\cdot\frac{\partial i}{\partial \bar a_1{}^{(\lambda)}}\,a_0^{(\lambda)} + \phantom{(n-1)}2\cdot\frac{\partial i}{\partial \bar a_2{}^{(\lambda)}}\,a_1^{(\lambda)} + \cdots\cdots\cdots\right) &= 0\\
\sum_{\lambda=1}^{\lambda=s}\left(1\cdot\frac{\partial i}{\partial \bar a_1{}^{(\lambda)}}\,\bar a_1^{(\lambda)} + \phantom{(n-1)}2\cdot\frac{\partial i}{\partial \bar a_2{}^{(\lambda)}}\,\bar a_2^{(\lambda)} + \cdots\cdots\cdots\cdots\right) &= \varrho\cdot i
\end{aligned}\right\}.
}

Now, since for every covariant\GNote{See also Clebsch, ``Binary Forms'', p.~315, and these Lectures, no.~\XR{100}.} one can substitute an invariant
formed by enlarging the simultaneous system by as many linear forms as
there are sets of variables in the covariant, every covariant likewise
satisfies a simultaneous system (IV) of differential equations. If one
wishes to separate out the terms in them that contain derivatives with
respect to the variables, one may for a moment suppose the coefficients
$l^{(i)}$ of the linear forms introduced in place of the variables. The sums
corresponding to the four equations then appear on the left:
\[
\sum l_1\,\frac{\partial i}{\partial l_1},\quad \sum l_2\,\frac{\partial i}{\partial l_1},\quad \sum l_1\,\frac{\partial i}{\partial l_2},\quad \sum l_2\,\frac{\partial i}{\partial l_2}
\]
or, if we now replace $l_1$ by $x_2$, and $l_2$ by $-x_1$:
\[
\sum x_2\,\frac{\partial i}{\partial x_2},\quad -\sum x_1\,\frac{\partial i}{\partial x_2},\quad -\sum x_2\,\frac{\partial i}{\partial x_1},\quad \sum x_1\,\frac{\partial i}{\partial x_1},
\]
or finally, if $i$ is of total order $\sum \nu_i$ in the different sets of variables,
by Euler's theorem:
\[
\begin{aligned}
i\sum \nu_i - \sum x_1\,\frac{\partial i}{\partial x_1}, &\quad -\sum x_1\,\frac{\partial i}{\partial x_2},\\
-\sum x_2\,\frac{\partial i}{\partial x_1}, &\quad i\sum \nu_i - \sum x_2\,\frac{\partial i}{\partial x_2}.
\end{aligned}
\]
\Folio{125}The system (IV) of differential equations, therefore, if one further replaces $\varrho+\Sigma\nu$ there by $\varrho$, also takes the following form for covariants:\footnote{Translator's note: Read \ensuremath{n_\lambda} for \ensuremath{n_s} throughout (V), both in the inner summation limits and in the factors \ensuremath{n_s-k}. Each inner sum runs over the coefficients of the \ensuremath{\lambda}th form and uses its order.}
\weq{V}{\left.
\begin{aligned}
&\sum_{1}^{s}{}_{\lambda}\ \sum_{0}^{n_s-1}{}_{k}\ (n_s-k)\frac{\partial i}{\partial \bar a_k^{(\lambda)}}\bar a_k^{(\lambda)} - \sum x_1\frac{\partial i}{\partial x_1} = i\cdot\varrho\\
&\sum_{1}^{s}{}_{\lambda}\ \sum_{0}^{n_s-1}{}_{k}\ (n_s-k)\frac{\partial i}{\partial \bar a_k^{(\lambda)}}\bar a_{k+1}^{(\lambda)} - \sum x_1\frac{\partial i}{\partial x_2} = 0\\
&\sum_{1}^{s}{}_{\lambda}\ \sum_{1}^{n_s}{}_{k}\ k\cdot\frac{\partial i}{\partial \bar a_k^{(\lambda)}}\bar a_{k-1}^{(\lambda)} - \sum x_2\frac{\partial i}{\partial x_1} = 0\\
&\sum_{1}^{s}{}_{\lambda}\ \sum_{1}^{n_s}{}_{k}\ k\cdot\frac{\partial i}{\partial \bar a_k^{(\lambda)}}\bar a_k^{(\lambda)} - \sum x_2\frac{\partial i}{\partial x_2} = i\cdot\varrho
\end{aligned}
\right\}.}
Now if $i$ is of degrees $\mu_1,\mu_2\ldots\mu_s$ in the coefficients of the forms $f_1,f_2\cdots f_s$, then by adding the first and last equations and applying Euler's theorem one obtains:\footnote{Translator's note: The first sum should be \ensuremath{\sum_1^s\mu_i n_i}. The diagonal coefficient terms add with multiplier \ensuremath{n_i} on the coefficient set of the \ensuremath{i}th form, whereas the orders \ensuremath{\nu_i} in the variable sets give the subtracted sum.}
\[
\frac{1}{2}\left\{\sum_1^s \mu_i\nu_i - \sum \nu_i\right\} = \varrho.
\]
If in particular $s=1$, i.e. if $i$ is a covariant of a single form $f=a_x^n$ with one set of variables, then the relation between the weight $\varrho$, the order $\nu$ in $x$, and the degree $\mu$ in the coefficients is again
\[
\varrho = \frac{1}{2}(\mu n - \nu).
\]
From this one sees that forms of odd order cannot have covariants which are at once of odd degree in the coefficients and of even order in the variables, or conversely.

\Art{110}{110}{110. The differential equations (IV) and (V) are not only necessary but also sufficient for the definition of an invariant and a covariant, respectively}\textit{The differential equations (IV) and (V) are not only necessary but also sufficient for the definition of an invariant and a covariant, respectively.} We have shown thus far that every integral homogeneous function $i$ which satisfies the equation
\weq{I}{J = i\cdot(\xi\eta)^\varrho}
always satisfies a system of differential equations. But the converse can also be proved: every solution $i$ of the differential equations (IV) is an invariant, i.e. relation (I) holds for it, where $J$ is obtained from $i$ by replacing $a_1$ by $a_\xi$, $a_2$ by $a_\eta$, etc.

\Folio{126}To prove this, let us suppose that $J$ is an integral homogeneous function of the coefficients $\bar A_k = a_\xi^{n-k}a_\eta^k$ etc., which satisfies system (IV), or, what is the same thing, system (I).\footnote{Translator's note: The three references to a system of equations (I) on this page should be to (II). The systems written below are the differential equations in the transformation entries from (II), by the chain rule; (I) is the transformation law that the proof is to establish.} Likewise let $K$ be any second solution of these equations (I). We then have, to begin with, the two systems of equations:\footnote{Translator's note: The second derivative in the last row of the \ensuremath{J} system should be \ensuremath{\partial J/\partial\eta_2}, as in the corresponding \ensuremath{K} row: it is the derivative paired with \ensuremath{\eta_2} in the Euler operator in the \ensuremath{\eta} variables.}
\[
\begin{array}{r@{\ }l@{\qquad}r@{\ }l}
& \dfrac{\partial J}{\partial \xi_1}\xi_1+\dfrac{\partial J}{\partial \xi_2}\xi_2=\varrho J
& & \dfrac{\partial K}{\partial \xi_1}\xi_1+\dfrac{\partial K}{\partial \xi_2}\xi_2=\varrho K\\[14pt]
(1)\quad & \dfrac{\partial J}{\partial \xi_1}\eta_1+\dfrac{\partial J}{\partial \xi_2}\eta_2=0
& (2)\quad & \dfrac{\partial K}{\partial \xi_1}\eta_1+\dfrac{\partial K}{\partial \xi_2}\eta_2=0\\[9pt]
& \cdots\cdots
& & \cdots\cdots\\[9pt]
& \dfrac{\partial J}{\partial \eta_1}\eta_1+\dfrac{\partial J}{\partial \eta_1}\eta_2=\varrho J
& & \dfrac{\partial K}{\partial \eta_1}\eta_1+\dfrac{\partial K}{\partial \eta_2}\eta_2=\varrho K.
\end{array}
\]

If we multiply the first by $K$ and the second by $J$, and subtract the two equations in each row from one another, then, on further dividing the differences obtained by $K^2$, we get:
\[
\begin{aligned}
\frac{K\dfrac{\partial J}{\partial \xi_1}-J\dfrac{\partial K}{\partial \xi_1}}{K^2}\,\xi_1+\frac{K\dfrac{\partial J}{\partial \xi_2}-J\dfrac{\partial K}{\partial \xi_2}}{K^2}\,\xi_2&=0\\
\frac{K\dfrac{\partial J}{\partial \xi_1}-J\dfrac{\partial K}{\partial \xi_1}}{K^2}\,\eta_1+\frac{K\dfrac{\partial J}{\partial \xi_2}-J\dfrac{\partial K}{\partial \xi_2}}{K^2}\,\eta_2&=0\text{, etc.}
\end{aligned}
\]
If we put
\weq{c}{\frac{J}{K} = L\ldots}
in these equations, we obtain:
\begin{gather*}
\frac{\partial L}{\partial \xi_1}\xi_1+\frac{\partial L}{\partial \xi_2}\xi_2=0,\quad \frac{\partial L}{\partial \xi_1}\eta_1+\frac{\partial L}{\partial \xi_2}\eta_2=0 \tag{1}\\
\frac{\partial L}{\partial \eta_1}\xi_1+\frac{\partial L}{\partial \eta_2}\xi_2=0,\quad \frac{\partial L}{\partial \eta_1}\eta_1+\frac{\partial L}{\partial \eta_2}\eta_2=0. \tag{2}
\end{gather*}
Each of the two systems (1) and (2) is homogeneous in the derivatives; since the determinant $(\xi\eta)$ does not vanish, they have only the trivial solutions (see vol.~I, nos.~96 and 97)
\[
\frac{\partial L}{\partial \xi_1}=0,\quad \frac{\partial L}{\partial \xi_2}=0,\quad \frac{\partial L}{\partial \eta_1}=0,\quad \frac{\partial L}{\partial \eta_2}=0,
\]
i.e. the quantity $L$ is independent of $\xi$ and $\eta$. Now $K$ is any particular solution of equations (I), and may therefore, for example, be taken equal to $\Delta^\varrho$, which we know to be such a solution. Using it, we have by (c)
\[
J = \Delta^\varrho \cdot L.
\]
\Folio{127}Since $\xi_1\eta_1\xi_2\eta_2$ are arbitrary, if we here put $\xi_1=1$, $\eta_2=1$, $\xi_2=0$, $\eta_2=0$,\footnote{Translator's note: The last condition should read \ensuremath{\eta_1=0}. This makes the substitution the identity and leaves the earlier condition \ensuremath{\eta_2=1} in force.} then $a_\xi$ becomes $a_1$, $a_\eta$ becomes $a_2$, $\Delta$ becomes $1$, and $J$ becomes $i$, giving

\[
L = i,
\]
i.e. every solution of the differential equation (IV) satisfies the relation
\[
J = \Delta^\varrho \cdot i,
\]
and thus these equations do indeed define only invariants.

\Art{111}{111}{111. Concept of the evectant}\textit{Concept of the \Example{23}evectant.} We can also set up the differential equations for invariants directly, without making use of the transformation. For this purpose, however, we first introduce a new concept, namely that of the evectant.

We have already made use several times of the theorem that in a symbolic product one may always replace $a_1$ by $x_2$ and $a_2$ by $-x_1$, without thereby destroying its invariant property. Now, by Euler's theorem,\footnote{Translator's note: The second derivative factor should read \ensuremath{\partial i/\partial\bar a_1}. Euler's theorem pairs each normalized coefficient with differentiation with respect to that same coefficient.}
\[
\mu i = \frac{\partial i}{\partial \bar a_0}\bar a_0+\frac{\partial i}{\partial a_1}\bar a_1+\frac{\partial i}{\partial \bar a_2}\bar a_2+\cdots \frac{\partial i}{\partial \bar a_n}\bar a_n.
\]

If one replaces the second factor $\bar a_k$ of each term of the sum on the right by its symbol $a_1^n$, $a_1^{n-1}a_2$, $a_1^{n-2}a_2^2$, and in these symbols again replaces $a_1$ by $x_2$, $a_2$ by $-x_1$, the result of these substitutions is the covariant
\[
p_x^n = x_2^n\frac{\partial i}{\partial \bar a_0} - x_2^{n-1}x_1\frac{\partial i}{\partial \bar a_1} + x_2^{n-2}x_1^2\frac{\partial i}{\partial \bar a_2} - \cdots
\]
or
\[
p_x^n = \sum(-1)^k\cdot x_2^{n-k}\cdot x_1^k\cdot\frac{\partial i}{\partial \bar a_k}.
\]
This covariant is called the \gesperrt{evectant} of $i$, and specifically the first evectant, since $i$ has been differentiated only once with respect to the coefficients $\bar a_k$.

The $r^{\text{th}}$ evectant is then obtained by repeating the indicated process $r$ times.

\Art{112}{112}{112. Example:}\textit{Example:} The discriminant of the quadratic form $a_x^2$ is
\[
(ab)^2 = 2(\bar a_0\bar a_2-\bar a_1^2)=i;
\]
hence by Euler's theorem:
\[
2i=\left[\frac{\partial i}{\partial \bar a_0}\bar a_0+\frac{\partial i}{\partial \bar a_1}\bar a_1+\frac{\partial i}{\partial \bar a_2}\bar a_2\right]=\left[\frac{\partial i}{\partial \bar a_0}a_1^2+\frac{\partial i}{\partial \bar a_1}a_1a_2+\frac{\partial i}{\partial \bar a_2}a_2^2\right]
\]
and thus, if on the right one replaces $a_1$ by $x_2$, $a_2$ by $-x_1$:
\[
p_x^2 = 2(\bar a_2x_2^2+2\bar a_1x_1x_2+\bar a_0x_1^2)=2a_x^2=2b_x^2,
\]
i.e. the first evectant of the discriminant is the form itself.

\Folio{128}2) The discriminant of the cubic form $a_x^3$ is\footnote{Translator's note: In the last term of the coefficient expression read \ensuremath{\bar a_2^2} for \ensuremath{a_2^2}; this factor is a power of the normalized coefficient, just as in the other terms.}
\[
i=(ab)^2(cd)^2(ad)(cb)=[\bar a_0^2\bar a_3^2+4\bar a_0\bar a_2^3-6\bar a_0\bar a_1\bar a_2\bar a_3+4\bar a_1^3\bar a_3-3\bar a_1^2a_2^2]2;
\]

consequently
\[
4i=\frac{\partial i}{\partial \bar a_0}a_1^3+\frac{\partial i}{\partial \bar a_1}a_1^2a_2+\frac{\partial i}{\partial \bar a_2}a_1a_2^2+\frac{\partial i}{\partial \bar a_3}a_2^3;
\]
and hence\footnote{Translator's note: All coefficient letters in the expanded polynomial should carry bars. The parenthesis multiplying \ensuremath{x_1^3} should be preceded by a minus sign, from \ensuremath{(-1)^3} in no.~\XR{111}. With that same convention the last line should be \ensuremath{-4(ab)^2(cb)c_x^2a_x}: replacing the symbol \ensuremath{d} gives \ensuremath{(cd)^2=c_x^2} but \ensuremath{(ad)=-a_x}, and the four symbolic replacements contribute equally.}
\[
\begin{aligned}
p_x^3 = {} & [(2\bar a_0a_3^2+4a_2^3-6a_1a_2a_3)x_2^3+(6a_0\bar a_2\bar a_3-12\bar a_1^2\bar a_3+6\bar a_1\bar a_2^2)x_2^2x_1\\
& {}+(12\bar a_0\bar a_2^2-6\bar a_0a_1a_3-6a_1^2\bar a_2)x_2x_1^2+(2\bar a_0^2\bar a_3-6\bar a_0\bar a_1a_2+4\bar a_1^3)x_1^3]2\\
= {} & 4(ab)^2(cb)c_x^2a_x.
\end{aligned}
\]
This evectant is, however, nothing other than the cubic covariant of $f=a_x^3$, which is also obtained as the Jacobian of $f$ with the Hessian of $f$. (See no.~\XR{37}.)

\Art{113}{113}{113. Symbolic representation of the evectant process}\textit{Symbolic representation of the evectant process.} On examining the two examples given more closely, we see that the evectant process yielded from $(ab)^2$ the original form $f=2a_x^2=2b_x^2$. The same form also arises directly from $(ab)^2$ if we first replace the set of symbols $a_2,a_1$ by $x_1,-x_2$, and then also the set of symbols $b_2,b_1$ by $x_1,-x_2$. The first operation gives a term $g_1$, the second a term $g_2$, and we have
\[
f=g_1+g_2=b_x^2+a_x^2=2a_x^2=2b_x^2.
\]
Similarly, in the second case, by successively replacing the four symbols $a,b,c,d$ by the variables $x_1$ and $-x_2$, one obtains four terms $g_1g_2g_3g_4$; and since all four symbols occur in a completely symmetrical manner, we have:
\[
g_1+g_2+g_3+g_4=4g_1=4g_2=4g_3=4g_4,
\]
and hence\footnote{Translator's note: In the order of the symbol components used in this paragraph, the replacement pair should be \ensuremath{-x_1,x_2} to agree with no.~\XR{111}. The printed pair has no effect on the quadratic calculation, but reverses the sign in the cubic one. The cubic formula should therefore have coefficient \ensuremath{-4}, as in the correction to the preceding example.}
\[
p_x^3=4(ab)^2(cb)c_x^2a_x.
\]
We conclude: ``The first evectant arises from the invariant of the $\mu^{\text{th}}$ degree by forming from it $\mu$ terms $g_1g_2\ldots g_\mu$, each time replacing one set of symbols by the set of variables $x$, and then taking the sum of all the terms.'' (See also the effect of Aronhold's process on a symbolic product, no.~\XR{60}.)

\Art{114}{114}{114. Recasting the differential equations for invariants}\textit{Recasting the differential equations for invariants.} We can now also write the differential equations (III) of no.~\XR{107} for invariants in a shorter form. If, in the identity
\[
p_x^n=\sum(-1)^kx_1^kx_2^{n-k}\frac{\partial i}{\partial \bar a_k}
\]
\Folio{129}one compares the coefficients of like powers of $x$, one obtains:
\[
\binom{n}{k} p_1^k p_2^{n-k} = \frac{\partial i}{\partial \bar a_k} (-1)^k.
\]
On inserting these values of the derivatives in equations (III) of no.~\XR{107}, we obtain:
\[
\begin{aligned}
\varrho i &= \sum (n-k) \binom{n}{k} (-1)^k a_1^{n-k} a_2^k p_1^k p_2^{n-k}\\
&= \sum n \binom{n-1}{k} (-1)^k a_1^{n-k} a_2^k p_1^k p_2^{n-k}, \quad \text{etc.}
\end{aligned}
\]
or:\footnote{Translator's note: The binomial sum in the preceding display uses \ensuremath{a_1p_2-a_2p_1=(ap)}. The first and fourth right-hand sides of (VI) should be \ensuremath{n a_1p_2(ap)^{n-1}} and \ensuremath{-n a_2p_1(ap)^{n-1}}, respectively. In terms of \ensuremath{(pa)}, the two printed right-hand sides both lack a factor \ensuremath{(-1)^n}.}
\weq{VI}{
\left.
\begin{aligned}
\varrho i &= -\, n\, a_1 p_2\, (pa)^{n-1}\\
0 &= \phantom{-\,} n\, a_1 p_1\, (pa)^{n-1}\\
0 &= \phantom{-\,} n\, a_2 p_2\, (pa)^{n-1}\\
\varrho i &= +\, n\, a_2 p_1\, (pa)^{n-1}
\end{aligned}
\right\}.}

This system (VI) can be summed up still more briefly in the following two equations:\footnote{Translator's note: In the first row read \ensuremath{(ap)^n} for \ensuremath{(pa)^n}. By the coefficient comparison above, expanding \ensuremath{(ap)^n} gives the Euler sum \ensuremath{\sum_k\bar a_k\,\partial i/\partial\bar a_k=\mu i}. Thus the transvectant in this order recovers the invariant with the numerical factor \ensuremath{\mu} under the normalization of no.~\XR{111}. The second row is unaffected, since its right-hand side is zero.}
\weq{VII}{
\left.
\begin{aligned}
\frac{2\varrho i}{n} = \mu i &= (pa)^n\\
0 &= (pa)^{n-1} p_x a_x
\end{aligned}
\right\}.}

The first of these follows directly by adding the first and fourth equations of system (VI). It shows:
\begin{quote}
``The $n^{\text{th}}$ transvectant of the original form $f = a_x^n$ with the first evectant of one of its invariants $i$ yields the invariant $i$ again.''
\end{quote}

We obtain the second of equations (VII) by multiplying the four equations (VI), in order, by $-x_1x_2$, $x_1^2$, $x_2^2$, $x_1x_2$, and adding. It shows:
\begin{quote}
``The $(n-1)^{\text{th}}$ transvectant of the original form $f=a_x^n$ with the first evectant of one of its invariants is identically zero.''
\end{quote}

\Art{115}{115}{115. Evectants of combinants}\textit{Evectants of combinants.} If $i$ is a combinant of the two forms $f=a_x^n$, $\varphi=\alpha_x^n$, so that $i$ satisfies the equation
\weq{1}{
\delta i = \sum \frac{\partial i}{\partial \bar a_k} \bar\alpha_k = \sum \frac{\partial i}{\partial \bar\alpha_k} \bar a_k = 0,
}
then the $n^{\text{th}}$ transvectant of the first evectant of $i$ with one of the \Example{37}ground forms no longer yields $i$, as in the preceding simple case. We have instead:\footnote{Translator's note: The two vanishings use different evectants. With \ensuremath{p} taken with respect to the coefficients of \ensuremath{f}, as in the definition immediately below, the second bracket in (2) should read \ensuremath{(qa)^n}, where \ensuremath{q} is the evectant with respect to the coefficients of \ensuremath{\varphi}. This is because (1) supplies a different cross derivative for each vanishing. With the same \ensuremath{p} in both brackets, Euler's theorem gives \ensuremath{(ap)^n=\mu_f i}, where \ensuremath{\mu_f} is the degree in the coefficients of \ensuremath{f}.}
\weq{2}{
(p\alpha)^n = (pa)^n = 0;
}
for we have:
\[
p_x^n = \sum (-1)^k \frac{\partial i}{\partial \bar a_k} x_1^k x_2^{n-k},
\]
hence
\[
\frac{\partial i}{\partial \bar a_k} = (-1)^k \binom{n}{k} \bar p_{n-k}
\]

\Folio{130}If one substitutes the value of these partial derivatives in (1), one obtains:
\[
\sum_{k=n}^{k=0} (-1)^k \binom{n}{k} \bar p_{n-k} \bar\alpha_k = (\alpha p)^n = 0.
\]

Such a combinant is, in particular, the resultant $R_{f,\varphi}$ of the two forms $f$ and $\varphi$. For this resultant we can also show the correctness of equation (2) in another way, which at the same time sheds new light on the combinant property of $R_{f,\varphi}$. For it is known (see also vol.~I, no.~164) that the partial derivatives $\dfrac{\partial R_{f,\varphi}}{\partial \bar a_i}$ are proportional to the powers of the common root $\xi = -\dfrac{\xi_2}{\xi_1}$ of $f$ and $\varphi$. If, accordingly, in the evectant
\[
p_x^n = \sum (-1)^k \frac{\partial R_{f,\varphi}}{\partial \bar a_k} x_1^k x_2^{n-k}
\]
one replaces the quantities $\dfrac{\partial R_{f,\varphi}}{\partial \bar a_k}$ by $c\cdot(-1)^k\cdot\xi^{n-k}$,\footnote{Translator's note: With binomially normalized coefficients the replacement is \ensuremath{c\binom{n}{k}\xi^{n-k}}, without the printed \ensuremath{(-1)^k}. Indeed, at a common root, differentiating the product of the evaluations of \ensuremath{f} at the roots of the fixed form \ensuremath{\varphi} leaves a scalar times the derivative of \ensuremath{f(\xi,1)}; the scalar is zero if several factors vanish. The alternating signs already present in the evectant then give \ensuremath{c(\xi x_2-x_1)^n}, a scalar multiple of \ensuremath{\xi_x^n}. This argument applies on the common-root locus.} one obtains:
\[
p_x^n = \bar c \cdot (\xi_1 x_1 + \xi_2 x_2)^n = \bar c \cdot \xi_x^n.
\]
Consequently:\footnote{Translator's note: For the homogeneous form the evaluation in this line is \ensuremath{\varphi(\xi_2,-\xi_1)}, by the bracket convention. If \ensuremath{\varphi(\xi)} denotes affine evaluation, then the last expression has the additional factor \ensuremath{(-\xi_1)^n}, since \ensuremath{\xi=-\xi_2/\xi_1}. The vanishing is unchanged.}
\[
(\varphi, p)^n = \bar c \cdot (\varphi, \xi^n)^n = \bar c \cdot \varphi(\xi).
\]

But since $\varphi(x)$ vanishes at the common root $x=\xi$, we have $\varphi(\xi)=0$ and hence
\[
(\varphi, p)^n = 0.
\]

Now if $\chi = r_x^n$, besides $f=a_x^n$ and $\varphi=\alpha_x^n$, is a third form which likewise vanishes at $x=\xi$, then we also have
\[
(\chi, p)^n = \bar c \cdot (\chi, \xi^n)^n = 0.
\]
But we have:
\[
(\chi, p)^n = \sum (-1)^k \binom{n}{k} \bar p_{n-k} \bar r_k = \sum \frac{\partial R_{f,\varphi}}{\partial \bar a_k} \cdot \bar r_k = \bar\delta R_{f,\varphi}.
\]
Accordingly we also have:
\[
\bar\delta R_{f,\varphi} = 0,
\]
where the increments are now replaced by the coefficients of an entirely unrelated form $\chi$, subject only to the condition that it have a common root $\xi$ with $f$ and $\varphi$. We shall make use of this theorem later.

\Art{116}{116}{116. Second method of setting up the differential equations for invariants}\textit{Second method of setting up the differential equations for invariants.} The system (VII) of equations obtained in no.~\XR{114} is only another form of the system of differential equations
\Folio{131}(III) of no.~\XR{107} for invariants. By setting it up directly, we obtain a second proof that all invariants must satisfy certain differential equations.

The problem is to prove the two equations
\weq{A}{
\left.
\begin{aligned}
(p,f)^n &= \mu \cdot i\\
(p,f)^{n-1} &= 0
\end{aligned}
\right\}.}

Now the first evectant $p$ of $i$ is a sum of symbolic products $g$, obtained by replacing each of the $\mu$ sets of symbols $a$, $b$, $c \ldots$, etc., in turn by $x$. Thus:
\weq{2}{
(p,f)^n = \sum_1^\mu (g,f)^n.
}

On the other hand, the $n^{\text{th}}$ transvectant of two forms is obtained by making the reverse substitution, replacing the variables $x_1 x_2$ by the symbols $a_2, -a_1$, or $b_2, -b_1$, etc., as the case may be. The two operations, the evectant process and the process of transvection, when performed in succession, therefore leave the original symbolic product unchanged; each term of the sum (2) is carried back into $i$ by transvection, and one thus obtains:
\[
(p,f)^n = \mu \cdot i.
\]

As for the second equation, its proof proceeds as follows. Again we have, to begin with,
\[
(p,f)^{n-1} = \sum_1^\mu (g,f)^{n-1}.
\]

Each of the $\mu$ transvectants on the right has $n$ terms. For if, for example, $g_1$ is the term of the evectant obtained by replacing the set of symbols $a$ with the variables $x$, then, according to the laws of transvection, $(g_1,f)^{n-1}$ is formed by taking in turn each choice of $(n-1)$ factors of the first kind in $g_1$ and making in them the reverse substitution of $x_1$ and $x_2$ by $a_2, -a_1$; with $n$ elements this can be done in only $n$ ways. The sum on the right thus contains $n \cdot \mu$ terms, and $n \cdot \mu$ is in any case even, as follows from the remark in no.~\XR{107}. Each of the $n \cdot \mu$ terms contains two and only two factors of the first kind, since $f$ and each term $g_i$ are of order $n$ in $x$. Such a term can also be obtained by replacing, for example, in a bracket factor $(ba)$ of the invariant $i$, the set of symbols $a_1, a_2$ by $-x_2, +x_1$ and multiplying the resulting symbolic product by $a_x$, whereby $(ba)$ is replaced by $b_x a_x$. There must
\Folio{132}then also occur, in this entirely symmetrical formation of the $n \cdot \mu$ terms, a second term besides the one just mentioned, obtained by replacing, in the same bracket factor $(ba)$ of $i$, the set of symbols $b_1, b_2$ by $-x_2, x_1$ and multiplying the resulting symbolic product by $b_x$. But since this term agrees with the one previously mentioned except for its sign, we see that the $n \cdot \mu$ terms cancel in pairs, i.e.\ that
\[
(p,f)^{n-1} = \sum_1^\mu (g,f)^{n-1} = 0,
\]
which was to be proved.

We have thus established, by processes of invariant theory alone, the existence of equations (A), which take the place in every respect of the system of differential equations (III); and since the proof of the theorem in no.~\XR{108}, that this system of differential equations is complete, employs only processes of invariant theory, it should surely be possible to replace that theorem too by a purely algebraic equivalent.

\Art{117}{117}{117. Transformation of a relation F(Ai)=0 into}\textit{Transformation of a relation $F(A_i)=0$ into}
\[
\sum \{(ab)c_x + (bc)a_x + (ca)b_x\} \varphi_\lambda = 0.
\]

To conclude, one more application of the evectant process. I have already shown by an example in \S~1 how a relation $F(A_i)=0$ among symbolic products $A_i$, homogeneous in the coefficients and variables, can be brought into the form
\[
\sum \{(ab)c_x + (bc)a_x + (ca)b_x\} = 0.
\]
We shall now show that this transformation is possible for an arbitrary relation $F(A_i)=0$. We regard $F(A_i)$ as a covariant of the $\mu^{\text{th}}$ degree in the coefficients of a form $f=a_x^n=b_x^n=$ etc.; since it vanishes identically, the partial differential coefficients in the expression given by Euler's theorem likewise vanish:
\[
\mu F(A_i) = \sum \frac{\partial (F(A_i))}{\partial \bar a_k} \cdot \bar a_k,
\]
and consequently the first evectant of this covariant also vanishes:
\[
P_y^n = \sum (-1)^k \frac{\partial (F(A_i))}{\partial \bar a_k} \cdot y_1^k y_2^{n-k}.
\]

Now one also obtains this evectant by replacing in $F(A_i)$ the symbols $a$, $b$, $c$, etc., in turn by $y$; thus:
\[
0 = P_y^n = F(A_i)_{a=y} + F(A_i)_{b=y} + \cdots + F(A_i)_{m=y} = \sum_{m=a,b,\ldots} F(A_i)_{m=y}.
\]
\Folio{133}We may then interchange, on the right, in the second, third, and
subsequent terms up to the last, $a$ with $b$, $a$ with $c$, etc.,
respectively; the symbol $a$ then no longer occurs in any term.
We now suppose that simpler relations $F(A_i)$---in particular
those that have at least \gesperrt{one} fewer of the symbols $a$, $b$,
etc., or those that reduce to simpler relations by separation into
two factors, one of which consists of at least \gesperrt{one} symbolic
factor $r_x$ or $(pq)$---can always be brought into the form
$\sum \{(ab)\,c_x + (bc)\,a_x + (ca)\,b_x\}\,\varphi_\lambda = 0$.
In the more complicated cases the proof then proceeds as follows.

In general $P_y^n$ can be separated into two parts, a part
$M = (xy) \sum Q_i^{(1)}$, which therefore has $(xy)$ as a
factor, and a part
\weq{1}{N = \sum c_i\,G_i,}
which does not have this factor. Should it happen that all terms in
$P_y^n = 0$ contain this factor, divide the identity by the highest
power of $(xy)$.

If we now put $y = x$ for a moment in $P_y^n = 0$, the first part
vanishes on account of the factor $(xx)$, and consequently the second
vanishes as well, i.e.\ we have
\weq{2}{N = \sum c_i\,H_i = 0,}
where we denote the terms $G_i$ for $x = y$ by $H_i$. But since the
terms $H_i$ contain one fewer symbol, namely $a$, than the original
terms in $F(A_i)$, we may write, by hypothesis:
\weq{3}{N = \sum c_i\,H_i = \sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\varphi_\lambda = 0.}

If we now form again the $n^{\text{th}}$ polar of $\sum c_i\,H_i$,
denoting the polar of $H_i$ by $\bar G_i$, then, since the terms
$G_i$ in (1) must be terms of these polars [compare no.~\XR{25}, (I)], we have:
\[
G_i = \bar G_i + (xy) \sum \varrho_i\,Q_i^{(2)},
\]
hence
\[
\sum c_i\,G_i = \sum c_i\,\bar G_i + (xy) \sum \bar \varrho_i\,Q_i^{(3)},
\]
or, since $\sum c_i\,G_i = N$ and
$\sum c_i\,\bar G_i = \big[\sum c_i\,H_i\big]_{y^n}$,
using equations (1) and (3),
\[
N = \Big[\sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\varphi_\lambda\Big]_{y^n} + (xy) \sum \bar \varrho_i\,Q_i^{(3)}.
\]

\Folio{134}If we add to this
\[
M = (xy) \sum Q_i^{(1)},
\]
we obtain:
\[
P_y^n = \Big[\sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\varphi_\lambda\Big]_{y^\mu} + (xy) \sum \lambda_i\,Q_i^{(4)}.
\]

If, finally, we replace $y$ again by $a$ in this expression, $P_y^\mu$
becomes $\sum F(A_i)$, where the subsequent terms $F(A_i)$ arise from
the first by interchanging $a$ with $b$, $c$, $d$, \dots, respectively.\footnote{Translator's note: The subscript on the polar in the preceding display should be \ensuremath{y^n}, not \ensuremath{y^\mu}. Adding \ensuremath{M} changes only the remainder divisible by \ensuremath{(xy)} and leaves the polar term unchanged. The reference \ensuremath{P_y^\mu} in this sentence should likewise read \ensuremath{P_y^n}, since the evectant is of order \ensuremath{n} in \ensuremath{y}.}
Since all these terms are consequently equal and there are only
$\mu$ symbols $a$, $b$, $c$ \dots\ $m$, we have:
\[
\mu\,F(A_i) = \sum F(A_i) = \sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\bar\varphi_\lambda + a_x \sum \bar \lambda_i\,Q_i^{(4)}.
\]

Now since both $F(A_i)$ and
$\sum \{(db)\,c_x + (bc)\,d_x + (cd)\,b_x\}\,\varphi_\lambda$
vanish identically, $\sum \bar \lambda_i\,Q_i^{(4)}$ also
vanishes; but since, owing to the factor $a_x$ that has been taken out,
this relation $\sum \bar \lambda_i\,Q_i^{(4)} = 0$ contains
one fewer symbolic factor than the relation $F(A_i) = 0$, we may,
by hypothesis, also bring $\sum \bar \lambda_i\,Q_i^{(4)}$
into the form
\[
\sum \{(ab)\,c_x + (bc)\,a_x + (ca)\,b_x\}\,\bar \varphi_\lambda
\]
and consequently we have, in fact:
\[
F(A_i) = \sum \{(ab)\,c_x + (bc)\,a_x + (ca)\,b_x\}\,\bar\varphi_\lambda = 0.
\]

\NextFolio{135}\GTheil{Second Part.}{Forms of the second, third, and fourth orders.}

\SecMark{The form of the second order: system of one form and of two simultaneous forms}\GSec{11}{The form of the second order: system of one form and of two simultaneous forms.}

\Art{118}{118}{118. Overview of the investigations that follow}\textit{Overview of the investigations that follow.} With the
preceding sections we have concluded the general investigations on
the invariants and covariants of binary forms (insofar as they do not
concern the formation of systems and associated forms), and we now
turn to the individual forms, beginning with the quadratic form.

The first questions we ask here concern the \gesperrt{complete system} of a single quadratic form, or of two simultaneous forms. By a complete
system we understand, here as later, the set of those covariants and
invariants in terms of which all the others can be expressed
rationally and integrally. To find this complete system will always
be one of our principal tasks. There is no general method for
finding the \gesperrt{smallest} complete system. One must first
show, by successively reducing the number of forms, that none of the
forms admitted to the system is in fact superfluous, i.e.\ that none
can be expressed rationally and integrally in terms of the others.
This reduction in the number of forms rests in particular on one
concept, that of the \gesperrt{reducent}, whose definition will be
fixed in the course of this section.

For quadratic forms the complete system can be given a priori.
After doing this for two simultaneous forms and establishing the
relations between these forms, we shall make use of the results in
some applications. We shall then consider the complete system of
three quadratic forms and the manifold relations that hold between
its covariants and invariants. The system can then readily be extended
to any number of quadratic forms. After these investigations of \gesperrt{general} forms of the second order
\Folio{136}we turn to \gesperrt{special} forms, in particular to those that play an
essential part in the solution of equations of the fourth and fifth
degrees.

\Art{119}{119}{119. System of a quadratic form}\textit{System of a \Example{68}quadratic form.} Let the quadratic form
\[
f = \bar a_0\,x_1^{\,2} + 2\,\bar a_1\,x_1 x_2 + \bar a_2\,x_2^{\,2}
\]
be represented symbolically by
\[
f = a_x^2 = b_x^2 = c_x^2 = \text{etc.}
\]

The first transvectant of this form with itself is
\[
(f,\,f) = (ab)\,a_x\,b_x;
\]
but this vanishes identically, since interchanging the entirely
equivalent symbols $a$ and $b$ merely changes its sign, as we have
already observed. The second transvectant gives the familiar
discriminant
\[
D = (f,\,f)^2 = (ab)^2.
\]
Its non-symbolic expression is (compare also no.~\XR{2})
\[
D = 2(\bar a_0\,\bar a_2 - \bar a_1^{\,2}).
\]

Transvecting $f$ with itself therefore leads to only a single form,
and since this is an invariant, we can obtain no further forms by
this process. The question is whether the form $f$ has any other
covariants and invariants at all, and, if it does, whether they can
perhaps be expressed as rational integral functions of $f$ and $D$.

We can show that both questions must indeed be answered in the
affirmative, and therefore designate $f$ and $D$ together as the
complete system of the quadratic form.

For the most general symbolic product that can represent a covariant
of $f$ may be written, since powers of $a_x$ and $(ab)$ higher than the
first can always be replaced by $f$ or $D$, as
\[
P = (ab)(ac) \dots (ik)\,a_x b_x c_x \dots i_x k_x.
\]

If we single out any bracket factor $(ab)$ from this product, then,
if $P$ is to have actual and not merely symbolic meaning, either the
factors $a_x b_x$ or the factors $(ac)(bc)$ or $(ad)(bc)$ \dots\
must also occur. To include these cases in a single statement, we
say that
\[
Q = (ab)\,a_\xi\,b_\eta
\]
must be a part of the product $P$ if $(ab)$ is one of its bracket
factors. But this part $Q$ can be reduced to the known forms
\Folio{137}$f$ or $D$. For if one interchanges $a$ and $b$, one obtains
\[
Q = -(ab)\,b_\xi a_\eta,
\]
hence
\[
2Q = (ab)(a_\xi b_\eta - b_\xi a_\eta) = (ab)^2(\xi\eta),
\]
or
\[
Q = \frac{1}{2}\,D\cdot(\xi\eta).
\]

The product $P$ therefore has the discriminant $D$ as a factor, and
the reason for this lies in the occurrence of the bracket factor
$(ab)$. By taking out this factor $D$, the product $P$ is reduced to
a simpler product $P_1$; it is, as we shall say hereafter, \gesperrt{reducible} to $D$ and $P_1$. But in $P_1$ the only bracket factors that occur
are again of the type $(ab)$, in place of which the discriminant $D$
can once more be introduced. What remains is a constant times a
power of the form $f$. Thus $P$ is reducible to $D^\mu\cdot f^\nu$;
i.e.\ any symbolic product $P$ can be expressed rationally in terms
of $D$ and $f$.

\Art{120}{120}{120. Solution of the quadratic equation}\textit{Solution of the quadratic equation.} An equation is to
be regarded as solved when it has been resolved into its linear
factors. For
\[
f(x) = a_x^2 = b_x^2 = \ldots
\]
this resolution can be effected as follows.

On squaring the identity
\[
(ab)(xy) = (a_x b_y - b_x a_y),
\]
we obtain:
\[
D\cdot(xy)^2 = a_x^2 b_y^2 + b_x^2 a_y^2 - 2a_x a_y b_x b_y.
\]

But $a_x a_y = b_x b_y = f_y$, and consequently:
\[
D\cdot(xy)^2 = 2f(x)\cdot f(y) - 2f_y^2,
\]
or
\[
f(x)\cdot f(y) = f_y^2 + \frac{D}{2}\,(xy)^2.
\]
From this it follows that:
\[
f(x) = \frac{1}{f(y)}\left\{f_y + (xy)\sqrt{-\frac{D}{2}}\right\}\cdot\left\{f_y - (xy)\sqrt{-\frac{D}{2}}\right\}.
\]

The right side of this equation consists of two factors linear in
$x$, while $y$ serves only as an arbitrary parameter, and the
solution thus appears in quite general form. If we want the special
solution for the ordinary equation of the second degree, we need
only put
\[
y_1 = 1\,, \quad y_2 = 0
\]
and we then obtain the familiar resolution:\footnote{Translator's note: In (I), the unbarred \ensuremath{a_0} and \ensuremath{a_1} should read \ensuremath{\bar a_0} and \ensuremath{\bar a_1} in the notation of no.~\XR{119}. At the stated value of \ensuremath{y}, one has \ensuremath{f(y)=\bar a_0} and \ensuremath{f_y=\bar a_0x_1+\bar a_1x_2}. The same notation for the denominator is carried into no.~\XR{121}.}
\weq{I}{f(x) = \frac{1}{a_0}\left\{a_0 x_1 + a_1 x_2 - x_2\sqrt{-\frac{D}{2}}\right\}\left\{a_0 x_1 + a_1 x_2 + x_2\sqrt{-\frac{D}{2}}\right\}.}

\NextFolio{138}\Art{121}{121}{121. Expression of the discriminant in terms of the coefficients of the linear factors of f}\textit{Expression of the \Example{18}discriminant in terms of the coefficients of the linear factors of $f$.} Let us denote the two bracketed expressions on the right in (I) by $p_x$ and $q_x$; if, on absorbing $\dfrac{1}{a_0}$ into one of these factors, we put
\[
f = p\cdot q,
\]
then
\[
D = -\frac{1}{2}\,(pq)^2.
\]

For $D$, as the second transvectant of $f$ with itself, is represented by (compare no.~\XR{38}, I)
\[
\begin{aligned}
D &= (p_x q_x,\, p_x' q_x')^2 \\
&= \frac{1}{2}\,\{(pp')(qq') + (pq')(qp')\}.
\end{aligned}
\]

But since $p$ and $q$ are linear forms, their symbolic coefficients
are equal to their actual coefficients, and consequently:
\[
p = p'\,, \quad q = q',
\]
hence
\[
(pp') = 0\,, \quad (qq') = 0 \quad \text{and} \quad (pq') = -(qp') = +(pq).
\]
Thus:
\[
D = \frac{1}{2}\,(pq)(qp) = -\frac{1}{2}\,(pq)^2.
\]

The same result is also obtained by the following reasoning. The form
$D=(ab)^2$ is obtained from $f=a_x^2$ by replacing $x$ by $b$, i.e.\
$x_1$ by $b_2$ and $x_2$ by $-b_1$. Thus if
\[
f = p_x q_x = a_x^2,
\]
then:
\[
D = (pb)(qb) = (ab)^2.
\]
But the symbolic product $(bp)(bq)$ is obtained from the first polar
\[
2f_y = 2b_x b_y = p_x q_y + q_x p_y
\]
by replacing $x$ by $p$ and $y$ by $q$; this gives the relation:
\[
2(bp)(bq) = (qp)(pq) = -(pq)^2,
\]
and therefore:
\[
D = -\frac{1}{2}\,(pq)^2.
\]

\Art{122}{122}{122. Simultaneous system of two quadratic forms}\textit{\Example{79}Simultaneous system of two quadratic forms.} The
complete simultaneous system of two quadratic forms
\[
f = a_x^2\,, \quad \varphi = \alpha_x^2
\]
can readily be given a priori from the preceding developments. It
consists, first, of the invariants and covariants of the individual
forms themselves, that is, of the four forms
\[
\FolioM{139}\begin{aligned}
f &= a_x^2\,, & D_1 &= A_{ff} = (ab)^2, \\
\varphi &= \alpha_x^2\,, & D_2 &= A_{\varphi\varphi} = (\alpha\beta)^2,
\end{aligned}
\]
and further, of those that arise by transvecting $f$ with $\varphi$,
that is, of the two further forms:
\[
\begin{aligned}
(f,\,\varphi) &= \vartheta_x^2 = \vartheta \\
(f,\,\varphi)^2 &= A_{f\varphi}.
\end{aligned}
\]

Since a new covariant $\vartheta$ occurs here, one would next add
the forms obtained by transvecting $\vartheta$ with itself and with
$f$ and $\varphi$. These transvectants, however, yield no new forms;
rather, one can show:
\begin{quote}
``The complete simultaneous system of the two quadratic forms $f$ and $\varphi$ consists of the six forms
\[
f,\ \varphi,\ A_{ff},\ A_{\varphi\varphi},\ \vartheta,\ A_{f\varphi};
\]
all remaining invariants and covariants are rational integral functions of these.''
\end{quote}

\Art{123}{123}{123. Outline of the proof of this theorem}\textit{Outline of the proof of this theorem.} The most general
symbolic product that can represent a new simultaneous covariant of
$f$ and $\varphi$ will contain the symbols
\[
a,\ b,\ c,\ \ldots\,;\quad \alpha,\ \beta,\ \gamma,\ \ldots\,;\quad \vartheta,\ \vartheta_1,\ \vartheta_2,\ \ldots
\]
since it must have arisen from the forms $f$, $\varphi$, $\vartheta$
by transvection. But it is clear from the outset that we need
investigate only those products in which factors of the first kind,
such as $a_x$, $\alpha_x$, $\vartheta_x$, occur only to the first
power. Otherwise the known covariants $f$, $\varphi$, $\vartheta$ of
the system could at once be taken out as factors.

As for the bracket factors, since the ground forms $f$, $\varphi$,
$\vartheta$ themselves are only of the second order, these factors
can occur only to the first or second power. The six possible bracket
factors are as follows:
\weq{A}{(ab),\ (\alpha\beta),\ (a\alpha)\,;\quad (\vartheta\vartheta_1),\ (a\vartheta),\ (\alpha\vartheta).}

We show first:
\begin{quote}
``A symbolic product that contains one of these factors squared is reducible, i.e.\ it contains factors that can be composed from the original invariants $A_{ff}$, $A_{\varphi\varphi}$, $A_{f\varphi}$.''
\end{quote}

Secondly we prove:
\begin{quote}
``A symbolic product in which one of these factors occurs to the first power is reducible, i.e.\ it contains factors which are rational integral functions of the original six covariants and invariants.''
\end{quote}

\NextFolio{140}\Art{124}{124}{124. Concept of reducibility and of the reducent}\textit{Concept of reducibility and of the reducent.} I wish
first to define precisely the concepts of reducibility and the
reducent, as we shall need them both now and later. A symbolic
product is to be regarded as \gesperrt{reducible} in three cases: first, if it
vanishes identically; secondly, if it has as factors forms already
known and admitted to the system, in particular invariants, or if
it can even be expressed entirely in terms of such forms; thirdly,
if it can be transformed into other symbolic products already
recognized as reducible, which is often apparent from the fact
alone that it can be reduced to a product with fewer already known
symbols. (Compare also no.~\XR{144}.)

Among the bracket factors occurring in such a reducible product,
those by virtue of which the product is reducible are then of
particular importance. They receive the name ``\gesperrt{reducent}'' whenever \gesperrt{every} symbolic product containing them is reducible. For
this it is only necessary that the original product $P$, constructed
from the reducent and its symbols alone, and all products $P_i$
arising from $P$ by convolution be reducible forms. For any product
$\Pi$ containing the reducent in question can always be represented
by transvectants of these reducible forms $P$ and $P_i$ with suitable
other forms. (Compare no.~\XR{46}.) And these transvectants are reducible
if $P$ and $P_i$ were reducible. (Compare also no.~\XR{144}.)

\Art{125}{125}{125. Proof that all products containing the square of one of the six factors (A) are reducible}\textit{Proof that all products containing the square of one of the six factors (A) are reducible.} Since the quantities $(ab)^2$, $(\alpha\beta)^2$, $(a\alpha)^2$ are nothing other than the invariants $A_{ff}$, $A_{\varphi\varphi}$, $A_{f\varphi}$ of the system, we may from the outset leave out of account products with these bracket factors.

The quantity $(\vartheta\vartheta_1)^2$ is the discriminant
$A_{\vartheta\vartheta}$ of the form $\vartheta$; we can show that it
is expressible in terms of the three invariants of the system.

For this purpose we shall represent this discriminant by other
symbolic products, whose comparison will then make its reducibility
apparent.

First we replace, in $(\vartheta\vartheta_1)^2$, the symbol
$\vartheta_1$ by the original symbols $a$, $\alpha$, according to the
definition
\[
\vartheta_{1x}^2 = (a\alpha)\,a_x \alpha_x,
\]
and thus obtain:
\weq{1}{(\vartheta\vartheta_1)^2 = (a\alpha)(\vartheta\alpha)(\vartheta a).}

\Folio{141}We also obtain the symbolic product on the right, however, if we
expand a term of the first polar of $\vartheta_x^2 = (b\beta)\,b_x\beta_x$ in the series (VIII)
of \S~7. For we have:
\weq{2}{(b\beta)\,b_x\beta_y = \{(b\beta)\,b_x\beta_x\}_y + \frac{1}{2}\,(b\beta)^2(xy),}
or, if we now replace $x$ by $a$ and $y$ by $\alpha$, introduce the symbols
$\vartheta_x^2$, $A_{f\varphi}$ for $(b\beta)\,b_x\beta_x$ and $(b\beta)^2$, respectively, and multiply
by $(a\alpha)$:
\weq{3}{(b\beta)(ba)(\beta\alpha)(a\alpha) = (\vartheta a)(\vartheta\alpha)(a\alpha) + \frac{1}{2}\,A_{f\varphi}\cdot(a\alpha)^2.}

The symbolic product of equation (1) already occurs here, and since
$(a\alpha)^2 = A_{f\varphi}$, it remains only to reduce the left-hand side of this equation (3)
to known forms as well. But if we interchange $a$ and $b$ in it and take half the sum of the resulting products, we have:
\[
(b\beta)(ba)(\beta\alpha)(a\alpha) = \frac{1}{2}\,(ab)(\alpha\beta)\{(a\alpha)(b\beta) - (b\alpha)(a\beta)\}
\]
or
\weq{4}{= \frac{1}{2}\,(ab)^2(\alpha\beta)^2 = \frac{1}{2}\,A_{ff}\cdot A_{\varphi\varphi},}
as follows immediately from the identity theorem. Hence from equations (3) and (4)
we obtain
\weq{5}{\frac{1}{2}\,\{A_{ff}\cdot A_{\varphi\varphi} - A_{f\varphi}^2\} = (a\alpha)(\vartheta\alpha)(\vartheta a),}
or, by comparison with (1),
\weq{6}{(\vartheta\vartheta_1)^2 = \frac{1}{2}\,\{A_{ff}A_{\varphi\varphi} - A_{f\varphi}^2\},}
i.e., ``Every symbolic product with the factor $(\vartheta\vartheta_1)^2$ is
reducible.''
This also holds for symbolic products with the factors
$(a\vartheta)^2$ and $(\alpha\vartheta)^2$. For we have:
\weq{7}{
\left.
\begin{aligned}
0 &= A_{f\vartheta} = (a\vartheta)^2 = (b\alpha)(ab)(a\alpha) \\
0 &= A_{\varphi\vartheta} = (\alpha\vartheta)^2 = (a\beta)(\alpha a)(\alpha\beta)
\end{aligned}
\right\},
}
as one sees at once, since interchanging equivalent symbols in the symbolic
products on the right changes only their sign. We have thus proved the theorem:
\begin{quote}
``All symbolic products which contain one of the six possible
bracket factors \gesperrt{to the second power} are reducible.''
\end{quote}

It remains, therefore, only to establish the same property for symbolic products
in which these factors occur to the first power.

\Art{126}{126}{126. Proof that all products which contain one of the six factors (A) in no. 123 to the first power are reducible}\textit{Proof that all products which contain one of the six factors (A)
in no.~\XR{123} to the first power are reducible.}

\Folio{142}We have already recognized the factors $(ab)$ and $(\alpha\beta)$ as reducents
in no.~\XR{119}; $(\vartheta\vartheta_1)$ has exactly the same property for the same reasons.
Thus we need only examine products with the first-power bracket factors
$(a\alpha)$, $(a\vartheta)$, $(\alpha\vartheta)$. A product having the factor $(a\vartheta)$
or $(\alpha\vartheta)$ must also contain the factors $a_\xi\vartheta_\eta$ or
$\alpha_\xi\vartheta_\eta$, respectively, where the quantities $\xi$, $\eta$ may stand for any other
symbols or variables. We therefore need only show that
\[
(a\vartheta)\,a_\xi\,\vartheta_\eta \quad \text{and} \quad (\alpha\vartheta)\,\alpha_\xi\,\vartheta_\eta
\]
are reducible. We see this as follows. Since $(a\vartheta)$
and $(\alpha\vartheta)$ are the bracket factors of the Jacobians $(f,\ \vartheta)$
and $(\varphi,\ \vartheta)$, they are certainly reducents if these forms
and those arising from them by convolution are reducible. But
$(f,\ \vartheta)$ and $(\varphi,\ \vartheta)$ are Jacobians of Jacobians, and as such
can always be represented by simpler forms according to the general theory given earlier.
Indeed, no.~\XR{52}, (I) and (II), gives directly:
\[
\begin{aligned}
(f,\ \vartheta) &= \frac{1}{2}\,\{A_{f\varphi}\cdot f - A_{ff}\cdot\varphi\}\\
(\vartheta,\ \varphi) &= \frac{1}{2}\,\{A_{f\varphi}\cdot\varphi - A_{\varphi\varphi}\cdot f\}.
\end{aligned}
\]

From $(f,\ \vartheta)$ and $(\vartheta,\ \varphi)$ there arise by convolution the forms
$A_{f\vartheta}$ and $A_{\varphi\vartheta}$, which are likewise reducible, since they vanish;
hence $(a\vartheta)$ and $(\alpha\vartheta)$ are indeed reducents.

The reducibility of the forms $(a\vartheta)\,a_\xi\vartheta_\eta$ and $(\alpha\vartheta)\,\alpha_\xi\vartheta_\eta$
can also be shown simply in another way. From the formulas in no.~\XR{51}, (II),
one obtains directly:
\[
\begin{aligned}
(a\vartheta)\,\vartheta_\eta\,a_\xi &= (f,\ \vartheta)_\eta = \frac{1}{2}\,\{A_{f\varphi}\cdot f_\xi\cdot f_\eta - A_{ff}\ \cdot\varphi_\xi\cdot\varphi_\eta\}\\
-(\alpha\vartheta)\,\vartheta_\eta\,\alpha_\xi &= (\vartheta,\ \varphi)_\eta = \frac{1}{2}\,\{A_{f\varphi}\cdot\varphi_\xi\cdot\varphi_\eta - A_{\varphi\varphi}\cdot f_\xi\cdot f_\eta\}.
\end{aligned}
\]

Besides the three known invariants of the system, the symbolic products on the right
contain only one symbol, $a$ or $\alpha$, respectively, and hence \gesperrt{fewer}
symbols than the expressions on the left, thereby establishing the reducibility of the latter.

It remains to prove the reducibility of products with the bracket factor $(a\alpha)$
or, what amounts to the same thing, with the partial product $(a\alpha)\,a_\xi\alpha_\eta$.
This follows directly from no.~\XR{125}, (2), according to which:
\[
(a\alpha)\,a_\xi\,\alpha_\eta = \vartheta_\xi\,\vartheta_\eta + \frac{1}{2}\,A_{f\varphi}\,(\xi\eta).
\]

\Folio{143}The right-hand side contains only reducible terms: the second because of
the factor $A_{f\varphi}$, and the first because we have already shown that every bracket factor
containing the symbol $\vartheta$ makes any product in which it occurs reducible.

We have thus arrived at the result that every symbolic product which contains
any one of the six possible bracket factors to the first power can be reduced
to the six known forms.
\begin{quote}
``Consequently all six bracket factors

\[
(ab),\ (\alpha\beta),\ (a\alpha);\quad (a\vartheta),\ (\alpha\vartheta),\ (\vartheta\vartheta)
\]

are reducents, and all the covariants and invariants of the
forms $f$ and $\varphi$ can be expressed rationally and integrally in terms of the forms

\[
f,\ \varphi,\ \vartheta,\ A_{ff},\ A_{\varphi\varphi},\ A_{f\varphi}.\text{''}
\]
\end{quote}

\Art{127}{127}{127. Summary of the relations obtained}\textit{Summary of the relations obtained.} I wish only to draw attention,
in tabular form, to the more important relations which have arisen in this investigation,
by collecting them below. With $f = a_x^2$, $\varphi = \alpha_x^2$, and $\vartheta = (a\alpha)\,a_x\,\alpha_x$,
one has:
\[
\begin{array}{rll}
(1) & 2A_{\vartheta\vartheta} = A_{ff}A_{\varphi\varphi} - A_{f\varphi}^2 & \text{(no.~\XR{125})} \\[4pt]
(2) & A_{f\vartheta} = 0,\quad A_{\varphi\vartheta} = 0 & \text{(no.~\XR{125})} \\[4pt]
(3) & 2(\vartheta,\ f) = A_{ff}\cdot\varphi - A_{f\varphi}\cdot f & \text{(no.~\XR{126})} \\[4pt]
    & 2(\varphi,\ \vartheta) = A_{\varphi\varphi}\cdot f - A_{f\varphi}\cdot\varphi. &
\end{array}
\]

To these is added:
\weq{4}{-2\vartheta^2 = A_{ff}\varphi^2 - 2A_{f\varphi}f\varphi + A_{\varphi\varphi}f^2,}
a relation (4) which has not been derived afresh here, but which follows
immediately from the more general relation in no.~\XR{48}, (I).

\Art{128}{128}{128. First application. If ϑ is identically zero, then f and φ are proportional to one another}\textit{First application. If $\vartheta$ is identically zero, then $f$ and $\varphi$ are proportional to one another.} We first show that $\vartheta = 0$ is \gesperrt{sufficient} for the equation
\[
f = \varrho \cdot \varphi,
\]
to hold, where $\varrho$ is a factor of proportionality. For we have
\[
2\vartheta_x\vartheta_y = (a\alpha)\{a_x\alpha_y + \alpha_x a_y\},
\]
and since, by the product theorem,
\[
(xy) = \frac{1}{(a\alpha)}\{a_x\alpha_y - \alpha_x a_y\},
\]
multiplying the two equations gives\footnote{Translator's note: The first term on the right should be \ensuremath{a_x^2\alpha_y^2}, not \ensuremath{a_x^2\alpha_x^2}. Multiplying the sum and difference in the preceding displays gives \ensuremath{a_x^2\alpha_y^2-a_y^2\alpha_x^2}, as used on the next page.}
\[
2(xy)\vartheta_x\vartheta_y = a_x^2\alpha_x^2 - a_y^2\alpha_x^2.
\]
\Folio{144}Now if $\vartheta = 0$, then $\vartheta_y = 0$ as well, and in this case we have:
\[
a_x^2\,\alpha_y^2 = a_y^2\,\alpha_x^2,
\]
or
\[
a_x^2 = \frac{a_y^2}{\alpha_y^2}\cdot\alpha_x^2 = \varrho\cdot\alpha_x^2.
\]

The condition $\vartheta = 0$ is, however, not only sufficient but
also necessary. For if
\[
\alpha_x^2 = \frac{1}{\varrho}\,a_x^2 = \frac{1}{\varrho}\,b_x^2,
\]
then
\[
\vartheta = (a_x^2,\ \alpha_x^2) = \frac{1}{\varrho}\,(a_x^2,\ b_x^2) = \frac{1}{\varrho}\,(ab)\,a_x\,b_x = 0.
\]

\Art{129}{129}{129. Second application. If Aϑϑ is identically zero, then f and φ have a common linear factor}\textit{Second application. If $A_{\vartheta\vartheta}$ is identically zero, then $f$ and $\varphi$ have a common linear factor.} This condition is necessary; for if $f$ and $\varphi$
have a common linear factor, and are written, for example, as
\[
\begin{aligned}
f &= p_x\,q_x\\
\varphi &= p_x\,r_x
\end{aligned}
\]
then $\vartheta$ becomes a perfect square. For by no.~\XR{38}, (I), one has
\[
\vartheta = (p_x\,q_x,\ p_x\,r_x) = \frac{1}{4}\,\{(pp)\,q_x\,r_x + (pr)\,q_x\,p_x + (qp)\,p_x\,r_x + (qr)\,p_x^2\}.
\]
But since $(pp) = 0$ and $(pr)\,q_x + (qp)\,r_x = (qr)\,p_x$, one has
\[
\vartheta = \frac{1}{4}\,\{(qr)\,p_x^2 + (qr)\,p_x^2\},
\]
or
\[
\vartheta = \frac{1}{2}\,(qr)\cdot p_x^2.
\]
The Jacobian $\vartheta$ is therefore the square of the common
linear factor $p_x$, and hence $A_{\vartheta\vartheta}$, being its discriminant, is identically zero.

The condition $A_{\vartheta\vartheta} = 0$ is, however, also sufficient. For if
\[
A_{\vartheta\vartheta} = 0,
\]
then
\[
\vartheta = m_x^2,
\]
where $m_x$ is a linear form. The second transvectant of $f = a_x^2$
with $\vartheta = m_x^2$ is then
\[
A_{f\vartheta} = (am)^2 = a_m^2.
\]

But we know that $A_{f\vartheta}$ and $A_{\varphi\vartheta}$ both vanish identically; hence
we have both
\[
a_m^2 = 0,
\]
and
\[
\alpha_m^2 = 0,
\]
\Folio{145}i.e., the forms $a_x^2$ and $\alpha_x^2$ vanish identically for $x=m$, or, what amounts to the
same thing, they have a common linear factor $m_x$.

Since $A_{\vartheta\vartheta}=0$ is the necessary and sufficient condition for
$f$ and $\varphi$ to have a common factor, $A_{\vartheta\vartheta}$
must be proportional to the resultant $R_{f,\varphi}$ of the two forms. The
constant of proportionality can only be a numerical factor, since both $A_{\vartheta\vartheta}$
and $R_{f,\varphi}$ are of degree four in the coefficients of the two forms. One
readily finds by taking any example:
\[
R_{f,\varphi} = -2A_{\vartheta\vartheta} = A_{f\varphi}^2 - A_{ff}A_{\varphi\varphi}.
\]

\textit{Remark.} The identity
\[
2\vartheta = (qr)\cdot p_x^2
\]
also shows how the common factor can be found. For if in the first polar
\[
2\vartheta_x\vartheta_y = (qr)p_xp_y
\]
one compares the coefficients of $y_1$ and $y_2$, one obtains:
\[
\begin{aligned}
2\vartheta_x\vartheta_1 &= (qr)p_xp_1\\
2\vartheta_x\vartheta_2 &= (qr)p_xp_2,
\end{aligned}
\]
and hence, by division:
\weq{1}{\vartheta_x\vartheta_1 : \vartheta_x\vartheta_2 = p_1:p_2}
for \gesperrt{every} value of $x$. The two first partial derivatives of
$\vartheta$ are therefore proportional to the coefficients of the common linear factor of
$f$ and $\varphi$; this holds, for example, when $x_1=1,
x_2=0$, in which case equation (1) becomes
\weq{2}{\bar\vartheta_0 : \bar\vartheta_1 = p_1 : p_2}
But by no.~\XR{47}, (II), we have\footnote{Translator's note: In the second row of the determinant, \ensuremath{\alpha_1} and \ensuremath{\alpha_2} should read \ensuremath{\bar\alpha_1} and \ensuremath{\bar\alpha_2}. Expansion along the last row then gives the three coefficients stated below.}
\[
\vartheta = \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 \\ \bar\alpha_0 & \alpha_1 & \alpha_2 \\ x_1^2 & -x_1x_2 & x_2^2 \end{vmatrix} = \bar\vartheta_0 x_1^2 + 2\bar\vartheta_1 x_1x_2 + \bar\vartheta_2 x_2^2,
\]
where
\[
\bar\vartheta_0 = (\bar a_1\bar\alpha_2), \quad \bar\vartheta_1 = \frac{1}{2}(\bar a_0\bar\alpha_2), \quad \bar\vartheta_2=(\bar a_0\bar\alpha_1).
\]

By substituting these values in (2) we obtain:
\weq{3}{\frac{p_1}{p_2} = \frac{2(\bar a_1\bar\alpha_2)}{(\bar a_0\bar\alpha_2)}.}

\Art{130}{130}{130. Third application. Canonical form for two simultaneous quadratic forms}\textit{Third application. Canonical form for two simultaneous
quadratic forms.} We set ourselves the problem of determining two linear
\Folio{146}forms $r_x$ and $s_x$ such that, under the same transformation, $f$ and
$\varphi$ simultaneously take the form:
\weq{I}{\left.\begin{aligned} f &= \lambda_1 r_x^2 + \lambda_2 s_x^2\\ \varphi &= \mu_1 r_x^2 + \mu_2 s_x^2\end{aligned}\right\}.}

The first question in solving such problems is always this: what form does
the simultaneous system of forms take if we start with $f$ and $\varphi$ already in this canonical
form? It follows at once that $\vartheta$ is the product of the two
linear forms $r_x$ and $s_x$, up to a constant factor. For we obtain\footnote{Translator's note: The term \ensuremath{\lambda_2 s_x^3} in the first line should read \ensuremath{\lambda_2 s_x^2}. This is the term in the quadratic form in (I) and the one used in the bilinear expansion on the next line.}:
\[
\begin{aligned}
\vartheta &= (f,\varphi) = (\lambda_1 r_x^2 + \lambda_2 s_x^3,\ \mu_1 r_x^2 + \mu_2 s_x^2)
\\
&= \lambda_1\mu_1(r_x^2,r_x^2) + \lambda_1\mu_2(r_x^2,s_x^2) + \lambda_2\mu_1(s_x^2,r_x^2) + \lambda_2\mu_2(s_x^2,s_x^2)
\\
&= \lambda_1\mu_2(rs)r_xs_x - \lambda_2\mu_1(rs)r_xs_x
\\
&= (\lambda\mu)(rs)r_xs_x.
\end{aligned}
\]

From this we learn that the factors $r_x$ and $s_x$ by means of which $f$ and $\varphi$
can be brought simultaneously into the canonical form (I) are proportional to the linear
factors of $\vartheta$. For this representation to be possible at all,
$\vartheta$ must therefore have two distinct linear factors, i.e., $f$ and
$\varphi$ must have no common factor.

But the introduction of these two linear factors of $\vartheta$ is also
sufficient to represent $f$ and $\varphi$ simultaneously as sums of two squares.
For let
\[
\vartheta = r_x \cdot s_x,
\]
then by no.~\XR{126} (2)\footnote{Translator's note: The reference should be to no.~\XR{127}, (2), which lists the two vanishing relations proved in no.~\XR{125}, (7).}:
\weq{1}{\left.\begin{aligned} A_{f\vartheta} &= (as)(ar) = 0\\ A_{\varphi\vartheta} &= (\alpha s)(\alpha r) = 0\end{aligned}\right\}.}

Now by the identity theorem we have:
\[
\begin{aligned}
a_x(rs) &= r_x(as) - s_x(ar)\\
\alpha_x(rs) &= r_x(\alpha s) - s_x(\alpha r).
\end{aligned}
\]

Thus, on squaring both identities and taking account of the fact that the middle
terms on the right vanish by virtue of relations (1), we obtain:
\weq{II}{\left.\begin{aligned} f\cdot(rs)^2 &= r_x^2(as)^2 + s_x^2(ar)^2\\ \varphi\cdot(rs)^2 &= r_x^2(\alpha s)^2 + s_x^2(\alpha r)^2\end{aligned}\right\},}
which indeed represents $f$ and $\varphi$ as sums of two squares.

To carry out the transformation of $f$ and $\varphi$ in practice, one will therefore
either resolve the form $\vartheta$ into its linear factors or
\Folio{147}proceed more simply as follows. One multiplies equations (II) by
1 and $\lambda$, respectively, and adds them; one then obtains:
\[
f + \lambda\varphi = r_x^2\left\{\frac{(as)^2+\lambda(\alpha s)^2}{(rs)^2}\right\} + s_x^2\left\{\frac{(ar)^2+\lambda(\alpha r)^2}{(rs)^2}\right\}.
\]

Now $\lambda$ can be determined in such a way that the coefficient of $r_x^2$ or of
$s_x^2$ vanishes; in this case $f+\lambda\varphi$ becomes precisely the
square of the linear form $s_x$ or $r_x$, respectively (up to a constant factor).
But if $f+\lambda\varphi$ is to be a perfect square, the discriminant
\[
(f+\lambda\varphi,\ f+\lambda\varphi)^2 = (f,f)^2 + 2\lambda(f,\varphi)^2 + \lambda^2(\varphi,\varphi)^2
\]
must vanish identically. This gives a quadratic equation for $\lambda$,
namely:
\[
A_{ff} + 2\lambda A_{f\varphi} + \lambda^2 A_{\varphi\varphi} = 0.
\]

If then $\lambda_1$ and $\lambda_2$ are the roots of this equation, we have:
\[
\begin{aligned}
f + \lambda_1\varphi &= m_x^2\\
f + \lambda_2\varphi &= n_x^2,
\end{aligned}
\]
and hence:
\[
\begin{aligned}
f &= \frac{\lambda_2}{\lambda_2-\lambda_1}m_x^2 - \frac{\lambda_1}{\lambda_2-\lambda_1}n_x^2\\
\varphi &= \frac{1}{\lambda_1-\lambda_2}m_x^2 - \frac{1}{\lambda_1-\lambda_2}n_x^2.
\end{aligned}
\]

\SecMark{The form of the second order: system of three or more simultaneous forms}\GSec{12}{The form of the second order: system of three or more simultaneous forms.}

\Art{131}{131}{131. The simultaneous system of three quadratic forms}\textit{The simultaneous system of three quadratic forms.} The complete system
of three quadratic forms $f,\varphi,\psi$ consists of the following formations.

1) The original forms themselves:
\[
\begin{aligned}
f &= a_x^2 = b_x^2 = \dots\\
\varphi &= \alpha_x^2 = \beta_x^2 = \dots\\
\psi &= r_x^2 = s_x^2 = \dots;
\end{aligned}
\]

2) their six second transvectants:
\[
\begin{aligned}
(f,f)^2 &= A_{ff}, \quad (\varphi,\varphi)^2 = A_{\varphi\varphi}\\
(f,\varphi)^2 &= A_{f\varphi}, \quad (\varphi,\psi)^2 = A_{\varphi\psi}\\
(f,\psi)^2 &= A_{f\psi}, \quad (\psi,\psi)^2 = A_{\psi\psi};
\end{aligned}
\]

3) their three Jacobians (skew covariants):
\[
\begin{aligned}
(\varphi,\psi) &= \vartheta_1 = \vartheta_{1x}^2\\
(\psi,f) &= \vartheta_2 = \vartheta_{2x}^2\\
(f,\varphi) &= \vartheta_3 = \vartheta_{3x}^2;
\end{aligned}
\]

\Folio{148}4) their combinant (the only skew invariant):
\[
(a\alpha)(\alpha r)(ar) = \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 \\ \bar\alpha_0 & \bar\alpha_1 & \bar\alpha_2 \\ \bar r_0 & \bar r_1 & \bar r_2 \end{vmatrix} = R_{123},
\]
which we have already encountered in § 1. There is no form other than these thirteen
that cannot be represented as a rational integral function of them.

\Art{132}{132}{132. All products with squared bracket factors are reducible to these thirteen forms}\textit{All products with squared bracket factors are reducible to these
thirteen forms.} For any symbolic product that is to represent a new
covariant of the three forms can contain only the following bracket factors
\weq{A}{\left.\begin{array}{lcccccc}
1) & (ab) & (\alpha\beta) & (rs) & (a\alpha) & (ar) & (\alpha r)\\
 & (a\vartheta_3) & (a\vartheta_2) & (\alpha\vartheta_1) & (\alpha\vartheta_3) & (r\vartheta_2) & (r\vartheta_1)\\
 & (\vartheta_1\vartheta_1) & (\vartheta_2\vartheta_2) & (\vartheta_3\vartheta_3);\\
2) & (a\vartheta_1) & (\alpha\vartheta_2) & (r\vartheta_3) & (\vartheta_1\vartheta_2) & (\vartheta_1\vartheta_3) & (\vartheta_2\vartheta_3)
\end{array}\right\}}
and those at most to the second power. As for the fifteen
factors of the first group, we saw already in setting up the simultaneous system of \gesperrt{two} quadratic forms that every product in which they occur to the
second or first power is reducible to the forms of the system.
Our only remaining task, therefore, is to show that the bracket factors of the \gesperrt{second} group are reducents as well. We again consider first products whose
bracket factors have exponent 2. The factors
\[
(a\vartheta_1)^2,\ (\alpha\vartheta_2)^2,\ (r\vartheta_3)^2,\ (\vartheta_1\vartheta_2)^2,\ (\vartheta_1\vartheta_3)^2,\ (\vartheta_2\vartheta_3)^2
\]
occur, to begin with, in the following transvectants:
\begin{gather*}
(f,(\varphi,\psi))^2,\qquad (\varphi,(\psi,f))^2,\qquad (\psi,(f,\varphi))^2 \tag{1}\\
((\varphi,\psi),(\psi,f))^2,\quad ((\varphi,\psi),(f,\varphi))^2,\quad ((\psi,f),(f,\varphi))^2. \tag{2}
\end{gather*}

We have, however:
\weq{I}{\begin{aligned} (f,(\varphi,\psi))^2 &= (a_x^2,(\alpha r)\alpha_xr_x)^2 = (a\alpha)(\alpha r)(ar) = R_{123}\\ &= (\varphi,(\psi,f))^2 = (\psi,(f,\varphi))^2,\end{aligned}}
and consequently the transvectants of group (1) yield no new form, i.e.,
products with the factors $(a\vartheta_1)^2$, $(\alpha\vartheta_2)^2$,
$(r\vartheta_3)^2$ are reducible.

As for the transvectants of group (2), we can prove their
reducibility as follows. I shall first proceed by direct
calculation. If $f=a_x^2$, $\varphi=\alpha_x^2$, $\psi=r_x^2$,
$\chi=\mu_x^2$ represent any four quadratic forms, then we have:
\[
\FolioM{149}\begin{aligned}
U &= ((f,\varphi),(\psi,\chi))^2 = (a\alpha)(r\mu)(a_x\alpha_x,\ r_x\mu_x)^2\\
&= \frac{1}{2}(a\alpha)(r\mu)\{(ar)(\alpha\mu)+(a\mu)(\alpha r)\}\\
&= \frac{1}{2}(G_1+G_2).
\end{aligned}
\]

The difference of the two terms on the right is:
\[
G_1-G_2=(a\alpha)(r\mu)\{(ar)(\alpha\mu)-(a\mu)(\alpha r)\},
\]
or, since
\[
(ar)(\alpha\mu)-(a\mu)(\alpha r)=(a\alpha)(r\mu)
\]
(identity theorem), one obtains:
\[
G_1-G_2=(a\alpha)^2(r\mu)^2=A_{f\varphi}A_{\psi\chi}.
\]

If we add the two equations:
\[
\begin{aligned}
U &= \frac{1}{2}(G_1+G_2)\\
\frac{1}{2}A_{f\varphi}A_{\psi\chi} &= \frac{1}{2}(G_1-G_2),
\end{aligned}
\]
we obtain:
\[
U+\frac{1}{2}A_{f\varphi}A_{\psi\chi}=(a\alpha)(r\mu)(ar)(\alpha\mu),
\]
or, if we apply the product theorem to the symbolic product on the right:
\[
U+\frac{1}{2}A_{f\varphi}A_{\psi\chi}=\frac{1}{2}\{A_{f\varphi}A_{\psi\chi}+A_{f\psi}A_{\varphi\chi}-A_{f\chi}A_{\varphi\psi}\},
\]
hence
\weq{II}{U=((f,\varphi),(\psi,\chi))^2=\frac{1}{2}\{A_{f\psi}A_{\varphi\chi}-A_{f\chi}A_{\varphi\psi}\}.}

For $\chi=f$ one obtains from this
\[
((f,\varphi),(\psi,f))^2=\frac{1}{2}(A_{f\psi}A_{f\varphi}-A_{ff}A_{\varphi\psi})=A_{\vartheta_3\vartheta_2}.
\]

One can obtain the same result more rapidly by Aronhold's process. For if in the identity
\[
\begin{aligned}
2(\vartheta_3,\vartheta_3)^2 &= A_{ff}A_{\varphi\varphi}-A_{f\varphi}^2\\
&= (ab)^2(\alpha\beta)^2-(a\alpha)^2(b\beta)^2
\end{aligned}
\]
one introduces the symbol $r$ in place of the symbol $\alpha$ by a single application of the delta process, one obtains, since
\[
\begin{aligned}
\delta(\vartheta_3) &= \delta(f,\varphi)=(f,\psi)=-\vartheta_2\\
-4(\vartheta_3,\vartheta_2)^2 &= 2(ab)^2(\alpha r)^2-2(a\alpha)^2(br)^2,
\end{aligned}
\]
or
\weq{III}{A_{\vartheta_3\vartheta_2}=-\frac{1}{2}\{A_{ff}A_{\varphi\psi}-A_{f\varphi}A_{f\psi}\}=(\vartheta_3\vartheta_2)^2.}

Analogous relations are obtained for $A_{\vartheta_3\vartheta_1}$ and $A_{\vartheta_1\vartheta_2}$. Consequently products which contain the factors $(\vartheta_1\vartheta_2)^2$, $(\vartheta_1\vartheta_3)^2$, $(\vartheta_2\vartheta_3)^2$ are reducible to forms of the system.

\NextFolio{150}\Art{133}{133}{133. Products which contain the bracket factors (A) to the first power are reducible}\textit{Products which contain the bracket factors (A) to the first power are reducible.} It remains, therefore, only to examine products in which no bracket factor occurs to a power higher than the first. Here, too, we need prove reducibility only for products in which the last six bracket factors
\[
(a\vartheta_1)\quad(\alpha\vartheta_2)\quad(r\vartheta_3)\quad(\vartheta_1\vartheta_2)\quad(\vartheta_1\vartheta_3)\quad(\vartheta_2\vartheta_3)
\]
occur to the first power. The proof proceeds exactly as for two simultaneous quadratic forms. We need only show that the products
\[
(a\vartheta_1)a_x\vartheta_{1y},\ \ldots,\ (\vartheta_1\vartheta_2)\vartheta_{1x}\vartheta_{2y},\ \ldots
\]
are reducible. The formulas required for this follow directly from relation (2) of no.~\XR{125}:
\[
(f,\varphi)_y=(a\alpha)a_x\alpha_y-\frac{1}{2}A_{f\varphi}(xy)
\]
If one replaces the quadratic form $\varphi$ here by the quadratic form $\vartheta_1$, one obtains:
\weq{I}{(f,\vartheta_1)_y=(a\vartheta_1)a_x\vartheta_{1y}-\frac{1}{2}A_{f\vartheta_1}(xy);}
and if one further substitutes $\vartheta_2$ for $f$ in this, one also obtains:
\weq{II}{(\vartheta_2,\vartheta_1)_y=(\vartheta_2\vartheta_1)\vartheta_{2x}\vartheta_{1y}-\frac{1}{2}A_{\vartheta_2\vartheta_1}(xy).}

Both relations show that the products
\[
(a\vartheta_1)a_x\vartheta_{1y}\quad\text{and}\quad(\vartheta_2\vartheta_1)\vartheta_{2x}\vartheta_{1y}
\]
are reducible; for the forms $A_{f\vartheta_1}$, $A_{\vartheta_2\vartheta_1}$ are reducible by the expansions in no.~\XR{132}, and the forms $(f,\vartheta_1)$ and $(\vartheta_2,\vartheta_1)$ are reducible as Jacobians of Jacobians. Indeed, as follows directly from the general formula (III) of no.~\XR{53}, one has:
\weq{III}{(f,\vartheta_1)=(f,(\varphi,\psi))=-\frac{1}{2}\{A_{f\varphi}\psi-A_{f\psi}\varphi\},}
and likewise:
\[
(\vartheta_2,\vartheta_1)=((\psi,f),\vartheta_1)=-\frac{1}{2}\{A_{f\vartheta_1}\psi-A_{\psi\vartheta_1}f\},
\]
or, since
\[
A_{\psi\vartheta_1}=(r\vartheta_1)^2=(\psi,(\varphi,\psi))^2=0
\]
and
\[
A_{f\vartheta_1}=(a\vartheta_1)^2=R_{123}:
\]
we have:
\weq{IV}{(\vartheta_2,\vartheta_1)=-\frac{1}{2}R_{123}\psi.}

Relations (I) and (II), on using these values (III) and (IV), therefore become:
\weq{V}{\FolioM{151}
\left.\begin{aligned}
(a\vartheta_1)a_x\vartheta_{1y} &= \frac{1}{2}\{A_{f\psi}\varphi_y\varphi_x-A_{f\varphi}\psi_y\psi_x+R_{123}(xy)\}\\
(\vartheta_1\vartheta_2)\vartheta_{2x}\vartheta_{1y} &= \frac{1}{2}\{R_{123}\psi_y\psi_x+\frac{1}{2}(xy)(A_{\psi\psi}A_{f\varphi}-A_{\psi\varphi}A_{\psi f})\}
\end{aligned}\right\}.
}

Thus all products in which any one of the bracket factors present occurs \gesperrt{to the first power} are reducible. Convolution of these products gives products with squared bracket factors, which can likewise be reduced to the forms of the system. Accordingly, all bracket factors are reducents, and the simultaneous system of three quadratic forms consists only of the thirteen forms enumerated at the outset.

\Art{134}{134}{134. Relations between the forms of the system}\textit{Relations between the forms of the system.} For clarity I shall first set out once more in tabular form all the relations obtained hitherto, and supplement them with a few new ones that follow directly from the general formulas for Jacobians.

1) Relations between the second transvectants.
\[
\begin{gathered}
\alpha)\quad
\left.\begin{aligned}
A_{f\vartheta_2} &= A_{f\vartheta_3} = 0\\
A_{\varphi\vartheta_1} &= A_{\varphi\vartheta_3} = 0\\
A_{\psi\vartheta_1} &= A_{\psi\vartheta_2} = 0
\end{aligned}\right\}\ \text{cf. no.~\XR{127} (2),}\\
\beta)\quad
\left.\begin{aligned}
2A_{\vartheta_1\vartheta_1} &= -R_{\varphi\psi} = A_{\varphi\varphi}A_{\psi\psi}-A_{\varphi\psi}^2\\
2A_{\vartheta_2\vartheta_2} &= -R_{f\psi} = A_{ff}A_{\psi\psi}-A_{f\psi}^2\\
2A_{\vartheta_3\vartheta_3} &= -R_{f\varphi} = A_{ff}A_{\varphi\varphi}-A_{f\varphi}^2
\end{aligned}\right\}\ \text{cf. no.~\XR{127} (1),}\\
\gamma)\quad
\left.\begin{aligned}
2A_{\vartheta_1\vartheta_2} &= -A_{\psi\psi}A_{f\varphi}+A_{\psi f}A_{\psi\varphi}\\
2A_{\vartheta_1\vartheta_3} &= -A_{\varphi\varphi}A_{f\psi}+A_{\varphi f}A_{\varphi\psi}\\
2A_{\vartheta_2\vartheta_3} &= -A_{ff}A_{\varphi\psi}+A_{f\varphi}A_{f\psi}
\end{aligned}\right\}\ \text{cf. no.~\XR{132} (III).}
\end{gathered}
\]

2) Relations between the combinant and the second transvectants:
\[
\begin{aligned}
\alpha)\quad R_{123}&=A_{f\vartheta_1}=A_{\varphi\vartheta_2}=A_{\psi\vartheta_3},\ \text{cf. no.~\XR{132} (I),}\\
\beta)\quad 2R_{123}^2&=
\begin{vmatrix}
A_{ff} & A_{f\varphi} & A_{f\psi}\\
A_{\varphi f} & A_{\varphi\varphi} & A_{\varphi\psi}\\
A_{\psi f} & A_{\psi\varphi} & A_{\psi\psi}
\end{vmatrix}.
\end{aligned}
\]

This relation is an immediate consequence of the general relation (II) of no.~\XR{49}. One also sees that the right-hand sides of the relations $\beta)$ and $\gamma)$ in (1) are nothing other than the minors of this determinant. From this relation one can deduce many others of the kind furnished by the theorems on adjoint determinants
\Folio{152}(cf. vol. I, nos.~87, 88); I shall not, however, go into these further.

3) Relations between the covariants of the system.

$\alpha)$ The relations for the Jacobians $(f,\vartheta_i)$, $(\varphi,\vartheta_i)$, $(\psi,\vartheta_i)$, $(\vartheta_i,\vartheta_k)$. They follow at once from the general formula no.~\XR{53} (III). From it one obtains, for example:
\[
\left.\begin{aligned}
2(f,\vartheta_1) &= -A_{f\varphi}\psi+A_{f\psi}\varphi\\
2(f,\vartheta_2) &= -A_{f\psi}f+A_{ff}\psi\\
2(f,\vartheta_3) &= -A_{ff}\varphi+A_{f\varphi}f
\end{aligned}\right\}\ \text{cf. also no.~\XR{127} (3)}
\]
and likewise
\[
\left.\begin{aligned}
2(\vartheta_2,\vartheta_1) &= -R_{123}\psi\\
2(\vartheta_1,\vartheta_3) &= -R_{123}\varphi\\
2(\vartheta_3,\vartheta_2) &= -R_{123}f
\end{aligned}\right\}\ \text{cf. no.~\XR{133} (IV).}
\]

$\beta)$ Expression of the Jacobians $\vartheta_i$ in terms of even forms:
\[
\left.\begin{aligned}
-2\vartheta_1^2 &= A_{\varphi\varphi}\psi^2-2A_{\varphi\psi}\varphi\psi+A_{\psi\psi}\varphi^2\\
-2\vartheta_2^2 &= A_{ff}\psi^2-2A_{f\psi}f\psi+A_{\psi\psi}f^2\\
-2\vartheta_3^2 &= A_{ff}\varphi^2-2A_{f\varphi}f\varphi+A_{\varphi\varphi}f^2
\end{aligned}\right\}\ \text{no.~\XR{48} (I).}
\]

$\gamma)$ General relation for three quadratic forms:
\[
\begin{vmatrix}
A_{ff} & A_{f\varphi} & A_{f\psi} & f\\
A_{f\varphi} & A_{\varphi\varphi} & A_{\varphi\psi} & \varphi\\
A_{f\psi} & A_{\varphi\psi} & A_{\psi\psi} & \psi\\
f & \varphi & \psi & 0
\end{vmatrix}=0
\quad\text{and}\quad
\begin{vmatrix}
A_{\vartheta_1\vartheta_1} & A_{\vartheta_2\vartheta_1} & A_{\vartheta_3\vartheta_1} & \vartheta_1\\
A_{\vartheta_1\vartheta_2} & A_{\vartheta_2\vartheta_2} & A_{\vartheta_3\vartheta_2} & \vartheta_2\\
A_{\vartheta_1\vartheta_3} & A_{\vartheta_2\vartheta_3} & A_{\vartheta_3\vartheta_3} & \vartheta_3\\
\vartheta_1 & \vartheta_2 & \vartheta_3 & 0
\end{vmatrix}=0.
\]
The last two relations again follow directly from the general formula (III) of no.~\XR{50}.

\Art{135}{135}{135. Further relations between the forms of the system}\textit{Further relations between the forms of the system.} In view of the far-reaching importance of the theory of quadratic forms for other investigations, I shall supplement this table with a few further relations, which we shall derive below. From the identities\footnote{Translator's note: In the first identity the coefficient of \ensuremath{x_2^2} should be \ensuremath{\bar a_2}, not \ensuremath{a_2}. The coefficients of \ensuremath{f} are the barred coefficients in the first row of the ensuing determinant.}
\[
\begin{aligned}
\bar a_0 x_1^2 + 2\bar a_1 x_1 x_2 + a_2 x_2^2 - f &= 0
\\
\bar\alpha_0 x_1^2 + 2\bar\alpha_1 x_1 x_2 + \bar\alpha_2 x_2^2 - \varphi &= 0\\
\bar r_0 x_1^2 + 2\bar r_1 x_1 x_2 + \bar r_2 x_2^2 - \psi &= 0\\
y_2^2 x_1^2 - 2y_1y_2x_1x_2 + y_1^2x_2^2 - (xy)^2 &= 0
\end{aligned}
\]
we eliminate the four quantities $x_1^2, 2x_1x_2, x_2^2, -1$ and obtain the following determinant, which must vanish:
\[
\FolioM{153}\begin{vmatrix}
\bar a_0 & \bar a_1 & \bar a_2 & f \\
\bar \alpha_0 & \bar \alpha_1 & \bar \alpha_2 & \varphi \\
\bar r_0 & \bar r_1 & \bar r_2 & \psi \\
y_2{}^2 & -y_1y_2 & y_1{}^2 & (xy)^2
\end{vmatrix} = 0.
\]
Expanding it by the last column, we obtain
\[
R\,(xy)^2 = (\bar \alpha_0\,\bar r_1\,y_1{}^2)\cdot f - (\bar a_0\,\bar r_1\,y_1{}^2)\cdot\varphi + (\bar a_0\,\bar \alpha_1\,y_1{}^2)\cdot\psi.
\]
But we now have\footnote{Translator's note: The first entry of the last row of the first minor displayed below should be \ensuremath{y_2{}^2}, not \ensuremath{y_1{}^2}. The minor is obtained from the preceding determinant by deleting its first row and last column.}:
\[
\begin{aligned}
(\bar \alpha_0\,\bar r_1\,y_1{}^2) &=
\begin{vmatrix}
\bar \alpha_0 & \bar \alpha_1 & \bar \alpha_2 \\
\bar r_0 & \bar r_1 & \bar r_2 \\
y_1{}^2 & -y_1y_2 & y_1{}^2
\end{vmatrix}
=
\begin{vmatrix}
\alpha_1{}^2 & \alpha_1\alpha_2 & \alpha_2{}^2 \\
r_1{}^2 & r_1r_2 & r_2{}^2 \\
y_2{}^2 & -y_1y_2 & y_1{}^2
\end{vmatrix}\\
&= (\alpha_1 r_2 - \alpha_2 r_1)(\alpha_1 y_1 + \alpha_2 y_2)(r_1 y_1 + r_2 y_2)\\
&= (\alpha r)\,\alpha_y r_y = \vartheta_1(y).
\end{aligned}
\]
Hence the following relation holds:
\weq{I}{R\,(xy)^2 = f(x)\,\vartheta_1(y) + \varphi(x)\,\vartheta_2(y) + \psi(x)\,\vartheta_3(y)}
or, if we interchange $x$ and $y$,
\weq{II}{R\,(xy)^2 = f(y)\,\vartheta_1(x) + \varphi(y)\,\vartheta_2(x) + \psi(y)\,\vartheta_3(x).}
Both are in turn a source of new relations. For $y_i = x_i$ the two equations (I) and (II) give the relation:
\weq{III}{f\vartheta_1 + \varphi\vartheta_2 + \psi\vartheta_3 = 0.}
If, on the other hand, in (II) we replace $y_1$ by $-a_2 (= -b_2)$ and $y_2$ by $a_1 (= -b_1)$,\footnote{Translator's note: The second substitution should read \ensuremath{a_1\,(=b_1)}. With \ensuremath{y_1=-b_2}, it is \ensuremath{y_2=b_1} that makes \ensuremath{(xy)=b_x} and hence gives the required square.} etc., we obtain:
\weq{IV$_\text{a}$}{\left.
\begin{aligned}
R f &= A_{ff}\vartheta_1 + A_{f\varphi}\vartheta_2 + A_{f\psi}\vartheta_3 \\
R \varphi &= A_{f\varphi}\vartheta_1 + A_{\varphi\varphi}\vartheta_2 + A_{\varphi\psi}\vartheta_3 \\
R \psi &= A_{f\psi}\vartheta_1 + A_{\varphi\psi}\vartheta_2 + A_{\psi\psi}\vartheta_3
\end{aligned}
\right\}\,.}
Likewise, from relation (I), by replacing the variable $y$ in it by the coefficients of the form $\vartheta_i$, one finds:
\weq{IV$_\text{b}$}{\left.
\begin{aligned}
R \vartheta_1 &= A_{\vartheta_1\vartheta_1} f + A_{\vartheta_1\vartheta_2}\varphi + A_{\vartheta_1\vartheta_3}\psi \\
R \vartheta_2 &= A_{\vartheta_2\vartheta_1} f + A_{\vartheta_2\vartheta_2}\varphi + A_{\vartheta_2\vartheta_3}\psi \\
R \vartheta_3 &= A_{\vartheta_3\vartheta_1} f + A_{\vartheta_3\vartheta_2}\varphi + A_{\vartheta_3\vartheta_3}\psi
\end{aligned}
\right\}\,.}
In the same way as we previously obtained (no.~\XR{48}) the relation for $2\vartheta^2(x)$,
\Folio{154}we can now also calculate relations for $2\vartheta^2_{1x}\vartheta^2_{1y}$, etc. For we have\footnote{Translator's note: In the first determinant below the last entry of the last row should be \ensuremath{x_1{}^2}, as in the minor on p.~153 with \ensuremath{y} replaced by \ensuremath{x}.}:
\[
\begin{aligned}
\vartheta_1(x) &= (\varphi,\ \psi) =
\begin{vmatrix}
\bar \alpha_0 & \bar \alpha_1 & \bar \alpha_2 \\
\bar r_0 & \bar r_1 & \bar r_2 \\
x_2{}^2 & -x_1x_2 & x_2{}^2
\end{vmatrix}\\
2\vartheta_1(y) &=
\begin{vmatrix}
\bar \alpha_2 & -2\bar \alpha_1 & \bar \alpha_0 \\
\bar r_2 & -2\bar r_1 & \bar r_0 \\
y_1{}^2 & 2y_1y_2 & y_2{}^2
\end{vmatrix}.
\end{aligned}
\]
By multiplying the two determinants we obtain:
\weq{V}{2\vartheta_1(x)\vartheta_1(y) =
\begin{vmatrix}
A_{\varphi\varphi} & A_{\varphi\psi} & \varphi(x) \\
A_{\psi\varphi} & A_{\psi\psi} & \psi(x) \\
\varphi(y) & \psi(y) & (xy)^2
\end{vmatrix}\,.}
One has analogous relations for $2\vartheta_2(x)\vartheta_2(y)$, $2\vartheta_3(x)\vartheta_3(y)$. If, further, we border the determinant
\[
R = (\bar a_0\,\bar \alpha_1\,\bar r_2)
\]
first vertically with entries $0$ and horizontally with $x_1{}^2$, $-x_1x_2$, $x_2{}^2$,\footnote{Translator's note: The first and third entries of this border should be interchanged, giving \ensuremath{x_2{}^2,-x_1x_2,x_1{}^2}. Pairing this row with the reversed and scaled coefficient rows gives the evaluations at \ensuremath{x}; pairing it with the \ensuremath{y}-border gives \ensuremath{(xy)^2}, as in (VI).} and a second time, after reversing the columns of the same determinant and multiplying the second column by $-2$, vertically with $0$ and horizontally with $y_1{}^2$, $2y_1y_2$, $y_2{}^2$, and form the product of the two determinants of order four thus obtained, the result is:
\weq{VI}{\begin{vmatrix}
A_{ff} & A_{f\varphi} & A_{f\psi} & f(y) \\
A_{\varphi f} & A_{\varphi\varphi} & A_{\varphi\psi} & \varphi(y) \\
A_{\psi f} & A_{\psi\varphi} & A_{\psi\psi} & \psi(y) \\
f(x) & \varphi(x) & \psi(x) & (xy)^2
\end{vmatrix} = 0\,.}
If, finally, we give the determinant $R$ a double border, first vertically with the two columns $0\ 0$ and horizontally with the rows
\[
\begin{array}{ccccc}
x_2{}^2 & -x_1x_2 & x_1{}^2 & 0 & 0\\
y_2{}^2 & -y_1y_2 & y_1{}^2 & 0 & 0,
\end{array}
\]
and a second time, after reversing the columns and multiplying the second column by $-2$, again vertically with the two columns $0\ 0$, but horizontally with the rows
\[
\begin{array}{ccccc}
x_1{}^2 & 2x_1x_2 & x_2{}^2 & 0 & 0\\
y_1{}^2 & 2y_1y_2 & y_2{}^2 & 0 & 0,
\end{array}
\]
\Folio{155}then by multiplying the two determinants of order five we obtain the last relation:
\weq{VII}{\begin{vmatrix}
A_{ff} & A_{f\varphi} & A_{f\psi} & f(x) & f(y) \\
A_{\varphi f} & A_{\varphi\varphi} & A_{\varphi\psi} & \varphi(x) & \varphi(y) \\
A_{\psi f} & A_{\psi\varphi} & A_{\psi\psi} & \psi(x) & \psi(y) \\
f(x) & \varphi(x) & \psi(x) & 0 & (xy)^2 \\
f(y) & \varphi(y) & \psi(y) & (xy)^2 & 0
\end{vmatrix} = 0\,.}
Let this conclude the relations that hold between the forms of the system. We shall make use of them in many investigations.

\Art{136}{136}{136. The simultaneous system of n quadratic forms}\textit{The simultaneous system of $n$ quadratic forms.} From the system of the three forms $f$, $\varphi$, and $\psi$ one can now readily deduce the system of any number of quadratic forms. If we denote the forms by $f_i$, this system consists of

1) the $n$ forms $f_1, f_2, f_3 \ldots f_n$ themselves,

2) the $\tfrac{n(n-1)}{2}$ Jacobians $\vartheta_{ik} = (f_i, f_k)$,

3) the $\tfrac{n(n+1)}{2}$ invariants $A_{f_i f_k} = (f_i, f_k)^2$,\GNote{If, as Mr. Study has done, one bases the symbolic representation of a form $f$ not, as we do, on linear factors but on quadratic ones, then all the invariants of $f = a_x^{2n}$ can be expressed in terms of simultaneous invariants of these two groups of forms, of the types $(ab)^2$ and $(ab)(ac)(bc)$.}

4) the $\tfrac{n\cdot(n-1)(n-2)}{1\cdot 2\cdot 3}$ combinants $R_{ikm} = (f_i, (f_k, f_m))^2 = (f_k, (f_m, f_i))^2 = (f_m, (f_i, f_k))^2$.\,*)

One might still ask whether the transvectants of the Jacobians do not lead to new forms, namely the transvectants of two such Jacobians which together contain \gesperrt{four} different ground forms, as in
\weq{I}{((f_i, f_k), (f_\varrho, f_\sigma))^\lambda\,, \qquad \lambda = 1,\ 2\,.}
But their reducibility too has already been established. For the first transvectant is reducible as a Jacobian of Jacobians, and the second by no.~\XR{132} (II). The system therefore does indeed consist only of the forms listed above. Between these there are of course again a great many relations corresponding to those established in the foregoing,
\Folio{156}of which I shall mention here only those that refer to the transvectants given in (I). We have:
\begin{gather*}
\begin{aligned}
((f_i, f_k), (f_\varrho, f_\sigma))^0 &= \vartheta_{ik}\cdot\vartheta_{\varrho\sigma}\\
&= -\frac{1}{2}\left\{ A_{i\varrho} f_k f_\sigma - A_{i\sigma} f_k f_\varrho + A_{k\sigma} f_i f_\varrho - A_{k\varrho} f_i f_\sigma \right\}\,, \qquad \text{no.~\XR{48} (II)}
\end{aligned} \tag*{1)}\\
((f_i, f_k), (f_\varrho, f_\sigma))^1 = (\vartheta_{ik},\ \vartheta_{\varrho\sigma})
= \frac{1}{2}\left\{ R_{i\varrho\sigma} f_k - R_{k\varrho\sigma} f_i \right\} \qquad \text{no.~\XR{53} (III)} \tag*{2)}\\
((f_i, f_k), (f_\varrho, f_\sigma))^2 = (\vartheta_{ik},\ \vartheta_{\varrho\sigma})^2
= \frac{1}{2}\left\{ A_{i\varrho} A_{k\sigma} - A_{i\sigma} A_{k\varrho} \right\}\,. \qquad \text{no.~\XR{132} (II)} \tag*{3)}\\
(A_{\varrho\varrho},\ A_{kk},\ A_{\sigma\sigma},\ A_{ii}) = 0\,. \qquad \text{no.~\XR{50}.} \tag*{4)}
\end{gather*}

\SecMark{Special quadratic forms}\GSec{13}{Special quadratic forms.}

\Art{137}{137}{137. Conjugate quadratic forms}\textit{\Example{13}Conjugate quadratic forms.} In Cayley's method of solving an equation of the fourth degree by means of invariant theory (cf. no.~\XR{175}), there occur three quadratic forms $\varphi$, $\psi$, $\chi$ (the quadratic factors of the covariant $t$) whose second transvectants $A_{\varphi\psi}$, $A_{\varphi\chi}$, $A_{\psi\chi}$ vanish identically. In general we shall call three such quadratic forms $f_0$, $f_1$, $f_2$ \gesperrt{conjugate} whenever their simultaneous invariants $A_{f_0f_1}$, $A_{f_0f_2}$, $A_{f_1f_2}$ are identically zero. The complete system of three conjugate quadratic forms contains no longer 13 but only 7 independent forms. For the condition $A_{f_if_k} = 0$ makes the Jacobians\footnote{Translator's note: The middle Jacobian should read \ensuremath{\vartheta_1=(f_2,f_0)} to agree with the cyclic convention of nos.~\XR{134} and \XR{136} and the equalities in no.~\XR{138}. In the printed order its sign is reversed, and the corresponding equality in no.~\XR{138} would instead read \ensuremath{R_{012}=-A_{f_1\vartheta_1}}.}
\[
\vartheta_0 = (f_1, f_2)\,,\qquad \vartheta_1 = (f_0, f_2)\,,\qquad \vartheta_2 = (f_0, f_1)
\]
proportional to the original forms $f_0$, $f_1$, $f_2$, respectively. For by formula no.~\XR{134}, \XR{3} $(\alpha)$ we have:
\[
2(f_0,\ \vartheta_0) = -A_{f_0f_1}\cdot f_2 + A_{f_0f_2}\cdot f_1.
\]
But since the two invariants on the right vanish by hypothesis, we have:
\[
(f_0,\ \vartheta_0) = 0
\]
and likewise $(f_1,\ \vartheta_1)$, $(f_2,\ \vartheta_2)$. The vanishing of these Jacobians, however, shows by no.~\XR{128} that the two forms from which they were formed are proportional to one another. We therefore have
\[
\begin{aligned}
\vartheta_0 &= c_0 \cdot f_0 \\
\vartheta_1 &= c_1 \cdot f_1 \\
\vartheta_2 &= c_2 \cdot f_2.
\end{aligned}
\]

\Art{138}{138}{138. Canonical form of three conjugate forms}\textit{Canonical form of three conjugate forms.} One may ask: What is the algebraic expression of three conjugate
\Folio{157}forms if one takes one of them in its simplest canonical form $f_0 = 2x_1x_2$ as the starting point? To answer this question, let us suppose that $f_1 = \alpha_x^2$ is a form conjugate to $f_0 = a_x^2$; then, since by hypothesis
\[
A_{f_0f_1} = \bar a_0\bar\alpha_2 - 2\bar\alpha_1\bar a_1 + \bar\alpha_0\bar a_2 = 0, \quad \bar a_0 = \bar a_2 = 0, \quad \bar a_1 = 1,
\]
we must also have $\alpha_1 = 0$,\footnote{Translator's note: The conclusion should read \ensuremath{\bar\alpha_1=0}. With the stated coefficients of \ensuremath{f_0}, the displayed transvectant is \ensuremath{-2\bar\alpha_1}.} i.e. the form $f_1$ in question must belong to the \Example{10}pencil:
\[
F = \bar\alpha_0 x_1^2 + \bar\alpha_2 x_2^2.
\]
If now $f_1$ and $f_2$ are two forms of the pencil $F$ which are conjugate not only to $f_0$ but also to each other, then their coefficients must further satisfy the condition\footnote{Translator's note: The first term on the right should be \ensuremath{\bar\alpha_0\bar\alpha_2'}. The middle coefficients vanish, leaving just the two cross-products of the barred coefficients in the second transvectant.}:
\[
A_{f_1f_2} = \alpha_0\bar\alpha_2' + \bar\alpha_0'\bar\alpha_2 = 0.
\]
It follows that in this case the three conjugate forms have the following expressions:
\[
\begin{aligned}
f_0 &= 2x_1x_2 \\
f_1 &= \bar\alpha_0 x_1^2 + \bar\alpha_2 x_2^2 \\
f_2 &= (\bar\alpha_0 x_1^2 - \bar\alpha_2 x_2^2)\dfrac{\bar\alpha_0'}{\bar\alpha_0}.
\end{aligned}
\]

\textit{Remark.} We obtain three special forms of this kind if we put $\bar\alpha_2 = 1$ here and also determine $\bar\alpha_0$ and $\bar\alpha_0'$ in such a way that the discriminants $A_{f_1f_1}$, $A_{f_2f_2}$ take the same value $-2$ as $A_{f_0f_0}$. Under these hypotheses we have
\[
\bar\alpha_0 = -1, \quad \bar\alpha_0' = i
\]
and hence these three special forms are:
\[
\begin{aligned}
f_0 &= \phantom{-}2x_1x_2 \\
f_1 &= -(x_1^2 - x_2^2) \\
f_2 &= +i(x_1^2 + x_2^2).
\end{aligned}
\]
For these three forms the constants of proportionality in the equations mentioned at the end of no.~\XR{137},
\[
\vartheta_0 = c_0f_0, \quad \vartheta_1 = c_1f_1, \quad \vartheta_2 = c_2f_2
\]
are very easily calculated. For it is precisely because of these relations that the general relation no.~\XR{134} (2, $\alpha$)
\[
R_{012} = A_{f_0\vartheta_0} = A_{f_1\vartheta_1} = A_{f_2\vartheta_2}
\]
reduces to
\[
R_{012} = c_0A_{f_0f_0} = c_1A_{f_1f_1} = c_2A_{f_2f_2},
\]
\Folio{158}or, on inserting the numerical coefficients, to\footnote{Translator's note: The last row should be \ensuremath{(i,0,i)}, the coefficient row of \ensuremath{f_2} as displayed on p.~157. The last member should be \ensuremath{-2c_2}, since the three constants have indices \ensuremath{0,1,2}. The corrected determinant is \ensuremath{2i}, by expansion in the first row.}:
\[
\begin{vmatrix} 0 & 1 & 0 \\ -1 & 0 & 1 \\ -i & 0 & i \end{vmatrix} = -2c_0 = -2c_1 = -2c_3.
\]
From this we obtain\footnote{Translator's note: With the cyclic Jacobians of no.~\XR{137}, the correct value is \ensuremath{c_0=c_1=c_2=-i}: the corrected determinant is \ensuremath{2i} and all three discriminants are \ensuremath{-2}. If the order printed for \ensuremath{\vartheta_1} is retained, only \ensuremath{c_1} changes sign.}:
\[
c_0 = c_1 = c_2 = \sqrt{-1} = i.
\]
The product of these three quadratic forms is a form of order six
\[
t = \mathrm{Const.}\ x_1x_2(x_1^4 - x_2^4),
\]
which Klein (cf. Lectures on the Icosahedron, § 10) calls the \gesperrt{octahedron}.
For one can project the Gaussian plane onto a sphere tangent to it at the origin in such a way that the six roots of the equation $t = 0$ become precisely the vertices of an octahedron inscribed in the sphere. We shall return to the octahedron later (cf. § 19).

\Art{139}{139}{139. The quadratic forms of the cube}\textit{The quadratic forms of the cube.} In no.~\XR{138} we had set ourselves the problem of constructing quadratic forms whose second transvectants $A_{f_if_k}$ $(i \gtrless k)$ vanish. One can generalize the question: Can a group of quadratic forms with no common factor be determined in such a way that all their second transvectants $A_{f_if_k}$ $(i \gtrless k)$ have a fixed value $\varrho$?

To answer this question we again take as one of the quadratic forms the form
\[
f_0 = 2x_1x_2.
\]
We know that its discriminant has the value $-2$, and we shall assume that the other forms $f_i$ $(i = 1, 2 \dots n)$ likewise have a normal form in which their discriminant is
\[
A_{f_if_i} = -2
\]
The question then is: Under these hypotheses, what are the forms $f_i$ whose second transvectants $A_{f_if_k}$ $(i \gtrless k)$ with one another and with $f_0$ have the fixed value $\varrho$? It may be noted at the outset that this value $\varrho$ must differ from $\pm 2$. For since the required forms are to have no common factor, their resultants must satisfy
\[
R_{f_if_k} \lessgtr 0
\]
But by no.~\XR{134} (1, $\beta$) we have
\[
\FolioM{159}R_{f_if_k} = \begin{vmatrix} A_{f_if_k} & A_{f_if_i} \\ A_{f_kf_k} & A_{f_if_k} \end{vmatrix} = \begin{vmatrix} A_{f_if_k} & -2 \\ -2 & A_{f_if_k} \end{vmatrix} = A_{f_if_k}^2 - 4 \gtrless 0.
\]
i.e. $A_{f_if_k}$ must differ from $\pm 2$.

\Art{140}{140}{140. The four quadratic forms of the cube}Let now $f_1 = x^2 + 2bx + c$, where for simplicity we have again taken the coefficient of $x^2$ to be 1, be a first form with the required properties, and let
\[
f_2 = \alpha x^2 + 2\beta x + \gamma
\]
be a second; then by our hypotheses the following relations must hold:
\weq{I}{
\left.\begin{aligned}
A_{f_1f_1} &= 2(c - b^2) = -2 \\
A_{f_0f_1} &= -2b = \varrho \\
A_{f_2f_2} &= 2(\alpha\gamma - \beta^2) = -2 \\
A_{f_0f_2} &= -2\beta = \varrho \\
A_{f_1f_2} &= \gamma + c\alpha - 2b\beta = \varrho
\end{aligned}\right\} .
}
These are precisely five equations in five unknowns. The first two determine the coefficients of $f_1$ linearly; from the last three, on the other hand, one obtains a quadratic equation for $\alpha$ or $\gamma$, and one thus sees that, besides the three forms $f_0 f_1 f_2$, there is a further form $f_3$ such that the five invariants
\[
A_{f_0f_1}, \quad A_{f_0f_2}, \quad A_{f_0f_3}, \quad A_{f_1f_2}, \quad A_{f_1f_3}
\]
have the value $\varrho$. The problem as stated, however, requires that $A_{f_2f_3} = \varrho$ as well. But since the coefficients of $f_2$ and $f_3$ are already completely determined by the five equations above, this requirement can only be a condition on $\varrho$. Let us therefore assume that $\varrho$ is a positive quantity and ask what numerical value it must have in order that, in general,
\[
A_{f_if_k} = \varrho
\]
hold. The answer is supplied by the relation no.~\XR{136} (4), which must hold between the second transvectants of four forms and which we derived in general in no.~\XR{50}. It was:
\[
\begin{vmatrix}
(f,f)^2, & (f,\varphi)^2, & (f,\psi)^2, & (f,\chi)^2 \\
(\varphi,f)^2, & (\varphi,\varphi)^2, & (\varphi,\psi)^2, & (\varphi,\chi)^2 \\
(\psi,f)^2, & (\psi,\varphi)^2, & (\psi,\psi)^2, & (\psi,\chi)^2 \\
(\chi,f)^2, & (\chi,\varphi)^2, & (\chi,\psi)^2, & (\chi,\chi)^2
\end{vmatrix} = 0.
\]
\Folio{160}Substituting in it the values $+\varrho$ and $-2$ of the second transvectants, we obtain:
\[
\begin{vmatrix}
-2, & \varrho, & \varrho, & \varrho \\
\varrho, & -2, & \varrho, & \varrho \\
\varrho, & \varrho, & -2, & \varrho \\
\varrho, & \varrho, & \varrho, & -2
\end{vmatrix} = 0,
\]
or, on putting $-\tfrac{2}{\varrho} = \sigma$ and reducing suitably, we obtain\footnote{Translator's note: The entry in row 3, column 4 of the reduced determinant should be \ensuremath{0}, not \ensuremath{-1}. After scaling the preceding matrix by \ensuremath{1/\varrho}, subtracting its first column from each of the last three and taking out a factor \ensuremath{1-\sigma} from each of those columns leaves \ensuremath{-I_3} in the lower right. The corrected determinant is \ensuremath{-(\sigma+3)}.}:
\[
(1 - \sigma)^3 \begin{vmatrix}
\sigma & 1 & 1 & 1 \\
1 & -1 & 0 & 0 \\
1 & 0 & -1 & -1 \\
1 & 0 & 0 & -1
\end{vmatrix} = 0,
\]
or finally: $(1 - \sigma)^3(\sigma + 3) = 0.$

\Art{141}{141}{141. The four quadratic forms of the cube}The cubic factor $(1 - \sigma)^3 = 0$ gives $\varrho = -2$ as a solution;
this is precisely the one we have excluded. The only remaining solution is
\[
\sigma = -3
\]
hence
\[
\varrho = +\frac{2}{3}.
\]
Using this value, the five conditions (I) on the coefficients become\footnote{Translator's note: Each of the first four invariant labels on the left should be preceded by \ensuremath{\tfrac12}. The corresponding equations in (I) have been divided by two; the last line has not.}:
\[
\begin{aligned}
A_{f_1f_1} &= \phantom{-}c - b^2 = -1 \\
A_{f_0f_1} &= -b = \phantom{-}\dfrac{1}{3} \\
A_{f_2f_2} &= \phantom{-}\alpha\gamma - \beta^2 = -1 \\
A_{f_0f_2} &= -\beta = \phantom{-}\dfrac{1}{3} \\
A_{f_1f_2} &= \gamma + c\alpha - 2b\beta = \phantom{-}\dfrac{2}{3}.
\end{aligned}
\]
It follows at once that $b = -\tfrac{1}{3}$, $c = -\tfrac{8}{9}$, $\beta = -\tfrac{1}{3}$. Hence for $\alpha$ and $\gamma$ we obtain:
\weq{II}{
\left.\begin{aligned}
\gamma - \dfrac{8}{9}\alpha &= +\dfrac{8}{9} \\
\alpha\gamma &= -\dfrac{8}{9}
\end{aligned}\right\} .
}
If in $f_2$ we write the constant $\gamma$ in the form $-\tfrac{8}{9}\gamma'$, then equations (II) take the symmetrical form:
\[
\begin{aligned}
\gamma' + \alpha &= -1\\
\alpha\gamma' &= \phantom{-}1
\end{aligned}
\]
\Folio{161}whence one sees that $\alpha$ and $\gamma'$ are the two cube roots $\varepsilon$ and $\varepsilon^2$ of unity. The four required forms $f$ are accordingly:
\[
\begin{aligned}
f_0 &= 2\,x_1x_2\\
f_1 &= x_1^2 - \frac{2}{3}\,x_1x_2 - \frac{8}{9}\,x_2^2\\
f_2 &= \varepsilon\,x_1^2 - \frac{2}{3}\,x_1x_2 - \frac{8}{9}\,\varepsilon^2 x_2^2\\
f_3 &= \varepsilon^2\,x_1^2 - \frac{2}{3}\,x_1x_2 - \frac{8}{9}\,\varepsilon\,x_2^2.
\end{aligned}
\]
This solves the problem of determining quadratic forms $f$ whose second transvectants $A_{ik}$ all have the value $+\varrho$.

\textit{Remark.} The product of the four quadratic forms gives a form of order eight:\footnote{Translator's note: The middle term in the parentheses should be \ensuremath{-7x^3y^3}, not \ensuremath{-8x^3y^3}. With the indicated change of variables, the product of the three quadratics other than \ensuremath{f_0} is \ensuremath{(x^3-8y^3)(x^3+y^3)}.}
\[
W = \text{Const.}\ xy\,(x^6 - 8x^3y^3 - 8y^6),
\]
if for simplicity we put $\frac{2}{3}x_2=y$, $x_1=x$. Klein calls this form the \gesperrt{cube} (cf. Lectures on the Icosahedron, \S~5 and 10), since one can again project the Gaussian plane onto a sphere tangent to it at the origin in such a way that the eight roots of $W=0$ determine on the sphere eight points which are precisely the eight vertices of a cube inscribed in it. On this form $W$, see also \S~19.

\Art{142}{142}{142. Relations between the four forms fi}\textit{Relations between the four forms $f_i$.} One sees directly that the sum of all four forms vanishes identically; hence the first relation is:
\weq{1}{f_0+f_1+f_2+f_3=0.}
It follows that the sum of any two of them is equal, up to sign, to the sum of the other two. If we denote such a sum by $\varphi_{ik}$, we have:
\weq{2}{\begin{aligned}
\varphi_{01} &= -\varphi_{23}\\
\varphi_{02} &= -\varphi_{13}\\
\varphi_{03} &= -\varphi_{12}.
\end{aligned}}
Since, therefore, the six sums of the four forms $f_i$ taken in pairs assume only three different absolute values, they must be representable as the roots of an equation of the sixth degree, which by the simple substitution
\[
\varphi_{ik}^2 = z
\]
can be reduced to a cubic $\Phi=0$.

\Folio{162}The three forms $\varphi_{01}$, $\varphi_{02}$, $\varphi_{03}$ are three conjugate quadratic forms; for we have:
\weq{3}{\begin{aligned}
(\varphi_{01},\varphi_{02})^2 &= 0\\
(\varphi_{02},\varphi_{03})^2 &= 0\\
(\varphi_{03},\varphi_{01})^2 &= 0.
\end{aligned}}
This follows at once by calculation. Thus, for example:
\[
\begin{aligned}
(\varphi_{01},\varphi_{02})^2 &= (f_0+f_1,\,f_0+f_2)^2 = A_{00}+A_{01}+A_{02}+A_{12}\\
&= -2 + \frac{2}{3} + \frac{2}{3} + \frac{2}{3} = 0.
\end{aligned}
\]
It is further noteworthy that there is also a linear relation between the \gesperrt{squares} of the four forms $f_i$. Indeed, one verifies very easily by calculation:
\weq{4}{f_0^2+f_1^2+f_2^2+f_3^2=0.}

\textit{Remark.} 1. By virtue of relations (1) and (4), the equation:
\[
(\xi-f_0)(\xi-f_1)(\xi-f_2)(\xi-f_3)=0
\]
reduces to the three terms:
\[
\xi^4+A\xi+B=0.
\]
By the substitution
\[
\xi=\eta\sqrt[3]{A}
\]
it passes into the equation
\weq{I}{\eta^4+\eta+c=0,}
an equation of the fourth degree which has but one parameter $C$.\footnote{Translator's note: The parameter denoted by \ensuremath{C} in the prose is the constant \ensuremath{c} in equation (I).} It has a cubic resolvent, the equation $\Phi=0$ mentioned above, which of course can likewise contain only this one parameter $C$. One could use this circumstance---were it not necessary to refrain for practical reasons---to solve the general equation of the fourth degree. For this purpose one first brings it into the form (I), which is always possible, compares the parameters, and then solves equation (I) with the aid of the cubic resolvent, from whose roots $\varphi_{ik}$\footnote{Translator's note: For the cubic \ensuremath{\Phi=0} as defined on p.~161, read \ensuremath{\varphi_{ik}^2} here: its variable is \ensuremath{z=\varphi_{ik}^2}.} the roots $f_i$ of the given equation can readily be determined. (Cf. also \S~19.)

\textit{Remark.} 2. Mr. Brill has likewise shown in vol. 20 of the Math. Annalen (Binary Forms and an Equation of the Sixth Degree) that one can always find four quadratic forms such that a linear relation holds among the forms themselves and another among their squares; that is, if $f_1$, $f_2$, $f_3$, $f_4$ are the four quadratic forms, one has the relations:
\begin{gather*}
f_1+f_2+f_3+f_4=0 \tag{1}\\
\alpha_1f_1^2+\alpha_2f_2^2+\alpha_3f_3^2+\alpha_4f_4^2=0. \tag{2}
\end{gather*}
\Folio{163}He shows further that if one replaces any three of the four forms by their three Jacobians $\vartheta_{ik}$, analogous relations likewise hold between these and the fourth form. Since this is possible in four different ways, the following five quadruples of forms
\[
\begin{array}{cccc}
f_1 & f_2 & f_3 & f_4\\
f_1 & \vartheta_{23} & \vartheta_{34} & \vartheta_{42}\\
\vartheta_{13} & f_2 & \vartheta_{34} & \vartheta_{41}\\
\vartheta_{12} & \vartheta_{24} & f_3 & \vartheta_{41}\\
\vartheta_{12} & \vartheta_{23} & \vartheta_{31} & f_4
\end{array}
\]
have the same property: in each quadruple the forms are connected by relations of the forms (1) and (2) simultaneously. Once \gesperrt{one} quadruple has been found, therefore, one always obtains four others from it. In doing this one may take any of the five quadruples in \gesperrt{any} permutation as the starting point and arrive at the same four others. One thus has $24\cdot5=120$ operations at one's disposal for passing from one quadruple to another of the five, and in this respect the five quadruples form a group in the sense of the theory of equations.

\Art{142b}{142}{142. The quadratic forms of the icosahedron}\textit{The quadratic forms of the icosahedron.} By imposing on the invariant $A_{f_2f_3}$ the condition that it too should have the constant value $+\varrho$, in agreement with the other five, we arrived at four quadratic forms completely determined by this condition. But we were then free to choose the value $\pm\varrho$ for $A_{f_2f_3}$, and we shall now investigate what result the choice $A_{f_2f_3}=-\varrho$ gives. In this case the condition for the numerical value of $\varrho$ is expressed by the determinant
\[
\begin{vmatrix}
-2, & \varrho, & \varrho, & \varrho\\
\varrho, & -2, & \varrho, & \varrho\\
\varrho, & \varrho, & -2, & -\varrho\\
\varrho, & \varrho, & -\varrho, & -2
\end{vmatrix} = 0.
\]
We again replace $-\tfrac{2}{\varrho}$ in it by $\sigma$ and then obtain
\[
\begin{aligned}
\begin{vmatrix}
\sigma & 1 & 1 & 1\\
1 & \sigma & 1 & 1\\
1 & 1 & \sigma & -1\\
1 & 1 & -1 & \sigma
\end{vmatrix}
&=
\begin{vmatrix}
\sigma-1, & 1-\sigma, & 0, & 0\\
1, & \sigma, & 1, & 1\\
0, & 0, & (\sigma+1), & -(\sigma+1)\\
1, & 1, & -1, & \sigma
\end{vmatrix}\\[4pt]
&= (\sigma^2-1)
\begin{vmatrix}
1 & -1 & 0 & 0\\
1 & \sigma & 1 & 1\\
0 & 0 & 1 & -1\\
1 & 1 & -1 & \sigma
\end{vmatrix} = 0.
\end{aligned}
\]
\Folio{164}The factor $\sigma^2-1=0$ again leads to the value $\varrho=\pm 2$, which we must reject for the same reasons as before. The other factor reduces to
\[
(\sigma+1)(\sigma-1)-4=0
\]
or
\[
\sigma=\pm\sqrt5.
\]
We are free to choose the sign. We first take
\[
\sigma=+\sqrt5
\]
and then obtain
\[
\varrho=\frac{-2}{\sqrt5}.
\]
The coefficient relations (I) in no.~\XR{140} then take the following form if this time we choose the still arbitrary coefficient of $x^2$ in $f_1$ to be $\tfrac{2}{\sqrt5}$ instead of setting it equal to 1 as before:
\weq{III}{\left.\begin{aligned}
\frac{2}{\sqrt5}\,c - b^2 &= -1\\
b &= \frac{1}{\sqrt5}\\
\alpha\gamma-\beta^2 &= -1\\
\beta &= \frac{1}{\sqrt5}\\
\frac{2}{\sqrt5}\,\gamma+c\alpha-2b\beta &= \frac{-2}{\sqrt5}
\end{aligned}\right\}.}

From this it follows at once that:
\[
b=\frac{1}{\sqrt5}\,,\qquad \beta=\frac{1}{\sqrt5}\,,\qquad c=\frac{-2}{\sqrt5}.
\]
By substitution of these values the remaining equations become:
\[
\begin{aligned}
\frac{2}{\sqrt5}\,\gamma-\frac{2}{\sqrt5}\,\alpha-\frac{2}{5} &= \frac{-2}{\sqrt5}\\
\alpha\gamma &= \frac{-4}{5}.
\end{aligned}
\]
If here, again, in order to make the equations more symmetrical, we replace in $f_2$ the coefficient $\alpha$ by $\tfrac{2}{\sqrt5}\alpha'$ and the coefficient $\gamma$ by $\tfrac{-2}{\sqrt5}\gamma'$, we obtain:
\weq{IV}{\left.\begin{aligned}
\alpha'+\gamma' &= \frac{-1+\sqrt5}{2}\\
\alpha'\gamma' &= 1
\end{aligned}\right\}.}
\Folio{165}Now the fifth roots of unity are, as is well known,
\[
\begin{aligned}
\varepsilon &= \dfrac{-1+\sqrt5}{4} + i\,\dfrac{\sqrt{10+2\sqrt5}}{4}, &
\varepsilon^3 &= \dfrac{-1-\sqrt5}{4} - i\,\dfrac{\sqrt{10-2\sqrt5}}{4} \\
\varepsilon^2 &= \dfrac{-1-\sqrt5}{4} + i\,\dfrac{\sqrt{10-2\sqrt5}}{4}, &
\varepsilon^4 &= \dfrac{-1+\sqrt5}{4} - i\,\dfrac{\sqrt{10+2\sqrt5}}{4} \\
\varepsilon^5 &= 1. &&
\end{aligned}
\]

Accordingly one can also write equations (IV) in the form
\weq{V}{\begin{aligned} \alpha' + \gamma' &= \varepsilon + \varepsilon^4 \\ \alpha'\,\gamma' &= \varepsilon\cdot\varepsilon^4 \end{aligned}}
or, if one gives $\sqrt5$ the negative sign in equations (IV) as well, which our developments allow,
\weq{VI}{\begin{aligned} \alpha' + \gamma' &= \varepsilon^2 + \varepsilon^3 \\ \alpha'\,\gamma' &= \varepsilon^2\cdot\varepsilon^3. \end{aligned}}
But the two equations (V) and (VI) show:
\begin{quote}
``The coefficients $\alpha'$ and $\gamma'$ of the quadratic form $f_2$ are in each case a pair $\varepsilon^\nu$ and $\varepsilon^\mu$ of fifth roots of unity, chosen in such a way that the sum of the exponents is $\nu+\mu=5$.''
\end{quote}

There are accordingly four forms $f_2$ which possess the required properties. We thus obtain six quadratic forms whose fifteen second transvectants $A_{f_if_k}$ $(i\gtrless k)$ agree up to sign. If we further multiply the forms $f_1,\dots f_5$ by $\tfrac{\sqrt5}{2}$, they are represented by:
\[
\begin{aligned}
f_0 &= 2x_1x_2 \\
\frac{\sqrt5}{2}f_1 &= x_1^2 + x_1x_2 - x_2^2 \\
\frac{\sqrt5}{2}f_2 &= \varepsilon\,x_1^2 + x_1x_2 - \varepsilon^4 x_2^2 \\
\frac{\sqrt5}{2}f_3 &= \varepsilon^2 x_1^2 + x_1x_2 - \varepsilon^3 x_2^2 \\
\frac{\sqrt5}{2}f_4 &= \varepsilon^3 x_1^2 + x_1x_2 - \varepsilon^2 x_2^2 \\
\frac{\sqrt5}{2}f_5 &= \varepsilon^4 x_1^2 + x_1x_2 - \varepsilon\, x_2^2.
\end{aligned}
\]

\textit{Remark.} Klein gave the product of these six quadratic forms the name ``icosahedron'' (cf. loc.\ cit.), for the same reasons that led him to use the names ``octahedron'' and ``cube''. The equation of the icosahedron is accordingly
\[
\FolioM{166}x_1x_2\big(x^5 - (\varepsilon+\varepsilon^4)^5 x_2^5\big)\big(x^5 - (\varepsilon^2+\varepsilon^3)^5 x_2^5\big) = 0\,,
\]
or:\footnote{Translator's note: In the factored equation, both occurrences of \ensuremath{x^5} should read \ensuremath{x_1^5}. In the expanded equation, the middle term in the parentheses should be \ensuremath{11x_1^5x_2^5}. The two root sums in the factors have product \ensuremath{-1}, and the sum of their fifth powers is \ensuremath{-11}.}
\[
x_1x_2\big(x_1^{10} + 11\,x_1x_2 - x_2^{10}\big) = 0.
\]

I should like to draw attention also to the fact that there must be special relations between the six quadratic forms, four in number, since the forms depend only on the two parameters $x_1$ and $x_2$. Indeed, if one also multiplies the first form $f_0$ by $\tfrac{\sqrt5}{2}$ and now denotes $\tfrac{\sqrt5}{2}f_i$ by $\psi_i$, one readily finds by direct calculation the four identities:\footnote{Translator's note: For the forms as displayed on p.~165, (3) should instead read \ensuremath{\sum_{i=0}^{5}\psi_i^6=6\sqrt5\prod_{i=0}^{5}\psi_i}, and the numerical coefficient in (4) should be \ensuremath{(\sqrt5-5)/25}. In expanding the powers of the five forms with nonzero indices, only terms with total exponent of \ensuremath{\varepsilon} divisible by five survive the sum.}
\begin{gather*}
\sum_{i=0}^{i=5}\psi_i^2 = 0, \tag{1}\\
\sum_{i=0}^{i=5}\psi_i^4 = 0, \tag{2}\\
\sum_{i=0}^{i=5}\psi_i^6 = 0, \tag{3}\\
\sum_{i=0}^{i=5}\psi_i^3 = \dfrac{(1+\sqrt5)^3}{(1-\sqrt5)^2\sqrt5}\Big(\sum_1^5 \psi_i\Big)^3. \tag{4}
\end{gather*}

From the first three relations it follows at once that the equation
\[
\prod_{i=0}^{i=5}(z-\psi_i^2) = 0
\]
will have the form
\[
z^6 + az^2 + bz + c = 0.
\]

By the transformation $z = \sqrt[4]{a}\cdot y$ it passes into the form\footnote{Translator's note: Both sextics omit a cubic term. By Newton's identities and the corrected (3), the sextic in \ensuremath{z} should have the additional term \ensuremath{dz^3}, where \ensuremath{d=-2\sqrt5\prod_{i=0}^{5}\psi_i}. After the stated transformation and division by the leading coefficient, (5) should have the additional term \ensuremath{(d/a^{3/4})y^3}.}
\weq{5}{y^6 + y^2 + b'y + c' = 0.}

But these two constants $b'$ and $c'$ are still dependent on one another because of the as yet unused relation (4). They are both functions of one and the same parameter $\lambda$, and hence (5) represents an equation of the sixth degree with a \gesperrt{single} parameter. We shall have occasion later to return to such equations. If instead of the six quadratic forms one takes their first polars $f_{i_y}$, four analogous identities of the kind given above still hold. But the equation of the sixth degree which has the squares of these forms for its roots now has \gesperrt{two} parameters. This is the same equation of the sixth degree which Jacobi obtained between theta series in vol. 2 of Crelle's Journal. For if one puts:
\[
\FolioM{167}\Theta(q) = 1 + 2q + 2q^4 + 2q^9 + 2q^{16} + 2q^{25} + \cdots
\]
and
\[
\varepsilon = e^{\frac{2i\pi}{5}},
\]
one obtains
\[
\Theta(\varepsilon^\varrho\cdot q) = 1 + 2\varepsilon^\varrho q + 2\varepsilon^{4\varrho}q^4 + 2\varepsilon^{4\varrho}q^9 + 2\varepsilon^\varrho q^{16} + 2q^{25} + \cdots,
\]
or
\[
\Theta(\varepsilon^\varrho q) = \varepsilon^\varrho A_0 + A_1 + \varepsilon^{4\varrho}A_2,
\]
where
\[
\begin{aligned}
A_0 &= 2q + 2q^{16} + 2q^{36} + 2q^{81} + \cdots \\
A_1 &= 1 + 2q^{25} + 2q^{100} + 2q^{225} + \cdots \\
A_2 &= 2q^4 + 2q^9 + 2q^{49} + 2q^{64} + \cdots.
\end{aligned}
\]

If, however, we put $A_0 = x_1y_1$, $A_1 = (x_1y_2 + x_2y_1)$, $A_2 = -x_2y_2$, we have:\footnote{Translator's note: With these assignments and the normalization of the forms on p.~165, the first five equalities should read \ensuremath{\Theta(\varepsilon^j q)=\tfrac{\sqrt5}{2}f_{j+1,y}+\tfrac12 f_{0y}} for \ensuremath{j=0,\dots,4}. The first polar of \ensuremath{x_1x_2} is \ensuremath{\tfrac12(x_1y_2+x_2y_1)}, whereas the assigned \ensuremath{A_1} is the full mixed term. The last equality is unchanged.}
\[
\begin{aligned}
\Theta(q) &= f_{1y} \\
\Theta(\varepsilon q) &= f_{2y} \\
\Theta(\varepsilon^2 q) &= f_{3y} \\
\Theta(\varepsilon^3 q) &= f_{4y} \\
\Theta(\varepsilon^4 q) &= f_{5y},
\end{aligned}
\]
and moreover:
\[
\Theta(q^{25}) = f_{0y}.
\]

It is therefore indeed possible to identify these six theta series with the polars of the six quadratic forms $f_0, f_1, \dots f_5$.

\SecMark{The form of the third order}\GSec{14}{The form of the third order.}

\Art{143}{143}{143. Introductory remarks}\textit{Introductory remarks.} In the examples of no.~\XR{37} and no.~\XR{39}, which were meant to illustrate the process of transvection, we have already become acquainted with a number of covariants and invariants of the form of the third order. If one denotes the \Example{16}cubic form by\footnote{Translator's note: The second term of \ensuremath{f} should be \ensuremath{3\bar a_1x_1^2x_2}, and the last power should be \ensuremath{c_x^3}.}
\[
\begin{aligned}
f &= \bar a_0 x_1^3 + 3\bar a_1 x_1x_2 + 3\bar a_2 x_1x_2^2 + \bar a_3 x_2^3 \\
&= a_x^3 = b_x^3 = c_x^5 = \text{etc.},
\end{aligned}
\]

then the symbolic products
\[
\begin{aligned}
(f,f)^2 &= (ab)^2\,a_xb_x = \Delta \\
(\Delta,\Delta)^2 &= (ab)^2(cd)^2(ad)(bc) = A_{\Delta\Delta} = R \\
(f,\Delta) &= (ab)^2(ca)\,b_x c_x^2 = Q
\end{aligned}
\]
represent the covariants formed in the passages cited. We remarked even then that these four forms
\[
f,\ \Delta,\ R,\ Q
\]
constitute the complete system of $f$, i.e. that all other covariants and invariants of $f$ can be represented rationally and integrally by
\Folio{168}them, and it is our first task to prove this assertion. Now since all further covariants and invariants can arise only by transvection of the three covariants $f$, $\Delta$, $Q$, and must therefore be represented by symbolic products which have some of the six bracket factors
\[
(ab),\ (a\Delta),\ (\Delta\Delta_1),\ (aQ),\ (\Delta Q),\ (QQ_1)
\]
as factors, our task consists in showing that each of these six bracket factors is a \gesperrt{\Example{70}reducent} (cf. no.~\XR{124}), i.e. that every symbolic product which contains such bracket factors either vanishes identically or can be reduced to products with factors $f$, $\Delta$, $R$, $Q$. In undertaking this proof, I shall set out once more in full detail only the proof that the bracket factor $(ab)$ is a reducent. Since the course of reasoning remains the same in the proofs that follow, greater brevity will then be permissible.

\Art{144}{144}{144. The factor (ab) is a reducent}\textit{The factor $(ab)$ is a reducent.} Every symbolic product $P$ which has the factor $(ab)$ must contain, in some combination or other, two further symbols $a$ and two symbols $b$ if it is to represent an actual covariant of $f$. We express this most generally by saying that
\[
\pi = (ab)\,a_\xi a_x b_\eta b_y
\]
must be a factor of the product $P$ under investigation, where $\xi$, $x$, $\eta$, $y$ may be replaced by any symbols. This partial product $\pi$ can be regarded as a mixed polar of the form
\[
\Pi = (ab)\,a_x^2 b_y^2
\]
and is \Example{71}reducible whenever that form is reducible. But the form $\Pi$ is a term of the second polar of
\[
(f,f) = (ab)\,a_x^2 b_x^2
\]
and can therefore be represented by the polar $(f,f)_{y^2}$ itself plus terms which have the factor $(ab)^2(xy)$ (cf. no.~\XR{25}). Thus $\Pi$ is reducible if $(f,f)_{y^2}$ and also the terms with the factor $(ab)^2(xy)$ are reducible, or, what is the same thing, if $(f,f)$ and $(ab)^2a_xb_y$ are reducible. The term $(ab)^2a_xb_y$, however, is a term of the first polar of
\[
(f,f)^2 = (ab)^2a_xb_x
\]
and can therefore be replaced by this polar plus terms with the factor $(ab)^3(xy)$. The reducibility of $\Pi$ is thus reduced to the three conditions that $(f,f)$, $(f,f)^2$, $(f,f)^3$ are reducible, i.e.
\Folio{169}that they lead to known forms. But we have
\[
(f,\,f) = 0, \quad (f,\,f)^2 = \Delta, \quad (f,\,f)^3 = 0,
\]
and consequently $\pi$ is reducible, and $(ab)$ is a reducent.\footnote{Translator's note: The immediate conclusion of the calculation concerns \ensuremath{\Pi}, not \ensuremath{\pi}. The latter is then reducible as well, by the mixed polarization described on p.~168.}

\textit{Remark.} I should like to remark further that this account of reducibility agrees completely with that given in no.~\XR{124}. We then called bracket factors reducents whenever the product which contained them alone, together with all products arising from it by convolution, was reducible. In fact, we have reached the same result here, for $(f,\,f)^2$ and $(f,\,f)^{3}$ arise from $(f,\,f)$ by convolution.

\Art{145}{145}{145. The factors (aΔ) and (ΔΔ1) are reducents}\textit{The factors $(a\Delta)$ and $(\Delta\Delta_1)$ are reducents.} The first transvectant of $f$ with $\Delta$ gave the covariant $Q$; the second transvectant, however, vanishes identically (cf. also no.~\XR{62}, Examples). For if, in
\[
\Delta_x^2 = (ab)^2 a_x b_x
\]
one replaces $x$ by $c$, one obtains:
\[
(c\Delta)^2 = (ab)^2 (ac)(bc),
\]
and hence:
\[
(f,\,\Delta)^2 = (c\Delta)^2 c_x = (ab)^2 (ac)(bc) c_x.
\]

If on the right one interchanges $c$ with $b$ in one case and $c$ with $a$ in the other, and adds the three expressions thus obtained for $(f,\,\Delta)^2$, one finds:
\[
(f,\,\Delta)^2 = \frac{1}{3}(ab)(ac)(bc)\{(ab)c_x - (ac)b_x + (bc)a_x\},
\]
or:
\weq{I}{(f,\,\Delta)^2 = 0,}
since the expression within the braces vanishes identically. There are no further transvectants of $f$ with $\Delta$; $(f,\,\Delta) = Q$, $(f,\,\Delta)^2 = 0$, and consequently $(a\Delta)$ is a reducent.

Likewise $(\Delta\Delta_1)$ is a reducent, since $(\Delta,\,\Delta) = 0$, $(\Delta,\,\Delta)^2 = A_{\Delta\Delta}$.

\Art{146}{146}{146. The factor (aQ) is a reducent}\textit{The factor $(aQ)$ is a reducent.} By the developments in no.~\XR{144} we have only to investigate the values of the three transvectants:
\[
(f,\,Q), \quad (f,\,Q)^2 \quad \text{und} \quad (f,\,Q)^3
\]
Here we follow exactly the regular course of the process of transvection, first forming the first polar of $Q$. This gives:
\weq{1}{3\,Q_x^2 Q_y = (c\Delta)\{c_x^2 \Delta_y + 2\Delta_x c_x c_y\} = G_1 + 2G_2.}

We can simplify the expression on the right. The difference between the polar and one of its terms, namely
\[
3\,Q_x^2 Q_y - 3G_2 = (c\Delta)\{c_x^2 \Delta_y + 2\Delta_x c_x c_y\} - 3(c\Delta)\Delta_x c_x c_y,
\]
\Folio{170}has the factor $(c\Delta)^2(xy)$. But a product with the factor $(c\Delta)^2$ is identically zero, since $(f,\,\Delta)^2 = 0$, and such a product may be regarded as arising from that form by transvection. Consequently the two terms in (1) are equal, i.e.:
\[
(c\Delta)c_x^2 \Delta_y = (c\Delta)\Delta_x c_y c_x
\]
and accordingly the polar becomes:
\weq{2}{Q_x^2 Q_y = (c\Delta)c_x^2 \Delta_y = (c\Delta)c_x c_y \Delta_x.}

From this it follows for $y_1 = -b_2$, $y_2 = b_1$ that
\[
(bQ)Q_x^2 b_x^2 = (c\Delta)(bc)c_x \Delta_x b_x^2,
\]
or, interchanging $b$ with $c$ and adding the two expressions:
\[
\begin{aligned}
(f,\,Q) &= \frac{1}{2}(bc)c_x b_x \Delta_x \big((c\Delta)b_x - (b\Delta)c_x\big)\\
&= -\frac{1}{2}(bc)^2 b_x c_x \Delta_x^2,
\end{aligned}
\]
or
\weq{I}{(f,\,Q) = -\frac{1}{2}\Delta^2.}

If one further forms the first polar of $\Delta_x$,\footnote{Translator's note: Read \ensuremath{\Delta_x^2} here. It is the quadratic \ensuremath{\Delta} whose first polar is \ensuremath{\Delta_x\Delta_y} in (3).} one obtains:
\weq{3}{\Delta_y \Delta_x = (ab)^2 a_x b_y.}
We replace $x$ here by $\Delta'$ and, after multiplication by $\Delta'_y$, obtain:
\[
(\Delta\Delta')\Delta_y \Delta'_y = (ab)^2(a\Delta')b_y \Delta'_y = (ab)^2(a\Delta)b_y \Delta_y.
\]

If, on the other hand, we substitute the symbol $b$ for $x$ in (2), we obtain:
\[
(Qb)^2 Q_y b_y = (cb)^2(c\Delta)b_y \Delta_y.
\]
Comparison of these two equations gives:
\[
(Qb)^2 Q_y b_y = (\Delta\Delta')\Delta_y \Delta'_y.
\]

On the right stands the first transvectant of $\Delta_y^2$ with itself, which vanishes identically; hence:
\weq{II}{(f,\,Q)^2 = 0.}

Finally, if in $Q = (c\Delta)c_x^2 \Delta_x$ one puts the symbol $b$ in place of $x$, one obtains:
\[
(Qb)^3 = (c\Delta)(cb)^2(\Delta b).
\]

The same is obtained if in $\Delta = (cb)^2 c_x b_x$ one substitutes the symbol $\Delta$ in place of $x$, namely:
\[
(\Delta,\,\Delta)^2 = (c\Delta)(cb)^2(b\Delta).
\]
Comparison therefore gives:
\weq{III}{(f,\,Q)^3 = -(Qb)^3 = (\Delta,\,\Delta)^2 = A_{\Delta\Delta}.}

The three transvectants of $f$ with $Q$ are thus reducible to known forms, and consequently $(aQ)$ is a reducent.

\NextFolio{171}\Art{147}{147}{147. The factors (Δ Q) and (QQ') are reducents}\textit{The factors $(\Delta Q)$ and $(QQ')$ are reducents.} It is now easy to show from the relations just obtained that these last factors too are reducents. Since, by no.~\XR{146} (2),
\weq{1}{Q_x^2 Q_y = (c\Delta)c_x^2 \Delta_y,}
we have, on putting $y_1 = -\Delta_2$, $y_2 = +\Delta_1$,
\[
\begin{aligned}
(\Delta Q)Q_x^2 \Delta_x &= (c\Delta)(\Delta'\Delta)c_x^2 \Delta'_x\\
&= \frac{1}{2}(\Delta'\Delta)c_x^2 \{(c\Delta)\Delta'_x - (c\Delta')\Delta_x\}\\
&= +\frac{1}{2}(\Delta'\Delta)^2 \cdot c_x^3,
\end{aligned}
\]
or
\weq{IV}{(\Delta,\,Q) = \frac{1}{2}\cdot A_{\Delta\Delta}\cdot f.}

If in the same relation (1) we replace $x$ by the symbol $\Delta (= \Delta')$, we obtain:
\[
(Q\Delta)^2 Q_y = (c\Delta)(c\Delta')^2 \Delta_y = 0,
\]
since the reducent $(c\Delta)^2$ occurs on the right (cf. nos.~\XR{145} and \XR{146}). Hence:
\weq{V}{(\Delta,\,Q)^2 = 0}
and consequently $(\Delta Q)$ is a reducent.

Finally, if in this relation (1) we substitute $Q'$ for the variable $x$ and multiply by $Q'_y (= Q_y)$, we obtain:
\[
(QQ')^2 Q_y Q'_y = (c\Delta)(cQ)^2 \Delta_y Q_y.
\]
The symbolic expression on the right, however, has the value $\frac{1}{2}A_{\Delta\Delta}\cdot\Delta$. For the first polar of the vanishing transvectant $(f,\,Q)^2 = (aQ)^2 a_x Q_x$ is:\footnote{Translator's note: The normalized first polar has a factor \ensuremath{\frac{1}{2}} before the symbolic expression displayed below. There are two variable factors, and the polar averages the contributions from polarizing each in turn. The expression vanishes with or without this factor.}
\[
(f,\,Q)_y^2 = (aQ)^2\{a_x Q_y + Q_x a_y\} = 0;
\]
on the other hand:
\[
(aQ)^2\{a_x Q_y - Q_x a_y\} = (aQ)^3(xy).
\]

Consequently, by addition we obtain:
\[
(aQ)^2 a_x Q_y = \frac{1}{2}(aQ)^3(xy),
\]
and if in this we replace $x$ by $\Delta$, and $(aQ)^3$ by its value $A_{\Delta\Delta}$, we finally obtain:
\[
(a\Delta)(aQ)^2 \Delta_y Q_y = \frac{1}{2}A_{\Delta\Delta}\cdot \Delta_y^2;
\]
thus we have indeed:
\weq{VI}{(Q,\,Q)^2 = \frac{1}{2}A_{\Delta\Delta}\cdot \Delta.}
\Folio{172}But since, for well-known reasons, $(Q,\,Q) = 0$ and $(Q,\,Q)^3 = 0$ as well, $(Q,\,Q')$ is a reducent.\footnote{Translator's note: Read \ensuremath{(QQ')} without the comma. The reducent is the bracket factor named in the heading of no.~\XR{147}, not a transvectant.}

Thus every possible bracket factor is a reducent, and we have the theorem:
\begin{quote}
``The complete system of the form $f$ of order three consists of the four forms $f$, $\Delta$, $A_{\Delta\Delta}$, $Q$.''
\end{quote}

\Art{148}{148}{148. Table of the values of the transvectants of these four forms}\textit{Table of the values of the transvectants of these four forms.} I shall arrange the results obtained in this proof once more in tabular form. If
\[
f = a_x^3,
\]
then the symbolic representations of the ground forms of the system are:
\[
\begin{aligned}
(f,\,f)^2 &= \Delta = (ab)^2 a_x b_x\\
(\Delta,\,\Delta)^2 &= A_{\Delta\Delta} = R = (ab)^2(cd)^2(ad)(bc)\\
(f,\,\Delta) &= Q = (c\Delta)c_x^2 \Delta_x = (ab)^2(cb)c_x^2 a_x.
\end{aligned}
\]

For the values of the transvectants we obtained:
\begin{gather*}
(f,\,f) = 0, \quad (f,\,f)^2 = \Delta, \quad (f,\,f)^3 = 0 \tag{1}\\
(\Delta,\,\Delta) = 0, \quad (\Delta,\,\Delta)^2 = A_{\Delta\Delta} = R \tag{2}\\
(Q,\,Q) = 0, \quad (Q,\,Q)^2 = \frac{1}{2}A_{\Delta\Delta}\cdot \Delta, \quad (Q,\,Q)^3 = 0 \tag{3}\\
(f,\,\Delta) = Q, \quad (f,\,\Delta)^2 = 0 \tag{4}\\
(\Delta,\,Q) = \frac{1}{2}A_{\Delta\Delta}\cdot f, \quad (\Delta,\,Q)^2 = 0 \tag{5}\\
(f,\,Q) = -\frac{1}{2}\Delta^2, \quad (f,\,Q)^2 = 0, \quad (f,\,Q)^3 = A_{\Delta\Delta}. \tag{6}
\end{gather*}

Among the covariants of the system there is one skew form, namely the covariant $Q$. Its square must be expressible in terms of the remaining even forms. To obtain this expression, we note that it is the Jacobian of $f$ and $\Delta$. By using the general formula for Jacobians (no.~\XR{48}, I), we arrive at the relation, already discovered by Cayley, between the four ground forms of the system:
\[
2Q^2 =
\begin{vmatrix}
(f,\,f)^2, & (f,\,\Delta)^2, & f \\
(f,\,\Delta)^2, & (\Delta,\,\Delta)^2, & \Delta \\
f, & \Delta, & 0
\end{vmatrix}
=
\begin{vmatrix}
\Delta, & 0, & f \\
0, & R, & \Delta \\
f, & \Delta, & 0
\end{vmatrix}
\]
or:
\weq{I}{2Q^2 + \Delta^3 + Rf^2 = 0.}

\Folio{173}We shall make use of this relation in solving the equation of the third degree.

\Art{149}{149}{149. The system of forms of Q + λ f}\textit{The \Example{27}system of forms of $Q + \lambda f$.} We saw that the form $f$ possesses a covariant of the same order in the variables, namely the form $Q$, and we may therefore ask for the values of the ground forms of the pencil
\[
Q + \lambda f,
\]
that is, of the forms
\[
\Delta_{Q+\lambda f}, \quad R_{Q+\lambda f}, \quad Q_{Q+\lambda f}.
\]

For this purpose we can proceed by direct transvection or use Aronhold's process. We shall take the former course here and readily obtain:
\begin{gather*}
\begin{aligned}
\Delta_{Q+\lambda f} &= (Q+\lambda f,\, Q+\lambda f)^2 = (Q,\,Q)^2 + 2\lambda(Q,\,f)^2 + \lambda^2(f,\,f)^2\\
&= \frac{1}{2}R\cdot\Delta + \lambda^2\Delta = \left(\lambda^2 + \frac{R}{2}\right)\Delta
\end{aligned} \tag{1}\\
\begin{aligned}
R_{Q+\lambda f} &= \left(\left(\lambda^2+\frac{R}{2}\right)\Delta,\, \left(\lambda^2+\frac{R}{2}\right)\Delta\right)^2 = \left(\lambda^2+\frac{R}{2}\right)^2(\Delta,\,\Delta)^2\\
&= \left(\lambda^2+\frac{R}{2}\right)^2 R
\end{aligned} \tag{2}\\
\begin{aligned}
Q_{Q+\lambda f} &= \left(Q+\lambda f,\, \left(\lambda^2+\frac{R}{2}\right)\Delta\right) = \left(\lambda^2+\frac{R}{2}\right)\left\{(Q,\,\Delta) + \lambda(f,\,\Delta)\right\}\\
&= \left(\lambda^2+\frac{R}{2}\right)\left\{-\frac{R}{2}f + \lambda Q\right\}.
\end{aligned} \tag{3}
\end{gather*}

\Art{150}{150}{150. Examples for practice}\textit{Examples for practice.} In calculating the table in no.~\XR{148} we used only the process of transvection. The fact that $f$ possesses a covariant $Q$, likewise of order three in the variables, suggests that Aronhold's related process may offer a simpler way to find such transvectants. Indeed, by applying the delta operator to any transvectant of known value, we can also calculate the values of other transvectants. I recall first that in no.~\XR{63}, under the assumption
\weq{I}{\delta f = Q,}
we obtained the following relations:
\weq{II}{\delta Q = -\frac{1}{2}Rf, \quad \delta\Delta = 0, \quad \delta R = 0.}

If we now apply the delta operator to the two relations
\[
\begin{aligned}
(f,\,\Delta)^2 &= 0\\
(f,\,Q)^2 &= 0,
\end{aligned}
\]
we obtain:
\weq{1}{\delta(f,\,\Delta)^2 = (\delta f,\,\Delta)^2 + (f,\,\delta\Delta)^2 = 0,}
\Folio{174}hence, by relations (I) and (II),
\begin{gather*}
(Q,\,\Delta)^2 = 0\\
\delta(f,\,Q)^2 = (\delta f,\,Q)^2 + (f,\,\delta Q)^2 = 0, \tag{2}
\end{gather*}
or:
\[
(Q,\,Q)^2 + \left(f,\,-\frac{1}{2}R\cdot f\right)^2 = 0,
\]
or:
\[
(Q,\,Q)^2 = \frac{R}{2}\cdot\Delta.
\]

One sees how transvectants can often be calculated very simply in this way. We shall make still more extensive use of this method in the theory of quartic forms.

\Art{151}{151}{151. First application: The discriminant of the form f}\textit{First application: The discriminant of the form $f$.} As is well known, the discriminant of a form can be represented as the resultant of the equations obtained by setting its first partial derivatives equal to zero. (Cf. vol. I, nos.~173 and 178.) In the present case the two first partial derivatives of $f = a_x^3 = b_x^3$ are two quadratic forms\footnote{Translator's note: The exponent in the display for \ensuremath{f_1} should be \ensuremath{2}, not \ensuremath{3}. Differentiating \ensuremath{a_x^3} with respect to \ensuremath{x_1} and dividing by three gives \ensuremath{a_1a_x^2}, which is quadratic, just like \ensuremath{f_2}.}
\[
\begin{aligned}
f_1 &= a_1 a_x^3\\
f_2 &= b_2 b_x^2,
\end{aligned}
\]
and by no.~\XR{129} their resultant is equal to the discriminant of their Jacobian $\vartheta$, namely:
\weq{1}{2A_{\vartheta\vartheta} = -R_{f_1f_2}.}

Now the Jacobian of $f_1$ and $f_2$ is represented by
\[
\vartheta = (ab)\,a_x b_x a_1 b_2,
\]
or, on interchanging $a$ and $b$:\footnote{Translator's note: The final factors in the next display should be \ensuremath{b_1a_2}, not \ensuremath{b_2a_1}. Interchanging the symbols sends \ensuremath{a_1b_2} to \ensuremath{b_1a_2}; the difference \ensuremath{a_1b_2-b_1a_2=(ab)} gives the ensuing formula for twice the Jacobian.}
\[
\vartheta = -(ab)\,a_x b_x b_2 a_1,
\]
consequently:
\[
2\vartheta = (ab)^2 a_x b_x = \Delta,
\]
i.e.: ``The discriminant of the form $f$ is therefore equal, apart from a numerical factor, to the discriminant of $\Delta$.''

We have:
\[
A_{\vartheta\vartheta} = \frac{1}{4}A_{\Delta\Delta},
\]
hence, by relation (1),
\[
-\frac{1}{2}A_{\Delta\Delta} = R_{f_1f_2}.
\]

If the discriminant of $f$ vanishes, then both $f$ and $\Delta$ have two equal roots. We shall presently see that in this case $\Delta$ is a rational factor of $f$, and that the form $Q$ contains the
\Folio{175}double factor of the two forms $f$ and $\Delta$ three times and is therefore a perfect cube.

\Art{152}{152}{152. Second application: Solution of the cubic equation}\textit{Second application: Solution of the cubic equation.} Methods for solving an equation of the third degree will naturally aim first at reducing it to a pure cubic equation, whose roots are of course known to us. For this purpose the foregoing developments furnish two relations: first, Cayley's identity
\weq{1}{2Q^2 + \Delta^3 + Rf^2 = 0,}
and then the relation
\weq{2}{\Delta_{Q+\lambda f} = \left(\frac{R}{2}+\lambda^2\right)\cdot\Delta.}

We begin with the second equation. For whenever the Hessian $\Delta_{Q+\lambda f}$ of $Q+\lambda f$ vanishes identically, the form $Q+\lambda f$ is a perfect cube by no.~\XR{55}. This therefore occurs whenever
\weq{3}{\frac{R}{2}+\lambda^2 = 0,}
and we thus have a quadratic resolvent of the cubic form. If we write its two roots as
\[
\begin{aligned}
+\sqrt{-\frac{R}{2}} &= \lambda_1\\
-\sqrt{-\frac{R}{2}} &= \lambda_2,
\end{aligned}
\]
then the two forms
\[
Q+\lambda_1 f, \quad Q+\lambda_2 f
\]
are the cubes of two linear forms, which we shall denote by $\alpha_x$ and $\beta_x$ respectively. For those values of $x$, however, for which $f$ vanishes, it follows from
\weq{4}{\left.\begin{aligned} Q+\lambda_1 f &= \alpha_x^3\\ Q+\lambda_2 f &= \beta_x^3 \end{aligned}\right\}}
that
\[
\alpha_x^3 = \beta_x^3,
\]
i.e.: ``The three roots of $f$ are determined respectively by the three equations
\[
\begin{aligned}
\alpha_x - \beta_x &= 0\\
\alpha_x - \varepsilon\beta_x &= 0\\
\alpha_x - \varepsilon^2\beta_x &= 0.\text{''}
\end{aligned}
\]

Thus, apart from a constant factor, $f$ can be written as the product of the following three linear factors:
\weq{5}{\FolioM{176}\begin{aligned}
f = c\cdot\Bigg\{&\sqrt[3]{Q+\sqrt{-\frac{R}{2}}\cdot f} - \sqrt[3]{Q-\sqrt{-\frac{R}{2}}\cdot f}\Bigg\}\times\\
\Bigg\{&\sqrt[3]{Q+\sqrt{-\frac{R}{2}}\cdot f} - \varepsilon\sqrt[3]{Q-\sqrt{-\frac{R}{2}}\cdot f}\Bigg\}\times\\
\Bigg\{&\sqrt[3]{Q+\sqrt{-\frac{R}{2}}\cdot f} - \varepsilon^2\sqrt[3]{Q-\sqrt{-\frac{R}{2}}\cdot f}\Bigg\}.
\end{aligned}}
It is not necessary here to extract the cube root of $Q\pm\sqrt{-\frac{R}{2}}\cdot f$ directly; one need only form the first polar
\[
\begin{aligned}
Q_x^2 Q_y + \lambda_1 f_x^2 f_y &= \alpha_x^2\alpha_y\\
Q_x^2 Q_y + \lambda_2 f_x^2 f_y &= \beta_x^2\beta_y
\end{aligned}
\]
and then put, for example, $x_1 = 1,\ x_2 = 0$. The values thus obtained for $\alpha_y$ and $\beta_y$ agree, up to constant factors, with the cube roots of the perfect cube $Q+\lambda_i f$.

\Art{153}{153}{153. Solution of cubic equations}But we can also use Cayley's relation to solve the equation of the third degree; it will at the same time show the significance of the two linear forms $\alpha_x$ and $\beta_x$ to which we were led above. For this purpose we write relation (I) of no.~\XR{148} in the form:
\[
\Delta^3 = -\{2Q^2 + Rf^2\},
\]
or again
\[
\Delta^3 = -2\left\{Q+f\sqrt{-\frac{R}{2}}\right\}\left\{Q-f\sqrt{-\frac{R}{2}}\right\}.
\]

On the left is a perfect cube, and on the right the product of two forms of order three which likewise have no common divisor, since in general $f$ and $Q$ will have no common factor. Hence each factor on the right must itself be a perfect cube; we may write, for instance:
\[
\begin{aligned}
\frac{1}{2}\left\{Q+f\sqrt{-\frac{R}{2}}\right\} &= \alpha_x^3\\
\frac{1}{2}\left\{Q-f\sqrt{-\frac{R}{2}}\right\} &= \beta_x^3,
\end{aligned}
\]
where $\alpha_x$ and $\beta_x$ now agree, apart from the factor $\frac{1}{2}$, with the linear factors denoted in the same way in no.~\XR{152}.\footnote{Translator's note: Relative to the linear forms in no.~\XR{152}, the factor is \ensuremath{\sqrt[3]{1/2}}, up to a cube root of unity. It is the cubes of the linear forms that are multiplied by one half.} We accordingly have
\[
\Delta^3 = -8\alpha_x^3\beta_x^3,
\]
or
\weq{1}{\Delta = -2\alpha_x\beta_x.}
\Folio{177}On the right a cube root of unity is still to be understood as a factor.

If we now transform the form $f$ by taking, in place of the variables $x_1$ and $x_2$, the linear factors of $\Delta$, then $f=0$ becomes a pure cubic equation. For by no.~\XR{148} we have:
\[
(f,\Delta)^2=a_x(a\alpha)(a\beta)=0,
\]
i.e.: ``Every symbolic product containing the factor $(a\alpha)(a\beta)$ has value zero.'' Raising the identity
\[
a_x(\alpha\beta)=\alpha_x(a\beta)-\beta_x(a\alpha)
\]
to the third power therefore gives:
\weq{2}{a_x^3(\alpha\beta)^3=\alpha_x^3(a\beta)^3-\beta_x^3(a\alpha)^3=c\cdot f.}

The form $f$ has thus been transformed into a pure cubic form by taking the linear factors of $\Delta$ as variables, and one sees at the same time that, since third powers occur throughout, it does not matter which cube root of unity we take as a factor on the right-hand side of equation (1).

To solve the cubic equation:
\[
f=ax_1^{\,3}+3bx_1x_2^{\,2}+3cx_1x_2^{\,2}+dx_2^{\,3}=0
\]

one therefore proceeds as follows.\footnote{Translator's note: The term with coefficient \ensuremath{3b} should be \ensuremath{3bx_1^2x_2}. As printed, the two middle terms have the same monomial. The corrected term gives the Hessian in the next display.}

First form the Hessian of $f$
\[
\frac{1}{2}\Delta=(ac-b^2)x_1^{\,2}+(ad-bc)x_1x_2+(bd-c^2)x_2^{\,2}
\]
and find its two roots:
\[
\frac{\lambda_i}{\mu_i}
=\frac{(bc-ad)\pm\sqrt{(ad-bc)^2-4(bd-c^2)(ac-b^2)}}{2(ac-b^2)}.
\]

We then have:\footnote{Translator's note: Comparing coefficients of \ensuremath{x_1^2} gives the prefactor \ensuremath{(ac-b^2)/(\mu_1\mu_2)}. If both \ensuremath{\mu_i} are taken to be the displayed denominator \ensuremath{2(ac-b^2)}, the prefactor is \ensuremath{1/(2\mu_1)}. The printed prefactor is valid with the normalization \ensuremath{\mu_2=ac-b^2}.}
\[
\frac{1}{2}\Delta=\frac{1}{\mu_1}(x_1\mu_1-x_2\lambda_1)(x_1\mu_2-x_2\lambda_2).
\]

By means of the transformation
\[
\begin{aligned}
y_1&=\mu_1x_1-\lambda_1x_2=\alpha_x\\
y_2&=\mu_2x_1-\lambda_2x_2=\beta_x
\end{aligned}
\]
$f$ passes into the form
\[
F=Ay_1^{\,3}+Dy_2^{\,3}=0,
\]
which can now be solved by extracting a cube root.

\Art{154}{154}{154. Concluding remarks}\textit{Concluding remarks.} If the coefficients of $f$ are real and $R=A_{\Delta\Delta}$ is \gesperrt{negative}, then $f$ has one real and two imaginary roots. This is seen directly from the representation (5) of the form $f$ in no.~\XR{152}.

\Folio{178}If $R=0$, then $f$ has two equal roots, and so does $\Delta$. In this case, of course, the transformation of $f$ given in no.~\XR{153} is impossible.
The Hessian is then, as already mentioned, a factor of $f$. For since in \gesperrt{every} case, by no.~\XR{152} (4),
\[
\begin{aligned}
Q+\sqrt{-\frac{R}{2}}\,f&=\alpha_x^3\\
Q-\sqrt{-\frac{R}{2}}\,f&=\beta_x^3,
\end{aligned}
\]
it follows that:
\[
\begin{aligned}
2f\cdot\sqrt{-\frac{R}{2}}&=\alpha_x^3-\beta_x^3=(\alpha_x-\beta_x)\cdot(\alpha_x-\varepsilon\beta_x)\cdot(\alpha_x-\varepsilon^2\beta_x)\\
2Q&=\alpha_x^3+\beta_x^3\\
\Delta&=\varrho\cdot\alpha_x\beta_x,
\end{aligned}
\]
where $\varrho$ is a constant.

Now if $R=0$, and hence $\alpha_x=\beta_x$, this becomes
\[
\begin{aligned}
Q&=\alpha_x^3\\
\Delta&=\varrho\alpha_x^2.
\end{aligned}
\]
But we have
\[
(f,\Delta)=Q,
\]
or:
\[
\varrho(a\alpha)a_x^2\alpha_x=\alpha_x^3,
\]
hence, on dividing by the linear factor $\alpha_x$,
\[
\varrho(a\alpha)a_x^2=\alpha_x^2.
\]
From this one concludes that $\alpha_x$ is the double factor of $f$. [Cf. no.~\XR{99}, (3).] One sees moreover that, when $R=0$, $Q$ is the cube of the double factor of $f$.

Finally, if $\Delta$ itself is identically zero, then by no.~\XR{55} the form $f$ is the cube of a linear form.

\SecMark{The system of forms of the quartic}\GSec{15}{The system of forms of the quartic.}

\Art{155}{155}{155. The fundamental invariants and covariants}\textit{The fundamental invariants and covariants.} As with forms of order three, the transvectants of $f$ with itself and with its Hessian yield the complete system of the form of order four, i.e. the totality of those forms in terms of which all the other covariants and invariants can be expressed rationally and integrally. We have already met with these transvectants $(f,f)^\lambda$, $(f,\Delta)^\lambda$, especially in § 8 among the applications of the process of series expansion, and shall merely collect once more the results obtained there.

\Folio{179}If we denote the given form of order four by
\[
\begin{aligned}
f&=\bar a_0x_1^{\,4}+4\bar a_1x_1^{\,3}x_2+6\bar a_2x_1^{\,2}x_2^{\,2}+4\bar a_3x_1x_2^{\,3}+\bar a_4x_2^{\,4}\\
&=a_x^4=b_x^4=c_x^4=\dots\ \text{etc.}
\end{aligned}
\]
then the forms just mentioned are represented by the following symbolic products:\GNoteText{We have:
\[
\begin{aligned}
i&=(ab)^4=a_1^4b_2^4-4a_1^3a_2\cdot b_2^3b_1+6a_1^2a_2^2b_1^2b_2^2-\cdots\ \text{etc.}\\
&=2(\bar a_0\bar a_4-4\bar a_1\bar a_3+3\bar a_2^2),\\
j&=(ab)^2(bc)^2(ca)^2=\begin{vmatrix}a_1^2 & a_1a_2 & a_2^2\\ b_1^2 & b_1b_2 & b_2^2\\ c_1^2 & c_1c_2 & c_2^2\end{vmatrix}^2=6\begin{vmatrix}\bar a_0 & \bar a_1 & \bar a_2\\ \bar a_1 & \bar a_2 & \bar a_3\\ \bar a_2 & \bar a_3 & \bar a_4\end{vmatrix}\\
&=6(\bar a_0\bar a_2\bar a_4-\bar a_0\bar a_3^2-\bar a_1^2\bar a_4-\bar a_2^3+2\bar a_1\bar a_2\bar a_3)\ \text{(cf. vol. I, no.~40).}
\end{aligned}
\]
}
\[
\begin{aligned}
(f,f)^2&=(ab)^2a_x^2b_x^2=\Delta\\
(f,f)^4&=(ab)^4\phantom{a_x^2b_x^2}=i\,\GMark\\
(f,\Delta)&=(a\Delta)a_x^3\Delta_x^3=(ab)^2(cb)c_x^3a_x^2b_x=t\\
(f,\Delta)^4&=(a\Delta)^4\phantom{a_x^2b_x^2}=(ab)^2(bc)^2(ca)^2=j\,\GMark.
\end{aligned}
\]

These five forms:
\[
f,\ \Delta,\ t,\ i,\ j
\]
constitute, as already mentioned, the complete system of the form $f$, and we shall now proceed to prove this assertion.

\Art{156}{156}{156. Outline of the proof}\textit{Outline of the proof.} Any covariant or invariant of $f$ can arise only by transvecting the forms $f$, $\Delta$, $t$ with themselves or with one another. If for this purpose we take $t$ in the form $(a\Delta)a_x^3\Delta_x^3$, every symbolic product arising in this process of transvection contains only the symbols $a$ and $\Delta$, and these, apart from factors of the first kind $a_x$, $\Delta_x$, occur only in the three possible bracket factors:
\[
(ab),\ (a\Delta),\ (\Delta\Delta_1).
\]

If, then, we succeed in showing that all forms containing one of these three bracket factors are \gesperrt{reducible} (cf. no.~\XR{124}), this will also prove that beyond the five forms mentioned there can be no others that cannot be expressed rationally and integrally in terms of the given $f$, $\Delta$, $t$, $i$, $j$.

We shall accordingly calculate first the simple transvectants that immediately suggest themselves, those of $f$ with $\Delta$, and of $\Delta$ with $\Delta$, from which
\Folio{180}it will follow as a first result that the forms thus obtained can indeed be expressed rationally and integrally in terms of the five ground forms.

Then, on the basis of this fact, we shall show that the bracket factors
\[
(ab),\ (a\Delta)^2,\ (a\Delta)(b\Delta),\ (\Delta\Delta_1)
\]
are \gesperrt{reducents}, from which it will follow that every product arising by transvection of $f$, $\Delta$ and $t$ is reducible.

The above-mentioned bracket factors $(ab)$ and $(\Delta\Delta_1)$ are among these reducents. As for symbolic products containing the factor $(a\Delta)$, either they have this as their only bracket factor, in which case they necessarily also have the factors $a_x^3\cdot\Delta_x^3$, i.e. they have $t$ as a factor; or, in the next simplest cases, they have the factors $(a\Delta)^2$ or $(a\Delta)(b\Delta)$, and it is precisely these that we are to prove are reducents.

\Art{157}{157}{157. The transvectants (f,Δ)\^{}λ, (Δ,Δ)\^{}λ}\textit{The transvectants $(f,\Delta)^\lambda$, $(\Delta,\Delta)^\lambda$.} We have already done most of the first part of the proof in earlier investigations, or can at least complete it rapidly on the basis of the results obtained there.

We have included the transvectants $(f,\Delta)$, $(f,\Delta)^4$ in the system, and $(\Delta,\Delta)$, $(\Delta,\Delta)^3$ vanish identically; the forms $(f,\Delta)^2$, $(f,\Delta)^3$ were calculated in § 8 as the first application of the process of series expansion, where we obtained the values
\[
\begin{aligned}
(f,\Delta)^2&=\frac{i}{6}\cdot f\\
(f,\Delta)^3&=0
\end{aligned}
\]
It therefore remains only to calculate
\[
(\Delta,\Delta)^2\ \text{and}\ (\Delta,\Delta)^4.
\]

\Art{158}{158}{158. Calculation of (Δ,Δ)\^{}2}\textit{Calculation of $(\Delta,\Delta)^2$.} The transvectant $(\Delta,\Delta)^2$ is obtained from the second polar $\Delta_{y^2}$ by replacing $y$ in it by $\Delta_1$ and multiplying by $\Delta_{1x}^2$. This second polar, however, is the first term in the series expansion of the form
\[
(ab)a_x^3b_y^3=\frac{3}{2}\Delta_{y^2}(xy)+\frac{1}{4}i(xy)^3.
\]
Hence:\footnote{Translator's note: For the printed left-hand side, both terms on the right of (1) require minus signs. The substitution \ensuremath{y_1=\Delta_2,\ y_2=-\Delta_1} gives \ensuremath{b_y=(b\Delta)} but \ensuremath{(xy)=-\Delta_x}. Equivalently, the right-hand side as printed requires \ensuremath{(\Delta b)^3} on the left.}
\weq{1}{(ab)(b\Delta)^3a_x^3\Delta_x=\frac{3}{2}(\Delta,\Delta)^2+\frac{1}{4}i\cdot\Delta.}

Here the symbolic product on the left arises if, in $(b\Delta)^3b_y\Delta_x$, we replace $y$ by $a$ and multiply by $a_x^3$. If we expand
\Folio{181}this form, however, according to series (VIII) in \S~7, we obtain:
\[
(b\Delta)^3 b_y \Delta_x = [(b\Delta)^3 b_x \Delta_x]_y + \frac{1}{2}(b\Delta)^4(yx),
\]
or, since
\[
\begin{aligned}
(b\Delta)^3 b_x \Delta_x &= (f,\Delta)^3 = 0 \\
(b\Delta)^4 &= (f,\Delta)^4 = j,
\end{aligned}
\]
the substitution just mentioned gives\footnote{Translator's note: The right-hand side of (2) should read \ensuremath{-\frac{1}{2}j\cdot f}. With \ensuremath{y_1=a_2,\ y_2=-a_1}, we have \ensuremath{b_y=(ba)=-(ab)} and \ensuremath{(yx)=a_x}. After multiplication by \ensuremath{a_x^3}, reversing the bracket on the left therefore requires the minus sign on the right.}
\weq{2}{(ab)(b\Delta)^3 \Delta_x a_x^3 = \frac{1}{2} j\cdot f,}
and hence, by comparison of (1) and (2),
\weq{3}{(\Delta,\Delta)^2 = \frac{1}{3}\cdot j\cdot f - \frac{i}{6}\Delta.}

\Art{159}{159}{159. Calculation of (Δ,Δ)\^{}4}\textit{Calculation of $(\Delta,\Delta)^4$.} The value of this invariant is obtained most simply by replacing, in the transvectant
\[
(f,\Delta)^2 = \frac{i}{6}\cdot a_x^4 = (a\Delta)^2 a_x^2 \Delta_x^2
\]
$x$ by $b$, and at the same time, in the identity
\[
\Delta_x^4 = (ab)^2 a_x^2 b_x^2
\]
$x$ by $\Delta$. We then obtain:
\[
\begin{aligned}
\frac{i}{6}\cdot i &= (a\Delta)^2(ab)^2(\Delta b)^2 \\
(\Delta,\Delta)^4 &= (ab)^2(a\Delta)^2(b\Delta)^2,
\end{aligned}
\]
and hence, by comparison:
\weq{4}{(\Delta,\Delta)^4 = \frac{i^2}{6}.}

This completes the first part of our task. We have found that the transvectants $(f,\Delta)^\lambda$ and $(\Delta,\Delta)^\lambda$ do indeed give rise to no new forms. In the second part we must now show that
\[
(ab),\ (a\Delta)^2,\ (\Delta\Delta_1),\ (a\Delta)(b\Delta)
\]
are reducents.

\Art{160}{160}{160. The reducents}\textit{The reducents.} From the values of the transvectants now calculated, it is not difficult to show, to begin with, that $(ab)$, $(a\Delta)^2$, $(\Delta\Delta_1)$ have the property of being reducents. For if one expands the corresponding simplest symbolic products
\[
(ab)a_x^3 b_y^3,\ (a\Delta)^2 a_x^2 \Delta_y^2,\ (\Delta\Delta_1)\Delta_x^3\Delta_{1y}^3
\]
according to series (VIII) in \S~7, one finds that the elementary covariants appearing on the right are all forms of the system. In fact, one obtains:
\begin{gather*}
\FolioM{182}(ab)a_x^3 b_y^3 = \frac{3}{2}\Delta_{y^2}(xy) + \frac{1}{4} i(xy)^3 \tag{1}\\
(a\Delta)^2 a_x^2 \Delta_y^2 = \frac{i}{6} f_{y^2} + \frac{1}{3} j\cdot(xy)^2 \tag{2}\\
(\Delta\Delta_1)\Delta_x^3\Delta_{1y}^3 = \frac{1}{2}\left(j\cdot f_{y^2} - \frac{i}{2}\Delta_{y^2}\right)(xy) + \frac{1}{24} i^2 (xy)^3. \tag{3}
\end{gather*}

Now every symbolic product that has $(ab)$, $(a\Delta)^2$, or $(\Delta\Delta_1)$ as a factor can be obtained by transvecting with the forms (1), (2), (3), respectively, or with their polars (cf. \S~3). Equations (1), (2), (3) therefore show:
\begin{quote}
1) All forms having $(ab)$ as a factor can be reduced to forms that have only the single symbol $\Delta$ in place of the two symbols $a$ and $b$, and to forms having $i$ as a factor.

2) All forms containing $(a\Delta)^2$, $(\Delta\Delta_1)$ can be reduced to forms having $i$ or $j$ as a factor,
\end{quote}
and hence the bracket factors mentioned are indeed reducents. (Cf. no.~\XR{124}.)

\Art{161}{161}{161. Proof of the finiteness of this system of covariants}To prove the same property for $(a\Delta)(b\Delta)$, we again take the simplest symbolic product having $(a\Delta)(b\Delta)$ as its bracket factors, namely
\[
P = (a\Delta)(b\Delta)a_x^3 b_y^3 \Delta_z^2
\]
and suppose it expanded in a series proceeding in powers of $(xy)$. Then all the elementary covariants except the first contain the factor $(ab)$ and are therefore reducible. But by the product theorem this first elementary covariant is:
\[
(a\Delta)(b\Delta)a_x^3 b_x^3 = \frac{1}{2} a_x^2 b_x^2 \{(b\Delta)^2 a_x^2 + (a\Delta)^2 b_x^2 - \Delta_x^2(ab)^2\},
\]
and since only reducents occur on the right, it too is reducible. Thus $P$ is also reducible, and $(a\Delta)(b\Delta)$ is a reducent. We have now reached the end of our proof. Every symbolic product representing a covariant or invariant of the \Example{9}quartic form can first be reduced to a sum of products having $i$ or $j$ as a factor, or at least to products having fewer symbols $a$ or $\Delta$. By repeating the reduction, every symbolic product is finally reduced to a rational integral function of the forms $f$, $\Delta$, $t$, $i$, $j$.

\Art{162}{162}{162. The fundamental relation between the five forms of the system}\textit{The fundamental relation between the five forms of the system.} Between the five forms of the system there is a relation which
\Folio{183}we can calculate at once by general laws. The covariant $t$ of order six is the Jacobian of $f$ and $\Delta$, and hence its square can be expressed in terms of the even forms of the system. By no.~\XR{48}, (I), one obtains:\footnote{Translator's note: The middle entry of the determinant should read \ensuremath{\frac{j}{3}f-\frac{i}{6}\Delta}. This entry is the second transvectant of the Hessian with itself, as given in no.~\XR{158} (3). With that entry the determinant expands to the expression printed below.}
\[
2t^2 = \begin{vmatrix}
\Delta, & \dfrac{i}{6} f, & f \\[14pt]
\dfrac{i}{6} f, & \dfrac{j}{6} f - \dfrac{i}{6}\Delta, & \Delta \\[9pt]
f, & \Delta, & 0
\end{vmatrix}
\]
or:
\[
2t^2 = \frac{i}{2} f^2 \cdot \Delta - \Delta^3 - \frac{j}{3} f^3.
\]

\Art{163}{163}{163. Relations for calculating the transvectants of t with itself and with f and Δ}\textit{Relations for calculating the transvectants of $t$ with itself and with $f$ and $\Delta$.} It follows from the preceding investigations that the transvectants of $t$ with itself and with $f$ and $\Delta$ cannot give rise to any new covariants. If we nevertheless calculate them in what follows, it is partly because we have here an instructive example of the way to treat problems of this kind, and partly because the transvectants of $t$ with itself in particular disclose interesting facts about the character of this covariant. In forming the expressions resulting from these transvectants, the best starting point is the form
\[
P = a_y^4 \Delta_x^4 - a_x^4 \Delta_y^4 = p_y^4 q_x^4,
\]
which we have already characterized as a combinant. Expanding it in powers of $(yx)$, one obtains
\weq{1}{P = \sum \frac{\binom{4}{\varrho}\binom{4}{\varrho}}{\binom{8-\varrho+1}{\varrho}} \cdot (\overline{pq})^{\varrho}_{y^{4-\varrho}} (yx)^\varrho.}

Of the elementary covariants of this form $P$, however, all vanish except the second:
\[
(\overline{pq})^1 = [(a\Delta)a_x^3 \Delta_x^3 - (\Delta a)a_x^3\Delta_x^3] = 2(a\Delta)a_x^3\Delta_x^3 = 2t_x^6.
\]

The coefficient of this term of series (1) is $\tfrac{\binom{4}{1}\binom{4}{1}}{\binom{8}{1}} = 2$; thus we obtain:
\weq{I}{a_y^4\Delta_x^4 - a_x^4\Delta_y^4 = 4t_x^3 t_y^3(yx);}
from this, by polarization with respect to $y$, the two further formulas follow:
\begin{gather*}
a_y^3 a_x \Delta_x^4 - a_x^4 \Delta_y^3\Delta_x = 3t_x^4 t_y^2(yx) \tag{II}\\
a_y^2 a_x^2\Delta_x^4 - a_x^4\Delta_y^2\Delta_x^2 = 2t_x^5 t_y(yx), \tag{III}
\end{gather*}
\Folio{184}where, accordingly:
\weq{IV}{(a\Delta)a_x^3\Delta_x^3 = t_x^6.}
On the right-hand sides of these four formulas are polars of $t$, from the zeroth through the third. By substituting in them for $y$ the symbols $a$, $\Delta$, $t$, in turn, we therefore obtain the desired transvectants, expressed in the symbols $a$ and $\Delta$ alone.

\Art{164}{164}{164. The first transvectants}\textit{The first transvectants.} For this we use formula III, putting in it first $y_1 = b_2$, $y_2 = -b_1$ and multiplying by $b_x^2$; we then obtain:\footnote{Translator's note: Read \ensuremath{(ab)^2} for \ensuremath{(ab)_x^2} in (1). The substitution gives \ensuremath{a_y=(ab)}, and it is the square of this bracket that replaces \ensuremath{a_y^2} in formula III.}
\weq{1}{(ab)_x^2 a_x^2 b_x^2 \cdot \Delta - f\cdot(b\Delta)^2 b_x^2\Delta_x^2 = 2(t,f) = \Delta^2 - \frac{i}{6}\cdot f^2,}
next we replace $y_1$ by $\Delta'$, and $y_2$ by $\Delta_2'$, and obtain:\footnote{Translator's note: The substitutions should read \ensuremath{y_1=\Delta_2',\ y_2=-\Delta_1'}, by replacing \ensuremath{b} with \ensuremath{\Delta'} in the preceding substitution.}
\weq{2}{(a\Delta')^2 a_x^2 \Delta_x'^2 \cdot \Delta - f\cdot(\Delta\Delta')^2\Delta_x^2\Delta_x'^2 = 2(t,\Delta) = \frac{1}{3} f(i\Delta - jf).}

To these is added the first transvectant of $t$ with itself:
\weq{3}{(t,t) = 0.}

\Art{165}{165}{165. The second transvectants}\textit{The second transvectants.} In formula (II) we first replace $y$ by $b$, then $y$ by $\Delta'$; in both cases we obtain zero, and hence
\begin{gather*}
(t,f)^2 = 0 \tag{4}\\
(t,\Delta)^2 = 0. \tag{5}
\end{gather*}

If, however, we substitute the symbol $t'$ for $y$, we obtain:\footnote{Translator's note: In the first of the next two displays the right-hand side should read \ensuremath{3(tt')^2 t_x^4 t_x'^4}, with a symbolic bracket power. This is \ensuremath{3(t,t')^2}, which should be the right-hand side in the second display, as it is in the calculation leading to (6).}
\[
(at)^3 a_x t_x^3 \cdot \Delta - f\cdot(\Delta t)^3 \Delta_x t_x^3 = 3(t,t')^2 t_x^4 t_x'^4,
\]
or
\[
(f,t)^3 \cdot \Delta - (\Delta,t)^3 f = (t,t')^2.
\]

If for the transvectants $(f,t)^3$ and $(\Delta,t)^3$, which are to be calculated presently, we insert their expressions as given by (7) and (8), we obtain:
\[
\frac{1}{4}\{jf - i\Delta\}\Delta - \frac{1}{4}\left\{\frac{i^2}{6} f - j\Delta\right\}f = 3(t,t')^2,
\]
or
\weq{6}{-\frac{1}{12}\left\{i\Delta^2 - 2j\Delta f + \frac{i^2}{6} f^2\right\} = (t,t')^2.}

\Art{166}{166}{166. The third transvectants}\textit{The third transvectants.} These follow directly from the combinant $P$ itself [equation (I)], by replacing $y$ in turn by $b$, $\Delta'$, $t'$. One obtains:
\begin{gather*}
4(t,f)^3 = i\Delta - jf \tag{7}\\
4(t,\Delta)^3 = j\Delta - \frac{i^2}{6} f \tag{8}\\
4(t,t')^3 = 0. \tag{9}
\end{gather*}

\NextFolio{185}\Art{167}{167}{167. The fourth and fifth transvectants}\textit{The fourth and fifth transvectants.} To form these we use a different starting form.

According to the series expansion (IX), \S~7, we have:\footnote{Translator's note: The last factors of the summand should read \ensuremath{(f,\Delta)^{k+1}_{y^{3-k+1}}\,(yx)^k}. The existing bracket raises the transvectant index by one. Each new bracket pairs a Hessian symbol on the \ensuremath{x} side with a ground-form symbol on the \ensuremath{y} side; writing the ground form first in the transvectant therefore reverses the variable determinant.}
\[
(a\Delta)\,\Delta_x^2\,a_y^3\,\Delta_y = \sum \frac{\binom{2}{k}\binom{3}{k}}{\binom{6-k+1}{k}}\,(f,\Delta)^k_{y^{3-k+1}}\,(xy)^k,
\]
or
\[
(a\Delta)\,a_y^3\,\Delta_y\,\Delta_x^2 = t_{y^4} + \frac{i}{6}\cdot f_{y^3}(yx).
\]
If we replace $y$ here by $b$, it follows that:
\[
(a\Delta)(ab)^3(\Delta b)\Delta_x^2 = (t,f)^4 + \frac{i}{6}(f,f)^3.
\]

But $(f,f)^3=0$, and the left-hand side likewise vanishes, since it changes sign when $a$ and $b$ are interchanged. Hence:
\weq{10}{(t,f)^4 = 0,}
and likewise
\weq{11}{(t,\Delta)^4 = 0,}
as follows directly from (10) by Aronhold's process (cf. also \S~16). Both results are also evident a priori. For these transvectants would give quadratic covariants, which cannot possibly be expressed rationally in terms of $f, \Delta, t$.

The fourth transvectant of $t$ with itself is again obtained from formula (II), no.~\XR{163}, by first interchanging $x$ and $y$ in it, that is, from:
\[
a_y^4\,\Delta_x^3\,\Delta_y - a_x^3\,a_y\,\Delta_y^4 = 3\,t_y^4\,t_x^2\,(yx).
\]
Substituting $t$ for $y$, one obtains:\footnote{Translator's note: The right-hand side should read \ensuremath{3(tt')^4\,t_x^2\,t_x'^{\,2}}. The fourth power is a symbolic bracket power; the entire right-hand side is \ensuremath{3(t,t')^4}.}
\[
(at)^4(\Delta t)\,\Delta_x^3\,t_x - a_x^3(at)(\Delta t)^4 t_x = 3\,(t,t')^4\,t_x^2\,t_x'^{\,2}.
\]

The two terms on the left vanish separately because of the symbolic factors $(at)^4$ and $(\Delta t)^4$, by virtue of which they may be regarded as having been obtained by transvecting with $(f,t)^4=0$ and $(\Delta t)^4=0$, respectively.\footnote{Translator's note: The second vanishing expression should read \ensuremath{(\Delta,t)^4=0}. It is the transvectant in (11) with the arguments interchanged, not the symbolic bracket power.}

Thus we have the important relation
\weq{12}{(t,t)^4 = 0.}
It characterizes $t$ as a very special form of its order. We shall study such forms more closely in \S~19. Here it need only be remarked that, precisely because of this relation $(t,t)^4=0$,
\Folio{186}according to the laws developed in \S~20, the complete system of such a form $t$ reduces to the four forms
\[
t,\ (t,t)^2,\ ((t,t)^2,t),\ (t,t)^6.
\]
In particular, all invariants must therefore be powers of $(t,t)^6$, which, as the next paragraph shows, has the value $\frac{1}{4}\left(j^2-\frac{i^3}{6}\right)$.

\Art{168}{168}{168. The fifth and sixth transvectants}\textit{The fifth and sixth transvectants.} The fifth transvectants are all zero, since $\Delta$ and $f$ are only of order four, and $(t,t)^5$ changes sign when $t$ is interchanged with $t'$.

It therefore remains only to calculate $(t,t)^6$. We form the sixth polar of
\[
t_x^6 = (a\Delta)\,a_x^3\,\Delta_x^3
\]
and replace $y$ by $t$:
\[
(t,t)^6 = (a\Delta)(at)^3(\Delta t)^3 = -(at)^3(a\Delta)(t\Delta)^3.
\]
The expression on the right may also be regarded as the fourth transvectant of $\Delta$ with $(f,t)^3=(at)^3a_x t_x^3$; hence we have:\footnote{Translator's note: The term following the second equality sign should be \ensuremath{+\frac{1}{4}\big((i\Delta-jf),\Delta\big)^4}. By (7), the expression for \ensuremath{(f,t)^3} has the opposite sign to that for \ensuremath{(t,f)^3}. The value of the invariant, both here and in the preceding paragraph, should therefore be \ensuremath{\frac{1}{4}\left(\frac{i^3}{6}-j^2\right)}.}
\[
(t,t)^6 = -((f,t)^3,\Delta)^4 = -\frac{1}{4}\big((i\Delta-jf),\Delta\big)^4 = \frac{1}{4}\left(j^2-\frac{i^3}{6}\right).
\]

We shall soon see that the quantity calculated on the right is nothing other than the discriminant $R$ of the form $f=a_x^4$, apart from a numerical factor.

\SecMark{Application of Aronhold's process to the system of forms of the quartic}\GSec{16}{Application of Aronhold's process to the system of forms of the quartic.}

\Art{169}{169}{169. Effect of the process on the ground forms of the system}\textit{Effect of the process on the ground forms of the system.} Just as the cubic form has a covariant $Q$ of the same order, in the system of the quartic form we likewise have a covariant, the Hessian $\Delta$, which is of the same order as the original form $f$. By introducing the symbols $\Delta$, we can therefore subject symbolic products representing covariants of $f=a_x^4$ to Aronhold's process in the same way as before, and thus obtain important information about the properties and inner relations of the forms of the system.

If $P$ is any covariant of $f=a_x^4$, then in our case Aronhold's process is represented by:
\weq{I}{\delta P = \sum \frac{\partial P}{\partial \bar a_i}\,\bar\Delta_i,}
\Folio{187}where $\bar a_i$ and $\bar\Delta_i$ denote the actual coefficients of $f$ and $\Delta$, respectively. If we now replace the covariant $P$ in this equation (I) by $f, \Delta, i, t, j$ in turn, we obtain:
\begin{gather*}
\delta f = \Delta; \tag{1}\\
\delta \Delta = \delta(f,f)^2 = 2(f,\delta f)^2 = 2(f,\Delta)^2 = \frac{i}{3}\cdot f. \tag{2}
\end{gather*}

Here again, then, we have the reciprocal relation that we have already emphasized several times in analogous investigations. Just as $\delta f$ leads to $\Delta$, conversely $\delta\Delta$ leads back to $f$.

Further:
\begin{gather*}
\delta i = \delta(f,f)^4 = 2(f,\delta f)^4 = 2(f,\Delta)^4 = 2j; \tag{3}\\
\begin{aligned}
\delta t &= \delta(f,\Delta) = (\delta f,\Delta)+(f,\delta\Delta)\\
&= (\Delta,\Delta)+i\cdot(f,f) = 0.
\end{aligned} \tag{4}
\end{gather*}

The last result\footnote{Translator's note: In (4) the term \ensuremath{i\cdot(f,f)} should read \ensuremath{\frac{i}{3}\cdot(f,f)}, since (2) gives \ensuremath{\delta\Delta=\frac{i}{3}f}. The result is still zero.} could be seen a priori, since $t$, as the first transvectant of $f$ and $\Delta$, is a combinant of these two forms. (Cf. \S~6.) The most general combinant of the system $f, \Delta$ is the form
\[
C = a_y^4\Delta_x^4 - a_x^4\Delta_y^4,
\]
as we mentioned when defining combinants in \S~6.

Since, however, by equation no.~\XR{163} (I), $t$ is the only elementary
covariant of $C$, the two combinants $t$ and $C$ stand on an equal footing in the system. Finally:
\weq{5}{\begin{aligned}
\delta j &= \delta(f,\Delta)^4 = (\delta f,\Delta)^4+(f,\delta\Delta)^4\\
&= (\Delta,\Delta)^4+\frac{i}{3}(f,f)^4 = \frac{i^2}{6}+\frac{i^2}{3}\\
&= \frac{i^2}{2}.
\end{aligned}}

We have thus studied the effect of the $\delta$-process on the ground forms of the system. One can in turn use the results just obtained to calculate more difficult transvectants from simpler ones. Thus, for example, we obtain the value of $(\Delta,\Delta)^4$\,\footnote{Translator's note: Read \ensuremath{(\Delta,\Delta)^2}. The second transvectant is the one obtained by applying the process to the identity below, and it is the one given in no.~\XR{158} (3).} if we subject
\[
(f,\Delta)^2 = \frac{i}{6}f
\]
to the $\delta$-process. We obtain:
\[
\FolioM{188}(\Delta,\Delta)^2 + \frac{i}{3}(f,f)^2 = \frac{j}{3}f + \frac{i}{6}\Delta,
\]
hence
\[
(\Delta,\Delta)^2 = \frac{1}{3}jf - \frac{1}{6}i\Delta,
\]
which agrees with the result obtained earlier, no.~\XR{158}, (3).

\Art{170}{170}{170. The combinants of the form φ=kf+λΔ}\textit{The combinants of the form $\varphi=kf+\lambda\Delta$.} We previously defined a form $C$ as a combinant of two binary forms $\chi$ and $\psi$ if it satisfies the differential equation
\[
\delta C = \sum \frac{\partial C}{\partial \bar\chi_i}\cdot \psi_i = 0
\]
Now if $P$ is any combinant of $f=a_x^4$ and $\Delta=\Delta_x^4$, and therefore, when we suppose the coefficients of $\Delta$ in $P$ replaced by their values in terms of the coefficients of $f$, a combinant of $f$, the form
\[
\varphi = kf + \lambda\Delta
\]
has a corresponding combinant $P_\varphi$, which is obtained by replacing in $P$ the coefficients $\bar a_i$ of $f$ by the coefficients $k\bar a_i+\lambda\bar\Delta_i$ of $\varphi$. In particular, to the sole fundamental combinant $t=(f,\Delta)$ there corresponds a form $t_\varphi$ of $\varphi$, from which all combinants of this form $\varphi$ arise. Their calculation is therefore reduced to the calculation of $t_\varphi$. By the general developments in \S~6, however, we have:
\weq{II}{t_\varphi = g^\varrho\cdot t.}
Here $\varrho$ is an integer still to be determined; further,
\[
g = kB - \lambda A,
\]
where $A$ and $B$ are the coefficients in the equation
\[
\Delta_{kf+\lambda\Delta} = Af+B\Delta,
\]
We must therefore first calculate $\Delta_{kf+\lambda\Delta}=\Delta_\varphi$.

\Art{171}{171}{171. Calculation of Δφ}\textit{Calculation of $\Delta_\varphi$.} We determine this form directly by taking the transvectant. One obtains:
\[
\begin{aligned}
\Delta_\varphi &= (kf+\lambda\Delta,\,kf+\lambda\Delta)^2\\
&= k^2\cdot(f,f)^2 + 2k\lambda\cdot(f,\Delta)^2 + \lambda^2\cdot(\Delta,\Delta)^2\\
&= k^2\cdot\Delta + \frac{i}{3}f\cdot k\lambda + \lambda^2\left(\frac{j}{3}f-\frac{i}{6}\Delta\right),
\end{aligned}
\]
hence:
\[
\Delta_\varphi = \Delta\left\{k^2-\frac{i}{6}\lambda^2\right\} + f\left\{\frac{k\lambda i}{3}+\frac{j}{3}\lambda^2\right\}.
\]

It is very remarkable that the coefficients of $\Delta$ and $f$ on the right-hand side of this equation are nothing other than the
\Folio{189}first derivatives of the form
\weq{III}{g = k^3 - \frac{i}{2}\,k\lambda^2 - \frac{j}{3}\,\lambda^3}
with respect to $k$ and $\lambda$, respectively. For differentiation gives at once
\[
\begin{aligned}
\frac{1}{3}\,\frac{\partial g}{\partial k} &= g_1 = k^2 - \frac{i}{6}\lambda^2\\
\frac{1}{3}\,\frac{\partial g}{\partial \lambda} &= g_2 = -\frac{k\lambda i}{3} - \frac{j}{3}\lambda^2.
\end{aligned}
\]

The form $g$ itself, however, is a \Example{17}cubic \Example{75}resolvent of the quartic equation
$f = a_x^4 = 0$, to which Lagrange's method of solving that equation leads
directly\GNote{If $x_1\,x_2\,x_3\,x_4$ are the roots of $f=0$, then the equation having
the quantities $y_1 = x_1x_2+x_3x_4$, $y_2 = x_1x_3+x_2x_4$, $y_3 = x_1x_4+x_2x_3$ as its roots
is a cubic resolvent of $f$. From it the form $g$ is obtained by a linear
transformation.}. We can therefore express the form
$\Delta_\varphi$ more simply by
\[
\Delta_\varphi = g_1\Delta - g_2 f = B\Delta + Af,
\]
and the combinant $t_\varphi$ by:
\[
t_\varphi = \left(k^3 - \frac{i}{2}\,k\lambda^2 - \frac{j}{3}\,\lambda^3\right)\cdot t.
\]

For the constant $\varrho$ must have the value $1$, since $t$ is only of
the third degree in the coefficients of $f$, and consequently
$t_\varphi$ can be only of the third degree in $k$ and $\lambda$.

\Art{172}{172}{172. Calculation of the forms iφ and jφ}\textit{Calculation of the forms $i_\varphi$ and $j_\varphi$.} The preceding considerations
have led us to calculate the two forms $\Delta$ and $t$ of the system of
$\varphi = kf + \lambda\Delta$. For completeness we shall also determine
the two remaining forms $i$ and $j$ of this form $\varphi$, and for this purpose
we again proceed directly by taking the transvectant. By the definition of $i$
as the fourth transvectant of the ground form with itself, we have:
\[
\begin{aligned}
i_\varphi &= (kf+\lambda\Delta,\ kf+\lambda\Delta)^4 = k^2(f,f)^4 + 2k\lambda(f,\Delta)^4 + \lambda^2(\Delta,\Delta)^4\\
&= k^2 i + 2k\lambda j + \lambda^2\,\frac{i^2}{6}.
\end{aligned}
\]

Exactly the same form is obtained as the quadratic (and hence Hessian)
covariant $\tau$ of the cubic form $g$. For since
\[
g = k^3 - \frac{i}{2}\,k\lambda^2 - \frac{j}{3}\,\lambda^3,
\]
\Folio{190}the determinant of the second derivatives becomes:
\[
\begin{aligned}
\frac{1}{2}\,\tau_g &= \frac{1}{36}
\begin{vmatrix}
\dfrac{\partial^2 g}{\partial k^2} & \dfrac{\partial^2 g}{\partial k\,\partial \lambda} \\[9pt]
\dfrac{\partial^2 g}{\partial k\,\partial \lambda} & \dfrac{\partial^2 g}{\partial \lambda^2}
\end{vmatrix}
=
\begin{vmatrix}
k, & \dfrac{-i}{6}\lambda \\[9pt]
\dfrac{-i}{6}\lambda, & -\left(\dfrac{ik}{6}+\dfrac{j}{3}\lambda\right)
\end{vmatrix}\\
\tau_g &= -\frac{1}{3}\left\{ i k^2 + 2k\lambda j + \frac{i^2}{6}\lambda^2 \right\};
\end{aligned}
\]
hence
\[
i_\varphi = -3\tau_g.
\]

Finally we obtain:
\[
\begin{aligned}
j_\varphi &= (kf+\lambda\Delta,\ g_1\Delta - g_2 f)^4 = k g_1 j - k g_2 i + \lambda g_1\,\frac{i^2}{6} - \lambda g_2 j\\
&= g_1\left(kj + \frac{\lambda i^2}{6}\right) - g_2(ki+\lambda j).
\end{aligned}
\]
This expression on the right can likewise be obtained as the cubic covariant $q$ of the
form $g$, for we have:\footnote{Translator's note: Read \ensuremath{\frac{i^2\lambda}{6}} in place of \ensuremath{\frac{i\lambda}{6}} in both of the following displays. Differentiation of \ensuremath{\tau_g} with respect to \ensuremath{\lambda} gives \ensuremath{-\frac{2}{3}\left(kj+\frac{i^2\lambda}{6}\right)}, in agreement with the expression for the invariant just obtained.}
\[
\begin{aligned}
q_g &= (g,\ \tau_g) = \frac{1}{6}
\begin{vmatrix}
3g_1, & 3g_2 \\[9pt]
-\dfrac{2}{3}(ik+\lambda j), & -\dfrac{2}{3}\left(kj+\dfrac{i\lambda}{6}\right)
\end{vmatrix}\\
&= -\frac{1}{3}\left\{ g_1\left(kj+\frac{i\lambda}{6}\right) - g_2(ik+\lambda j) \right\}.
\end{aligned}
\]
Hence:
\[
j_\varphi = -3(g,\ \tau_g) = -3 q_g.
\]

If one substitutes in the relation that holds between the invariants and covariants
of the cubic form [cf. no.~\XR{148} (I)]
\[
q_g^2 = -\frac{1}{2}(\tau_g^3 + R_g g^2)
\]
the values $q_g$, $\tau_g$, $R_g$, $g$, expressed in terms of the forms $j$ and $i$,
then, after a simple rearrangement, one also obtains
\[
i_\varphi^3 - 6 j_\varphi^2 = g^2(i^3 - 6j^2)
\]
a relation which, by no.~\XR{170} (II), characterizes this combination as a \gesperrt{combinant}.
The complete system of the form $\varphi$ is therefore given by:
\[
\begin{aligned}
\varphi &= kf+\lambda\Delta, \quad \Delta_\varphi = g_1\Delta - g_2 f, \quad t_\varphi = g\cdot t,\\
i_\varphi &= -3\tau_g, \quad j_\varphi = -3q_g,
\end{aligned}
\]
where $g = k^3 - \tfrac{ik\lambda^2}{2} - \tfrac{j}{3}\lambda^3$, and $g_1 = \tfrac{1}{3}\dfrac{\partial g}{\partial k}$, $g_2 = \tfrac{1}{3}\dfrac{\partial g}{\partial \lambda}$.

\NextFolio{191}\SecMark{The quartic equation}\GSec{17}{The quartic equation.}

\Art{173}{173}{173. The discriminant of f=ax\^{}4}\textit{The discriminant of $f=a_x^4$.} Before we turn more closely to the solution of the quartic equation and to the properties of its roots, we shall first calculate that invariant of the form of order four which is called its discriminant. By what has gone before, it must be expressible rationally in terms of $i$ and $j$, since these two forms are the only independent invariants of the system.

Suppose now that the form $f=a_x^4$ has two equal roots and is accordingly represented by
\weq{1}{f = a_x^4 = \alpha_x^2\cdot p_x^2 ,}
where $\alpha_x$ is the linear double factor and $p_x^2$ any quadratic form; then for this form the discriminant must vanish identically. In this case, therefore, there must be a relation between the two \Example{30}fundamental invariants $i$ and $j$, which must present itself as soon as we calculate $i$ and $j$ for $f=\alpha_x^2\cdot p_x^2$. Both forms will in this case be expressible in terms of a certain parameter $\varrho$, by the elimination of which the desired relation results.

Now the second transvectant of $f=\alpha_x^2\cdot p_x^2$ with $\alpha_x^2$ has the value:
\weq{2}{(a\alpha)^2 a_x^2 = \frac{1}{6}(p\alpha)^2\cdot\alpha_x^2 = \varrho\cdot\alpha_x^2}
and hence, on taking the first transvectant of this equation with $f=b_x^4$, we obtain as the first transvectant of $f$ with $\alpha$:
\weq{3}{(ab)(a\alpha)^2 a_x b_x^3 = -\varrho\cdot\alpha\cdot(f,\ \alpha).}
The left-hand side contains the reducent $(ab)$ and must therefore lead to a transvectant of $\Delta$ with $\alpha$. Indeed, by applying the identity theorem one obtains:
\[
(ab)(a\alpha)^2 a_x b_x^3 = (ab)(a\alpha)\,a_x b_x^2\{(b\alpha)a_x + (ab)\alpha_x\},
\]
or, since the first term on the right merely changes sign when $a$ is
interchanged with $b$ and consequently vanishes:
\weq{4}{(ab)(a\alpha)^2 a_x b_x^3 = (ab)^2(a\alpha)\,a_x b_x^2\alpha_x = \alpha\cdot(\Delta,\ \alpha).}
Subtracting the two equations (3) and (4), one obtains, after cancelling the
factor $\alpha_x$:
\weq{5}{(\Delta+\varrho\cdot f,\ \alpha) = 0.}
Now, since the invariants $i$ and $j$ arise by taking the fourth transvectants of
$\Delta$ and $f$ with themselves and with one another, we need only,
\Folio{192}in order to obtain the desired relations for $i$ and $j$, take the third
transvectant of equation (5) with $\Delta$ and with $f$, or better with the
combination $\Delta+\mu f$, where $\mu$ has any value whatever. We
then obtain first:
\[
U = ((\Delta+\varrho f,\ \alpha),\ \Delta+\mu f)^3 = ((P,\ \alpha),\ Q)^3 = 0.
\]
If we replace $\alpha$ for a moment by $y$ and expand the resulting term
of a polar, $(PQ)^3 P_y Q_x$, in a series, we obtain, on replacing $y$ once
more by the symbol $\alpha$:
\[
U = 0 = ((\Delta+\varrho f,\ \Delta+\mu f)^3,\ \alpha) + \frac{1}{2}(\Delta+\varrho f,\ \Delta+\mu f)^4\cdot\alpha,
\]
or, since all the third transvectants $(\Delta,\Delta)^3$, $(\Delta,f)^3$, $(f,f)^3$ vanish:
\[
(\Delta+\varrho f,\ \Delta+\mu f)^4 = 0,
\]
i.e.
\weq{6}{\frac{i^2}{6} + (\varrho+\mu)j + \varrho\mu\cdot i = 0.}
Since this identity holds for every value of $\mu$, the following relations
must hold:
\[
\begin{aligned}
\frac{i^2}{6} + \varrho\cdot j &= 0\\
i\varrho + j &= 0.
\end{aligned}
\]
By eliminating the parameter $\varrho$, one obtains
\[
R_f = j^2 - \frac{i^3}{6} = 0
\]
and in this relation the left-hand side must be regarded as the
discriminant of the form $f$, since the relation was obtained only on the
condition that a double root is present; indeed, it is also of degree
$2(n-1)=6$ in the coefficients of $f$.

\textit{Remark.} If one calculates the discriminant $R_g$ of the cubic
resolvent
\[
g = k^3 - \frac{i}{2}\,k\lambda^2 - \frac{j}{3}\,\lambda^3
\]
by the rules of elementary algebra (see also vol. I, no.~183), one
obtains
\[
R_g = \frac{1}{9}\left(j^2 - \frac{i^3}{6}\right).
\]
We have likewise seen that the invariant
\[
(t,\ t)^6 = \frac{1}{4}\left(j^2 - \frac{i^3}{6}\right).
\]

\Art{174}{174}{174. Cayley's solution of the quartic equation}\textit{Cayley's solution of the quartic equation.} Cayley bases
the invariant-theoretic solution of the equation
\[
f = \bar a_0 x_1^4 + 4\bar a_1 x_1^3 x_2 + 6\bar a_2 x_1^2 x_2^2 + 4\bar a_3 x_1 x_2^3 + \bar a_4 x_2^4 = 0
\]
\Folio{193}on the relation established in no.~\XR{162},
\[
2t^2 = \frac{i}{2}\, f^2\, \Delta - \Delta^3 - \frac{j}{3}\, f^3,
\]
which we can also write in the form
\[
-2t^2 = \Delta^3 - \frac{i}{2}\, f^2\, \Delta - \frac{j}{3}\, (-f)^3.
\]

If one now compares the right-hand side of this relation with the cubic
resolvent
\[
g = k^3 - \frac{i}{2}\, \lambda^2 k - \frac{j}{3}\, \lambda^3
\]
of the equation $f = 0$, one sees that it is obtained from the latter by
replacing $k$ by $\Delta$ and $\lambda$ by $-f$. Thus we have:
\[
-2t^2 = g(\Delta,\, -f)
\]
or, if $k_1$, $k_2$, $k_3$ are the three roots of $g=0$,
\weq{1}{-2t^2 = (\Delta+k_1f)(\Delta+k_2f)(\Delta+k_3f).}
Now if $f$ is a general form of its order, so that its four roots are
distinct, the discriminant $R$ of $f$ is not zero; consequently in this
case no two of the three roots $k_1$, $k_2$, $k_3$ are equal (since $R$ is
also the discriminant of the resolvent $g$); on the other hand, $f$ and
$\Delta$ cannot in general have a factor in common when $R \gtrless 0$\GNote{See also no.~\XR{177}, Remark.}.

The three factors in equation (I)\footnote{Translator's note: The reference (I) should read (1), where the product of the three factors is displayed.} are thus distinct from one another as regards their \gesperrt{linear} factors, and since the left-hand side is a perfect square, each of the three factors
on the right must likewise be the square of a quadratic form.

We may therefore put
\weq{2}{\left.\begin{aligned}
\Delta + k_1 f &= \varphi^2 \\
\Delta + k_2 f &= \psi^2 \\
\Delta + k_3 f &= \chi^2
\end{aligned}\right\},}
where $\varphi$, $\psi$ and $\chi$ are three quadratic forms.

Then the covariant is
\[
t = \frac{1}{\sqrt{-2}} \cdot \varphi \cdot \psi \cdot \chi.
\]
But the three quadratic forms $\varphi$, $\psi$, $\chi$ are conjugate
forms (see no.~\XR{137}), for the Jacobian of any two of them is always
proportional to the third. Thus, for example,
\[
\FolioM{194}\begin{aligned}
(\Delta+k_2f,\ \Delta+k_3f) &= (\Delta,\Delta)+(k_2-k_3)(f,\Delta)+k_2k_3(f,f) \\
&= (k_2-k_3)\cdot t \\
&= \frac{(k_2-k_3)}{\sqrt{-2}} \cdot \varphi \cdot \psi \cdot \chi.
\end{aligned}
\]
On the other hand,
\[
(\psi^2,\ \chi^2) = (\psi,\chi)\cdot\psi\cdot\chi.
\]
Comparing the two equations gives
\weq{3}{\left.\begin{aligned}
(\psi,\chi) &= \frac{k_2-k_3}{\sqrt{-2}}\cdot\varphi \\
\text{and similarly}\quad (\chi,\varphi) &= \frac{k_3-k_1}{\sqrt{-2}}\cdot\psi \\
(\varphi,\psi) &= \frac{k_1-k_2}{\sqrt{-2}}\cdot\chi
\end{aligned}\right\}.}

Thus the covariant $t$ is a very special form of order six which, on
adjoining the three roots of a cubic equation, can be split into three
conjugate quadratic factors.

\Art{175}{175}{175. Cayley's solution of the quartic equation}It is precisely this circumstance, however, that allows us to calculate
the roots of the equation $f=0$ in a simple way. By subtracting the equations
(2) two at a time, we obtain
\weq{4}{\left.\begin{aligned}
(k_1-k_2)f &= \varphi^2-\psi^2 = (\varphi-\psi)(\varphi+\psi) \\
(k_2-k_3)f &= \psi^2-\chi^2 = (\psi-\chi)(\psi+\chi) \\
(k_3-k_1)f &= \chi^2-\varphi^2 = (\chi-\varphi)(\chi+\varphi)
\end{aligned}\right\}.}

From these equations (4) we conclude that the sum \gesperrt{and} difference of any two such quadratic forms contain all the roots of $f$, and hence that the
differences
\[
\begin{aligned}
&\varphi-\psi \quad \text{and} \quad \psi-\chi \\
\text{or}\quad &\psi-\chi \quad \text{and} \quad \chi-\varphi \\
\text{or}\quad &\chi-\varphi \quad \text{and} \quad \varphi-\psi
\end{aligned}
\]
or the corresponding pairs of sums always have a common linear factor
of $f$. For if they had no such common factor, $f$ would have to be
representable, for example, first by
\[
(k_1-k_2)f = (\varphi-\psi)(\varphi+\psi),
\]
and then also by
\[
\varrho \cdot f = (\varphi-\psi)(\varphi-\chi).
\]
Thus, up to a constant factor, we should have $\chi = -\psi$, and similarly
$\varphi = -\chi$, i.e. all three quadratic forms would have to coincide and
consequently $t$ would have double roots. But then the discriminant of $t$
vanishes, and it can only be a power of the discriminant $R$ of $f$,
\Folio{195}as we saw in no.~\XR{167}. By our hypothesis, however, $R$ is not zero, and
consequently each of the pairs of sums or of differences given above does
indeed have a common factor.

Now we previously obtained (no.~\XR{128}) the theorem: If two quadratic forms
have a linear factor in common, their Jacobian contains its square. Thus
in the relation
\[
\sqrt{-2}\cdot(\varphi-\psi,\ \varphi-\chi) = (k_3-k_1)\psi+(k_1-k_2)\chi+(k_2-k_3)\varphi
\]
the right-hand side is the perfect square of the required linear factor
of $f$. We may also express this right-hand side in determinant form:
\[
-D = \begin{vmatrix} 1 & k_1 & \varphi \\ 1 & k_2 & \psi \\ 1 & k_3 & \chi \end{vmatrix}.
\]
To obtain the factor itself, we need only form the first polar; then
\[
-D_y = \begin{vmatrix} 1 & k_1 & \varphi_y \\ 1 & k_2 & \psi_y \\ 1 & k_3 & \chi_y \end{vmatrix}
\]
for $y_2=1$ and $y=0$\footnote{Translator's note: Read \ensuremath{y_1=0} for \ensuremath{y=0}. The first polar of a square \ensuremath{\ell(x)^2} is \ensuremath{\ell(x)\ell(y)}; taking the zero vector for \ensuremath{y} would make it vanish identically.} represents a linear factor of $f$. Euler has
already shown that if $x_1=\sqrt{t}+\sqrt{u}+\sqrt{v}$ is a solution of
the quartic equation, the other three solutions are obtained by taking
any two of the three quantities $\sqrt{t}$, $\sqrt{u}$, $\sqrt{v}$ with
negative sign. The four linear factors of the quartic equation are
therefore:
\[
\begin{gathered}
\begin{vmatrix} 1, & k_1, & (+\sqrt{\Delta+k_1f})_y \\ 1, & k_2, & (+\sqrt{\Delta+k_2f})_y \\ 1, & k_3, & (+\sqrt{\Delta+k_3f})_y \end{vmatrix},
\quad
\begin{vmatrix} 1, & k_1, & (+\sqrt{\Delta+k_1f})_y \\ 1, & k_2, & (-\sqrt{\Delta+k_2f})_y \\ 1, & k_3, & (-\sqrt{\Delta+k_3f})_y \end{vmatrix},\\
\begin{vmatrix} 1, & k_1, & (-\sqrt{\Delta+k_1f})_y \\ 1, & k_2, & (+\sqrt{\Delta+k_2f})_y \\ 1, & k_3, & (-\sqrt{\Delta+k_3f})_y \end{vmatrix},
\quad
\begin{vmatrix} 1, & k_1, & (-\sqrt{\Delta+k_1f})_y \\ 1, & k_2, & (-\sqrt{\Delta+k_2f})_y \\ 1, & k_3, & (+\sqrt{\Delta+k_3f})_y \end{vmatrix}.
\end{gathered}
\]

\textit{Remark.} A second and a third method of solving a quartic equation
will be given in the following sections.

\Art{176}{176}{176. Condition for f=0 to have three equal roots}\textit{Condition for $f=0$ to have three equal roots.} The solution
of the quartic equation naturally suggests the
\Folio{196}questions: Under what conditions will two, three, or four of the roots
just determined coincide? As to the first and last cases, the conditions
for these have already been determined.

The equation $f=0$ has \gesperrt{two} equal roots whenever the discriminant
satisfies
\[
j^2 - \frac{i^3}{6} = 0.
\]

The equation $f=0$ has \gesperrt{four} equal roots if the Hessian vanishes
identically, that is, if
\[
\Delta = (ab)^2 a_x^2 b_x^2 = 0 \quad \text{(see no.~\XR{55})}.
\]
It remains, therefore, to investigate under what condition $f=0$ has three equal roots.

For this purpose we choose $f=a_x^4$ in a normal
form in which three roots are assumed from the outset to be equal, namely
\[
f = 4x_1^3 x_2.
\]
The coefficients $a_0\, a_1\, a_2\, a_3\, a_4$ thus have in order the
values $0, 1, 0, 0, 0$. Substituting the values of these coefficients
in the invariants $i$ and $j$, one finds:
\[
i = 0,\quad j = 0.
\]

We now ask whether the two conditions $i=0$, $j=0$ are also sufficient
for $f=0$ to have three equal roots. Since the vanishing of these invariants
also gives $R=0$ for the discriminant, $f$ certainly has two equal roots
and can therefore in this case be represented in the form
\[
f = a_0x_1^4 + 4a_1x_1^3x_2 + 6a_2x_1^2x_2^2.
\]
If one forms the invariant $i$ for this form, however, its vanishing
reduces to $a_2^2=0$, i.e. by hypothesis $a_2$ too must vanish; but then $f$
is of the form
\[
f = a_0x_1^4 + 4a_1x_1^3x_2,
\]
i.e. $f=0$ has three equal roots, and $j=0$, $i=0$ are thus the necessary
and sufficient conditions for this.

\Art{177}{177}{177. Condition for f=ax\^{}4 to be a perfect square}\textit{Condition for $f=a_x^4$ to be a \Example{88}perfect square.} Finally, it
may happen that $f$ has two pairs of equal roots or, in other words, is
the square of a quadratic form. To obtain criteria for this case as well,
we take $f$ in a corresponding normal form
\[
f = cx_1^2 x_2^2
\]
\Folio{197}and form its Hessian. This is (see no.~\XR{54})
\[
\Delta=\frac{1}{18}\begin{vmatrix}cx_2{}^2 & 2cx_1x_2\\ 2cx_1x_2 & cx_1{}^2\end{vmatrix}=-\frac{1}{6}c^2x_1{}^2x_2{}^2=\varrho\cdot f.
\]
Thus in this case $\Delta$ is proportional to the form $f$. One may
also say: If $f$ is a perfect square, then the coefficients of $f$ and
$\Delta$ satisfy the relations:\footnote{Translator's note: With the value of \ensuremath{\varrho} in the preceding Hessian calculation, the coefficient equations should read \ensuremath{\bar \Delta_i=\varrho\,\bar a_i} for \ensuremath{0\le i\le4}. The printed equations, like the converse below, use the reciprocal constant.}
\[
\bar a_0=\varrho\,\bar \Delta_0,\quad \bar a_1=\varrho\,\bar \Delta_1,\quad \bar a_2=\varrho\,\bar \Delta_2,\quad \bar a_3=\varrho\,\bar \Delta_3,\quad \bar a_4=\varrho\,\bar \Delta_4.
\]
We now ask: Conversely, if $f=\varrho\cdot\Delta$, is this condition
sufficient for $f$ to have two pairs of equal roots? To decide the question
we form
\[
(yx)^2\cdot\Delta_x^4=(yx)^2(ab)^2a_x^2b_x^2=(a_xb_y-b_xa_y)^2a_x^2b_x^2=2\begin{vmatrix}f, & f_y\\ f_y, & f_{y^2}\end{vmatrix}.
\]
Now if $x=\alpha$ is any root of $f$, then in the equation
\weq{I}{(yx)^2\Delta_x^4=2\begin{vmatrix}f, & f_y\\ f_y, & f_{y^2}\end{vmatrix},}
on substituting this root for $x$, first $f$ itself vanishes, and then
so does $\Delta$ because it is proportional to $f$. The equation thus
reduces to:
\[
0=f_y^2\quad\text{or}\quad f_y=0,
\]
i.e. the first polar of $f$ also vanishes when $x=\alpha$, for every
value of $y$. This is possible, however, only if in this polar\footnote{Translator's note: With the normalization in (I), this should read \ensuremath{f_y=\frac14\bigl(y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}\bigr)}. The first polar of \ensuremath{a_x^4} is \ensuremath{a_x^3a_y}, whereas directional differentiation gives \ensuremath{4a_x^3a_y}. The factor does not affect the vanishing.}
\[
f_y=y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}
\]
the derivatives vanish separately for $x=\alpha$. Then
this root $x=\alpha$ is a double root. But if every root $\alpha$ of $f$
is a double root, then $f$ is a perfect square.

\textit{Remark.} It follows directly from the relation (I) just used that
$\Delta$ and $f$ cannot have roots in common when $R\gtrless 0$. For if in
it we replace $x$ in turn by the four roots $\alpha_1\,\alpha_2\,\alpha_3\,\alpha_4$ of $f$ and multiply the four identities, we obtain:
\[
\Delta(\alpha_1)\cdot\Delta(\alpha_2)\cdot\Delta(\alpha_3)\cdot\Delta(\alpha_4)=16\cdot\frac{f_y^2(\alpha_1)\cdot f_y^2(\alpha_2)\cdot f_y^2(\alpha_3)\cdot f_y^2(\alpha_4)}{(y\alpha_1)^2\cdot(y\alpha_2)^2\cdot(y\alpha_3)^2\cdot(y\alpha_4)^2}
\]
or, for $y_2=0$, $y_1=1$, we obtain (see also vol. I, nos.~168, 173)
\[
(-1)^{4\cdot4}R_{\Delta,f}=16\cdot\varrho\left\{\left(\frac{\partial f}{\partial x}\right)_{x=\alpha_1}\cdot\left(\frac{\partial f}{\partial x}\right)_{x=\alpha_2}\cdot\left(\frac{\partial f}{\partial x}\right)_{x=\alpha_3}\cdot\left(\frac{\partial f}{\partial x}\right)_{x=\alpha_4}\right\}^2
\]
or
\[
R_{\Delta,f}=16\cdot\varrho R_{f_1,f}^2=\mu\cdot R^2,\quad\text{i.e.}
\]
\begin{quote}
``the resultant of $\Delta$ and $f$ is, up to a numerical factor, equal to the square of the discriminant $R$ of $f$.''
\end{quote}

\NextFolio{198}\SecMark{Normal form of f=ax\^{}4; transformation to the normal form}\GSec{18}{\Example{57}Normal form of $f=a_x^4$; transformation to the normal form.}

\Art{178}{178}{178. The system of forms of the normal form}\textit{The system of forms of the normal form.} For forms of the fourth
order, \gesperrt{one} particular expression has been designated as the canonical or
normal form, namely that in which all odd powers of $x$ are absent, thus
\[
f=x_1{}^4+6mx_1{}^2x_2{}^2+x_2{}^4.
\]
We first study the algebraic expressions of the system of this form, in
order then, conversely, to obtain from its properties the means of
transforming an arbitrary quartic form to its normal form.

Since the coefficients of $f$ have in order the values
\[
1,\ 0,\ m,\ 0,\ 1,
\]
its Hessian is represented by
\[
\Delta=2\begin{vmatrix}x_1{}^2+mx_2{}^2, & 2mx_1x_2\\ 2mx_1x_2 & mx_1{}^2+x_2{}^2\end{vmatrix}=2m(x_1{}^4+x_2{}^4)+2(1-3m^2)x_1{}^2x_2{}^2.
\]
The right-hand side of this equation likewise contains only even powers,
so $\Delta$ too is in normal form. The invariants
\[
i=2(\bar a_0\,\bar a_4-4\bar a_1\,\bar a_3+3\bar a_2{}^2),\quad j=6\begin{vmatrix}\bar a_0 & \bar a_1 & \bar a_2\\ \bar a_1 & \bar a_2 & \bar a_3\\ \bar a_2 & \bar a_3 & \bar a_4\end{vmatrix}
\]
take the following values for the canonical form of $f$:\footnote{Translator's note: The second value should read \ensuremath{j=6m(1-m^2)}, as in no.~\XR{180}, (1). Inserting the canonical coefficients in the determinant gives \ensuremath{m-m^3} before multiplication by 6.}
\[
i=2(1+3m^2),\quad j=6m(1-m)^2.
\]
Finally, the Jacobian $t=(f,\ \Delta)$ is obtained in the form
\[
\begin{aligned}
t&=\frac{1}{16}\begin{vmatrix}\dfrac{\partial f}{\partial x_1}, & \dfrac{\partial f}{\partial x_2}\\[9pt] \dfrac{\partial\Delta}{\partial x_1}, & \dfrac{\partial\Delta}{\partial x_2}\end{vmatrix}\\
&=2\begin{vmatrix}x_1{}^3+3mx_1x_2{}^2, & x_2{}^3+3mx_1{}^2x_2\\ mx_1{}^3+\frac{1}{2}(1-3m^2)x_1x_2{}^2, & mx_2{}^3+\frac{1}{2}(1-3m^2)x_1{}^2x_2\end{vmatrix}\\
&=(1-9m^2)x_1x_2(x_1{}^4-x_2{}^4)=(1-9m^2)\cdot(x_1{}^2-x_2{}^2)(x_1{}^2+x_2{}^2)x_1x_2\\
&=(1-9m^2)\varphi\cdot\chi\cdot\psi.
\end{aligned}
\]
Thus, if one starts from the above normal form of $f$, the covariant $t$
not only splits a priori into its three conjugate quadratic forms, but
these quadratic forms themselves appear in their simplest normal form;
in particular, $\varphi$ reduces to the product of the linear factors
$x_1\cdot x_2$. This suggests the question whether, conversely, the
transformation
\[
\FolioM{199}\begin{aligned}
y_1&=r_x\\
y_2&=s_x,
\end{aligned}
\]
in which $r_x$ and $s_x$ are the linear factors of the form $\varphi$
associated with a form $f$ given in general form, brings this form $f$
to the normal form mentioned above.

\Art{179}{179}{179. Transformation of the form f to the normal form}\textit{Transformation of the form $f$ to the normal form.} By this
transformation we do indeed attain the desired result. First, the
assumption $\varphi=r_x\cdot s_x$ also gives the shape of the other two
conjugate forms, namely (see no.~\XR{137})\footnote{Translator's note: The equalities in (1) give the shapes up to scale. With the square normalizations of (2)--(4), read \ensuremath{\psi=c_2(r_x^2-s_x^2)} and \ensuremath{\chi=c_3(r_x^2+s_x^2)} with suitable nonzero constants: conjugacy gives the two shapes, but does not set both of these constants to 1.}
\weq{1}{\psi=r_x^2-s_x^2,\ \chi=r_x^2+s_x^2}
and we know from the solution of the quartic equation that, if we put:
\weq{2}{\varphi^2=\Delta+k_1f,}
the squares of $\psi$ and $\chi$ are represented by
\begin{gather*}
\psi^2=\Delta+k_2f \tag{3}\\
\chi^2=\Delta+k_3f, \tag{4}
\end{gather*}
where $k_1$, $k_2$, $k_3$ are the roots of the cubic resolvent $g=0$.
Now with the aid of the identity
\[
a_x(rs)=(as)r_x-(ar)s_x
\]
we can expand the expression $f\cdot(rs)^4=a_x^4(rs)^4=[a_x(rs)]^4$
directly by the binomial theorem and obtain
\[
\begin{aligned}
f\cdot(rs)^4&=(as)^4r_x^4-4(as)^3(ar)r_x^3s_x+6(as)^2(ar)^2r_x^2s_x^2-4(as)(ar)^3r_xs_x^3\\
&\quad+(ar)^4s_x^4.
\end{aligned}
\]

We have only to show, therefore, that in consequence of the relations
(1), (2), (3) and (4) the second and fourth terms of this expression on the
right vanish; then $f$ is indeed brought to the desired normal form.

For this purpose we examine the transvectants $(\varphi,\ r_x^2)^2$ and
$(\psi,\ r_xs_x)^2$. Both are zero, for by no.~\XR{38} we obtain:
\[
(\varphi,\ r_x^2)^2=(r_x\cdot s_x,\ r_x\cdot r_x)^2=(rr)(sr)=0
\]
and
\[
(\psi,\ \varphi)^2=(r_x^2-s_x^2,\ r_x\cdot s_x)^2=(rr)(rs)-(sr)(ss)=0.
\]
But it follows immediately that we also have:
\weq{5}{(\varphi^2,\ r_x^3\cdot s_x)^4=((\varphi^2,\ r_x^2)^2,\ r_xs_x)^2=0}
and
\weq{6}{(\psi^2,\ r_x^3\cdot s_x)^4=((\psi^2,\ \varphi)^2,\ r_x^2)^2=0}
or, combining the two relations, that we also have
\weq{7}{(\varphi^2-\psi^2,\ r_x^3s_x)^4=0.}

\Folio{200}Now by equations (2) and (3) we have
\[
\varphi^2-\psi^2=(k_1-k_2)f;
\]
hence by relation (7) we also have:
\weq{8}{(k_1-k_2)(f,\ r^3s)^4=(k_1-k_2)(ar)^3(as)=0}
and likewise, if in (8) we interchange $r$ with $s$, it follows that
\[
(f,\ s^3r)^4=(ar)(as)^3=0.
\]

Thus the coefficients of the second and fourth terms in the binomial
expansion of $f\cdot(rs)^4$ vanish, and therefore we have in fact:
\weq{A}{f\cdot(rs)^4=(ar)^4s_x^4+6(ar)^2(as)^2r_x^2s_x^2+(as)^4r_x^4.}

\textit{Remark on the use of the normal form in solving the quartic equation.}
The investigations just concluded give a further method of solving the
quartic equation. One first calculates its cubic resolvent
\[
g=k^3-\frac{i}{2}k-\frac{j}{3}
\]
and determines the three roots $k_1\,k_2\,k_3$ of this equation. By virtue
of the relation
\[
\Delta+k_1f=\varphi^2
\]
any one of them gives the quadratic form $\varphi=\sqrt{\Delta+k_1f}$;
one sets it equal to zero and determines its linear factors $r_x$ and
$s_x$, by means of which $f$ is transformed to the normal form (A).
This now contains only even powers and can therefore be solved by square
roots.

\Art{180}{180}{180. Calculation of the parameter m of the normal form from the general form f=ax\^{}4}\textit{Calculation of the parameter $m$ of the normal form from the
general form $f=a_x^4$.} The normal form of $f$ can also be obtained in
another way, by calculating the parameter $m$ directly. One obtains it
from an equation of the third degree, which may be regarded as a second
cubic resolvent of $f=a_x^4$. For if $i'$ and $j'$ are the invariants of
the quartic formed directly from $f=a_x^4$, then the following relations
hold between them and the invariants
\weq{1}{i=2(1+3m^2),\quad j=6m(1-m^2)}
of the transformed form
\[
f=x^4+6mx^2y^2+y^4
\]
namely:
\weq{2}{\Delta^4i'=i\quad\text{and}\quad\Delta^6j'=j,}
if $\Delta$ is the modulus of the transformation that takes the form
$f=a_x^4$ to $f=x^4+6mx^2y^2+y^4$.

\Folio{201}If we now form the quotient
\weq{3}{\frac{i^3}{j^2}=\frac{\Delta^{12}i'^3}{\Delta^{12}j'^2}=\frac{i'^3}{j'^2},}
which is thus independent of the \Example{53}modulus, we obtain, by using relations (1), an equation for the parameter $m$, namely:
\weq{4}{\frac{i'^3}{j'^2}=\frac{2}{9}\cdot\frac{(1+3m^2)^3}{m^2(1-m^2)^2}.}
The expression on the left is a known constant, and $m$ can therefore be determined by solving a cubic equation.

The expression $\tfrac{i^3}{j^2}$ is called an \gesperrt{absolute invariant}, since, as is clear from (3), it does not change even by a power of the modulus under an arbitrary linear transformation.

\Art{181}{181}{181. Calculation of the modulus of the transformation from the parameter m of the normal form}\textit{Calculation of the modulus of the transformation from the parameter $m$ of the normal form.}

As soon as the parameter $m$ is determined, the modulus $\Delta=(rs)$ of the transformation
\[
\left.\begin{aligned}
x_1 &= r_1 x + r_2 y\\
x_2 &= s_1 x + s_2 y
\end{aligned}\right\},
\]
by which $f=a_x^4$ is carried into
\[
f = x^4 + 6mx^2y^2 + y^4,
\]
can be calculated. For by (2) and (1) we have
\[
\Delta^2\cdot\frac{j'}{i'} = \frac{3m(1-m^2)}{1+3m^2}
\]
or
\weq{5}{\Delta^2 = \frac{3m(1-m^2)}{1+3m^2}\cdot\frac{i'}{j'}.}

If we now put in equation (4)
\[
m^2 = \frac{3i'\varrho+2j'}{3i'\varrho-6j'},
\]
it becomes the cubic resolvent $g$, namely:
\[
g(\varrho) = \varrho^3 - \frac{i'}{2}\varrho - \frac{j'}{3} = 0.
\]
Equation (5), on the other hand, becomes by the same substitution:
\[
\Delta^2 = -\frac{\varrho}{2m}.
\]
One thus obtains three values for the square of the modulus $\Delta$. That only its square is determined may be explained by the fact that the normal form remains unchanged when $m$ is replaced by $-m$ and, at the same time, $y$ by $y\sqrt{-1}$. (Compare also Clebsch, Binary Forms, p.~168.)

\NextFolio{202}\Art{182}{182}{182. Rational transformation of the quartic form}\textit{Rational transformation of the quartic form.} Both the transformation by means of the linear factors $r_x$, $s_x$ of $\varphi_x^2$ and that which rested on the direct calculation of the parameter $m$ could be effected only by irrational means, namely by solving a cubic resolvent. \gesperrt{Hermite} gave in Crelle's Journal, vol.~52, a rational method which we shall explain below. If we denote the quotient $\tfrac{\Delta}{f}$ by $y$, then by the rules of the differential calculus we have
\[
dy = (f\cdot d\Delta - \Delta\cdot df):f^2,
\]
or
\[
f^2\,dy = \begin{vmatrix} f, & df\\ \Delta, & d\Delta \end{vmatrix} = 4\begin{vmatrix} x_1f_1+x_2f_2, & f_1dx_1+f_2dx_2\\ x_1\Delta_1+x_2\Delta_2, & \Delta_1dx_1+\Delta_2dx_2 \end{vmatrix},
\]
but the determinant on the right is the product
\[
4\begin{vmatrix} x_1, & x_2\\ dx_1, & dx_2 \end{vmatrix}\cdot\begin{vmatrix} f_1, & f_2\\ \Delta_1, & \Delta_2 \end{vmatrix},
\]
whose second factor is the Jacobian $(f,\Delta)=t$. We therefore have the relation:
\[
\frac{1}{4}f^2\,dy = t\cdot(x_1dx_2-x_2dx_1).
\]
If we square both sides and multiply by $(-2)$, it follows by the identity\footnote{Translator's note: In this identity \ensuremath{\frac{i}{3}f^3} should read \ensuremath{\frac{j}{3}f^3}. The next line substitutes for \ensuremath{-2t^2} and has \ensuremath{j/3} as the coefficient of \ensuremath{f^3}. For \ensuremath{f=x_1^4+x_2^4}, the Hessian and Jacobian vanish at \ensuremath{(1,0)}, while \ensuremath{i=2} and \ensuremath{j=0}.}
\[
-2t^2 = \Delta^3 - \frac{i}{2}\Delta f^2 + \frac{i}{3}f^3
\]
that
\[
-\frac{1}{8}f^4(dy)^2 = \left(\Delta^3-\frac{i\Delta}{2}f^2+\frac{j}{3}f^3\right)(x_1dx_2-x_2dx_1)^2.
\]
If we divide the whole equation by $f^3$ and take the square root, we obtain, since $\tfrac{\Delta}{f}=y$,
\[
\frac{dy\sqrt{-\dfrac{1}{8}}}{\sqrt{y^3-\dfrac{i}{2}y+\dfrac{j}{3}}} = \frac{x_1dx_2-x_2dx_1}{\sqrt{\bar a_0 x_1^4+4\bar a_1 x_1^3x_2+\cdots \bar a_4 x_2^4}}.
\]
If we now put $y=\tfrac{j}{i}z$, we obtain:\footnote{Translator's note: Under the radical on the right read \ensuremath{\bar a_0x_1^4+4\bar a_1x_1^3x_2+\cdots+\bar a_4x_2^4}. The substitution for \ensuremath{y} leaves this side unchanged.}
\[
\frac{1}{i}\sqrt{\frac{-j}{8}}\cdot\frac{dz}{\sqrt{\dfrac{1}{3}-\dfrac{z}{2}+\dfrac{j^2}{i^3}z^3}} = \frac{x_1dx_2-x_2dx_1}{\sqrt{\bar a_0 x_1^4+4\bar a_1 x_1^3x_2\cdots \bar a_4 x_2^4}}.
\]
The expression under the radical sign on the right has thereby been transformed by rational means into an expression of the third degree which contains only \gesperrt{one} parameter, namely the \Example{1}absolute invariant.

\NextFolio{203}\Art{183}{183}{183. The cross-ratio of the four roots of ax\^{}4=0}\textit{The \Example{19}cross-ratio of the four roots of $a_x^4=0$.} In the preceding discussion we met with an invariant $\tfrac{i^3}{j^2}$ which does not change under linear transformation even by a numerical factor. The cross-ratio of four points, which we may think of as represented by $a_x^4=0$, is known to possess the same property. To study the connection between the absolute invariant and the cross-ratio, we now take the form of the fourth order in Legendre's normal form:
\[
\begin{aligned}
f &= (1-x^2)(1-k^2x^2) = 1-(1+k^2)x^2+k^2x^4\\
  &= x_1^4-(1+k^2)x_1^2x_2^2+k^2x_2^4,
\end{aligned}
\]
whose coefficients are given in order by
\[
1,\ 0,\ \frac{-(1+k^2)}{6},\ 0,\ k^2.
\]
Then:
\[
i = \frac{1}{6}(12k^2+(1+k^2)^2), \quad j = \frac{1}{36}(k^2+1)((k^2+1)^2-36k^2).
\]
Consequently:
\[
\frac{i^3}{j^2} = 6\cdot\frac{(12k^2+(1+k^2)^2)^3}{((1+k^2)^2-36k^2)^2(k^2+1)^2}.
\]
If we divide the numerator and denominator by $k^6$, we obtain:
\[
\frac{i^3}{j^2} = 6\cdot\frac{\left(12+\left(k+\dfrac{1}{k}\right)^2\right)^3}{\left(k+\dfrac{1}{k}\right)^2\left(\left(k+\dfrac{1}{k}\right)^2-36\right)^2}.
\]
Substituting here $12\lambda$ for $\left(k+\tfrac{1}{k}\right)^2$, we obtain:
\weq{1}{\frac{i^3}{j^2} = 6\cdot\frac{(1+\lambda)^3}{\lambda(\lambda-3)^2}}
On the other hand, the four linear factors of the form
\[
(x_1^2-x_2^2)(x_1^2-k^2x_2^2)=0
\]
are represented by:
\[
x_1-x_2=0,\quad x_1+x_2=0,\quad x_1-kx_2=0,\quad x_1+kx_2=0,
\]
and hence their cross-ratio by:\footnote{Translator's note: In the last fraction read \ensuremath{(k+1/k+2)/(k+1/k-2)}, obtained by dividing the numerator and denominator of the preceding fraction by \ensuremath{k}. If \ensuremath{v} denotes the printed last fraction, then \ensuremath{v=(\varrho+1)^2/(4\varrho)}. The next display is correct for \ensuremath{v} in place of \ensuremath{\varrho}.}
\[
\varrho = \frac{1+k}{1-k}:\frac{-1+k}{-1-k} = \frac{1+k}{1-k}\cdot\frac{1+k}{1-k} = \frac{(1+k)^2}{(1-k)^2} = \frac{\left(k+\dfrac{1}{k}\right)^2}{\left(k-\dfrac{1}{k}\right)^2}.
\]
Hence:
\[
\varrho = \frac{3\lambda}{3\lambda-1}, \quad \text{or} \quad \lambda = \frac{\varrho}{3(\varrho-1)}.
\]
The cross-ratio is thus directly connected
\Folio{204}with the absolute invariant; in fact, substitution of
\[
\lambda = \frac{\varrho}{3(\varrho-1)}
\]
in (1) gives the relation:\footnote{Translator's note: The printed substitution uses the auxiliary \ensuremath{v} of the note on p.~203. In (2) the parenthesis \ensuremath{v/[3(v-1)]-3} in the middle denominator should be squared, and the final coefficient should be \ensuremath{6}, not \ensuremath{18}. For the cross-ratio itself, \ensuremath{k+1/k=2(\varrho+1)/(\varrho-1)} gives the substitution \ensuremath{\lambda=(\varrho+1)^2/[3(\varrho-1)^2]}.}
\weq{2}{\frac{i^3}{j^2} = 6\cdot\frac{3\left(1+\dfrac{\varrho}{3(\varrho-1)}\right)^3(\varrho-1)}{\varrho\left(\dfrac{\varrho}{3(\varrho-1)}-3\right)} = 18\cdot\frac{(4\varrho-3)^3}{\varrho(9-8\varrho)^2}.}
From (2) one accordingly obtains three values of $\varrho$, and correspondingly of $\lambda$, and hence six values of $k$ by virtue of the relation $\left(k+\tfrac{1}{k}\right)^2=12\lambda$.\footnote{Translator's note: Generically the count of three applies to \ensuremath{\lambda} or to the auxiliary \ensuremath{v}, not to the cross-ratio itself, which has six values. The relation for \ensuremath{k} is quadratic in \ensuremath{k^2}, giving six values of \ensuremath{k^2}, or six values of \ensuremath{k} up to sign.}

\SecMark{On the forms for which (f,f)\^{}4=0}\GSec{19}{On the forms for which $(f,f)^4=0$.}

\Art{184}{184}{184. Introductory remarks}\textit{Introductory remarks.} We have seen that in the system of forms of a quartic there occurs a covariant $t$, of order six in the variables and of degree three in the coefficients, which possesses two noteworthy properties: first, it splits into three conjugate quadratic factors and is therefore solvable by extraction of roots; secondly, its fourth transvectant with itself vanishes identically. The question of the connection between these two properties naturally arises, and \gesperrt{Clebsch} set himself the task of investigating whether every sextic form whose fourth transvectant with itself vanishes splits into three conjugate quadratic factors. It turned out (cf.\ Clebsch, ``Binary Forms'', \S~111) that the one property does indeed imply the other, and that every such equation of the sixth degree is therefore solvable.

Following \gesperrt{Brioschi} and \gesperrt{Wedekind}, we put here the general question: What properties does an arbitrary form $f$ of the $n^{\text{th}}$ order possess for which $(f,f)^4$ vanishes identically?

Here, of course, we must have the order $n$ of $f>3$. The investigation will show that the condition $(f,f)^4=0$ is satisfied, apart from forms with an $(n-1)$-fold factor, only by quite special forms, to which \gesperrt{Klein} has given the names tetrahedron, octahedron, and icosahedron.

We have already seen in \S~12 how these forms, once given in a certain normal form, can be split into quadratic factors in a simple way.

\Art{185}{185}{185. The coefficient relations arising from (f,f)\^{}4=0}\textit{The coefficient relations arising from $(f,f)^4=0$.} The identity $(f,f)^4=0$ yields a series of relations for the
\Folio{205}coefficients of the form $f$, which we must investigate first in order to learn the properties of such forms $f$. These relations are of course not all independent of one another.

Let:
\[
\begin{aligned}
f &= C_0 x_1^n + \binom{n}{1} C_1 x_1^{n-1}x_2 + \binom{n}{2} C_2 x_1^{n-2}x_2^2 + \cdots + C_n x_2^n = a_x^n\\
C_k &= a_1^{n-k}a_2^k,
\end{aligned}
\]
then:
\[
\begin{aligned}
(f,f)^4 &= (ab)^4 a_x^{n-4}b_x^{n-4}\\
&= (ab)^4 (a_1x_1+a_2x_2)^{n-4}(b_1x_1+b_2x_2)^{n-4}\\
&= (ab)^4 \sum_{\lambda,\mu}\binom{n-4}{\mu}\binom{n-4}{\lambda}(a_1x_1)^{n-\lambda-4}(a_2x_2)^\lambda(b_1x_1)^{n-\mu-4}(b_2x_2)^\mu\\
&= 0.
\end{aligned}
\]

Since this identity holds for every value of $x$, the coefficients of the individual powers of $x_2$ must vanish separately. Let us take from this expansion the coefficient of $x_2^\varrho$; here $\varrho = \lambda + \mu$, or $\mu = \varrho - \lambda$. It is given by:
\[
\begin{aligned}
0 &= (ab)^4 \sum \binom{n-4}{\varrho-\lambda}\binom{n-4}{\lambda} a_1^{n-\lambda-4}a_2^\lambda b_1^{n-\varrho+\lambda-4}b_2^{\varrho-\lambda}\\
&= \sum 2\,(a_1^4b_2^4 - 4a_1^3a_2b_1b_2^3\\
&\qquad + 3a_1^2a_2^2b_1^2b_2^2)\binom{n-4}{\varrho-\lambda}\binom{n-4}{\lambda} a_1^{n-\lambda-4}a_2^\lambda b_1^{n-\varrho+\lambda-4}b_2^{\varrho-\lambda},
\end{aligned}
\]
or
\weq{1}{0 = \sum \binom{n-4}{\varrho-\lambda}\binom{n-4}{\lambda}\left\{C_\lambda C_{\varrho+4-\lambda} - 4C_{\lambda+1}C_{\varrho+3-\lambda} + 3C_{\lambda+2}C_{\varrho+2-\lambda}\right\},}
where the sums are to be extended over all values $\lambda$ for which the binomial coefficients are defined. This gives all the relations which the coefficients of $f = a_x^n$ must satisfy when we take in succession $\varrho = 0$ through $\varrho = 2n-8$. Their number is therefore $2n-7$.

In particular, one sees that the coefficients of forms $f$ with $n$-fold or $(n-1)$-fold roots always satisfy these $(2n-7)$ relations. For if we take these forms in normal form, they may be represented by
\weq{2}{\text{and}\quad\left.\begin{aligned} f &= x^n\\ f &= x^{n-1}y\end{aligned}\right\}.}

In the first case $C_0 = 1$, $C_1 = C_2 \cdots = C_n = 0$;
in the second case $C_1 = 1$, $C_0 = C_2 \cdots = C_n = 0$,
and these values of the $C_i$ always satisfy equations (1). The forms (2) are therefore obvious instances of forms for which
$(f,f)^4 = 0$.

\NextFolio{206}\Art{186}{186}{186. Forms f with double and higher multiple roots}\textit{Forms $f$ with double and higher multiple roots.} Let us now suppose that the form $f$ has a $\nu$-fold root, but at least a double root. It can then always be transformed in such a way that the first $\nu$ coefficients vanish. We may therefore take as our starting point in this case a normal form of $f$ in which
\weq{I}{C_0 = C_1 = C_2 = C_3 = \cdots = C_{\nu-1} = 0,\quad \nu > 1.}

If now for this form $f$ the relation
\[
(f,f)^4 = 0
\]
is also to hold, then we can show that in this case, in general, all the further coefficients, $C_\nu$, $C_{\nu+1}\cdots C_{n-2}$, likewise vanish.

For the proof it suffices to show that under the hypotheses
\begin{gather*}
(f,f)^4 = 0, \tag{A}\\
C_0 = C_1 = C_2 = \cdots = C_{\nu-1} = 0, \tag{B}
\end{gather*}
we also have
\[
C_\nu = 0
\]
For suppose $C_\nu \gtrless 0$. Then, in that one of the $2n-7$ relations in which, by virtue of conditions (B), the quantity $C_\nu^2$ \gesperrt{alone} occurs, its numerical coefficient must be identically zero. But it can be shown that this coefficient is $\gtrless 0$, and consequently the assumption $C_\nu \gtrless 0$ must be false.

Indeed, if in relation (1) of no.~\XR{185} we replace $\varrho$ by $2\nu-4$, it becomes\footnote{Translator's note: The second term in the braces should read \ensuremath{-4C_{\lambda+1}C_{2\nu-\lambda-1}}, as in (1) of no.~\XR{185} and in (I) of no.~\XR{187}.}
\weq{II}{0 = \sum_{\lambda=0}^{\lambda=2\nu-4}\binom{n-4}{\lambda}\binom{n-4}{2\nu-4-\lambda}\left\{C_\lambda C_{2\nu-\lambda} - C_{\lambda+1}C_{2\nu-\lambda-1} + 3C_{\lambda+2}C_{2\nu-\lambda-2}\right\}.}

In each term of this relation the sum of the indices of the coefficients is $2\nu$. If, therefore, the first factor of a term has an index greater than $\nu$, the other factor $C$ necessarily has an index $< \nu$; hence these terms vanish by conditions (B), and only the terms $C_\nu^2$ remain. There are only three such terms in a relation, namely: when $\lambda = \nu$, the first term in braces becomes $C_\nu^2$; further, when $\lambda = \nu-1$, the second does; and finally, when $\lambda = \nu-2$, the third becomes $C_\nu^2$.

For $\lambda = \nu$ the numerical coefficient of $C_\nu^2$ is given by $\binom{n-4}{\nu}\binom{n-4}{\nu-4}$, and in the other two cases by
\[
-4\binom{n-4}{\nu-1}\binom{n-4}{\nu-3},\quad\text{respectively}\quad 3\binom{n-4}{\nu-2}\binom{n-4}{\nu-2},
\]
\Folio{207}whence the coefficient relation (II) becomes:
\[
C_\nu^2\left\{\binom{n-4}{\nu}\binom{n-4}{\nu-4} - 4\binom{n-4}{\nu-1}\binom{n-4}{\nu-3} + 3\binom{n-4}{\nu-2}\binom{n-4}{\nu-2}\right\} = 0.
\]

Since we assumed $C_\nu \gtrless 0$, the second factor would have to vanish. In general, however, this is not the case; rather, it has the value
\[
\frac{6(n-3)(n-2)\binom{n-4}{\nu-4}\binom{n-4}{\nu-2}}{\nu(\nu-1)(\nu-2)(\nu-3)},
\]
as we can show at once.

For we have:
\[
\begin{aligned}
\binom{m}{\lambda}\binom{m}{\lambda+4} - \binom{m}{\lambda+1}\binom{m}{\lambda+3} &= \binom{m}{\lambda}\binom{m}{\lambda+3}\left\{\frac{m-\lambda-3}{\lambda+4} + 1 - \frac{m-\lambda}{\lambda+1} - 1\right\}\\
&= \binom{m}{\lambda}\binom{m}{\lambda+3}(m+1)\left\{\frac{1}{\lambda+4} - \frac{1}{\lambda+1}\right\}\\
&= \frac{-3(m+1)}{(\lambda+4)(\lambda+1)}\binom{m}{\lambda}\binom{m}{\lambda+3}.
\end{aligned}
\]

Further:\footnote{Translator's note: The factor before \ensuremath{\binom{m}{\lambda+2}} on the first right-hand side should be \ensuremath{\binom{m}{\lambda+1}}, not \ensuremath{\binom{m}{\lambda}}. Dividing both terms on the left by the corrected product gives the two ratios in braces.}
\[
\begin{aligned}
\binom{m}{\lambda+1}\binom{m}{\lambda+3} - \binom{m}{\lambda+2}^2 &= \binom{m}{\lambda}\binom{m}{\lambda+2}\left\{\frac{m-\lambda-2}{\lambda+3} + 1 - \frac{m-\lambda-1}{\lambda+2} - 1\right\}\\
&= \frac{-(m+1)}{(\lambda+3)(\lambda+2)}\binom{m}{\lambda+1}\binom{m}{\lambda+2}.
\end{aligned}
\]

If we multiply this equation by $-3$ and add it to the preceding one, we obtain:
\[ \begin{aligned}
&\binom{m}{\lambda}\binom{m}{\lambda+4} - 4\binom{m}{\lambda+1}\binom{m}{\lambda+3} + 3\binom{m}{\lambda+2}^2\\
&= 3(m+1)\left\{\frac{\binom{m}{\lambda+1}\binom{m}{\lambda+2}}{(\lambda+3)(\lambda+2)} - \frac{\binom{m}{\lambda}\binom{m}{\lambda+3}}{(\lambda+1)(\lambda+4)}\right\}\\
&= \frac{3(m+1)\binom{m}{\lambda}\binom{m}{\lambda+2}}{(\lambda+3)(\lambda+1)}\left\{\frac{m-\lambda}{\lambda+2} + 1 - \frac{m-\lambda-2}{\lambda+4} - 1\right\}\\
&= \frac{6(m+1)(m+2)\binom{m}{\lambda}\binom{m}{\lambda+2}}{(\lambda+1)(\lambda+2)(\lambda+3)(\lambda+4)}.
\end{aligned} \]

If in this equation we replace $m$ by $n-4$ and $\lambda+4$ by $\nu$, it becomes
\weq{III}{\begin{aligned}
&\binom{n-4}{\nu-4}\binom{n-4}{\nu} - 4\binom{n-4}{\nu-3}\binom{n-4}{\nu-1} + 3\binom{n-4}{\nu-2}^2\\
&= \frac{6(n-3)(n-2)\binom{n-4}{\nu-4}\binom{n-4}{\nu-2}}{\nu(\nu-1)(\nu-2)(\nu-3)},
\end{aligned}}
as was to be proved. The quantity on the right is always different from zero whenever $n > 3$, as we have assumed, and $\nu$ has such values
\Folio{208}that this relation still has a meaning at all. This is no longer the case when $\nu = 2, 3, n-2, n-3$; these cases still have to be examined separately.

In general the numerical coefficient of $C_\nu^2$ does not vanish; consequently $C_\nu$ itself must vanish.

\Art{187}{187}{187. Examination of these limiting cases}\textit{Examination of these limiting cases.} If $\nu$ has the value 2, then, on account of the binomial coefficients in the relation
\weq{I}{0 = \sum_{\lambda=0}^{\lambda=2\nu-4}\binom{n-4}{\lambda}\binom{n-4}{2\nu-4-\lambda}\left\{C_\lambda C_{2\nu-\lambda} - 4C_{\lambda+1}C_{2\nu-\lambda-1} + 3C_{\lambda+2}C_{2\nu-\lambda-2}\right\}}
the quantity $\lambda$ cannot exceed 0. The relation therefore becomes, since by hypothesis $C_0 = C_1 = C_{\nu-1} = 0$,
\[
0 = 3\binom{n-4}{0}\binom{n-4}{0}C_2^2 = 3C_2^2,
\]
and consequently:
\[
C_2 = 0.
\]

If $\nu$ has the value 3, then $\lambda$ can take the values 0, 1, 2. Since by hypothesis $C_0 = C_1 = C_2 = C_{\nu-1} = 0$, all terms in the relation then vanish except the terms $C_3^2$, one of which arises for $\lambda = 1$ from $3C_{\lambda+2}C_{2\nu-\lambda-2}$, and the other from $-4C_{\lambda+1}C_{2\nu-\lambda-1}$ for $\lambda = 2$.

The numerical coefficient of $C_3^2$ is therefore:\footnote{Translator's note: The last expression should be \ensuremath{(n-4)(n-2)}, since, with \ensuremath{m=n-4}, the difference is \ensuremath{3m^2-2m(m-1)}. The stated zeros of the coefficient are unchanged.}
\[
3\binom{n-4}{1}\binom{n-4}{1} - 4\binom{n-4}{2}\binom{n-4}{0} = -3(n-4)(n-2).
\]

This numerical coefficient can indeed vanish when $n = 4$, or when $n = 2$. In the former case, however, the coefficient $C_3$ is already the penultimate coefficient $C_{n-1}$, which we have not claimed must vanish, and in the latter case there is no coefficient $C_3$ at all.

If $\nu$ has the value $n-3$, then in this case relation (I) becomes
\[
0 = \sum \binom{n-4}{\lambda}\binom{n-4}{2n-10-\lambda}\left\{C_\lambda C_{2n-6-\lambda} - 4C_{\lambda+1}C_{2n-7-\lambda} + 3C_{\lambda+2}C_{2n-8-\lambda}\right\}.
\]
Here $n-4 \geqq \lambda \geqq n-6$ must hold, on account of the two binomial coefficients $\binom{n-4}{\lambda}$ and
$\binom{n-4}{2n-10-\lambda}$ respectively. The quantity $\lambda$ can therefore take only the values $n-4$, $n-5$, $n-6$, and since by hypothesis all coefficients from $C_{\nu-1} = C_{n-4}$ downwards, inclusive, vanish, the relation reduces to the two terms
\[
-4\binom{n-4}{n-4}\binom{n-4}{n-6}C_{n-3}^2 + 3\binom{n-4}{n-5}\binom{n-4}{n-5}C_{n-3}^2 = 0,
\]
or, what amounts to the same thing, to:
\[
\left\{-4\binom{n-4}{2} + 3\binom{n-4}{1}^2\right\}C_{n-3}^2 = 0.
\]

\Folio{209}But the coefficient of $C^2_{n-3}$ vanishes only for $n=4$ or
$n=2$, as we have just seen. In the former case, however, $C_{n-3}=C_1$ is already zero by hypothesis, and in the latter case
$C_{n-3}$ does not exist at all.

Finally, if $\nu$ has the value $n-2$, the binomial coefficients in the relation\footnote{Translator's note: In the second product read \ensuremath{C_{2n-5-\lambda}} in place of \ensuremath{C_{2n-5+\lambda}}. By (I) the sum of the two indices must be \ensuremath{2n-4}.}
\[
0=\sum\binom{n-4}{\lambda}\binom{n-4}{2n-8-\lambda}\left\{C_\lambda C_{2n-4-\lambda}-4C_{\lambda+1}C_{2n-5+\lambda}+3C_{\lambda+2}C_{2n-6-\lambda}\right\}
\]
do not allow the quantity $\lambda$ to differ from $n-4$; and since all coefficients from
$C_{\nu-1}=C_{n-3}$ downwards, inclusive, vanish, this relation reduces to
\[
3\binom{n-4}{n-4}\binom{n-4}{n-4}C_{n-2}^2=3C_{n-2}^2=0,
\]
i.e.
\[
C_{n-2}=0.
\]

Thus by our hypotheses this coefficient too must vanish, while $C_{n-1}$ and $C_n$ may be different from zero. If this is the case, however, $f$ reduces to
\[
f=x_2^{n-1}(C_{n-1}x_1+C_nx_2)=\xi^{n-1}\eta;
\]
$f$ is then one of the obvious forms.

\Art{188}{188}{188. Forms f without multiple roots}\textit{Forms $f$ without \Example{51}multiple roots.} We have just seen that, except for the obvious forms, there is no form $f$ with \gesperrt{multiple} roots which satisfies the condition $(f,f)^4=0$. It remains, therefore, to examine the forms with \gesperrt{simple} roots. For this purpose we suppose $f$ to be given in a normal form in which
\weq{1}{C_0=0,\quad C_1=1,\quad C_2=0,}
which can always be attained by adjoining a root of $f=0$, without impairing the generality of the form. It can then be shown:
\begin{quote}
``If the order $n$ of the form $f$ is different from 4, 6, or 12, then, as soon as $(f,f)^4=0$, under hypothesis (1) not only $C_2$ but also $C_3, C_4\cdots C_n$ vanish, i.e. the form $f$ is one of the obvious forms $f=x^{n-1}y$.''
\end{quote}

For the proof we shall show again that if all the coefficients
$C_3, C_4, \ldots C_{\nu-1}, \nu>1$ vanish, the coefficient $C_\nu$ must vanish as well. We need only arrange that in the general coefficient relation the sum of the indices in each term is $\nu+1$, in order that a coefficient
$C_i, i<\nu$, may always occur in conjunction with a coefficient
$C_k, k>\nu$, apart from the terms $C_\nu\cdot C_1$.\footnote{Translator's note: The partner index is \ensuremath{k=\nu+1-i} and need not exceed \ensuremath{\nu}; for example, the product \ensuremath{C_2C_{\nu-1}} has the required index sum. In every product other than \ensuremath{C_1C_\nu} one can choose a factor with \ensuremath{i<\nu} and \ensuremath{i\ne1}, which vanishes by the normalization or the induction hypothesis.}
\Folio{210}The former terms must then vanish by hypothesis, whereas to begin with we assume $C_\nu C_1 \gtrless 0$. If nevertheless the relation $(f,f)^4=0$ is to hold, the numerical coefficient of $C_\nu C_1$ cannot be different from zero. Now, to make the sum of the indices equal to $\nu+1$, we put $\varrho=\nu-3$ in the general relation; it then becomes
\[
0=\sum\binom{n-4}{\nu-3-\lambda}\binom{n-4}{\lambda}\left\{C_\lambda C_{\nu+1-\lambda}-4C_{\lambda+1}C_{\nu-\lambda}+3C_{\lambda+2}C_{\nu-1-\lambda}\right\}
\]
and, in accordance with the preceding remarks, reduces to
\weq{2}{\binom{n-4}{\nu-4}\binom{n-4}{1}C_1C_\nu-4\binom{n-4}{\nu-3}\binom{n-4}{0}C_1C_\nu=0,}
the two terms arising from it for $\lambda=1$ and $\lambda=0$.

Since $C_1=1$, however, equation (2) becomes
\[
\binom{n-4}{\nu-4}\left\{n-4-4\cdot\frac{n-\nu}{\nu-3}\right\}C_\nu=0,
\]
or
\[
\frac{n}{\nu-3}\cdot\binom{n-4}{\nu-4}\left\{\nu-7+\frac{12}{n}\right\}C_\nu=0.
\]

Now if the numerical coefficient of $C_\nu$ does not vanish, then
$C_\nu$ must vanish. But this numerical coefficient can be zero only if $n$ is a divisor of 12, that is, if $n$ is 4, 6, or 12. Besides the obvious forms with multiple roots, there can therefore indeed occur forms of the fourth, sixth, and twelfth orders which satisfy the condition $(f,f)^4=0$.
In what follows we shall accordingly examine these special cases $n=4, 6, 12$ more closely.

\Art{189}{189}{189. The forms of the tetrahedron and the octahedron}\textit{The forms of the \Example{82}tetrahedron and the \Example{59}octahedron.} We assume here, as in what follows, that the quartic form $f$ which satisfies the condition
\[
(f,f)^4=0
\]
is again given in a normal form in which
\[
C_0=0,\quad C_1=1,\quad C_2=0
\]
holds. Then the condition $(f,f)^4=i=0$ gives immediately
\[
C_0C_4-4C_1C_3+3C_2{}^2=0,
\]
or
\[
-4C_1C_3=0,
\]
hence
\[
C_3=0.
\]

The form $f$ in question therefore has the shape:
\weq{1}{f=y(4x^3+C_4y^3).}

\Folio{211}I should like to mention here that one usually represents the tetrahedral form in the following normal form
\[
f=x^4+6mx^2y^2+y^4
\]
(cf. no.~\XR{180}), where $m$, on account of $i=(f,f)^4=0$, has by equation (4) of no.~\XR{180} the value
\[
m=\frac{1}{3}\sqrt{-3}
\]
We then have
\weq{2}{f=x^4\pm 2\sqrt{-3}\cdot x^2y^2+y^4.}
Form (1) passes into form (2) under a transformation whose modulus $\Delta$ satisfies the equation
\[
\Delta^2=-\frac{\varrho}{2m},
\]
where $\varrho=\varepsilon^k\sqrt[3]{-\frac{1}{3}j}=\varepsilon^k\sqrt[3]{-2C_4}$, and $\varepsilon^k$ is a cube root of unity. (Cf. also no.~\XR{181}.)

\textit{Remark.} The product of the two forms
\[
f=x^4\pm 2\sqrt{-3}\cdot x^2y^2+y^4
\]
gives the form of the cube $x^8+14x^4y^4+y^8$. (Cf. no.~\XR{141}.)

To calculate the coefficients of the form of the sixth order which satisfies the condition $(f,f)^4=0$, we return to the general relation among the coefficients, which for $n=6$ takes the form
\[
0=\sum\binom{2}{\varrho-\lambda}\binom{2}{\lambda}\left\{C_\lambda C_{\varrho+4-\lambda}-4C_{\lambda+1}C_{\varrho+3-\lambda}+3C_{\lambda+2}C_{\varrho+2-\lambda}\right\}
\]
From it we obtain four relations, for $\varrho=0,1,2,3$, with $\lambda$ taking the respective values $0; 0,1; 0,1,2; 1,2$. On again setting $C_0=0$, $C_1=1$, $C_2=0$, we obtain:
\weq{1}{C_0C_4-4C_1C_3+3C_2{}^2=0,}
hence $C_3=0;$
\weq{2}{2\{C_0C_5-4C_1C_4+3C_2C_3\}+2\{C_1C_4-4C_2C_3+3C_3C_2\}=0,}
hence $(-2\cdot4+2)C_1C_4=0,$

i.e.\ $C_4=0;$
\weq{3}{\begin{aligned}
&\{C_0C_6-4C_1C_5+3C_2C_4\}+4\{C_1C_5-4C_2C_4+3C_3{}^2\}\\
&\quad+\{C_2C_4-4C_3{}^2+3C_4C_2\}=0,
\end{aligned}}
or $(-4+4)C_1C_5=0,$

i.e.\ $C_5$ need not vanish;
\weq{4}{2\{C_1C_6-4C_2C_5+3C_3C_4\}+2\{C_2C_5-4C_3C_4+3C_4C_3\}=0,}
i.e.\ $C_6=0.$
\Folio{212}Thus the octahedron has the form:
\[
xy(x^4+C_5y^4)=f,
\]
or, for $y_1=\sqrt[4]{C_5}\,y$,
\[
f=\frac{1}{\varrho}xy_1(x^4+y_1{}^4),
\]
where $\varrho$ is a constant. (Cf. also no.~\XR{138}.)

\Art{190}{190}{190. The icosahedral form}\textit{The \Example{42}icosahedral form.} In the same way as above, one calculates in succession the coefficients of the form $f=a_x^{12}$ which satisfies the condition $(f,f)^4=0$. The general relation among the coefficients now becomes
\[
0=\sum\binom{8}{\lambda}\binom{8}{\varrho-\lambda}\left\{C_\lambda C_{\varrho+4-\lambda}-4C_{\lambda+1}C_{\varrho+3-\lambda}+3C_{\lambda+2}C_{\varrho+2-\lambda}\right\}
\]
and it suffices to form from it the ten relations that result for $\varrho=0$ to $\varrho=9$. On the assumption that $C_0=0$, $C_1=1$, $C_2=0$, one then finds\footnote{Translator's note: In the row for \ensuremath{\varrho=6}, the coefficient of \ensuremath{C_1C_9} should be \ensuremath{336}: the two contributions are \ensuremath{8\binom{8}{5}=448} and \ensuremath{-4\binom{8}{6}=-112}.}:
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccccrcl@{}}
For & $\varrho=0$ & the & coefficient & of & $C_1C_3$ & is & $-4$, & hence & $C_3=0$.\\
'' & $\varrho=1$ & '' & '' & '' & $C_1C_4$ & '' & $-24$, & '' & $C_4=0$\\
'' & $\varrho=2$ & '' & '' & '' & $C_1C_5$ & '' & $-48$, & '' & $C_5=0$\\
'' & $\varrho=3$ & '' & '' & '' & $C_1C_6$ & '' & $0$, & '' & $C_6\lesseqqgtr 0$\\
'' & $\varrho=4$ & '' & '' & '' & $C_1C_7$ & '' & $168$, & '' & $C_7=0$\\
'' & $\varrho=5$ & '' & '' & '' & $C_1C_8$ & '' & $336$, & '' & $C_8=0$\\
'' & $\varrho=6$ & '' & '' & '' & $C_1C_9$ & '' & $344$, & '' & $C_9=0$\\
'' & $\varrho=7$ & '' & '' & '' & $C_1C_{10}$ & '' & $192$, & '' & $C_{10}=0$.
\end{tabular}
\end{center}

For $\varrho=8$ the relation is:
\[
\begin{aligned}
(8\cdot8-4)C_1C_{11}+\{28^2-4\cdot56^2+3\cdot70^2\}C_6{}^2&=0\\
&=60\{C_1C_{11}+49C_6{}^2\}=0,
\end{aligned}
\]
or
\[
C_{11}+49C_6{}^2=0.
\]

The coefficient $C_{11}$ therefore depends linearly on $C_6{}^2$. Finally, for $\varrho=9$ one obtains:
\[
8C_1C_{12}=0,\quad\text{hence}\quad C_{12}=0.
\]

The icosahedral form is accordingly given by\footnote{Translator's note: The middle term should be \ensuremath{12\cdot11\cdot7C_6x^6y^6}. Its coefficient is \ensuremath{\binom{12}{6}C_6}, and the next display also uses the first power of \ensuremath{C_6}.}:
\[
f=12C_1x^{11}y+12\cdot11\cdot7C_6{}^2x^6y^6-49\cdot12C_6{}^2xy^{11},
\]
or, since $C_1=1$,\footnote{Translator's note: The last term inside the parentheses should be \ensuremath{-49C_6{}^2y^{10}}. The factor \ensuremath{xy} is already outside the parentheses.}
\[
\frac{1}{12}f=xy(x^{10}+11\cdot7C_6x^5y^5-49C_6{}^2xy^{10}).
\]

If we now set $y_1=\sqrt[5]{7C_5}\cdot y$\footnote{Translator's note: Read \ensuremath{y_1=\sqrt[5]{7C_6}\cdot y}. It is \ensuremath{7C_6} that must be absorbed into \ensuremath{y_1^5}, whereas \ensuremath{C_5=0}.} in this expression, we obtain the familiar form:\footnote{Translator's note: The prefactor on the left should be \ensuremath{\sqrt[5]{7C_6}/12}. Substitution of \ensuremath{y=y_1/\sqrt[5]{7C_6}} leaves this factor when the denominator from \ensuremath{xy} is cleared; \ensuremath{C_0=0} cannot serve here.}
\[
\FolioM{213}\frac{\sqrt[5]{7C_0}}{12}\cdot f = xy_1(x^{10}+11\,x^5y_1^{5}-y_1^{10}).
\]

Cf. also no.~\XR{142}, Remark.

\Art{191}{191}{191. General considerations on the regular solids}\textit{General considerations on the regular solids.} We have thus seen that the forms
\[
\begin{aligned}
f &= xy(x^{10}+11\,x^5y^5-y^{10})\\
f &= xy(x^4+y^4)\\
f &= x^4 \pm 2\,i\sqrt{3}\,x^2y^2+y^4
\end{aligned}
\]
and the forms obtained from them by linear transformation are the only ones for which $(f,f)^4$ vanishes identically. By the laws to be developed in \S~20, the system of these forms reduces directly to the three covariants $f$, $(f,f)^2=H$, $((f,f)^2,f)=T$ and an invariant $A$. Now $T$ is a skew covariant, and its square can always be expressed in terms of even forms. Hence, on grounds of homogeneity in the variables, there must be a linear relation between $f^5$, $H^3$, $T^2$ for the icosahedron, a similar one between $f^4$, $H^3$, $T^2$ for the octahedron, and one between $f^3$, $H^3$, $T^2$ for the tetrahedron. In all three equations certain powers of the invariant $A$ naturally also occur, in order that homogeneity in the coefficients may likewise be preserved\GNote{One also arrives at the regular solids by taking these relations as defining equations. Halphen has shown (see ``Mémoire sur la réduction des équations différentielles linéaires aux formes intégrables'', Paris 1883) that the forms satisfying the equation
\[
c_1f^{\lambda}+c_2H^{\nu}+c_3T^{\mu}=0
\]
are, besides the general cubic and quartic forms, the regular solids and the forms obtained from these forms by the substitution $x_1=\varphi(y)$, $x_2=\psi(y)$. He calls the cubic, quartic, and regular forms ``primitive forms'' to distinguish them from the others. These primitive forms, as well as those obtained from them by the transformation just mentioned, also satisfy the equations:
\begin{gather*}
(f,T)^2=0,\quad (T,H)^2=0,\quad (H,f)^2=0 \tag{I}\\
(f,T)=\varrho_i H^{\lambda},\quad (T,H)=\varrho_2\cdot f^{\mu},\quad (H,f)=\varrho_3\cdot T^{\nu}. \tag{II}
\end{gather*}
}.\footnote{Translator's note: In (II) of the preceding note, read \ensuremath{\varrho_1} for \ensuremath{\varrho_i}, in keeping with the subscripts \ensuremath{2} and \ensuremath{3} in the parallel relations.}

If we now suppose each of the relations divided by $H^3$, then
\[
\frac{Cf^5}{H^3},\quad \frac{C_1f^4}{H^3},\quad \frac{C_2f^3}{H^3}
\]
are forms of order zero in the variables and, if $C$, $C_1$, $C_2$ are suitable powers of the invariants in question, also of degree zero in the coefficients. These forms, of dimension zero in the variables and coefficients, are called the \gesperrt{parameters of the icosahedron},
\Folio{214}\gesperrt{octahedron}, and \gesperrt{tetrahedron}, respectively, and are denoted by $\varrho$. One could equally introduce the other quotient $\tfrac{T^2}{H^3}$ as parameter; for by virtue of the linear relation one quotient is known when the other is given.

The parameter $\varrho$ becomes zero whenever $f$ vanishes; for $H$ and $f$ cannot in general have a common factor, since both the discriminant of $f$ and the resultant of $H$ and $f$ must each be a power of $A$, the only nonvanishing invariant in the system.

If, therefore, we succeed in inverting these functions
\[
\frac{Cf^5}{H^3}=\varrho,\quad \frac{C_1f^4}{H^3}=\varrho,\quad \frac{C_2f^3}{H^3}=\varrho
\]
that is, in expressing $x=\dfrac{x_1}{x_2}$ as a function of $\varrho$, say
\[
x=\frac{x_1}{x_2}=\vartheta(\varrho),
\]
then the solution of the icosahedron, octahedron, and tetrahedron is thereby given at once. Klein calls the functions $\vartheta(\varrho)$ the \gesperrt{irrationalities} of the icosahedron, octahedron, and tetrahedron. The calculation of the icosahedral irrationality requires the solution of an equation of the sixtieth degree, and it can be represented only by transcendental means. The other two, on the other hand, can be obtained by extraction of roots; we shall therefore take up their calculation, first for the normal forms of the octahedron and tetrahedron, and then also for the general forms of orders six and eight, respectively.\footnote{Translator's note: Here ``eight'' should read ``four'': no.~\XR{195} treats the general quartic by means of the tetrahedral irrationality.}

\Art{192}{192}{192. Calculation of the octahedral irrationality for the normal form}\textit{Calculation of the \Example{46}octahedral irrationality for the normal form.} The covariant $H$ of the form
\[
f=xy(x^4+y^4)
\]
has the value\footnote{Translator's note: For the sextic as printed, the determinant of second derivatives is \ensuremath{-25(x^8-14x^4y^4+y^8)}. Up to the constant factor, the Hessian should therefore read \ensuremath{x^8-14x^4y^4+y^8}. The middle sign must also be reversed in both parameter denominators below.}
\[
H=x^8+14\,x^4y^4+y^8. \quad \text{(Cf. no.~\XR{189}, Remark.)}
\]

The octahedral parameter, if we absorb the invariant $C_1$ into the quantity $\varrho$, is therefore given by
\[
\frac{x^4y^4(x^4+y^4)^4}{(x^8+14\,x^4y^4+y^8)^3}=\varrho.
\]

The quantity $\varrho=\tfrac{x}{y}$ therefore satisfies an equation of the twenty-fourth degree.\footnote{Translator's note: Read \ensuremath{\xi=x/y} for the quantity satisfying the equation. Here \ensuremath{\varrho} is the parameter held fixed, and clearing the denominator gives an equation of degree twenty-four in the ratio, denoted by \ensuremath{\xi} in (III).} To solve it, we first divide the denominator and numerator of the left-hand side by $x^{12}y^{12}$, and, on writing the numerator as a square, obtain:
\[
\frac{\left(\dfrac{x^4}{y^4}+2+\dfrac{y^4}{x^4}\right)^2}{\left(\dfrac{x^4}{y^4}+14+\dfrac{y^4}{x^4}\right)^3}=\varrho,
\]
\Folio{215}or, if we now set\footnote{Translator's note: With the corrected Hessian and \ensuremath{S=x^4/y^4+y^4/x^4}, the parameter is \ensuremath{(S+2)^2/(S-14)^3}. Thus (I) should read \ensuremath{S=\eta+14}, and (II) should read \ensuremath{(\eta+16)^2=\varrho\eta^3}. In (III), \ensuremath{\eta_i-14} then becomes \ensuremath{\eta_i+14}, and the inner radicand becomes \ensuremath{\eta_i^2+28\eta_i+192}, since the quadratic discriminant is \ensuremath{S^2-4}.}
\weq{I}{\frac{x^4}{y^4}+\frac{y^4}{x^4}=\eta-14}
we have:
\weq{II}{(\eta-12)^2=\varrho\cdot\eta^3.}

From this one can calculate $\eta$. Equation (I) then gives a quadratic equation for $\tfrac{x^4}{y^4}=\xi^4$, and finally $\xi$ takes the form
\weq{III}{\xi=\varepsilon^k\sqrt[4]{\frac{\eta_i-14\pm\sqrt{\eta_i^{2}-28\eta_i+192}}{2}}=\vartheta(\varrho),}
where $\varepsilon^k$ is one of the four roots $\pm\sqrt{\pm i}$\footnote{Translator's note: The four multipliers should be \ensuremath{1,-1,i,-i}. They must have fourth power \ensuremath{1} to leave \ensuremath{\xi^4} unchanged; the printed multipliers have fourth power \ensuremath{-1}.} and $\eta_i$ is one of the three roots of (II).

\Art{193}{193}{193. Calculation of the tetrahedral irrationality for the normal form}\textit{Calculation of the tetrahedral irrationality for the normal form.} We denote the tetrahedron
\[
f=x^4\pm 2\,i\sqrt{3}\,x^2y^2+y^4
\]
by $u$ when the upper sign is meant, and by $v$ when the lower sign is meant. Then the Hessian $H$ of $u$ coincides with $v$ up to a constant, and conversely the Hessian $H$ of $v$ coincides with $u$ up to a constant. The equation for the tetrahedral irrationality is therefore given by
\[
\frac{u^3}{v^3}=\varrho,
\]
or
\[
\frac{u}{v}=\frac{(x^4+2\,i\sqrt{3}\,x^2y^2+y^4)}{(x^4-2\,i\sqrt{3}\,x^2y^2+y^4)}=\sqrt[3]{\varrho}.
\]

It follows, if $\varepsilon$ denotes the cube root of unity, by the usual rules of proportion, that:
\weq{1}{\frac{\varepsilon u-\varepsilon^2v}{\varepsilon^2u-\varepsilon v}=\frac{\varepsilon\sqrt[3]{\varrho}-\varepsilon^2}{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}.}
But since
\[
\varepsilon-\varepsilon^2=i\sqrt{3},
\]
the left-hand side of equation (1) becomes\footnote{Translator's note: To obtain the quotient printed below and retain the ensuing radicals, take the conjugate primitive cube root, for which \ensuremath{\varepsilon-\varepsilon^2=-i\sqrt{3}}. With the printed choice, the numerator and denominator of the left-hand side of (1) expand to \ensuremath{i\sqrt{3}(x^2-y^2)^2} and \ensuremath{-i\sqrt{3}(x^2+y^2)^2}, respectively, giving instead \ensuremath{-((x^2-y^2)/(x^2+y^2))^2}.}
\[
-\left(\frac{x^2+y^2}{x^2-y^2}\right)^2.
\]
Accordingly one obtains:
\[
\frac{x^2+y^2}{x^2-y^2}=\pm\sqrt{-\frac{\varepsilon\sqrt[3]{\varrho}-\varepsilon^2}{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}},
\]
or, by the usual methods,
\[
\frac{x^2}{y^2}=\frac{1\pm\sqrt{-\dfrac{\varepsilon\sqrt[3]{\varrho}-\varepsilon^2}{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}}}{-1\pm\sqrt{-\dfrac{\varepsilon\sqrt[3]{\varrho}-\varepsilon^2}{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}}}.
\]

\Folio{216}The tetrahedral irrationality is therefore finally given by:
\[
\xi=\frac{x}{y}=\pm\sqrt{\frac{\pm\sqrt{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}\pm\sqrt{-\varepsilon\sqrt[3]{\varrho}+\varepsilon^2}}{\pm\sqrt{-\varepsilon\sqrt[3]{\varrho}+\varepsilon^2}\mp\sqrt{\varepsilon^2\sqrt[3]{\varrho}-\varepsilon}}}=\vartheta(\varrho).
\]

\Art{194}{194}{194. Solution of the general octahedral equation}\textit{Solution of the general octahedral equation.} Let a form
\[
f=\bar a_0x_1^{6}+6\,\bar a_1x_1^{5}x_2+\cdots \bar a_6x_2^{6}
\]
now be given which has the property that
\[
(f,f)^4=0
\]
We form the corresponding octahedral parameter
\[
\frac{Cf^4}{H^3}=\varphi(x)=\varrho.
\]

The fractional function $\varphi(x)$ is of order zero in $x$, and, if $C=(f,f)^6$, also of degree zero in the coefficients. Under a linear transformation of this parameter, the determinant of the transformation cancels, since the denominator and numerator contain the same number of bracket factors.

If, therefore, one supposes the transformation of $f$ into the normal form carried out, with $f(x)$ passing into $f'(y)$, $H(x)$ into $H'(y)$, $\varphi(x)$ into $\varphi'(y)$, and $C$ into $C'$, then the equation holds directly:
\weq{1}{\varphi(x)=\varphi'(y)=\varrho.}
The quantity $y$ is the octahedral irrationality, $y=\vartheta(\varrho)$, or again
\weq{2}{y=\vartheta(\varphi(x)).}
If we now replace the variable $x$ by a \gesperrt{fixed} numerical value $\xi$, to which the value $\eta$ of $y$ is to correspond, this equation becomes:
\weq{3}{\eta=\vartheta(\varphi(\xi)).}
If, in particular, $\alpha$ is a root of the equation $\varphi(\xi)=\varrho=0$, then the value of $y$ corresponding to $\alpha$ is given by
\weq{4}{\beta=\vartheta(\varphi(\alpha)).}
Now since $\varphi'(y)$ was obtained from $\varphi(x)$ by a \gesperrt{linear} transformation, there corresponds to the value
\[
\xi+\lambda\alpha \quad \text{the value} \quad \eta+\lambda\beta
\]
and on substituting these corresponding values, equation (1) becomes
\weq{5}{\varphi(\xi+\lambda\alpha)=\varphi'(\eta+\lambda\beta)}
or
\[
\frac{C\cdot f^4(\xi+\lambda\alpha)}{H^3(\xi+\lambda\alpha)}=\frac{C'\cdot f'^4(\eta+\lambda\beta)}{H'^3(\eta+\lambda\beta)}.
\]
\Folio{217}The numerators and denominators on the two sides must therefore be proportional to one another, i.e.\ the following equations must hold\footnote{Translator's note: In the first equation the right-hand side should be \ensuremath{m\cdot C'\cdot f'^4(\eta+\lambda\beta)}, as follows from the numerator on the right in the preceding fraction. The fourth power also gives the cubic factor in the ensuing comparison of coefficients.}:
\[
\begin{aligned}
C\cdot f^4(\xi+\lambda\alpha) &= m\cdot C'\cdot f'(\eta+\lambda\beta)\\
H^3(\xi+\lambda\alpha) &= m\cdot H'^3(\eta+\lambda\beta).
\end{aligned}
\]
From this, by comparison of the coefficients of $\lambda^1$, there follows
\[
\begin{aligned}
C\cdot f^3(\xi)\cdot f_\alpha(\xi) &= m\cdot C'\cdot f'^3(\eta)\cdot f'_\beta(\eta)\\
H^2(\xi)H_\alpha(\xi) &= m\cdot H'^2(\eta)\cdot H'_\beta(\eta).
\end{aligned}
\]
Dividing the two equations, one obtains:
\weq{6}{C\cdot f^3(\xi)\cdot f(\xi)_\alpha\cdot H'^2(\eta) H'_\beta(\eta) - C'\cdot f'^3(\eta)f'_\beta(\eta)\cdot H^2(\xi) H_\alpha(\xi) = 0.}
Here $\xi$ is a constant, for example $\xi_1=1$, $\xi_2=0$. If for this value of $\xi$ one calculates the quantity $\eta$ by means of $\eta=\vartheta(\varphi(\xi))$, then, since $\beta=\vartheta(\varphi(\alpha))=\vartheta(0)$ is also a completely known quantity, relation (6) gives a linear equation determining the root $\alpha$ of the equation $\varphi(x)=0$, whose roots coincide with those of $f(x)=0$.

In this way it is therefore possible to express the roots of the general octahedral equation rationally in terms of the roots of the normal form and known quantities.

\textit{Remark.} By the same method as in equation (6), the roots of the general icosahedral form can likewise be expressed in terms of the roots of the normal form and known quantities.

\Art{195}{195}{195. Solution of the equation of the fourth degree}\textit{Solution of the equation of the fourth degree.} If the given equation of the fourth degree $f=0$ is already a tetrahedral equation, i.e.\ if $f$ satisfies the condition $(f,f)^4=(ab)^4=i=0$, then one can solve it by precisely the same procedure as we followed above for the octahedral equation.

One can, however, also solve an arbitrary equation of the fourth degree
\[
f = a_x^4 = 0
\]
with the aid of the tetrahedral irrationality. The idea which guides us here arises from the fact that, starting from an original form $f$, one can always obtain two tetrahedral forms, namely
\[
F = \Delta+\lambda_1 f,\quad F_1=\Delta+\lambda_2 f,
\]
where $\Delta$ is the familiar symbol for the Hessian and
\Folio{218}$\lambda_1$ and $\lambda_2$ denote the roots of the equation\GNote{Observe that the discriminant of this equation is also the discriminant of the quartic form $f=a_x^4$ itself. (Cf.\ no.~\XR{173}.)}
\weq{1}{i_{\Delta+\lambda f} = \frac{i^2}{6} + 2\lambda j + i\lambda^2 = 0}

Since $F$ and $F_1$ are tetrahedral forms, they must be capable of being brought by a linear transformation into the forms $u = y_1^4 + 2\sqrt{-3}\cdot y_1^2y_2^2+y_2^4$ and $v=y_1^4-2\sqrt{-3}y_1^2y_2^2+y_2^4$. We then have:
\begin{gather*}
\Delta+\lambda_1 f = r\cdot u \tag{2}\\
\Delta+\lambda_2 f = s\cdot v, \tag{3}
\end{gather*}
where $r$ and $s$ are constants still to be determined. To calculate them we may use, among other things, the Hessians of (2) and (3). We obtain:
\[
\begin{aligned}
\Delta_{\Delta+\lambda_1 f} &= r^2\cdot(u,\,u)^2\\
&= r^2\cdot\frac{48\sqrt{-3}}{72}\cdot v = r^2\cdot\frac{2\sqrt{-3}}{3}\cdot v.
\end{aligned}
\]
But by no.~\XR{171} we have
\weq{4}{\Delta_{\Delta+\lambda_1 f} = \left(\lambda_1^2-\frac{i}{6}\right)\Delta+\left(\frac{j}{3}+\frac{i}{3}\lambda_1\right)\cdot f.}
Accordingly we have:
\[
\left(\lambda_1^2-\frac{i}{6}\right)\left\{\Delta+\frac{1}{3}\cdot\frac{j+\lambda_1 i}{\lambda_1^2-\frac{i}{6}}f\right\} = \frac{2r^2\sqrt{-3}}{3}\cdot v.
\]
This equation is an identity; hence in particular
\[
\Delta+\frac{1}{3}\cdot\frac{j+\lambda_1 i}{\lambda_1^2-\frac{i}{6}}f = \Delta+\lambda_2 f
\]
and
\weq{5}{\left(\lambda_1^2-\frac{i}{6}\right)s = \frac{2r^2\sqrt{-3}}{3}}
must hold, by virtue of equation (3). If in (5) one replaces the quantity $\frac{i}{6}$ by $\lambda_1\lambda_2$, as equation (1) permits, one obtains:
\[
\lambda_1(\lambda_1-\lambda_2)s = r^2\cdot\frac{2}{3}\sqrt{-3}.
\]
On forming the Hessian of equation (3), one obtains correspondingly
\weq{6}{\lambda_2(\lambda_1-\lambda_2)r = s^2\cdot\frac{2}{3}\sqrt{-3}.}
\Folio{219}From these last two equations it follows by division that
\[
\frac{\lambda_1}{\lambda_2} = \frac{r^3}{s^3}
\]
and the quotient $\frac{r}{s}$ is thereby completely determined up to a cube root of unity.

To solve the general equation of the fourth degree, we now proceed just as in solving the general octahedral equation.

We first solve the tetrahedral form $\Delta+\lambda_1 f$, whose Hessian is given by $\lambda_1(\lambda_1-\lambda_2)\{\Delta+\lambda_2 f\}$. We then have, as before:
\weq{7}{C\cdot\left(\frac{\Delta+\lambda_1 f}{\Delta+\lambda_2 f}\right)^3 = \varphi(x) = \varrho,}
where $C = j_{\Delta+\lambda_1 f}:(\lambda_1-\lambda_2)\lambda_1$ now holds.\footnote{Translator's note: For the parameter normalized as \ensuremath{j_F F^3/H_F^3}, read \ensuremath{C=j_{\Delta+\lambda_1 f}/[\lambda_1(\lambda_1-\lambda_2)]^3}. The scalar multiplying the Hessian is cubed when the Hessian occurs to the third power in the denominator.} By virtue of equations (2) and (3), one therefore also obtains:
\[
\frac{C\cdot r^3}{s^3}\cdot\frac{u^3(y)}{v^3(y)} = \varphi(y) = \varrho.
\]
The tetrahedral irrationality is
\[
y = \vartheta(\varrho) = \vartheta(\varphi(x)).
\]

To every value $\xi$ of $x$ there corresponds a value $\eta$ of $y$. If, in particular, $\alpha$ is a root of the equation $\varphi(x)=\varrho=0$, then to it there corresponds a value\footnote{Translator's note: Read \ensuremath{\beta=\vartheta(\varphi(\alpha))=\vartheta(0)}. It is \ensuremath{\varphi(\alpha)}, not \ensuremath{\varphi(0)}, that is zero by hypothesis.}
\[
\beta = \vartheta(\varphi(0)).
\]
The linear equation between $\alpha$ and $\beta$ is obtained as before, except that here it is simpler to take the first polar of $\frac{u}{v}$ instead of that of $\frac{u^3}{v^3}$. As before, by virtue of
\[
\left(\frac{\Delta+\lambda_1 f}{\Delta+\lambda_2 f}\right)^3 = \frac{r^3}{s^3}\cdot\frac{u^3}{v^3}
\]
it follows from the first polar\footnote{Translator's note: The denominator on the left should read \ensuremath{\Delta(\xi)+\lambda_2 f(\xi)}: both forms in the denominator of the preceding identity are evaluated at the same argument.}
\[
\left\{\frac{\Delta(\xi)+\lambda_1 f(\xi)}{\Delta(\xi)+\lambda_2(f\xi)}\right\}_\alpha = \varepsilon^\varkappa\sqrt[3]{\frac{\lambda_1}{\lambda_2}}\cdot\left\{\frac{u(\eta)}{v(\eta)}\right\}_\beta
\]
where $\varepsilon^\varkappa$ is a cube root of unity. The resulting root $\alpha$ is a root of the equation $\Delta+\lambda_1 f=0$. On the other hand, for $\varrho=C$, hence $\beta=\vartheta(\varphi(C))$,\footnote{Translator's note: Read \ensuremath{\beta=\vartheta(C)}. The argument of \ensuremath{\vartheta} is the parameter itself, which is here \ensuremath{\varrho=C}.} one obtains the roots of the equation $f=0$; for when $f$ vanishes, (7) passes into the relation
\[
C=\varrho
\]

\Folio{220}By the method just developed for solving the equation of the fourth degree, one could accordingly, once in possession of tables for the tetrahedral irrationality
\[
y = \vartheta(\varrho)
\]
determine the roots of any quartic equation by consulting the table twice and otherwise using only rational calculation.

\NextFolio{221}\GTheil{Third Part.}{Systems of single and simultaneous forms of higher order.}

\SecMark{Transvection of systems}\GSec{20}{T\Example{85}ransvection of systems.}

\Art{196}{196}{196. Concept of a system}\textit{Concept of a system.} When we wish to designate a number of symbolic expressions taken together, we shall call the collection, for short, a ``system of forms''. This gives the concept of a system of forms in its widest sense. Its forms may be single symbolic products, with or without numerical factors. They may also represent whole aggregates of symbolic products; in this case we shall merely assume that all terms of the aggregate contain the same number of symbols of each form that occurs. The entire system may comprise \gesperrt{all} the covariants and invariants of a simultaneous system of binary forms $f_1, f_2, f_3 \ldots f_n$; but it may also be restricted to any group of them defined by certain properties. It is not necessary that \gesperrt{all} the covariants and invariants of such a system should be independent of one another; in general, however, we shall at least assume that none is an \gesperrt{integral} function of the other forms of the system.

\Art{197}{197}{197. Transvection of two systems}\textit{Transvection of two systems.} Let us now suppose that two such systems of forms are given, each with a finite number of forms, first the system
\weq{I}{\overset{a_1}{A_1(x)}, \quad \overset{a_2}{A_2(x)}, \quad \overset{a_3}{A_3(x)} \ldots \overset{a_r}{A_r(x)},}
and then a second system
\weq{II}{\overset{b_1}{B_1(x)}, \quad \overset{b_2}{B_2(x)}, \quad \overset{b_3}{B_3(x)} \ldots \overset{b_s}{B_s(x)},}
where $A_i(x)$, $B_i(x)$ denote any symbolic products or whole aggregates of such products, and the numbers $a_i$, $b_i$ written above them give their orders in $x$.

\Folio{222}We set ourselves the problem of transvecting the two systems with one another. Just as we formerly formed the transvectant of two forms by carrying out on their product all possible convolutions of the prescribed order, we shall now obtain a transvectant of the two systems by convolving any product of the forms of system (I) with a product of the forms of system (II).

Let
\[
U = A_1{}^{\alpha_1} A_2{}^{\alpha_2} \ldots A_r{}^{\alpha_r}
\]
be a product of the forms of the first system, and
\[
V = B_1{}^{\beta_1} B_2{}^{\beta_2} \ldots B_s{}^{\beta_s}
\]
a product of the forms of the second system, where the exponents $\alpha_i$, $\beta_i$ denote any integers, zero not excluded.

The product $U$ has order in $x$
\[
a_1 \alpha_1 + a_2 \alpha_2 + \cdots a_r \alpha_r;
\]
the product $V$ has order
\[
b_1 \beta_1 + b_2 \beta_2 + \cdots b_s \beta_s.
\]
To form an arbitrary transvectant $(U, V)^{\nu}$, we have (cf. no.~\XR{38}) to convolve the product $U \cdot V$ in all possible ways $\nu$ times and divide the resulting sum of symbolic products by the number of its terms. Each of these terms has, first, the \gesperrt{old} bracket factors, common from the outset to the whole aggregate and taking no part in the convolution, and then $\nu$ \gesperrt{new} bracket factors, in each of which a symbol of the system of the $A_i(x)$ is joined to a symbol of the system of the $B_i(x)$; in addition, these terms generally still contain factors of the \gesperrt{first} kind. If the remaining degree of a term of the transvectant in factors of the first kind from system (I) is $\varrho$, and likewise in factors of the first kind from system (II) is $\sigma$, then for each term, and hence for the whole transvectant $(U, V)^{\nu}$, the following equations must hold:\footnote{Translator's note: The last term on the left of (2) should read \ensuremath{b_s\beta_s}, since system (II) consists of \ensuremath{s} forms.}
\begin{gather*}
a_1 \alpha_1 + a_2 \alpha_2 + a_3 \alpha_3 \cdots + a_r \alpha_r = \varrho + \nu \tag{1}\\
b_1 \beta_1 + b_2 \beta_2 + b_3 \beta_3 \cdots + b_r \beta_r = \sigma + \nu. \tag{2}
\end{gather*}

Conversely, if a set of numbers $\alpha_i$, $\beta_i$, $\nu$ is given which satisfies these equations, we can obtain a corresponding transvectant of the products $U$ and $V$. For the exponents $\alpha_i$ determine the product $U$ uniquely, and the exponents $\beta_i$ determine the product
\Folio{223}$V$ uniquely; and two such products have only \gesperrt{one} transvectant of index $\nu$.

\Art{198}{198}{198. Delimitation of the transvectants to be considered}\textit{Delimitation of the transvectants to be considered.} The two systems can of course give rise in this way to innumerable transvectants. For the two equations (1) and (2) are linear Diophantine equations in the unknowns $\alpha_i$, $\beta_i$, $\nu$, and are of the kind (cf. vol.\ I, no.~187) that always admit positive integral solutions. To every transvectant, however, there corresponds such a solution; and conversely, as we have just seen, to every positive integral solution belongs one and only one transvectant. Of this infinite number of transvectants, we are now interested in those which give rise to essentially new forms. As before in the formation of systems for single forms, the transvectants are to be divided into two groups: a first group in which convolution of the product $U \cdot V$ yields no decomposable term, and a second group containing such terms. Here we call \gesperrt{a term} $G$ \gesperrt{decomposable} if it can be split into two parts $G_1$ and $G_2$, one of which, and therefore the other as well, is a term of an earlier, lower transvectant, or else a product of original forms. But the transvectants of the second group can yield no essentially \gesperrt{new} forms, since by the general theorems in \S~3 every such transvectant can be expressed by that term and lower transvectants, and thus by what is already known. (See, for example, no.~\XR{211}.) We therefore restrict ourselves to the study of the first group of transvectants, whose forms we shall denote in this section by $C_i$. We shall establish \gesperrt{four} theorems concerning these forms, with the aid of which the finiteness of the system of forms of a binary form can readily be proved. Here we designate as a form $C_i$ only a single, otherwise arbitrarily chosen term of the transvectant in question, which by our general theorems on transvectants is completely determined by such a term.

\Art{199}{199}{199. First theorem:}\textit{First theorem:} ``\gesperrt{If the system of the forms} $A_i$ \gesperrt{and the system of the forms} $B_i$ \gesperrt{are both finite, then the system of the forms} $C_i$ \gesperrt{obtained by transvection is likewise finite.}''

The proof is furnished by the theorem proved in the first volume of these lectures, \S~15, according to which a simultaneous system of linear Diophantine equations has only a \gesperrt{finite number} of \gesperrt{simple} solutions. Indeed, we have just seen that to every
\Folio{224}solution of the two Diophantine equations (1) and (2) of no.~\XR{197} there corresponds one and only one transvectant. If, then, we can show that to every \gesperrt{composite} solution there belongs a transvectant with decomposable terms, and conversely, the transvectants without decomposable terms, i.e. our forms $C_i$, can correspond only to the simple solutions. But there are only finitely many of these, and hence only finitely many of the forms $C_i$.

Suppose, then, that the transvectant $(U, V)^{\nu}$ contains a term
\[
G = G_1 \cdot G_2,
\]
where $G_1$ and $G_2$ are terms of lower transvectants of indices $\nu_1$ and $\nu_2$ respectively, with $\nu = \nu_1 + \nu_2$. We can then assign to the two terms the solutions $L_1 = (\alpha_i^{(1)}, \beta_i^{(1)}, \nu_1)$ and $L_2 = (\alpha_i^{(2)}, \beta_i^{(2)}, \nu_2)$ respectively, which completely determine these lower transvectants. Now if $L = (\alpha_i, \beta_i, \nu)$ is the solution which gives the transvectant with the term $G = G_1 \cdot G_2$, we have:
\[
\begin{aligned}
\nu &= \nu_1 + \nu_2 \\
\alpha_i &= a_i^{(1)} + \alpha_i^{(2)} \\
\beta_i &= \beta_i^{(1)} + \beta_i^{(2)},
\end{aligned}
\]
i.e. the solution $L$ can be composed from the solutions $L_1$ and $L_2$.\footnote{Translator's note: In the second line read \ensuremath{\alpha_i^{(1)}} for \ensuremath{a_i^{(1)}}.} Conversely, if to the solutions $L_1$ and $L_2$ there correspond respectively the transvectants $(U_1, V_1)^{\nu_1}$ and $(U_2, V_2)^{\nu_2}$, then the composite solution $L = L_1 + L_2$ necessarily corresponds to the transvectant
\[
(U_1 U_2, \ V_1 V_2)^{\nu_1+\nu_2}
\]
and this contains decomposable terms. For among the terms that arise from the product
\[
U_1\, U_2\, V_1\, V_2
\]
by convolving it in \gesperrt{all possible} ways $(\nu_1+\nu_2)$ times, there also occur products of terms obtained by convolving first $U_1 V_1$ $\nu_1$ times and then $U_2 V_2$ $\nu_2$ times. The factors of these products are thus terms of the lower transvectants
\[
(U_1, V_1)^{\nu_1} \text{ and } (U_2, V_2)^{\nu_2}
\]
Thus the transvectants \gesperrt{without} decomposable terms can indeed correspond only to the \gesperrt{simple} solutions, and the number of these is finite.

\Art{200}{200}{200. Definition of a complete system}\textit{Definition of a \Example{89}complete system.} We now call a system of forms $A_i$ \gesperrt{complete} if convolution of a single one of its forms or of a product of them can yield no essentially new form, but always yields only forms which are rational integral functions of the $A_i$.

\Folio{225}Such complete systems are the systems already set up for forms of
the second, third, or fourth order. Every transvectant $(U,\ U')^\nu$
of two products $U$ and $U'$ of the forms $A_i$ can therefore be
represented in the form
\[ (U,\ U')^\nu = F(A_1,\ A_2,\ \ldots\ A_r) = F(A_i), \]
where $F$ denotes a rational integral function of the forms $A_i$.
Thus, for example, for a form of the fourth order we have
\[ (f^{\alpha_1}\cdot \Delta^{\alpha_2}\cdot t^{\alpha_3}\cdot i^{\alpha_4}\cdot j^{\alpha_5},\ \ f^{\beta_1}\cdot \Delta^{\beta_2}\cdot t^{\beta_3}\cdot i^{\beta_4}\cdot j^{\beta_5})^\nu = F(f,\ \Delta,\ t,\ i,\ j). \]

\Art{201}{201}{201. Second theorem}\textit{Second theorem.} If the systems $(A)$ and $(B)$
are complete systems of forms with the forms
\begin{gather*}
A_1,\ A_2,\ A_3,\ \ldots\ A_r \tag{I}\\
B_1,\ B_2,\ B_3,\ \ldots\ B_s, \tag{II}
\end{gather*}
and thus satisfy the conditions
\begin{gather*}
(U,\ U')^\nu = F(A_i) \tag{1}\\
(V,\ V')^\nu = \Phi(B_i), \tag{2}
\end{gather*}
then their transvection leads in turn to a third system of
independent forms
\weq{III}{ C_1,\ C_2,\ C_3,\ \ldots\ C_p, }
to which, of course, the forms of the first two systems also belong as \gesperrt{zeroth} transvectants.

Of this system we can assert:
\begin{quote}
``The system of the forms $C_i$ is complete whenever the original
systems $(A)$ and $(B)$, from which it arises by transvection, are
complete.''
\end{quote}

Our task is to show that for the system of the forms $C_i$, just
as for the two original systems, the equation
\weq{3}{ (\Gamma,\ \Gamma')^\nu = \Psi(C_i), }
holds when $\Gamma$ and $\Gamma'$ are arbitrary products of the $C_i$.

Now each of the transvectants (3) arises by convolving the forms in
$\Gamma$, the $C_i$, with those in $\Gamma'$. But these forms $C_i$
have arisen from products $U_i$ of the forms $A_i$ by convolution
with products $V_i$ of the forms $B_i$. We can accordingly regard
the form $\Psi$ as arising directly by convolution of a
product $U\cdot V$. Convolutions are then to be carried out first
among the factors $A_i$ of $U$, next among the factors $B_i$ of $V$,
and finally between the factors $A_i$ and factors $B_i$. If the
product formed by convolutions of the first kind from $U$ is
denoted by $\overline U$, and that formed by convolutions of the
second kind from $V$ by
\Folio{226}$\overline V$, then $\Psi$ arises from the product $\overline U\cdot\overline V$
by convolutions of the third kind and can therefore be regarded
as a term of the transvectant\footnote{Translator's note: The bound should read \ensuremath{\varrho\leqq \nu+q}, where \ensuremath{q} is the number of convolutions between the two systems already used to form the factors of the two products. At most \ensuremath{\nu} further convolutions between the systems are introduced.}
\[ (\overline U,\ \overline V)^\varrho,\quad \varrho \leqq \nu, \]
Consequently $\Psi$ can be represented by this and lower
transvectants of the same kind, by \S~3, no.~\XR{44}, i.e. we have
\[ (\Gamma,\ \Gamma')^\nu = \sum (\overline U,\ \overline V)^{\varrho_i}. \]

But since $\overline U$ arises by convolution of forms $A_i$, and
$\overline V$ by convolution of forms $B_i$, by hypothesis we may put
\weq{4}{ \left.\begin{aligned} \overline U &= \sum (U'',\ U')^\nu = F(A_i) \\ \overline V &= \sum (V'',\ V')^\mu = \Phi(B_i) \end{aligned}\right\} }
and accordingly
\[ (\Gamma,\ \Gamma')^\nu = \sum \big(F(A_i),\ \Phi(B_i)\big)^{\varrho_i}; \]
but since the functions $F$ and $\Phi$ are
rational and integral in the forms $A_i$ and $B_i$ respectively, i.e.
\[
\begin{aligned}
F &= \sum A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_r^{\alpha_r} = \sum U\\
\Phi &= \sum B_1^{\beta_1} B_2^{\beta_2} \ldots B_s^{\beta_s} = \sum V,
\end{aligned}
\]
and since the transvectant of sums is the sum of the transvectants
of their terms, we finally obtain
\weq{5}{ (\Gamma,\ \Gamma')^\nu = \sum (U,\ V)^{\varrho_i}. }

The transvectants $(U,\ V)^{\varrho_i}$ are now either transvectants
of the first group, i.e. (cf. no.~\XR{198}) they contain no decomposable
terms and we can replace them directly by the forms $C_i$, or
they contain decomposable terms $G_i = G_1\cdot G_2$. In the latter
case we first replace them, by no.~\XR{44}, by $G_1\cdot G_2$ plus terms of \gesperrt{lower} transvectants $(U,\ V)^\lambda$, where $\lambda < \varrho_i$.
At the same time we introduce, for each of the factors $G_1$ and $G_2$,
the lower transvectants corresponding to it, by the same theorem
of no.~\XR{44}. This gives a first reduction of the right-hand side of
the equation. If necessary we continue this reduction until only
zeroth transvectants, i.e. products of the $C_i$, occur. The right-hand
side of the last equation can thus indeed be reduced successively
to a function of the forms $C_i$, and the assertion\footnote{Translator's note: Read \ensuremath{(\Gamma,\ \Gamma')^\nu}, as in (3) and (5).}
\[ (\Gamma,\ \Gamma)^\nu = \Psi(C_i) \]
is thereby proved.

\NextFolio{227}\Art{202}{202}{202. Definition of relatively complete systems}\textit{Definition of \Example{74}relatively complete systems.} It may,
however, also happen that by convolving the product $U$ of the
forms $A_i$ belonging to a definite system (I), forms $\overline U$
arise which satisfy the equation
\weq{1}{ \overline U = F(A_i) + \sum G\cdot W }
Here $F(A_i)$ is again a rational integral function
of the $A_i$, while $\sum G\cdot W$ is an aggregate of symbolic
products, each of which has as a factor at least one of several
bracket factors $G$ specified in advance (or a product of such
factors). We call this group of bracket factors $G$ the ``moduli'' (cf. no.~\XR{43}) of the system of forms $(A)$, and then say:
\begin{quote}
``The system of forms $(A)$ is relatively complete with respect
to the moduli $G$.''
\end{quote}

We express this by equation (1), or also by the congruence:
\weq{2}{ \overline U \equiv F(A_i)\ \mathrm{mod.}\ G. }
Thus, for example, in the system of forms of the quartic $f=a_x^4$
the forms
\[
\begin{aligned}
f &= a_x^4, & t &= (ab)^2(ca)a_xb_x^2c_x^3\\
\Delta &= (ab)^2 a_x^2 b_x^2, & j &= (ab)^2(bc)^2(ca)^2
\end{aligned}
\]
by themselves form a relatively complete system \Example{54}modulo $(ab)^4$,
inasmuch as all forms arising by convolution from the product
\[ f^\lambda\cdot \Delta^\mu\cdot t^\nu\cdot j^\sigma = \Gamma \]
are integral functions of these four forms apart from terms
with the factor $(ab)^4$. We express this by
\[ \overline\Gamma = (\Gamma,\ \Gamma')^\nu = F(f,\ \Delta,\ t,\ j) + \sum (ab)^4 W, \]
or\GNoteText{We may here make the obvious remark that if \ensuremath{i=(ab)^4} is identically zero, this relatively complete system becomes an absolutely complete one. (See also no.~\XR{209}.)}
\[ \overline\Gamma = (\Gamma,\ \Gamma')^\nu \equiv F(f,\ \Delta,\ t,\ j)\ \mathrm{mod.}\ (ab)^4.\GMark \]

\Art{203}{203}{203. Third theorem}\textit{Third theorem.} If two systems $(A)$ and $(B)$ are
given, each relatively complete mod. $G$, then we can again
obtain a third system $(C)$ by transvection of the two. Of this
system the following theorem holds:
\begin{quote}
``The system of the forms $C_i$ is relatively complete with
respect to the moduli $G$ whenever the two original systems
\Folio{228}$(A)$ and $(B)$, from which the system $(C)$ arises by transvection,
are likewise relatively complete.''
\end{quote}

Again, if $\Gamma$ and $\Gamma'$ are two arbitrary products of the
forms $C_i$, we have to establish the validity of the equation
\[ (\Gamma,\ \Gamma')^\nu = \Psi(C_i) + \sum W\cdot G, \]
The proof proceeds in the same way as that of the second theorem.
First we conclude, just as there, that the form $(\Gamma,\ \Gamma')^\nu$
can be represented as a term of the transvectant\footnote{Translator's note: The bound should again read \ensuremath{\varrho\leqq \nu+q}, with \ensuremath{q} counting the convolutions between the two systems already used to form the factors of the two products. The printed bound counts only the new convolutions.}
\[ (\overline U,\ \overline V)^\varrho,\quad \varrho \leqq \nu, \]
where $\overline U$ and $\overline V$ are forms arising from $U$ and
$V$ respectively by convolution of the forms $A_i$ and $B_i$
respectively. Hence $(\Gamma,\ \Gamma')^\nu$ can again be
represented by a sum of transvectants of the type $(\overline U,\ \overline V)^\varrho$,
and we have
\[ (\Gamma,\ \Gamma')^\nu = \sum (\overline U,\ \overline V)^{\varrho_i}, \]

But by hypothesis
\[
\begin{aligned}
\overline U &= F(A_i) + \sum G\cdot W\\
\overline V &= \Phi(B_i) + \sum G\cdot W',
\end{aligned}
\]
and thus
\[ (\Gamma,\ \Gamma')^\nu = \sum \big(F(A_i) + {\textstyle\sum} G\cdot W,\ \ \Phi(B_i)+{\textstyle\sum} G\cdot W'\big)^{\varrho_i}, \]
or, by no.~\XR{32}, $(\beta)$,
\[
\begin{aligned}
&= \sum \big(F(A_i),\ \Phi(B_i)\big)^{\varrho_i} + \sum \big(F(A_i),\ {\textstyle\sum} G\cdot W'\big)^{\varrho_i}\\
&\quad + \sum \big({\textstyle\sum} G\cdot W,\ \Phi(B_i)\big)^{\varrho_i} + \sum \big({\textstyle\sum} G\cdot W,\ {\textstyle\sum} G\cdot W'\big)^{\varrho_i}.
\end{aligned}
\]

The first term on the right reduces, in the same way as before,
to $\sum (U,\ V)^{\varrho_i}$; the remaining terms reduce to forms
which have the moduli $G$ as factors, since these moduli, being
bracket factors, cannot be convolved. We can therefore write
the last equation as
\[ (\Gamma,\ \Gamma')^\nu = \sum (U,\ V)^{\varrho_i} + \sum G\cdot Q. \]

But the transvectants $(U,\ V)^{\varrho_i}$ either lead once more
to forms $C_i$ or are transvectants with decomposable terms $G_i$;
in the latter case we can carry out the successive reduction
to forms $C_i$ exactly as in no.~\XR{201}. Thus we have in fact
\[ (\Gamma,\ \Gamma')^\nu \equiv \Psi(C_i)\ \mathrm{mod.}\ G. \]

\NextFolio{229}\Art{204}{204}{204. Fourth theorem}\textit{Fourth theorem.} Of the moduli with respect to which a
first system $(A)$ is relatively complete, some may occur as bracket
factors of forms $B_i$ of a second system $(B)$. We shall denote these
moduli by $H$, and the remaining moduli of system $(A)$ by $G$.
Let system $(A)$ now satisfy the equation
\weq{1}{\overline U = F(A_i) + \sum H\cdot W + \sum G\cdot W'.}

If we now assume that in system $(B)$, which we likewise suppose to
be relatively complete mod. $G$, there is for each of the moduli $H$
a corresponding form $B_i$ which, besides factors of the first kind,
has \gesperrt{only} this modulus as a bracket factor, then system $(B)$ still
satisfies the equation
\weq{2}{\overline V = \Phi(B_i) + \sum G\cdot W'',}
There may indeed be among the bracket factors of $W''$ some moduli
$H$, but we do not wish to single them out separately here
alongside the moduli $G$.

By transvection of the two systems $(A)$ and $(B)$ a third system $(C)$
arises. Of it the following theorem holds:
\begin{quote}
``If system $(A)$ satisfies equation (1), and system $(B)$, which
is assumed to possess one covariant corresponding to each modulus
$H$ of $(A)$, satisfies equation (2), then system $(C)$ also satisfies
the equation
\[ (\Gamma,\ \Gamma')^\nu = F(C_i) + \sum G\cdot W''', \]
i.e. it is relatively complete modulo $G$.''
\end{quote}

Before I undertake the proof, I shall illustrate the case by an
example. In the system of the form $f=a_x^6$, the three forms\footnote{Translator's note: The Hessian in the display should read \ensuremath{H=(ab)^2a_x^4b_x^4}. The bracket uses two occurrences of each sextic symbol, leaving four occurrences of each in the linear factors.}
\[ f = a_x^6,\quad H = (ab)^2 a_x^2 b_x^2,\quad t = (ab)^2(ca) a_x^3 b_x^4 c_x^5 \]
by themselves form, as we shall soon see, a system $(A)$ relatively
complete with respect to the two moduli $(ab)^4$ and $(ab)^6$,
i.e. we have
\[ \overline U = F(f,\ H,\ t) + \sum (ab)^4\cdot W + \sum (ab)^6\cdot W'. \]

If we set beside this system $(A)$ the complete system $(B)$ of the
quartic covariant $k=(f,f)^4=(ab)^4a_x^2b_x^2$ of $f$,\footnote{Translator's note: The last entry should read \ensuremath{B_5=((k,\ k)^2,\ k)^4}. Both arguments are quartics, and only the fourth transvectant has order zero, as required for the cubic invariant of the quartic.}
\weq{B}{\left.\begin{aligned}
B_1&=k, & B_2&=(k,\ k)^2, & B_3&=(k,\ k)^4\\
B_4&=(k,\ (k,\ k)^2), & B_5&=((k,\ k)^2,\ k)^2
\end{aligned}\right\},}
then it is precisely a system with a form (namely the ground form
$B_1=k$ itself) which has the modulus $(ab)^4$, and the system is
otherwise, as the next
\Folio{230}section will show, relatively complete modulo $(ab)^6$. Transvection
of the two systems gives the system $(C)$, which satisfies the
equation
\[ (\Gamma,\ \Gamma')^\nu = F(C_i) + \sum (ab)^6\cdot W'''. \]

We shall see that this system $(C)$, together with the invariant
$(ab)^6$ itself, forms precisely the \gesperrt{complete} system of $f=a_x^6$.

The proof of our theorem now proceeds like the two preceding
proofs. To begin with, we again have:\footnote{Translator's note: The bound in the first line should read \ensuremath{\varrho_i\leqq \nu+q}, where \ensuremath{q} counts the convolutions between the two systems already used to form the factors of the two products. The new convolutions contribute at most \ensuremath{\nu} more.}
\[
\begin{aligned}
(\Gamma,\ \Gamma')^\nu &= \sum (\overline U,\ \overline V)^{\varrho_i}, \quad \varrho_i \leqq \nu\\
&= \sum \bigl(F(A_i) + {\textstyle\sum} H\cdot W + {\textstyle\sum} G\cdot W',\ \ \Phi(B_i) + {\textstyle\sum} G\cdot W''\bigr)^{\varrho_i},
\end{aligned}
\]
or:
\weq{3}{(\Gamma,\ \Gamma')^\nu = \sum \bigl(F(A_i),\ \Phi(B_i)\bigr)^{\varrho_i} + \sum \bigl(H\cdot W,\ \Phi(B_i)\bigr)^{\varrho_i} + \sum G\cdot Q.}

Here the first term on the right leads in the familiar way to forms $C_i$;
the third contains only forms which have moduli $G$ as factors. Thus
only the discussion of the second term remains. Now $H\cdot W$ can
be obtained as a term of the transvectant $(B_i,\ U_1)^\lambda$,
precisely because the modulus $H$ also belongs to a form $B_i$ as
a bracket factor (cf. no.~\XR{45}), and can consequently be represented
by such transvectants. In place of the second term we can therefore write:
\[ \sum \sum \bigl((B_i,\ \overline U_1)^{\lambda_k},\ \Phi(B_i)\bigr)^{\varrho_i}. \]

The terms of these transvectants arise by convolution from products
\[ B_i \cdot \overline U_1 \cdot \Phi(B_i), \]
and thus from products which contain one more form $B_i$ than the original $\overline V$ and hence one form $A_i$ \gesperrt{fewer} than the original product
$\overline U$ in the equation $(\Gamma,\ \Gamma')^\nu = \sum (\overline U,\ \overline V)^{\varrho_i}$. If we now replace the product reduced in comparison
with $\overline U$, namely $\overline U_1$, by its value $F_1(A_i) + \sum H\cdot
W_1 + \sum G\cdot W_1'$, where each of these three terms involves \gesperrt{one} fewer form $A_i$ than in (1), we arrive by exactly the same reasoning
as before at a further reduction of the second term in (3), for it
is thereby reduced to products which arise from
\[ B_k \cdot B_i \cdot \overline U_2 \cdot \Phi(B_i) \]
by convolution. Here the product $\overline U_2$ again has one fewer
factor $A_i$ than $\overline U$. By continued repetition of this
procedure the expression will finally
\[ \FolioM{231}\sum \bigl(H\cdot W,\ \Phi(B_i)\bigr)^{\varrho_i} \]
in (3) be reduced to a sum of symbolic products which arise only by
convolution of products of the $B$, and hence by convolution of a
quantity $\overline V$. But by (2) this gives:
\[ \overline V = \Phi(B_i) + \sum G\cdot W'', \]
or, since the forms $B_i$ are among the forms $C_i$:
\[ \overline V = \Phi(C_i) + \sum G\cdot W''. \]

Thus this term too is $\equiv \Phi(C_i)$ mod. $G$, and consequently
the same holds for the whole right-hand side of equation (3), as was
to be proved.

\SecMark{Proof of the finiteness of the system of forms of a binary form}\GSec{21}{Proof of the \Example{22}finiteness of the system of forms of a binary form.}

\Art{205}{205}{205. Outline of the proof}\textit{Outline of the proof.} The theorem just proved now
forms the basis of the fundamental theorem first proved by Gordan
in volume 69 of Borchardt's Journal:
\begin{quote}
``Every binary form possesses a finite system of covariants
in terms of which all the infinitely many others can be expressed
rationally and integrally.''
\end{quote}

Before proceeding to the proof, I shall try to make its course
clear.

Let us suppose that all the covariants of $f=a_x^n$ have been found
and expressed in the symbols $a,\ b,\ c\ldots$ of the form $f$.
By § 1, no.~\XR{11}, we can transform each of these symbolic products
in such a way that the highest power of a bracket factor occurring
in it, say of the factor $(ab)$, is \gesperrt{even}. If $g$ is then the greatest
integer contained in $\tfrac{n}{2}$, we can arrange all the covariants
of $f$ in the following $g$ classes, each later class including all
the covariants of the earlier ones.\footnote{Translator's note: The
classes are indexed by \ensuremath{k=0,\ldots,g}, including both
endpoints. Their number is therefore \ensuremath{g+1}, not
\ensuremath{g}.} The first class contains all covariants for which
the highest bracket power is $(ab)^0$; we denote it as the system
$(A^{(0)})$ and see that it can consist of the original form
$f=a_x^n$ alone.

The second class contains all covariants whose highest bracket
power is at most $(ab)^2$; we denote it as the system $(A^{(1)})$.

The system $(A^{(2)})$ will then comprise all covariants whose
highest bracket power is at most $(ab)^4$, etc., and finally the
system $(A^{(g)})$ will comprise all covariants of $f$ without
exception, since no
\Folio{232}covariant can have a bracket power higher than $(ab)^{2g}$,
inasmuch as $2g=n$, or $n-1$. \gesperrt{Every such system} $(A^{(k)})$ \gesperrt{is relatively complete with respect to the modulus} $(ab)^{2k+2}$ \gesperrt{and all higher powers of} $(ab)$. For convolution of
a product of forms $A_i^{(k)}$ can give only symbolic products whose
highest bracket power is $(ab)^{2\varrho}$, $\varrho \leqq k$, or
symbolic products with the factor $(ab)^{2\varrho}$, $\varrho > k$.

Now since the system $(A^{(k)})$ is to contain \gesperrt{all} covariants whose
highest bracket power is at most $(ab)^{2k}$, the first kind of
product can only lead back to forms $A_i^{(k)}$; accordingly we
have in fact:
\[ \overline U^{(k)} \equiv F(A_i^{(k)}) \ \text{mod. } (ab)^{2k+2},\ (ab)^{2k+4}\ \text{etc.,} \]
and in particular
\[ \overline U^{(g)} \equiv F(A_i^{(g)}) \ \text{mod. } (ab)^{2g+1}, \]
where $(A^{(g)})$ is the complete system of $f=a_x^n$.\GNote{\textit{Example.} For forms of the fourth order the system
$(A^{(0)})$ consists of the form
\[ f = a_x^4; \]
the system $(A^{(1)})$ of the forms:
\[ f,\ \Delta,\ t,\ j; \]
the system $(A^{(2)})$ of the forms:
\[ f,\ \Delta,\ t,\ j,\ i, \]
and we have:
\[
\begin{aligned}
\overline U^{(0)} &\equiv F(f) + \sum (ab)^2\cdot W\\
\overline U^{(1)} &\equiv F(f,\ \Delta,\ t,\ j) + \sum (ab)^4\cdot W \qquad\text{(see no.~\XR{202})}\\
\overline U^{(2)} &\equiv F(f,\ \Delta,\ t,\ j,\ i).
\end{aligned}
\]
}

Now the first system $(A^{(0)})$ is finite, for it consists of the
form $f$ alone. If, by transvecting the system $(A^{(0)})$ with
another likewise finite system $(B^{(0)})$, we succeed in obtaining
the system $(A^{(1)})$, and if, by transvecting the system $(A^{(1)})$,
which by no.~\XR{199} is now necessarily finite as well, with a finite
system $(B^{(1)})$, we then obtain the system $(A^{(2)})$, etc., etc.,
the proof of finiteness is accomplished. But the process already
described in no.~\XR{43} at once furnishes suitable systems $(B^{(k)})$,
and I now proceed to construct these \gesperrt{image systems}.

\Art{206}{206}{206. Construction of the image systems (B\^{}(k))}\textit{Construction of the image systems $(B^{(k)})$.} Let
$A_i^{(k)}$ be any form of the system $(A^{(k)})$, and suppose that
it has been obtained by a certain number of convolutions
\Folio{233}from a power $f^\varrho = a_x^n \cdot b_x^n \cdot c_x^n \cdots r_x^n$.
If we now perform \gesperrt{exactly the same} convolutions on the
$\varrho^{\mathrm{th}}$ power of the covariant
$\varphi = (ab)^{2k+2} a_x^{n-2k-2} b_x^{n-2k-2}$, which can be done
in several ways (see no.~\XR{43}), we again obtain a covariant of $f$,
which we denote by $B_i^{(k)}$. We say that the form $B_i^{(k)}$ has
been formed on the \gesperrt{model} $A_i^{(k)}$ from the covariant
$\varphi = (f,f)^{2k+2}$. In the same way we can construct an image
on the model of each form of the system $(A^{(k)})$, as long as the
order of the covariant $\varphi$ is greater than or equal to $n$;
we then call the totality of these forms \gesperrt{a system} $(B^{(k)})$. Only when the order $2n - 4k - 4$ of this form $\varphi$
becomes less than $n$ can this operation become impossible, since
$\varphi^\varrho$ may then no longer possess the requisite number
of factors of the first kind whose convolution is to produce the
image $B_i^{(k)}$ on the model of $A_i^{(k)}$. In this case, however,
we take the complete systems of forms of lower order, that is, of
forms of the $(n-1)^{\mathrm{th}}$, $(n-2)^{\mathrm{th}}$ orders,
etc., as the model for constructing the system $(B^{(k)})$. Since
we wish to prove the finiteness of the system of a form of
$n^{\mathrm{th}}$ order, we may assume the complete systems of
forms of lower order to be finite, as indeed we have seen to be
the case for forms of the first four orders.

To repeat: If $k \leqq \frac{n}{4} - 1$, we construct the system
$(B^{(k)})$ on the model of the systems $(A^{(k)})$ just defined
in no.~\XR{205}, using the form $\varphi = (f,f)^{2k+2}$. All later systems
$(B^{(k)})$ have as their models the complete systems
$(\overline{A}^{(k)})$ of forms of lower order, which we assume to
be finite. The systems $(A^{(k)})$ from $k = 0$ up to
$k \leqq \frac{n}{4} - 1$ satisfy, as we saw in no.~\XR{205}, the
congruence:
\weq{1}{\overline{U}^{(k)} \equiv F(A_i^{(k)}) \ \mathrm{mod.}\ (ab)^{2k+2},\ (ab)^{2k+4},\ \text{etc.};}
the later systems $(\overline{A}^{(k)})$, however, being \gesperrt{finite} systems, satisfy the equation:
\weq{2}{\overline{U}^{(k)} = F(\bar A_i^{(k)}).}

\Art{207}{207}{207. Property of the image systems (B\^{}(k))}\textit{Property of the image systems $(B^{(k)})$.} Whereas
the model systems satisfy congruence (1) when they are not finite
a priori, all the image systems satisfy the congruence:\footnote{Translator's
note: The congruence should read
\ensuremath{\overline{V}^{(k)} \equiv F(B_i^{(k)}) \ \mathrm{mod.}\ (ab)^{2k+4},\ (ab)^{2k+6} \ldots}.
The proof on the next two pages uses \ensuremath{\overline{V}^{(k)}}
for the image of the convolved model form and \ensuremath{B_i^{(k)}}
for the images of the model forms.}
\weq{3}{\overline{U}^{k} \equiv F(A_i^{(k)}) \ \mathrm{mod.}\ (ab)^{2k+4},\ (ab)^{2k+6} \ldots}

This is seen at once for the systems $(B^{(k)})$,
$k > \frac{n}{4} - 1$. For their model systems satisfy equation (2),
i.e. between
\Folio{234}the forms of the system and a form $\overline{U}^{(k)}$ arising
from them by convolution, the following relation holds:\footnote{Translator's
note: The first display is equation (2) with its right-hand side
moved to the left, and therefore should read
\ensuremath{\overline{U}^{(k)} - F(\bar A_i^{(k)}) = 0}.
In the two displays that follow, the image-system stage index should
likewise be written in parentheses, giving \ensuremath{F(B_i^{(k)})}
in both.}
\[
\overline{U}^{(k)} - F(A_i^{(k)}) = 0.
\]
Every image of this relation formed from $\varphi = (f,f)^{2k+2}$
then satisfies, by no.~\XR{43}, (3), the relation:
\[
\overline{V}^{(k)} - F(B_i^{k}) \equiv 0 \ \mathrm{mod.}\ (ab)^{2k+4},
\]
i.e. we have:
\[
\overline{V}^{(k)} \equiv F(B_i^{k}) \ \mathrm{mod.}\ (ab)^{2k+4}.
\]

For the remaining systems $(B^{(k)})$ from $k = 0$ up to
$k \leqq \frac{n}{4} - 1$, the truth of our assertion follows as
follows. We again write the congruence (1), which their models
satisfy, in the form of an equation:
\weq{4}{\overline{U}^{(k)} - F(A_i^{(k)}) - \sum(ab)^{2k+2} W - \sum(ab)^{2k+4} W' - \cdots = 0,}
and recognize in it a relation among symbolic products whose terms
neither cancel one another nor vanish individually. In no.~\XR{43} we
showed that the image of such a relation formed from
$\varphi = (f,f)^{2k+2}$ can be expressed by symbolic products having
at least $(ab)^{2k+4}$ as a bracket factor.

Now the image of $\overline{U}^{(k)}$ is the form $\overline{V}^{(k)}$,
and that of $F(A_i^{(k)})$ is the function $F(B_i^{(k)})$. Let the
forms $B_i^{(k)}$, which can be constructed in different ways on
the model $A_i^{(k)}$, be chosen in such a way that the images of the
third term $\sum(ab)^{2k+2} W$, and of the subsequent terms as
well, take the form
\weq{5}{\sum(ab)^{2k+2}(aa_1)^{2k+2}\overline{W},\ \text{etc.};}
this is always possible because, just as the third term in (4)
must arise by at least $(2k+2)$ convolutions from
$f^\varrho = a_x^n b_x^n c_x^n \cdots r_x^n$, its image must arise
by at least $(2k+2)$ convolutions from the following power:\footnote{Translator's
note: A continuation is missing on the right. The product should
continue through \ensuremath{\varrho} copies, each with its own
pair of symbols. As printed, only the first two copies are shown.}
\[
\varphi^\varrho = (ab)^{2k+2} a_x^{n-2k-2} b_x^{n-2k-2} \cdot (a_1 b_1)^{2k+2} a_{1x}^{n-2k-2} b_{1x}^{n-2k-2}
\]
But all symbolic products such as occur in the sum (5) can be
expressed by other products having at least the factor $(ab)^{2k+4}$,
as we showed in detail in no.~\XR{98}. Thus for $k \leqq \frac{n}{4} - 1$
we obtain first:
\[
\FolioM{235}\begin{gathered}
\overline{V}^{(k)} - F(B_i^{(k)}) - \sum(ab)^{2k+2}(aa_1)^{2k+2}\overline{W} - \sum(ab)^{2k+4}(aa_1)^{2k+4}\overline{W}' \cdots \\
\equiv 0 \ \mathrm{mod.}\ (ab)^{2k+4},
\end{gathered}
\]
or, since from the third term on the left onward, inclusive,\footnote{Translator's note: In the preceding display the second correction term
should, in general, have the same explicit factor
\ensuremath{(ab)^{2k+2}(aa_1)^{2k+2}} as the first, with the remaining
brackets absorbed into \ensuremath{\overline{W}'}. As in (5), the
construction guarantees this factor, not the printed higher powers:
at \ensuremath{n=4k+4}, only \ensuremath{2k+2} linear factors of each
symbol in a copy of \ensuremath{\varphi} are available for convolution.}
all the products have the same modulus $(ab)^{2k+4}$ as a factor:
\[
\overline{V}^{(k)} \equiv F(B_i^{(k)}) \ \mathrm{mod.}\ (ab)^{2k+4},\ (ab)^{2k+6}\ \text{etc.}
\]

\Art{208}{208}{208. Recapitulation}\textit{Recapitulation.} We have thus arranged the totality
of the covariants of $f$ in two ways: first into systems $(A^{(k)})$,
relatively complete modulo $(ab)^{2k+2}$, $(ab)^{2k+4}$, etc.; then
into systems $(B^{(k)})$, which contain the \gesperrt{same number} of forms as
the corresponding model $(A^{(k)})$, which are furthermore relatively
complete modulo $(ab)^{2k+4}$, $(ab)^{2k+6} \ldots$ etc., and which,
finally, each contain at least \gesperrt{one} form having the lowest modulus
$(ab)^{2k+2}$ of the model system $A^{(k)}$ as a factor. For
$(B^{(k)})$ always has the corresponding form $\varphi = (f,f)^{2k+2}$
as its original form. Each pair of systems $(A^{(k)})$ and $(B^{(k)})$
is therefore precisely of the kind assumed in the fourth theorem
of no.~\XR{204}, and by transvecting them we consequently obtain a
relatively complete system of covariants of $f$ whose lowest modulus
is $(ab)^{2k+4}$, i.e. the system $(A^{(k+1)})$ of the form $f$.
In this lies the principal step in the proof of the theorem stated
at the head of this section.

\Art{209}{209}{209. Proof of the finiteness of the system of forms}\textit{Proof of the finiteness of the system of forms.} Now that
we have seen how, with the aid of the auxiliary systems $(B^{(k)})$,
one obtains from a system $(A^{(k)})$ the next higher system
$(A^{(k+1)})$ by transvection, it remains only to establish the
finiteness of the individual relatively complete systems $(A^{(k)})$.
From this the finiteness of the system $(A^{(g)})$, i.e. the
complete system of $f$, follows of itself. Now the system $(A^{(0)})$ consists of the
form $f$ alone, and consequently the image system $(B^{(0)})$ of
$\varphi = (ab)^2 a_x^{n-2} b_x^{n-2}$ alone. Their transvectants
give the system $(A^{(1)})$, which is therefore finite, since the
systems $(A^{(0)})$ and $(B^{(0)})$ were finite. On the model
$(A^{(1)})$ we form $(B^{(1)})$; it contains the same finite number
of forms as $(A^{(1)})$, and by transvecting the two we obtain the
finite system $(A^{(2)})$, etc., etc. In this way we finally reach
the complete system $(A^{(g)})$, which we now see must indeed
be finite. To be sure, in this system $(A^{(g)})$ there will
in general still occur many superfluous forms, i.e. forms that can
be expressed rationally and integrally in terms of the others in
the system. To recognize them remains one of the principal problems
in actually constructing the system. If a
\Folio{236}form $f = a_x^n$ is such that $(f,f)^{2k+2+2\varrho}$ vanishes
identically for $\varrho = 1, 2, \ldots$, the system $(A^{(k+1)})$
of course already constitutes the complete system of $f$.
(See the systems of the regular solids in \S~19).\GNote{In volume 100 of Crelle's Journal, Mr. \gesperrt{Mertens}
has recently also given a proof of the finiteness of the form
system. Assuming that the system $S$ of the form $p = a_x^n$ is finite,
he first constructs the simultaneous system of $p$ and a linear
form $\alpha_{1x}$. With the aid of Diophantine equations he shows
that this system contains a \gesperrt{finite} number of forms $B$ which are of the \gesperrt{same} degree in the coefficients of $p$ and of $\alpha_1$.
He now identifies the form $f = A_x^{n+1}$ with
$p \cdot \alpha_1 = p_x^n \cdot \alpha_{1x}$, by regarding $\alpha_1$
as one of the linear factors and $p_x^n$ as the product
$\alpha_{2x}\alpha_{3x}\cdots\alpha_{n+1,x}$ of the remaining linear
factors of $f$.}

\SecMark{The system of forms of the quintic}\GSec{22}{The system of forms of the quintic.}

\Art{210}{210}{210. Construction of the systems (A\^{}(k)) and (B\^{}(k))}\textit{Construction of the systems $(A^{(k)})$ and $(B^{(k)})$.}
We shall now illustrate the theory just developed by constructing
the system of forms of a form of the fifth order. The system of forms
$A^{(0)}$ is represented by the form
\GTag{$(A^{(0)})$}{f = a_x^5;}
the system of forms $(B^{(0)})$ by the form
\GTag{$(B^{(0)})$}{\varphi = (ab)^2 a_x^3 b_x^3 = (f,f)^2.}

Transvecting the two systems gives the system $(A^{(1)})$. The forms
of this system are therefore contained in the expression
\[
U = \left(f^\alpha,\ ((f,f)^2)^\beta\right)^\lambda.
\]

The first task is to discard those transvectants which contain
decomposable or reducible terms. To these belong, in the first
place, all those for which $\lambda > 1$, whatever values
$\alpha > 0$, $\beta > 0$ may have. For these transvectants contain
terms with the bracket factors $(ab)^2 (ac)^2$. But such symbolic
products are already (by no.~\XR{98}) $\equiv 0\ \mathrm{mod.}\ (ab)^4$.

$\lambda$ can therefore have only the value 1; in this case, in
turn, neither $\alpha$ nor $\beta$ may be greater than 1, since
$f$ and $\varphi$ alone already supply the factor of the first
kind needed for a \gesperrt{single} convolution, while the remaining factors
$f$ and $\varphi$ would enter the term obtained by convolution
only as multipliers and thereby make it a decomposable term.

The only new form that arises, then, by transvecting the systems
$(A^{(0)})$ and $(B^{(0)})$ is the form
\[
\FolioM{237}t = (f,\, (f,f)^2) = (ab)^2(ca)\, a_x^2 b_x^3 c_x^4
\]
and the system $(A^{(1)})$ thus consists of the three forms
\[
f,\ (f,f)^2,\ (f,\,(f,f)^2).
\]

This held already for forms of the third and fourth orders, and still holds for forms of higher order. For the regular solids the
system $(A^{(1)})$ is, apart from one invariant, the complete system.

On this model one would now construct, from the form
\[
i = (ab)^4 a_x b_x = (f,f)^4
\]
the system $(B^{(1)}) \equiv 0\ \mathrm{mod.}\  (ab)^5$. Since, however, $i$
is already a form of the second order, one must take as a model
the system of a form $f = a_x^2$, which consists only of the forms
$a_x^2$ and $(ab)^2$. Accordingly $(B^{(1)})$ contains the two forms
\GTag{$(B^{(1)})$}{i,\ (i,i)^2 = (ab)^4(cd)^4(ac)(bd) = A.}

This system is $\equiv 0\ \mathrm{mod.}\  (ab)^5$. By transvecting it with
$(A^{(1)})$ one thus obtains the complete system $(A^{(2)})$ of the
form $f = a_x^5$.

\Art{211}{211}{211. Transvection of the systems (A\^{}(1)) and (B\^{}(1))}\textit{Transvection of the systems $(A^{(1)})$ and $(B^{(1)})$.}
Our next task is once again to discard from the transvectants
$(U,V)^\lambda$ those which contain decomposable terms. To this
end we first examine the transvectants of individual forms from
the two systems, and then those of products $U$ with products $V$.
We begin with the transvectants:
\[
(f^\mu,\, i^\varrho)^\lambda.
\]

If here $\mu = 1$, then from $\lambda = 1$ to $\lambda = 5$ we obtain
transvectants without decomposable terms, namely the forms
\[
(f,i),\ (f,i)^2,\ (f,i^2)^3,\ (f,i^2)^4,\ (f,i^3)^5,
\]
as one easily sees by convolving the product
\[
f \cdot i^\varrho
\]
respectively 1, 2, 3, 4, and 5 times in all possible ways.

On convolving the product
\[
f^2 \cdot i^3 = c_x^5 \cdot d_x^5 \cdot (ab)^4 a_x b_x \cdot (a_1 b_1)^4 a_{1x} b_{1x} \cdot (a_2 b_2)^4 a_{2x} b_{2x}
\]
six times, on the other hand, decomposable terms arise; for example,
if one convolves the first four factors $c_x$ with the four factors
$a_x b_x a_{1x} b_{1x}$, and two factors $d_x$ with $a_{2x} b_{2x}$.
The term of the transvectant $(f^2, i^3)^6$ thus obtained is nothing
other than the product of two terms of lower transvectants, namely
of the transvectants
\[
(f, i^2)^4 \ \text{and}\ (f, i)^2.
\]

\Folio{238}In just the same way one shows that the transvectants
\[
(f^2, i^4)^7,\ (f^2, i^4)^8,\ (f^2, i^5)^9
\]
contain decomposable terms. The transvectant
\[
(f^2, i^5)^{10},
\]
on the other hand, yields no decomposable terms, as one again readily
sees by the process of convolution; it is an invariant of degree 12
in the coefficients of $f$.

If one now convolves further powers of $i$ with $f^3, f^4, \ldots$
etc., one sees that terms having this invariant as a factor can
always be formed in this way. We therefore obtain no further new
forms from this source.

\textit{The transvectants $(\varphi^\mu, i^\varrho)^\lambda$.}
Non-decomposable terms occur in the transvectants:
\[
(\varphi, i),\ (\varphi, i)^2,\ (\varphi, i^2)^3,\ (\varphi, i^2)^4,\ (\varphi, i^3)^5,\ (\varphi, i^3)^6,
\]
as one again sees directly from the corresponding convolutions.
Here the last transvectant gives an invariant of degree 8 in the
coefficients of $f$.

In all further transvectants of powers of the form $\varphi$ with
powers of $i$, one can always obtain by convolution terms having
this invariant as a factor, and the series of forms that could
arise here is thus likewise exhausted.

\textit{The transvectants $(t^\mu, i^\varrho)^\lambda$.} Here all \gesperrt{odd} transvectants of $t$ with $i, i^2, i^3, i^4, i^5$, with the exception
of the ninth transvectant, always contain reducible terms.

For if we write, for a moment,\footnote{Translator's note: With
\ensuremath{t} as defined on p.~237, the relabelling
\ensuremath{(a,b,c)\mapsto(c,d,e)} gives the bracket \ensuremath{(ec)}
in this display, not \ensuremath{(ce)}. The displayed product is
therefore the negative of \ensuremath{t}; this overall sign does
not affect the reducibility argument.}
\[
i = (ab)^4 a_x b_x = i_x^2 \qquad
t = (cd)^2 (ce)\, c_x^2 d_x^3 e_x^4,
\]
then in these odd transvectants there always occurs a term with
the convolutions
\[
(ci)(ce)\, i_x c_x.
\]

This part of the term can, by the product theorem, be put into the
form:\footnote{Translator's note: In both displays the factor on
the left should be \ensuremath{(ci)(ce)\,i_x e_x}, using one of
the remaining \ensuremath{e_x} factors, and the first term in
braces should be \ensuremath{(ci)^2 e_x^2}. Indeed,
\ensuremath{(ie)c_x=(ce)i_x-(ci)e_x}; squaring and solving for the
cross term gives the corrected identity.}
\[
(ci)(ce)\, i_x c_x = \frac{1}{2} \left\{ (ci)^2 e_x + (ce)^2 i_x^2 - (ie)^2 c_x^2 \right\},
\]
and if one therefore substitutes the right-hand side for the
left-hand side in the term in question, it splits into three
decomposable terms.

\Folio{239}On the other hand, no such term occurs in the even transvectants,
because in each of them all the factors of the first kind $i_x$
are used up; and likewise none occurs in the ninth transvectant, because
here all the factors of the first kind $t_x$ are used up.

We thus obtain from the transvectants with $t_x^9$ the forms
\[
(t, i)^2,\ (t, i^2)^4,\ (t, i^3)^6,\ (t, i^4)^8,\ (t, i^5)^9.
\]

No further transvectants need be examined here, since the square
of the form $t$, which is a Jacobian, can be expressed in terms of
lower forms.

\Art{212}{212}{212. The transvectants of products of forms}\textit{The transvectants of products of forms.} It therefore
remains only to study the transvectants of the form $i^\varrho$
with the product of the forms
\[
f^\alpha \cdot \varphi^\beta \cdot t^\gamma
\]

But since $i$ is quadratic, its linear factors can be distributed
in convolution among at most \gesperrt{two} forms, and hence one of the
exponents may always be taken to be zero. Of the three different
products thus obtained,
\[
t^\gamma \cdot \varphi^\beta,\ \ f^\alpha \cdot \varphi^\beta,\ \ f^\alpha \cdot t^\gamma
\]
the first two may be disregarded, since each contains one form of
even and one of odd order. Thus the linear factors of $i^\varrho$
can always be distributed in convolution first among all the
factors of the first kind of $\varphi$, with the result that a power
of the invariant $(\varphi, i^3)^6$ occurs as a factor.

It remains, then, to study only the transvectants
\[
(f^\alpha \cdot t^\gamma,\, i^\varrho)^\lambda
\]
Here $2\varrho$ as well as $\lambda$ must exceed the order 9 of $t$,
for otherwise decomposable terms occur in the transvectant from the
outset, namely the transvectants of $t$ with $i^\varrho$ already
included in the system.

Let us first put $\alpha = \gamma = 1$. The transvectants
\[
(f \cdot t, i^5)^{10},\ (f \cdot t, i^6)^{11},\ (f \cdot t, i^6)^{12},\ (f \cdot t, i^7)^{13}
\]
contain terms which decompose into products of terms belonging to
transvectants already considered. To give but one example: the
transvectant $(f \cdot t, i^6)^{11}$ contains a term in which the
six factors of the first kind of $i^3$ are convolved with six
factors of $t$, while of the remaining six factors five are
convolved with $f$. This term is therefore a product of two terms,
\Folio{240}which belong to the transvectants\footnote{Translator's note: The
second transvectant should be \ensuremath{(f, i^3)^5}. The remaining
six factors come from \ensuremath{i^3}, and five of them are
convolved with \ensuremath{f}. The form \ensuremath{i^2} has order
four and cannot enter a fifth transvectant.}
\[
(t, i^3)^6,\ \text{respectively}\ (f, i^2)^5
\]

The transvectant
\[
(f \cdot t, i^7)^{14}
\]
on the other hand, gives a new invariant, which we shall denote
by $R$. Transvectants of higher powers of $f$ and $t$ need not
be considered, for every such transvectant always contains terms
having $R$ as a factor.

\Art{213}{213}{213. Survey of the complete system of forms of f = ax\^{}5}\textit{Survey of the complete system of forms of $f = a_x^5$.}
We have thus constructed the whole system of forms of the form of
the fifth order. It consists of the 23 forms:
\[
\begin{aligned}
1) &\quad f,\ \varphi = (f,f)^2,\ t = (f,\,(f,f)^2),\ i = (f,f)^4,\ A = (i,i)^2 \\
2) &\quad (f,i)^1,\ (f,i)^2,\ (f,i^2)^3,\ (f,i^2)^4,\ (f,i^3)^5 \\
3) &\quad (\varphi,i)^1,\ (\varphi,i)^2,\ (\varphi,i^2)^3,\ (\varphi,i^2)^4,\ (\varphi,i^3)^5,\ (\varphi,i^3)^6 \\
4) &\quad (t,i)^2,\ (t,i^2)^4,\ (t,i^3)^6,\ (t,i^4)^8,\ (t,i^5)^9 \\
5) &\quad (f^2,i^5)^{10},\ (f \cdot t, i^7)^{14}.
\end{aligned}
\]

It has not, to be sure, yet been shown that none of these forms
can be expressed rationally and integrally in terms of the others;
but one may assume that this system is not reducible any further,
since no investigation hitherto made on this point has brought
a contrary result to light.

Among these 23 forms are three fundamental invariants, namely:
\[
(i,i)^2,\ (\varphi, i^3)^6,\ (f^2, i^5)^{10},
\]
of the fourth, eighth, and twelfth degrees, respectively, in the
coefficients. To these is added the invariant
\[
(f \cdot t, i^7)^{14}.
\]

It is of degree 18 in the coefficients and has the property of
changing sign under the transformation
\[
x_1 = y_1,\quad x_2 = -y_2,
\]
whose modulus is $\Delta = -1$. For the symbolic product
\[
\bigl(f \cdot (f,\,(f,f)^2),\, i^7\bigr)^{14}
\]
contains 90 letters, 70 coming from $i^7$ and four groups of five
from $f$. They are accordingly distributed among 45 bracket
factors, and since each such bracket factor changes sign under
this transformation, the whole form changes sign, i.e. it is a
``skew invariant'' (see no.~\XR{8}).

\NextFolio{241}\Art{214}{214}{214. Inherited forms}\textit{Inherited forms.} We have already encountered the forms $(f, f)^2$, $(f, (f, f)^2)$,
$(f, f)^4$, which occur in this system, in the system of the form of
the fourth order as well. The question is whether the covariants of
the form of the fifth order also include a covariant
\weq{1}{j = (ab)^2 (ac)^2 (bc)^2 a_x b_x c_x}
corresponding to the invariant
\weq{2}{j = (ab)^2 (ac)^2 (bc)^2}
of the form of the fourth order. If we recall that the invariant $j$ had the non-symbolic form:
\weq{3}{j = 6 \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 \\ \bar a_1 & \bar a_2 & \bar a_3 \\ \bar a_2 & \bar a_3 & \bar a_4 \end{vmatrix},}
we can now form the analogous determinant for the form of the fifth
order:
\weq{4}{j = 6 \begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 & \bar a_3 \\ \bar a_1 & \bar a_2 & \bar a_3 & \bar a_4 \\ \bar a_2 & \bar a_3 & \bar a_4 & \bar a_5 \\ -x_2^3 & x_1 x_2^2 & -x_1^2 x_2 & x_1^3 \end{vmatrix}.}
If one substitutes the symbolic coefficients for the actual coefficients
in this determinant, one obtains the symbolic product (1) from the
determinant (4), in the same way as we previously transformed the
determinant (3) into (2).

This covariant $j$, however, does not occur \gesperrt{directly} in the system,
and the next question is how it is related to the system. For this
purpose we shall transform it in such a way that it acquires the
factor $(ac)^4$, which is always possible by no.~\XR{98}. We have:
\[ a_x (bc) = b_x (ac) - c_x (ab), \]
hence
\[ j = (ab)^2 (ac)^3 (bc) b_x^2 c_x - (ab)^3 (ac)^2 (bc) b_x c_x^2. \]
If one interchanges $b$ and $c$ in the second term, one obtains:
\[ j = 2 (ab)^2 (ac)^3 (bc) b_x^2 c_x. \]
If we now interchange $a$ and $c$ in this expression and take half
the sum of the resulting expressions, we finally obtain
\[ j = -(ac)^4 (ab) (cb) b_x^3. \]
The symbolic product on the right, however, is obtained as the
transvectant
\[ ((ac)^4 a_x c_x, b_x^5)^2 = (i, f)^2, \]
\Folio{242}i.e. apart from the factor $-1$, $j$ is nothing other than the
transvectant $(f, i)^2$ already included in the system.

We thus recognize the remarkable fact that all the forms
\weq{1}{f, \ \Delta, \ t, \ i, \ j}
of the complete system of order four have corresponding forms in the
system of $f = a_x^5$, the correspondence being established by the
characteristic bracket factors common to each such pair of forms.
We call these forms
\weq{2}{f, \ (f, f), \ (f, (f, f)^2), \ (f, f)^4, \ -(f, i)^2}
\gesperrt{inherited} forms.\footnote{Translator's note: In (2), read
\ensuremath{(f,f)^2} for \ensuremath{(f,f)}. It is the second transvectant
that carries the inherited bracket factor \ensuremath{(ab)^2}; the
first transvectant of a form with itself vanishes.}
They arise from the system (1) simply by multiplying its forms by one
factor of the first kind for each symbol. This remarkable fact,
however, does not recur later; the system of the form of the fifth
order cannot be carried over in this way into the system of the form
of the sixth order.

\Art{215}{215}{215. Second definition of the form j}\textit{Second definition of the form $j$.} We may mention here a
property of the form $j$ that serves to define it. If one forms the
transvectants of $f$ with $j$, one finds that the third transvectant
$(f, j)^3$ vanishes identically. For we have:
\[ (f, j)^3 = -(ab)^3 (bi)^2 a_x^2. \]
If one substitutes here
\[ a_x (bi) = b_x (ai) - i_x (ab), \]
one obtains:
\[ -(ab)^3 (bi) (ai) a_x b_x + (ab)^4 (bi) a_x i_x = (f, j)^3. \]
Both terms on the left vanish: the first because it merely changes
sign when $a$ and $b$ are interchanged; the second because it is
nothing other than the first transvectant of the quadratic form
$i = (ab)^4 a_x b_x$ with itself. Thus we indeed have:
\[ (f, j)^3 = 0. \]
This property, however, characterizes $j$ completely, i.e. if $\psi$
is any cubic form such that
\[ (f, \psi)^3 = 0, \]
then one always has:
\[ \psi = j, \]
up to a constant factor.

For if
\[ (f, \psi)^3 = a_x^2 (a\psi)^3 = a_x^2 (a_1 \psi_2 - \psi_1 a_2)^3 = 0 \]
\Folio{243}then the coefficients of the terms in $x$ must vanish separately,
i.e. the following equations hold:
\[
\begin{aligned}
a_1^2 (a_1 \psi_2 - \psi_1 a_2)^3 &= \bar a_0\, \bar \psi_3 - 3 \bar a_1\, \bar \psi_2 + 3 \bar a_2\, \bar \psi_1 - \bar a_3\, \bar \psi_0 = 0 \\
a_1 a_2 (a_1 \psi_2 - \psi_1 a_2)^3 &= \bar a_1\, \bar \psi_3 - 3 \bar a_2\, \bar \psi_2 + 3 \bar a_3\, \bar \psi_1 - \bar a_4\, \bar \psi_0 = 0 \\
a_2^2 (a_1 \psi_2 - \psi_1 a_2)^3 &= \bar a_2\, \bar \psi_3 - 3 \bar a_3\, \bar \psi_2 + 3 \bar a_4\, \bar \psi_1 - \bar a_5\, \bar \psi_0 = 0.
\end{aligned}
\]
If one determines from these equations
the ratios of the $\psi_i$ and substitutes their values in
\[ \psi = \bar \psi_0 x_1^3 + 3 \bar \psi_1 x_1^2 x_2 + 3 \bar \psi_2 x_1 x_2^2 + \bar \psi_3 x_2^3 \]
one obtains precisely the covariant $j$.

\textit{Remark.} All forms that contain the factor $(aj)^3$ vanish
identically, for they may be regarded as arising by transvection with
$(f, j)^3 = (aj)^3 a_x^2$
The bracket factor $(aj)^3$ is therefore a \gesperrt{reducent}.

\Art{216}{216}{216. Replacement of the forms of the system by one of their terms}\textit{Replacement of the forms of the system by one of their terms.}
While the inherited forms already have a simple symbolic expression
suitable for the subsequent calculations, most of the remaining forms
of the system are represented by an aggregate of symbolic products
that would make symbolic calculation very cumbersome. It is therefore
advisable here to use the theorem that every transvectant can be
expressed by one of its terms and lower transvectants. Disregarding the
lower transvectants as forms already known, we can insert the term in
question directly into the system of forms in place of the transvectant
itself, since it possesses all the characteristic features of the
transvectant to which it belongs. In what follows we shall in particular
replace the quadratic and linear covariants, as well as the invariants,
by one of their terms, insofar as the transvectants in question are not
already represented by a single symbolic product.

\Art{217}{217}{217. The three quadratic covariants}\textit{The three quadratic covariants.} As the first quadratic
covariant we obtained:
\[ i = i_x^2 = (ab)^4 a_x b_x. \]
The Hessian $\tau$ of the cubic covariant $j$ supplies a second:
\[ \tau = \tau_x^2 = (j j_1)^2 j_x j_{1x}. \]
This form $\tau$ can also be represented in another way. We have:
\weq{1}{(f, (j, i))^3 = (a_x^5, (ji) j_x^2 i_x)^3 = a_x^2 (aj)^2 (ai) (ji).}
\Folio{244}If, by the identity theorem, one writes
\weq{2}{a_x (ji) = -i_x (aj) + j_x (ai)}
and substitutes this value of $a_x (ji)$ in (1), one obtains, since
the first term vanishes by the reducent $(aj)^3$:
\[ (f, (ji))^3 = a_x j_x (aj)^2 (ai)^2. \]
The expression on the right may be regarded as the second transvectant of
\[ a_x^3 (ai)^2 \quad \text{with} \quad j_x^3 \]
or again, since $a_x^3 (ai)^2 = -j_x^3$, as the second transvectant
of $-j_x^3$ with $j_x^3$. Thus we have:
\[ (f, (j, i))^3 = -(j j_1)^2 j_x j_{1x} = -\tau. \]
Finally, the third quadratic covariant that we shall include in our
next investigations is the Jacobian of $i$ and $\tau$, namely
\[ \vartheta = (i, \tau) = (i \tau) i_x \tau_x. \]

The question now is how $\tau$ and $\vartheta$ are related to the
other two quadratic covariants occurring in the system,
$(\varphi, i^2)^4$ and $(\varphi, i^3)^5$.

As for the covariant $\tau$, it is readily recognized as a term of the
transvectant $(\varphi, i^2)^4$. For since $j = -(ai)^2 a_x^3$, we have
\[ \tau = (j j')^2 j_x j'_x = ((ai)^2 a_x^3, (bi')^2 b_x^3)^2 = (ab)^2 (ai)^2 (bi')^2 a_x b_x. \]
But the term on the right can be obtained by convolving the product
\[ \varphi \cdot i^2 = (ab)^2 a_x^3 b_x^3 \cdot i_x^2 \cdot i_x'^2 \]
four times, which proves the assertion.

In just the same way, $\vartheta$ is a term of the covariant $(\varphi, i^3)^5$. For
\[ (i, \tau) = (i_x''^2, (ab)^2 (ai)^2 (bi')^2 a_x b_x) = -(ab)^2 (ai)^2 (bi')^2 (ai'') b_x i_x''. \]
The expression on the right arises by five convolutions from the product
\[ (ab)^2 a_x^3 b_x^3 \cdot i_x^2 \cdot i_x'^2 \cdot i_x''^2 \]
and is therefore indeed a term of $(\varphi, i^3)^5$.

\Art{218}{218}{218. The fundamental invariants}\textit{The fundamental invariants.} We had initially obtained
three even fundamental invariants in the system, namely the forms
\[ (i, i)^2, \quad (\varphi, i^3)^6, \quad (f^2, i^5)^{10}. \]
We shall retain the first of these in what follows and denote it by
\[ A_{ii} = A = (i, i)^2. \]
In place of the second we put the second transvectant of $i$ with
$\tau$, i.e. the invariant
\[ B = (i, \tau)^2. \]
\Folio{245}It too is of the eighth degree in the coefficients, and one recognizes
it as a term of the transvectant $(\varphi,\ i^3)^6$. For we have
\[
(i,\ \tau)^2 = (i_x^{\prime\prime 2},\ (ab)^2(ai)^2(bi')^2 a_x b_x)^2 = (ab)^2(ai)^2(bi')^2(ai'')(bi''),
\]
a term that is also obtained by six convolutions from $(ab)^2 a_x^3 b_x^3 \cdot i_x^2 i_x^{\prime 2} i_x^{\prime\prime 2}$. We replace the third invariant of the system by the discriminant of $j$, or (what is the same thing) by the discriminant of $\tau$; we obtain
\[
(\tau,\ \tau)^2 = C.
\]
We shall see later how it is connected with $(f^2, i^5)^{10}$. (Cf. no.~\XR{226}.) Since $\tau$ is of the sixth degree in the coefficients of $f$, $C$ is of the twelfth degree, like $(f^2, i^5)^{10}$.

\Art{219}{219}{219. The four linear covariants}\textit{The four linear covariants.} As the simplest linear covariant in the system we had obtained:
\weq{1}{(f,\ i^2)^4 = (a_x^5,\ i_x^2 \cdot i_x^{\prime 2})^4 = (ai)^2(ai')^2 a_x.}
We shall denote it by $\alpha$ in what follows. From the factor $(ai)^2$ one sees that $\alpha$ can be regarded as the second transvectant of $j = -(ai)^2 a_x^3$ with $i$, i.e. we have:
\[
\alpha = -(ji)^2 j_x.
\]
The form $(f^3, i)^5$ occurred in the system as the second linear covariant.\footnote{Translator's note: The system's transvectant with
\ensuremath{f} first is \ensuremath{(f,i^3)^5}. For literal equality
with (2), read \ensuremath{(i^3,f)^5=-(f,i^3)^5}, as the calculation
below shows. The printed \ensuremath{(f^3,i)^5} has too few variable
factors on the quadratic side for five convolutions.} We replace it by
\weq{2}{\beta = (i,\ \alpha).}
The two forms agree, for on the one hand we have:
\[
(i,\ \alpha) = (i_x^2,\ (i'a)^2(i''a)^2 a_x) = (ia)(i'a)^2(i''a)^2 i_x
\]
and on the other hand
\[
-(f,\ i^3)^5 = (i^3,\ f)^5 = (i_x^2 i_x^{\prime 2} i_x^{\prime\prime 2},\ a_x^5)^5 = (ia)(i'a)^2(i''a)^2 i_x.
\]
The third linear covariant $\gamma$ is supplied by the transvectant
\[
(t,\ i^4)^8 = ((ab)^2(ca)\,a_x^2 b_x^3 c_x^4,\ i_{1x}^2 i_{2x}^2 i_{3x}^2 i_{4x}^2)^8
\]
From it we take the term:\footnote{Translator's note: The indicated
convolution of the displayed \ensuremath{t} retains \ensuremath{(ca)}.
Read \ensuremath{(ca)} for \ensuremath{(ac)} if the product is to be
the term itself. The printed \ensuremath{\gamma} is its negative
and has the sign used in (3).}
\[
\gamma = (ab)^2(ac)(ai_1)^2(bi_2)^2 b_x (ci_3)^2(ci_4)^2.
\]
If we introduce on the right the symbol $\alpha_x = (ci_3)^2(ci_4)^2 c_x$, $\gamma$ becomes
\[
\gamma = (ab)^2(a\alpha)(ai_1)^2(bi_2)^2 b_x.
\]
But the symbolic product on the right is nothing other than the first transvectant of
\[
\tau = (jj')^2 j_x j'_x = (ab)^2(ai)^2(bi')^2 a_x b_x
\]
with $\alpha_x$;
\Folio{246}we can therefore represent the linear covariant $\gamma$ by
\weq{3}{\gamma = (\tau,\ \alpha).}
As for the fourth linear covariant $(t, i^5)^9$ occurring in the system, we first replace it by its term:
\[
(ab)^2(ac)(ia)^2(i_1b)^2(i_2c)^2(i_3c)^2(i_4b)\,i_{4x} = G.
\]
By virtue of the identity $(ac)i_{4x} = (i_4c)a_x - (i_4a)c_x$, this becomes:
\[
\begin{aligned}
G &= (ab)^2(ia)^2(i_1b)^2(i_2c)^2(i_3c)^2(i_4c)(i_4b)\,a_x \\
  &\quad - (ab)^2(ia)^2(i_1b)^2(i_4a)(i_4b)\cdot(i_2c)^2(i_3c)^2\,c_x = G_1 - G_2.
\end{aligned}
\]
The term $G_2$ has the factor $\alpha_x = (i_2c)^2(i_3c)^2 c_x$, while its other factor is nothing other than the invariant
\[
B = (\tau,\ i)^2 = ((ab)^2(ai)^2(bi_1)^2 a_x b_x,\ i_{4x}^2)^2.
\]
We may therefore disregard this term $G_2 = B \cdot \alpha$ as a product of known forms, and now define $G_1$ as the linear invariant $\delta$ to be introduced:
\[
\delta = (ab)^2(ia)^2(i_1b)^2(i_2c)^2(i_3c)^2(i_4c)(i_4b)\,a_x.
\]
If we observe that $(i_2c)^2(i_3c^2)(i_4c)i_{4x} = \beta_x$,\footnote{Translator's note: Read \ensuremath{(i_3c)^2} for
\ensuremath{(i_3c^2)} in the expression for \ensuremath{\beta_x}, and
\ensuremath{(ia)^2} for \ensuremath{(ia^2)} in the first line of the
next display. In both cases it is the bracket that is squared, as
in the preceding product for \ensuremath{\delta}.}
we can also represent this covariant $\delta$ (apart from the sign) by
\[
\begin{aligned}
\delta &= (ab)^2(ia^2)(i_1b)^2(b\beta)\,a_x \\
       &= ((ab)^2(ia)^2(i_1b)^2 b_x a_x,\ \beta_x) = ((jj_1)^2 j_x j_{1x},\ \beta_x),
\end{aligned}
\]
or finally by\GNoteText{In his ``Binary Forms'', Clebsch introduces the form $(\vartheta,\ \alpha)$ as the fourth linear covariant.}
\weq{4}{\delta = (\tau,\ \beta).\GMark}

\Art{220}{220}{220. The skew invariant}\textit{The skew invariant.} From the transvectant $(f\cdot t,\ i^7)^{14}$, which we recognized as a skew invariant, we select the term obtained by convolving $a_x^5$ four times with $i_1^2$, thus forming $\alpha$, then by convolving $b_x^2 c_x^3 d_x^4$ eight times with $i_2^4$, thus forming $\gamma$, and finally by convolving $\alpha \cdot \gamma$ twice with $i_3$. This term
\[
R = (i_x^2,\ \alpha_x \gamma_x)^2 = (i_x^2,\ (\tau\alpha)\tau_x \cdot \alpha_x)^2
\]
or
\weq{5}{R = (i\tau)(\tau\alpha)(i\alpha)}
we introduce into the system as the skew invariant in place of $(f\cdot t,\ i^7)^{14}$.

We can also obtain the symbolic product (5) by transvection in several ways; thus we have
\weq{6}{\begin{aligned}
(i\tau)(\tau\alpha)(i\alpha) &= -((\tau\alpha)\tau_x,\ (i\alpha)i_x) = -(\gamma,\ \beta) = (\beta\gamma)\\
&= -(\tau\alpha)(\tau\beta)
\end{aligned}}
\Folio{247}or
\weq{7}{(i\tau)(\tau\alpha)(i\alpha) = ((i\alpha)(i\tau)\tau_x,\ \alpha_x) = -(\delta,\ \alpha) = (\alpha\delta)}
or
\weq{8}{(i\tau)(\tau\alpha)(i\alpha) = ((i\tau)i_x\tau_x,\ \alpha_x^2)^2 = (\vartheta,\ \alpha^2)^2.}

\Art{221}{221}{221. Table of the most important forms}\textit{Table of the most important forms.} Before we pass to applications, let us collect once more the forms that we shall chiefly use in the following investigations. These are

1) the inherited forms
\[
\begin{aligned}
f &= a_x^5 \\
\varphi &= (ab)^2 a_x^3 b_x^3 \qquad t = (ab)^2(ca)\,a_x^2 b_x^3 c_x^4 \\
i &= (ab)^4 a_x b_x \qquad\ \ -j = (ai)^2 a_x^3,
\end{aligned}
\]

2) the covariants:
\[
\begin{aligned}
\tau &= (jj_1)^2 j_x j_{1x} = -(f,\ (j,\ i))^3 \\
\vartheta &= (i\tau)i_x\tau_x \\
\alpha &= (ai)^2(ai_1)^2 a_x = -(ji)^2 j_x \\
\beta &= (i\alpha)i_x \\
\gamma &= (\tau\alpha)\tau_x \\
\delta &= (\tau\beta)\tau_x,
\end{aligned}
\]

3) the invariants:
\[
\begin{aligned}
A &= (i,\ i)^2,\quad B = (i,\ \tau)^2,\quad C = (\tau,\ \tau)^2,\\
R &= (\beta\gamma) = (\alpha\delta) = (\vartheta\alpha)^2 = (i\tau)(\tau\alpha)(i\alpha) = -(\tau\alpha)(\tau\beta).
\end{aligned}
\]
To these are added

4) three auxiliary invariants
\[
\begin{aligned}
M &= (i\alpha)^2 = (\beta\alpha) \\
N &= (\tau\alpha)^2 = (\gamma\alpha) \\
P &= (\tau\beta)^2 = (\delta\beta),
\end{aligned}
\]
which are of degrees 12, 16, and 20 in the coefficients, respectively,
while $A$, $B$, $C$ have degrees 4, 8, and 12, respectively. In the
following sections we shall see how the forms $M$, $N$, $P$ are
expressed in terms of the three fundamental invariants.

\SecMark{Relations between the invariants and covariants of the quintic}\GSec{23}{Relations between the invariants and covariants of the quintic.}

\Art{222}{222}{222. The squares of the linear covariants β, γ, δ}\textit{The squares of the linear covariants $\beta$, $\gamma$, $\delta$.}
We expressed the linear covariants $\beta$, $\gamma$, $\delta$ introduced
in the preceding section as Jacobians; their squares must therefore
\Folio{248}be expressible in terms of simpler forms. Indeed, if one first squares
the identity
\[
(ii_1)\alpha_x = (\alpha i_1)i_x - (\alpha i)i_{1x}
\]
one obtains:
\[
(ii_1)^2 \cdot \alpha^2 = (\alpha i_1)^2 \cdot i + (\alpha i)^2 \cdot i_1 - 2(\alpha i_1)(\alpha i)i_{1x}i_x
\]
or:
\weq{1}{A \cdot \alpha^2 = 2M \cdot i - 2\beta^2.}
Likewise, by using the identities
\[
\begin{aligned}
(\tau\tau_1)\alpha &= (\alpha\tau_1)\tau_x - (\alpha\tau)\tau_{1x} \\
(\tau\tau_1)\beta &= (\beta\tau_1)\tau_x - (\beta\tau)\tau_{1x}
\end{aligned}
\]
one obtains the relations:
\begin{gather*}
C \cdot \alpha^2 = 2N \cdot \tau - 2\gamma^2 \tag{2}\\
C \cdot \beta^2 = 2P \cdot \tau - 2\delta^2. \tag{3}
\end{gather*}

\Art{223}{223}{223. The simultaneous invariants of the four linear covariants}\textit{The simultaneous invariants of the four linear covariants.}
The four linear forms $\alpha$, $\beta$, $\gamma$, $\delta$ further
yield six simultaneous invariants:
\[
(\beta\alpha),\quad (\gamma\alpha),\quad (\delta\beta);\quad (\delta\alpha),\quad (\delta\gamma),\quad (\gamma\beta).
\]
We have already introduced the first three as the auxiliary invariants
$M$, $N$, $P$; the forms $(\delta\alpha)$ and $(\gamma\beta)$ agree
with $-R$; thus only the form $(\delta\gamma)$ remains to be calculated.
Now:
\weq{1}{(\delta,\ \gamma) = (\tau\beta)(\tau\gamma) = ((\tau\gamma)\tau_x,\ \beta) = ((\tau_1\alpha)(\tau\tau_1)\tau_x,\ \beta).}
But by the identity theorem,
\[
(\tau_1\alpha)\tau_x - (\tau\alpha)\tau_{1x} = -(\tau\tau_1)\alpha_x.
\]
If, therefore, one interchanges $\tau$ and $\tau_1$ in (1) and takes
half the sum, one obtains:
\weq{2}{(\delta\gamma) = \left(-\tfrac{1}{2}(\tau\tau_1)^2 \alpha_x,\ \beta_x\right) = \tfrac{1}{2} M \cdot C.}
The sixth of these simultaneous invariants has thus also been reduced
to known forms. We now have to express the auxiliary invariants
$M$, $N$, $P$ used here as integral functions of the three fundamental
invariants. As for the last of these three forms, we can reduce it
directly to the other two. For if one forms the second transvectant
of relation (1) of no.~\XR{222} with $\tau$, one finds directly:
\weq{3}{P = \tfrac{1}{2}\left\{2BM - AN\right\}.}
Thus all that remains is to express $M$ and $N$ as functions of
$A$, $B$ and $C$.

\NextFolio{249}\Art{224}{224}{224. Calculation of the form N}\textit{Calculation of the form N.} The principle that guides us
in establishing relations may be stated as follows: to represent one
and the same form in two ways by transvection. Now $N$ was defined by
\weq{1}{N = (\tau\alpha)^2 = (jj_1)^2(j_1\alpha)(j\alpha).}
We need only obtain the symbolic product $(jj_1)^2(j_1\alpha)(j\alpha)$
by transvecting other forms. The symbolic factor $(j\alpha)$ leads
us to calculate the first transvectant of $j$ with $\alpha = -(ji)^2j_x$.

One obtains:
\[
\begin{aligned}
(j,\alpha) &= -j_x^2(jj_1)(j_1i)^2\\
&= -j_x(jj_1)(j_1i)\{j_{1x}(ji) - i_x(jj_1)\}\\
&= -j_xj_{1x}(jj_1)(j_1i)(ji) + j_xi_x(jj_1)^2(j_1i).
\end{aligned}
\]
The first term on the right is zero, for it merely changes sign when
$j$ and $j_1$ are interchanged. The second term, however, is nothing
other than $-\vartheta$; for we have:
\[
-\vartheta = (\tau,\,i) = \big((jj_1)^2j_xj_{1x},\,i_x^2\big) = j_xi_x(jj_1)^2(j_1i).
\]
Thus we first obtain the relation
\weq{2}{(j,\alpha) = -\vartheta.}
If one now forms the second transvectant of this equation with itself,
one obtains:
\weq{3}{(j\alpha)(j_1\alpha)(jj_1)^2 = (\vartheta,\,\vartheta)^2.}
But according to the theory of quadratic forms,
\weq{4}{2(\vartheta,\,\vartheta)^2 = A_{ii}A_{\tau\tau} - A_{i\tau}^2 = AC - B^2}
Hence, by comparing (1), (3), and (4), we obtain
\[
N = \frac{1}{2}(AC-B^2).
\]

\Art{225}{225}{225. Lemma for the calculation of M}\textit{Lemma for the calculation of M.} It remains to calculate
the form $M$; for this purpose we first prove the auxiliary relation
\[
(f,\,\tau)^2 = -\left\{\frac{2}{3}Aj + i\alpha\right\},
\]
by starting with one of the symbolic products on the right, say $Aj$,
and transforming it suitably. We have
\[
-\frac{2}{3}Aj = -\frac{2}{3}(ab)^4(ai)(bi)\cdot j_x^3.
\]
By the identity theorem we have
\[
(ab)^3j_x^3 = (aj)^3b_x^3 - 3(aj)^2(bj)b_x^2a_x + 3(aj)(bj)^2b_xa_x^2 - (bj)^3a_x^3,
\]
\Folio{250}and hence, since the first and last terms on the right vanish by the
reducent $(aj)^3$:
\[
\begin{aligned}
-\frac{2}{3}Aj &= \left\{2(ab)(aj)^2(bj)b_x^2a_x - 2(ab)(aj)(bj)^2b_xa_x^2\right\}(ai)(bi)\\
&= 2(ab)(aj)(bj)(ai)(bi)b_xa_x\{(aj)b_x - (bj)a_x\}\\
&= 2(ab)^2(aj)(bj)j_x\cdot(ai)(bi)b_xa_x.
\end{aligned}
\]
By means of the product theorem
\[
(ai)(bi)a_xb_x = \frac{1}{2}\left\{(ai)^2b_x^2 + (bi)^2a_x^2 - (ab)^2i_x^2\right\}
\]
the last symbolic product becomes
\[
\begin{aligned}
-\frac{2}{3}Aj &= (ab)^2(aj)(bj)(ai)^2b_x^2j_x\\
&\quad + (ab)^2(aj)(bj)(bi)^2a_x^2j_x - (ab)^4(aj)(bj)j_x\cdot i.
\end{aligned}
\]
The first two terms on the right represent the same form; the second
term decomposes into $(i,\,j)^2\cdot i = -\alpha\cdot i$.\footnote{Translator's note: It is the product subtracted in the
third term, not the second term, that equals
\ensuremath{(i,j)^2i=-\alpha i}. With its prefixed minus sign its
contribution is \ensuremath{+i\alpha}, as in the next line.}
Hence
\[
-\frac{2}{3}Aj = 2(ai)^2(ab)^2(aj)(bj)b_x^2j_x + i\cdot\alpha.
\]
The symbolic factor $(ai)^2$ of the first term on the right leads us,
since $(ai)^2a_x^3 = -j_x^3$, to introduce the symbol
$j_1' = -(ai)^2a_1$, $j_2' = -(ai)^2a_2$. This gives
\[
\begin{aligned}
-\frac{2}{3}Aj &= -2(j'b)^2(j'j)(bj)b_x^2j_x + i\alpha\\
&= -\{(j'b)j_x - (jb)j_x'\}(j'b)(j'j)(bj)b_x^2 + i\alpha\\
&= -(j'j)^2(j'b)(bj)b_x^3 + i\alpha\\
&= \big(f,\,(jj')^2j_xj_x'\big)^2 + i\alpha,
\end{aligned}
\]
or, since $\tau = (jj')^2j_xj_x'$:
\weq{1}{(f,\,\tau)^2 = -\left\{\frac{2}{3}Aj + i\alpha\right\}.}

\Art{226}{226}{226. Calculation of the form M}\textit{Calculation of the form M.} If one now forms the third
transvectant of this relation
\[
-3(a\tau)^2a_x^3 = 2Aj + 3i\alpha
\]
with the form
\[
(j,\,i) = (ji)j_x^2i_x,
\]
one obtains on the left:
\[
-3(a\tau)^2(ji)(aj)^2(ai) = +3(a\tau)(aj)^2(ai)\{(ai)(\tau j) + (ja)(\tau i)\},
\]
i.e., since the second term on the right vanishes by $(aj)^3a_x^2 = 0$:
\[
\begin{aligned}
&= 3(a\tau)(\tau j)(aj)^2(ai)^2 = -3(ai)^2(aj)^2(a\tau)(j\tau)\\
&= -3\big((ai)^2(aj)^2a_xj_x,\,\tau_x^2\big)^2.
\end{aligned}
\]
\Folio{251}Now $-(ai)^2a_x^3 = j$; hence this transvectant can also be written
\weq{1}{= +3\big((jj_1)^2j_xj_{1x},\,\tau\big)^2 = 3(\tau,\,\tau)^2 = 3C.}
On the right-hand side, by taking the third transvectant, we obtain: 1) the term
\weq{2}{(2Aj,\,(j,\,i))^3 = 2A\cdot(j_1i)(jj_1)^2(ji) = 2A\cdot(\tau,\,i)^2 = 2A\cdot B,}
2) the term
\[
(3i_1\cdot\alpha,\,(ji)j_x^2i_x)^3 = (ji)(i_1j)^2(\alpha i) + 2(ji)(\alpha j)(i_1j)(i_1i).
\]
The second term on the right is zero, for it changes only its sign when $i$ and $i_1$ are interchanged. The first term, however, can be represented by
\weq{3}{\begin{aligned}
(ji_1)^2(ji)(\alpha i) &= \big((ji_1)^2j_x,\,(\alpha i)i_x\big)\\
&= (-\alpha_x,\,(\alpha i)i_x)\\
&= -(\alpha i)^2 = -M.
\end{aligned}}
The relation sought is therefore
\[
3C = 2AB - M.
\]
Collecting the results obtained thus far, we have:
\begin{gather*}
(\tau\alpha)^2 = N = \frac{1}{2}(AC-B^2) \tag{4}\\
(i\alpha)^2 = M = 2AB - 3C \tag{5}\\
(\tau\beta)^2 = P = \frac{1}{4}(9AB^2 - A^2C - 12BC). \tag{6}
\end{gather*}
Equation (5) also shows that we were justified in introducing $(\tau,\,\tau)^2 = C$ in place of $(f^2,\,i^5)^{10}$.
For $(i\alpha)^2$ is the term
\[
G = \big((ai_1)^2(ai_2)^2a_x\cdot(bi_3)^2(bi_4)^2b_x,\,i_{5x}^2\big)^2
\]
of this transvectant $(f^2,\,i^5)^{10}$.

\Art{227}{227}{227. The transvectants of the quadratic forms i, τ, ϑ}\textit{The transvectants of the quadratic forms $i,\,\tau,\,\vartheta$.} A further series of relations, which we shall need later, is furnished by the mutual transvectants of the quadratic forms of the system, as well as by the transvectants of these forms with the four linear forms. They are easily determined, since the simultaneous systems of these forms of lower order are known from the earlier developments. In general, as we have already seen, it is useful to simplify the study of the systems of forms of higher order by giving particular prominence to the transvectants of the linear and quadratic forms of the system.

The three quadratic forms of the system were $i,\,\tau,\,\vartheta$.
\Folio{252}Since $\vartheta$ is the Jacobian of the first two forms, the theory of quadratic forms gives us at once the following relations (see no.~\XR{127}):
\begin{gather*}
(i,\,\vartheta) = \frac{1}{2}\left\{B\cdot i - A\cdot\tau\right\} \tag{1}\\
(\tau,\,\vartheta) = \frac{1}{2}\left\{C\cdot i - B\cdot\tau\right\} \tag{2}\\
\left.\begin{aligned}
(i,\,\vartheta)^2 &= A_{i\vartheta} = 0\\
(\tau,\,\vartheta)^2 &= A_{\tau\vartheta} = 0
\end{aligned}\right\} \tag{2a}\\
-2\vartheta^2 = A\tau^2 - 2Bi\tau + Ci^2. \tag{3}
\end{gather*}
The last of these relations gives at once the relation between the square of the skew invariant $R$ and the other fundamental invariants. For we had
\[
R = (\vartheta,\,\alpha^2)^2.
\]
Hence, on replacing $x$ by $\alpha$ in this relation, we obtain:
\weq{4}{-2R^2 = AN^2 - 2BMN + CM^2.}

\Art{228}{228}{228. The transvectants of ϑ with α, β, γ, δ}\textit{The transvectants of $\vartheta$ with $\alpha,\,\beta,\,\gamma,\,\delta$.} Of the transvectants of the quadratic forms $i,\,\tau,\,\vartheta$, I shall now determine, insofar as we have not already calculated them, those forms which arise from transvecting the form $\vartheta$ once with $\alpha,\,\beta,\,\gamma,\,\delta$. All further transvectants may be left as exercises for the reader.

To calculate $(\vartheta,\,\alpha),\,(\vartheta,\,\beta),\,(\vartheta,\,\gamma),\,(\vartheta,\,\delta)$, we simply use the series expansion already given in the discussion of quadratic forms [see no.~\XR{125} (2)]:
\[
\vartheta_x\vartheta_y = (i\tau)i_x\tau_y - \frac{B}{2}(xy) = (i\tau)i_y\tau_x - \frac{B}{2}(yx).
\]
In these equations we replace $x$ or $y$, respectively, by $\alpha,\,\beta,\,\gamma,\,\delta$ in turn, and after a simple rearrangement obtain:
\begin{gather*}
(\vartheta,\,\alpha) = (i\tau)(i\alpha)\tau_x - \frac{B}{2}\alpha = -(\tau\beta)\tau_x - \frac{B}{2}\alpha = -\delta - \frac{B}{2}\alpha \tag{1}\\
\begin{aligned}
(\vartheta,\,\beta) &= (i\tau)(i\beta)\tau_x - \frac{B}{2}\beta = (i\tau)(ii_1)(i_1\alpha)\tau_x - \frac{B}{2}\beta\\
&= \frac{A}{2}(\tau\alpha)\tau_x - \frac{B}{2}\beta = +\frac{A}{2}\gamma - \frac{B}{2}\beta
\end{aligned} \tag{2}\\
\begin{aligned}
(\vartheta,\,\gamma) &= (i\tau)(\tau\gamma)i_x + \frac{B}{2}\gamma = (i\tau)(\tau\tau_1)(\tau_1\alpha)i_x + \frac{B}{2}\gamma\\
&= -\frac{C}{2}\beta + \frac{B}{2}\gamma
\end{aligned} \tag{3}\\
\begin{aligned}
(\vartheta,\,\delta) &= (i\tau)(\tau\delta)i_x + \frac{B}{2}\delta = (i\tau)(\tau\tau_1)(\tau_1\beta)i_x + \frac{B}{2}\delta\\
&= +\frac{AC}{4}\alpha + \frac{B}{2}\delta.
\end{aligned} \tag{4}
\end{gather*}
\Folio{253}In a similar way, by using these four relations, one obtains the transvectants of $\vartheta$ with products of the linear covariants.

With this I shall close these investigations for the present. In the following section we shall calculate a further series of transvectants insofar as we need them to solve the problem posed there. In particular, at the appropriate place we shall express the transvectants of $f$ with the linear covariants $\alpha$, $\beta$, $\gamma$, $\delta$ in terms of forms of the system and their transvectants.

\SecMark{Typical representation of the quintic}\GSec{24}{\Example{83}Typical representation of the quintic.}

\Art{229}{229}{229. Concept of typical representation}\textit{Concept of typical representation.} By a typical representation of a form $f = a_x^n$ one understands in general a representation in which the coefficients are invariants and the two variables are any two covariants of the system. The new expression for $f$ is then the invariable type for all forms that arise from $f$ by linear transformation; and conversely, if two forms $f$ have the same typical form, they can always be transformed into one another by a linear transformation.

For forms of odd order, typical representation can be obtained, among other ways, in the following manner. In the general case, when $n > 3$, these forms always possess at least two \gesperrt{linear} covariants $\alpha_x$ and $\beta_x$ with a nonvanishing determinant $(\alpha\beta)$, as Clebsch (see ``Binary Forms'' \S~90, page 357) has shown, and these are used as the new variables for the typical representation.
If we raise the identity:
\[
a_x(\alpha\beta) = \alpha_x(a\beta) - \beta_x(a\alpha)
\]
to the $n^{\mathrm{th}}$ power, we obtain:
\[
a_x^n \cdot (\alpha\beta)^n = \alpha_x^n(a\beta)^n - \binom{n}{1}\alpha_x^{n-1}\beta_x(a\beta)^{n-1}(a\alpha) + \cdots \pm \beta_x^n(a\alpha)^n
\]
or:
\weq{I}{\begin{aligned}
(\alpha\beta)^n \cdot f &= (f,\ \beta^n)^n \cdot \alpha_x^n - \binom{n}{1}(f,\ \beta^{n-1}\alpha)^n \cdot \alpha_x^{n-1}\beta_x\\
&\quad + \binom{n}{2}(f,\ \beta^{n-2}\alpha^2)^n \cdot \alpha_x^{n-2}\beta_x^2 - \cdots
\end{aligned}}
Here, however, the variables are covariants and the coefficients invariants, and it remains only to replace these invariants:
\weq{II}{(f,\ \beta^n)^n,\quad (f,\ \beta^{n-1}\alpha)^n,\quad (f,\ \beta^{n-2}\alpha^2)^n \cdots (f,\ \alpha^n)^n,\quad (\alpha\beta)^n}
by the fundamental invariants of the system. One
\Folio{254}could also, as Hermite did, have used the linear factors of a quadratic covariant of the system instead of the linear forms $\alpha$ and $\beta$. This, to be sure, makes it necessary to introduce irrational quantities; but the typical coefficients are then of lower degree in the coefficients of the original form.

To obtain a typical representation of the form $f = a_x^5$, we first use the two linear covariants
\[
\alpha_x = (f,\ i^2)^4, \quad \beta_x = -(f,\ i^3)^5.
\]
We then obtain, since $(\alpha\beta) = -M = 3C - 2AB$:
\[
\begin{aligned}
(-M)^5 \cdot f &= \alpha_x^5 \cdot (f,\ \beta^5)^5 - 5\alpha_x^4\beta_x \cdot (f,\ \beta^4\alpha)^5\\
&\quad + 10\alpha_x^3\beta_x^2(f,\ \beta^3\alpha^2)^5 - \cdots - \beta_x^5(f,\ \alpha^5)^5
\end{aligned}
\]
and our task now consists in expressing the six invariants
\[
(f,\ \beta^5)^5,\quad (f,\ \beta^4\alpha)^5,\quad (f,\ \beta^3\alpha^2)^5,\quad (f,\ \beta^2\alpha^3)^5,\quad (f,\ \beta\alpha^4)^5,\quad (f,\ \alpha^5)^5
\]
in terms of the invariants $A$, $B$, $C$, $R$ of the system.

\Art{230}{230}{230. Calculation of the transvectants (f, α\^{}ϱ)\^{}ϱ}\textit{Calculation of the transvectants $(f, \alpha^{\varrho})^{\varrho}$.} To this end we must first express the five transvectants of $f$ with $\alpha$ in terms of other transvectants, a task which we shall carry out here, though not in full detail. One finds first:
\begin{gather*}
(f,\ \alpha) = 2\left((f,\ j)^2,\ i\right) \tag{I}\\
(f,\ \alpha^2)^2 = \frac{3}{2}\,\alpha\tau - Ai\alpha + \lambda j, \tag{II}
\end{gather*}
where $\lambda$ has the value $B - \frac{2}{3}A^2$. To arrive at the first equation, one replaces, in $(a\alpha)a_x^4$, the form $\alpha_x$ by its value $-(ji)^2 j_x$ and transforms the resulting symbolic product by means of the identity theorem. On the other hand, by then calculating the polar
$(f,\ j)_y^2$ and replacing $y$ in it by $i$, one arrives directly at equation (I) by another application of the same identity.

The derivation of the second relation is more involved.
One uses relation (I), just obtained, and transvects it once more with the form $\alpha$, denoting $(f,\ j)^2$ for the moment by $p_x^4$ for simplicity. This gives\footnote{Translator's note: The first term on the right should contain only one factor \ensuremath{i_x}. Transvecting \ensuremath{p_x^3 i_x} once with \ensuremath{\alpha} either replaces a \ensuremath{p_x}, leaving the original \ensuremath{i_x}, or replaces that \ensuremath{i_x} itself. The result must be cubic in the variables, as in (1).}
\[
4(f,\ \alpha^2)^2 = 6p_x^2 i_x (p\,i)(p\alpha) i_x + 2p_x^3(p\,i)(i\alpha),
\]
or, on replacing $p_x(i\alpha)$ in the second term on the right by $i_x(p\alpha) - \alpha_x(p\,i)$:
\weq{1}{4(f,\ \alpha^2)^2 = 8(p\,i)(p\alpha)p_x^2 i_x - 2(p\,i)^2 \alpha_x p_x^2.}
One must now take into account that the two terms of the polar $(f,\ j)_y^2$, already used several times, are equal, since their difference
\Folio{255}vanishes owing to the factor $(aj)^3$ that occurs in it, and hence that\footnote{Translator's note: In (3), \ensuremath{(aj)} should read \ensuremath{(aj)^2}. Polarizing \ensuremath{(aj)^2a_x^3j_x} preserves both bracket factors; it replaces only a linear factor in the variables.}
\begin{gather*}
p_x^3 p_y = (aj)^2 a_x^3 j_y \tag{2}\\
p_x^3 p_y = (aj) a_x^2 j_x a_y. \tag{3}
\end{gather*}
With the aid of these two equations, the symbol $p$ is readily eliminated again from (1), since the two terms of $p_x^2 p_y^2$ in (3) are also identically equal. One thus finds:
\weq{4}{4(f,\ \alpha^2)^2 = 8(aj)^2(ai)(j\alpha)a_x^2 i_x - 2(aj)^2(ai)^2 a_x j_x \alpha_x.}
Here the second term, including its sign, is nothing other than $+2\tau \cdot \alpha$.
The first term, however, is transformed by the substitution $i_x(aj) = j_x(ai) - a_x(j\,i)$ into
\weq{5}{8(aj)^2(ai)(j\alpha)a_x^2 i_x = 8(aj)(ai)^2(j\alpha)j_x a_x^2 - 8(aj)(ai)(j\alpha)(j\,i)a_x^3,}
where [see also no.~\XR{221} and no.~\XR{224} (2)]
\[
\begin{aligned}
(aj)(ai)^2(j\alpha)j_x a_x^2 &= \left(-(ai)^2 a_x^3,\ -(j\alpha)j_x^2\right) = (j,\ \vartheta) = \frac{\tau \cdot \alpha}{2}\\
-(aj)(ai)(j\alpha)(j\,i)a_x^3 &= \left(a_x^5,\ -(j\alpha)(j\,i)i_x j_x\right)^2 = (f,\ (\vartheta,\ i))^2.
\end{aligned}
\]
Hence\footnote{Translator's note: On the left read \ensuremath{(f,\ \alpha^2)^2} for \ensuremath{(f,\ a^2)^2}.}
\[ 4(f,\ a^2)^2 = 6\alpha\tau + 8(f,\ (\vartheta,\ i))^2.
\]
If we now introduce the value of $(\vartheta,\ i)$ calculated in no.~\XR{227} (1) and eliminate the resulting form $(f,\ \tau)^2$ by means of equation (1) of no.~\XR{225}, we indeed obtain relation (II) given above. The remaining transvectants follow directly from the two relations (I) and (II). One transvects (II) once more with $\alpha$ and finds:
\weq{III}{(f,\ \alpha^3)^3 = \alpha \cdot \gamma - \frac{2}{3}A \cdot \alpha \cdot \beta - \lambda \cdot \vartheta}
and from this, by taking further transvectants,
\begin{gather*}
(f,\ \alpha^4)^4 = \mu \cdot \alpha + \lambda \cdot \delta \tag{IV}\\
(f,\ \alpha^5)^5 = -\lambda \cdot R, \tag{V}
\end{gather*}
where $\mu$ has the value $\frac{1}{2}N - \frac{1}{3}AM + \lambda\frac{B}{2}$.

\Art{231}{231}{231. Calculation of the typical coefficients}\textit{Calculation of the typical coefficients.} The transvectants just calculated, together with the relations given in no.~\XR{222} for the squares $\beta^2$, $\gamma^2$, $\delta^2$ of the Jacobians, now enable us to express in a simple way not only the typical coefficients but, in general, all transvectants of $f$ with a product $\alpha^{\varkappa}\beta^{\lambda}\gamma^{\mu}\delta^{\nu}$, $\varkappa + \lambda + \mu + \nu = 5$, in terms of the invariants of the system. In particular, we have\footnote{Translator's note: In the explanation of the value of \ensuremath{(f,\alpha^3\beta^2)^5}, read \ensuremath{-(j,\alpha^3)^3} for \ensuremath{-(j,\alpha)^3}. The third transvectant here requires the cube of the linear form, as in no.~\XR{232}, item 1. In the last line for \ensuremath{(f,\beta^5)^5}, the term \ensuremath{AM(\frac{A}{2}N-\frac{B}{2}M)} should have a minus sign: the preceding line multiplies \ensuremath{(f,\beta\alpha^2 i)^5} by \ensuremath{-AM}, and the value of this transvectant was computed just above.}:
\[
\FolioM{256}\begin{aligned}
(f,\ \alpha^5)^5 &= -\lambda \cdot R\\
(f,\ \alpha^4\beta)^5 &= \left((f,\ \alpha^4)^4,\ \beta\right) = -\mu \cdot M + \lambda P\\
(f,\ \alpha^3\beta^2)^5 &= \left((f,\ \alpha^3)^3,\ \beta^2\right)^2 = (f,\ \alpha^3 \cdot i)^5 M - (f,\ \alpha^5)^5 \frac{A}{2}\\
&= +R\left(M + \frac{\lambda}{2}A\right), \quad \text{[since: } (f,i)^2 = -j,\ -(j,\alpha)^3 = (\vartheta,\alpha^2)^2 = R\text{]}\\
(f,\ \alpha^2\beta^3)^5 &= \left((f,\ \alpha^2)^2,\ \beta\left(Mi - \frac{A\alpha^2}{2}\right)\right)^3\\
&= (f,\ \alpha^2\beta i)^5 M - (f,\ \alpha^4\beta)^5 \frac{A}{2}, \quad \text{[since: } (-j,\alpha^2\beta)^3 = (\vartheta,\alpha\beta)^2\text{]}\\
&= M\left(\frac{A}{2}N - \frac{B}{2}M\right) - \frac{A}{2}(\lambda P - \mu M), \quad \text{[see no.~\XR{228} (1)]}\\
(f,\ \alpha \cdot \beta^4)^5 &= -AMR - \frac{A^2}{4} \cdot \lambda \cdot R\\
(f,\ \beta^5)^5 &= (f,\ \beta i^2)^5 M^2 - (f,\ \beta\alpha^2 i)^5 A \cdot M + (f,\ \beta\alpha^4)^5 \frac{A^2}{4}, \quad [-(j,i)^2 = \alpha]\\
&= -M^3 + AM\left(\frac{A}{2}N - \frac{B}{2}M\right) + \frac{A^2}{4}(\lambda P - \mu M).
\end{aligned}
\]

\Art{232}{232}{232. Typical representation of the covariant j}\textit{Typical representation of the covariant $j$.} Before pursuing further the typical representations of the form $f$, we shall give such a representation for the covariant $j$ as well, using for this purpose the linear covariants $\alpha$ and $\delta$. By the binomial theorem one obtains\footnote{Translator's note: In the third term on the right, \ensuremath{\alpha_x\delta_x} should be \ensuremath{\alpha_x\delta_x^2}. The term comes from the product of one copy of \ensuremath{(j\delta)\alpha_x} and two copies of \ensuremath{-(j\alpha)\delta_x}.}:
\[
(\alpha\delta)^3 j_x^3 = (j\delta)^3 \alpha_x^3 - 3(j\delta)^2(j\alpha)\alpha_x^2\delta_x + 3(j\delta)(j\alpha)^2\alpha_x\delta_x - (j\alpha)^3\delta_x^3.
\]
Here we have:
\begin{gather*}
(j\alpha)^3 = ((j,\alpha),\alpha^2)^2 = (-\vartheta,\alpha^2)^2 = -R \quad \text{(see no.~\XR{224} (2) and no.~\XR{220} (8)),} \tag*{1)}\\
\begin{aligned}
(j,\alpha^2\delta)^3 &= ((j,\alpha),\alpha\delta)^2 = (-\vartheta,\alpha\delta)^2 = (-(\vartheta,\alpha),\delta)\\
&= \left(\delta + \frac{B}{2}\alpha,\ \delta\right) = +\frac{B}{2} \cdot R \quad \text{(see no.~\XR{228} (1)),}
\end{aligned} \tag*{2)}\\
\begin{aligned}
(j,\alpha\delta^2)^3 &= (-\vartheta,\delta^2)^2 = \left(-\vartheta,\ P\tau - C \cdot \frac{\beta^2}{2}\right)^2 \quad \text{(see no.~\XR{222} (3)),}\\
&= -P \cdot (\vartheta,\tau)^2 + \frac{C}{2}(\vartheta,\beta^2)^2,
\end{aligned} \tag*{3)}
\end{gather*}
or, since by no.~\XR{227} (2a) the form $(\vartheta,\tau)^2 = 0$, we obtain:
\begin{gather*}
(j,\ \alpha\delta^2)^3 = \frac{C}{2}\left((\vartheta,\beta),\beta\right) = \frac{C}{2}\left(\frac{A}{2}\gamma - \frac{B}{2}\beta,\ \beta\right) = -\frac{CA}{4}R,\\
(j,\delta^3)^3 = \left(j,\ \delta\left(P\tau - \frac{C}{2}\beta^2\right)\right)^3 = P \cdot (j,\delta\tau)^3 - \frac{C}{2}(j,\delta\beta^2)^3, \tag*{4)}
\end{gather*}
or, since $(j,\tau)^2$ vanishes by the theory of cubic forms:
\[
(j,\ \delta^3)^3 = -\frac{C}{2}\left(j,\ \delta\left(Mi - \frac{A\alpha^2}{2}\right)\right)^3 = +\frac{CR}{2}\left(M + \frac{AB}{4}\right).
\]

\Folio{257}Since $(\alpha\delta) = +R$, the typical representation of $j$ therefore becomes, after division by $R$,
\weq{I}{
R^2\cdot j = \delta^3 + \frac{3B}{2}\cdot\delta^2\alpha + \frac34\,AC\cdot\delta\alpha^2 + \frac{C}{2}\left(M+\frac{AB}{4}\right)\cdot\alpha^3.
}

If we suppose that the cubic form $j$, when set equal to zero, has three distinct roots $m_1\,m_2\,m_3$, as will indeed be the case in general, since otherwise the invariant $C = (\tau,\tau)^2$ of the system would vanish, we can write:
\weq{II}{
R^2\cdot j = (\delta - m_1\alpha)(\delta - m_2\alpha)(\delta - m_3\alpha).
}

\Art{233}{233}{233. Representation of the form f by three fifth powers}\textit{Representation of the form $f$ by three fifth powers.} One of the most important typical representations of the form $f$ is the typical representation by fifth powers. The fact that
\weq{1}{
(f,\,j)^3 = 0,
}
shows that it is always possible to bring $f$ into the form
\[
f = k_1\,p_x^5 + k_2\,q_x^5 + k_3\,r_x^5
\]
where $p_x$, $q_x$, $r_x$ are the three linear factors of the cubic form $j$, assumed to be distinct. For by the laws of transvection (see no.~\XR{38}) we always have:
\[
(k_1p_x^5 + k_2q_x^5 + k_3r_x^5,\ p_xq_xr_x)^3 = 0,
\]
and this equation is precisely the defining equation of the covariant $j = p_xq_xr_x$ (see no.~\XR{215}).

If we take $j$ in the typical representation (II) as our starting point, then
\[
\begin{aligned}
p &= \delta - m_1\alpha\\
q &= \delta - m_2\alpha\\
r &= \delta - m_3\alpha,
\end{aligned}
\]
and accordingly the typical form of $f$ is
\weq{2}{
f = k_1(\delta - m_1\alpha)^5 + k_2(\delta - m_2\alpha)^5 + k_3(\delta - m_3\alpha)^5.
}

The constants $k_1\,k_2\,k_3$ can be calculated in the following way.

We take the fifth transvectant of equation (2) with $\alpha^5$, $\alpha^4\delta$, and $\alpha^3\delta^2$, respectively, and obtain\footnote{Translator's note: The third line of (3) should have \ensuremath{m_3^2}, not \ensuremath{m_3^3}; the prefactors 5 and 10 in the second and third lines should also be omitted. For \ensuremath{p_i=\delta-m_i\alpha}, one has \ensuremath{(p_i\alpha)=-R} and \ensuremath{(p_i\delta)=-m_iR}. The normalized fifth transvectant with \ensuremath{\alpha^{5-s}\delta^s} thus gives \ensuremath{-R^5\sum_{i=1}^3 k_i m_i^s} for \ensuremath{s=0,1,2}, without binomial multipliers.}:
\weq{3}{
\left.
\begin{aligned}
(f,\ \alpha^5)^5 &= -\ (k_1 + k_2 + k_3)\ R^5\\
(f,\ \alpha^4\delta)^5 &= -\ 5(k_1m_1 + k_2m_2 + k_3m_3)\ R^5\\
(f,\ \alpha^3\delta^2)^5 &= -\ 10(k_1m_1^2 + k_2m_2^2 + k_3m_3^3)\ R^5
\end{aligned}
\right\}.
}

The values of the left-hand sides of these three equations follow immediately from equations (III), (IV), (V) of no.~\XR{230}, and since the determinant of this system (3) of linear equations does not
\Folio{258}vanish (because $(\tau_1\tau)^2 \gtrless 0$), the three constants $k_1$, $k_2$, $k_3$ can be determined uniquely from it.

\Art{234}{234}{234. Typical representation of f when C = 0}\textit{Typical representation of $f$ when $C = 0$.} If, however, the three roots obtained by setting the covariant $j = 0$ are not distinct, but two of them are equal, representation by fifth powers alone is no longer possible. Nevertheless, the typical representation of $f$ based on the linear factors of $j$ still gives a very simple result, as one may see at once. For in this case we have:
\weq{1}{
j = p_x^2\,q_x
}
and hence
\weq{2}{
(f,\,j)^3 = (ap)^2(aq)\,a_x^2 = 0.
}

If, then, we raise the identity
\[
a_x(pq) = p_x(aq) - q_x(ap)
\]
to the fifth power, all the terms on the right of the binomial expansion in which the bracket factors $(ap)^2(aq)$ occur vanish. The expansion therefore reduces to
\weq{3}{
(pq)^5\cdot f = (aq)^5p_x^5 - 5(ap)(aq)^4q_xp_x^4 - (ap)^5q_x^5,
}
or, equivalently, to
\weq{4}{
(pq)^5\cdot f = c_1p_x^5 + 5c_2p_x^4q_x + c_3q_x^5,
}
where $c_1\,c_2\,c_3$ are certain constants which we shall now calculate.

\Art{235}{235}{235. Calculation of the coefficients of equation (4)}\textit{Calculation of the coefficients of equation (4).} To this end we again start from the typical representation of the covariant $j$. [See no.~\XR{232}, (I).] Since, however, $j$ is assumed to have a double linear factor, and its discriminant therefore satisfies $C = (\tau,\tau)^2 = 0$, the representation reduces to
\[
R^2\cdot j = \delta^2\left(\delta + \frac32\,B\alpha\right).
\]

If, then, we put
\weq{5}{
\varrho = \delta + \frac32\,B\alpha,
}
we have:
\weq{5a}{
R^2\cdot j = \delta^2\cdot\varrho,
}
and
\weq{5b}{
(\delta\varrho) = \frac32\,B(\delta\alpha) = -\,\frac32\,B\cdot R.
}

Equation (4) therefore becomes
\[
(\delta\varrho)^5\cdot f = (a\varrho)^5\delta_x^5 - 5(a\delta)(a\varrho)^4\delta_x^4\varrho_x - (a\delta)^5\varrho_x^5,
\]
or
\weq{6}{
(\delta\varrho)^5f = c_1\delta^5 + 5c_2\delta^4\varrho + c_3\varrho^5.
}

\Folio{259}The coefficients $c_i$ are now calculated in exactly the same manner as in the more general case of no.~\XR{233}. We form the fifth transvectants of this equation (6) with $\alpha^5$, $\alpha^4\delta$, $\alpha^3\delta^2$, and thereby obtain three equations for determining the quantities $c_i$.

In fact, if we denote the factor $(\delta\varrho)^5$ for a moment by $m\cdot R^5$ [see equation (5b)], we obtain\footnote{Translator's note: In the second line of (6a), the coefficient \ensuremath{5c_2} should be \ensuremath{c_2}. Of the five equally weighted placements of the single \ensuremath{\delta} in the second argument, only its pairing with \ensuremath{\varrho} survives; the other four give \ensuremath{(\delta\delta)=0}. The normalization therefore cancels the 5 from (6).}:
\weq{6a}{
\left.
\begin{aligned}
R^5\cdot m\cdot(a\alpha)^5 &= c_1(\delta\alpha)^5 + 5c_2(\delta\alpha)^4(\varrho\alpha) + c_3(\varrho\alpha)^5\\
R^5\cdot m\cdot(a\alpha)^4(a\delta) &= 5c_2(\delta\alpha)^4(\varrho\delta) + c_3(\varrho\alpha)^4(\varrho\delta)\\
R^5\cdot m\cdot(a\alpha)^3(a\delta)^2 &= c_3(\varrho\alpha)^3(\varrho\delta)^2
\end{aligned}
\right\}.
}

Now by relations (IV) and (V) of no.~\XR{230}
\begin{gather*}
(a\alpha)^5 = -\,\lambda R, \tag{7}\\
(a\alpha)^4(a\delta) = \ \mu R.
\end{gather*}

To calculate $(f,\,\alpha^3\delta^2)^5$, however, it is simplest to use the relation $\delta^2 = P\tau - \tfrac{C}{2}\beta^2$ (see no.~\XR{222}), or, since $C = 0$, the relation:
\[
\delta^2 = P\tau.
\]
This gives\footnote{Translator's note: In the last line of the following display, \ensuremath{(\vartheta,\alpha)^2} should read \ensuremath{(\vartheta,\alpha^2)^2}. The second argument remains \ensuremath{\alpha^2} from the preceding line, and it is with this argument that the transvectant equals \ensuremath{R}.}:
\[
\begin{aligned}
(a\alpha)^3(a\delta)^2 &= (f,\,\alpha^3P\tau)^5 = P((f,\tau)^2,\,\alpha^3)^3,\\
&= P\left(\left(-i\alpha - 2\,\frac{A}{3}\,j\right),\ \alpha^3\right)^3 \qquad \text{[see no.~\XR{225}, (1)]}\\
&= \frac23\,PA(-j,\,\alpha^3)^3 = \frac23\,PA(-(j,\alpha),\,\alpha^2)^2 \qquad \text{[no.~\XR{224}, (2)]}\\
&= \frac23\,AP(\vartheta,\,\alpha)^2 = \frac23\,APR,
\end{aligned}
\]
or, since for $C = 0$ the invariant is given by $P = \tfrac94\,AB^2$ [see no.~\XR{226}, (6)]:
\weq{9}{
(a\alpha)^3(a\delta)^2 = \frac32\,A^2B^2R.
}
On the other hand, we have:
\[
(\delta\alpha) = -\,R, \quad (\varrho\alpha) = -\,R, \quad (\varrho\delta) = +\,\frac32\,B\cdot R.
\]

Substitution of these values into equations (6a) therefore gives the following equations\footnote{Translator's note: In the second line of (10), \ensuremath{\frac{15}{2}Bc_2} should read \ensuremath{\frac32Bc_2}, by the correction to (6a). The corrected system gives the values of the constants printed below and on p.~260.}:
\weq{10}{
\left.
\begin{aligned}
m\cdot\lambda\cdot R &= c_1 + 5c_2 + c_3\\
m\cdot\mu\cdot R &= {}+\,\frac{15}{2}\,B\cdot c_2 + \frac32\,B\cdot c_3\\
-\,\frac32\,m\cdot A^2\cdot B^2\cdot R &= {}+\,\frac94\,B^2\cdot c_3
\end{aligned}
\right\}.
}
From this one finds first
\[
c_3 = -\,\frac23\,A^2\cdot m\cdot R.
\]

\Folio{260}Then, on replacing $\mu$ and $\lambda$ by their values (no.~\XR{230}) in terms of $A$ and $B$, one finds further
\[
c_2 = c_1 = \frac{B}{6}\cdot m\cdot R.
\]

The typical representation of the form $f$ for $C = 0$ is therefore
\weq{11}{
6R^4\cdot f = B\delta^5 + 5B\delta^4\varrho - 4A^2\varrho^5.
}
If we set $f = 0$, we have in this representation ``\gesperrt{Bring's}'' normal form of the equation of the fifth degree. By the substitutions\footnote{Translator's note: With the printed definition of \ensuremath{Z}, substitution into (11) at \ensuremath{f=0} gives \ensuremath{t^5+t+\frac{1}{5\sqrt[4]{Z}}=0}. To obtain Hermite's form as printed below, the denominator defining \ensuremath{Z} should be \ensuremath{4A^2}, without the minus sign.}
\[
\frac{5B}{-4A^2} = Z, \quad \frac{\varrho}{\delta} = t\sqrt[4]{Z}
\]
it passes into the form used by Hermite
\[
t^5 - t - \frac{1}{5\sqrt[4]{Z}} = 0.
\]

Thus whenever $C = 0$, a linear transformation can always be specified which takes the general equation of the fifth degree into this normal form with the \gesperrt{single} parameter $X = \tfrac{1}{5\sqrt[4]{Z}}$. The general equation of the fifth degree, on the other hand, can be brought into this normal form only by a transformation of the fourth degree.

\Art{236}{236}{236. Significance of the relation C = 0}\textit{Significance of the relation $C = 0$.} It is of interest to investigate further the significance of the relation $C = 0$ for the system of forms. One then finds in particular two things: 1) The covariants $j$ and $i$ have a common linear factor whenever $C = 0$, or, in other words, the invariant $C$ is, up to a numerical factor, equal to the resultant of $j$ and $i$; 2) this common factor of $i$ and $j$ is nothing other than the linear covariant $\varrho$ introduced above.

In adding these investigations here we have a twofold purpose: first, to show by an example how the resultant of two covariants is derived by symbolic calculation, and then to use the results obtained to throw fresh light on the nature of Bring's normal form.

We begin by calculating the resultant of $j$ and $i$.

Suppose that the two linear factors of the quadratic form $i$ are given by
\[
i = r_x\,s_x;
\]
its roots are therefore $\xi_1 = \dfrac{-r_2}{r_1} = r$, $\xi_2 = \dfrac{-s_2}{s_1} = s$; then,
\Folio{261}apart from a numerical factor, the resultant of $j(x)$ and $i(x)$
is, as is well known, represented by (cf. also vol.\ I, no.~168)
\[
\begin{aligned}
R_{j,\,i} &= j(r)\cdot j(s) = (jr)^3\cdot(j's)^3 \\
&= (jr)^2(j's)^2\{(jj')(rs)+(js)(j'r)\} \\
&= (jr)^2(j's)^2(jj')(rs)+(jr)^2(j'r)(j's)^2(js) \\
&= (jr)(j's)(jj')(rs)\{(jj')(rs)+(js)(j'r)\}+(jr)^2(j'r)(j's)^2(js) \\
&= (jj')^2(jr)(j's)(rs)^2+(jr)(js)(j'r)(j's)(jj')(rs) \\
&\qquad {}+(jr)^2(js)(j's)^2(j'r).
\end{aligned}
\]

The first term on the right splits into the factors
\[
(rs)^2 = -\,2(i,\,i)^2 = -\,2A
\]
and
\[
(jj')^2(jr)(j's) = (\tau,\,rs)^2 = (\tau,\,i)^2 = B.
\]

The second term vanishes identically, since interchanging $j$ and $j'$
merely changes its sign; the third term, finally, splits in turn into the
two factors\footnote{Translator's note: In the first display the nested
transvectant should read \ensuremath{((j,\,i)^2,\,r)}: two of the three
contractions are with \ensuremath{i}, and \ensuremath{(j,\,i)^2=-\alpha}.
In the second display the last bracket should be \ensuremath{(j'r)}, as
in the third term of the resultant above; all three contractions in
that factor are with the same copy \ensuremath{j'}.}
\[
\begin{aligned}
(jr)^2(js) &= (j,\,rs\cdot r)^3 = (j,\,i\cdot r)^3 = ((j,\,i),\,r) \\
&= -(\alpha,\,r) = -(\alpha r),
\end{aligned}
\]
and
\[
(j's)^2(jr) = -(\alpha s).
\]
By substituting these values of the individual terms we obtain
\[
\begin{aligned}
R_{j,\,i} &= -\,2AB+(\alpha r)(\alpha s) \\
&= -\,2AB+(\alpha^2,\,i)^2 \\
&= -\,2AB+M,
\end{aligned}
\]
or finally, since $M=2AB-3C$:
\weq{1}{R_{j,\,i} = -\,3C.}

Thus the resultant of $j$ and $i$ does indeed agree with the
invariant $C$ up to a numerical factor.

\Art{237}{237}{237. Calculation of the common factor}\textit{Calculation of the common factor.} Let us now assume
that the invariant $C$ vanishes and that the common linear factor of
$j$ and $i$ is $r_x$. We may then set ourselves the problem of expressing
this common factor, which, as is well known, can be calculated by rational
operations, in terms of the linear covariants of the system.

To solve this problem we start from the form
\[
F = (jr)^3 s_x^3 - (js)^3 r_x^3,
\]
which, when $r$ or $s$ is the common factor, reduces to the cube of
this common factor, since $(jr)^3=0$ or $(js)^3=0$, respectively.
Now we have\footnote{Translator's note: The bracket identity gives
\ensuremath{(jr)s_x-(js)r_x=-(rs)j_x}. In the next display the
overall factor \ensuremath{(rs)} in each of the last three expressions
should therefore be \ensuremath{-(rs)}. The sign is absorbed in the
unspecified constant below.}
\[
\FolioM{262}\begin{aligned}
F &= \{(jr)s_x-(js)r_x\}\{(jr)^2s_x^2+(jr)(js)r_xs_x+(js)^2r_x^2\} \\
&= (rs)j_x\{[(jr)s_x-(js)r_x]^2+3(jr)(js)r_xs_x\} \\
&= (rs)j_x\{j_x^2(rs)^2+3(jr)(js)r_xs_x\} \\
&= \{j\cdot(rs)^2+3(jr)(js)j_xr_xs_x\}(rs).
\end{aligned}
\]

The factor $(rs)$ is a non-zero constant; the first term in braces
has the value $=-\,2A\cdot j$, and the second the value
$3(j,\,i)^2\cdot i=-\,3\alpha\cdot i$. Thus
\[
F = \text{Const.}\{-\,2Aj-3\alpha i\},
\]
or, if we take out the factor 3 and incorporate it in the constant:
\[
F = \text{Const.}\left\{-\frac{2}{3}\,Aj-\alpha i\right\},
\]
that is, by no.~\XR{225}, (1),
\[
= \text{Const.}\,(f,\,\tau)^2.
\]

We thus have the theorem:
\begin{quote}
``If $j$ and $i$ have a common factor, and hence $C=0$,
then the second transvectant of $f$ with $\tau$ is proportional
to the cube of this common factor.''
\end{quote}

If one transvects this cube $(f,\,\tau)^2$ twice with any quadratic
form, one obtains the common factor \gesperrt{to the first power}. For this purpose
we choose the form $\tau$ and obtain
\[
((f,\,\tau)^2,\,\tau)^2 = \text{Const.}\left(-\frac{2}{3}\,Aj-\alpha i,\,\tau\right)^2;
\]
but by the theory of cubic forms $(j,\,\tau)^2=0$; hence, on disregarding
the factor $-\tfrac{3}{2}\cdot\text{Const.}$,\footnote{Translator's note:
If \ensuremath{\text{Const.}} denotes the multiplier in the preceding
display, the factor to be suppressed is
\ensuremath{-\frac{1}{3}\cdot\text{Const.}}. The term involving
\ensuremath{j} vanishes, leaving
\ensuremath{-\text{Const.}\,(\alpha i,\tau)^2}, which is this factor times
the first expression on the right below.} we obtain
\[
\begin{aligned}
((f,\,\tau)^2,\,\tau)^2 &= +3(\alpha i,\,\tau)^2 = ((i\tau)^2\alpha+2(i\tau)(\alpha\tau)i_x) \\
&= B\cdot\alpha+2(i\tau)\{(i\tau)\alpha_x-(i\alpha)\tau_x\} \\
&= B\cdot\alpha+2(i\tau)^2\alpha-2(i\tau)(i\alpha)\tau_x \\
&= 3B\cdot\alpha+2(\tau,\,(i\alpha)i_x) \\
&= 3B\cdot\alpha+2(\tau,\,\beta) = +3B\cdot\alpha+2\delta,
\end{aligned}
\]
and hence, by no.~\XR{235}, (5),
\[
((f,\,\tau)^2,\,\tau)^2 = \frac{1}{2}\,\varrho.
\]

It follows therefore:
\begin{quote}
``If $C=0$, then the linear covariant $\varrho$ is the common
factor of $j$ and $i$, and the quintic equation passes into Bring's
normal form under the substitution $x_1=\varrho$, $x_2=\delta$.''
\end{quote}

\NextFolio{263}\Art{238}{238}{238. Typical representation of the quintic form for B=0}\textit{Typical representation of the quintic form for $B=0$.}
Among the various normal forms of the quintic equation, besides Bring's
normal form, one due to \gesperrt{Brioschi} is of particular interest. One is led
directly to Brioschi's normal form as soon as one undertakes the typical
representation of a form $f$ whose invariant $B$ vanishes identically.
In this case, instead of the linear covariants $\alpha$ and $\beta$,
or $\delta$ and $\varrho$, used earlier, one need only take the forms
$\alpha$ and $\gamma$ as the basis of the typical representation in
question. In what follows we shall develop this normal form of $f=a_x^5$
for the case $B=0$; for this purpose, however, we must first express
the transvectant $(f,\,\gamma)$ in terms of other forms of the system,
in order then to calculate the typical coefficients
\[
(f,\,\alpha^5)^5,\quad (f,\,\alpha^4\gamma)^5,\quad (f,\,\alpha^3\gamma^2)^5,\quad (f,\,\alpha^2\gamma^3)^5,\quad (f,\,\alpha\gamma^4)^5,\quad (f,\,\gamma^5)^5
\]
in a simple way.

\Art{239}{239}{239. Auxiliary theorem for the typical representation of f for B=0}\textit{Auxiliary theorem for the typical representation of $f$ for $B=0$.}
We assert that the linear transvectant $(f,\,\gamma)$ can be written in the form
\weq{1}{(f,\,\gamma) = \frac{3}{2}\,\tau^2 + B\cdot(f,\,j)^2.}

One sees at once the bearing of this relation. For when $B=0$ the
right-hand side reduces to the square of the form $\tau$, and all the
typical coefficients---apart from the one already known,
$(f,\,\alpha^5)^5$---are then obtained by transvecting this form $\tau$
with powers of linear forms\GNote{One may regard $(f,\,\gamma)$ as the polar $f_y$ for $y=\gamma$.
Thus, in the case $B=0$, the form $f$ in question has a first polar that is
a perfect square. Conversely, if a quintic form is known to have a first
polar that is a perfect square, then for this form $B=0$, and this polar
is identical with $(f,\,\gamma)$.}.

To prove this relation (1), we first write it in the form
\[
(f,\,\gamma) - \frac{\tau^2}{2} = \tau^2 + B\cdot(f,\,j)^2
\]
and then transform each side of this equation suitably by symbolic
calculation.

For the left-hand side we then obtain, since by the theory of cubic
forms $(j,\,(j,\,\tau)) = -\tfrac{\tau^2}{2} = (j'\tau)(j\tau)j_x^2j_x'^2$:
\[
(f,\,\gamma) - \frac{\tau^2}{2} = (a\gamma)a_x^4 + (j'\tau)(j\tau)j_x^2j_x'^2
\]
\Folio{264}and if, in the first term, we replace $\gamma$ by $(\tau\alpha)\tau_x$
or, since $\alpha_x=-(ji)^2j_x$, by $-(ji)^2(\tau j)\tau_x$, and in
the second term introduce in place of $j_x'^3$ the equivalent symbol
$-(ai)^2a_x^3$, we obtain:
\[
(f,\,\gamma) - \frac{\tau^2}{2} = -\,a_x^4(a\tau)(\tau j)(ji)^2 - a_x^2(ai)^2(a\tau)(j\tau)j_x^2,
\]
or
\weq{2}{(f,\,\gamma) - \frac{\tau^2}{2} = a_x^2(a\tau)(j\tau)\begin{vmatrix} a_x^2, & (ai)^2 \\ j_x^2, & (ji)^2 \end{vmatrix}.}
For the right-hand side, on the other hand, we obtain in succession
\[
\begin{aligned}
B\cdot(f,\,j)^2+\tau^2 &= (i\tau)^2\cdot(aj)^2a_x^3j_x+\tau_x^2\cdot(jj')^2j_xj_x' \\
&= a_x^3j_x\{(a\tau)(ij)+(j\tau)(ai)\}^2-\tau_x^2\cdot(ai)^2(aj)^2j_xa_x.
\end{aligned}
\]

If in the second term on the right we replace $(ai)j_x$ by $(aj)i_x+(ji)a_x$,
then, since $(aj)^3a_x^2=0$, it reduces to $\tau_x^2\cdot(ai)(aj)^3(ji)a_x^2$.\footnote{Translator's note:
The surviving product, apart from the minus sign already preceding
the second term, is \ensuremath{\tau_x^2\cdot(ai)(aj)^2(ji)a_x^2}.
The substitution retains the two existing \ensuremath{(aj)} factors
in the surviving term; it is the other term, with a third
\ensuremath{(aj)} factor, that vanishes.}
If we now replace $(aj)\tau_x$ in it by $(\tau j)a_x-(\tau a)j_x$, the
last equation becomes:
\[
B\cdot(f,\,j)^2+\tau^2 = a_x^3j_x\cdot\{(a\tau)(ij)+(j\tau)(ai)\}^2 - (ai)(ji)a_x^2\{(\tau j)a_x-(\tau a)j_x\}^2.
\]

Now $(j,\,\tau)^2=0$; hence the third term in the square of the first
binomial on the right and the first term in the square of the second
vanish, while the two middle terms cancel one another. There remains:
\[
B\cdot(f,\,j)^2+\tau^2 = a_x^3j_x\cdot(a\tau)^2(ij)^2 - (ai)(ji)a_x^2\cdot(\tau a)^2j_x^2,
\]
or
\weq{3}{B\cdot(f,\,j)^2+\tau^2 = a_x^2(a\tau)^2\begin{vmatrix} a_xj_x, & (ai)(ji) \\ j_x^2, & (ji)^2 \end{vmatrix}.}

If we now subtract equation (2) from equation (3), we obtain:
\[
\begin{aligned}
B\cdot(f,\,j)^2 + \frac{3}{2}\tau^2 - (f,\,\gamma) &= a_x^2(a\tau)^2\begin{vmatrix} a_xj_x, & (ai)(ji) \\ j_x^2, & (ji)^2 \end{vmatrix}\\
&\quad {}- a_x^2(a\tau)(j\tau)\begin{vmatrix} a_x^2, & (ai)^2 \\ j_x^2, & (ji)^2 \end{vmatrix}\\
&= a_x^2\cdot\begin{vmatrix} (a\tau)^2, & a_x^2, & (ai)^2 \\ (a\tau)(j\tau), & a_xj_x, & (ai)(ji) \\ 0, & j_x^2, & (ji)^2 \end{vmatrix},
\end{aligned}
\]
or, since $0=(j,\,\tau)^2=(j\tau)^2j_x$,
\weq{4}{B\cdot(f,\,j)^2 + \frac{3}{2}\tau^2 - (f,\,\gamma) = a_x^2\begin{vmatrix} (a\tau)^2, & a_x^2, & (ai)^2 \\ (a\tau)(j\tau), & a_xj_x, & (ai)(ji) \\ (j\tau)^2, & j_x^2, & (ji)^2 \end{vmatrix}.}

\Folio{265}But the determinant on the right vanishes identically; for it is
obtained by multiplying the two determinants\footnote{Translator's note:
In the first determinant the first and third entries of both the
\ensuremath{\tau}-row and the \ensuremath{i}-row should be interchanged.
The rows then give, on contraction with the rows of the second
determinant, the bracket-product columns of (4). In the displayed
row order the corrected first determinant is
\ensuremath{-\tau_x\cdot(\tau i)\cdot i_x}, by the determinant formula
for rows of the form \ensuremath{(u_1^2,u_1u_2,u_2^2)}.
The product subsequently given for the right-hand side of (4)
accordingly also takes a minus sign; it still vanishes.}
\[
\begin{vmatrix} \tau_1^{2}, & -\tau_1\tau_2, & \tau_2^{2} \\ x_1^{2}, & x_1x_2, & x_2^{2} \\ i_1^{2}, & -i_1i_2, & i_2^{2} \end{vmatrix}
\cdot
\begin{vmatrix} a_1^{2}, & 2a_1a_2, & a_2^{2} \\ a_1j_1, & a_1j_2+j_1a_2, & a_2j_2 \\ j_1^{2}, & 2j_1j_2, & j_2^{2} \end{vmatrix}
\]
The first of these determinants has the value (cf. vol.\ I, no.~40,
Remark)
\[ \tau_x\cdot(\tau i)\cdot i_x, \]
the second has the value:
\[ (aj)^3. \]

The right-hand side of equation (4) thus becomes
\[ (aj)^3a_x^2\cdot(\tau i)\tau_x i_x, \]
and this quantity is zero, since the factor $(aj)^3a_x^2=(f,j)^3$ vanishes
identically. Thus we have:
\[ B\cdot(f,j)^2+\frac{3}{2}\tau^2=(f,\gamma) \]
as asserted above.

\Art{240}{240}{240. Calculation of the typical coefficients when B=0}\textit{Calculation of the typical coefficients when $B=0$.} The
typical representation of the form $f=a_x^5$ for $B=0$ is now obtained
by raising the identity:
\[ (\alpha\gamma)a_x=(a\gamma)\alpha_x-(a\alpha)\gamma_x \]
to the fifth power and then expressing the typical coefficients as
functions of the fundamental invariants. For the latter purpose we take
into account that, since $B=0$, the following relations hold:\footnote{Translator's
note: The two transvectants with \ensuremath{\alpha} as second argument
should read \ensuremath{(\tau,\alpha^2)^2} and \ensuremath{(i,\alpha^2)^2}.
The linear form \ensuremath{\alpha} occurs twice in each contraction:
\ensuremath{(\gamma,\alpha)=(\tau\alpha)^2}, and
\ensuremath{M=(\alpha^2,i)^2} as on p.~261.}
\begin{gather*}
(f,\gamma) = \frac{3}{2}\tau^2, \quad (\tau,\alpha)^2 = -(\alpha\gamma) = N = \frac{AC}{2} \quad \text{(cf.\ no.~\XR{221})} \tag{1}\\
(i,\alpha)^2 = M = -3C \quad \text{(cf.\ no.~\XR{226})} \tag{2}\\
(\tau,\gamma)=(\tau',(\tau,\alpha))=-\frac{C}{2}\cdot\alpha \quad \text{(identity theorem)} \tag{3}\\
(\tau,\gamma^2)^2=((\tau,\gamma),\gamma)=-\frac{C}{2}(\alpha\gamma)=\frac{C}{2}\cdot N=\frac{AC^2}{4}\quad[\text{by (3)}] \tag{4}\\
(\tau\gamma)(\tau\alpha)=-\frac{C}{2}(\alpha_1\alpha)=0\quad[\text{by (3)}] \tag{5}\\
\lambda=-\frac{2}{3}A^2. \quad (\text{by no.~\XR{230}}) \tag{6}
\end{gather*}

Then we obtain the following equations in succession:
\begin{gather*}
\begin{aligned}
(a\alpha)^5&=\lambda\cdot R=-\frac{2}{3}A^2\cdot R \quad \text{(cf. no.~\XR{230})}\\
(a\alpha)^4(a\gamma) &= ((f,\gamma),\alpha^4)^4=\frac{3}{2}(\tau^2,\alpha^4)^4=\frac{3}{2}(\tau\alpha)^2\cdot(\tau\alpha)^2=\frac{3A^2\cdot C^2}{8}
\end{aligned}\\
\FolioM{266}\begin{aligned}
(a\alpha)^3(a\gamma)^2&=((f,\gamma),\alpha^3\gamma)^4=\frac{3}{2}(\tau^2,\alpha^3\gamma)=\frac{3}{2}(\tau\alpha)^2\cdot(\tau\gamma)(\tau\alpha)=0\\
(a\alpha)^2(a\gamma)^3 &= ((f,\gamma),\alpha^2\gamma^2)^4=\frac{3}{2}(\tau^2,\alpha^2\gamma^2)^4= \begin{pmatrix}\text{by the laws of}\\ \text{transvection}\end{pmatrix}\\
&=\frac{3}{2}\cdot\frac{1}{6}\left\{(\tau\alpha)^2\cdot(\tau'\gamma)^2+4(\tau\gamma)(\tau\alpha)\cdot(\tau'\gamma)(\tau'\alpha)+(\tau'\alpha)^2(\tau'\gamma)^2)\right\}\\
&=\frac{1}{4}\left\{[(\tau\alpha)(\tau'\gamma)-(\tau\gamma)(\tau'\alpha)]^2+6(\tau\gamma)(\tau\alpha)\cdot(\tau'\gamma)(\tau'\alpha)\right\}\\
&=\frac{1}{4}(\tau\tau')^2\cdot(\alpha\gamma)^2=\frac{1}{4}C\cdot N^2=\frac{A^2C^3}{16}\\
(a\alpha)(a\gamma)^4&=((f,\gamma),\alpha\gamma)^4=\frac{3}{2}(\tau^2,\alpha\gamma^3)^4=\frac{3}{2}(\tau\gamma)^2\cdot(\tau\gamma)(\tau\alpha)=0\\
(a\gamma)^5&=((f,\gamma),\gamma^4)^4=\frac{3}{2}(\tau^2,\gamma^4)=\frac{3}{2}(\tau\gamma)^2\cdot(\tau\gamma)^2=\frac{3A^2C^4}{32}.
\end{aligned}
\end{gather*}

If we substitute the values just calculated for the typical
coefficients\footnote{Translator's note: In the preceding displays,
\ensuremath{(\tau^2,\alpha^3\gamma)} and \ensuremath{(\tau^2,\gamma^4)}
both require superscript 4, and in \ensuremath{((f,\gamma),\alpha\gamma)^4} the second form should be \ensuremath{\alpha\gamma^3}: substituting \ensuremath{\frac32\tau^2}
for \ensuremath{(f,\gamma)} does not change the order of the transvectant.
In the intermediate expansion for \ensuremath{(a\alpha)^2(a\gamma)^3},
the last summand in braces should be
\ensuremath{(\tau'\alpha)^2(\tau\gamma)^2}; each copy of the quadratic \ensuremath{\tau} supplies two factors. The closing parenthesis after it is superfluous.}
in the equation
\[ (\alpha\gamma)^5\cdot a_x^5=\{\alpha_x(a\gamma)-\gamma_x(a\alpha)\}^5 \]
we obtain:\footnote{Translator's note: The last term on the right
should read \ensuremath{+\frac{2}{3}A^2R\gamma^5}. The term of the
binomial expansion with five factors of \ensuremath{-\gamma_x(a\alpha)}
is \ensuremath{-(a\alpha)^5\gamma^5}, and the value of
\ensuremath{(a\alpha)^5} on p.~265 already carries a minus sign.}
\[ -\frac{A^5\cdot C^5}{32}\cdot f = \frac{3}{32}A^2C^4\alpha^5+\frac{10}{16}A^2C^3\alpha^3\gamma^2+\frac{15}{8}A^2C^2\alpha\gamma^4-\frac{2}{3}A^2R\gamma^5. \]

If we divide this equation by $A^2C^2$ and put
\[ \frac{\alpha}{\gamma}\sqrt{-\frac{3}{2}C}=\xi, \]
then a simple reduction finally gives:\footnote{Translator's note:
With \ensuremath{s=\sqrt{-3C/2}}, division by
\ensuremath{A^2C^2\gamma^5} and substitution of
\ensuremath{\alpha/\gamma=\xi/s} give leading coefficient
\ensuremath{1/(24s)}. On making the polynomial monic, the left-hand
side should therefore be \ensuremath{-3A^3C^3sf/(4\gamma^5)}, and,
with the corrected sign of the preceding last term, the constant on
the right should be \ensuremath{+16sR/C^2}.}
\[ -\frac{1}{4}\cdot\frac{A^3C^4}{\gamma^5}\cdot\sqrt{-\frac{3C}{2}}\cdot f=\xi^5-10\xi^3+45\xi-\frac{16\sqrt{-\frac{3}{2}}}{\sqrt{C^3}}\cdot R. \]

The quintic form thus appears once more in a normal form with only \gesperrt{one} parameter, and this normal form is called \gesperrt{Brioschi's}. Gordan has
recently published in Math. Ann., vol.\ XXVIII, a quite \gesperrt{elementary} method
of bringing the general quintic equation into Brioschi's form by a
Tschirnhaus transformation.

\SecMark{The discriminant and the solution of the quintic equation}\GSec{25}{The discriminant and the solution of the quintic equation.}

\Art{241}{241}{241. First expression for the discriminant in terms of the fundamental invariants}\textit{First expression for the discriminant in terms of the fundamental
invariants.} From the expression for the form $f$ given in no.~\XR{235}, (11),
one can infer directly the value of the discriminant $\Delta$ of $f$.
For the discriminant, as the resultant of $\dfrac{\partial f}{\partial x_1}$
and $\dfrac{\partial f}{\partial x_2}$, must be of degree 8 in the coefficients;
hence in the
\Folio{267}rational integral function of invariants in terms of which it must
be expressible, the invariant $C$ of degree 12 in the coefficients
cannot occur. Thus $\Delta$ is independent of $C$ and therefore does not
change when one sets $C=0$. The discriminant of the form
\[ 6R^4f = B\delta^5+5B\delta^4\varrho-4A^2\varrho^5=0 \]
is therefore also the discriminant of the general form.
But we have\footnote{Translator's note: The right-hand sides of the
next two displays are the derivatives of \ensuremath{6R^4 f}, with
the invariants held fixed. If \ensuremath{f} retains its preceding
normalization, the numerators on the left should read
\ensuremath{\partial(6R^4 f)} in both displays. This scalar does not
affect the equations of vanishing where it is non-zero.}
\[
\begin{aligned}
\frac{\partial f}{\partial\delta} &= 5\{B\delta^4+4B\delta^3\varrho\}=0\\
\frac{\partial f}{\partial\varrho} &= 5\{B\delta^4-4A^2\varrho^4\}=0.
\end{aligned}
\]
The first of the two equations gives
\[ \frac{\delta}{\varrho} = -4. \]

If one substitutes this value in the second, the result of eliminating
$\tfrac{\delta}{\varrho}$ is:
\[ \Delta = 64B-A^2. \]

\Art{242}{242}{242. Second expression for the discriminant}\textit{Second expression for the discriminant.} We shall now
give a second method for calculating the discriminant, which starts
from the general form $f=a_x^5$ and rests on the same principles as
the earlier calculation of the discriminant of a quartic form.

As before, we assume that the form $f$ has a double linear factor
$p_x$, and is therefore represented by
\[ f = p^2\cdot l = a_x^5, \]
where $l$ denotes any cubic form. If we then ask to what relation
between invariants, $F(A,B)=0$, this assumption leads, we shall
naturally be led to the one whose left-hand side we must call the
discriminant.

This question can be answered in various ways. The main point is to
relate the invariants $A$ and $B$ of the general form to the
simultaneous system of our form $f$ and $p$. To this end the equations
derived in no.~\XR{99} from the condition $f=p^2\cdot l$ furnish the
appropriate means. We obtained then:
\begin{gather*}
(ap)^5=0, \quad (ap)^4a_x=0 \tag{1}\\
(ap)^3a_x^2=\lambda\cdot p^2 \tag{2}\\
(ab)^2(ap)^3b_x^3=\frac{1}{2}(i,p)\cdot p^2, \tag{3}
\end{gather*}
\Folio{268}where equation (3) is obtained from $(ap)^4a_x=0$ by the series
expansion given in the passage cited. One might now try, directly
from these equations and the assumption $a_x^5=p^2l$, to calculate the
forms $A=(i,i)^2$, $B=(\tau,i)^2$; in doing this one would find that
both forms $A$ and $B$ can be expressed as functions of $(ip)^2$ and
$(\tau p)^2$. By aiming from the outset at the calculation of these
two quantities, we reach our goal by a shorter route.

To determine the value of $(ip)^2$, we take the second transvectant of
(2) with $f$ and obtain:
\[ (ab)^2(ap)^3b_x^3 = \lambda\cdot(f,p^2)^2, \]
or, by comparison with (3),
\weq{4}{(i,p)\cdot p^2=2\lambda\cdot(f,p^2)^2.}

But if we again transvect this equation with $p$, we obtain:
\[ (i,p)^2\cdot p^2 = 6\lambda\cdot(f,p^3)^3, \]
or finally, by (2),
\weq{5}{6\lambda^2=(ip)^2.}

To calculate $(\tau p)^2$ we first form an expansion of the product
$i\cdot p^4$ by raising the identity $(ab)p_x=(ap)b_x-(bp)a_x$ to
the fourth power and afterwards multiplying by $a_xb_x$.
Then, by a simple reduction, since $(ap)^4a_x=0$, we obtain:
\[ i\cdot p^4 = -8(ap)^3a_x^2\cdot(bp)b_x^4+6(ap)^2a_x^3\cdot(bp)^2b_x^3, \]
or:
\[ i\cdot p^4 = -8\lambda p^2\cdot(f,p)+6(f,p^2)^2\cdot(f,p^2)^2 \]
and hence, by equation (4),
\weq{6}{i\cdot p^4 = -8\lambda p^2\cdot(f,p)+\frac{6}{4\lambda^2}\cdot p^4\cdot(ip)(i_1p_1)i_xi_{1x}.}

The symbolic product $2(ip)(i_1p_1)i_xi_{1x}$ can readily be put in
the form $12i\lambda^2-Ap^2$ with the aid of the product theorem
(cf. no.~\XR{11}), whereupon equation (6) takes the form:
\weq{7}{8ip^2 = 8\lambda\cdot(f,p)+\frac{3}{4\lambda^2}Ap^4,}
which, as one sees, is an equation for the only transvectant of the
form $f$ with $p$ still unknown to us. From it one can first calculate
$(j,p)=(-(f,i)^2,p)$, whereby the first step towards expressing
$(\tau p)^2$ is taken, since $\tau=(j,j)^2$. Namely, we take the second
transvectant of (7) with $i$ and obtain:
\[ \frac{8}{6}\{Ap^2+4(ii_1)(pi_1)i_xp_x+i\cdot(pi_1)^2\} = -8\lambda\cdot(j,p)+\frac{3}{4\lambda^2}A\cdot p^2\cdot(pi)^2, \]
\Folio{269}or, since by the identity theorem the middle term on the left agrees
with $2\,A\,p^2$ and $(i\,p)^2 = 6\,\lambda^2$, we obtain:
\weq{8}{8\,\lambda\cdot(j,\,p) = \frac{1}{2}\,A\,p^2 - 8\,\lambda^2\cdot i.}

If, however, one takes the second transvectant of this equation with
itself, then after division by $16\,\lambda^2$ we obtain:
\weq{9}{4\,(\tau p)^2 = \lambda^2\cdot A.}

If, on the other hand, one takes the second transvectant of equation
(8) with $\tau$, then, since by the theory of cubic forms $(j,\,\tau)^2$
vanishes, we obtain:
\[
0 = \frac{1}{2}\,A\cdot(\tau p)^2 - 8\,\lambda^2\cdot B,
\]
or, by (9),
\weq{10}{0 = A^2 - 64\,B.}

If therefore $f$ has a double factor, the relation (10) holds between
$A$ and $B$, i.e.\ $A^2-64B$ is the discriminant of $f$.

\Art{243}{243}{243. Solution of the quintic equation}\textit{Solution of the quintic equation.} As is well known, the
quintic equation can no longer be solved by algebraic methods alone.
We have already seen how far algebra can go: its limit is marked by
the transformation of the general equation into a form with a single
parameter $Z$. For example, according to \gesperrt{Klein} (cf. ``Lectures on
the Icosahedron'' \S~10, p.~252), this form can always be reduced by \gesperrt{rational} operations to the icosahedral equation
$\dfrac{C_2\cdot f^3}{H^3} = \varrho$ mentioned in no.~\XR{192},\footnote{Translator's
note: For the usual icosahedral form of order 12 and its Hessian of
order 20, with \ensuremath{C_2} a scalar, the numerator should read
\ensuremath{C_2\cdot f^5}. Then numerator and denominator both have
order 60, as is required for the ratio to depend only on
\ensuremath{x_1/x_2}.} whose roots $\xi = \dfrac{x_1}{x_2} = \vartheta(\varrho)$
can be expressed by means of elliptic modular functions. (Cf. \gesperrt{Klein}: ``Lectures on the Icosahedron'' \S~7, p.~132.) If, therefore,
we are to concern ourselves here with the solution of quintic equations,
we must confine ourselves to special cases in which, by virtue of
certain relations between invariants, the solution can be effected
without transcendental methods. Of the great variety of possibilities
here we discuss only a few important cases. These include in the first
place the forms $f$ for which $R=0$, $M\gtrless 0$, $N\gtrless 0$; for
whereas $B=0$ or $C=0$ merely gives reductions of the form $f$ to
certain particularly interesting normal forms, and the condition $A=0$
gives rise to no noteworthy typical form at all, for $R=0$ the form
$f$ splits rationally into a linear and a quartic factor. The following
cases also belong here:
\[
\FolioM{270}\begin{aligned}
\text{II)}\quad \alpha &= 0, \text{ and one of the three forms } A,\ B,\ C\gtrless 0,\\
\text{III)}\quad \alpha &= 0,\ B=0,\ C=0,\ A_1=0,\ j\gtrless 0,\\
\text{IV)}\quad \alpha &= 0,\ A=B=C=0,\ j=0.
\end{aligned}
\]

\Art{244}{244}{244. First case}\textit{First case.} We first consider the case in which the
skew invariant vanishes, that is, the case
\[
R=0,\ M\gtrless 0,\ N\gtrless 0.
\]

Since every skew invariant of the system must have $R$ as a factor,
all of them vanish.

Such skew invariants are, for example,\footnote{Translator's note:
The first transvectants listed in the two displays should be
\ensuremath{(f,\alpha^5)^5} and \ensuremath{(f,\gamma^5)^5},
respectively. A fifth transvectant requires five linear factors
from the second form; the intended invariants are the end
coefficients in the fifth-power expansions.}
\[
(f,\ \alpha)^5,\ \ (f,\ \alpha^3\beta^2)^5,\ \ (f,\ \alpha\beta^4)^5,
\]
and likewise
\[
(f,\ \gamma)^5,\ \ (f,\ \gamma^3\alpha^2)^5,\ \ (f,\ \gamma\alpha^4)^5.
\]
Thus, if we raise either
\[
a_x(\beta\alpha) = \beta_x(a\alpha) - \alpha_x(a\beta),
\]
or
\[
a_x(\gamma\alpha) = \gamma_x(a\alpha) - \alpha_x(a\gamma)
\]
to the fifth power, three terms on the right of the binomial
expansion always vanish, and we obtain:
\[
f\cdot(\beta\alpha)^5 = c_1\alpha^5 + c_2\alpha^3\beta^2 + c_3\alpha\beta^4,
\]
or
\[
f\cdot(\gamma\alpha)^5 = \bar c_1\alpha^5 + \bar c_2\alpha^3\gamma^2 + \bar c_3\alpha\gamma^4,
\]
where $c_1\,c_2\,c_3$, $\bar c_1\,\bar c_2\,\bar c_3$ are to be
calculated as in no.~\XR{235}. Here $(\beta\alpha)$ is equal to $M$,
and $(\gamma\alpha) = N$; since these invariants do not vanish, the
right-hand sides are indeed expansions of $F$.\footnote{Translator's
note: The capital \ensuremath{F} should be lowercase \ensuremath{f};
the two preceding displays express \ensuremath{f} up to the indicated
non-zero factors.} If we set them equal to zero, we obtain at once,
in both cases, a root of $f$, namely $\alpha_x=0$. The other factor
then gives a biquadratic equation, which can readily be reduced to
a quadratic.

\Art{245}{245}{245. Second case}\textit{Second case.} We assume that the two invariants $M$ and
$N$ vanish, from which it follows immediately that $R$ also vanishes
[cf. no.~\XR{227}, (4)], and hence that
\[
M=0,\ N=0,\ R=0.
\]
Let the invariant $C$ be different from zero.

But if $M=N=0$, then, as we shall now prove, $\alpha=0$ as well,
and consequently there is no linear covariant at all in this case.

Let us first suppose that $\alpha$ is different from zero. We have:
\weq{11}{i_x^2\tau_y^2 - \tau_x^2 i_y^2 = (i_x\tau_y - \tau_x i_y)(i_x\tau_y + \tau_x i_y) = 2\,\vartheta_x\vartheta_y(xy).}

\Folio{271}If we replace $y$ by $\alpha$, we obtain:
\[
i_x^2(\tau\alpha)^2 - \tau_x^2(i\alpha)^2 = 2(\vartheta\alpha)\vartheta_x\alpha_x.
\]
But since
\[
\begin{aligned}
(\tau\alpha)^2 &= N = 0,\\
(i\alpha)^2 &= M = 0,
\end{aligned}
\]
it follows that
\[
(\vartheta,\ \alpha) = 0,
\]
i.e. $\vartheta$ has the factor $\alpha$. Now since
\[
j_x^2(j\alpha) = -\vartheta, \quad \text{[cf. no.~\XR{224}, (2)]}
\]
we also have
\[
(j\alpha)^2 j_x = ((j\alpha)j_x^2,\ \alpha) = -(\vartheta,\ \alpha) = 0.
\]
It follows that $j$ contains the linear factor $\alpha$ at least to the second power, and hence that, for some linear factor $\varrho$,
\[
j = \alpha^2\cdot\varrho,
\]
and consequently (cf. no.~\XR{154})
\[
\tau = \alpha^2\cdot c,
\]
where $c$ is a constant.

If we now recall that [cf. nos.~\XR{230}, (II), and 225, (1)]
\weq{12}{(f,\ \alpha^2)^2 = A\cdot(f,\ \tau)^2 + Bj + \frac{3}{2}\,\alpha\tau,}
and hence that
\[
(f,\ \alpha^2)^2 = Ac\cdot(f,\ \alpha^2)^2 + B\alpha^2\varrho + \frac{3}{2}\,c\alpha^3;
\]
and if we further bear in mind that
\[
0 = (f,\ j)^3 = (f,\ \varrho\alpha^2)^3 = ((f,\ \alpha^2),\ \varrho),
\]
then, on transvecting (10) three times with $\varrho$,\footnote{Translator's note: The equation to be transvected here is (12) in the form just obtained by substitution. In the vanishing identity above, on the left of the following display, and in the repeated vanishing identity below, read \ensuremath{(f,\alpha^2)^2} for the inner transvectant \ensuremath{(f,\alpha^2)}. The third transvectant with \ensuremath{\varrho\alpha^2} contracts two factors against \ensuremath{\alpha} and one against \ensuremath{\varrho}.} we obtain:
\[
((f,\ \alpha^2),\ \varrho^3)^3 = Ac\,((f,\ \alpha^2)^2,\ \varrho^3)^3 + B\,(\alpha^2\varrho,\ \varrho^3)^3 + \frac{3}{2}\,c\,(\alpha\varrho)^3.
\]
Now $(\alpha^2\varrho,\ \varrho^3)^3 = 0$, and on account of
\[
((f,\ \alpha^2),\ \varrho) = 0
\]
both the term on the left and the first term on the right are zero; there remains only
\[
(\alpha\varrho)^3 = 0,
\]
i.e.
\[
\varrho = c_1\alpha,
\]
and consequently
\[
j = c_1\alpha^3.
\]

But $i$ must likewise contain the factor $\alpha$, on account of
\[
M = (i\alpha)^2 = 0,
\]
and hence we also have
\[
(j,\ i)^2 = -\alpha = 0,
\]
which contradicts the assumption.

The condition $M=0$, $N=0$ therefore always entails $\alpha=0$, just as, conversely, $\alpha=0$ at once entails the vanishing of $M$ and $N$.

\NextFolio{272}\Art{246}{246}{246. Second case: R = 0, M = 0, N = 0, hence also α = 0}We assume, then, that the linear covariant $\alpha$ vanishes, but that at least one of the three fundamental invariants $A$, $B$, $C$ is different from zero.

Since $\alpha=0$, we have first
\[
\vartheta = -(j,\ \alpha) = 0,
\]
and hence [cf. no.~\XR{227}, (1)]
\[
2(\vartheta,\ i) = A\tau - Bi = 0.
\]

Thus $\tau$ is proportional to the covariant $i$. And since
\[
(f,\ \alpha) = 2((f,\ j)^2,\ i) = 0, \quad \text{[cf. no.~\XR{230}, (I)]}
\]
then, as long as $A=(i,\ i)^2\gtrless 0$, $(f,\ j)^2$ must be a power of $i$, i.e. the relation
\[
(aj)^2 a_x^3 j_x = c\cdot i^2,
\]
must hold, or, since
\[
A\tau = Bi,
\]
we must also have
\[
(aj)^2 a_x^3 j_x = c_1\tau^2,
\]
where $c_1$ is a constant.

If we transvect this relation once with $j$, we obtain, since the two terms of the first polar of $(aj)^2 a_x^3 j_x$ must be equal---their difference has the factor $(aj)^3$---
\weq{13}{(aj)^2(jj_1)a_x^3 j_{1x}^2 = c_1(\tau^2,\ j) = c_1\tau\cdot(\tau,\ j).}

If on the left one interchanges $j$ and $j_1$ and takes half the sum, one obtains:
\[
\begin{aligned}
&\frac{1}{2}\,a_x^3(jj_1)\{(aj)^2 j_{1x}^2 - (aj_1)^2 j_x^2\}\\
&= \frac{1}{2}\,a_x^3(jj_1)\{(aj)j_{1x} - (aj_1)j_x\}\{(aj)j_{1x} + (aj_1)j_x\}\\
&= \frac{1}{2}\,a_x^4(jj_1)^2(aj)j_{1x} + \frac{1}{2}\,a_x^4(jj_1)^2(aj_1)j_x.
\end{aligned}
\]

The two terms, however, are one and the same symbolic product,\footnote{Translator's note: Both terms of the last line should have minus signs. The difference \ensuremath{(aj)j_{1x}-(aj_1)j_x} equals \ensuremath{-a_x(jj_1)} and multiplies a sum. The two terms are therefore each minus one half of the Jacobian displayed below.} which represents nothing other than the Jacobian of $f$ and $\tau=(jj_1)^2 j_x j_{1x}$. Thus we have:
\[
(jj_1)^2(aj)a_x^4 j_{1x} = (f,\ \tau),
\]
and consequently equation (13) can be written in the form\footnote{Translator's note: With \ensuremath{c_1} as in (13), read \ensuremath{(f,\tau)-c_1\tau(j,\tau)=0}, since the half-sum is \ensuremath{-(f,\tau)} and \ensuremath{(\tau,j)=-(j,\tau)}. The ensuing expression \ensuremath{f+c_1\tau j} should then read \ensuremath{f-\frac{5}{3}c_1\tau j} throughout: the normalized first transvectant satisfies \ensuremath{(\tau j,\tau)=\frac{3}{5}\tau(j,\tau)}. The final factorization with a new constant is unchanged.}:
\[
(f,\ \tau) + c_1\tau(j,\ \tau) = 0,
\]
or
\[
(f + c_1\tau j,\ \tau) = 0.
\]

Since $\tau = \tfrac{B}{A}\cdot i$ is different from zero
and has no repeated factors, $f+c_1\tau j$ would therefore have to be a power of $\tau$. But this is impossible, since $f$ and $j$ are of odd order. Hence there remains only
\[
f + c_1\tau j = 0,
\]
\Folio{273}i.e., if the linear covariant $\alpha$ vanishes but not all the fundamental invariants vanish, the form of order five decomposes into its covariant $j$ and the Hessian $\tau$ of that covariant:
\[
f = c_2 \cdot j \cdot \tau.
\]

\Art{247}{247}{247. Third case}\textit{Third case.} We now assume that, besides $\alpha = 0$, the invariants $B$ and $C$ also vanish, while the invariant $A$ remains arbitrary.

From the relation [cf. no.~\XR{230} (II)]
\[
(f,\alpha^2)^2 = \frac{3}{2}\,\alpha\tau - Ai\alpha + \left(B - \frac{2}{3}A^2\right) j
\]
there follows for $\alpha = 0$ the relation:
\[
-\frac{2}{3}A^2 j = 0.
\]

It follows from this that either $A$ or $j$ must vanish. Let us assume
\weq{1}{j \gtrless 0,\quad A = 0.}
Then, first, $(f,\tau)^2 = 0$, since by no.~\XR{225}:
\weq{1}{(f,\tau)^2 = -i\alpha - \frac{2}{3}Aj,}
and likewise [cf. no.~\XR{245} (11)]:
\weq{2}{i_x^2\tau_y^2 - i_y^2\tau_x^2 = 0,}
since $\vartheta = -(j,\alpha) = 0$. If in (2) we replace $y$ by $a$, we obtain:
\[
i\cdot(f,\tau)^2 - \tau\cdot(f,i)^2 = 0,
\]
and hence, on account of $(f,\tau)^2 = 0$,
\[
\tau\cdot(f,i)^2 = 0 = -j\cdot\tau.
\]

Since $j$ is assumed to be different from zero, it follows that
\[
\tau = 0,
\]
i.e. the covariant $j$ is a perfect cube:
\[
j = \varrho_x^3 .
\]
And since in every case
\[
(f,j)^3 = 0,
\]
we now have
\[
(a\varrho)^3 a_x^2 = 0,
\]
from which we see that $f$ contains the factor $\varrho$ three times. Thus if $\alpha = 0$, $B = 0$, $C = 0$, $A = 0$, and $j \gtrless 0$, then
\[
f = \varrho_x^3 \cdot l,
\]
where $l$ is a quadratic form.

\Art{248}{248}{248. Fourth case: B = 0, C = 0, α = 0, j = 0, A ≷ 0}Let us now suppose, however, that
\weq{2}{A \gtrless 0,\quad j = 0;}
\Folio{274}then, first, $i$ has, since $A = A_{ii} \gtrless 0$, two distinct linear factors:
\[
i = \varrho \cdot \sigma.
\]
But from
\[
-j = (f,i)^2 = (a\varrho)(a\sigma)a_x^3 = 0
\]
it follows that every symbolic product with the reducent
\[
(a\varrho)(a\sigma)
\]
vanishes. If, therefore, we raise the identity
\[
a_x(\varrho\sigma) = \varrho_x(a\sigma) - \sigma_x(a\varrho)
\]
to the fifth power, the binomial expansion on the right reduces to its first and last terms, and we obtain
\[
f\cdot(\varrho\sigma)^5 = c_1\varrho^5 + c_2\sigma^5,
\]
i.e. $f$ is in this case a binomial equation.

\Art{249}{249}{249. Fourth case}\textit{Fourth case.} Finally, let us assume that besides $\alpha = 0$,
$B = 0$, $C = 0$, we also have
\weq{3}{j = 0 \text{ and } A = 0}
Then, first, $i$ is a perfect square, and thus
\[
i = \varrho_x^2,
\]
and since
\[
-j = (f,i)^2 = (a\varrho)^2 a_x^3 = 0,
\]
the linear factor $\varrho$ must occur four times in $f$. Conversely, it follows from this that $i$ itself must vanish. For we have
\weq{1}{\varrho_x^4(ab)^4 a_x b_x = \{b_x(a\varrho) - a_x(b\varrho)\}^4 a_x b_x .}
The expression on the right vanishes, however, on account of the reducents
\[
(a\varrho)^2,\quad (b\varrho)^2,
\]
and consequently we also have
\[
\varrho_x^4(ab)^4 a_x b_x = i^3 = 0.
\]
If, therefore, $\alpha = 0$, $B = C = A = 0$, and $j = 0$, then $i$ also vanishes.

If we now ask, conversely, what property $f$ has when $i$ vanishes, the first consequence of this single condition is the vanishing of all the invariants; thus $f$ must in any case have at least a double factor, which we shall denote by $\varrho$.
If we now form
\weq{2}{\varrho_x^4(ab)^4(a\varrho)(b\varrho) = \{b_x(a\varrho) - a_x(b\varrho)\}^4(a\varrho)(b\varrho),}
the expression on the left is equal to the product $\varrho_x^4\cdot(i,\varrho^2)^2 = 0$.
The right-hand side, however, reduces, on account of $(a\varrho)^4 a_x = (b\varrho)^4 b_x = 0$, to
\weq{3}{(a\varrho)^3 a_x^2 \cdot (b\varrho)^3 b_x^2 = \{(a\varrho)^3 a_x^2\}^2 = 0,}
\Folio{275}i.e. $f$ contains $\varrho$ to the third power. For this reason we obtain from the identity
\[
0 = \varrho_x^4\cdot(ab)^4(b\varrho)a_x = \{b_x(a\varrho) - a_x(b\varrho)\}^4(b\varrho)a_x
\]
the relation\footnote{Translator's note: To obtain (4), read \ensuremath{a_x b_x} for the multiplier \ensuremath{(b\varrho)a_x} in both places in the preceding identity, thus using (1). As printed, every term of the expansion already vanishes by (3), since at least one bracket exponent is three or more. With the multiplier in (1), only the middle term survives, namely \ensuremath{6\{(a\varrho)^2 a_x^3\}^2}; the left side is zero because \ensuremath{i=0}.}:
\weq{4}{(a\varrho)^2 a_x^3 = 0,}
which shows that $f$ contains the factor $\varrho$ four times. Thus, if the form $(f,f)^4$ vanishes identically, $f$ reduces to $\varrho_x^4\cdot\sigma_x$, where $\varrho$ and $\sigma$ are linear forms, a result which we have already obtained in the general investigation in § 19.

\SecMark{The system of forms of the sextic f=ax\^{}6}\GSec{26}{The system of forms of the sextic $f=a_x^6$.}

\Art{250}{250}{250. Construction of the systems (A\^{}(i)) and (B\^{}(i))}\textit{Construction of the systems $(A^{(i)})$ and $(B^{(i)})$.} As for the form of order five, here too the system $(A^{(0)})$ is represented by $f = a_x^6$, and the system $(B^{(0)})$ by $(f,f)^2 = (ab)^2 a_x^4 b_x^4$; and one shows, as there, that the system $(A^{(1)})$ arising from the two by transvection contains only the three forms:
\[
f,\quad (f,f)^2,\quad ((f,f)^2, f).
\]

This system $(A^{(1)})$ is relatively complete mod. $(ab)^4$. We transvect it with the image system, or the actual system, $(B^{(1)})$ of the form:
\[
k = (f,f)^4 = (ab)^4 a_x^2 b_x^2 .
\]
Since this form $k$ is of order four, its system is already known.
It consists of the five forms:
\[
k,\quad (k,k)^2,\quad ((k,k)^2, k),\quad i_k = B,\quad j_k = C,
\]
and is relatively complete mod. $(ab)^6$. The two forms $i_k$ and
$j_k$ are invariants and as such take no part in the transvection. The complete system $(A^{(2)})$ of $f$ accordingly consists of the forms obtained by transvecting the covariants
\[
f,\quad (f,f)^2,\quad ((f,f)^2, f)
\]
with the covariants
\[
k,\quad (k,k)^2,\quad ((k,k)^2, k)
\]
and adjoining the three invariants
\[
A = (f,f)^6,\quad B = (k,k)^4,\quad C = ((k,k)^2, k)^4
\]
besides.

\Art{251}{251}{251. Method of transvecting the two systems}\textit{Method of transvecting the two systems.} It is advantageous not to carry out this process of transvection directly by the general method which the two systems, each consisting of three forms, would prescribe. The following method, on the other hand, affords substantial simplifications. If we imagine the complete system of $f$ already formed, we can divide the symbolic products by which the forms of the system are represented into two classes.

\Folio{276}For the convolutions prescribed by the transvectants of the system $(A^{(1)})$ with the system $(B^{(1)})$ produce only bracket factors of the type $(ak)$. All the forms of the system thus obtained will accordingly contain at least the first and at most the fourth power of this bracket factor $(ak) = (bk_1) = (ck_2)$, etc.
If we now collect \gesperrt{all} the forms which contain the highest power $(ak)^4$, we may regard them as arising by transvection with the form
\[
l = (ak)^4 a_x^2,
\]
while all the forms in which only the first three powers of this factor occur constitute by themselves a relatively complete system modulo $(ak)^4$, namely $S$. We first seek to determine this system $S$; by then transvecting it with the form $l$, we obtain the complete system $(A^{(2)})$ of the form $f$.

In this way the work is divided into two simpler tasks which are more readily surveyed, first because the relatively complete system mod. $(ak)^4$ is much smaller than the whole system, and secondly because the transvectants with a quadratic form $l$ are readily analyzed.

\Art{252}{252}{252. Determination of the reducents; first reducent (ab)\^{}3}\textit{Determination of the reducents; first reducent $(ab)^3$.} Before undertaking the first task, that of determining the system $S$, let us try to ascertain what the reducents are, whether of the system $S$ or of the complete system $(A^{(2)})$. I recall here that a product of bracket factors is called a reducent if the stem product constructed from it alone, as well as all the products arising from that stem product by convolution, are reducible. (Cf. nos.~\XR{124} and \XR{144}.)

Thus $(ab)^3$ is a reducent. For the stem product $(ab)^3 a_x^3 b_x^3$ is reducible because it vanishes, and the nonzero forms arising from it by convolution,
\[
k = (ab)^4 a_x^2 b_x^2,\quad A = (ab)^6
\]
are known forms already included in the system $(A^{(2)})$.

\Art{253}{253}{253. Second reducent (ak)\^{}3}\textit{Second reducent $(ak)^3$.} From this reducent $(ab)^3$ a second can be obtained at once. For if in the symbolic product
\[
(ab)^3 a_y^3 b_y b_x^2 = k_y^3 k_x (yx)
\]
we replace $y$ by $c$, we obtain:\footnote{Translator's note: In the middle expression read \ensuremath{k_x} for \ensuremath{k_x^3}; the quartic symbol \ensuremath{k} has already entered three brackets.}
\[
(ab)^3(ac)^3(bc) b_x^2 c_x^2 = (kc)^3 c_x^3 k_x^3 = (ka)^3 a_x^3 k_x.
\]

\Folio{277}Since the left-hand side vanishes, as one sees by interchanging $b$ and $c$, the product
\weq{1}{(ak)^3 a_x^3 k_x = 0 = (f,\,k)^3,}
also vanishes and is therefore reducible; from it there arises by convolution the form belonging to the system $(A^{(2)})$,
\[
l = (ak)^4 a_x^2 ;
\]
and thus $(ak)^3$ is a reducent.

Thus if a symbolic product has the factor $(ab)^3$ or $(ak)^3$, it can be reduced in the first case to transvectants with the form $k$, leaving entirely aside products having the invariant $A$ as a factor in that case, and in the second case to transvectants with the form $l$.
We shall shortly meet the irreducible forms in these two groups of transvectants.

\Art{254}{254}{254. Third reducent (k k')}\textit{Third reducent $(k\,k')$.} By combining the two reducents $(ab)^3$ and $(ak)^3$, we obtain a third. For the terms $(ab)^3 a_y^3 b_x^3$ and $(ak)^3 a_y^3 k_x$ of the polars of their two stem products can be expanded in the series
\begin{gather*}
(ab)^3 a_y^3 b_x^3 = \frac{3}{2}\,k_{y^2}(yx) + \frac{1}{4}\,A(yx)^3 \tag{1}\\
(ak)^3 a_y^3 k_x = \frac{3}{4}\,l_{y^2}(yx). \tag{2}
\end{gather*}

If in (1) one replaces $y$ by $k$, in (2), however, by $b$, and one compares the two relations between transvectants thus obtained, one finds directly:
\weq{I}{(f,\,l)^2 = 2\Delta + \frac{A}{3}\,k,}
where $\Delta$ is the Hessian of $k$. We shall later include the form $(f,\,l)^2$, as indeed all the transvectants of $f$ with $l^\varrho$, $[\varrho = 1,\,2,\,3]$, in the system $(A^{(2)})$.
The covariant $\Delta$ is then reducible by virtue of equation (I). It follows that $(k\,k')$ is a third reducent. For
\[
(k\,k')\,k_x^3\,k_x'^{\,3} = 0
\]
and the forms arising from this stem product by convolution are $\Delta$ and the invariant $B$. Every symbolic product with the factor $(k\,k')$ can therefore be reduced to products that either have the invariant $B$ or $A$ as a factor, or are transvectants with the factor $(al)^2$. The latter we shall find in the system, insofar as we do not prove them reducible in turn; and thus $(k\,k')$ is a reducent to these forms.

\NextFolio{278}\Art{255}{255}{255. Fourth reducent (ab)\^{}2(ak)\^{}2}\textit{Fourth reducent $(ab)^2(ak)^2$.} We obtain a fourth reducent by the following consideration. By no.~\XR{81} (VIII) we have:
\weq{1}{(ak)^3 a_y a_x^2 k_x = \frac{1}{4}\,l\cdot(yx)\ \text{(since }(f,\,k)^3=0\text{)}}
and by no.~\XR{83} (IX):
\weq{2}{(ab)\,a_y^3 a_x^2 b_x^5 = \frac{3}{2}\,(f,f)^2_{y^2}(yx) + \frac{5}{28}\,k\cdot(yx)^3.}

If in (1) we replace $y$ by $b$, but in (2) by $k$, then by comparing the equal right-hand sides we obtain:
\weq{II}{\frac{3}{2}\,\big((f,f)^2,\,k\big)^2 = \frac{1}{4}\,l\cdot f - \frac{5}{28}\,k^2.}

Thus $\big((f,f)^2,\,k\big)^2$ is a reducible form, and from this we obtain $(ab)^2(ak)^2$ as a reducent. For the stem product
\[
P = (ab)^2(ak)^2\,a_x^2\,b_x^4\,k_x^2
\]
is a term of the transvectant $\big((f,f)^2,\,k\big)^2$ and as such can be represented by this transvectant plus a sum of lower transvectants, which have at least the reducent $(ab)^3$ as a factor, since they must arise from $(f,f)^2$ and $k$, respectively, by convolution (cf. no.~\XR{42}). If in the product $P$ one convolves the factor $a_x$ with $b_x$, one obtains $(ab)^3$; if one convolves $a_x$ with $k_x$, one obtains $(ak)^3$; and finally, if one convolves $b_x$ with $k_x$, one obtains both reducents by means of the identity theorem. Thus $P$ and every product arising from it by convolution are reducible, and consequently $(ab)^2(ak)^2$ is a reducent.

\Art{256}{256}{256. Fifth reducent (ak)\^{}2(al)\^{}2}\textit{Fifth reducent $(ak)^2(al)^2$.} Since $(f,\,l)^2 = 2\Delta
+ \frac{A}{3}\,k$, we obtain a further reducent by transvecting this form with $k$. For we have:
\[
\big((f,l)^2,\,k\big)^2 = (ak)^2(al)^2\,a_x^2\,k_x^2 =
\Big(2\Delta + \frac{A}{3}\,k,\ k\Big)^2.
\]

But since by the theory of quartic forms
\[
(\Delta,\,k)^2 = \frac{B}{6}\,k,
\]
we obtain
\[
(ak)^2(al)^2\,a_x^2\,k_x^2 = \frac{1}{3}\,B\cdot k + \frac{1}{3}\,A\cdot\Delta.
\]

Thus the symbolic product on the left is reducible. A single convolution of it gives the reducent $(ak)^3$, and accordingly $(ak)^2(al)^2$ is a reducent.

\Art{257}{257}{257. Sixth reducent (ab)\^{}2(al)\^{}2}\textit{Sixth reducent $(ab)^2(al)^2$.} Finally, since $\Delta$ is a reducible form, $(f,\,\Delta)^2$ is reducible as well, and its value is found in the following way. We have:
\begin{gather*}
\FolioM{279}(ak)^3 a_x^3 k_y = -\frac{3}{4}\,l(yx) \tag{1}\\
(k\,k_1)\,k_y^3\,k_{1x}^3 = \frac{3}{2}\,\Delta_{y^2}(yx) + \frac{B}{4}\,(yx)^3. \tag{2}
\end{gather*}

If in (1) one replaces $y$ by $k$, but in (2) by $a$, then by comparing the two transvectants thus obtained one finds the relation:
\weq{III}{\frac{3}{4}\,l\cdot k = \frac{3}{2}\,(\Delta,\,f)^2 + \frac{B}{4}\,f.}
On the other hand,
\[
\begin{aligned}
(ab)^2(al)^2\,b_x^4\,a_x^2 &= \big((f,l)^2,\,f\big)^2 =
\Big(2\Delta+\frac{A}{3}\,k,\ f\Big)^2\\
&= 2(\Delta,\,f)^2 + \frac{A}{3}\,(k,\,f)^2,
\end{aligned}
\]
and hence by (III)
\weq{IV}{(ab)^2(al)^2\,b_x^4\,a_x^2 = l\cdot k - \frac{B}{3}\,f + \frac{A}{3}\,(f,\,k)^2.}

Accordingly the symbolic product on the left is reducible, and since every product arising from it by convolution is likewise reducible on account of the factor $(ab)^3$, $(ab)^2(al)^2$ is a reducent.

\Art{258}{258}{258. Review}\textit{Review.} We have thus obtained six reducents:
\[
\begin{gathered}
(ab)^3,\ (ak)^3,\ (k\,k_1),\ (ab)^2(ak)^2,\\
(ak)^2(al)^2,\ (ab)^2(al)^2.
\end{gathered}
\]

Every symbolic product that has one of these six quantities as a factor can be reduced to others which either have one of the invariants $A$ or $B$ as a factor, or which, by introducing the symbols $k$ or $l$, respectively, can be represented as \gesperrt{simpler} transvectants of these forms with other forms of the system. We shall have to include these latter transvectants in the system $(A^{(2)})$, insofar as there do not in turn exist linear relations among them.

We further obtained the following relations:
\begin{gather*}
2\Delta = 2(k,\,k)^2 = (f,\,l)^2 - \frac{1}{3}\,A\cdot k \tag{I}\\
3\,l\cdot k = 6(\Delta,\,f)^2 + B\cdot f \tag{II}\\
\big((f,l)^2,\,f\big)^2 = l\cdot k - \frac{B}{3}\,f + \frac{A}{3}\,(f,\,k)^2 \tag{III}\\
(f,\,k)^3 = 0.
\end{gather*}

By means of equation (I) we obtain in addition the two relations between invariants:
\begin{gather*}
A_{ll} = (l,\,l)^2 = 2C + \frac{A}{3}\,B \tag{IV}\\
(k,\,l^2)^4 = \frac{2}{3}\,(B^2+AC). \tag{V}
\end{gather*}

\Folio{280}The first of these follows from (I) by transvecting this equation four times with $k$:
\[
2(\Delta,\,k)^4 = \big((f,l)^2,\,k\big)^4 - \frac{1}{3}\,AB
\]
or:
\[
2j_k = \big((f,k)^4,\,l\big)^2 - \frac{1}{3}\,AB
\]
or:
\[
2C = (l,\,l)^2 - \frac{1}{3}\,AB.
\]
The second is obtained by transvecting (I) four times with itself:
\[
4(\Delta,\,\Delta)^4 = \big((f,l)^2,(f,l)^2\big)^4 -
\frac{2}{3}\,A\big((f,l)^2,\,k\big)^4 + \frac{1}{9}\,A^2(k,\,k)^4
\]
or
\weq{$\alpha$}{\frac{2}{3}\,B^2 = (ab)^4(al)^2(bl_1)^2 - \frac{2}{3}\,A\Big(2C+\frac{AB}{3}\Big) + \frac{1}{9}\,A^2 B.}
The first term on the right, however, is a term of the transvectant\footnote{Translator's note: In the braces read \ensuremath{(al)^2} for \ensuremath{(\alpha l)^2}.}
\[ (k,\,l^2)^4 = \frac{1}{3}\,(ab)^4\big\{(\alpha l)^2(bl_1)^2 + 2(al)(al_1)(bl)(bl_1)\big\},
\]
which, on applying the product theorem to the second term on the right, becomes
\weq{$\beta$}{(k,\,l^2)^4 = (ab)^4(al)^2(bl_1)^2 - \frac{1}{3}\,A\cdot A_{ll}}
Substituting the value of $(ab)^4(al)^2(bl_1)^2$ thus obtained in equation ($\alpha$) gives relation (V).

\Art{259}{259}{259. Construction of the system S≡ 0 mod. (ak)\^{}4}\textit{Construction of the system $S\equiv 0$ mod. $(ak)^4$.} After these preparations we are now in a position, by transvecting the system $(A^{(1)})$ with the system $(B^{(1)})$, to construct the new system $S\equiv 0\ \mathrm{mod}\ (ak)^4$ in a simple way. For the reducents and the last relations show directly that in this process only the transvectants of the form $k$ with the forms of the system $(A^{(1)})$ come into consideration, and even here only transvection with the first power of $k$.

For by relation (I) of no.~\XR{258} the form $\Delta$ is reducible to $(f,l)^2$, hence to a form with the modulus $(ak)^4$, and to $k$; accordingly the transvectants between it and the forms of the system $(A^{(1)})$ reduce to transvectants with $k$.

By the same relation the form $(\Delta,\,k)$ is likewise reducible to forms with the modulus $(ak)^4$, whether a priori or by means of the reducent $(k\,k_1)$, and is therefore also superfluous.

But the forms $B=i_k$ and $C=j_k$ are invariants. Thus of the whole system $(B^{(1)})$ there remains in fact only the form $k$ for the
\Folio{281}transvectants with $f$, $(f, f)^2$, $((f, f)^2, f)$ left to examine.
Now $(ak)^3$ is already a reducent; indeed, $(ak)^3 Q \equiv 0 \bmod (ak)^4$,
where $Q$ is any symbolic product. Consequently, transvectants beyond the
second are superfluous, and we may therefore restrict ourselves to the
first power of $k$.

By transvecting once and twice with $k$, we obtain from the forms of the
system $(A^{(1)})$ the following covariants:
\[
\begin{aligned}
&(f,\, k), \quad (f,\, k)^2, \quad ((f,\, f)^2,\, k); \quad ((f,\, f)^2,\, k)^2, \quad \bigl(((f,\, f)^2,\, f),\, k\bigr),\\
&\qquad \bigl(((f,\, f)^2,\, f),\, k\bigr)^2.
\end{aligned}
\]
The last three forms are superfluous; for $((f, f)^2, k)^2$ has already
been recognized as a reducible form in no.~\XR{255} (II). The form
$\bigl(((f, f)^2, f), k\bigr)$ is reducible as the Jacobian of a Jacobian,
and in the same sense $\psi = \bigl(((f,f)^2, f), k\bigr)^2$
is also a reducible form, inasmuch as the terms of this transvectant can
be transformed by the product theorem into aggregates whose individual
terms have as factors either reducible forms or forms already admitted
to the system. One can also see this directly as follows. By the laws
of transvection of no.~\XR{44}, since $(f, f)^5 = k^{(1)} = 0$, we have
\[
\bigl(((f, f)^2, f), k\bigr)^2 = G_0 + \sum(T^{(1)}, k)^1 + \sum(T^{(2)}, k)^0 + \sum(T, k^{(2)})^0,
\]
where the initial term is $G_0 = (ab)^2 (ak)^2 (ac) a_x b_x^4 c_x^5 k_x^2$ and $T^{(1)}, T^{(2)}$;
$k^{(1)}, k^{(2)}$ are forms that arise from $T = ((f, f)^2, f)$ and $k = (f, f)^4$,
respectively, by one and two convolutions. The last sum on the right
has only the one summand $T \cdot A$; all the summands of the second sum
decompose into products of which one factor is the form $k$.
The forms $T^{(1)}$ in the first sum are
\[
\begin{aligned}
(ab)^3 (ac) a_x^2 b_x^3 c_x^5 &= \tfrac{1}{2} (ab)^3 a_x^2 b_x^2 c_x^5 \{(ac) b_x - (bc) a_x\} = \tfrac{1}{2} k \cdot f\\[4pt]
(ab)^2 (ac)^2 a_x^2 b_x^4 c_x^4 &= \tfrac{1}{4} \{(ab)^2 c_x^2 + (ac)^2 b_x^2 - (bc)^2 a_x^2\}^2 a_x^2 b_x^2 c_x^2 = \tfrac{1}{2} k \cdot f\\[4pt]
(ab)^2 (ac) (bc) a_x^2 b_x^3 c_x^4 &= \tfrac{1}{2} \{(ac)^2 b_x^2 + (bc)^2 a_x^2 - (ab)^2 c_x^2\} (ab)^2 a_x^2 b_x^2 c_x^2 = 0,
\end{aligned}
\]
and hence the forms $(T^{(1)}, k)^1$ likewise have one of the forms $k$
or $f$ as a factor, unless they vanish.\footnote{Translator's note: In the third line of the preceding display, the exponent of \ensuremath{a_x} on the left should be 3, and the exponent of the final \ensuremath{c_x} in the middle expression should be 4. Convolving the \ensuremath{b_x} and \ensuremath{c_x} factors of the term of \ensuremath{T} gives the corrected left-hand side. The product theorem then gives the corrected middle expression, which vanishes by the preceding line and interchange of the two symbols \ensuremath{a} and \ensuremath{b}.}
But $G_0$ is already reducible by no.~\XR{255}, and hence the whole right-hand
side is reducible.

\Folio{282}The entire system $S \equiv 0 \bmod (ab)^4$\,\footnote{Translator's note: Read \ensuremath{(ak)^4}, as in the heading of no.~\XR{259}.} accordingly consists of the
ten forms:
\[
\left.
\begin{array}{l}
f, \quad (f, f)^2, \quad ((f, f)^2, f)\\[2pt]
k, \quad (f, k), \quad (f, k)^2, \quad ((f, f)^2, k)\\[2pt]
A, \quad B, \quad C.
\end{array}
\right\}\ S
\]

\Art{260}{260}{260. Transvecting this system S with l = (ak)\^{}4 ax\^{}2}\textit{Transvecting this system $S$ with $l = (ak)^4 a_x^2$.} Our
last task is therefore to study the transvectants of the seven covariants
of this system with the covariant
\[
l = (ak)^4 a_x^2
\]
There is no need here to transvect products of these forms with $l$.
For all seven covariants are of even order, and therefore decomposable
terms could be formed in every transvectant of a product of these forms
with powers of $l$.

We need therefore only transvect the first power of each of the seven
covariants with powers of $l$.

The form $f$ thus yields the six new forms
\[
(f, l), \quad (f, l)^2, \quad (f, l^2)^3, \quad (f, l^2)^4, \quad (f, l^3)^5, \quad (f, l^3)^6.
\]

The form $(f, f)^2$ gives rise to only one new form,
\[
((f, f)^2, l)
\]
for the reducent $(ab)^2 (al)^2$ occurs in the second transvectant
already. [Cf. no.~\XR{257} (IV)].

From the transvectants of $((f, f)^2, f)$ with $l$ no new forms arise
at all; for the first is reducible as the Jacobian of a Jacobian, and
all the others have the reducent $(al)^2 (ab)^2$.

The transvectants
\[
(k, l), \quad (k, l)^2, \quad (k, l^2)^3,
\]
also arise as further forms of the system, while the invariant $(k, l^2)^4$
is reducible by (V) of no.~\XR{258}.

Of the transvectants of the form $(f, k)$ with powers of $l$, the odd
ones yield superfluous forms. For they contain, respectively, terms
such as the following:\footnote{Translator's note: In the second line, \ensuremath{l_x} should read \ensuremath{l_{1x}}. Both factors of the first quadratic symbol have already entered the bracket \ensuremath{(al)^2}; the remaining linear factor belongs to the second quadratic symbol.}
\[
\begin{aligned}
&(ak) (al) l_x a_x^4 k_x^3\\
&(ak) (al)^2 (al_1) l_x a_x^2 k_x^3\\
&(ak) (al)^2 (al_1)^2 (al_2) l_{2x} k_x^3\\
&(ak) (al)^2 (al_1)^2 (al_2) (kl_3)^2 l_{2x} k_x,
\end{aligned}
\]
\Folio{283}which by the product theorem are always reducible to other forms of the
system. For example, we have:\footnote{Translator's note: The first line needs a factor 2 on the left, and the last term of the second line should be \ensuremath{-f\cdot(k,l)^2}. The three squared products in braces are obtained by expanding the square of the bracket identity; the negative term, on multiplication by the common factor outside the braces, contains \ensuremath{a_x^6}, which represents \ensuremath{f}.}
\[
\begin{aligned}
(ak) (al) k_x l_x \cdot a_x^4 k_x^2 &= a_x^4 k_x^2 \{(ak)^2 l_x^2 + (al)^2 k_x^2 - (kl)^2 a_x^2\}\\
&= (f, k)^2 \cdot l + (f, l)^2 \cdot k - (f, l)^2 \cdot (k, l)^2.
\end{aligned}
\]
The even transvectants, on the other hand, yield four new forms:
\[
((f, k), l)^2, \quad ((f, k), l^2)^4, \quad ((f, k), l^3)^6, \quad ((f, k), l^4)^8.
\]
To these is added, as a further covariant, the first transvectant of the
sixth covariant $(f, k)^2$ with $l$, that is, the form
\[
((f, k)^2, l),
\]
while its second transvectant is already reducible on account of the
reducent $(ak)^2 (al)^2$.

Finally, the seventh covariant $((f, f)^2, k)$ yields no further new
form. For its first transvectant with $l$ is reducible as a Jacobian
by the theorem already cited several times, and every further one has
the reducent $(ab)^2 (al)^2$.

\Art{261}{261}{261. Table of the forms of the system (A\^{}(2))}\textit{Table of the forms of the system $(A^{(2)})$.} The
totality of the forms of the complete system of $f = a_x^6$ is thus
given by the following 26 forms.

1) four even invariants:
\[
A, \ B, \ C, \ (f, l^3)^6 \text{ and one skew invariant } ((f, k), l^4)^8;
\]

2) six quadratic covariants:\footnote{Translator's note: A comma is missing after \ensuremath{(k,l^2)^3}. This and \ensuremath{(f,l^3)^5} are separate quadratic covariants, not factors of a single entry.}
\[
l, \ (k, l)^2, \ (f, l^2)^4, \ (k, l^2)^3 \ (f, l^3)^5, \ ((f, k), l^3)^6;
\]

3) five quartic forms:
\[
k, \ (f, l)^2, \ (k, l), \ (f, l^2)^3, \ ((f, k), l^2)^4;
\]

4) five covariants of order six in $x$:\GNoteText{$(f, k)^2 = p$ in Clebsch's ``Binary Forms''.}
\[
f, \ (f, k)^2,\GMark  \ (f, l), \ ((f, k)^2, l), \ ((f, k), l)^2;
\]

5) three covariants of order eight:
\[
(f, f)^2, \ (f, k), \ ((f, f)^2, l);
\]

6) one covariant of order ten and one of order twelve, namely:
\[
((f, f)^2, k), \ \text{respectively} \ ((f, f)^2, f).
\]

\SecMark{Relations between the forms of the system of f=ax\^{}6}\GSec{27}{Relations between the forms of the system of $f=a_x^6$.}

\Art{262}{262}{262. Introduction of terms of transvectants into the system}\textit{Introduction of terms of transvectants into the system.}
Now that the preceding investigations have brought us into possession
of all the forms of the complete system of $f = a_x^6$,
\Folio{284}we are faced with the task of replacing these forms, where necessary,
by single-term symbolic products that appear particularly suitable
for symbolic calculation. This applies in particular to the five
invariants of the system, as well as to the six simplest covariants,
i.e. to the six quadratic forms.

The first three invariants are already simple symbolic products,
namely
\[
\begin{aligned}
A &= (ab)^6, \quad B = (kk_1)^4,\\
C &= (kk_1)^2 (kk_2)^2 (k_1k_2)^2;
\end{aligned}
\]
these we shall retain. In place of the transvectants
$(f, l^3)^6$, $((f, k), l^4)^8$, on the other hand, we shall introduce
symbolic products that arise from the simultaneous system of the six
quadratic covariants.

Of the quadratic covariants, the two forms $l$ and $(k, l)^2$ are
each represented by a simple symbolic product; we replace each of
the others by one of its terms.

\Art{263}{263}{263. The quadratic forms}\textit{The quadratic forms.} Just as the linear covariants play an
important part for the form of order five, the quadratic covariants do
here. Here too the simultaneous system is known in advance, and the
first task is to ascertain its relation to the complete system of
$f = a_x^6$. This task, however, coincides with the one just stated:
to replace the more complicated quadratic covariants by simple
symbolic products. If, besides
\weq{1}{(ak)^4 a_x^2 = l, \quad (k, l)^2 = (kl)^2 k_x^2 = m,}
which we retain a priori, we also put
\[
(k, m)^2 = n,
\]
then we find that the Jacobians occurring in the system of these three
forms $l, m, n$,
\weq{2}{\lambda = (m, n), \quad \mu = (n, l), \quad \nu = (l, m)}
are terms of $(k, l^2)^3$ respectively $(f, l^3)^5$, $((f, k), l^3)^6$,
while $n$ can take the place of the transvectant $(f, l^2)^4$.
For from the relation [no.~\XR{258} (I)]
\[
(f, l)^2 = 2\Delta + \tfrac{1}{3} A \cdot k
\]
one obtains, by taking the second transvectant with $l$, the relation
\[
(f, l^2)^4 = 2(\Delta, l)^2 + \tfrac{1}{3} A (k, l)^2.
\]
Here, by our notation (1), $(k, l)^2 = m$; the first
\Folio{285}term on the right, however, is obtained as the second transvectant of
$\Delta=(k,\ k)^2$ with $l$ from the series expansion
\[
(kk_1)^2 k_x^2 k_{1y}^2 = \Delta_{y^2} + \frac{1}{3} B (yx)^2 ,
\]
by replacing $y$ therein by $l$; one obtains
\[
(kk_1)^2 (k_1 l)^2 k_x^2 = (\Delta,\ l)^2 + \frac{1}{3} B \cdot l_x^2
\]
or
\[
\big((k,\ l)^2,\ k\big)^2 = (\Delta,\ l)^2 + \frac{1}{3} B \cdot l
\]
or
\weq{3}{(m,\ k)^2 = n = (\Delta,\ l)^2 + \frac{1}{3} B \cdot l.}
It follows that
\weq{4}{(f,\ l^2)^4 = 2n - \frac{2B}{3}\cdot l + \frac{A}{3} m,}
and hence $(f,\ l^2)^4$ can be replaced by $n$.

Further, we have:\footnote{Translator's note: In the first line, \ensuremath{l_x} should read \ensuremath{l_{1x}}; in the second, it should read \ensuremath{l_{2x}}. In each product the free linear factor belongs to the copy of the quadratic that occurs only once in the brackets.}
\[
\begin{aligned}
(k,\ l^2)^3 &= \frac{2}{2} (kl)^2(kl_1)k_xl_x = \big((k,\ l)^2,\ l\big) = (m,\ l) = -\nu\\[4pt]
(f,\ l^3)^5 &= \frac{3}{3} (al)^2(al_1)^2(al_2)a_xl_x = \big((f,\ l^2)^4,\ l\big)\\
&= \Big(2n-\frac{2}{3}Bl+\frac{1}{3}Am,\ l\Big) = 2(n,\ l)+\frac{1}{3}A(m,\ l)\\
&= 2\mu-\frac{A}{3}\nu,
\end{aligned}
\]
and finally
\[
\begin{aligned}
-(ak)(al)^2(al_1)^2(kl_2)^2a_xk_x &= \big((kl_2)^2k_x^2,\ (al)^2(al_1)^2a_x^2\big)\\
&= \big(m,\ (f,\ l^2)^4\big)\\
&= \Big(m,\ 2n-\frac{2B}{3}l+\frac{A}{3}m\Big) = 2(m,\ n)+\frac{2}{3}B(l,\ m)\\
&= 2\lambda+\frac{2}{3}B\nu.
\end{aligned}
\]
The symbolic product on the left is a term of the transvectant
$\big((f,\ k),\ l^3\big)^6$, and this establishes the linear relation of
$\lambda$ to this form of the system.

The six quadratic covariants of the system are therefore replaced,
in order, by the forms:
\[
\begin{aligned}
&l = (ak)^4a_x^2, \quad m = (kl)^2k_x^2, \quad n = (km)^2k_x^2 = (kl)^2(kk_1)^2k_{1x}^2\\
&\lambda = (m,\ n), \quad \mu = (n,\ l), \quad \nu = (l,\ m)
\end{aligned}
\]

\NextFolio{286}\Art{264}{264}{264. The five invariants}\textit{The five invariants.} Of the forms
\[
(f,\ f)^6,\quad (k,\ k)^4,\quad \big((k,\ k)^2,\ k\big)^4,\quad (f,\ l^3)^6,\quad \big((f,\ k),\ l^4\big)^8
\]
the first three are retained, as already mentioned at the outset.
We replace the fourth by the invariant $(l,\ n)^2 = A_{ln} = D$,
and the fifth by the combinant $-(lm)(mn)(nl) = R$.
For as regards the form $(f,\ l^3)^6$, we have:
\[
\begin{aligned}
(f,\ l^3)^6 &= (al)^2(al_1)^2(al_2)^2 = \big((al)^2(al_1)^2a_x^2,\ l_{2x}^2\big)^2\\
&= \big((f,\ l^2)^4,\ l\big)^2 = \Big(2(\Delta,\ l)^2+\frac{A}{3}m,\ l\Big)^2\\
&= \Big(2n-\frac{2}{3}Bl+\frac{A}{3}m,\ l\Big)^2\\
&= 2(n,\ l)^2-\frac{2}{3}B(l,\ l)^2+\frac{1}{3}A(m,\ l)^2.
\end{aligned}
\]
This equation shows that the form $(n,\ l)^2 = A_{ln}$ may indeed
take the place of $(f,\ l^3)^6$.

With regard to the invariant $\big((f,\ k),\ l^4\big)^8$, it follows
that it can differ from the form $R=-(lm)(mn)(nl)$ only by a numerical
factor. For in the system of $f=a_x^6$ there occurs only this one
fundamental skew invariant, and it is of degree 15 in the coefficients
of $f$. But the form $R$ is likewise a skew invariant and of degree 15
in the coefficients; hence it can only be a linear function of the
former, i.e.
\[
R = \varrho\cdot\big((f,\ k),\ l^4\big)^8.
\]
The five invariants of the system can accordingly be represented by
the symbolic products
\[
\begin{aligned}
&A=(ab)^6,\quad B=(kk_1)^4\\
&C=(kk_1)^2(k_1k_2)^2(k_2k)^2,\quad D=A_{ln}\\
&R=-(lm)(mn)(nl).
\end{aligned}
\]

\Art{265}{265}{265. The second transvectants of Δ and k with the quadratic forms l, m, n}\textit{The second transvectants of $\Delta$ and $k$ with the
quadratic forms $l$, $m$, $n$.} Besides the fundamental quadratic
forms, we are interested in a number of other covariants of order two,
which we shall calculate in what follows. These are in the first
place the second transvectants of $\Delta$ and $k$ with $l$, $m$, $n$,
insofar as they have not already been considered.

As regards the transvectants of $k$, we had
\weq{1}{\left.\begin{aligned}
&(k,\ l)^2 = m\,, \quad (k,\ m)^2 = n\\
\text{In addition, we obtain}\quad &(k,\ n)^2 = \frac{Bm}{2}+\frac{Cl}{3}.
\end{aligned}\right\}}
\Folio{287}For we have
\[
(k,\ n)^2 = (kn)^2k_x^2 = (kk_1)^2(k_1m)^2k_x^2 = (kk_1)^2(k_1k_2)^2(k_2l)^2k_x^2.
\]
By the laws of series expansion, however, we have
\[
(kk_1)^2(k_1k_2)^2k_{2y}^2k_x^2 = \frac{1}{2}Bk_{y^2}+\frac{1}{3}C(yx)^2
\]
and from this the preceding relation follows immediately for $y=l$.
Of the second transvectants of the form $\Delta$ with $l$, $m$, $n$,
$(\Delta,\ l)^2$ has already been calculated [no.~\XR{263} (3)]. We had
\weq{2}{\left.\begin{aligned}
&(\Delta,\ l)^2 = n-\frac{B}{3}l.\\
\text{In addition we find:}\quad &(\Delta,\ m)^2 = \frac{B}{6}m+\frac{C}{3}l\\
&(\Delta,\ n)^2 = \frac{B}{6}n+\frac{C}{3}m.
\end{aligned}\right\}}
We obtain the second of these relations from the series expansion
\weq{$\alpha$}{(k\Delta)^2k_y^2\Delta_x^2 = \frac{B}{6}k_{y^2}+\frac{C}{3}(yx)^2}
by replacing $y$ by $l$ and then replacing $(k\Delta)^2(kl)^2\Delta_x^2 = \big((\Delta,\ (kl)^2k_x^2\big)^2$ by $(\Delta,\ m)^2$,\footnote{Translator's note: The parenthesis immediately before the first \ensuremath{\Delta} of the transvectant is superfluous.} while the third follows from the
same expansion $(\alpha)$ for $y=m$.

\Art{266}{266}{266. The transvectants of f with products of l, m, n}\textit{The transvectants of $f$ with products of $l$, $m$, $n$.}
A further series of quadratic covariants is furnished by the fourth
transvectants of $f$ with $l^2$, $lm$, $ln$, $m^2$, $mn$, $n^2$. The first
three follow immediately by taking the second transvectant of the
relation already given:
\[
(f,\ l)^2 = 2\Delta + \frac{A}{3}k
\]
with $l$, $m$ and $n$, using the relations (1) and (2) just obtained.
The result is:
\weq{3}{\left.\begin{aligned}
(f,\ l^2)^4 &= -\frac{2}{3}Bl+\frac{A}{3}m+2n\\
(f,\ lm)^4 &= +\frac{2}{3}Cl+\frac{B}{3}m+\frac{A}{3}n\\
(f,\ ln)^4 &= +\frac{1}{9}ACl+\Big(\frac{2}{3}C+\frac{1}{6}AB\Big)m+\frac{B}{3}n
\end{aligned}\right\}.}
The following investigations add three further relations:
\weq{4}{\FolioM{288}\left.\begin{aligned}
(f,\ m^2)^4 &= \Big\{\frac{1}{2}A_{lm}+\frac{AC}{9}\Big\}l+\frac{1}{6}\Big\{\frac{AB}{3}-A_{ll}\Big\}m+\frac{B}{3}n\\
(f,\ mn)^4 &= \Big\{\frac{1}{2}A_{ln}+\frac{BC}{9}\Big\}l+\frac{1}{2}\Big\{\frac{B^2}{2}+\frac{AC}{3}\Big\}m+\frac{1}{3}\Big\{\frac{AB}{6}-A_{ll}\Big\}n\\
(f,\ n^2)^4 &= \Big\{\frac{1}{2}A_{mn}-\frac{C^2}{9}\Big\}l+\Big\{A_{ln}-\frac{CB}{18}\Big\}m+\frac{1}{3}\Big\{\frac{B^2}{6}-2A_{lm}\Big\}n
\end{aligned}\right\},}
if we denote the invariants $(l,\ l)^2$, $(l,\ m)^2$, $(l,\ n)^2$, etc.,
by $A_{ll}$, $A_{lm}$, $A_{ln}$, etc., respectively.\footnote{Translator's note: In the second line of (4), the coefficients of \ensuremath{l}, \ensuremath{m}, and \ensuremath{n} should be \ensuremath{A_{ln}/2+BC/9}, \ensuremath{B^2/6+AC/9}, and \ensuremath{AB/18-A_{ll}/6}, respectively. In the third line, the coefficients of \ensuremath{m} and \ensuremath{n} should be \ensuremath{A_{ln}/2-CB/18} and \ensuremath{B^2/18-A_{lm}/3}, respectively. These are obtained by collecting the terms in the evaluations on pp.~289 and 290.}

To determine these last three transvectants, it is necessary first to
calculate $(f,\ m)^2$ and $(f,\ n)^2$. We start from the series expansion (1) already used in no.~\XR{255}:
\weq{$\beta$}{(ak)^3a_x^2k_xa_y = \frac{l}{4}(yx).}
Replacing $y$ by $l$ in it, we obtain:
\[
2(ak)^3a_x^2k_x(al)l_x = \frac{l^2}{2}.
\]
If one expands the left-hand side by the product theorem, one obtains:
\[
\begin{aligned}
\frac{l^2}{2} &= a_x^2(ak)^2\big\{(ak)^2l+(al)^2k_x^2-(kl)^2a_x^2\big\}\\
&= l^2+(ak)^2(al)^2a_x^2k_x^2-(ak)^2(kl)^2a_x^4\\
&= l^2+\big((f,\ l)^2,\ k\big)^2-\big(f,\ (kl)^2k_x^2\big)^2\\
&= l^2+\Big(2\Delta+\frac{A}{3}k,\ k\Big)^2-(f,\ m)^2\\
&= l^2+\frac{B}{3}\cdot k+\frac{A}{3}\Delta-(f,\ m)^2,
\end{aligned}
\]
hence
\weq{5}{(f,\ m)^2 = \frac{l^2}{2}+\frac{B}{3}\cdot k+\frac{A}{3}\Delta.}
If, on the other hand, in $(\beta)$ we replace $y$ by $m$, we obtain
\[
2(ak)^3(am)a_x^2k_xm_x = \frac{l\cdot m}{2}.
\]
If we again apply the product theorem to the left-hand side, we obtain:
\[
\begin{aligned}
\frac{lm}{2} &= (ak)^2a_x^2\big\{(ak)^2m_x^2+(am)^2k_x^2-(km)^2a_x^2\big\}\\
&= (f,\ k)^4\cdot m + \big((f,\ m)^2,\ k\big)^2-\big(f,\ (km)^2k_x^2\big)^2\\
&= lm+\Big(\frac{l^2}{2}+\frac{B}{3}k+\frac{A}{3}\Delta,\ k\Big)^2-(f,\ n)^2.
\end{aligned}
\]
In the middle term on the right we must calculate the transvectant
$(l^2,\ k)^2$.
\Folio{289}For this purpose we use the series:\footnote{Translator's note: The left-hand side of (II) should read \ensuremath{l_x^2l_{1y}^2}, with one copy of the quadratic in each set of variables. Subtracting the normalized polar of \ensuremath{l^2} from this product gives the stated bracket term, and it is this product that gives the left-hand side of the next display.}
\weq{II}{l_x l_y \cdot l_x l_y = (l^2)_{y^2} + \frac{1}{3} A_{ll} (yx)^2.}
If we replace $y$ by $k$ here, we obtain
\[
(lk)^2 k_x^2 \cdot l_x^2 = (l^2,\, k)^2 + \frac{1}{3}\left(2C+\frac{AB}{3}\right)k_x^4,
\]
or
\[
(l^2,\, k)^2 = lm - \frac{1}{3}\left(2C+\frac{AB}{3}\right)k.
\]
Substituting this value in (6), we obtain:\footnote{Translator's note: The reference (6) is to the last displayed equation on p.~288, which has no label in the print. Its middle term on the right is the one into which this value is substituted.}
\[
\frac{lm}{2} = lm + \left\{\frac{1}{2}\left(lm-\frac{2}{3}Ck-\frac{1}{9}ABk\right)+\frac{B}{3}\Delta+\frac{AB}{18}k\right\}-(f,\,n)^2.
\]
From this it finally follows:
\weq{7}{(f,\,n)^2 = lm - \frac{1}{3}Ck + \frac{B}{3}\Delta.}
With the aid of relations (5) and (7) one can now readily calculate the
transvectants $(f,\,m^2)^4$, $(f,\,mn)^4$, $(f,\,n^2)^4$.

We have:
\[
(f,\,m^2)^4 = \frac{1}{2}(l^2,\,m)^2+\frac{B}{3}(k,\,m)^2+\frac{A}{3}(\Delta,\,m)^2.
\]
Here, on replacing $y$ by $m$ in the series expansion (II), we obtain:
\[
(l^2,\,m)^2=(l,\,m)^2\cdot l - \frac{1}{3}A_{ll}m.
\]
Further, in (2) of no.~\XR{265} we had
\[
(\Delta,\,m)^2=\frac{B}{6}m+\frac{C}{3}l,
\]
and since, in addition, $(k,\,m)^2=n$, $(l,\,m)^2=A_{lm}$, we finally have:
\[
(f,\,m^2)^4=\frac{1}{2}\left\{A_{lm}\cdot l - \frac{1}{3}A_{ll}\cdot m\right\}+\frac{B}{3}n+\frac{A}{3}\left\{\frac{B}{6}m+\frac{C}{3}l\right\}.
\]
If, however, we take the second transvectant of relation (5) with $n$,
we obtain:\footnote{Translator's note: In the next two displays, \ensuremath{(l^2,n)} should read \ensuremath{(l^2,n)^2}. The operation here is the second transvectant with \ensuremath{n}, as is also clear from the parallel calculation with the other quadratic.}
\[
(f,\,m\cdot n)^4=\frac{1}{2}(l^2,\,n)+\frac{B}{3}(k,\,n)^2+\frac{A}{3}(\Delta,\,n)^2.
\]
From the series (II) we again obtain, for $y=n$,
\[
(l^2,\,n)=(l,\,n)^2\cdot l - \frac{1}{3}A_{ll}n.
\]
Thus, taking account of relations (1) and (2) of no.~\XR{265}, the
transvectant is
\[
(f,\,mn)^4=\frac{1}{2}\left\{A_{ln}l-\frac{1}{3}A_{ll}n\right\}+\frac{B}{3}\left(\frac{B}{2}m+\frac{C}{3}l\right)+\frac{A}{3}\left(\frac{B}{6}n+\frac{C}{3}m\right).
\]
Finally, from equation (7) we obtain:\footnote{Translator's note: Here and in the ensuing evaluation on p.~290, the left-hand side should be \ensuremath{(f,n^2)^4}, not \ensuremath{(f,n^2)^2}. Taking the second transvectant of (7) with \ensuremath{n} gives the fourth transvectant of \ensuremath{f} with \ensuremath{n^2}.}
\[
(f,\,n^2)^2=(lm,\,n)^2-\frac{1}{3}C(k,\,n)^2+\frac{B}{3}(\Delta,\,n)^2.
\]
\Folio{290}To calculate the first term on the right-hand side, we use the series
\[
lm_y^2+ml_y^2=2(lm)_{y^2}+\frac{2}{3}A_{lm}(yx)^2.
\]
If we replace $y$ by $n$ here, we obtain:
\[
2(lm,\,n)^2=lA_{mn}+mA_{ln}-\frac{2}{3}A_{lm}n.
\]
Thus we have
\[
\begin{aligned}
(f,\,n^2)^2&=\frac{1}{2}\left\{A_{mn}l+A_{ln}m-\frac{2}{3}A_{lm}n\right\}-\frac{C}{3}\left\{\frac{C}{3}l+\frac{B}{2}m\right\}\\
&\quad+\frac{B}{3}\left\{\frac{B}{6}n+\frac{C}{3}m\right\}.
\end{aligned}
\]
With this we shall conclude the calculation of quadratic covariants
of the form of order six, and pass on to the calculation of the
invariants of the fundamental quadratic covariants.

\Art{267}{267}{267. Calculation of the invariants of the simultaneous system l, m, n}\textit{Calculation of the invariants of the simultaneous system $l$, $m$, $n$.}
Besides the skew invariant $R=(lm)(mn)(ln)$, the three quadratic
covariants possess six simultaneous invariants (cf. no.~\XR{131})
\[
A_{ll},\quad A_{lm},\quad A_{ln},\quad A_{mm},\quad A_{mn},\quad A_{nn},
\]
which we shall now express in terms of the fundamental invariants of
the system of $f=a_x^6$.

We had already obtained (cf. no.~\XR{258} and no.~\XR{264})
\weq{1}{\left.\begin{aligned} A_{ll}&=2C+\frac{1}{3}AB\\ A_{lm}&=(k,\,l^2)^4=\frac{2}{3}(B^2+AC)\\ A_{ln}&=D. \end{aligned}\right\}.}
In addition we find:
\weq{2}{\left.\begin{aligned} A_{mm}&=D\\ A_{mn}&=\frac{1}{3}\left\{B^3+2C^2+\frac{4}{3}ABC\right\}\\ A_{nn}&=\frac{1}{2}BD+\frac{2}{9}C(B^2+AC) \end{aligned}\right\}.}
For we have:\footnote{Translator's note: In the last display, the second argument of the final transvectant should be \ensuremath{m}, not \ensuremath{l}. The preceding expression already has \ensuremath{m} as its second argument; substituting for the first argument gives the value of \ensuremath{A_{nn}} in (2).}
\[
\begin{aligned}
A_{mm}&=((k,\,l)^2,\,m)^2=(k,\,ml)^4=((k,\,m)^2,\,l)^2=(n,\,l)^2\\
A_{mn}&=((k,\,l)^2,\,n)^2=(k,\,nl)^4=((k,\,n)^2,\,l)^2=\left(\frac{B}{2}m+\frac{C}{3}l,\ l\right)^2\\
A_{nn}&=((k,\,m)^2,\,n)^2=(k,\,mn)^4=((k,\,n)^2,\,m)^2=\left(\frac{B}{2}m+\frac{C}{3}l,\ l\right)^2.
\end{aligned}
\]

\NextFolio{291}\Art{268}{268}{268. The relations for the skew invariant}\textit{The relations for the skew invariant.} It follows directly from the theory of simultaneous quadratic forms that (cf. no.~\XR{133}) $R$ can also be represented by
\[
R=A_{l\lambda}=A_{m\mu}=A_{n\nu},
\]
and further that there must be a relation between $R^2$ and the other fundamental covariants, obtained from
\[
2R^2=\begin{vmatrix} A_{ll}, & A_{lm}, & A_{ln} \\ A_{ml}, & A_{mm}, & A_{mn} \\ A_{nl}, & A_{nm}, & A_{nn} \end{vmatrix}
\]
by substituting the values of the elements of the determinant calculated in no.~\XR{267}.

I shall not give any further relations. The numerous relations already obtained in the theory of quadratic forms can be transferred directly to the present case. In like manner one could use the theory of quartic forms to establish relations between the covariants of order four in the system.

\SecMark{The discriminant of the sextic and irrational relations}\GSec{28}{The discriminant of the sextic and irrational relations.}

\Art{269}{269}{269. Preliminary investigations}\textit{Preliminary investigations.} The first calculation of the discriminant of a form of order six is due to \gesperrt{Brioschi}. He used the general differential equations satisfied by invariants and then characterized the discriminant by adding special equations that are satisfied only by discriminants (Crelle's Journal, vol. 53. Cf. also Faà di Bruno, ``Theory of Binary Forms'', German translation by Walter, p.~275).

Exact knowledge of the complete system of $f$, however, enables us here again to follow the direct method already used several times (cf. the discriminants of forms of orders four and five), by asking:
\begin{quote}
``What relation holds between the invariants $A$, $B$, $C$, $D$, when $f=\alpha_x^2\cdot\varphi$, where $\alpha_x$ is a linear form and $\varphi$ a quartic form?''
\end{quote}

As in the case of the form of order five, and indeed in general (cf. no.~\XR{99}), the following four important relations follow from the assumption $f=\alpha_x^2\cdot\varphi$:
\begin{gather*}
\FolioM{292}(a\alpha)^6=0,\quad (a\alpha)^5a_x=0, \tag{1}\\
(a\alpha)^4a_x^2=\lambda\cdot\alpha_x^2, \tag{2}\\
\frac{5}{2}(ab)^2(a\alpha)^4b_x^4 - \frac{5}{2}(k\alpha)^2k_x^2\cdot\alpha_x^2=\frac{1}{3}A\cdot\alpha_x^4, \tag{3}
\end{gather*}
where equation (3) is obtained from $(a\alpha)^4a_x$ by the series expansion given in no.~\XR{99}.\footnote{Translator's note: Read \ensuremath{(a\alpha)^5a_x}, the vanishing product in (1). The printed product has only five occurrences of the sextic symbol \ensuremath{a}. Substituting \ensuremath{b} for \ensuremath{x} in the vanishing product and multiplying by \ensuremath{b_x^5} gives \ensuremath{(ab)(a\alpha)^5b_x^5=0}; its polar expansion, combined with that of \ensuremath{(ab)^2(a\alpha)^4b_x^4}, gives (3).} The value of the parameter $\lambda$ is likewise calculated as before. We replace $x$ in (2) by $b$ and multiply by $b_x^4$; we then obtain:
\[
(a\alpha)^4(ab)^2b_x^4=\lambda\cdot(f,\,\alpha^2)^2
\]
and hence, by (3),
\weq{4}{\lambda\cdot(f,\,\alpha^2)^2=(k\alpha)^2k_x^2\cdot\alpha_x^2+\frac{2}{15}A\cdot\alpha_x^4.}
If, however, we take the second transvectant of this relation with $\alpha_x^2$, then in conjunction with equation (2) we obtain directly:
\weq{5}{\lambda^2=\frac{1}{6}(k\alpha)^4.}
The next task would again be to find a relation for the first transvectant $(f,\,\alpha)$ and, on the basis of the transvectants of $f$ and $\alpha$ thus calculated, to relate the system of simultaneous invariants of $f$ and $\alpha$ to the invariants $A$, $B$, $C$, $D$. Here, however, it turns out that it is particularly the higher transvectants of $k$, $\Delta$, and $l$ with $\alpha$ that play the most important part, and we therefore seek from the outset to relate them to the general system of forms.

\Art{270}{270}{270. Calculation of (lα)\^{}2 and (Δα)\^{}2}\textit{Calculation of $(l\alpha)^2$ and $(\Delta\alpha)^2$.} To calculate the transvectants of $l$ with $\alpha$, the most convenient course is to use relation (4), taking its third transvectant with $k$. This gives:
\weq{1}{\begin{aligned} \lambda(a\alpha)^2(ak)^3a_xk_x&=\frac{1}{2}\left\{(kk_1)^2(\alpha k_1)\alpha_x+(kk_1)(\alpha k_1)^2k_x\right\}(k\alpha)^2k_{1x}-\frac{2}{15}A(k,\,\alpha^3)^3\alpha_x\\ &=-\frac{1}{2}(\Delta,\,\alpha^3)^3\alpha_x-\frac{2}{15}A(k,\,\alpha^3)^3\alpha_x,\end{aligned}}
since the second term within the braces on the right vanishes identically and $\Delta=(kk_1)^2k_x^2k_{1x}^2$. On the other hand, since by no.~\XR{253} $(f,\,k)^3=0$, we have
\[
(ak)^3a_y^2k_xa_x=-\frac{1}{2}l_xl_y\cdot(xy),
\]
and consequently
\weq{2}{(a\alpha)^2(ak)^3a_xk_x=\frac{1}{2}(l,\,\alpha)\cdot\alpha_x.}
Substituting this value in (1), we obtain, after division by $\frac{1}{2}\alpha_x$:
\weq{3}{\lambda\cdot(l,\,\alpha)=-\left\{(\Delta,\,\alpha^3)^3+\frac{4}{15}A\cdot(k,\,\alpha^3)^3\right\}}
\Folio{293}and from this, by transvecting once more with $\alpha$:
\weq{4}{\lambda\cdot(l,\ \alpha^2)^2=-\left\{(\Delta,\ \alpha^4)^4+\frac{4}{15}A\cdot(k,\ \alpha^4)^4\right\}.}
A second equation between $(l\alpha)^2$ and $(\Delta\alpha)^4$ is obtained by
taking the fourth transvectant of relation (4) with the form $k$, namely
\weq{5}{\lambda\cdot(l\alpha)^2=(\Delta,\ \alpha^4)^4+\frac{2}{15}A\cdot(k,\ \alpha^4)^4.}
Adding the two equations, we obtain, since $(k\alpha)^4=6\lambda^2$,
\weq{6}{(l\alpha)^2=-\frac{2}{5}A\cdot\lambda,}
and subtracting them, we obtain
\[
(\Delta\alpha)^4=-\frac{6}{5}A\cdot\lambda^2.
\]
Now equation (3) can also be written in the form
\[
\left(\lambda\cdot l+(\Delta,\ \alpha^2)^2+\frac{4}{15}A\cdot(k,\ \alpha^2)^2,\ \alpha\right)=0,
\]
i.e. (cf. no.~\XR{99}), the quadratic form
\[
\lambda\cdot l_x^2+(\Delta\alpha)^2\Delta_x^2+\frac{4A}{15}(k\alpha)^2k_x^2
\]
is a power of $\alpha$; hence, if $\varrho$ is a constant of proportionality,
we have the relation
\weq{7}{\varrho\cdot\alpha_x^2-\lambda\cdot l_x^2=(\Delta\alpha)^2\Delta_x^2+\frac{4}{15}A\cdot(k\alpha)^2k_x^2.}
We find the constant $\varrho$ at once by taking the second transvectant of this relation (7) with itself. Since
\[
(l,\ l)^2=2C+\frac{1}{3}AB,
\]
the value on the left is:
\weq{8}{-2\lambda\cdot\varrho(l\alpha)^2+\lambda^2\left(2C+\frac{1}{3}AB\right);}
on the right, on the other hand, we obtain:
\[
(\Delta\alpha)^2(\Delta_1\alpha)^2(\Delta\Delta_1)^2+\frac{8}{15}A\cdot(\Delta\alpha)^2(k\alpha)^2(\Delta k)^2+\frac{16}{225}A^2\cdot(k\alpha)^2(k_1\alpha)^2(kk_1)^2,
\]
or, since by the theory of quartic forms $(\Delta,\ k)^2=\frac{B}{6}k$
and $(\Delta,\ \Delta)^2=\frac{C}{3}k-\frac{B}{6}\Delta$:
\weq{9}{\frac{C}{3}(k\alpha)^4-\frac{B}{6}(\Delta\alpha)^4+\frac{8}{90}AB\cdot(k\alpha)^4+\frac{16}{225}A^2\cdot(\Delta\alpha)^4.}
Substituting in (8) and (9) the values of $(k\alpha)^4$, $(\Delta\alpha)^4$, and $(l\alpha)^2$,
and equating the two expressions, we obtain after a simple reduction:
\weq{10}{\varrho=\frac{1}{2}B-\frac{8}{75}A^2.}

\NextFolio{294}\Art{271}{271}{271. The discriminant}\textit{The discriminant.} Relation (7) now also enables us to
relate the invariant $D=(mm_1)^2$ to the simultaneous invariants
$(\Delta\alpha)^4$ and $(k\alpha)^4$, and thereby attain the object of our inquiry.
For if we take the second transvectant of the said relation (7) with $k$,
we first obtain, since $(k,\ l)^2=m$:
\weq{1}{\varrho\cdot(k,\ \alpha^2)^2-\lambda\cdot m=(\Delta\alpha)^2(\Delta k)^2k_x^2+\frac{4}{15}A\cdot(k\alpha)^2(k_1k)^2k_x^2.}
The values of the two terms on the right are obtained from the corresponding
series expansions:
\[
\begin{aligned}
(\Delta k)^2\Delta_y^2k_x^2 &= \{(\Delta,\ k)^2\}_{y^2}+\frac{1}{3}(\Delta,\ k)^4(yx)^2=\frac{B}{6}k_x^2k_y^2+\frac{C}{3}(yx)^2\\
(kk_1)^2k_x^2k_{1y}^2 &= \{(k,\ k)^2\}_{y^2}+\frac{1}{3}(k,\ k)^4(xy)^2=\Delta_x^2\Delta_y^2+\frac{B}{3}(yx)^2,
\end{aligned}
\]
by replacing $y$ in them by $\alpha$. Substituting these values in (1)
and replacing $\varrho$ by $\frac{1}{2}B-\frac{8}{75}A^2$, we obtain,
after multiplication by $-3$:
\[
3\lambda m=\left(B-\frac{8}{25}A^2\right)(k\alpha)^2k_x^2-\frac{4}{5}A\cdot(\Delta\alpha)^2\Delta_x^2-\left(C+\frac{4}{15}AB\right)\alpha_x^2.
\]
If we now form the Hessian on both sides of the equation
\[
3\lambda m=P\cdot(k\alpha)^2k_x^2+Q\cdot(\Delta\alpha)^2\Delta_x^2+R\cdot\alpha_x^2
\]
we obtain
\[
\begin{aligned}
9\lambda^2D &= P^2(\Delta\alpha)^4+Q^2((\Delta,\ \Delta)^2,\ \alpha^4)^4\\
&\quad+2P\cdot Q\cdot((\Delta,\ k)^2,\ \alpha^4)^4+2P\cdot R\cdot(k\alpha)^4+2QR(\Delta\alpha)^4.
\end{aligned}
\]

Replacing $(\Delta,\ \Delta)^2$ and $(\Delta,\ k)^2$ in this expression by their values
$\frac{C}{3}k-\frac{B}{6}\Delta$ and $\frac{B}{6}k$, respectively, and then collecting terms according to the transvectants
$(\Delta\alpha)^4$ and $(k\alpha)^4$, we obtain:
\[
9\lambda^2D=(\Delta\alpha)^4\left\{P^2-\frac{B}{6}Q^2+2QR\right\}+(k\alpha)^4\left\{\frac{C}{3}\cdot Q^2+\frac{B}{3}\cdot PQ+2PR\right\}
\]
or, if we now substitute the values of $(\Delta\alpha)^2$, $(k\alpha)^2$, $P$, $Q$, and $R$
and divide by $\lambda^2$\,\footnote{Translator's note: Read \ensuremath{(\Delta\alpha)^4} and \ensuremath{(k\alpha)^4} in place of the two bracket squares. These are the factors in the preceding equation, and it is their values \ensuremath{-\frac{6}{5}A\lambda^2} and \ensuremath{6\lambda^2} that are substituted.}:
\[
\begin{aligned}
9D &= -\frac{6}{5}A\left\{B^2-\frac{8}{25}\cdot A^2B+\frac{64}{625}A^4+\frac{8}{5}AC\right\}\\
&\quad+6\left\{\frac{4}{3}\cdot\frac{16}{25}A^2C-\frac{4}{5}AB^2+\frac{32}{125}A^3B-2BC\right\}.
\end{aligned}
\]
This is the relation among the invariants entailed by the assumption $f=\alpha_x^2\cdot\varphi$.
We can put it into the simpler form by setting $\frac{2}{5}A=A_1$:
\[
\FolioM{295}12A_1^5-30A_1^3B-20A_1^2C+15A_1B^2+12BC+9D=0,
\]
and the left-hand side of this equation must be taken as the discriminant
of $f$, with which it also agrees in its degree in the coefficients.

\Art{272}{272}{272. Irrational relations among combinants}\textit{Irrational relations among combinants.} Before leaving the investigation
of relations among covariants and invariants, I wish to point out a kind of
irrational relation among combinants to which \gesperrt{Brill}, \gesperrt{Stephanos}, \gesperrt{Meyer},
and \gesperrt{Stroh} have already drawn attention.

If $f=r_x^n$ and $\varphi=s_x^n$ are two binary forms of the $n^{\mathrm{th}}$ order,
then by a theorem of Gordan (cf. no.~\XR{68} and Math. Ann.
vol. V) every combinant of the two forms is a covariant of Cayley's expression
\[
\Psi=f(x)\varphi(y)-\varphi(x)f(y),
\]
and hence of its elementary covariants. In our case these elementary covariants are
the odd transvectants of $f$ with $\varphi$, since the even transvectants cancel
one another; that is, the forms:
\[
(f,\ \varphi),\quad (f,\ \varphi)^3,\quad (f,\ \varphi)^5\ \ldots\ \text{etc.}
\]
But these covariants cannot be independent of one another.
For if $\varphi$ is proportional to $f$, then $\Psi$ vanishes, and with it all the
elementary covariants; conversely, if $\Psi$ is identically zero, then
$f=\varrho\cdot\varphi$, where $\varrho$ is a constant. But it is well known that
for $f$ and $\varphi$ to be proportional it is already sufficient that their
Jacobian $(f,\ \varphi)$ vanish identically. If, then, the vanishing of the first
elementary covariant alone entails the vanishing of $\Psi$ and with it of all
the remaining elementary covariants, the latter can no longer be independent
of $(f,\ \varphi)$. Rather, the coefficients of the later transvectants
must be homogeneous and irrational functions of the coefficients of $(f,\ \varphi)$.

We may therefore ask: What are these relations among the coefficients,
and how are they obtained? To answer the second question we can follow a
method already used several times. We form a covariant of
$(f,\ \varphi)$ by transvecting this form with itself, and see whether the
resulting form can also be represented as a simultaneous covariant by a transvectant
of $F=(f,\ \varphi)$ with one of the other elementary covariants.
This is certainly the case if, for example, a term of the transvectant
$(F,\ F)^\nu$ vanishes, since one knows that any term of a transvectant
can be expanded in that transvectant and lower transvectants
of $F$ with other forms.

\Folio{296}Now such a term occurs already for $\nu=4$, i.e. in $(F,\ F)^4$.
If $F=(f,\ \varphi)=(rs)r_x^{n-1}s_x^{n-1}$, it is the term
\[
(rs)(r_1s_1)(rr_1)(sr_1)(rs_1)(ss_1)r_x^{n-3}s_x^{n-3}r_{1x}^{n-3}s_{1x}^{n-3},
\]
which vanishes because the interchange of $r$ and $r_1$ only
changes its sign. There must therefore be a relation of the
form\footnote{Translator's note: If (I) is read as a sum with numerical coefficients, the lower transvectants must be allowed to have later elementary covariants in both entries. For two quartics the printed sum has only one term of the requisite order, \ensuremath{(F,\Phi)^2}, whereas (IV) gives \ensuremath{0=(F,F)^4-\frac{2}{5}(F,\Phi)^2-\frac{4}{25}\Phi^2}. The last term cannot in general be absorbed into a numerical multiple of the preceding one.}
\weq{I}{0=(F,\ F)^4+\sum_{\nu=0}^{\nu=3}\varrho_\nu(F,\ \Phi_\mu)^\nu,}
where $\Phi_\mu$ are certain later elementary covariants of lower
order than $F$. By comparison of coefficients one then finds
the relations that connect the coefficients of the forms $\Phi_\mu$
with those of $F$.

\Art{273}{273}{273. Example}\textit{Example.} We shall illustrate these general considerations here by a particular
case in which the Jacobian $F=(f,\ \varphi)$ is a form of
order six. The forms $f$ and $\varphi$ are then two quartic forms
\[
f=r_x^4,\quad \varphi=s_x^4,
\]
and their combinants arise by transvecting the only two elementary combinants
\[
\begin{aligned}
F &= (rs)r_x^3s_x^3=a_x^6\\
\Phi &= (rs)^3r_xs_x.
\end{aligned}
\]

By what precedes, the coefficients of the form $\Phi$
are irrational functions of the coefficients of $F$, and our task
is to establish the relations between these coefficients. Since
here, besides the combinant $F$, we have only \gesperrt{one} other combinant,
$\Phi$, the general relation (I) set up above will lead to the desired
result in a simple way. We accordingly form $(F,\ F)^4$,
that is, the covariant $k$ of $F=a_x^6$. Since this form $k=(ab)^4a_x^2b_x^2$
arises from the mixed polar $a_x^2a_y^2a_z^2$ for $y=z=b$, we shall
first express this mixed polar in the symbols $r$, $s$.

For this purpose we substitute in the identity:
\[
a_x^6=(rs)r_x^3s_x^3
\]
for $x_i$ the value $\lambda_1x_i+\lambda_2y_i+\lambda_3z_i$; this gives:
\[
(\lambda_1a_x+\lambda_2a_y+\lambda_3a_z)^6=(rs)(\lambda_1r_x+\lambda_2r_y+\lambda_3r_z)^3(\lambda_1s_x+\lambda_2s_y+\lambda_3s_z)^3.
\]
Comparing the terms with the factor $\lambda_1^2\lambda_2^2\lambda_3^2$ gives:
\[
90a_x^2a_y^2a_z^2=36(rs)r_xr_yr_zs_xs_ys_z+9(rs)\sum r_x^2r_ys_ys_z^2,
\]
\Folio{297}where the sum extends over the six possible products of the form $r_x^2 r_y s_y s_z^2$.
If on the right we add six copies of the product $9\,(rs)\,r_x r_y r_z s_x s_y s_z$,
at the same time subtracting one such summand from each term under the summation sign,
then, by applying the identities twice,
\[
r_x s_y - s_x r_y = (rs)(xy), \quad r_x s_z - s_x r_z = (rs)(xz), \quad r_y s_z - r_z s_y = (rs)(yz)
\]
we find the relation:\footnote{Translator's note: Read \ensuremath{90\,a_x^2\,a_y^2\,a_z^2} on the left. This is the coefficient compared on the preceding page; the right-hand side has order two in each of the three sets of variables.}
\[
90\,a_x^6\,a_y^2\,a_z^2 = 90\,(rs)\,r_x r_y r_z s_x s_y s_z + 9\,(rs)^3 \sum (xy)^2 r_z s_z.
\]

Dividing this relation by 45 and now putting
\[
\frac{2}{5}\,\Phi = \frac{2}{5}\,(rs)^3\,r_x s_x = p_x^2\text{, etc.},
\]
we obtain:
\[
2\,a_x^2 a_y^2 a_z^2 = 2\,(rs)\,r_x r_y r_z s_x s_y s_z + \frac{1}{2}\left\{ p_x^2 (yz)^2 + p_y^2 (xz)^2 + p_z^2 (xy)^2 \right\},
\]
or, applying the product theorem
\[
p_y p_z (xy)(xz) + \frac{1}{2} p_x^2 (yz)^2 = \frac{1}{2}\left\{ p_y^2(xz)^2 + p_z^2(xy)^2 \right\}
\]
to the second term on the right:
\weq{II}{
2\,a_x^2 a_y^2 a_z^2 = 2\,(rs)\,r_x r_y r_z s_x s_y s_z + p_x^2 (yz)^2 + p_y p_z (xy)(xz).
}

If we replace $y$ and $z$ here by $b$ and multiply by $b_x^2$, we obtain:
\weq{III}{
2\,(ab)^4 a_x^2 b_x^2 = 2\,(rs)(rb)^2(sb)^2 r_x s_x b_x^2 + (bp)^2 b_x^4.
}

The second term on the right is nothing other than $\frac{2}{5}(F,\Phi)^2$.
The value of the first term follows from the same equation (II) if we replace
$y$ by $r$, $z$ by $s$, and multiply by $(rs)\,r_x s_x$; we then obtain:
\weq{1}{
2\,(rs)(ar)^2(as)^2 a_x^2 r_x s_x = p_x^2\cdot(rs)^3 r_x s_x + (pr)(ps)(rs)\,r_x^2 s_x^2.
}

Here the second term on the right is a term of the transvectant\footnote{Translator's note: The middle expression should read \ensuremath{(rs)(r_x^3 s_x^3,p_x^2)^2}. The quadratic second argument permits only two contractions, and the terms on the right use two. Here and in the subsequent transvectants through no.~\XR{274}, lower-case \ensuremath{f} denotes the sextic \ensuremath{F}, not the quartic from which it was formed.}
\[
(f,p)^2 = (rs)(r_x^3 s_x^3, p_x^2)^3 = \frac{(rs)}{5}\left\{ (pr)^2 r_x s_x^3 + (ps)^2 s_x r_x^3 + 3(pr)(ps) r_x^2 s_x^2 \right\}.
\]

If, by the product theorem, we replace the expression $(pr)^2 s_x^2 + (ps)^2 r_x^2$
within the braces on the right by $2(pr)(ps) r_x s_x + (rs)^2 p_x^2$, we obtain:
\weq{2}{
(f,p)^2 = (ps)(pr)(rs)\,r_x^2 s_x^2 + \frac{1}{5}(rs)^3\,r_x s_x\cdot p_x^2.
}

Substituting in equation (1) the value of $(ps)(pr)(rs)\,s_x^2 r_x^2$
given by this equation (2), we obtain
\[
2\,(rs)(ar)^2(as)^2\,a_x^2 r_x s_x = \frac{4}{5}\,p_x^2\cdot(rs)^3\,r_x s_x + (f,p)^2,
\]
\Folio{298}or, since $p_x^2 = p = \frac{2}{5}(rs)^3 r_x s_x$,
\[
2\,(rs)(ar)^2(as)^2\,a_x^2 r_x s_x = 2p^2 + (f,p)^2 = \frac{8}{25}\,\Phi^2 + \frac{2}{5}(F,\Phi)^2.
\]

Substituting this value in (III) and dividing by the factor 2, we finally obtain:
\weq{IV}{
(F,F)^4 = \frac{4}{25}\,\Phi^2 + \frac{2}{5}(F,\Phi)^2,
}
and this is the required fundamental relation between the coefficients of $F$ and $\Phi$.

\Art{274}{274}{274. As an example, the Jacobian of order six for two quartic forms f and φ}If we introduce into it the symbols $a$, $k$, and $p$ for $F$, $(F,F)^4$, and $\frac{2}{5}\Phi$,
respectively, it takes the form
\weq{3}{
k = p^2 + (ap)^2\,a_x^4.
}

Comparing the coefficients of $x$ on the two sides of this identity gives five
equations for determining the three quantities $p_0\,p_1\,p_2$. This system can,
however, be reduced in a simple way to a single equation for the discriminant
$P=(pp_1)^2$ of the quadratic form $p$. I first take the fourth transvectant of
this identity with $f$ and obtain, since $(k,f)^4=(ak)^4 a_x^2=l$,
\[
l = (f,p^2)^4 + (f,(f,p)^2)^4 = (ap)^2(ap_1)^2 a_x^2 + (ab)^4(bp)^2 a_x^2.
\]

The value of the first term on the right follows from the fundamental relation (3)
by taking its second transvectant with $p$:
\[
(f,p^2)^4 = (k,p)^2 - \frac{2}{3}\,P\cdot p.
\]

To calculate the second term, I form the transvectant\footnote{Translator's note: Read \ensuremath{(a_x^2 b_x^2,\,p_x^2)^2} for the parenthesized expression in the first line. The left-hand side specifies a second transvectant, and each term on the right uses two contractions with \ensuremath{p}.}
\[
\begin{aligned}
(k,p)^2 &= (ab)^4(a_x^2 b_x^2,\, p_x^2) = \frac{(ab)^4}{3}\left\{ (bp)^2 a_x^2 + 2(ap)(bp)\,a_x b_x \right\} \\
&= \frac{(ab)^4}{3}\left\{ (bp)^2 a_x^2 + (ap)^2 b_x^2 + (bp)^2 a_x^2 - (ab)^2 p \right\}.
\end{aligned}
\]
From this it follows directly that:
\[
(ab)^4(bp)^2 a_x^2 = (f,(f,p)^2)^4 = (k,p)^2 + \frac{A}{3}\,p.
\]
Hence
\weq{V}{
l = 2(k,p)^2 + \frac{1}{3}\,p\,(A - 2P).
}

Taking the second transvectant of this relation with $p$, one finds:
\weq{4}{
(lp)^2 = 2(k,p^2)^4 + \frac{P}{3}(A-2P).
}

But the fundamental relation (3) gives immediately, for $(k,p^2)^4$, on taking the fourth transvectant with $k$:
\[
(k,p^2)^4 = B - (lp)^2.
\]

\Folio{299}Substituting this value in the last equation (4), we obtain:
\weq{VI}{
3(lp)^2 = 2B + \frac{P}{3}(A-2P).
}

If we can now represent the transvectant $(lp)^2$ in a second way,
then in conjunction with equation (VI) we obtain a relation for $P$.

\Art{275}{275}{275. As an example, the Jacobian of order six for two quartic forms f and φ}Now we recall that the second transvectant of $\Delta$ with $l$
is given by (cf. no.~\XR{265}, \XR{2})
\[
(\Delta,l)^2 = n - \frac{B}{3}\,l,
\]
and that the covariant $l$ therefore occurs again on the right.

If, therefore, we take the second transvectant of relation (V) with $\Delta$,
we obtain a new relation for $l$, namely:
\weq{5}{
n - \frac{1}{3}\,Bl = 2\big((k,p)^2,\Delta\big)^2 + \frac{1}{3}(\Delta,p)^2(A-2P).
}
But we have:
\[
\big((k,p)^2,\Delta_x^4\big)^2 = (kp)^2(k\Delta)^2\Delta_x^2.
\]

The term on the right is a term of the transvectant
\[
\big((k,\Delta)^2,p\big)^2 = \left(\frac{B}{6}\,k,\,p\right)^2.
\]
For we have:
\[
\big((k,\Delta)^2,p\big)^2 = \frac{(k\Delta)^2}{6}\left\{ (kp)^2\Delta_x^2 + (\Delta p)^2 k_x^2 + 4(kp)(\Delta p)\,k_x\Delta_x \right\},
\]
or, since the first two terms on the right represent the same covariant, as one
sees immediately by replacing $\Delta$ by $(k_1 k_2)^2 k_{1x}^2 k_{2x}^2$,
and since the third term within the braces can be replaced, by the product theorem,
by $2(\Delta p)^2 k_x^2 + 2(kp)^2\Delta_x^2 - 2(k\Delta)^2 p$, this becomes
\[
\big((k,\Delta)^2,p\big)^2 = \frac{(k\Delta)^2}{6}\left\{ 6(kp)^2\Delta_x^2 - 2(k\Delta)^2 p \right\},
\]
or
\[
\frac{B}{6}(k,p)^2 = (k\Delta)^2(kp)^2\Delta_x^2 - \frac{1}{3}\,C\,p,
\]
and consequently
\[
2(kp)^2(k\Delta)^2\Delta_x^2 = \frac{1}{3}\,B(k,p)^2 + \frac{2}{3}\,Cp.
\]
Substitution of this value in (5) gives:
\weq{6}{
n - \frac{1}{3}\,Bl = \frac{1}{3}\,B(k,p)^2 + \frac{1}{3}(\Delta,p)^2(A-2P) + \frac{2}{3}\,Cp.
}

Here $(k,p)^2$ is known from equation (V). But $(\Delta,p)^2$ follows from
the same relation (V) by taking the second transvectant with $k$; this gives:
\[
\FolioM{300}(k,l)^2 = m = 2\big(k,(k,p)^2\big)^2 + \frac{1}{3}(k,p)^2(A-2P),
\]
or:
\[
m = 2(kk_1)^2(k_1p)^2 k_x^2 + \frac{1}{3}(k,p)^2(A-2P).
\]

The first term on the right is a term of the transvectant $(\Delta,p)^2$, for we have:
\[
\begin{aligned}
(\Delta,p)^2 &= (kk_1)^2(k_x^2 k_{1x}^2,\,p)^2 = \frac{(kk_1)^2}{3}\left\{ (k_1p)^2 k_x^2 + 2(kp)(k_1p)\,k_{1x} k_x \right\} \\
&= (kk_1)^2(k_1p)^2 k_x^2 - \frac{1}{3}\,Bp,
\end{aligned}
\]
or:
\[
2(kk_1)^2(k_1p)^2 k_x^2 = 2(\Delta,p)^2 + \frac{2B}{3}\,p.
\]
Hence:
\weq{7}{
m = 2(\Delta,p)^2 + \frac{2}{3}\,Bp + \frac{A-2P}{3}(k,p)^2.
}

Thus, setting for simplicity
\[
A - 2P = 6\varrho
\]
we have the following three relations:
\[
\begin{aligned}
\frac{l}{2} &= (k,p)^2 + p\cdot\varrho \quad\text{[cf.\ (V)]} \\
\frac{m}{2} &= (k,p)^2\cdot\varrho + (\Delta,p)^2 + p\cdot\frac{B}{3} \quad\text{[cf.\ (7)]} \\
\left(\frac{n}{2}-\frac{B}{6}l\right) &= (k,p)^2\cdot\frac{B}{6} + (\Delta,p)^2\cdot\varrho + p\cdot\frac{C}{3} \quad\text{[cf.\ (6)].}
\end{aligned}
\]

\Art{276}{276}{276. As an example, the Jacobian of order six for two quartic forms f and φ}Multiplying the first equation by $\varrho^2-\frac{B}{6}$, the second by $-\varrho$, the third by $1$, and adding, we obtain:
\[
\frac{l}{2}\left(\varrho^2-\frac{B}{6}\right) - \frac{m}{2}\,\varrho + \left(\frac{n}{2}-\frac{B}{6}l\right) = p\left\{ \varrho^3 - \frac{B}{6}\varrho - \frac{B}{3}\varrho + \frac{C}{3} \right\},
\]
or:
\[
\left(\frac{\varrho^2}{2}-\frac{B}{4}\right) l - \frac{\varrho}{2}\,m + \frac{n}{2} = p\left\{ \varrho^3 - \frac{B}{2}\varrho + \frac{C}{3} \right\}.
\]

Finally, if we take the second transvectant of this relation with $l$ and replace $A_{ll}$, $A_{ml}$, and $A_{nl}$ by their values $2C+\frac{AB}{3}$, $\frac{2}{3}(B^2+AC)$, and $D$, respectively, we obtain as a second relation for $(lp)^2$:
\[
\left(\frac{\varrho^2}{2}-\frac{B}{4}\right)\left(2C+\frac{AB}{3}\right) - \frac{\varrho}{3}(B^2+AC) + \frac{D}{2} = (lp)^2\left\{ \varrho^3 - \frac{B}{2}\varrho + \frac{C}{3} \right\}.
\]

If in this equation we replace $(lp)^2$, according to equation (VI), by
\[
\frac{2}{3}\,B + \frac{P}{9}(A-2P) = -2\varrho^2 + \frac{A}{3}\varrho + \frac{2}{3}B,
\]
then, after the requisite simplification, we obtain:
\[
\FolioM{301}2\varrho^5 - \frac{A}{3}\varrho^4 - \frac{5B}{3}\varrho^3 + \frac{AB+5C}{3}\varrho^2 - \frac{4AC}{9}\varrho - \left(\frac{AB^2}{12} + \frac{13}{18}BC - \frac{D}{2}\right) = 0.
\]

The discriminant $P$ of the quadratic form $p$ thus depends on an equation of the fifth degree whose coefficients are the invariants of the first elementary covariant. In like manner one would find that, for two cubic forms $f$ and $\varphi$, the second elementary covariant, which in this case is already an invariant, can be calculated from the coefficients of the first elementary covariant by means of a quadratic equation.

\Art{277}{277}{277. Concluding remarks}\textit{Concluding remarks.} I shall conclude the foregoing considerations by pointing out how they may be generalized. \gesperrt{Brill} (Math. Annalen vol. XX) had first observed the significance of this first elementary combinant for all the other combinants, even when the simultaneous system taken as a basis consists of more than two forms $f, \varphi$. Among other things, he showed that it is a general form of its order and that its discriminant splits into two rational factors. \gesperrt{Stephanos}, who at the same time drew attention to these relations in the Comptes Rendus in 1882, afterwards investigated them in still greater detail in his papers ``Mémoire sur les faisceaux de formes binaires ayant une même Jacobienne'' of 1883 and ``Mémoire sur la Théorie des Formes binaires et sur l'élimination'' of 1884. Both he and Franz Meyer (\Example{3}Apolarity and Rational Curves, p.~391) show that the final equation of the fifth degree obtained in our special case for the coefficients of the second elementary covariant has, in the general case when $f$ and $\varphi$ are of the $n^{\text{th}}$ order, the degree $N = \tfrac{(2(n-1))!}{(n-1)!\,n!}$. For further results of interest we must refer to the sources cited. Here we shall merely draw attention to the converse of the problem treated above. One may ask: which forms $f$ and $\varphi$ belong to a given first elementary covariant $F$ of $f$ and $\varphi$? In our example the question is easily answered. We had $f = r_x^4$, $\varphi = s_x^4$, hence:\footnote{Translator's note: The last factor should be \ensuremath{(yx)^3}. The polar \ensuremath{\Phi_y} has bidegree \ensuremath{(1,1)}, so it needs the third power of the bracket to give the bidegree \ensuremath{(4,4)} of \ensuremath{\psi}.}
\[
\psi = r_x^4 s_y^4 - s_x^4 r_y^4 = \mathrm{Const.}\, F_{y^3}(yx) + \mathrm{Const.}\, \Phi_y(yx).
\]

Since $F$ is given, $\Phi$ can be calculated from $F$ by an equation of the fifth degree, and $y$ is arbitrary, we see that to a given form $F$ there always belong five pencils or linear systems:
\[
\Psi = \mu\, r_x^4 + \lambda\, s_x^4
\]
To such a pencil belong in particular two special forms for which the invariant satisfies $i = 0$, namely the two
\Folio{302}tetrahedra of the pencil, which are determined by the quadratic equation arising from $i = 0$ with $\tfrac{\lambda}{\mu}$ as unknown. In a communication to the Société mathématique de France (1880), Stephanos showed that, when $f$ and $\varphi$ are forms of the $n^{\text{th}}$ order, the number of linear systems belonging to a given Jacobian of two forms $f$ and $\varphi$ is equal to the number $N = \tfrac{(2(n-1))!}{(n-1)!\,n!}$ given above.

\SecMark{Typical representation of the sextic}\GSec{29}{Typical representation of the sextic.}

\Art{278}{278}{278. General case}\textit{General case.} In the general case the systems of forms of even order contain no linear covariants. If, however, $n > 4$, these systems in general always possess at least two quadratic covariants $\varphi$ and $\psi$ whose resultant $R_{\varphi,\psi}$ does not vanish. (Cf. Clebsch, ``Binary Forms'', § 102, p.~140.) These two quadratic forms can, among other things, be used as the basis for the typical representation of forms of even order, as Clebsch and Gordan, Annali di Mat., ser. II, vol. 1, have shown. For between four quadratic forms $a_x^2, l_x^2, m_x^2, n_x^2$ there always holds the relation (cf. no.~\XR{135}, I, where one is to put $y = a$)
\[
a_x^2 \cdot R_{lmn} = l(a\lambda)^2 + m(a\mu)^2 + n(a\nu)^2,
\]
where $\lambda, \mu, \nu$ represent the Jacobians $(mn)\,m_xn_x$, $(nl)\,n_xl_x$, $(lm)\,l_xm_x$, respectively. This relation is used here in the same way as, for forms of odd order, the identity
\[
a_x(\alpha\beta) = \alpha_x(a\beta) - \beta_x(a\alpha).
\]

We raise the relation to the $\tfrac{n}{2}^{\text{th}}$ power and obtain
\weq{I}{R_{lmn}^{\frac{n}{2}} \cdot f = \left\{ l(a\lambda)^2 + m(a\mu)^2 + n(a\nu)^2 \right\}^{\frac{n}{2}},}
from which the typical representation of $f$ follows immediately. It is true that in place of the two original variables $x_1x_2$ three new ones, $l, m, n$, appear; but these are not independent of one another. For they satisfy the relation [cf. no.~\XR{134}, \XR{3}, $(\gamma)$]
\[
0 = \begin{vmatrix}
A_{ll}, & A_{lm}, & A_{ln}, & l \\
A_{lm}, & A_{mm}, & A_{mn}, & m \\
A_{ln}, & A_{nm}, & A_{nn}, & n \\
l, & m, & n, & 0
\end{vmatrix}
\]
and thus the typical representation (I) of $f$ is indeed binary.

\NextFolio{303}\Art{279}{279}{279. Typical representation in the general case}As for the form $f = a_x^6$, we could base its typical representation directly on equation (I). In this case, however, the relation given in no.~\XR{135}, (VII), offers a still more convenient means of reaching the same result, so long as the invariant $R$ is different from $0$.

Indeed, if in that relation we replace $f, \varphi, \psi$ by the three quadratic forms $l, m, n$ of the system of $f = a_x^6$, it becomes:
\[
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & l_x^2 & l_y^2 \\
A_{lm} & A_{mm} & A_{mn} & m_x^2 & m_y^2 \\
A_{ln} & A_{mn} & A_{nn} & n_x^2 & n_y^2 \\
l_x^2 & m_x^2 & n_x^2 & 0 & (xy)^2 \\
l_y^2 & m_y^2 & n_y^2 & (xy)^2 & 0
\end{vmatrix} = 0.
\]

If we expand this determinant in powers of $(xy)$ by means of the addition theorem for determinants (cf. vol. I, nos.~35 and 36), we obtain:\footnote{Translator's note: In the last determinant below, the entries in positions \ensuremath{(2,5)} and \ensuremath{(3,3)} should be \ensuremath{m_y^2} and \ensuremath{A_{nn}}, respectively. The constant term is obtained from the preceding determinant by setting only the two entries containing the expansion variable to zero.}
\[
0 = -2R^2\cdot(yx)^4 - 2
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & l_x^2 \\
A_{lm} & A_{mm} & A_{mn} & m_x^2 \\
A_{ln} & A_{mn} & A_{nn} & n_x^2 \\
l_y^2 & m_y^2 & n_y^2 & 0
\end{vmatrix}(yx)^2 +
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & l_x^2 & l_y^2 \\
A_{lm} & A_{mm} & A_{mn} & m_x^2 & n_y^2 \\
A_{ln} & A_{mn} & A_{nm} & n_x^2 & n_y^2 \\
l_x^2 & m_x^2 & n_x^2 & 0 & 0 \\
l_y^2 & m_y^2 & n_y^2 & 0 & 0
\end{vmatrix}.
\]

In this expansion the coefficient of $2(yx)^2$,\footnote{Translator's note: Read ``the coefficient of \ensuremath{-2(yx)^2}.'' It is the bordered determinant that has the stated value. With that value, the first two terms of the expansion combine to \ensuremath{+2R^2(yx)^4}, yielding the next equation.} according to relation (VI) in no.~\XR{135}, has the value $-2R^2(yx)^2$, as again follows from that relation by the addition law for determinants. Consequently, if we further replace $y$ by $a$ and multiply by $a_x^2$, the last equation becomes:
\[
-2R^2\cdot f = a_x^2
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & l & (al)^2 \\
A_{lm} & A_{mm} & A_{mn} & m & (am)^2 \\
A_{ln} & A_{mn} & A_{nn} & n & (an)^2 \\
l & m & n & 0 & 0 \\
(al)^2 & (am)^2 & (an)^2 & 0 & 0
\end{vmatrix}.
\]

\Art{280}{280}{280. Typical representation in the general case}If one expands this determinant by the minors of the last two rows and columns (cf. in particular vol. I, p.~72, Example 2), one obtains:\footnote{Translator's note: The print uses (I) again here. The two references to (I) in the next paragraph are to this expansion, not to equation (I) on p.~302.}
\weq{I}{\begin{aligned}
-2R^2\cdot f ={}& \sum A_{nn}\left\{ l^2(f,m^2)^4 - 2lm(f,ml)^4 + m^2(f,l^2)^4 \right\} \\
&{}- 2\sum A_{mn}\left\{ l^2(f,mn)^4 - lm(f,ln)^4 + mn(f,l^2)^4 - nl(f,ml)^4 \right\},
\end{aligned}}
\Folio{304}where each sum extends over three terms, the second and third of which are obtained from the terms written down by cyclic permutation of $l\, m\, n$.

The quadratic forms occurring in the expansion on the right,
\[
(f, l^2)^4,\quad (f, m^2)^4,\quad (f, n^2)^4,\quad (f, lm)^4,\quad (f, ln)^4,\quad (f, mn)^4
\]
are, however, as we have already shown, \gesperrt{linear} functions of the covariants $l, m, n$. The expansion on the right is thus a cubic function of the variables $l, m, n$, and its coefficients are invariants. The typical representation of $f$ is therefore indeed effected by equation (I). If in it one regards the covariants $l, m, n$ as three coordinates $x_1, x_2, x_3$, the right-hand side of this equation represents a cubic curve. But since, by the concluding remark in no.~\XR{278}, these same three coordinates satisfy the equation of the conic\footnote{Translator's note: In (II), the first two entries in the third row should be \ensuremath{A_{ln}} and \ensuremath{A_{mn}}. The conic is the one in no.~\XR{278} with its bordering variables renamed, so the symmetric block is unchanged.}
\weq{II}{
\begin{vmatrix}
A_{ll} & A_{lm} & A_{ln} & x_1 \\
A_{lm} & A_{mm} & A_{mn} & x_2 \\
l_{ln} & l_{mn} & A_{nn} & x_3 \\
x_1 & x_2 & x_3 & 0
\end{vmatrix} = 0
}
we see that the roots of the equation of the sixth degree $f = 0$ are obtained by the typical representation of $f$ as the points of intersection of a cubic curve and a conic.

\Art{281}{281}{281. The special case R = 0}\textit{The special case $R = 0$.} Hitherto we have assumed that $R$ is different from zero. If we now suppose that $R$ vanishes identically, then, if the typical representation is still to be possible, the covariants $l, m, n$ must not have a common factor. For this it is sufficient that $A_{ll}A_{mm} - A_{ml}^2$ be different from zero.

For the typical representation we then use the identity given in the theory of quadratic forms [cf. no.~\XR{135}, (V)]
\[
2\nu_x^2 \cdot \nu_y^2 =
\begin{vmatrix}
A_{ll} & A_{lm} & l \\
A_{lm} & A_{mm} & m \\
l_y^2 & m_y^2 & (xy)^2
\end{vmatrix},
\]
which, when expanded in $(xy)^2$, takes the form:\footnote{Translator's note: The first row, second column of the determinant should contain \ensuremath{A_{lm}}, not \ensuremath{l_{lm}}. Extracting the term in the bottom-right entry leaves the other entries unchanged.}
\[
(xy)^2 A_{\nu\nu} = 2\nu_x^2\nu_y^2 -
\begin{vmatrix}
A_{ll} & l_{lm} & l \\
A_{lm} & A_{mm} & m \\
l_y^2 & m_y^2 & 0
\end{vmatrix}.
\]

If we raise this identity to the third power and then replace $y$ by $a$, we obtain:
\[
\FolioM{305}\begin{aligned}
A_{\nu\nu}^3\cdot f&=\prod_{i=1}^{i=3}\left\{2\,\nu\,(\nu_ia)^2-\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_ia)^2 & (m_ia)^2 & 0\end{vmatrix}\right\}\\
&=8\,\nu^3\cdot(f,\,\nu^3)^6-4\,\nu^2\sum(\nu_1a)^2(\nu_2a)^2\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_3a)^2 & (m_3a)^2 & 0\end{vmatrix}\\
&\quad+2\,\nu\sum(\nu_1a)^2\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_2a)^2 & (m_2a)^2 & 0\end{vmatrix}\cdot\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_3a)^2 & (m_3a)^2 & 0\end{vmatrix}\\
&\quad-\prod_{i=1}^{i=3}\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_ia)^2 & (l_ia)^2 & 0\end{vmatrix},
\end{aligned}
\]
where each of the two sums $\sum$ extends over three terms.\footnote{Translator's note: In the last determinant of the expansion, the second entry in the last row should be \ensuremath{(m_ia)^2}. The product here takes one determinant from each of the three factors on the first line.}

In the expansion on the right the first and third terms vanish. For the invariants
\[
(f,\,\nu^3)^6,\quad (f,\,\nu l^2)^6,\quad (f,\,\nu m^2)^6,\quad (f,\,\nu lm)^6,
\]
which occur as coefficients in these two terms, are skew invariants of degrees 25, 15, 19, and 17, respectively, in the coefficients of $f$. Since $R$ is the only skew fundamental invariant in the system, they must therefore have it as a factor, and hence vanish together with $R$.

The typical representation thus reduces to:
\weq{III}{\begin{aligned}
A_{\nu\nu}^3 f&\equiv -\prod\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_ia)^2 & (m_ia)^2 & 0\end{vmatrix}\\
&\quad-4\,\nu^2\sum(\nu_1a)^2(\nu_2a)^2\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ (l_3a)^2 & (m_3a)^2 & 0\end{vmatrix}.
\end{aligned}}

Since $\nu$, as the Jacobian of $l$ and $m$, satisfies the relation\footnote{Translator's note: The left-hand side of (IV) should be \ensuremath{+2\nu^2}. Setting \ensuremath{y=x} in the first determinant identity in no.~\XR{281} makes the bottom-right entry zero and gives this determinant with a positive sign on the left.}
\weq{IV}{-2\,\nu^2=\begin{vmatrix}A_{ll} & A_{lm} & l\\ A_{lm} & A_{mm} & m\\ l & m & 0\end{vmatrix},}
substitution of this value of $\nu^2$ in the last three terms on the right-hand side of equation (III) gives a cubic expression homogeneous in the forms $l$ and $m$, of the shape
\[
A_{\nu\nu}^3 f=C_1l^3+C_2l^2m+C_3lm^2+C_4m^3.
\]

\Folio{306}The coefficients $C_i$ of this representation are functions of the invariants $A_{ll}$, $A_{lm}$, $A_{mm}$, and also of the invariants
\[
(f,\,l^3)^6,\quad (f,\,m^3)^6,\quad (f,\,l^2m)^6,\quad (f,\,lm^2)^6;
\]
for the two invariants $(f,\,\nu^2l)^6$, $(f,\,\nu^2m)^6$ can at once be reduced to these by means of (IV).

Of these the first was calculated earlier (no.~\XR{264}):\footnote{Translator's note: The last term should be \ensuremath{\frac{1}{3}AA_{lm}}. The left-hand side and the other terms have degree ten in the coefficients of the sextic, whereas \ensuremath{A_{lm}} has degree eight. The degree-two invariant \ensuremath{A} supplies the missing factor.}
\[
(f,\,l^3)^6=2A_{ln}-\frac{2}{3}BA_{ll}+\frac{1}{3}A_{lm}.
\]

The other three follow directly from the first two relations in (3) of no.~\XR{266}, by taking their second transvectants with $m$ and $l$, respectively. The coefficients of the typical representation
\weq{V}{A_{\nu\nu}^3\cdot f=C_1l^3+C_2l^2m+C_3lm^2+C_4m^3}
are thus completely known quantities.

Other special cases of typical representation have as yet been but little investigated. In Clebsch's ``Binary Forms'' one finds, besides the case just discussed, the typical representation of $f$ when $A=0$, $B=0$, $C=0$, and $D$ and $R$ are different from zero. The result is:
\[
D^2f=2n^3+\frac{3D}{2}l^2m,
\]
where $n$ and $l$ are perfect squares. (Cf. the work just cited, p.~467.)

\SecMark{Solution of special equations of the sixth degree}\GSec{30}{Solution of special equations of the sixth degree.}

\Art{282}{282}{282. Overview}\textit{Overview.} Of the equations of the sixth degree that are special by virtue of certain conditions on their invariants or covariants, we must single out first those whose invariant relations entail their reduction to equations of lower degree, and then those which, although their degree is not reduced by relations among their invariants, are of interest for other noteworthy properties, inasmuch as they can be identified with modular equations or multiplier equations. We shall examine some important cases of these special equations of the sixth degree more closely below, particularly to indicate how the questions at issue can be dealt with by our methods. The case that first concerns us is the one in which $R=0$ and the resultant $R_{lm}=-2A_{\nu\nu}$ of $l$ and $m$ is different from zero. There follow the investigations of the case $R=0$, $A_{\nu\nu}=0$, which give rise to three subdivisions of the conditions, according as the vanishing of $A_{\nu\nu}$ is due to $l$ and
\Folio{307}$m$ having a linear factor in common, to $l$ being proportional to $m$, or finally to $l$ or $m$ itself vanishing identically. In the last case it will be seen that, if one of the three quadratic forms vanishes, the other two necessarily vanish as well, and the form $(f,f)^4$ is either the square of a quadratic form or the fourth power of a linear form. Thus only these two possibilities remain to be discussed in order to exhaust the case $R=0$, $A_{\nu\nu}=0$.

In conclusion we call attention also to the two cases $A=0$, $C=0$ and $B=\text{Const.}\times A^2$, $C=\text{Const.}\times A^3$, under which conditions the general equation of the sixth degree can be reduced by linear transformation to equations with a single parameter.

\Art{283}{283}{283. First case: R=0, Aνν≷ 0}\textit{First case: $R=0$, $A_{\nu\nu}\gtrless 0$.} The typical representation of the form $f=a_x^6$ for $R=0$ at the close of the preceding section shows:
\begin{quote}
``If the invariant $R$ vanishes, the equation of the sixth degree $f=0$ is algebraically solvable, and its roots are three pairs of elements of an \Example{45}involution whose double points are determined by the linear factors of $\nu=0$.''
\end{quote}

For the substitution
\[
y=\frac{l}{m}
\]
transforms equation (V) of no.~\XR{281} into
\[
C_1y^3+C_2y^2+C_3y+C_4=0.
\]

Let the roots of this equation be $y_1$, $y_2$, $y_3$; the roots of $f=0$ are then given by the three quadratic equations:
\weq{1}{l-y_1m=0,\quad l-y_2m=0,\quad l-y_3m=0}
Since by hypothesis $A_{\nu\nu}\gtrless 0$, so that $l$ and $m$ have no common factor, one can bring these two quadratic covariants to the \Example{48}canonical form
\[
\begin{aligned}
l&=\alpha_1\xi^2+\beta_1\eta^2\\
m&=\alpha_2\xi^2+\beta_2\eta^2
\end{aligned}
\]
by a common linear transformation (cf. no.~\XR{130}), where $\xi$ and $\eta$ are the linear factors of $\nu=0$. The three quadratic forms (1) then become:
\[
c_1\xi^2-c_2\eta^2=0,\quad c_1'\xi^2-c_2'\eta^2=0,\quad c_1''\xi^2-c_2''\eta^2=0
\]
and these three equations represent three pairs of points, each \Example{38}harmonic with respect to the points $\xi=0$, $\eta=0$, as was to be proved.

\NextFolio{308}\Art{284}{284}{284. Second case; first subdivision: R=0, Aνν=0}\textit{Second case; first subdivision: $R=0$, $A_{\nu\nu}=0$.} Let us assume that $A_{\nu\nu}=A_{ll}A_{mm}-A_{lm}^2$ vanishes because $l$ and $m$ have a common linear factor $\alpha$. But since the condition $R=0$ implies a linear relation\footnote{Translator's note: The coefficient of \ensuremath{n} should be \ensuremath{c_3}, not \ensuremath{c_2}. Expansion along the last row gives a separate signed minor for each of the three entries.}
\[
2\,\nu\cdot R=\begin{vmatrix}A_{ll} & A_{lm} & A_{ln}\\ A_{ml} & A_{mm} & A_{mn}\\ l & m & n\end{vmatrix}=c_1l+c_2m+c_2n=0
\quad\text{(cf. no.~\XR{135}, IV$_{\text{b}}$)}
\]
between the three covariants $l$, $m$, $n$, it follows that $n$ must also have the same linear factor $\alpha$ in common with $l$ and $m$.

The conditions for our case can therefore also be written in the form
\weq{1}{l=\alpha\cdot r,\quad m=\alpha\cdot s,\quad n=\alpha\cdot t,}
where the linear factors $r$, $s$, $t$ are to be distinct from one another. From these three conditions (1) there follow directly the relations
\weq{2}{(l\alpha)^2=0,\quad (m\alpha)^2=0,\quad (n\alpha)^2=0}
while, by the theory of quadratic forms,
\[
\alpha^2=(l,\,m)=\nu\quad\text{holds.}
\]

Now the covariant $l$ is nothing but $(f,k)^4$, and the question naturally arises whether either of the forms $f$ and $k$ possesses the \gesperrt{rational} linear factor $\alpha_x$. To investigate this one need only form the transvectants of $k$ and $f$, respectively, with $\alpha$, and see which of them vanishes identically. One then finds:
\weq{3}{(k\alpha)^3k_x=0}
and
\weq{4}{(f\alpha)^4f_x^2=0.}

The first equation shows that $k$ contains the square of the factor $\alpha_x$; the second, that $f$ contains its cube\GNote{The correctness of this interpretation of the two equations is immediately apparent if one attempts to express a form $f=a_x^n$ in terms of two linear forms $\alpha_x$ and $\beta_x$ by means of the identity\footnote{Translator's note: The left-hand side should be \ensuremath{a_x(\alpha\beta)} and the first term on the right \ensuremath{(a\beta)\alpha_x}. Both sides must be linear in the symbol \ensuremath{a}; this is the bracket identity used in no.~\XR{278}.}
\[
\alpha_x(\alpha\beta)=(\alpha\beta)\alpha_x-(a\alpha)\beta_x
\]
If one raises this identity to the $n^{\text{th}}$ power and expands the right-hand side by the binomial theorem, it follows at once, under the assumption $(f,\alpha)^{n-k}=0$, that $f$ possesses the factor $\alpha^{k+1}$.}.

For if, in order to bring the conditions (2) into the proof, we multiply $(k\alpha)^3k_x$ by $(rs)\gtrless 0$, we obtain, by use of the identity theorem:
\[
\FolioM{309}\begin{aligned}
(k\alpha)^3k_x(rs) &= (k\alpha)^3\{(ks)r_x-(kr)s_x\} = (k,\alpha^3s)^4-(k,\alpha^3r)^4\\
&= ((k,\alpha s)^2,\alpha^2)^2-((k,\alpha r)^2,\alpha^2)^2=((k,m)^2,\alpha^2)^2-((k,l)^2,\alpha^2)^2\\
&= (n\alpha)^2-(m\alpha)^2=0.
\end{aligned}
\]

Since, however, $(rs)\gtrless 0$,\footnote{Translator's note: On rewriting the bracket expression as a difference of transvectants, the first transvectant must retain the factor \ensuremath{r_x} and the second the factor \ensuremath{s_x}. These factors must be carried through the subsequent equalities, so that the last line reads \ensuremath{r_x(n\alpha)^2-s_x(m\alpha)^2=0}. Both terms still vanish by (2).} it follows that $(k\alpha)^3k_x=0$. Thus $k$ does indeed contain the factor $\alpha_x$ twice, and consequently, by the theory of quartic forms, so does the Hessian $\Delta$ of $k$. Now since all the second transvectants of $f$ with $l$, $m$, $n$ can be represented as linear functions of $k$, $\Delta$, $l^2$, $lm$, each of the forms $(f,l)^2$, $(f,m)^2$, $(f,n)^2$ must likewise contain the square of the linear factor $\alpha$, i.e. we must have:
\begin{gather*}
(f,l)^2=a_x^4(a\alpha)(ar)=\alpha_x^2\cdot\varphi \tag{5}\\
(f,m)^2=a_x^4(a\alpha)(as)=\alpha_x^2\cdot\psi, \tag{6}
\end{gather*}
where $\varphi$ and $\psi$ are quadratic forms which do not vanish for $x=\alpha$. If one forms the third transvectants of these two forms with $\alpha^3$, they must vanish on account of $(\alpha,\alpha)=0$, i.e. one has:
\[
\begin{aligned}
(\alpha_x^2\cdot\varphi,\alpha_x^3)^3&=a_x(a\alpha)^4(ar)=0\\
(\alpha_x^2\cdot\psi,\alpha_x^3)^3&=a_x(a\alpha)^4(as)=0.
\end{aligned}
\]

If one multiplies the first of these equations by $-s_x$ and the second by $r_x$, and adds, one obtains
\[
a_x(a\alpha)^4\big((as)r_x-(ar)s_x\big)=a_x^2(a\alpha)^4(rs)=0,
\]
or:
\[
a_x^2(a\alpha)^4=0,
\]
i.e. $f$ contains the cube of the factor $\alpha_x$. We thus have the theorem:
\begin{quote}
``If the three quadratic forms $l$, $m$, $n$ have a common factor $\alpha_x$, then $f$ contains that factor three times.''
\end{quote}

\Art{285}{285}{285. Converse}\textit{Converse.} These conditions are necessary and sufficient.
For if $f$ contains the factor $\alpha_x$ three times, then first of all
\[
a_x^2(a\alpha)^4=0.
\]

If, on the other hand, we multiply $(k\alpha)^3k_x$ by $\alpha_x^4$, we obtain:
\[
(k\alpha)^3k_x\cdot\alpha_x^4=\frac{(ab)^4}{2}\{(a\alpha)^2(b\alpha)b_x+(b\alpha)^2(a\alpha)a_x\}\cdot\alpha_x^4,
\]
or, since the two terms on the right are equal:
\[
\begin{aligned}
(k\alpha)^3k_x\cdot\alpha_x^4&=(ab)^4(a\alpha)^2(b\alpha)b_x\cdot\alpha_x^4\\
&=(a\alpha)^2(b\alpha)b_x\cdot\{b_x(a\alpha)-a_x(b\alpha)\}^4.
\end{aligned}
\]

If one expands the right-hand side by the binomial theorem and carries out the multiplication, every term has the factor
\[
(a\alpha)^4a_x^2=(b\alpha)^4b_x^2=0.
\]
\Folio{310}The left-hand side therefore vanishes as well; consequently $k$, and with it $\Delta$, contains the square of the factor $\alpha_x$. Finally, it follows at once that
\[
(l\alpha)^2=(m\alpha)^2=(n\alpha)^2=0.
\]
For we have:
\[
(l,\alpha^2)^2=(ak)^4(a\alpha)^2,
\]
hence
\[
\alpha^4(l\alpha)^2=(a\alpha)^2\{k_x(a\alpha)-a_x(k\alpha)\}^4=0,
\]
since
\[
(k\alpha)^3k_x=0,\quad (a\alpha)^4a_x^2=0.
\]
Further:
\[
(m,\alpha^2)^2=(kl)^2(k\alpha)^2,
\]
hence
\[
\alpha^2(m\alpha)^2=(k\alpha)^2\{k_x(l\alpha)-l_x(k\alpha)\}^2=0,
\]
since
\[
(k\alpha)^3k_x=0,\quad (l\alpha)^2=0.
\]
Finally:
\[
(n\alpha)^2=(km)^2(k\alpha)^2,
\]
hence
\[
\alpha^2(n\alpha)^2=(k\alpha)^2\{k_x(m\alpha)-m_x(k\alpha)\}^2=0,
\]
since
\[
(k\alpha)^3k_x=0,\quad (m\alpha)^2=0.
\]

The three quadratic forms $l$, $m$, $n$ thus do indeed have a common factor $\alpha$, and consequently $R=0$, $A_{\nu\nu}=0$.

\Art{286}{286}{286. Second case; second subdivision}\textit{Second case; second subdivision.} The resultant of $l$ and $m$ also vanishes, however, when $l$ and $m$ have \gesperrt{two} linear factors in common, i.e. when
\weq{1}{m=\varrho\cdot l,}
where $\varrho$ is a constant of proportionality. In this case $n$ also differs from $l$ and $m$ only by a constant factor. For
\[
n=(k,m)^2=\varrho(k,l)^2,
\]
and since $(k,l)^2=m$, one has:
\[
n=\varrho\cdot m=\varrho^2\cdot l.
\]

Under these hypotheses, however, the following theorem holds in the first place:
\begin{quote}
``If the three quadratic covariants $l$, $m$, $n$ are proportional to one another and different from zero, then $A_{ll}$ cannot vanish.''
\end{quote}

We prove this theorem indirectly. For if $A_{ll}=0$, so that $l$, and hence also $n$ and $m$, were perfect squares, one would have, first of all,
\weq{2}{A_{ll}=2C+\frac{AB}{3}=0\ (\text{cf.\ no.~\XR{267}}).}
\Folio{311}On the other hand, we had (see no.~\XR{266}):
\weq{3}{
\left.\begin{aligned}
(f,n)^2&=-\frac{C}{3}k+\frac{B}{3}\Delta+lm\\
(f,l)^2&=\phantom{-}\frac{A}{3}k+2\Delta
\end{aligned}\right\}.
}
Hence
\[
\begin{aligned}
\Big(f,n-\frac{B}{6}l\Big)^2&=-\frac{C}{3}k+\frac{B}{3}\Delta+lm-\frac{B}{6}\Big(\frac{A}{3}k+2\Delta\Big)\\
&=lm-\frac{1}{6}\Big(2C+\frac{AB}{3}\Big)k,
\end{aligned}
\]
or, by (2),
\weq{4}{\Big(f,n-\frac{B}{6}l\Big)^2=lm=\varrho l^2.}

But since $n=\varrho^2l$, we also have
\weq{5}{\Big(f,n-\frac{B}{6}l\Big)^2=\Big(\varrho^2-\frac{B}{6}\Big)(f,l)^2}
and therefore, by comparison,
\[
(f,l)^2=\frac{6\varrho}{6\varrho^2-B}l^2.
\]

Now $l$ is assumed to be the square of a linear form $\alpha_x$; hence we may also write the last equation as
\[
(f,\alpha^2)^2=(a\alpha)^2a_x^4=\frac{6\varrho}{6\varrho^2-B}\alpha_x^4=\text{Const.}\times\alpha_x^4.
\]

Transvecting this equation once with $\alpha_x$ gives
\[
(a\alpha)^3a_x^3=0,
\]
i.e. $f$ is divisible by the fourth power of $\alpha_x$.

But then $k$ too is the fourth power of $\alpha$. For in the equation
\[
\alpha^4(k,\alpha)=(ab)^4\alpha^4\cdot a_xb_x^2(a\alpha)=(a\alpha)a_xb_x^2\{(a\alpha)b_x-(b\alpha)a_x\}^4
\]
the entire right-hand side vanishes on account of $(a\alpha)^3a_x^3=(b\alpha)^3b_x^3=0$, and consequently
\[
(k,\alpha)=0,\quad\text{hence}\quad k=\text{Const.}\times\alpha^4.
\]

If, therefore, we form the covariant $l$, that is, the fourth transvectant of $f$ with $k$, this fourth transvectant is zero, since both $f$ and $k$ contain the linear factor $\alpha_x$ fourfold. Under the assumption $A_{ll}=0$, we would therefore have
\[
(f,k)^4=l=0,
\]
but this is contrary to the hypothesis, and hence we must have $A_{ll}\gtrless 0$.

\Art{287}{287}{287. Sharper formulation of our assumptions}\textit{Sharper formulation of our assumptions.} We can now state our conditions more precisely. If the three quadratic forms are proportional to one another, then $l$, on account of $A_{ll}\gtrless 0$, must have two distinct linear factors, i.e. we must have:
\[
\FolioM{312}m=\varrho\cdot l=\varrho\cdot\alpha\cdot\beta\quad\text{and}\quad n=\varrho^2\cdot\alpha\cdot\beta,
\]
where $\alpha$ and $\beta$ are the two linear factors. Hence
\weq{1}{
\begin{aligned}
(l\alpha)^2&=0,\quad (m\alpha)^2=0,\quad (n\alpha)^2=0\\
(l\beta)^2&=0,\quad (m\beta)^2=0,\quad (n\beta)^2=0.
\end{aligned}
}
But we have:\footnote{Translator's note: The factor \ensuremath{\varrho} before the last transvectant should be omitted. Here \ensuremath{l=\alpha\beta}, and the transvectant is linear in its second argument.}
\[
m=\varrho\cdot\alpha\cdot\beta=(k,l)^2=\varrho(k,\alpha\beta)^2
\]
From this we obtain:
\weq{$2_{\mathrm{a}}$}{
\left.\begin{aligned}
((k,\alpha\beta)^2,\alpha^2)^2&=(k,\alpha^3\beta)^4=0\\
\text{and likewise:}\qquad (k,\alpha\beta^3)^4&=0
\end{aligned}\right\}.
}

Similarly, from these equations (1) there follow for the form $\Delta$ the two relations:\footnote{Translator's note: Both transvectants in (2b) lack the superscript 4. The bracket expansion gives the scalar contractions \ensuremath{(\Delta,\alpha^3\beta)^4=0} and \ensuremath{(\Delta,\alpha\beta^3)^4=0}, as also cited in no.~\XR{289}.}
\weq{$2_{\mathrm{b}}$}{
\left.\begin{aligned}
(\Delta,\alpha^3\beta)&=0\\
(\Delta,\alpha\beta^3)&=0
\end{aligned}\right\},
}
as one sees by multiplying these transvectants by $(\alpha\beta)^2$ and then expanding $(\alpha\beta)^2(kk_1)^2$ by the identity theorem.
Now the second transvectants of $f$ with $l$ and $m$ are linear functions of $k$, $\Delta$, and $l^2$. If, therefore, we take the fourth transvectants of $(f,l)^2$ and $(f,m)^2$ with $\alpha^3\cdot\beta$, the resulting invariants vanish, i.e.:
\weq{3}{
\left.\begin{aligned}
(f,\alpha^4\beta^2)^6&=0\\
(f,\alpha^2\beta^4)^6&=0
\end{aligned}\right\}.
}

We can also introduce the symbols of $f$ into the relations $(2_{\mathrm{a}})$. We have:
\[
(k,\alpha^3\beta)^4=(ab)^4(a_x^2b_x^2,\alpha_x^3\beta_x)^4=(ab)^4(a\alpha)^2(b\alpha)(b\beta)=0.
\]

If we multiply this expression by $(\alpha\beta)^4$ and apply the identity theorem to $(ab)^4(\alpha\beta)^4$, we obtain:\footnote{Translator's note: The second product inside the braces should be \ensuremath{(b\alpha)(a\beta)}, not \ensuremath{(b\alpha)(b\beta)}. The bracket identity is \ensuremath{(ab)(\alpha\beta)=(a\alpha)(b\beta)-(a\beta)(b\alpha)}.}
\[
0=(ab)^4(\alpha\beta)^4(a\alpha)^2(b\alpha)(b\beta)=(a\alpha)^2(b\alpha)(b\beta)\{(a\alpha)(b\beta)-(b\alpha)(b\beta)\}^4.
\]

If one expands the right-hand side by the binomial theorem, one finds that all terms except the first vanish separately by the relations (3). The first term itself must therefore be zero, i.e. in place of the relations (1) we have the following two:
\weq{4}{
\left.\begin{aligned}
(a\alpha)^6\cdot(a\alpha)(a\beta)^5&=0\\
(a\beta)^6\cdot(a\beta)(a\alpha)^5&=0
\end{aligned}\right\},
}
where the second was obtained from the first by interchanging $\alpha$ and $\beta$. To these are added the two relations (3), which we may write as:
\weq{5}{
\left.\begin{aligned}
(a\alpha)^4(a\beta)^2&=0\\
(a\beta)^4(a\alpha)^2&=0
\end{aligned}\right\}.
}
\Folio{313}The four equations (4) and (5) must therefore hold together if $m = \varrho \cdot l = \varrho \cdot \alpha \cdot \beta$ and $n = \varrho^2 \cdot \alpha \cdot \beta$.

Now the vanishing in the first pair of equations (4) can arise in three different ways. We may have\GNoteText{The case $(a\beta)^6=0,\ (a\alpha)(a\beta)^5=0$ is no different from (1); for it arises by interchanging $\alpha$ and $\beta$.}
\begin{gather*}
(a\alpha)^6=0,\quad (a\beta)(a\alpha)^5=0\GMark \tag{1}\\
(a\alpha)^6=0,\quad (a\beta)^6=0 \tag{2}\\
(a\alpha)(a\beta)^5=0,\quad (a\beta)(a\alpha)^5=0. \tag{3}
\end{gather*}
The case
\[ n = \varrho\, m = \varrho^2\, l \]
thus divides into three groups, each of which we shall now examine separately.

\Art{288}{288}{288. First group of conditions}\textit{First group of conditions.} Let us suppose that:
\begin{gather*}
(a\alpha)^6=0, \tag{1}\\
(a\alpha)^5(a\beta)=0, \tag{2}
\end{gather*}
and in addition that
\begin{gather*}
(a\alpha)^4(a\beta)^2=0, \tag{3}\\
(a\beta)^4(a\alpha)^2=0. \tag{4}
\end{gather*}

If for a moment one sets aside the factor $(a\alpha)^4$ in the first three conditions, the remaining factors
\[ (a\alpha)^2,\quad (a\alpha)(a\beta),\quad (a\beta)^2 \]
are the coefficients of $\alpha_x$ and $\beta_x$ in the expansion
\[ (\alpha\beta)^2 a_x^2 = \{(a\beta)\alpha_x - (a\alpha)\beta_x\}^2. \]

If one now multiplies this relation by $(a\alpha)^4$ again, one obtains:\footnote{Translator's note: The middle term should be \ensuremath{-2(a\alpha)^5(a\beta)\alpha_x\beta_x}, the cross term of the square multiplied by \ensuremath{(a\alpha)^4}.}
\[ (a\alpha)^4 a_x^2 (\alpha\beta)^2 = (a\alpha)^4(a\beta)^2\alpha_x^2 - 2(a\alpha)^5(a\alpha) a_x\beta_x + (a\alpha)^6\beta_x^2 = 0. \]
Hence:
\[ (a\alpha)^4 a_x^2 = 0,\ \text{i.e.} \]
\begin{quote}
``the cube of the factor $\alpha_x$ divides $f$''.
\end{quote}
This case thus leads to the same result as the one treated above:
\[ l = \alpha r,\quad m = \alpha s,\quad n = \alpha t. \]

\Art{289}{289}{289. Second group of conditions}\textit{Second group of conditions.} Suppose further that:
\weq{II}{\left.\begin{aligned}
(a\alpha)^6&=0, & (a\beta)^6&=0\\
(a\alpha)^4(a\beta)^2&=0, & (a\beta)^4(a\alpha)^2&=0
\end{aligned}\right\}.}

If one tries to express the form $f$ with the aid of the linear factors $\alpha_x$ and $\beta_x$, one obtains from the binomial expansion
\[ \FolioM{314}\{(\alpha\beta) a_x\}^6 = \{(a\beta)\alpha_x - (a\alpha)\beta_x\}^6 \]
on applying the relations (II), the result:
\[ (\alpha\beta)^6 a_x^6 = -\,6(a\beta)(a\alpha)\alpha_x\beta_x \left\{ (a\beta)^4\alpha_x^4 + \frac{10}{3}(a\beta)^2(a\alpha)^2\alpha_x^2\beta_x^2 + (a\alpha)^4\beta_x^4 \right\}, \]
i.e. the sextic form decomposes into the product of a quartic form $\Psi$ and the covariant $l=\alpha\beta$. The sextic equation can therefore in this case be reduced to a quartic by division by the known covariant $l$. But the quartic factor is still more closely connected with $l$. For if one examines, as before, the transvectants of $k$ with powers of $\alpha$ and $\beta$, one finds that the fourth transvectant of $k$ with $\alpha^3\beta$ and that with $\beta^3\alpha$ vanish. For if, in order to obtain the conditions, one multiplies
\[ (k\alpha)^3(k\beta) = 2(ab)^4(a\alpha)^2(b\alpha)(b\beta) \]
by $(\alpha\beta)^4$, one obtains:\footnote{Translator's note: The factor 2 on the right of the preceding equality should be omitted. In the normalized polarization the choices of the single beta slot in the two pairs of slots contribute equally by interchange of the symbols; their average is the symbolic product on the right without the 2, as in no.~\XR{287}.}
\[
\begin{aligned}
(ab)^4(\alpha\beta)^4(a\alpha)^2(b\alpha)(b\beta) &= (a\alpha)^2(b\alpha)(b\beta)\{(b\beta)(a\alpha) - (a\beta)(b\alpha)\}^4\\
&= (a\alpha)^6(b\alpha)(b\beta)^5 - 4(b\beta)^4(b\alpha)^2(a\alpha)^5(a\beta) + 6(a\alpha)^4(a\beta)^2(b\alpha)^3(b\beta)^3\\
&\quad - 4(b\alpha)^4(b\beta)^2(a\alpha)^3(a\beta)^3 + (a\beta)^4(a\alpha)^2(b\alpha)^5(b\beta) = 0.
\end{aligned}
\]
Thus we have indeed
\[ (k,\ \alpha^3\beta)^4 = 0 \quad \text{and likewise} \quad (k,\ \beta^3\alpha)^4=0, \]
and hence also [see no.~\XR{287} $(2_a)$ and $(2_b)$]
\[ (\Delta,\ \alpha^3\beta)^4 = 0 \quad \text{and} \quad (\Delta,\ \beta^3\alpha)^4=0. \]
Thus if one wishes to express $k$ or $\Delta$ in terms of $\alpha$ and $\beta$, the coefficients of the \gesperrt{odd} powers of $\alpha_x$ and $\beta_x$ vanish for this reason, i.e. both $k$ and $\Delta$ are thereby transformed into normal form. Hence, according to the theory of quartic forms (see no.~\XR{179}), $\alpha$ and $\beta$ are nothing other than the linear factors of one of the three irrational quadratic covariants into which the form $t$ of $k$ can be resolved, i.e.
\begin{quote}
``The form $f$ is the product of a quartic form and one of that quartic's irrational quadratic covariants.''
\end{quote}

\Art{290}{290}{290. Third group of conditions}\textit{Third group of conditions.} If, finally,
\[
\begin{aligned}
(a\alpha)\,(a\beta)^5&=0,\quad (a\beta)(a\alpha)^5=0,\\
(a\alpha)^4(a\beta)^2&=0,\quad (a\beta)^4(a\alpha)^2=0,
\end{aligned}
\]
\Folio{315}then
\[ \{(\alpha\beta) a_x\}^6 = \{(a\beta)\alpha_x - (a\alpha)\beta_x\}^6 \]
reduces to the three terms:\footnote{Translator's note: The factor \ensuremath{(\alpha\beta)^3} in the second term on the right should be \ensuremath{(a\beta)^3}. In the binomial expansion it comes from \ensuremath{(a\beta)\alpha_x}.}
\[ (\alpha\beta)^6 a_x^6 = (a\beta)^6\alpha_x^6 - 20(\alpha\beta)^3(a\alpha)^3\alpha_x^3\beta_x^3 + (a\alpha)^6\beta_x^6, \]
i.e. $f=0$ reduces by the substitution $\alpha_x^3=x_1$, $\beta_x^3=x_2$ to a quadratic equation. If one further examines the transvectants of $k$ with $\alpha$ and $\beta$, one finds not only that
\[ (k,\ \alpha^3\beta)^4=0 \quad \text{and} \quad (k,\ \alpha\beta^3)^4=0, \]
but also that
\[ (k\alpha)^4=0 \quad \text{and} \quad (k\beta)^4=0, \]
as one can readily verify by the method we have now followed several times. It follows that $k$ is the square of $l$; for in the binomial expansion
\[ k_x^4(\alpha\beta)^4 = \{(k\beta)\alpha_x - (k\alpha)\beta_x\}^4 \]
all terms vanish except the term $(k\alpha)^2(k\beta)^2\alpha_x^2\beta_x^2$.

\Art{291}{291}{291. Summary of the results}\textit{Summary of the results.} We thus have the following theorems: If
\[ m = \varrho \cdot l = \varrho \cdot \alpha \cdot \beta, \]
then

\begin{enumerate}
\item[1)] either the cube of $\alpha_x$ divides $f$, and $\alpha_x$ is obtained rationally by the method of finding the greatest common divisor of $f$ and $l$,
\item[2)] or $f$ decomposes into a quartic form and the covariant $l$, which is at the same time a factor of the form $t$ of that form $k$,
\item[3)] or finally $f$ can be reduced by the substitution
\[ x_1 = \alpha_x^3,\quad x_2 = \beta_x^3 \]
to a quadratic equation.
\end{enumerate}

\Art{292}{292}{292. Second case; third subdivision}\textit{Second case; third subdivision.} Finally, the resultant $A_{\nu\nu}$ also vanishes if one of the quadratic forms $l$ or $m$ is zero. If $l$ vanishes, then $m$ is zero a priori, since $m=(k,l)^2$. But one can also prove that if $m=0$, then $l$ must vanish too. For if we assume that $l$ is $\gtrless 0$ when $m=0$, then, since
\[
\begin{aligned}
0 &= (\Delta,\ m)^2 = \frac{B}{6}\, m + \frac{C}{3}\, l \quad \text{(see no.~\XR{265}, \XR{2})},\\
\frac{C}{3}\, l &= 0,\quad \text{hence}\quad C=0,
\end{aligned}
\]
and therefore, since $A_{lm}=(l,m)^2=0=\tfrac{2}{3}(B^2+AC)$, we also have $B=0$.

\Folio{316}But we have
\[ 2C + \frac{AB}{3} = A_{ll} \]
and hence $A_{ll}$ also vanishes.

Now (see no.~\XR{266}, \XR{5})
\[ 0 = (f,\ m)^2 = \frac{l^2}{2} + \frac{B}{3}\, k + \frac{A}{3}\, \Delta, \]
and therefore
\[ 0 = \frac{l^2}{2} + \frac{A}{3}\, \Delta. \]
If, on the other hand, we take the second transvectant of $(f,\ m)^2$ with $f$, we obtain
\[
\begin{aligned}
\big((f,\ m)^2,\ f\big)^2 &= \frac{1}{2}(l^2,\ f)^2 + \frac{A}{3}(\Delta,\ f)^2\\
&= \frac{1}{2}\left\{\Big(2\Delta + \frac{A}{3}\, k\Big) l - \frac{1}{3} A_{ll} f\right\} + \frac{A}{3}\left\{\frac{lk}{2} + \frac{B}{6} f\right\}\\
&= l\Delta + \frac{lkA}{3}.
\end{aligned}
\]
This expression is zero, since $(f,\ m)^2$ vanishes; but since $l$ is assumed to be different from zero, we have
\[ \Delta + \frac{A}{3}\, k = 0. \]
Taking the second transvectant of this expression with $k$, we obtain:\footnote{Translator's note: In the last expression of the display, \ensuremath{\frac{B}{6}\, f} should be \ensuremath{\frac{B}{6}\, k}. The quartic identity is \ensuremath{(\Delta,k)^2=(B/6)k}; the resulting form has order four, not six.}
\[ (\Delta,\ k)^2 + \frac{A}{3}\, \Delta = 0 = \frac{B}{6}\, f + \frac{A}{3}\, \Delta. \]
Hence:
\[ \frac{A}{3}\, \Delta = 0. \]
It would therefore also follow from
\[ \frac{l^2}{2} + \frac{A}{3}\, \Delta = 0 \]
that $l^2=0$, contrary to our assumption.

If, therefore, \gesperrt{one} of the three quadratic forms vanishes, the other two vanish as well.

Let us now assume
\[ (1)\ l=0,\quad (2)\ k \lessgtr 0. \]
Then, on account of $(f,\ l)^2 = 2\Delta + \tfrac{A}{3} k = 0$, we have
\[ \Delta = \varrho \cdot k, \]
i.e. according to the theory of quartic forms, $k$ is either a perfect square, say
\[ k = \alpha^2 \cdot \beta^2 \]
\Folio{317}or else $k$ is a fourth power, say
\[
k = \alpha^4.
\]
In the first case, in which $(\alpha\beta)\lessgtr 0$, we have by hypothesis
\[
l = (f, k)^4 = 0.
\]
But since by no.~\XR{253} (1) $(f, k)^3$ is zero in every case, we also have:
\[
(ak)^3 a_x^3 k_y = 0,
\]
since the elementary covariants on the right-hand side vanish. If on the left we replace $k$ by $\alpha^2\beta^2$, we obtain
\[
a_x^3 (a\alpha)(a\beta)\{\alpha_y(a\beta) + \beta_y(a\alpha)\} = 0.
\]
Now $\alpha$ and $\beta$ are distinct, and since this relation holds for every value of $y$, the coefficients of $\alpha_y$ and $\beta_y$ must vanish separately, i.e. we must have:
\[
\begin{aligned}
a_x^3(a\alpha)(a\beta)^2 &= 0\\
a_x^3(a\alpha)^2(a\beta) &= 0.
\end{aligned}
\]
If we multiply the first equation by $\alpha_x$, the second by $-\beta_x$, and add, we obtain:\footnote{Translator's note: The second bracket in the braces should be \ensuremath{(a\alpha)}, not \ensuremath{(\alpha a)}. The stated subtraction gives \ensuremath{(a\beta)\alpha_x-(a\alpha)\beta_x=(\alpha\beta)a_x}.}
\[
a_x^3(a\alpha)(a\beta)\{(a\beta)\alpha_x - (\alpha a)\beta_x\} = a_x^4(a\alpha)(a\beta)(\alpha\beta) = 0,
\]
hence:
\[
a_x^4(a\alpha)(a\beta) = 0.
\]
If, therefore, one tries to express $a_x^6$ by means of the identity\footnote{Translator's note: The first term in the braces should be \ensuremath{(a\beta)\alpha_x}, by the same bracket identity as above.}
\[
a_x^6(\alpha\beta)^6 = \{(\alpha\beta)\alpha_x - (a\alpha)\beta_x\}^6
\]
the binomial expansion in this case reduces to\footnote{Translator's note: On the left one should read \ensuremath{a_x^6(\alpha\beta)^6}, as in the preceding identity. The last term on the right should have a plus sign, since it is the sixth power of the negative summand.}
\[
a_x^6(a\beta)^6 = (a\beta)^6\alpha_x^6 - (a\alpha)^6\beta_x^6,
\]
i.e. ``The form $f$ reduces to a binomial equation if
\[
R=0,\quad l=0,\quad k=\alpha^2\beta^2.\text{''}
\]
But if $l=0$ and the form $k$ is a fourth power, that is,
\weq{1}{k = \alpha^4,}
then we still have:
\[
(f, k)^3 = 0,
\]
hence by (1)
\[
a_x^3(a\alpha)^3 = 0,
\]
i.e. ``The form $f$ contains the linear factor $\alpha$ fourfold.''

Conversely, if $f$ has a fourfold linear factor $\alpha$, then $k$ is a fourth power and $l$ is identically zero. For in that case we have:\footnote{Translator's note: In the first line, \ensuremath{\alpha_x\beta_x^2} should read \ensuremath{a_xb_x^2}. In the symmetric symbolic product for the quartic, the first transvectant with the linear factor replaces one \ensuremath{a_x} by \ensuremath{(a\alpha)}, as in the computation on p.~311.}
\[
\FolioM{318}\begin{aligned}
\alpha^4(k\alpha) &= (ab)^4\alpha^4\cdot(a\alpha)\alpha_x\beta_x^2\\
&= (a\alpha)a_xb_x^2\{(a\alpha)b_x - (b\alpha)a_x\}^4\\
&= 0, \quad \text{since } a_x^3(a\alpha)^3 = 0.
\end{aligned}
\]
Hence $(k, \alpha) = 0$, i.e. $k = \alpha_x^4$.

But then $(f, k)^4 = 0$ as well, i.e. $l = 0$, as asserted.

\textit{Remark.} If $k$ is identically zero, then $f$ is either an octahedral form and can be solved by the method given in no.~\XR{195}, or $f$ contains a linear factor $\alpha_x$ at least fivefold [see § 19, on forms for which $(f,f)^4=0$].

\Art{293}{293}{293. Third case}\textit{Third case}: $A=0$, $C=0$. Finally, we wish to mention two further cases in which the relations among the invariants lead to equations solvable, if not algebraically, at least with the aid of elliptic functions. (See Clebsch, § 114 of the ``Binary Forms''.) If one sets up the system of forms of the \Example{55}modular equation (Jacobi, ``Fundamenta'', p.~27) with the single parameter $u$:
\weq{1}{v^6 + 4u^5v^5 + 5u^2v^4 - 5u^4v^2 - 4uv - u^6 = 0}
for the transformation of the fifth order\GNote{By way of explanation, let it be added here: if $k$ is the modulus of the \Example{21}elliptic integral $\int\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}}$, and $\lambda$ is the modulus of the new integral obtained from it by a transformation of the fifth order, then equation (1) holds between $\sqrt[4]{k}=u$ and $\sqrt[4]{\lambda}=v$.}, one finds that the invariants $A$ and $C$ vanish identically. Conversely, Clebsch (loc.\ cit.) has shown that $f = a_x^6$ can always be brought by a linear transformation to the form
\weq{2}{\varphi = \xi^6 + 5\xi^4\eta^2 + 15\xi^2\eta^4 - 4Z\xi\eta^5 - 5\eta^6}
with the single parameter $Z$, which is obtained from (1) by the substitution
\[
v = u\,\frac{\dfrac{\xi}{\eta} + u^4}{1 - u^4\dfrac{\xi}{\eta}}
\]
whenever the invariants $A$ and $C$ of the original form vanish. In this case the two quadratic covariants $l$ and $\mu$ have a common factor, and
\[
\frac{\eta}{\xi} = \frac{l\sqrt{-BD}}{2\mu}
\]
is the aforesaid linear transformation of the form $f$ into $\varphi$.

\NextFolio{319}\Art{294}{294}{294. Fourth case}\textit{Fourth case}: $B=\tfrac{7}{50}A^2$, $C=-\tfrac{9}{500}A^3$. A second kind of equation with a single parameter is represented by Brioschi's \Example{56}multiplier equation:
\weq{3}{z^6 - 4z^5 + 256k^2k'^2(z+1) = 0, \quad (k'^2 = 1 - k^2),}
which arises in seeking the multiplier $M$ for which the following relation holds:
\[
\frac{dy}{\sqrt{(1-y^2)(1-\lambda^2y^2)}} = \frac{1}{M}\cdot\frac{dx}{\sqrt{(1-x^2)(1-\varkappa^2x^2)}}.
\]
This multiplier $M$ is connected with $v$ in (1) by the equation
\[
M = \frac{v(1-uv^3)}{v-u^5}
\]
and with $z$ in (3) by
\[
M = \frac{1}{z+1}
\]
If one puts $z=\lambda\cdot\tfrac{\xi}{\eta}$ in (3), one can, according to Clebsch, write the equation in the form:
\weq{4}{a_0\xi^6 + 6a_1\xi^5\eta + 6a_5\xi\eta^5 + a_6\eta^6 = 0,}
where
\[
\begin{aligned}
a_0 &= \varrho\cdot\lambda^6, \quad a_1 = -\frac{2}{3}\varrho\lambda^5,\\
a_5 &= \frac{128}{3}\varrho\cdot\lambda k^2k'^2, \quad a_6 = 256\varrho\cdot k^2k'^2
\end{aligned}
\]
and
\[
a_0a_6 + 9a_1a_5 = 0.
\]
For this equation (4) one now finds by direct calculation the two properties of its invariants that characterize it:
\[
B = \frac{7}{50}A^2, \quad C = -\frac{9}{500}A^3,
\]
and conversely these suffice to bring the general form $f$ into form (4) by the transformation resulting from
\[
-8(a_1^3a_6^2 + a_0^2a_5^3)\xi\cdot\eta = m - \frac{A}{10}l
\]

\textit{Remark} 1. The modular equation (1) was used by Hermite in solving the quintic equation. He found that this sextic equation has a quintic resolvent for which $C=0$ and which can therefore be brought to the form:
\[
t^5 - t - \frac{1}{5\sqrt[4]{z}} = 0.
\]
\Folio{320}Brioschi, on the other hand, started from the multiplier equation (3) and arrived from it at the same resolvent as Hermite. (See the interesting historical account of this in Klein, ``Lectures on the Icosahedron'', especially § 3, p.~144.)

\textit{Remark} 2. For completeness I mention here also Brill's two normal forms of the sextic equation
\[
\begin{aligned}
&x^6 + 2px^5 + 3qx^4 + 4rx^3 + 3x^2 + 2px + q = 0\\
&x^6 + ax^4 + bx^3 + cx^2 + 1 = 0,
\end{aligned}
\]
into which \gesperrt{any} sextic equation can be transformed linearly after adjoining a root of a quintic equation (see nos.~\XR{273}--\XR{276}). The discriminant of these equations splits into two rational factors (see Math. Annalen, vol.\ XX, p.~330).

\SecMark{Simultaneous system of a quadratic and a cubic form}\GSec{31}{Simultaneous system of a quadratic and a cubic form.}

\Art{295}{295}{295. General considerations}\textit{General considerations.} The simultaneous systems of \gesperrt{several} binary forms play a prominent part in many problems of mathematics. I need only recall the solution of the equation of the ninth degree satisfied by the nine points of inflection of a curve of the third order, the trisection of elliptic and hyperelliptic functions, the reduction of elliptic integrals of the first kind to normal form, the theory of rational curves, the investigations of apolar and involutory systems, etc. It therefore seems appropriate to show by examples how such systems are set up. The simplest of these systems, and those that admit of immediate general treatment, are the simultaneous systems of $n$ linear forms, which consist of the $n$ forms themselves and the $\tfrac{n(n-1)}{2}$ determinants $(ab)$, and the simultaneous system of $n$ quadratic forms, which we have already set up. There is also little difficulty in determining the forms of the complete system that arises when a known complete system is transvected with the complete system of $n$ linear or $n$ quadratic forms. On the other hand, the investigations become more complicated when one has to consider even the simultaneous system of two forms, neither of which is quadratic or linear. We shall accordingly consider two examples in what follows; in the first, one of the ground forms will be quadratic and the other cubic; in the second, both forms will be of the third order. We now turn to the study of the simultaneous system of a quadratic and a cubic form.

\NextFolio{321}\Art{296}{296}{296. Plan of the investigation}\textit{Plan of the investigation.} Let the two given forms be
\[
f = a_x^2, \quad \varphi = \alpha_x^3;
\]
the complete system of $f$ consists of the two forms
\[
f, \quad A_{ff},
\]
and that of $\varphi$ of the four forms
\weq{2}{\varphi, \quad \Delta, \quad Q, \quad R = A_{\Delta\Delta}.}
Transvecting complete systems again yields complete systems. We therefore obtain the complete simultaneous system of $f$ and $\varphi$ if we transvect products
\[
U = f^\varrho \cdot A_{ff}^\sigma
\]
with products
\[
V = \varphi^\varkappa \cdot \Delta^\lambda \cdot Q^\mu \cdot A_{\Delta\Delta}^\nu
\]
that is, if we multiply them together and convolve them in all possible ways. Since invariants take no part in convolution, and since $Q$ is the Jacobian of $\varphi$ and $\Delta$, we may disregard the factors $A_{ff}$ and $A_{\Delta\Delta}$ in these products and regard higher powers of $Q$ as replaced, by means of the relation
\[
Q^2 = -\frac{1}{2}\{\Delta^3 + A_{\Delta\Delta}\varphi^2\}
\]
by expressions in $\varphi$ and $\Delta$. Our problem is therefore reduced to the following:
\begin{quote}
``To find all the indecomposable forms which arise from the convolutions
\[
(U, \; V)^\alpha = (f^\varrho, \; \varphi^\varkappa \cdot \Delta^\lambda \cdot Q)^\alpha
\]
when $\varrho, \varkappa, \lambda, \alpha$ take all possible values.''\footnote{Translator's note: The factor \ensuremath{Q} is optional here. To include all the products considered below, read \ensuremath{Q^\mu} with \ensuremath{\mu\in\{0,1\}}: the preceding relation eliminates higher powers, but does not require \ensuremath{Q} to occur.}
\end{quote}

Here, as before, we proceed step by step, first taking those products $V$ to be convolved with $f^\varrho$ which contain just one form, $\varphi^\mu$, or $\Delta^\mu$, or $Q$. Only afterwards do we examine convolutions with products $V$ that have more than one of the three forms as factors.

\Art{297}{297}{297. First group of transvectants}\textit{First group of transvectants.} We must therefore first inquire: What forms do the transvectants
\[
(f^\varrho, \; \Delta^\mu)^\alpha, \quad (f^\varrho, \; \varphi^\mu)^\alpha, \quad (f^\varrho, \; Q)^\alpha
\]
give rise to? The first symbol for the operation yields only two forms:
\[
(f, \; \Delta) \text{ and } (f, \; \Delta)^2 = A_{f\Delta},
\]
\Folio{322}as is known from the theory of two quadratic forms. The second symbol for the operation leads at first to the following six forms:
\[
(f, \; \varphi), \quad (f, \; \varphi)^2, \quad (f^2, \; \varphi)^3, \quad (f^2, \; \varphi^2)^4, \quad (f^3, \; \varphi^2)^5, \quad (f^3, \; \varphi^2)^6.
\]
Of these, however, the fourth and fifth forms are reducible. For
\[
\begin{array}{@{}l@{\quad}l@{\ }c@{\ }l@{}}
 & (f^2, \; \varphi^2)^4 & \text{contains the \Example{90}decomposable term} & (f, \; \varphi)^2 \cdot (f, \; \varphi)^2\\
\text{and} & (f^3, \; \varphi^2)^5 & \text{\quotedblbase\qquad\quotedblbase\qquad\quotedblbase\qquad\quotedblbase} & (f, \; \varphi)^2 \cdot (f^2, \; \varphi)^3.
\end{array}
\]
The other four forms, on the other hand, have no decomposable terms. There is no need to transvect higher powers of $f$ and $\varphi$. For every such transvectant $(f^\varrho, \; \varphi^\mu)^\alpha$ would have, a priori, a term that decomposes, namely the term
\[
(f^3, \; \varphi^2)^6 \cdot (f^{\varrho-3}, \; \varphi^{\mu-2})^{\alpha-6}.
\]
The third symbol for the operation, finally, yields only three forms in all,
\[
(Q, \; f), \quad (Q, \; f)^2, \quad (Q, \; f^2)^3,
\]
of which the first is reducible as the Jacobian of a Jacobian, while the other two forms must be included in the system.

\Art{298}{298}{298. Second group of transvectants}\textit{Second group of transvectants.} We now transvect products $V$ with $f^\varrho$, taking products of the form
\[
V = \Delta\varphi, \quad \Delta Q, \quad \Delta\varphi Q, \quad \varphi Q.
\]
But since the first three products have the factor $\Delta$, each of the transvectants
\[
(f^\varrho, \; \Delta\varphi)^\alpha, \quad (f^\varrho, \; \Delta Q)^\alpha, \quad (f^\varrho, \; \Delta\varphi Q)^\alpha
\]
will contain a term which has a power of $A_{f\Delta}$ as a factor and therefore decomposes. It remains, then, only to investigate the transvectants
\[
(f^\varrho, \; \varphi Q)^\alpha
\]
Here $\alpha$ must a priori be greater than 3, and consequently $\varrho$ must be at least 2. We thus have, to begin with, the three forms:
\[
(f^2, \; \varphi Q)^4, \quad (f^3, \; \varphi Q)^5, \quad (f^3, \; \varphi Q)^6.
\]
Only the last of these, an invariant, contains no decomposable term; the first, on the other hand, contains the term $(f, \; \varphi)^2 \cdot (f, \; Q)^2$, and the second the term $(f, \; \varphi)^2 \cdot (f^2, \; Q)^3$. It is superfluous to investigate further transvectants; they always have terms which have the invariant $(f^3, \; \varphi Q)^6$ as a factor.

\Art{299}{299}{299. Summary of the results}\textit{Summary of the results.} The complete simultaneous system of $f$ and $\varphi$ accordingly consists of the following 15 forms:
\begin{center}
\Folio{323}\begin{tabular}{@{}l@{ }c@{\qquad}l@{}}
Three cubic & covariants: & $\varphi, \; Q, \; (f, \; \varphi) = \vartheta$ \\
Three quadratic & \quotedblbase & $f, \; \Delta, \; (f, \; \Delta) = \Theta$ \\
Four linear & \quotedblbase & $(f, \; \varphi)^2, \; (f^2, \; \varphi)^3, \; (f, \; Q)^2, \; (f^2, \; Q)^3$ \\
\multicolumn{2}{@{}l@{\qquad}}{Five invariants:} & $A_{ff}, \; A_{\Delta\Delta}, \; A_{f\Delta}, \; (f^3, \; \varphi^2)^6, \; (f^3, \; \varphi \cdot Q)^6.$ \\
\end{tabular}
\end{center}

There must be a relation between the five invariants. For the two forms $f$ and $\varphi$ have only seven constants, three of which can be made to vanish by a linear transformation; hence only four can be independent of one another.

\Art{300}{300}{300. Introduction of simpler symbols for the forms of the system}\textit{Introduction of simpler symbols for the forms of the system.} For symbolic calculation it is again advantageous to replace those forms of the system which are not yet represented by a simple symbolic product by one of their terms. Such forms are the two linear covariants $(f, \; Q)^2$ and $(f^2, \; Q)^3$ and the two invariants $(f^3, \; \varphi^2)^6$, $(f^3, \; \varphi \cdot Q)^6$. For if we put
\[
\begin{aligned}
(f, \; \varphi)^2 &= (a\alpha)^2 \alpha_x = p\\
(f^2, \; \varphi)^3 &= (a\alpha)^2 (b\alpha) b_x = q = (f, \; p),
\end{aligned}
\]
then in place of the other two linear covariants $(f, \; Q)^2$ and $(f^2, \; Q)^3$ we may introduce the forms
\weq{1}{(p, \; \Delta) = (p\Delta)\Delta_x = r}
and, respectively,
\weq{2}{(\Theta, \; p) = (\Theta p)\Theta_x = s}
and in place of the two invariants mentioned, the forms
\weq{3}{(f, \; p^2)^2 = (ap)^2 = F}
and, respectively,
\weq{4}{(\Theta, \; p)^2 = (sp) = -M}

For we have:
\[
(f, \; Q)^2 = (a_x^2, \; (\alpha\Delta)\Delta_x \alpha_x^2)^2
\]
and $(\alpha\Delta)(a\alpha)^2\Delta_x = (p, \; \Delta) = r$ is a term of this transvectant. Further, we have:
\[
(f^2, \; Q)^3 = (a_x^2 b_x^2, \; (\alpha\Delta)\Delta_x \alpha_x^2)^3.
\]
If here, too, we pick out the term that arises by convolving the factors $a_x^2$ with $\alpha_x^2$ and $b_x$ with $\Delta_x$, we can represent it by
\[
(a\alpha)^2(\alpha\Delta)(b\Delta)b_x = (p\Delta)(b\Delta)b_x
\]
But the symbolic product $(p\Delta)(b\Delta)b_x$ is a term of the transvectant $(p, \; (b\Delta)b_x\Delta_x) = (p, \; \Theta)$, and accordingly $(f^2, \; \Theta)^3$ can indeed be replaced by $(\Theta, \; p) = -(p, \; \Theta)$.\footnote{Translator's note: Read \ensuremath{(f^2,Q)^3} for \ensuremath{(f^2,\Theta)^3}. It is the transvectant expanded immediately above, and \ensuremath{\Theta}, being quadratic, cannot supply three linear factors for convolution.}

\Folio{324}Moreover, the invariant $(f^3, \; \varphi^2)^6$ has the term
\[
(a\alpha)^2(b\beta)^2(c\alpha)(c\beta) = (f, \; p^2)^2 = (ap)^2 = F
\]
and finally the invariant $(f^3, \; \varphi \cdot Q)^6 = (a_x^2 b_x^2 c_x^2, \; \alpha_x^3 \cdot (\beta\Delta)\Delta_x \beta_x^2)^6$ has the term:
\[
(\beta\Delta) \cdot (a\alpha)^2(b\alpha) \cdot (b\Delta)(c\beta)^2 = -((b\Delta)b_x\Delta_x, \; p^2)^2 = -(\Theta, \; p)^2.
\]
After the introduction of these new symbols, the table of the simultaneous system of forms is therefore as follows:\footnote{Translator's note: In row 1), read \ensuremath{\varphi=\alpha_x^3} and \ensuremath{Q=(\alpha\Delta)\alpha_x^2\Delta_x}. The symbol \ensuremath{a} belongs to the quadratic \ensuremath{f}, whereas \ensuremath{\alpha} belongs to the cubic \ensuremath{\varphi}, as in no.~\XR{296} and in the preceding expansion of the transvectants with \ensuremath{Q}.}
\[
\begin{array}{@{}r@{\quad}r@{}l@{\quad}r@{}l@{\quad}r@{}l@{}}
1) & \varphi & {}= a_x^3, & Q & {}= (\alpha\Delta)a_x^2\Delta_x, & \vartheta & {}= (a\alpha)a_x\alpha_x^2;\\
2) & f & {}= a_x^2, & \Delta & {}= (\alpha\beta)^2\alpha_x\beta_x, & \Theta & {}= (a\Delta)a_x\Delta_x;\\
3) & p & {}= (a\alpha)^2\alpha_x, & q & {}= (ap)a_x, & r & {}= (p\Delta)\Delta_x,\\
 & & & s & {}= (\Theta p)\Theta_x;\\
4) & A_{ff} & {}= (ab)^2, & A_{\Delta\Delta} & {}= (\Delta\Delta_1)^2, & A_{f\Delta} & {}= (a\Delta)^2,\\
 & F & {}= (ap)^2, & M & {}= -(\Theta p)^2.
\end{array}
\]

The transvectants of these forms give rise to numerous relations which will be important in the various problems in which this particular simultaneous system plays a part. We obtain these relations, in the first place, by using earlier general theories of simultaneous systems or Jacobians; next by transvecting directly, in particular the quadratic forms with the linear ones and the linear forms with one another; and finally by trying to represent one and the same form in several ways. Following each of these three methods, we shall now determine a series of relations.

\Art{301}{301}{301. First series of relations}\textit{First series of relations.} The simultaneous system of $f$ and $\Delta$, which consists of the six forms
\[
f, \quad \Delta, \quad \Theta, \quad A_{ff}, \quad A_{\Delta\Delta}, \quad A_{f\Delta}
\]
at once yields a series of relations which we have already established in the theory of simultaneous quadratic forms. We obtained there (cf. no.~\XR{127}):
\begin{gather*}
\left.\begin{aligned} 2A_{\Theta\Theta} &= A_{ff}A_{\Delta\Delta} - A_{f\Delta}^2 \\ A_{f\Theta} &= 0, \quad A_{\Delta\Theta} = 0 \end{aligned}\right\} \tag{I}\\
\left.\begin{aligned} (1) &\quad 2(\Theta, \; f) = A_{ff}\Delta - A_{f\Delta}f \\ (2) &\quad 2(\Delta, \; \Theta) = A_{\Delta\Delta}f - A_{f\Delta}\Delta \\ (3) &\quad -2\Theta^2 = A_{ff}\Delta^2 - 2A_{f\Delta}f\Delta + A_{\Delta\Delta}f^2 \end{aligned}\right\}. \tag{II}
\end{gather*}
The last of these relations at once gives the relation between invariants mentioned in no.~\XR{299}; for if in it we replace $x$ by $p$ and put provisionally
\[
(\Delta p)^2 = L,
\]
\Folio{325}we obtain:
\weq{III}{-\,2\,M^2 = A_{ff}L^2 - 2\,A_{f\Delta}F\cdot L + A_{\Delta\Delta}F^2.}
Just as we have here expressed the squares of the two skew forms $\Theta$ and $M$ in terms of even forms, we can likewise express the squares of the other three skew forms, $q$, $r$, $s$ of the system in terms of even forms. One readily finds
\weq{IV}{\left.\begin{aligned}
(1)&\quad q^2 = f\cdot F - \tfrac{1}{2}\,p^2\,A_{ff}\\[6pt]
(2)&\quad r^2 = \Delta\cdot L - \tfrac{1}{2}\,p^2\,A_{\Delta\Delta}\\[6pt]
(3)&\quad -\,s^2 = \Theta\cdot M + \tfrac{1}{2}\,p^2\,A_{\Theta\Theta}
\end{aligned}\right\},}
either by using the theorems on Jacobians established earlier or, more briefly still, by squaring identities such as $p_x\,(ab) = a_x\,(bp) - b_x\,(ap)$\footnote{Translator's note: One side needs the opposite sign: \ensuremath{p_x(ab)=b_x(ap)-a_x(bp)}. The sign disappears on squaring.} and the two analogous ones.

\Art{302}{302}{302. Second series of relations}\textit{Second series of relations.} We can further establish relations between forms by directly transvecting the forms $p$,
$q$, $r$, $s$ with one another or with the forms $f$, $\Delta$, $\Theta$. They are all easy to calculate, and we may therefore confine ourselves to examples which we shall use later in the typical representation of $f$ and $\varphi$. These are, in the first place, the transvectants of $f$ with the linear covariants. One finds:\GNoteText{In Clebsch's ``Binary Forms'' the formula is $(f,\
r) = +\,s$.}
\weq{V}{\left.\begin{aligned}
(f,\ p) &= \phantom{-}q \quad \text{(cf. no.~\XR{300})}\\[6pt]
(f,\ q) &= -\tfrac{1}{2}\,A_{ff}\,p\\[6pt]
(f,\ r) &= -\,s + \tfrac{1}{2}\,A_{f\Delta}\,p\GMark \\[6pt]
(f,\ s) &= +\tfrac{1}{2}\left\{A_{f\Delta}\,q + A_{ff}\,r\right\}
\end{aligned}\right\}.}
The following developments may serve to verify the last three relations of this group:
\[
\begin{aligned}
(f,\ q) &= (f,\ (f,\ p)) = (ab)(bp)a_x = \tfrac{1}{2}\,(ab)\left\{(bp)a_x -
(ap)b_x\right\}\\
&= -\tfrac{1}{2}\,(ab)^2\cdot p\\
(f,\ r) &= (f,\ (p,\ \Delta)) = (p\Delta)(a\Delta)a_x\,;\quad
(a\Delta)a_x\Delta_y = \Theta_x\Theta_y + \tfrac{1}{2}\,A_{f\Delta}(xy)\\
&\quad\text{[cf. no.~\XR{125} (2)]}\\
(f,\ s) &= ((f,\ (\Theta,\ p)) = (\Theta p)(a\Theta)a_x = -((\Theta,f),p) =
-\tfrac{1}{2}(A_{ff}\Delta - A_{f\Delta}f,\ p).
\end{aligned}
\]

\Folio{326}We add:
\weq{VI}{\left.\begin{aligned}
(qp) &= ((f,\ p),\ p) = (ap)^2 = F\\
(rp) &= -\,((\Delta,\ p),\ p) = -\,(\Delta p)^2 = -\,L\\
(sp) &= ((\Theta,\ p),\ p) = (\Theta p)^2 = -\,M\\
(qr) &= ((f,\ p),\ (p,\ \Delta)) = (-(f,\ \Delta),\ p^2)^2 = -\,(\Theta p)^2 = +\,M\\
(qs) &= ((f,\ p),\ (\Theta,\ p)) = ((f,\ \Theta),\ p^2)^2 = -\tfrac{1}{2}\left\{A_{ff}L - A_{f\Delta}F\right\}\\
(rs) &= ((\Delta,\ p),\ (\Theta,\ p)) = ((\Delta,\ \Theta),\ p^2)^2 = -\tfrac{1}{2}\left\{A_{f\Delta}L - A_{\Delta\Delta}F\right\}
\end{aligned}\right\}.}
With the aid of these two groups (V) and (VI)\footnote{Translator's note: In the last line of (VI), the right-hand side gives \ensuremath{(sr)}, not \ensuremath{(rs)}. By no.~\XR{300}(1), \ensuremath{r=(p,\Delta)=-(\Delta,p)}. Thus one may read \ensuremath{(sr)} for \ensuremath{(rs)}, or negate every expression to the right of the first equality sign.} of relations one can now also write down at once the values of those invariants which arise when we transvect the form $f$ twice with any product of two linear covariants. One finds immediately:
\weq{VII}{\left.\begin{aligned}
(f,\ pq)^2 &= (q,\ q) = 0\\
(f,\ pr)^2 &= (q,\ r) = +\,M\\
(f,\ ps)^2 &= (q,\ s) = -\tfrac{1}{2}\left\{A_{ff}L - A_{f\Delta}F\right\}\\
(f,\ qr)^2 &= -\tfrac{1}{2}\,A_{ff}(p,\ r) = -\tfrac{1}{2}\,A_{ff}L\\
(f,\ qs)^2 &= -\tfrac{1}{2}\,A_{ff}(p,\ s) = -\tfrac{1}{2}\,A_{ff}M\\
(f,\ rs)^2 &= \left(-\,s + \tfrac{1}{2}\,A_{f\Delta}p,\ s\right) = \tfrac{1}{2}\,A_{f\Delta}M
\end{aligned}\right\}.}

\Art{303}{303}{303. Third series of relations}\textit{Third series of relations.} The third series of relations has its origin in the \gesperrt{fundamental relation} of this simultaneous system
\weq{VIII}{\Theta = (f,\ \Delta) = (\varphi,\ p).}
We prove it by transforming the form
\[
\Theta = (a\Delta)\,a_x\,\Delta_x = (\alpha\beta)^2(a\alpha)\,a_x\,\beta_x
\]
with the aid of the identity theorem. For we have
\[
\begin{aligned}
\Theta &= (\alpha\beta)^2(a\alpha)\,a_x\,\beta_x = (a\alpha)(\alpha\beta)\,\beta_x\left\{\alpha_x(a\beta) - \beta_x(a\alpha)\right\}\\
&= (a\alpha)(a\beta)(\alpha\beta)\,\alpha_x\,\beta_x - (a\alpha)^2(\alpha\beta)\,\beta_x^2\\
&= -\,(a\alpha)^2(\alpha\beta)\,\beta_x^2,
\end{aligned}
\]
since the first term on the right vanishes identically. If now, in
$(a\alpha)^2(\alpha\beta)\,\beta_x$, we introduce the symbol $p_x = (a\alpha)^2\alpha_x$,\footnote{Translator's note: The product here should end in \ensuremath{\beta_x^2}, as it does in the preceding display. Introducing \ensuremath{p} replaces \ensuremath{(a\alpha)^2(\alpha\beta)} by \ensuremath{(p\beta)} and leaves both linear factors in \ensuremath{\beta_x} unchanged.} we obtain:
\[
\Theta = -\,(p\beta)\,\beta_x^2 = (\varphi,\ p).
\]
From this fundamental relation (VIII) there follow, in particular, the following important relations:
\weq{IX}{\FolioM{327}\left.\begin{aligned}
s &= (\Theta,\ p) = ((\varphi,\ p),\ p) = (\varphi,\ p)^2 = (\alpha p)^2\alpha_x\\
M &= -\,(s,\ p) = -\,((\varphi,\ p)^2,\ p) = -\,(\alpha p)^3\\
-\,r &= (\Delta p)\,\Delta_x = (\alpha\beta)^2(\beta p)\,\alpha_x^2 = (\alpha_x^3,\ (\beta p)\,\beta_x)^2 = (\varphi,\ \Theta)^2\\
L &= (\Delta p)^2 = (\alpha\beta)^2(\alpha p)(\beta p) = ((\alpha p)\,\alpha_x^2,\ (\beta p)\,\beta_x^2) = A_{\Theta\Theta}\\
&= \tfrac{1}{2}\left\{A_{ff}A_{\Delta\Delta} - A_{f\Delta}^2\right\}\\
(\Theta,f) &= p^2 + (\varphi,\ q)
\end{aligned}\right\}.}
As for the last of these relations,\footnote{Translator's note: In (IX), in the line for \ensuremath{-r}, read \ensuremath{(\alpha\beta)^2(\beta p)\,\alpha_x} and \ensuremath{(\alpha_x^3,(\beta p)\,\beta_x^2)^2}. The first expression comes from convolving one linear factor of the quadratic \ensuremath{\Delta}; the second uses the quadratic \ensuremath{\Theta=(\beta p)\,\beta_x^2}. In the line for \ensuremath{L}, the transvectant of the two quadratic expressions requires superscript \ensuremath{2}, since \ensuremath{A_{\Theta\Theta}=(\Theta,\Theta)^2}.} its correctness follows from the following development. We have:\footnote{Translator's note: In the first line of the calculation below, read \ensuremath{((\alpha p)\,\alpha_x^2,\ a_x^2)}. The first argument is the quadratic \ensuremath{\Theta=(\varphi,p)=(\alpha p)\alpha_x^2}.}
\[
\begin{aligned}
(\Theta,\ f) &= ((\varphi,\ p),\ f) = ((\alpha p)\,\alpha_x,\ a_x^2) = (\alpha p)(\alpha a)\,\alpha_x\,a_x\\
&= (\alpha a)\,\alpha_x\left\{\alpha_x(ap) + p_x(\alpha a)\right\}\\
&= (\alpha q)\,\alpha_x^2 + p_x^2 = (\varphi,\ q) + p^2.
\end{aligned}
\]
We shall thus conclude our investigations of the relations between the covariants of the simultaneous system of $f$ and $\varphi$, and now pass to some applications.

\Art{304}{304}{304. Typical representation}\textit{Typical representation.} The two forms $f$ and $\varphi$ can be represented typically with the aid of two of their four simultaneous linear invariants.\footnote{Translator's note: Read ``covariants'': the four linear forms \ensuremath{p}, \ensuremath{q}, \ensuremath{r}, \ensuremath{s} of no.~\XR{300} are meant.} If for this purpose we start again from identities such as
\[
\begin{aligned}
(pq)^2\,a_x^2 &= \left\{(aq)\,p_x - (ap)\,q_x\right\}^2\\
(pq)^3\,\alpha_x^3 &= \left\{(\alpha q)\,p_x - (\alpha p)\,q_x\right\}^3
\end{aligned}
\]
then for the first of them the values of the typical coefficients follow immediately from the relations in no.~\XR{302}. We have, for example:
\[
\begin{aligned}
F^2\cdot f &= (aq)^2\cdot p_x^2 - 2\,(ap)(aq)\,p_x\,q_x + (ap)^2\,q_x^2\\
&= (f,\ q)^2\cdot p_x^2 - 2\,(f,\ pq)\,p_x\,q_x + (f,\ p)^2\cdot q_x^2\\
&= \tfrac{1}{2}\,A_{ff}F\cdot p_x^2 + F\cdot q_x^2
\end{aligned}
\]
or
\[
F\cdot f = \tfrac{1}{2}\,A_{ff}\,p_x + q_x^2,
\]
a result which we have already obtained elsewhere (no.~\XR{301}, IV).\footnote{Translator's note: In the middle line of the expansion of \ensuremath{F^2 f}, read \ensuremath{(f,pq)^2} for \ensuremath{(f,pq)}: the product \ensuremath{(ap)(aq)} uses two convolutions, and (VII) gives its value as zero. In the display for \ensuremath{Ff}, read \ensuremath{p_x^2} for \ensuremath{p_x}, as follows by dividing the preceding line by \ensuremath{F} and as is also required by (IV)(1).}

The typical coefficients for the second identity
\[
-\,F^3\cdot\varphi = (\alpha q)^3\,p_x^3 - 3\,(\alpha q)^2(\alpha p)\,p_x^2\,q_x + 3\,(\alpha q)(\alpha p)^2\,p_x\,q_x^2 - (\alpha p)^3\,q_x^3
\]
are calculated with the aid of the relations developed in no.~\XR{303}:
\[
\begin{aligned}
\Theta &= (\varphi,\ p)\ = (\alpha p)\,\alpha_x^2\\
s &= (\varphi,\ p)^2 = (\alpha p)^2\,\alpha_x.
\end{aligned}
\]

\Folio{328}From these one obtains at once:
\[
\begin{aligned}
(\alpha p)^3 &= (sp) = -\,M\\
(\alpha p)^2(\alpha q) &= (sq) = \tfrac{1}{2}\left\{A_{ff}L - A_{f\Delta}F\right\}\\
(\alpha p)(\alpha q)^2 &= (\Theta,\ q^2)^2 = \left(\Theta,\ F\cdot f - \tfrac{1}{2}\,A_{ff}p^2\right)^2 = -\tfrac{1}{2}\,A_{ff}(\Theta p)^2 = \tfrac{M}{2}\cdot A_{ff}\\
(\alpha q)^3 &= \left((\alpha q)\,\alpha_x^2,\ q^2\right)^2 = \left((\alpha q)\,\alpha_x^2,\ Ff - \tfrac{1}{2}\,A_{ff}p^2\right)^2\\
&= F\cdot(\alpha q)(\alpha a)^2 - \tfrac{1}{2}\,A_{ff}\cdot(\alpha q)(\alpha p)^2 = F\cdot(pq) - \tfrac{1}{2}\,A_{ff}(sq).
\end{aligned}
\]
The typical coefficients could be calculated just as simply if we wished to represent $f$ and $\varphi$ by means of any other two linear covariants.

\Art{305}{305}{305. Exceptional cases for typical representation}\textit{Exceptional cases for typical representation.} Typical representation becomes impossible as soon as the two invariants
\[
\begin{aligned}
F &= (ap)^2\\
L &= (\Delta p)^2
\end{aligned}
\]
both vanish identically; for in this case all the invariants
\[
(pq),\ (pr),\ (ps),\ (qr),\ (qs),\ (rs),
\]
also vanish, as a glance at relations (VI) in no.~\XR{302} shows, and the four linear covariants are therefore no longer independent of one another.

The vanishing of $F$ and $L$, however, means nothing other than that $f$ and $\Delta$ have the common factor $p$. But in this case $\varphi$ must contain the linear factor $p$ to the second power. For if we multiply
\weq{1}{(ap)\,\Delta_x - (\Delta p)\,a_x = (a\Delta)\,p_x}
by
\weq{2}{a_y\,\Delta_x + \Delta_y\,a_x = 2\,(a_x\,\Delta_x)_y,}
we obtain:
\[
\bigl((ap)\,\Delta_x - (Ap)\,a_x\bigr)\,\bigl(a_y\,\Delta_x + \Delta_y\,a_x\bigr) = 2\,\bigl((a\Delta)\,a_x\,\Delta_x\bigr)_y\,p_x\,.
\]
If, however, we replace $y$ by $p$ in this equation,\footnote{Translator's note: Read \ensuremath{(\Delta p)} for \ensuremath{(Ap)} in the first parenthesis of the preceding display. That parenthesis is the left-hand side of (1), copied into the product with (2).} we obtain
\[
(ap)^2\,\Delta_x^2 - (\Delta p)^2\,a_x^2 = 2\,p_x\,(\Theta,\ p).
\]
The left-hand side is zero since $F = L = 0$; hence we also have
\[
(\Theta,\ p) = (\alpha p)^2\,\alpha_x = 0,
\]
i.e. $\varphi$ contains the factor $p$ to the second power.

Conversely, one finds in the same way that, if $\varphi$ contains a linear factor of $f$ to the second power, $F$ and $L$ must vanish, and consequently $p$, $q$, $r$, $s$ are proportional to one another.

\Folio{329}$F$ and $L$ also vanish if $\Delta$ is proportional to $f$, that is,
if $\Theta = 0$; but then there can no longer be any question of a simultaneous
system of $f$ and $\varphi$ at all.

\Art{306}{306}{306. Resultant of f and φ}\textit{Resultant of f and $\varphi$.} To obtain the resultant of $f$ and
$\varphi$, we use the same principles as we employed in seeking the discriminants
of forms of the fifth and sixth orders. Let $\lambda$ be the common factor of $f$ and $\varphi$.
In particular, the first transvectant of $\varphi$ with $\lambda$ then also has this factor.
Let $\mu$ be the second linear factor of $f$, and $\nu$ the second factor of $(\varphi, \lambda)$; we can then formulate our conditions as follows:
\[
a_x^2 = \lambda\mu, \quad \alpha_x^2(\alpha\lambda) = \lambda\nu.
\]
If we try to calculate the invariants of the system on the basis of these
assumptions, a relation between them will result which, in view of the
hypothesis and of its degree in the coefficients, can only be the resultant
of $f$ and $\varphi$.

We first calculate the invariant $F = (ap)^2$. The form $p$ was
represented by:
\[
\begin{aligned}
p &= (\alpha a)^2 \alpha_x, \quad \text{or, since } a_x^2 = \lambda\mu,\\
p &= (\alpha\lambda)(\alpha\mu)\alpha_x = ((\alpha\lambda)\alpha_x^2, \mu) = (\lambda\nu, \mu).
\end{aligned}
\]
Now:
\[
(\lambda\nu, \mu) = \frac{1}{2}\nu(\lambda\mu) + \frac{1}{2}\lambda(\nu\mu).
\]
But since
\[
\nu(\lambda\mu) = (\nu\mu)\lambda + (\lambda\nu)\mu,
\]
we obtain:
\[
(\lambda\nu, \mu) = \lambda(\nu\mu) + \frac{1}{2}\mu(\lambda\nu) = p.
\]
If, then, we form the second transvectant $(ap)^2 = F$, we obtain
\[
F = \left(a_x^2, \ \lambda^2(\nu\mu)^2 + \lambda\cdot\mu(\nu\mu)(\lambda\nu) + \frac{1}{4}\mu^2(\lambda\nu^2)\right)^2,
\]
or, since $a_x^2 = \lambda\cdot\mu$, and consequently the first and third
terms of the transvectant are zero, we obtain:\footnote{Translator's note: The last term in the preceding display should read \ensuremath{\tfrac14\mu^2(\lambda\nu)^2}. In squaring the expression for \ensuremath{p}, one must square the whole bracket \ensuremath{(\lambda\nu)}.}
\weq{1}{F = (a_x^2, \ b_x^2(\nu\mu)(\lambda\nu))^2 = (\nu\mu)(\lambda\nu)\cdot A_{ff}.}
If we next calculate the simultaneous invariant $A_{f\Delta}$, we find:
\[
A_{f\Delta} = (\Delta\lambda)(\Delta\mu) = (\alpha\beta)^2(\beta\lambda)(\alpha\mu).
\]
The expression on the right is nothing other than the second transvectant
\[
((\beta\lambda)\beta_x^2, \ (\alpha\mu)\alpha_x^2)^2 = (\lambda\nu, \ (\alpha\mu)\alpha_x^2)^2 = (\alpha\lambda)(\alpha\nu)(\alpha\mu).
\]

\Folio{330}But we have:
\[
(\alpha\lambda)(\alpha\nu)(\alpha\mu) = ((\alpha\lambda)\alpha_x^2, \ \mu\nu)^2 = (\lambda\nu, \ \mu\nu) = \frac{1}{2}(\nu\mu)(\lambda\nu),
\]
hence:\footnote{Translator's note: In the preceding display, read \ensuremath{(\lambda\nu,\mu\nu)^2} for \ensuremath{(\lambda\nu,\mu\nu)}. The final scalar is obtained by the second, not the first, transvectant of the two quadratics.}
\weq{2}{2A_{f\Delta} = (\nu\mu)(\lambda\nu).}
If we substitute the value of $(\nu\mu)(\lambda\nu)$ in relation (1), we
obtain:
\[
F - 2A_{f\Delta}\cdot A_{ff} = 0.
\]

This relation therefore holds on the assumption that $f$ and $\varphi$
have a common factor. Moreover, it is of degree $2 + 3 = 5$ in the
coefficients, and its left-hand side may accordingly be regarded as the resultant of $f$
and $\varphi$.

\SecMark{The simultaneous system of two cubic forms}\GSec{32}{The simultaneous system of two cubic forms.}

\Art{307}{307}{307. First formulation of the problem}\textit{First formulation of the problem.} The complete system of a
cubic form consists of the four forms:
\[
a_x^3 = f, \quad (f,f)^2 = \Delta, \quad (f,\Delta) = Q, \quad (\Delta,\Delta)^2 = A_{\Delta\Delta}.
\]

Let $\varphi$ be a second cubic form; we shall denote the forms of its complete
system by
\[
\alpha_x^3 = \varphi, \quad (\varphi,\varphi)^2 = \nabla, \quad (\varphi,\nabla) = K, \quad (\nabla,\nabla)^2 = A_{\nabla\nabla}.
\]

We set ourselves the problem of determining the simultaneous system of the two forms $f$ and
$\varphi$. By the general theorems, § 38,\footnote{Translator's note: This volume has only 34 sections. The theorems on the transvection of systems are in § 20.} we obtain it by transvecting
the two products
\[
\begin{aligned}
U &= f^{\lambda_1}\cdot Q^{\lambda_2}\cdot \Delta^{\lambda_3}\\
V &= \varphi^{\mu_1}\cdot K^{\mu_2}\cdot \nabla^{\mu_3}
\end{aligned}
\]
with one another, i.e. by multiplying them together and applying convolution to the
product $U\cdot V$ in the usual manner in every possible way.
If such a transvectant
\[
F = (U,V)^{\varrho} = (f^{\lambda_1}\cdot Q^{\lambda_2}\cdot \Delta^{\lambda_3}, \ \varphi^{\mu_1}\cdot K^{\mu_2}\cdot \nabla^{\mu_3})^{\varrho}
\]
contains no decomposable term, it yields a form of the system.

\Art{308}{308}{308. Reduction of the problem}\textit{Reduction of the problem.} The number of products
$U\cdot V$ to be convolved can be reduced from the outset, since, with few exceptions, one can readily recognize which of them lead to transvectants with decomposable terms.

First: Products containing a power of $\Delta$ or $\nabla$ higher than the second are left out of consideration on account of the familiar relation:
\[
\Delta^3 + 2Q^2 + A_{\Delta\Delta}f^2 = 0.
\]

Secondly: If $U$ contains a form $\Delta$ and at the same time $V$ a form
$\nabla$, then convolutions higher than the second are excluded, since terms with the factor $A_{\Delta\nabla} = (\Delta,\nabla)^2$ can always be formed.

\Folio{331}Thirdly: For transvectants whose index exceeds 3, $U$ can contain only
one factor $f$ or $Q$, and $V$ only one factor $\varphi$ or $K$, since
these forms are of the same order and there would therefore always be
terms having the third transvectants $(f,\varphi)^3$,
$(f,K)^3$, $(\varphi,Q)^3$ as factors. For lower transvectants, however,
the case in which $U$ or $V$ consists of more than one factor is in any
event excluded if that factor is of the third order.

Fourthly: Transvectants of a power of $f$, or of $Q$, with a power of
$\nabla$ are left out of account, since already $(f^2,\nabla^2)^4$ or
$(Q^2,\nabla^2)^4$ contain terms which are products of earlier
transvectants, namely $(f,\nabla)^2\cdot(f,\nabla)^2$ or
$(Q,\nabla)^2\cdot(Q,\nabla)^2$.

Thus among all the products $U\cdot V$ we are to convolve only those in which
\begin{enumerate}
\item[1)] $U$ and $V$ each contain only \gesperrt{one} form,
\item[2)] $U$ (or $V$) contains one form and $V$ (or $U$) a second power of $\nabla$ (respectively $\Delta$).
\end{enumerate}

\Art{309}{309}{309. Construction of the individual forms}\textit{Construction of the individual forms.} We now form the
individual transvectants:
\GTag{1)}{U = f, \quad V = \varphi.}
Transvecting them gives three forms:
\begin{gather*}
(f,\varphi) = \vartheta, \quad (f,\varphi)^2 = \Theta, \quad (f,\varphi)^3 = J.\\
U = f, \quad V = \nabla, \quad \text{or} \quad U = \Delta, \quad V = \varphi. \tag*{2)}
\end{gather*}

We obtain six forms\footnote{Translator's note: The last entry should
be \ensuremath{(\varphi,\Delta^2)^3}. The second pair in case 2 uses
\ensuremath{\Delta}, not \ensuremath{\nabla}; the corrected entry is
the one listed among the linear forms on p.~333.}:
\begin{gather*}
\begin{aligned}
&(f,\nabla), \ (f,\nabla)^2, \ (f,\nabla^2)^3\\
&(\varphi,\Delta), \ (\varphi,\Delta)^2, \ (\varphi,\nabla^2)^3.
\end{aligned}\\
U = \Delta, \quad V = \nabla. \tag*{3)}
\end{gather*}

Two forms arise:
\begin{gather*}
(\Delta,\nabla) \quad \text{and} \quad (\Delta,\nabla)^2.\\
U = Q \quad \text{and} \quad V \tag*{4)}
\end{gather*}
is any form of the second system. The first transvectants are the
forms:
\[
(Q,\varphi), \ (Q,\nabla); \ (Q,K),
\]
and correspondingly\footnote{Translator's note: Read
\ensuremath{(K,\Delta)} here and \ensuremath{(K,\Delta)^2} in the list
of second transvectants below. Interchanging the two systems sends
\ensuremath{Q} to \ensuremath{K} and \ensuremath{\nabla} to
\ensuremath{\Delta}.}
\[
(K,f), \ (Q,\Delta);
\]
they are reducible as Jacobians of Jacobians.

As second transvectants one obtains:
\[
\begin{aligned}
&(Q,\varphi)^2, \ (Q,\nabla)^2, \ (Q,K)^2\\
&(K,f)^2, \ (Q,\Delta)^2.
\end{aligned}
\]

\Folio{332}Of these, $(Q,K)^2$ is reducible; for if we convolve the product
\[
a_x^2\Delta_x(a\Delta)\cdot \alpha_x^2\nabla_x(\alpha\nabla)
\]
twice and form in particular the term
\[
G = a_x\alpha_x(a\nabla)(\alpha\nabla)(a\Delta)(\alpha\Delta),
\]
the product theorem can be applied directly to it, and one
finds\footnote{Translator's note: In the next display,
\ensuremath{\alpha_x\alpha_x} should read \ensuremath{a_x\alpha_x},
as in the definition of \ensuremath{G} above and in the expansion
below.}
\[
\begin{aligned}
G &= \alpha_x\alpha_x(a\nabla)(\alpha\nabla)(a\Delta)(\alpha\Delta)\\
&= \frac{1}{2}a_x\alpha_x\{(\nabla\alpha)^2(\Delta a)^2 + (\nabla a)^2(\Delta\alpha)^2 - (\nabla\Delta)^2(a\alpha)^2\}.
\end{aligned}
\]

The first term on the right is zero because of $(\Delta a)^2$ or
$(\nabla\alpha)^2$. [Cf. no.~\XR{145}, (I).] The second is $(f,\nabla)^2\cdot(\varphi,\Delta)^2$,
the third $(\nabla,\Delta)^2\cdot(f,\varphi)^2$. Thus the term
$G$ is reducible, and consequently so is $(Q,K)^2$ itself.

Finally, as third transvectants one obtains\footnote{Translator's note:
Read \ensuremath{(K,f)^3} for \ensuremath{(Q,f)^3} and
\ensuremath{(K,\Delta^2)^3} for \ensuremath{(K,\nabla^2)^3}.
These are the counterparts of \ensuremath{(Q,\varphi)^3} and
\ensuremath{(Q,\nabla^2)^3} under interchange of the two systems.
The reduction below is for \ensuremath{(K,\Delta^2)^3}.}:
\[
\begin{aligned}
&(Q,\varphi)^3, \ (Q,f)^3, \ (Q,K)^3\\
&(Q,\nabla^2)^3, \ (K,\nabla^2)^3.
\end{aligned}
\]

Of these transvectants the last two are reducible. It is necessary to
show this only for $(K,\Delta^2)^3$; for the form $(Q,\nabla^2)^3$
reducibility follows from the corresponding roles of the forms $Q$
and $\nabla$. The third polar of $K$ is:
\[
K_{y^3} = (\alpha\nabla)\alpha_y^2\nabla_y,
\]
and the third polar of $\Delta_x^4$ is
\[
\Delta_{y^3}^2 = \Delta_{y^2}\Delta_{1y}\Delta_{1x}.
\]

By convolving the product
\[
(\alpha\nabla)\alpha_y^2\nabla_y\cdot \Delta_{y^2}\Delta_{1y}\Delta_{1x}
\]
three times in all possible ways, we obtain the transvectant\footnote{Translator's note:
The second summand is missing a final factor \ensuremath{\Delta_{1x}}.
The three convolutions use the factors with argument \ensuremath{y},
leaving \ensuremath{\Delta_{1x}} in both summands.}
\[
(K,\Delta^2)^3 = \frac{1}{3}(\alpha\nabla)(\alpha\Delta)^2(\nabla\Delta_1)\Delta_{1x} + \frac{2}{3}(\alpha\nabla)(\alpha\Delta_1)(\nabla\Delta)(\alpha\Delta).
\]

The difference of these two terms, however, is zero, since it contains
the factor $(\alpha\nabla)^2$ (cf. no.~\XR{145}); consequently they are
equal, and we obtain:
\[
(K,\Delta^2)^3 = (\alpha\nabla)(\alpha\Delta)^2(\nabla\Delta_1)\Delta_{1x}.
\]

If we replace $\Delta_1$ here by $(ab)^2a_xb_x$, we obtain:
\[
\begin{aligned}
(K,\Delta^2)^3 &= (ab)^2(\alpha\Delta)^2(\alpha\nabla)(\nabla a)b_x\\
&= (\alpha\nabla)(\nabla a)b_x\{(b\Delta)(a\alpha) - (a\Delta)(b\alpha)\}^2.
\end{aligned}
\]

If one expands the right-hand side by the binomial theorem, the first
and last terms are zero because of the factor $(b\Delta)^2$.\footnote{Translator's note:
The stated factor occurs in the first term. The last contains
\ensuremath{(a\Delta)^2}, which vanishes by the same identity
(no.~\XR{145}, (I)).} It therefore reduces to:
\[
\FolioM{333}\begin{aligned}
(K, \Delta^2)^3 &= -2(\alpha\nabla)(\nabla a)(a\alpha)(b\alpha)(a\Delta)(b\Delta)b_x\\
&= -2(\alpha\nabla)(a\Delta)(b\Delta)(a\alpha)b_x\{(\nabla b)(a\alpha)-(ab)(\nabla\alpha)\}\\
&= -2(a\alpha)^2(\alpha\nabla)(\nabla b)(a\Delta)(b\Delta)b_x.
\end{aligned}
\]

Since the bracket factor $(a\alpha)^2$ occurs on the right, we seek to
transform this expression by means of the series expansion
\[
(a\alpha)^2 a_y\alpha_x = \Theta_x\Theta_y + \frac{1}{2}J(yx)
\]
by replacing $y$ in it by $\Delta$ and $x$ by $\nabla$. One thus obtains:
\[
(a\alpha)^2(a\Delta)(\alpha\nabla) = (\Theta\nabla)(\Theta\Delta) + \frac{1}{2}J(\Delta\nabla).
\]

If we insert this in $(K, \Delta^2)^3$, we obtain:
\[
\begin{aligned}
(K, \Delta^2)^3 &= -2b_x(b\Delta)(\nabla b)\{(\Theta\nabla)(\Theta\Delta)+\frac{1}{2}J(\Delta\nabla)\}\\
&= +2b_x(b\Delta)(\Theta\Delta)(b\nabla)(\Theta\nabla) + J(\Delta\nabla)(b\Delta)(b\nabla)b_x.
\end{aligned}
\]

For the first term the product theorem gives:
\[
(b\Delta)(\Theta\Delta)(b\nabla)(\Theta\nabla) = \frac{1}{2}\{(b\Delta)^2(\Theta\nabla)^2+(\Theta\Delta)^2(b\nabla)^2-(\Delta\nabla)^2(b\Theta)^2\}.
\]

The first term in this sum is zero because of $(b\Delta)^2$. One
therefore obtains\footnote{Translator's note: The second product
should contain \ensuremath{(f,\Theta)^2=(f,(f,\varphi)^2)^2} in
place of \ensuremath{(f,(f,\varphi))^2}. The factor
\ensuremath{(b\Theta)^2} in the preceding display, together with
\ensuremath{b_x}, gives \ensuremath{(f,\Theta)^2}.}:
\[
(K, \Delta^2)^3 = (\Theta, \Delta)^2\cdot(f, \nabla)^2 - (\Delta, \nabla)^2\cdot(f, (f, \varphi))^2 + J\cdot(f, (\Delta, \nabla))^2.
\]

The two covariants $(K\Delta^2)^3$ and $(Q\nabla^2)^3$ are thus
reducible, and the complete system of the two cubic forms $f$ and
$\varphi$ therefore consists of 26 forms.

One quartic:
\[
(f, \varphi) = (a\alpha)a_x^2\alpha_x^2 = \vartheta.
\]

Six cubics:
\[
f,\ \varphi,\ Q,\ K,\ (f, \nabla),\ (\varphi, \Delta).
\]

Six quadratics:
\[
\Delta,\ \nabla,\ (f, \varphi)^2 = \Theta,\ (\Delta, \nabla),\ (Q, \varphi)^2,\ (K, f)^2.
\]

Six linear forms:
\[
(f, \nabla)^2,\ (\varphi, \Delta)^2,\ (f, \nabla^2)^3,\ (\varphi, \Delta^2)^3,\ (Q, \nabla)^2,\ (K, \Delta)^2.
\]

Seven invariants\footnote{Translator's note: The last invariant should
be \ensuremath{(K,f)^3}, the counterpart of \ensuremath{(Q,\varphi)^3}.
The printed \ensuremath{(Q,f)^3=-A_{\Delta\Delta}} repeats the first
invariant up to sign.}:
\[
A_{\Delta\Delta},\ A_{\nabla\nabla},\ A_{\Delta\nabla},\ (f, \varphi)^3 = J,\ (Q, K)^3,\ (Q, \varphi)^3,\ (Q, f)^3.
\]
Two of the linear forms receive a special notation.
We set
\[
\begin{aligned}
(f, \nabla)^2 &= (a\nabla)^2a_x = \pi_x = \pi\\
(\varphi, \Delta)^2 &= (\alpha\Delta)^2\alpha_x = p_x = p.
\end{aligned}
\]

\NextFolio{334}\Art{310}{310}{310. Statement of the problems to follow}\textit{Statement of the problems to follow.} Having determined
above the forms of which the complete system of $f$ and $\varphi$ must
consist, we shall next turn our attention to the connections and
relations that hold, whether between the forms of the system
themselves or between their transvectants. We have repeatedly explained,
in the appropriate places, the general methods for finding these
relations and the resulting need to replace old forms by new ones on
the same footing. Here, however, we anticipate the systematic method
by taking up first, in view of the importance of the results thus
obtained, the linear covariants $p$ and $\pi$, whose first transvectants
with $f$ and $\varphi$, as well as whose squares, we wish to calculate
before all else. Here, as in all the investigations that follow, it is
always sufficient to carry out the calculations for one of each pair
of corresponding forms $(f, p)$ and $(\varphi, \pi)$, or $(f, \pi)$
and $(\varphi, p)$, or $p^2$ and $\pi^2$, since the results for the
other of the two forms are obtained simply by interchanging $a$ and
$\alpha$.

\Art{311}{311}{311. The first transvectants of f and φ with p and π}\textit{The first transvectants of $f$ and $\varphi$ with $p$
and $\pi$.} The first transvectant of $f$ with $p$ is represented by:
\[
(f, p) = a_x^2(a\alpha)(\alpha\Delta)^2.
\]

If on the right-hand side we subtract the quantity
\[
0 = (a\alpha)(a\Delta)^2\alpha_x^2,
\]
we obtain\footnote{Translator's note: In the second line below read \ensuremath{\{a_x(\alpha\Delta)+\alpha_x(a\Delta)\}\{a_x(\alpha\Delta)-\alpha_x(a\Delta)\}}, the two factors of the difference of squares in the first line.}
\[
\begin{aligned}
(f, p) &= (a\alpha)\{a_x^2(\alpha\Delta)^2 - \alpha_x^2(a\Delta)^2\}\\
&= (a\alpha)\{a_x(\alpha\Delta) + \alpha_x(a\Delta\}\,\{a_x(a\Delta) - \alpha_x(a\Delta)\}.
\end{aligned}
\]

But the last factor on the right is equal to $-(a\alpha)\Delta_x$ by
the identity theorem. Consequently:
\[
(f, p) = -(a\alpha)^2\Delta_x\{a_x(\alpha\Delta) + \alpha_x(a\Delta)\},
\]
or\footnote{Translator's note: The middle expression in (1) should
read \ensuremath{-2\bigl((a\alpha)^2a_x\alpha_x,\Delta\bigr)}.
The first transvectant with \ensuremath{\Delta} acts on the entire
quadratic \ensuremath{(a\alpha)^2a_x\alpha_x}, giving half the sum
of the two convolutions in the preceding display, with the common
factors included.}:
\weq{1}{(f, p) = -2\big((a\alpha)\big)^2a_x\alpha_x, \Delta\big) = -2(\Theta, \Delta).}
Likewise:
\weq{2}{(\varphi, \pi) = -2(\Theta, \nabla).}
We have further:
\[
(f, \pi) = a_x^2(ab)(b\nabla)^2.
\]

If, on account of the factor $(ab)$, one interchanges the symbol $a$
with $b$ and takes half the sum, one obtains:
\[
\begin{aligned}
(f, \pi) &= \frac{1}{2}(ab)\{a_x^2(b\nabla)^2 - b_x^2(a\nabla)^2\}\\
&= -\frac{1}{2}(ab)^2\nabla_x\{a_x(b\nabla) + b_x(a\nabla)\},
\end{aligned}
\]
\Folio{335}or:
\weq{3}{(f, \pi) = -\big((ab)^2a_xb_x, \nabla\big) = -(\Delta, \nabla).}
Hence also:
\weq{4}{(\varphi, p) = -(\nabla, \Delta).}

These two transvectants are thus equal up to sign, and one therefore
obtains from (3) and (4) the \gesperrt{fundamental relation}:
\weq{5}{(f, \pi) + (\varphi, p) = 0.}

\Art{312}{312}{312. An investigation of the fundamental relation (f, π)+(φ, p)=0}\textit{An investigation of the fundamental relation
$(f, \pi)+(\varphi, p)=0$.} Before proceeding to calculate the squares
of $p$ and $\pi$, let us ask whether the forms $p$ and $\pi$ are not
already completely defined by the relation
\weq{1}{(f, \pi) + (\varphi, p) = 0}
The question may be put in this form: For what values of $y$ and $z$
does the sum of the two polars
\[
f_y + \varphi_z
\]
vanish identically? When $f$ and $\varphi$ are forms of arbitrary order,
it will not be possible to determine such values unless further
conditions hold. Only in the case where $f$ and $\varphi$ are
quadratic forms are there infinitely many values. For forms of the
third order one finds only a single set of values, and for quartics
none at all unless a certain simultaneous invariant vanishes.
A simple count of constants already shows this.

To answer the question here for cubic forms, the identity
\[
f_y + \varphi_z = 0,
\]
since it is to hold independently of $x$, requires first that the
coefficients of $x_1^2, 2x_1x_2, x_2^2$ vanish separately. This gives
three equations of the first degree for the ratios of the four
quantities $y_1\ y_2\ z_1\ z_2$, namely:
\[
\begin{aligned}
\bar a_0y_1 + \bar a_1y_2 + \bar\alpha_0z_1 + \bar\alpha_1z_2 &= 0\\
\bar a_1y_1 + \bar a_2y_2 + \bar\alpha_1z_1 + \bar\alpha_2z_2 &= 0\\
\bar a_2y_1 + \bar a_3y_2 + \bar\alpha_2z_1 + \bar\alpha_3z_2 &= 0.
\end{aligned}
\]

According to the theory of the solution of linear equations (cf. vol. I,
no.~111), the values of $y_1\ y_2\ z_1\ z_2$ are therefore proportional
to the individual determinants of the matrix
\[
V = \begin{vmatrix} \bar a_0 & \bar a_1 & \bar\alpha_0 & \bar\alpha_1 \\ \bar a_1 & \bar a_2 & \bar\alpha_1 & \bar\alpha_2 \\ \bar a_2 & \bar a_3 & \bar\alpha_2 & \bar\alpha_3 \end{vmatrix}.
\]
\Folio{336}We have:
\[
\varrho y_1 = \begin{vmatrix} \bar a_1 & \bar\alpha_0 & \bar\alpha_1 \\ \bar a_2 & \bar\alpha_1 & \bar\alpha_2 \\ \bar a_3 & \bar\alpha_2 & \bar\alpha_3 \end{vmatrix} = \begin{vmatrix} a_1^2a_2 & \alpha_1^3 & \beta_1^2\beta_2 \\ a_1a_2^2 & \alpha_1^2\alpha_2 & \beta_1\beta_2^2 \\ a_2^3 & \alpha_1\alpha_2^2 & \beta_2^3 \end{vmatrix} = a_2\alpha_1\beta_2(a\alpha)(a\beta)(\alpha\beta).
\]

If on the right one interchanges $\alpha$ and $\beta$ and takes half
the sum, one obtains:
\[
\varrho y_1 = \frac{1}{2}a_2(\alpha\beta)^2(a\alpha)(a\beta)
\]
or:
\[
\varrho y_1 = \frac{1}{2}a_2(a\nabla)^2 = \frac{1}{2}\bar\pi_2.
\]
Likewise:
\[
\begin{aligned}
\varrho y_2 &= -\frac{1}{2}a_1(a\nabla)^2 = -\frac{1}{2}\bar\pi_1\\
\varrho z_1 &= \frac{1}{2}\alpha_2(\alpha\Delta)^2 = \frac{1}{2}\bar p_2\\
\varrho z_2 &= -\frac{1}{2}\alpha_1(\alpha\Delta)^2 = -\frac{1}{2}\bar p_1.
\end{aligned}
\]

One sees that $p$ and $\pi$ are the only values for which the identity
(1) holds, and that they are accordingly completely defined by it.

For quadratic forms the matrix $V$ would have had only two rows;
two homogeneous linear equations in four unknowns, however, are
satisfied by infinitely many values. For quartic equations, on the
other hand, the matrix $V$ would have had four rows, and the vanishing
of this determinant $V$ expresses precisely the condition that four
homogeneous linear equations in four unknowns can be satisfied by a
definite set of values of the unknowns.

\Art{313}{313}{313. Calculation of p\^{}2 and π\^{}2}\textit{Calculation of $p^2$ and $\pi^2$.} Our next problem is
to represent $p^2$ as a linear function of quadratic covariants.
We had
\[
p = (\beta\Delta)^2\beta_x = (\alpha\Delta)^2\alpha_x.
\]
If we substitute for $\Delta$ its value $(ab)^2a_xb_x$, we obtain:
\[
p = (ab)^2(a\beta)(b\beta)\beta_x.
\]
Multiplying the two values thus obtained for $p$, we find:
\[
p^2 = (\alpha\Delta)^2\alpha_x(ab)^2(a\beta)(b\beta)\beta_x.
\]

The two squared bracket factors in this expression suggest the use
of the identity:
\[
(\alpha\Delta)^2(ab)^2 = \{(a\alpha)(b\Delta) - (b\alpha)(a\Delta)\}^2.
\]

Because of the factors $(b\Delta)^2$, $(a\Delta)^2$ occurring on the
right, the value of $p^2$ therefore reduces, after this value of
\Folio{337}$(a\Delta)^2(ab)^2$ is substituted,\footnote{Translator's note: The
product being replaced is \ensuremath{(\alpha\Delta)^2(ab)^2},
not \ensuremath{(a\Delta)^2(ab)^2}. It is the left-hand side of the
identity just given and occurs in the expression for
\ensuremath{p^2} above it.} to:
\[
p^2 = -2(a\alpha)(b\alpha)(a\beta)(b\beta)(a\Delta)(b\Delta)\alpha_x\beta_x.
\]
Because of the first four factors, one can transform this expression
with the aid of the product theorem. One obtains:
\[
p^2 = -(a\Delta)(b\Delta)\alpha_x\beta_x\left\{(a\alpha)^2(b\beta)^2+(a\beta)^2(b\alpha)^2-(ab)^2(\alpha\beta)^2\right\}.
\]
The first two terms on the right pass into one another under
interchange of $a$ and $b$ and are therefore equal; hence:
\weq{6}{p^2 = (ab)^2(\alpha\beta)^2(a\Delta)(b\Delta)\alpha_x\beta_x - 2(a\alpha)^2(b\beta)^2(a\Delta)(b\Delta)\alpha_x\beta_x.}
The first term on the right is nothing other than the product
\weq{7}{(ab)^2(a\Delta)(b\Delta)(\alpha\beta)^2\alpha_x\beta_x = A_{\Delta\Delta}\cdot \nabla.}
To transform the second term, we use, on account of the factor $(a\alpha)^2$,
the series expansion:
\weq{8}{(a\alpha)^2 a_y \alpha_x = \Theta_x\Theta_y + \frac{1}{2}J(yx).}

If we replace $y$ in it by $\Delta$ and then insert the value of
$(a\alpha)^2(a\Delta)\alpha_x$ in the second term of (6), that term becomes:
\[
-2(a\alpha)^2(a\Delta)\alpha_x\cdot(b\beta)^2(b\Delta)\beta_x = -2(b\beta)^2(b\Delta)\beta_x\left\{\Theta_x(\Theta\Delta)+\frac{1}{2}J\Delta_x\right\}.
\]

If we transform the factors before the braces once more by the same
series expansion (8), we obtain:
\weq{9}{\begin{aligned}
&-2(a\alpha)^2(a\Delta)\alpha_x\cdot(b\beta)^2(b\Delta)\beta_x\\
&= -2\Theta_x(\Theta\Delta)\cdot\left\{\Theta'_x(\Theta'\Delta)+\frac{1}{2}J\Delta_x\right\} - J\Delta_x\left\{\Theta_x(\Theta\Delta)+\frac{1}{2}J\Delta_x\right\}\\
&= -2(\Theta\Delta)\Theta_x(\Theta'\Delta)\Theta'_x - 2J\Delta_x(\Theta\Delta)\Theta_x - \frac{J^2}{2}\Delta\\
&= -2(\Theta\Delta)(\Theta'\Delta)\Theta_x\Theta'_x - 2J(\Theta,\Delta) - \frac{J^2}{2}\Delta.
\end{aligned}}

For the first term on the right, however, the product theorem gives:
\weq{10}{\begin{aligned}
2(\Theta\Delta)(\Theta'\Delta)\Theta_x\Theta'_x &= \left\{(\Theta\Delta)^2\Theta' + (\Theta'\Delta)^2\Theta - (\Theta\Theta')^2\Delta\right\}\\
&= 2A_{\Theta\Delta}\cdot\Theta - A_{\Theta\Theta}\cdot\Delta.
\end{aligned}}

Thus, if we insert the values calculated in (7), (9), and (10) into
(6), and also replace $-2(\Theta,\Delta)$ by $(f,p)$ [cf. no.~\XR{310},
(1)],\footnote{Translator's note: The reference should be to
no.~\XR{311}, (1), which equates these expressions.} we obtain
\weq{11}{p^2 = A_{\Delta\Delta}\nabla - 2A_{\Theta\Delta}\Theta + \left(A_{\Theta\Theta}-\frac{J^2}{2}\right)\Delta + J(f,p),}
and accordingly, since $J$ changes sign when $a$ and $\alpha$ are
interchanged:
\weq{12}{\pi^2 = A_{\nabla\nabla}\Delta - 2A_{\Theta\nabla}\Theta + \left(A_{\Theta\Theta}-\frac{J^2}{2}\right)\nabla - J(\varphi,\pi).}

\NextFolio{338}\Art{314}{314}{314. Statement of the problems to follow}\textit{Statement of the problems to follow.} The preceding
paragraphs served to acquaint us with some properties of the two
linear covariants $p$ and $\pi$, which play so prominent a part in
the whole system. We can now return to a systematic method for
determining the relations among the forms of the system. In seeking
to determine these relations we shall at the same time find occasion
to replace certain transvectants of the system by a suitable one of
their terms. We begin by studying in turn the transvectants of the
individual groups of covariants in the system, so far as they are of
interest to us. This is followed by an investigation of the relations
among the invariants of the system. There must be two such relations,
since two cubic forms possess only $8-3=5$ independent constants,
whereas 7 invariants occurred in the system.

\Art{315}{315}{315. The quartic covariant ϑ}\textit{The quartic covariant $\vartheta$.} The only form of the
fourth order that occurs in the simultaneous system of $f$ and
$\varphi$ is the skew covariant: $\vartheta = (f,\varphi) = (a\alpha)a_x^2\alpha_x^2$.

Of the transvectants of this form with others, we discuss here four
that are of more general interest, namely the third with $f$ and
$\varphi$, and the first with $p$ and $\pi$. We have:
\[
\begin{aligned}
(\vartheta,f)^3 &= \left((a\alpha)a_x^2\alpha_x^2,\, b_x^3\right)^3 = \frac{1}{2}(a\alpha)\left\{(ab)^2(\alpha b)\alpha_x + (\alpha b)^2(ab)a_x\right\}\\
&= \frac{1}{2}(a\alpha)(ab)(\alpha b)\left\{(ab)\alpha_x + (\alpha b)a_x\right\}.
\end{aligned}
\]

The last term $(\alpha b)a_x$ in the braces can be replaced by
$\frac{1}{2}(ab)\alpha_x$, since the identity
\[
(\alpha b)a_x + (a\alpha)b_x = (ab)\alpha_x
\]
holds and $(\alpha b)a_x$ is here equivalent to $(a\alpha)b_x$.
One therefore obtains:
\[
(\vartheta,f)^3 = \frac{3}{4}(a\alpha)(ab)^2(\alpha b)\alpha_x,
\]
or, since $\Delta = (ab)^2a_xb_x$:
\weq{1}{(\vartheta,f)^3 = \frac{3}{4}(\Delta\alpha)(\alpha\Delta)\alpha_x = -\frac{3}{4}(\varphi,\Delta)^2 = -\frac{3}{4}p.}

Consequently also, since $\vartheta$ changes sign on interchanging
$a$ and $\alpha$:
\[
(\vartheta,\varphi)^3 = +\frac{3}{4}\pi.
\]

To calculate the first transvectants of $\vartheta$ with $p$ and $\pi$,
we start from the fundamental relation, no.~\XR{310}, (5)\footnote{Translator's note:
The reference should be to no.~\XR{311}, (5), the fundamental relation
used here.}:
\[
a_x^2(a\pi) + \alpha_x^2(\alpha p) = 0.
\]

\Folio{339}If we transvect this relation once with $f$, we obtain:
\weq{2}{0 = (ab)(a\pi)a_xb_x^2 + (\alpha b)(\alpha p)\alpha_xb_x^2.}

The second term is obtained from the series
\[
(a\alpha)a_x^2\alpha_x\alpha_y = \vartheta_y - \frac{1}{2}\Theta(yx)
\]
if we replace $a$ in it by $b$ and $y$ by $p$; it then follows that
\weq{3}{(\alpha b)(\alpha p)\alpha_xb_x^2 = -(\vartheta,p) + \frac{1}{2}\Theta p.}

If in the first term of relation (2) we interchange $a$ and $b$ and
take half the sum, we obtain:
\weq{4}{(ab)(a\pi)a_xb_x^2 = \frac{1}{2}(ab)a_xb_x\left\{(a\pi)b_x - (b\pi)a_x\right\} = \frac{1}{2}(ab)^2a_xb_x\cdot\pi.}

Inserting these values of the two terms from (3) and (4) in (2), we
obtain:
\[
0 = \frac{\pi\Delta}{2} - (\vartheta,p) + \frac{1}{2}\Theta p,
\]
or:
\weq{5}{(\vartheta,p) = \frac{1}{2}\left\{\Delta\pi + \Theta p\right\},}
and accordingly:
\weq{6}{(\vartheta,\pi) = -\frac{1}{2}\left\{\nabla p + \Theta \pi\right\}.}

\Art{316}{316}{316. The cubic and quadratic covariants}\textit{The cubic and quadratic covariants.} We shall retain the
forms of the third order found in the simultaneous system just as the
process of convolution gave them in constructing the system. They
are six in number:
\[
f,\ \varphi,\ Q,\ K,\ (f,\nabla),\ (\varphi,\Delta).
\]

There is no occasion here to investigate further their transvectants
with one another or with other forms.

Of the six quadratic forms occurring in the system, we shall replace
three by others, namely the three forms $(\Delta,\nabla)$,
$(Q,\varphi)^2$, and $(K,f)^2$. Our reasons for doing so are purely
practical. Clebsch had replaced them by the three Jacobians
of the other three quadratic forms $\Delta$, $\nabla$, $\Theta$. In
their place we shall introduce $(f,\pi)$, $(f,p)$, $(\varphi,\pi)$,
that is, transvectants with linear forms. That we may replace
$(\Delta,\nabla)$ by $(f,\pi)$ follows from no.~\XR{311}, (3).

If, further, one calculates the second transvectant of $Q$ with
$\varphi$, one finds the following. The second polar of $Q$ is
[cf. no.~\XR{146}, (2)]:
\[
Q_xQ_y^2 = (a\Delta)a_y^2\Delta_x,
\]
\Folio{340}If we replace $y$ in it by $\alpha$ and multiply by $\alpha_x$, we
obtain:
\[
(Q,\varphi)^2 = (a\Delta)(a\alpha)^2\Delta_x\alpha_x.
\]

But the expression on the right arises from $(a\alpha)^2a_y\alpha_x$
if we replace $y$ in it by $\Delta$ and multiply by $\Delta_x$. We
therefore obtain [cf. no.~\XR{313}, (8)]:
\[
(Q,\varphi)^2 = (\Theta,\Delta) + \frac{J}{2}\Delta,
\]
and hence, by no.~\XR{311}, (1),
\weq{1}{(Q,\varphi)^2 = -\frac{1}{2}(f,p) + \frac{1}{2}J\Delta.}

One may therefore indeed replace $(Q,\varphi)^2$ by $(f,p)$, and
accordingly also $(K,f)^2$ by $(\varphi,\pi)$. The six quadratic forms
are thus:
\[
\Delta,\ \Theta,\ \nabla,\ (f,p),\ (\varphi,\pi),\ (f,\pi) = -(\varphi,p).
\]

\Art{317}{317}{317. The six linear forms}\textit{The six linear forms.} Of the six linear forms of the
system we shall retain the two forms $p$ and $\pi$ in what follows.
The other four, however, we replace by
\[
(\Delta,p),\ (\Delta,\pi),\ (\nabla,p),\ (\nabla,\pi).
\]

That this is permissible is easily shown. For since the second polar
of $Q$, as already mentioned, reduces to $(a\Delta)a_y^2\Delta_x$, we
have
\[
(Q,\nabla)^2 = (a\Delta)(a\nabla)^2\Delta_x.
\]
But the linear form is
\[
\pi_x = (a\nabla)^2a_x,
\]
and hence
\weq{1}{(Q,\nabla)^2 = \left((a\nabla)^2a_x,\, \Delta\right) = (\pi,\Delta)}
and likewise
\weq{2}{(K,\Delta)^2 = \left((\alpha\Delta)^2\alpha_x,\, \nabla\right) = (p,\nabla).}
One obtains further:
\[
(\varphi,\Delta^2)^3 = (\alpha\Delta)^2(\alpha\Delta_1)\Delta_{1x},
\]
or, since
\begin{gather*}
(\alpha\Delta)^2\alpha_x = p,\\
(\varphi,\Delta^2)^3 = \left((\alpha\Delta)^2\alpha_x,\, \Delta_1\right) = (p,\Delta), \tag{3}
\end{gather*}
and likewise
\weq{4}{(f,\nabla^2)^3 = \left((a\nabla)^2a_x,\, \nabla_1\right) = (\pi,\nabla).}

The six linear covariants of the system are thus:
\[
p,\ \pi,\ (\Delta,p),\ (\Delta,\pi),\ (\nabla,p),\ (\nabla,\pi).
\]

\Art{318}{318}{318. Further linear covariants}\textit{Further linear covariants.} Very closely related to the six forms just
discussed, in particular to the two transvectants of $f$ and $\varphi$ with
\Folio{341}$\nabla$ and $\Delta$, respectively, are also the two
transvectants of $f$ and $\varphi$ with the other quadratic form $\Theta$,
namely $(f, \Theta)^2$ and $(\varphi, \Theta)^2$. We obtain:
\[
\begin{aligned}
(\Theta, f)^2 &= (a\alpha)^2(ab)(\alpha b)\,b_x\\
&= \frac{1}{2}\{(a\alpha)^2(ab)(\alpha b)\,b_x + (b\alpha)^2(ba)(\alpha a)\,a_x\}\\
&= \frac{1}{2}(a\alpha)(ab)(\alpha b)\{(a\alpha)\,b_x + (\alpha b)\,a_x\}\\
&= \frac{1}{2}(a\alpha)(ab)^2(\alpha b)\,\alpha_x = -\frac{1}{2}(a\alpha)(b\alpha)(ab)^2\alpha_x,
\end{aligned}
\]
or, since $(ab)^2a_xb_x = \Delta$ and, by no.~\XR{309}, $(\varphi, \Delta)^2 = p$,
\weq{1}{(f, \Theta)^2 = -\frac{1}{2}(\Delta, \varphi)^2 = -\frac{1}{2}\,p,}
and hence also
\weq{2}{(\varphi, \Theta)^2 = -\frac{1}{2}(\nabla, f)^2 = -\frac{1}{2}\,\pi.}

We have thus found a new expression for each of the two important linear
covariants $p$ and $\pi$.

A second series of related linear covariants, which are easy to calculate,
is obtained by transvecting $f$ and $\varphi$ with products and powers of
$p$ and $\pi$, namely the covariants\footnote{Translator's note: Read
\ensuremath{(\varphi,p^2)^2} for the first entry after the semicolon. A first
transvectant here would be cubic, not linear; the second transvectant is
calculated in (5) on the following page.}:
\[
(f, p^2)^2, \ (f, p\pi)^2, \ (f, \pi^2)^2; \quad (\varphi, p^2), \ (\varphi, p\pi)^2, \ (\varphi, \pi^2)^2.
\]

Since we have already determined the values of $p^2$ and $\pi^2$ as linear
functions of quadratic forms, the calculation of these covariants presents
no further difficulty. We take the second transvectant of the relation
\[
p^2 = A_{\Delta\Delta}\,\nabla- 2A_{\Theta\Delta}\,\Theta + \left(A_{\Theta\Theta} - \frac{J^2}{2}\right)\Delta + J(f, p)
\]
with $f$ and obtain:
\[
\begin{aligned}
(f, p^2)^2 = (ap)^2a_x &= A_{\Delta\Delta}(f,\nabla)^2 - 2A_{\Theta\Delta}(f,\Theta)^2 + \left(A_{\Theta\Theta} - \frac{J^2}{2}\right)(f,\Delta)^2\\
&\quad + J(f, (ap)a_x^2)^2\\
&= A_{\Delta\Delta}\pi + A_{\Theta\Delta}p + J(ab)^2(ap)b_x,
\end{aligned}
\]
since the transvectant $(f, \Delta)^2 = 0$. But we have
\[
(ab)^2(ap)b_x = (\Delta, p),
\]
and hence
\weq{3}{(f, p^2)^2 = A_{\Delta\Delta}\pi + A_{\Theta\Delta}p + J(\Delta, p),}
and likewise
\weq{4}{(\varphi, \pi^2)^2 = A_{\nabla\nabla}p + A_{\Theta \nabla}\pi - J(\nabla, \pi).}

Further, we obtain:
\[
\begin{aligned}
(\varphi, p^2)^2 = (\alpha p)^2\alpha_x &= A_{\Delta\Delta}(\varphi,\nabla)^2 - 2A_{\Theta\Delta}(\varphi,\Theta)^2 + \left(A_{\Theta\Theta} - \frac{J^2}{2}\right)(\varphi,\Delta)^2\\
&\quad + J(\varphi, (ap)a_x^2)^2.
\end{aligned}
\]

\Folio{342}In this relation, on the one hand, $(\varphi, \nabla)^2 = 0$, and on the other
we have\footnote{Translator's note: The bracket identity is
\ensuremath{(ap)\alpha_x=(a\alpha)p_x-(p\alpha)a_x}. Read
\ensuremath{-a_x(p\alpha)+p_x(a\alpha)} in the braces and
\ensuremath{(a\alpha)^3p-(a\alpha)^2(p\alpha)a_x} on the last line.
The resulting short identity below must therefore end with
\ensuremath{Jp-(\Delta,\pi)}, not with a plus sign.}:
\[
\begin{aligned}
(\varphi, (ap)a_x^2)^2 = (ap)(\alpha a)^2\alpha_x &= (a\alpha)^2\{a_x(p\alpha) + p_x(a\alpha)\}\\
&= (a\alpha)^3p + (a\alpha)^2(p\alpha)a_x.
\end{aligned}
\]
But by the fundamental relation $(f, \pi) + (\varphi, p) = 0$ we have:
\[
(\alpha a)^2(p\alpha)a_x = ((p\alpha)\alpha_x^2, a_x^3)^2 = ((b\pi)b_x^2, a_x^3)^2 = (ab)^2(b\pi)a_x = (\Delta,\pi),
\]
and hence we obtain:
\[
(\varphi, (ap)a_x^2)^2 = Jp + (\Delta,\pi).
\]
Thus, taking account of these values of the individual terms and using
no.~\XR{318}, (2), we have\footnote{Translator's note: The last term in (5)
should be \ensuremath{-J(\Delta,\pi)}, by the corrected bracket expansion
above. The last term in (6) should then be \ensuremath{+J(\nabla,p)}:
interchanging the two cubics exchanges the covariants and reverses the
sign of \ensuremath{J}.}:
\weq{5}{(\varphi, p^2)^2 = A_{\Theta\Delta}\pi + \left(A_{\Theta\Theta} + \frac{J^2}{2}\right)p + J(\Delta,\pi),}
and hence also
\weq{6}{(f, \pi^2)^2 = A_{\Theta \nabla}p + \left(A_{\Theta\Theta} + \frac{J^2}{2}\right)\pi - J(\nabla,p).}

Now the transvectant $(\varphi, p^2)^2$ may also be written:
\[
((\varphi, p), p);
\]
but since $(\varphi, p) = -(f, \pi)$, we also have\footnote{Translator's
note: The intermediate terms in the next two displays should be
\ensuremath{-((f,\pi),p)} and \ensuremath{-((\varphi,p),\pi)},
respectively. The outer transvectant in each case is the first, since
its second argument is linear.}:
\[
(\varphi, p^2)^2 = -((f, \pi), p)^2 = -(f, \pi\cdot p)^2,
\]
and likewise
\[
(f, \pi^2)^2 = -((\varphi, p), \pi)^2 = -(\varphi, p\cdot\pi)^2.
\]

Thus for these last two linear covariants we recover the values already
calculated in (5) and (6).

\Art{319}{319}{319. The invariants of the simultaneous system}\textit{The invariants of the simultaneous system.} Of the seven
invariants to which we were led in setting up the system, we retain the
following four: $J$, $A_{\Delta\Delta}$, $A_{\nabla\nabla}$, $A_{\Delta \nabla}$. We
replace the other three, $(f, K)^3$, $(\varphi, Q)^3$, $(Q, K)^3$, with
others, making use of the remaining invariants of the simultaneous
system of $\Delta$, $\nabla$, $\Theta$. We have, namely:
\weq{1}{(f, K)^3 = (\alpha \nabla)(a\alpha)^2(a\nabla) = ((a\alpha)^2a_x\alpha_x, \nabla)^2 = (\Theta, \nabla)^2 = A_{\Theta \nabla},}
and likewise
\[
(\varphi, Q)^3 = A_{\Theta\Delta}.
\]

Further, a term of the transvectant $(Q, K)^3$ is represented by:
\[
G = (a\Delta)(\alpha \nabla)(a\alpha)^2(\Delta \nabla).
\]

The right-hand side is obtained from the series expansion already used
several times:
\[
(a\alpha)^2a_y\alpha_x = \Theta_x\Theta_y + \frac{1}{2}J(yx),
\]
by replacing $y$ with $\Delta$ and $x$ with $\nabla$, and multiplying by
$(\Delta \nabla)$. We obtain:
\[
\FolioM{343}\begin{aligned}
G &= (\Delta \nabla)\left\{(\Theta \nabla)(\Theta\Delta) + \frac{1}{2}J(\Delta \nabla)\right\}\\
&= (\Delta \nabla)(\Theta \nabla)(\Theta\Delta) + \frac{1}{2}J A_{\Delta \nabla}.
\end{aligned}
\]

We may therefore replace $(Q, K)^3$ by the first term on the right,
\weq{2}{\Omega = (\Delta \nabla)(\Theta \nabla)(\Theta\Delta),}
which is nothing other than the simultaneous invariant of the three
quadratic forms $\Delta$, $\nabla$, and $\Theta$.

This form $\Omega$ can also be represented in another way. We found
[cf. no.~\XR{311}, (1)]
\[
(f, p) = (ap)a_x^2 = 2(\Delta, \Theta) = 2(\Delta\Theta)\Delta_x\Theta_x.
\]
But $\Omega$ is obtained from the expression on the right by taking the
second transvectant of this relation with $\nabla$; we thus obtain:
\[
((ap)a_x^2, \nabla)^2 = 2((\Delta\Theta)\Delta_x\Theta_x, \nabla)^2,
\]
or
\[
(a\nabla)^2(ap) = -2\Omega.
\]
But we have
\[
(a\nabla)^2(ap) = ((a\nabla)^2a_x, p) = (\pi, p);
\]
hence
\[
2\Omega = (p, \pi).
\]

It remains to determine the value of the invariant $A_{\Theta\Theta}$,
which does not belong to the system. For this purpose, in the series
expansion
\[
(a\alpha)^2a_y\alpha_x = \Theta_x\Theta_y + \frac{1}{2}J(yx)
\]
we replace $y$ with $b$ and $x$ with $\beta$ and multiply the expansion
by $(b\beta)^2$; we then obtain\footnote{Translator's note: The
transvectant on the middle line of (3) should read
\ensuremath{\left(\Theta,(b\beta)^2b_x\beta_x\right)^2}. It pairs both
linear factors of each quadratic with those of the other, giving
\ensuremath{A_{\Theta\Theta}}.}:
\weq{3}{
\begin{aligned}
(a\alpha)^2(ab)(\alpha\beta)(b\beta)^2 &= (b\beta)^2\left\{(\Theta\beta)(\Theta b) + \frac{J}{2}(b\beta)\right\}\\
&= \left(\Theta, (b\beta)^2b_x\beta_x\right) + \frac{J^2}{2}\\
&= A_{\Theta\Theta} + \frac{J^2}{2}.
\end{aligned}
}

To transform the expression on the left, observe that, on account of
the factor $(ab)$, it is advantageous to interchange $a$ and $b$ and
take half the sum; this gives:
\[
\begin{aligned}
(a\alpha)^2(b\beta)^2(ab)(\alpha\beta) &= \frac{1}{2}(ab)(\alpha\beta)\{(a\alpha)^2(b\beta)^2 - (b\alpha)^2(a\beta)^2\}\\
&= \frac{1}{2}(ab)(\alpha\beta)\{(a\alpha)(b\beta) + (b\alpha)(a\beta)\}\\
&\quad \{(a\alpha)(b\beta) - (b\alpha)(a\beta)\}\\
&= \frac{1}{2}(ab)^2(\alpha\beta)^2\{(a\alpha)(b\beta) + (b\alpha)(a\beta\}.
\end{aligned}
\]

\Folio{344}The two terms on the right are equal; hence:
\weq{4}{(a\alpha)^2(b\beta)^2(ab)(\alpha\beta) = (ab)^2(\alpha\beta)^2(a\alpha)(b\beta) = (\Delta \nabla)^2 = A_{\Delta \nabla}.}
Substituting (4) in (3), we therefore obtain:
\weq{5}{A_{\Theta\Theta} = A_{\Delta \nabla} - \frac{J^2}{2}.}

To sum up once more, the seven invariants of the system are represented by:
\[
A_{\Delta\Delta}, \ A_{\nabla\nabla}, \ J, \ A_{\Delta \nabla}, \ A_{\Delta\Theta}, \ A_{\nabla\Theta}, \ \Omega = R_{\Delta \nabla\Theta}.
\]

As already mentioned, two relations must hold between these seven
invariants. We shall calculate them below.

\Art{320}{320}{320. Relation among invariants for Ω\^{}2}\textit{Relation among invariants for $\Omega^2$.} From the theory
of quadratic forms it is known, first of all, that the square of the
skew invariant $\Omega$ can be expressed by the determinant [cf. no.~\XR{134}, (2)
$\beta$)]:
\[
2\Omega^2 = \begin{vmatrix}
A_{\Delta\Delta}, & A_{\Theta\Delta}, & A_{\nabla\Delta} \\
A_{\Delta\Theta}, & A_{\Theta\Theta}, & A_{\nabla\Theta} \\
A_{\Delta \nabla}, & A_{\Theta \nabla}, & A_{\nabla\nabla}
\end{vmatrix}.
\]

We denote this determinant by $U$ and its minors by $U_{ik}$. According
to the theory of quadratic forms, these minors $U_{ik}$ are nothing
other than the second transvectants of the Jacobians of the three forms
$\Delta$, $\nabla$, $\Theta$. For if we replace the quadratic forms denoted
there [cf. no.~\XR{134}, (1) $\beta$) and $\gamma$)] by $f$, $\varphi$,
$\psi$ with $\Delta$, $\Theta$, $\nabla$, respectively, and accordingly replace
$\vartheta_1 = (\varphi,\psi)$, $\vartheta_2 = (\psi,f)$,
$\vartheta_3 = (f,\varphi)$ with $(\Theta,\nabla)$, $(\nabla,\Delta)$,
$(\Delta\Theta)$, respectively, we obtain at once the following six
relations:
\[
\begin{aligned}
2A_{\vartheta_1\vartheta_1} &= 2((\Theta,\nabla),(\Theta,\nabla))^2 = A_{\Theta\Theta}A_{\nabla\nabla} - A_{\nabla\Theta}^2 = +U_{11}\\
2A_{\vartheta_2\vartheta_2} &= 2((\nabla,\Delta),(\nabla,\Delta))^2 = A_{\nabla\nabla}A_{\Delta\Delta} - A_{\nabla\Delta}^2 = +U_{22}\\
2A_{\vartheta_3\vartheta_3} &= 2((\Delta,\Theta),(\Delta,\Theta))^2 = A_{\Delta\Delta}A_{\Theta\Theta} - A_{\Delta\Theta}^2 = +U_{33}\\
2A_{\vartheta_1\vartheta_2} &= 2((\Theta,\nabla),(\nabla,\Delta))^2 = A_{\nabla\Delta}A_{\nabla\Theta} - A_{\nabla\nabla}A_{\Delta\Theta} = -U_{12}\\
2A_{\vartheta_1\vartheta_3} &= 2((\Theta,\nabla),(\Delta,\Theta))^2 = A_{\Theta\Delta}A_{\nabla\Theta} - A_{\Theta\Theta}A_{\Delta \nabla} = +U_{13}\\
2A_{\vartheta_2\vartheta_3} &= 2((\nabla,\Delta),(\Delta,\Theta))^2 = A_{\Delta\Theta}A_{\Delta \nabla} - A_{\Delta\Delta}A_{\Theta \nabla} = -U_{23}.
\end{aligned}
\]

These minors play a special part in the typical representation of
$\Delta$, $\nabla$, and $\Theta$. For it is they that supply the typical
coefficients. They also serve to express in a simple manner the
relation connecting the product $\Omega J$ with the other fundamental
invariants.

\NextFolio{345}\Art{321}{321}{321. Relation among invariants for Ω· J}\textit{Relation among invariants for $\Omega\cdot J$.} For the
product of these two invariants we have the symbolic expression:
\[
2J\cdot\Omega=(a\alpha)^3\cdot(p\pi),
\]
or, using the identity theorem:
\[
\begin{aligned}
2J\cdot\Omega&=(a\alpha)^2\{(ap)(\alpha\pi)-(a\pi)(\alpha p)\}\\
&=(a\alpha)^2(ap)(\alpha\pi)-(a\alpha)^2(a\pi)(\alpha p)\\
&=((ap)a_x^2,(\alpha\pi)\alpha_x^2)^2-((a\pi)a_x^2,(\alpha p)\alpha_x^2)^2\\
&=((f,p),(\varphi,\pi))^2-((f,\pi),(\varphi,p))^2.
\end{aligned}
\]

But from what precedes we have the relations:
\weq{I}{\left.\begin{aligned}
(f,\pi)&=-(\Delta,\nabla)\\
(\varphi,p)&=-(\nabla,\Delta)\\
(f,p)&=-2(\Theta,\Delta)\\
(\varphi,\pi)&=-2(\Theta,\nabla)
\end{aligned}\right\}.}

Accordingly the relation for $2J\cdot\Omega$ becomes:
\[
\begin{aligned}
2J\cdot\Omega&=4((\Theta,\Delta),(\Theta,\nabla))^2-((\Delta,\nabla),(\nabla,\Delta))^2\\
&=((\nabla,\Delta),(\nabla,\Delta))^2-4((\Theta,\nabla),(\Delta,\Theta))^2,
\end{aligned}
\]
or:
\[
4J\cdot\Omega=U_{22}-4U_{13}.
\]

This concludes the investigation of the relations among the forms of
the system of $f$ and $\varphi$.

\Art{322}{322}{322. Summary}\textit{Summary.} Before proceeding to applications of the
foregoing theoretical investigations, it may be well to give a
tabular survey of the results obtained.

The 26 forms of the simultaneous system of $f$ and $\varphi$ are
represented by the following symbols:
\[
\begin{gathered}
\vartheta=(a\alpha)a_x^2\alpha_x^2,\\
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{\qquad}l@{}}
f=a_x^3, & \Delta=(ab)^2a_xb_x, & \pi=(a\nabla)^2a_x, & A_{\Delta\Delta}\\
\varphi=\alpha_x^3, & \nabla=(\alpha\beta)^2\alpha_x\beta_x, & p=(\alpha\Delta)^2\alpha_x, & A_{\nabla\nabla}\\
Q=(a\Delta)a_x^2\Delta_x, & \Theta=(a\alpha)^2a_x\alpha_x, & (\Delta,p), & A_{\Delta \nabla}\\
K=(\alpha \nabla)\alpha_x^2\nabla_x, & (f,p), & (\Delta,\pi), & A_{\Delta\Theta}\\
(f,\nabla), & (\varphi,\pi), & (\nabla,p), & A_{\nabla\Theta}\\
(\varphi,\Delta), & (f,\pi)=-(\varphi,p), & (\nabla,\pi), & J=(a\alpha)^3
\end{array}\\
\Omega=(\Delta \nabla)(\nabla\Theta)(\Delta\Theta).
\end{gathered}
\]
The following relations in particular hold between the transvectants
of these forms\footnote{Translator's note: The last terms
involving \ensuremath{J} on the third and fourth lines of (V) should be
\ensuremath{-J(\Delta,\pi)} and \ensuremath{+J(\nabla,p)}, respectively, as
in the corrected (5) and (6) of no.~\XR{318}.}:
\begin{gather*}
\FolioM{346}\left.\begin{aligned}
(f,\Theta)^2&=-\frac{1}{2}p, & (\vartheta,f)^3&=-\frac{3}{4}p\\[6pt]
(\varphi,\Theta)^2&=-\frac{1}{2}\pi, & (\vartheta,\varphi)^3&=+\frac{3}{4}\pi
\end{aligned}\right\} \tag{I}\\
\left.\begin{aligned}
(f,p)&=-2(\Theta,\Delta), & (\vartheta,p)&=\phantom{-}\frac{1}{2}\{\Delta\pi+\Theta p\}\\[6pt]
(\varphi,\pi)&=-2(\Theta,\nabla), & (\vartheta,\pi)&=-\frac{1}{2}\{\nabla p+\Theta\pi\}
\end{aligned}\right\} \tag{II}\\
\left.\begin{aligned}
(f,\pi)&=-(\Delta,\nabla)\\
(\varphi,p)&=-(\nabla,\Delta)
\end{aligned}\right\},\quad\text{hence: }(f,\pi)+(\varphi,p)=0 \tag{III}\\
\left.\begin{aligned}
p^2&=A_{\Delta\Delta}\nabla-2A_{\Theta\Delta}\Theta+\left(A_{\Theta\Theta}-\frac{J^2}{2}\right)\Delta+J(f,p)\\[6pt]
\pi^2&=A_{\nabla\nabla}\Delta-2A_{\Theta \nabla}\Theta+\left(A_{\Theta\Theta}-\frac{J^2}{2}\right)\nabla-J(\varphi,\pi)
\end{aligned}\right\} \tag{IV}\\
\left.\begin{aligned}
(f,p^2)^2&=A_{\Delta\Delta}\pi+A_{\Theta\Delta}p+J(\Delta,p)\\
(\varphi,\pi^2)^2&=A_{\nabla\nabla}p+A_{\Theta \nabla}\pi-J(\nabla,\pi)\\
(\varphi,p^2)^2&=A_{\Theta\Delta}\pi+\left(A_{\Theta\Theta}+\frac{J^2}{2}\right)p+J(\Delta,\pi)=-(f,\pi p)^2\\[9pt]
(f,\pi^2)^2&=A_{\Theta \nabla}p+\left(A_{\Theta\Theta}+\frac{J^2}{2}\right)\pi-J(\nabla,p)=-(\varphi,\pi p)^2
\end{aligned}\right\} \tag{V}\\
A_{\Theta\Theta}=A_{\nabla\Delta}-\dfrac{J^2}{2} \tag{VI}\\
2\Omega=(p\pi),\qquad 2\Omega^2=(A_{\Delta\Delta}A_{\Theta\Theta}A_{\nabla\nabla}). \tag{VII}
\end{gather*}
The minors $U_{ik}$ of this determinant
$(A_{\Delta\Delta}A_{\Theta\Theta}A_{\nabla\nabla})$ are proportional to the six
invariants belonging to the simultaneous system of the three Jacobians
$(\Theta,\nabla)$, $(\nabla,\Delta)$, $(\Delta,\Theta)$. (Cf. no.~\XR{320}.)
Finally:
\weq{VIII}{4\Omega J=U_{22}-4U_{13}.}
\SecMark{Applications of the simultaneous system of forms of two cubic forms}\GSec{33}{Applications of the simultaneous system of forms of two cubic forms.}
\Art{323}{323}{323. Typical representation of the quadratic covariants Δ, Θ, ∇}\textit{Typical representation of the quadratic covariants
$\Delta$, $\Theta$, $\nabla$.} The first applications we make of the results
obtained in the preceding section concern typical representations of
forms of the system, taking the two linear covariants $p$ and $\pi$ as
a basis. To represent one of the three quadratic covariants $\Delta$,
$\nabla$, or $\Theta$ in typical form, say the covariant $\Delta$, we again
start from the identity:
\[
(p\pi)\Delta_x=(\Delta\pi)p_x-(\Delta p)\pi_x.
\]

\Folio{347}We square it and obtain\footnote{Translator's note: The last term
should read \ensuremath{(\Delta p)^2\pi^2}. The square of the second
term on the right of the preceding identity contains the square of
the linear form \ensuremath{\pi}.}:
\[
4\Omega^2\Delta=(\Delta\pi)^2p^2-2(\Delta p)(\Delta\pi)p\pi+(\Delta p)^2\pi.
\]

For the typical coefficients $(\Delta\pi)^2$, $(\Delta p)(\Delta\pi)$,
$(\Delta p)^2$, we obtain immediately the values:
\[
\begin{aligned}
(\Delta p)^2&=2U_{33}=2\{A_{\Delta\Delta}A_{\Theta\Theta}-A_{\Delta\Theta}^2\}\\
(\Delta p)(\Delta\pi)&=U_{23}=A_{\Theta \nabla}A_{\Delta\Delta}-A_{\Theta\Delta}A_{\nabla\Delta}\\
(\Delta\pi)^2&=\dfrac{1}{2}U_{22}=\dfrac{1}{2}\{A_{\Delta\Delta}A_{\nabla\nabla}-A_{\nabla\Delta}^2\}.
\end{aligned}
\]
For we have (cf. nos.~\XR{320} and \XR{322}):
\[
\begin{aligned}
2U_{33}&=4((\Delta,\Theta),(\Delta,\Theta))^2=((f,p),(f,p))^2=(ab)^2(ap)(bp)=(\Delta p)^2\\
U_{23}&=2((\nabla,\Delta),(\Theta,\Delta))^2=((f,p),(f,\pi))^2=(ab)^2(ap)(b\pi)=(\Delta p)(\Delta\pi)\\
\dfrac{1}{2}U_{22}&=((\Delta,\nabla),(\Delta,\nabla))^2=((f,\pi),(f,\pi))^2=(ab)^2(a\pi)(b\pi)=(\Delta\pi)^2.
\end{aligned}
\]

In the same way one arrives at the typical coefficients of $\nabla$ and
$\Theta$. It is only the transvectants
\[
\begin{gathered}
((\varphi,\pi),(\varphi,\pi))^2,\quad ((\varphi,\pi),(\varphi,p))^2,\quad ((\varphi,p),(\varphi,p))^2\\
((f,p),(\varphi,p))^2,\quad ((f,\pi),(\varphi,p))^2,\quad ((f,\pi),(\varphi,\pi))^2
\end{gathered}
\]
that need to be calculated.

\Art{324}{324}{324. The typical coefficients of f and φ}\textit{The typical coefficients of $f$ and $\varphi$.} Likewise,
now that we have calculated the transvectants
\[
\begin{gathered}
(f,p^2)^2,\quad (f,p\pi)^2,\quad (f,\pi^2)^2\\
(\varphi,p^2)^2,\quad (\varphi,p\pi)^2,\quad (\varphi,\pi^2)^2
\end{gathered}
\]
the typical representation of $f$ and $\varphi$ with the aid of the
linear covariants $p$ and $\pi$ presents no further difficulty. We need
only transvect the relations given for these transvectants (cf. no.~\XR{322}) once more with the forms $p$ and $\pi$, using the values for $(\Delta p)^2$,
$(\Delta\pi)^2$, etc., obtained from the considerations in no.~\XR{323}.

Once the typical coefficients have been calculated in this way, the
typical representation of $f$ and $\varphi$ is again given immediately
by the identities:
\[
\begin{aligned}
(p\pi)^3a_x^3&=\{(a\pi)p_x-(ap)\pi_x\}^3\\
(p\pi)^3\alpha_x^3&=\{(\alpha\pi)p_x-(\alpha p)\pi_x\}^3
\end{aligned}
\]

An easy calculation shows that, in the typical representation, $f$ and
$\varphi$ appear, up to an invariant factor, as the two
\Folio{348}first derivatives of a certain form of order four, namely the form:\footnote{Translator's note: With the binomial coefficients of a form of order four the middle term would be \ensuremath{6Cp^2\pi^2}.}
\[
\begin{aligned}
F&=-8\Omega^3\{f\pi+\varphi p\}\\
&=Ap^4+4Bp^3\pi+3Cp^2\pi^2+4Dp\pi^3+E\pi^4.
\end{aligned}
\]

\gesperrt{Clebsch} made use of this property in the problem of the
transformation of the third order in the theory of elliptic functions.
Since the property also yields interesting relations in other respects,
we shall dwell a little longer on this form $F$.

\Art{325}{325}{325. The first polars of the form F with respect to p and π}\textit{The first polars of the form $F$ with respect to $p$ and
$\pi$.} We shall first show in another way that, if
\[
F=f\pi+\varphi p
\]
then the first derivatives of $F$ with respect to $p$ and
$\pi$, or, what amounts to the same thing, the first polars with respect
to $p$ and $\pi$, are proportional to the forms $f$ and $\varphi$,
respectively.

For if, for example, we put
\[
F=r_x^4,
\]
we have:
\[
4(F,\pi)=4r_x^3(r\pi);
\]
and by hypothesis also
\[
\begin{aligned}
4(F,\pi)&=3(f,\pi)\pi+(\pi,\pi)f+3(\varphi,\pi)p+\varphi(p,\pi)\\
&=3(a\pi)a_x^2\pi_x+3(\alpha\pi)\alpha_x^2p_x+\varphi(p,\pi).
\end{aligned}
\]

Taking into account that $(f,\pi)=-(\varphi,p)$, we obtain:
\[
\begin{aligned}
4r_x^3(r\pi)&=-3(\alpha p)\alpha_x^2\pi_x+3(\alpha\pi)\alpha_x^2p_x+\varphi(p\pi)\\
&=3\alpha_x^2\{(\alpha\pi)p_x-(\alpha p)\pi_x\}+\varphi(p\pi)\\
&=4\varphi(p\pi)=8\Omega\varphi.
\end{aligned}
\]
Hence:
\weq{1}{r_x^3(r\pi)=2\Omega\varphi,}
and similarly we find:
\weq{2}{r_x^3(rp)=-2\Omega f.}

\Art{326}{326}{326. The system of the form F}\textit{The system of the form $F$.} As is well known, this
consists of the forms:
\[
\Delta_F=(F,F)^2,\quad t_F=(F,\Delta_F),\quad i_F=(F,F)^4,\quad j_F=(F,\Delta_F)^4.
\]
With the aid of relations (1) and (2) we can easily express this system
in terms of the simultaneous forms of $f$ and $\varphi$.

For if we take the third transvectant of these two relations with one
another, we obtain:
\[
(rr_1)^3(r\pi)(r_1p)=4\Omega^2J.
\]
\Folio{349}Interchanging $r$ and $r_1$ on the left and taking half the sum gives:
\[
-\frac{1}{2}(rr_1)^4(p\pi) = 4\Omega^2J,
\]
or, since $(p\pi)=2\Omega$:
\weq{1}{i_F = -4\Omega J.}
Similarly, by taking the first transvectant of (1) and (2), we find:
\[
(rr_1)(r\pi)(r_1p)r_x^2r_{1x}^2 = -4\Omega^2(\varphi,f) = 4\Omega^2\vartheta.
\]
Interchanging $r$ and $r_1$ again and taking half the sum gives:
\[
-\Omega\Delta_F = 4\Omega^2\vartheta,
\]
or
\weq{2a}{\Delta_F = -4\Omega\vartheta.}

To calculate $t_F$ and $j_F$ we use the four relations established in
no.~\XR{322}:
\weq{2b}{\left.
\begin{aligned}
(\vartheta,f)^3 &= -\frac{3}{4}p, & (\vartheta,\varphi)^3 &= +\frac{3}{4}\pi\\
(\vartheta,p) &= \frac{1}{2}(\Delta\pi+\Theta p), & (\vartheta,\pi) &= -\frac{1}{2}(\nabla p+\Theta\pi)
\end{aligned}
\right\}}
We then have\footnote{Translator's note: On the second line read
\ensuremath{(\vartheta,\varphi p)^4} for the second transvectant, by
linearity in \ensuremath{f\pi+\varphi p}. On the third line read
\ensuremath{((\vartheta,\varphi)^3,p)} for the second term: three
contractions are with the cubic and one with the linear factor.}:
\[
\begin{aligned}
j_F &= (F,-4\Omega\vartheta)^4 = -4\Omega(f\pi+\varphi p,\vartheta)^4\\
&= -4\Omega\{(\vartheta,f\pi)^4+(\vartheta,fp)^4\}\\
&= -4\Omega\{((\vartheta,f)^3,\pi)+((\vartheta,\varphi),p)\}\\
&= -4\Omega\left\{-\frac{3}{4}(p\pi)+\frac{3}{4}(\pi p)\right\},
\end{aligned}
\]
hence:
\weq{3}{j_F = +12\Omega^2.}

Further, taking account of formulas (2a) and (2b) and of (1) and (2)
of no.~\XR{325}, we obtain from the identity
\[
(F,\Delta_F)(p,\pi) = (F,p)(\Delta_F,\pi) - (F,\pi)(\Delta_F,p)
\]
the relation:
\[
\begin{aligned}
t_F\cdot 2\Omega &= (-2\Omega f)\left(-4\Omega\cdot-\frac{1}{2}\{\nabla p+\Theta\pi\}\right)\\
&\quad -(+2\Omega\varphi)\left(-4\Omega\cdot\frac{1}{2}(\Delta\pi+\Theta p)\right),
\end{aligned}
\]
or:
\weq{4}{t_F = 2\Omega\cdot\{\varphi(\Delta\pi+\Theta p)-f(\nabla p+\Theta\pi)\}.}

The calculations just made show a remarkable connection between the
three forms $F$, $p$, $\pi$ on the one hand and the two forms $f$ and
$\varphi$ on the other. If the coefficients of a quartic form are such
that the invariant $j$ is proportional to the invariant
$(p\pi)$\footnote{Translator's note: Read ``the square of the invariant
\ensuremath{(p\pi)}.'' Relation (3), together with
\ensuremath{(p\pi)=2\Omega}, gives \ensuremath{j_F=3(p\pi)^2}.}, and
hence that relation (3)
\[
12\Omega^2 = j_F
\]
\Folio{350}holds, then the simultaneous system of $F$, $p$, $\pi$ agrees with that
of two cubic forms $f$ and $\varphi$ which have $p$ and $\pi$ as linear
covariants. Indeed, relation (3) also reduces the 9 constants of $F$,
$p$, and $\pi$ to 8 arbitrary constants, in agreement with the number of
independent coefficients of $f$ and $\varphi$.

\Art{327}{327}{327. Resultant of f and φ}\textit{Resultant of $f$ and $\varphi$.} The resultant of two
forms $F_1$ and $F_2$, that is, $R_{F_1,F_2}$, is, up to the factor
$(p\pi)^3$, equal to the resultant of the two forms
$\pi_2F_1-\pi_1F_2$ and $p_2F_1-p_1F_2$, i.e., we
have\footnote{Translator's note: In the displayed equality the
left-hand side should be \ensuremath{-(p\pi)^3 R_{F_1,F_2}}. The
matrix of the two linear combinations, in their displayed order, has
determinant \ensuremath{-\pi_2p_1+\pi_1p_2=-(p\pi)}, and the resultant of two cubics is multiplied by its cube. The reference to no.~256 of volume I is a misprint: that volume ends with no.~189.}:
\[
(p\pi)^3R_{F_1,F_2} = R_{\pi_2F_1-\pi_1F_2,\,p_2F_1-p_1F_2}, \quad (\text{cf. vol. I, no.~256}),
\]
when $F_1$ and $F_2$ are forms of order three in $x$. If now $F_1$ and
$F_2$ are the first derivatives of $F$, then on the one hand
$R_{F_1,F_2}$ is equal to the discriminant $R$ of $F$, and on the other
hand, by relations (1) and (2) of no.~\XR{325}\footnote{Translator's note:
The displayed equality uses the normalized first derivatives
\ensuremath{F_i=\tfrac14\,\partial F/\partial x_i}. For ordinary first
partial derivatives its right-hand side would be
\ensuremath{R_{8\Omega\varphi,\,-8\Omega f}}, since differentiating
\ensuremath{r_x^4} introduces a factor of four.},
\[
R_{\pi_2F_1-\pi_1F_2,\,p_2F_1-p_1F_2} = R_{2\Omega\varphi,\,-2\Omega f},
\]
which, up to a numerical factor, is equal to
\[
\Omega^6R_{f,\varphi}.
\]

We thus have the relation (apart from a numerical factor):
\[
\Omega^3R = \Omega^6R_{f,\varphi},
\]
or, since, again apart from numerical factors\footnote{Translator's
note: By no.~\XR{326}, (1), \ensuremath{i_F=-4\Omega J}; thus the last
term in the next display should be \ensuremath{+64\Omega^3J^3}.
The corresponding resultant in the final display should read
\ensuremath{32\{27\Omega+2J^3\}} at the numerical scale used there.},
\[
R = 6j_F^2 - i_F^3 = 6\cdot12^2\Omega^4 - 64\Omega^3\cdot J^3,
\]
we obtain:
\[
R_{f,\varphi} = 32\{27\Omega - 2J^3\}.
\]

\Art{328}{328}{328. Cases in which the typical representation is impossible}\textit{Cases in which the typical representation is impossible.}
If all six linear forms
\[
\begin{gathered}
p,\quad (\Delta,p),\quad (\nabla,p)\\
\pi,\quad (\Delta,\pi),\quad (\nabla,\pi)
\end{gathered}
\]
are proportional to one another, a typical representation by linear
forms is no longer possible. In this case, to begin with,
$\Omega=(p\pi)$\footnote{Translator's note: Read
\ensuremath{2\Omega=(p\pi)}, as in no.~\XR{322}, (VII). The conclusion that
\ensuremath{\Omega} vanishes is unchanged.} necessarily vanishes.
This may or may not be a consequence of the vanishing of all the
minors $U_{ik}$; accordingly, either all the linear covariants vanish
identically, or they are all proportional to one another, or, if the
$U_{ik}$ do not all vanish, there exist two distinct linear forms.
We shall therefore examine the following two questions in order:

\begin{enumerate}
\item[1)] What properties do $f$ and $\varphi$ have if $\Omega=0$, $U_{ik}\lessgtr0$?
\item[2)] What properties do $f$ and $\varphi$ have if $U_{ik}=0$, and hence also $\Omega=0$?
\end{enumerate}

\Art{329}{329}{329. Answer to the first question}\textit{Answer to the first question.} We assume:
\[
\Omega=0,\quad U_{ik}\gtrless0.
\]
\Folio{351}If $\Omega$ vanishes, and hence $p$ coincides with $\lambda\cdot\pi$ for some definite value of $\lambda$, then by the relation
\[
(f,\pi)+(\varphi,p)=0
\]
the transvectant
\[
(f,\pi)+\lambda\cdot(\varphi,p)=(f+\lambda\varphi,\pi)
\]
must vanish identically.\footnote{Translator's note: The second summand should be \ensuremath{\lambda\cdot(\varphi,\pi)}. By linearity and the stated proportionality, this is \ensuremath{(\varphi,p)}.}
But the vanishing of the Jacobian
\[
(f+\lambda\varphi,\pi)=0
\]
shows that $f+\lambda\varphi$ must be a power of $\pi$. Thus in this case we have
\[
f+\lambda\varphi = c\cdot\pi^3,
\]
i.e. there is a combination of the two forms $f$ and $\varphi$ which is a perfect cube.

Conversely, if $f+\lambda\varphi$ is a perfect cube, hence
\[
f+\lambda\varphi = r_x^3,
\]
then, since $(\varphi,\nabla)^2=0$, the second transvectant of $f+\lambda\varphi$ with $\nabla$ is
\weq{1}{p = r(\nabla r)^2}
and further, since $(f,\Delta)^2=0$, the second transvectant with $\Delta$ is\footnote{Translator's note: The left-hand sides of (1) and (2) should be \ensuremath{\pi} and \ensuremath{\lambda p}, respectively. The definitions recalled in no.~\XR{330} give \ensuremath{(f,\nabla)^2=\pi} and \ensuremath{(\varphi,\Delta)^2=p}.}
\weq{2}{\lambda\pi = r(\Delta r)^2}
Comparison of (1) with (2) gives
\footnote{Translator's note: With (1) and (2) corrected, the quotient gives \ensuremath{\pi=\lambda\cdot\frac{(\nabla r)^2}{(\Delta r)^2}\cdot p} when the denominator is nonzero. This follows by eliminating \ensuremath{r} from the two corrected equations.}
\[
p = \lambda\cdot\frac{(\nabla r)^2}{(\Delta r)^2}\cdot\pi = \varrho\cdot\pi
\]
and consequently
\[
\Omega = \frac{(p\pi)}{2} = 0.
\]

\Art{330}{330}{330. Answer to the second question}\textit{Answer to the second question.} We suppose that
\[
U_{ik}=0,\quad\text{and hence}\quad \Omega=0,\quad i\text{ and }k=1,2,3.
\]
In this case $p$ and $\pi$ are also identically zero. To prove this theorem we need only show that $\Delta$, and correspondingly $\nabla$, vanish identically; then we also have
\[
(\varphi,\Delta)^2 = p = 0,\quad\text{and}\quad (f,\nabla)^2 = \pi = 0.
\]
Now (see no.~\XR{323}) we have
\[
U_{33} = \frac{1}{2}(\Delta p)^2.
\]
But since $U_{33}=0$, it follows that
\[
(\Delta p)^2 = 0
\]
and similarly
\[
(\nabla p)^2 = 0,\quad (\Theta p)^2 = 0\ \text{etc.}
\]

These relations show that $\Delta$, $\nabla$, and $\Theta$ contain $p$ as a factor to the first power. Now, however, we have:
\footnote{Translator's note: The right-hand expressions in the last two lines each require a factor of 2. The normalized first transvectant of \ensuremath{\Delta_x\Theta_x} with \ensuremath{p} is half the sum of the two single contractions.}
\[
\FolioM{352}\begin{aligned}
\Theta_x^2(\Delta p)^2 - \Delta_x^2(\Theta p)^2 &= (\Theta_x(\Delta p)+\Delta_x(\Theta p))(\Theta_x(\Delta p)-\Delta_x(\Theta p))\\
&= (\Theta_x(\Delta p)+\Delta_x(\Theta p))(\Delta\Theta)p_x\\
&= ((\Delta\Theta)\Delta_x\Theta_x,p)p\\
&= ((\Delta,\Theta),p)p.
\end{aligned}
\]
The left-hand side is zero; consequently, if $p\gtrless0$, we also have
\[
((\Delta,\Theta),p) = 0.
\]
But (see no.~\XR{322})
\[
(\Delta,\Theta) = \frac{1}{2}(f,p) = \frac{1}{2}(ap)a_x^2,
\]
and therefore
\[
(ap)^2a_x = 0
\]
and likewise
\[
(\alpha p)^2\alpha_x = 0,
\]
i.e. the cubic forms $f$ and $\varphi$ contain $p$ as a factor to the second power. It follows from the theory of cubic forms that $\Delta$ and $\nabla$ also contain it to the second power. The same is true of $\Theta$. For if $f$ and $\varphi$ contain the factor $p$ to the second power, then $f+\lambda\varphi$ also contains it to that power, and hence so does the Hessian $\Delta_{f+\lambda\varphi}$ of this form. Now
\[
\Delta_{f+\lambda\varphi} = \Delta + 2\lambda\Theta + \lambda^2\nabla.
\]
In this equation $\Delta_{f+\lambda\varphi}$, $\Delta$, and $\nabla$ contain the factor $p$ to the second power; hence $\Theta$ does also. But if $\Delta$, $\nabla$, and $\Theta$ contain this factor to the second power, then
\[
(\Delta p)\Delta_x = 0,\quad (\nabla p)\nabla_x = 0,\quad (\Theta p)\Theta_x = 0.
\]
If, then, we form
\[
\begin{aligned}
\Theta_x^2(\Delta p)\Delta_x - \Delta_x^2(\Theta p)\Theta_x &= \Theta_x\Delta_x\{(\Delta p)\Theta_x-(\Theta p)\Delta_x\}\\
&= p\cdot(\Delta\Theta)\Theta_x\Delta_x = p\cdot(\Delta,\Theta),
\end{aligned}
\]
then, since the left-hand side vanishes and $p$ is assumed to be different from zero, we have
\footnote{Translator's note: The earlier identity from no.~\XR{322} gives \ensuremath{(\Delta,\Theta)=\frac12(f,p)=\frac12a_x^2(ap)}. The factors of one half have dropped out here; the conclusion that the expressions vanish is unchanged.}
\[
(\Delta,\Theta) = (f,p) = a_x^2(ap) = 0,
\]
i.e. $f$ contains the factor $p$ to the third power, and likewise $\varphi$. But if $f$ and $\varphi$ are pure cubes, their Hessians vanish, and consequently, as asserted,
\[
(\varphi,\Delta)^2 = p = 0,\quad (f,\nabla)^2 = \pi = 0.
\]

\Art{331}{331}{331. Consequences for f and φ}\textit{Consequences for $f$ and $\varphi$.} We assume, then, that
\[
p=0,\quad \pi=0.
\]
If $p$ and $\pi$ vanish identically, their coefficients $p_1$, $p_2$, $\pi_1$, $\pi_2$ must each be zero, i.e. (see no.~\XR{312}) the determinants of the matrix
\[
\FolioM{353}V = \begin{vmatrix}
\bar a_0 & \bar a_1 & \bar \alpha_0 & \bar \alpha_1 \\
\bar a_1 & \bar a_2 & \bar \alpha_1 & \bar \alpha_2 \\
\bar a_2 & \bar a_3 & \bar \alpha_2 & \bar \alpha_3
\end{vmatrix}
\]
must vanish. Let us first suppose that at least the \Example{52}minors of these determinants are different from zero. We then multiply the determinant
\footnote{Translator's note: The second row should read \ensuremath{(\Delta_2,-\Delta_1,0,0)}. The bracket with \ensuremath{\Delta} pairs the entries in this order, just as the last row does for \ensuremath{\nabla}.}
\[
\begin{vmatrix}
x_1 & x_2 & 0 & 0 \\
\Delta_1 & -\Delta_2 & 0 & 0 \\
0 & 0 & x_1 & x_2 \\
0 & 0 & \nabla_2 & -\nabla_1
\end{vmatrix}.
\]
by this matrix, row by row. On the one hand the product is zero, since all the determinants of $V$ vanish. On the other hand it is represented by the matrix
\[
\begin{vmatrix}
f_{11} & Q_{11} & \varphi_{11} & K_{11} \\
f_{12} & Q_{12} & \varphi_{12} & K_{12} \\
f_{22} & Q_{22} & \varphi_{22} & K_{22}
\end{vmatrix}.
\]
It vanishes, i.e. its individual determinants are zero, but not their minors. Let us now take, for example, the first determinant:
\weq{1}{
\begin{vmatrix}
f_{11} & Q_{11} & \varphi_{11} \\
f_{12} & Q_{12} & \varphi_{12} \\
f_{22} & Q_{22} & \varphi_{22}
\end{vmatrix} = 0.
}
Since the minors do not vanish, $\varphi$ must be a linear function of $f$ and $Q$. For the determinant (1) can be written
\[
\begin{vmatrix}
\bar a_0\,x_1 + \bar a_1\,x_2, & \bar Q_0\,x_1 + \bar Q_1\,x_2, & \bar \alpha_0\,x_1 + \bar \alpha_1\,x_2 \\
\bar a_1\,x_1 + \bar a_2\,x_2, & \bar Q_1\,x_1 + \bar Q_2\,x_2, & \bar \alpha_1\,x_1 + \bar \alpha_2\,x_2 \\
\bar a_2\,x_1 + \bar a_3\,x_2, & \bar Q_2\,x_1 + \bar Q_3\,x_2, & \bar \alpha_2\,x_1 + \bar \alpha_3\,x_2
\end{vmatrix} = 0.
\]
If one expands this determinant into its eight summands and collects like powers of $x$, the coefficients of $x^\lambda$ must each vanish. Now, for example, the coefficient of $x_1{}^3$ is
\[
\begin{vmatrix}
\bar a_0 & \bar Q_0 & \bar \alpha_0 \\
\bar a_1 & \bar Q_1 & \bar \alpha_1 \\
\bar a_2 & \bar Q_2 & \bar \alpha_2
\end{vmatrix} = 0,
\]
i.e. the following equations must hold:
\[
\begin{aligned}
k\bar a_0 + \lambda \bar Q_0 + \varrho\bar \alpha_0 &= 0 \\
k\bar a_1 + \lambda \bar Q_1 + \varrho\bar \alpha_1 &= 0 \\
k\bar a_2 + \lambda \bar Q_2 + \varrho\bar \alpha_2 &= 0.
\end{aligned}
\]
\Folio{354}This shows directly that the assertion is correct: $\varphi = \alpha_x^3$ is a linear function of $f = a_x^3$ and $Q = Q_x^3$.

If, then, $p$ and $\pi$ are identically zero, $\varphi$ is not an independent form, but a covariant $f + \mu Q$. This holds as long as the minors of the determinants are $\gtrless 0$. If these also vanish identically---those taken from the first two or the last two columns of $V$ are simply the coefficients of $\Delta$ and $\nabla$, respectively---then $f$ and $\varphi$ are perfect cubes, since $\Delta$ and $\nabla$ are zero in this case.

We accordingly have the following results:
\begin{quote}
``If $\Omega = 0$, but the $U_{ik}$ are in general different from zero, there exists a linear combination $f + \lambda\varphi$ which is proportional to the cube of the linear form $\pi$.''
\end{quote}
\begin{quote}
``If $U_{ik} = 0$, $i$ and $k = 1, 2, 3$ and hence $\Omega = 0$, then either $\varphi = \mathrm{Const.}\,(f + \mu Q)$, or $f$ and $\varphi$ are perfect cubes; in either case a typical representation by means of $p$ and $\pi$ is impossible.''
\end{quote}

\SecMark{The associated forms}\GSec{34}{The associated forms.}

\Art{332}{332}{332. Introductory remarks}\textit{Introductory remarks.} Hitherto we have been concerned with establishing the system of those ground forms which have the property that all the covariants and invariants of a given form are \gesperrt{rational} and \gesperrt{integral} functions of them.

In contrast to such a system there are a number of other systems of forms with the property that all the covariants and invariants of $f = a_x^n$ are still \gesperrt{rational} functions of them, but no longer \gesperrt{integral} ones. This can be seen at once. For the form $f$ has in the first instance $(n+1)$ constants. Four of them can be assigned definite numerical values by linear transformations; the original form then depends on the $n - 3$ transformed constants and on the determinant of the transformation, i.e. on $n - 2$ parameters. There must therefore already be a relation among $n - 1$ invariants of the form $f$. If we take the two variables $x_1$ and $x_2$ as two further parameters, every covariant of the form $f$ depends on $n$ arbitrary quantities; accordingly, any $n + 1$ covariants of $f$ are connected by a relation whose coefficients are numerical constants only. Now if the \gesperrt{complete} system of $f$ consists of $s$ forms, there must be $s - n$ relations among them. Every covariant, however, can be expressed rationally and integrally in terms of the $s$ forms. If one eliminates,
\Folio{355}by means of the $s - n$ relations, $s - n$ definite forms from each such representation---a process that can always be carried out rationally, but in general leads to a \Example{32}fractional function---then every covariant is represented by a rational fractional function of $n$ definite covariants. These $n$ selected covariants constitute a system in this sense, and the problem of constructing such a system of forms can be solved in infinitely many ways, since the $s$ forms of the complete system are themselves not fixed a priori, but can always be replaced by others. The simplest case of such a system of $n$ forms is that in which the denominator of these rational functions is a power of $f$, while the numerators are aggregates of products of certain definite covariants.

We shall concern ourselves here only with this simplest case; for the general investigations we refer to Clebsch, ``Binary Forms'', section 7. We shall only add that the problem of determining the forms in terms of which all the forms of the system can be expressed rationally is most closely connected with the typical representation of forms and with the problem of establishing relations among covariants, as may also be apparent from these introductory considerations (see also no.~\XR{335}).

\Art{333}{333}{333. Every symbolic product is equal to a rational function of covariants, with a power of f as denominator}\textit{Every symbolic product is equal to a rational function of covariants, with a power of $f$ as denominator.} To represent an arbitrary symbolic product $P$ by a rational function of forms whose denominator is a power of $f$, we may proceed as follows. We first suppose it to be expressed solely in symbols of $f = a_x^n = b_x^n = c_x^n$ etc., and recall that we formerly put
\footnote{Translator's note: The symbolic expression for \ensuremath{f_2} should be \ensuremath{a_x^{n-1}a_2}, since differentiating \ensuremath{a_x^n} once reduces the exponent by one.}
\[
\begin{aligned}
f_1 &= a_x^{n-1}a_1 = \frac{1}{n}\frac{\partial f}{\partial x_1}\\
f_2 &= a_x^{n-2}a_2 = \frac{1}{n}\frac{\partial f}{\partial x_2}.
\end{aligned}
\]
Then, by analogy with $a_x = a_1x_1 + a_2x_2$, we likewise have $f_x = f_1x_1 + f_2x_2$; on the other hand, by Euler's theorem, $f_1x_1 + f_2x_2$ is also identical with $f = a_x^n$. By the identity theorem, however, every bracket factor $(ab)$, $(cd)$ etc. of the symbolic product can be replaced by
\weq{1}{
(ab) = \frac{b_x(af) - a_x(bf)}{f_x}.
}
If the symbolic product $P$ contains $\nu$ such bracket factors, it becomes,
\Folio{356}on substituting their values from (1), a quotient whose denominator is a power of $f$ and whose numerator is an aggregate of products made up of factors of the first kind $a_x, b_x, c_x \ldots$, and bracket factors $(af), (bf), (cf) \ldots$ etc., while bracket factors of the type $(ab), (ac), (bc) \ldots$ etc. no longer occur. The symbol $a$, for example, can therefore occur only in a form such as
\weq{2}{
\psi_k = a_x^{n-k}(af)^k,
}
whose non-symbolic meaning the following investigation is intended to make clear.

\Art{334}{334}{334. All the forms ψ have the form f as a factor}\textit{All the forms $\psi$ have the form $f$ as a factor.} We shall first show that every form $\psi$ splits into the factors $f \cdot u$, where $u$ is an aggregate of symbolic products. This is apparent at once for $k = 0$ and $k = 1$. For when $k = 0$ we have
\footnote{Translator's note: The unindexed factor \ensuremath{u} in this display is \ensuremath{u_0}, since this is the case \ensuremath{k=0}.}
\[
\psi_0 = a_x^{n-0}(af)^0 = a_x^n = f \cdot u, \text{ where } u_0 = 1;
\]
and for $k = 1$ it follows that
\[
\begin{aligned}
\psi_1 = a_x^{n-1}(af)^1 &= a_x^{n-1}\{a_1b_2b_x^{n-1} - a_2b_1b_x^{n-1}\} \\
&= (ab)\,a_x^{n-1}b_x^{n-1} = 0 = f \cdot u_1, \text{ where } u_1 = 0.
\end{aligned}
\]
Let us now suppose that the theorem already holds for $k = \varrho$, and show that it then holds also for $k = \varrho + 1$. Let, accordingly,
\[
\psi_\varrho = a_x^{n-\varrho}(af)^\varrho = f \cdot U_\varrho.
\]
The first polar of $\psi_\varrho$ then becomes
\footnote{Translator's note: The first term on the right should read \ensuremath{nf_y U_\varrho}, by the product rule applied to \ensuremath{f\cdot U_\varrho}. This term still vanishes under the substitution below.}
\[
\begin{aligned}
&(n - \varrho)\,a_x^{n-\varrho-1}a_y(af)^\varrho + \varrho\,a_x^{n-\varrho}(af)^{\varrho-1}\cdot(n-1)b_x^{n-2}b_y(ab) \\
&= nf_y + \mathrm{Const.}\times f\cdot U_{\varrho y}.
\end{aligned}
\]
If in this expression we replace $y_1$ by $f_2$ and $y_2$ by $-f_1$, we obtain, on denoting by $M$ the quantity into which $U_{\varrho y}$ is thereby transformed:
\weq{3}{
\begin{aligned}
&(n - \varrho)\,a_x^{n-\varrho-1}(af)^{\varrho+1} + \varrho(n-1)\,a_x^{n-\varrho}(ab)b_x^{n-2}(af)^{\varrho-1}(bf) \\
&= 0 + \mathrm{Const.}\times f \cdot M.
\end{aligned}
}

In this identity the first term on the left is a form $\psi$, namely the very next one, $\psi_{\varrho+1}$ (apart from the factor $n - \varrho$). The second term on the right contains the factor $f$; if, therefore, we can show that the second term on the left also contains this factor, the required proof is complete. Now we have
\[
\begin{aligned}
a_x^{n-\varrho}b_x^{n-2}(ab)(bf)(af)^{\varrho-1} &= a_x^{n-\varrho}b_x^{n-\varrho}\cdot(ab)(bf)(af)^{\varrho-1}b_x^{\varrho-2} \\
&= a_x^{n-\varrho}b_x^{n-\varrho}(ab)(bf)(af)\cdot b_x^{\varrho-2}(af)^{\varrho-2} \\
&= \frac{1}{2}a_x^{n-\varrho}b_x^{n-\varrho}(ab)(bf)(af)\cdot\{(af)^{\varrho-2}b_x^{\varrho-2} - (bf)^{\varrho-2}a_x^{\varrho-2}\}.
\end{aligned}
\]
\Folio{357}The difference in braces has the factor
\[
(af)\,b_x - (bf)\,a_x = f_x\,(ab) = f\cdot (ab).
\]
Thus the second term on the left in (3) does indeed contain the factor
$f$, and hence the first term does also, which was to be proved.

\Art{335}{335}{335. Definition of the associated forms}\textit{Definition of the \Example{77}associated forms.} Each form $\psi_k$ therefore splits
into the product $u_k\cdot f$; we call the forms
\[
u_k = \frac{a_x^{n-k}(af)^k}{f}
\]
the ``\gesperrt{associated forms}'' (formes associées) of the form $f$. The
number of associated forms of a form $f$ is $n$, or, if we include $f$,
is $n+1$, since $k$ can take only the values $0, 1, 2, \dots n$.
As we have already seen, however, $u_0=1$ and $u_1=0$.

Further,
\[
u_2 = \frac{1}{2}(f,f)^2 = \frac{1}{2}H.
\]
For we have
\[
\begin{aligned}
a_x^{n-2}(af)^2 &= a_x^{n-2}(af)\cdot(ab)\,b_x^{n-1}\\
&= \frac{1}{2}\,a_x^{n-2}b_x^{n-2}(ab)\,\{(af)\,b_x - a_x(bf)\}\\
\text{or}\qquad (af)^2 a_x^{n-2} &= \frac{1}{2}\,a_x^{n-2}b_x^{n-2}(ab)^2\cdot f = \frac{1}{2}(f,f)^2\cdot f.
\end{aligned}
\]

From this we obtain $u_3$ by forming the first polar of this equation
and, as in no.~\XR{334} (3), replacing $y$ by $f_2$ and $y_2$ by
$-f_1$.\footnote{Translator's note: The first variable to be replaced is \ensuremath{y_1}, not \ensuremath{y}, as the reference to no.~\XR{334} (3) shows.}
This gives
\[
(n-2)a_x^{n-3}(af)^3+2a_x^{n-2}(af)\cdot(n-1)(bf)b_x^{n-2}(ab)=(n-2)f\cdot((f,f)^2,f).
\]
The second term on the left vanishes, since interchanging $a$ and $b$
merely changes its sign; hence
\[
\begin{aligned}
a_x^{n-3}(af)^3 &= f\cdot((f,f)^2,f) = f\cdot T\\
u_3 &= T = ((f,f)^2,f).
\end{aligned}
\]
In the same way one finds successively\footnote{Translator's note: Read \ensuremath{u_5=((f,f)^4,f)\cdot f^2-(f,f)^2\cdot((f,f)^2,f)}. This follows by solving the displayed recurrence for \ensuremath{H_4} in no.~\XR{337} with the stated values of \ensuremath{u_2} and \ensuremath{u_3}.}
\[
\begin{aligned}
u_4 &= \frac{1}{2}(f,f)^4\cdot f^2 - \frac{3}{4}\left\{(f,f)^2\right\}^2\\
u_5 &= (f,f)^4\cdot f^3 - (f,f)^2\cdot((f,f),f)\\
u_6 &= \frac{1}{2}(f,f)^6\cdot f^4 - \frac{15}{4}(f,f)^4\cdot(f,f)^2\cdot f^2\\
&\quad + \frac{45}{8}\left\{(f,f)^2\right\}^3 + 10\left\{((f,f)^2,f)\right\}^2 \qquad \text{and so on.}
\end{aligned}
\]
These forms $u_\varrho$ are therefore the ones by means of which every covariant of
$f$ can be expressed rationally. In particular, they furnish the \gesperrt{typical}
\Folio{358}coefficients when the form $f$ itself is to be expressed in terms of them.
For this purpose one need only transform $f(y)$ by the linear substitution
\[
\begin{aligned}
\xi &= f_1y_1+f_2y_2 = f_y\\
\eta &= -x_2y_1+x_1y_2 = (xy)
\end{aligned}
\]
of modulus $\Delta = f_1x_1+f_2x_2=f$, and one obtains
\footnote{Translator's note: With the substitution as printed, the term of index \ensuremath{k} needs a factor \ensuremath{(-1)^k}. Inverting the substitution gives \ensuremath{a_y=(a_x\xi-(af)\eta)/f}, with the bracket convention used in no.~\XR{334}.}
\[
f^{n-1}\cdot f(y) = u_0\xi^n+\binom{n}{1}u_1\xi^{n-1}\eta+\binom{n}{2}u_2\xi^{n-2}\eta^2+\cdots u_n\eta^n.
\]
Thus, for example, for $n=4$ we obtain
\footnote{Translator's note: The odd terms in this example have the same sign slip: read \ensuremath{-4u_1\xi^3\eta} and \ensuremath{-4u_3\xi\eta^3} in the first line and \ensuremath{-4T\xi\eta^3} in the second.}
\[
\begin{aligned}
f^3\cdot f(y) &= u_0\xi^4+4u_1\xi^3\eta+6u_2\xi^2\eta^2+4u_3\xi\eta^3+u_4\eta^4\\
&= \xi^4+3H\xi^2\eta^2+4T\xi\eta^3+\left(\frac{i}{2}f^2-\frac{3}{4}H^2\right)\eta^4.
\end{aligned}
\]
If one now wishes to represent any covariant $P$ of $f$ by the
\Example{5}associated forms $u_0u_1\dots u_n$, its \Example{2}leading term suffices; in the
case of an invariant this term coincides with the invariant itself.
One then replaces in the leading term the original coefficients
$\bar a_0\,\bar a_1\dots\bar a_n$ by the typical coefficients $u_0=1$, $u_1=0$,
$u_2=\frac{H}{2}$ etc., and divides by a suitable power of $f$.
Thus in our example $n=4$ the form $j$ is not an associated form.
If, therefore, in the determinant
\[
j = 6\begin{vmatrix} \bar a_0 & \bar a_1 & \bar a_2 \\ \bar a_1 & \bar a_2 & \bar a_3 \\ \bar a_2 & \bar a_3 & \bar a_4 \end{vmatrix}
\]
we replace the coefficients $\bar a_i$ by the associated forms $u_i$ and
divide by $f^3$, we obtain
\[
j = \frac{1}{f^3}\left\{\frac{3}{2}\,iHf^2 - 3H^3 - 6T^2\right\}.
\]
At the same time one recognizes in this equation the single relation that
must hold among the five covariants of $f=a_x^4$. (See also
no.~\XR{162} and Clebsch, loc.\ cit., section 7.)

\Art{336}{336}{336. Place of the associated forms in the complete system of f}\textit{Place of the associated forms in the complete system of $f$.}
On examining more closely the expressions given in no.~\XR{335} for the associated forms
$u_0, u_1, u_2, u_3, u_4, u_5, u_6$, one sees that these seven
forms are rational integral functions of $f$, of the transvectants
$(f,f)^{2k}$ of the second degree in the coefficients of $f$, and of
the transvectants $((f,f)^{2k},f)$ of the third degree. Hermite had already
published his fundamental ideas on associated forms and typical representation
in 1854 in Crelle's Journal, vol.\,52; Clebsch later subjected these concepts to a general
\Folio{359}investigation, and asked in particular what place the simplest system of
associated forms $u_0u_1\dots u_n$ occupied in the complete system of $f$.
It then appeared, as the first seven forms already suggest, that every form $u_i$ is an \gesperrt{integral} and \gesperrt{rational} function
\begin{enumerate}
\item[1)] of the form $f$ itself,
\item[2)] of the forms $(f,f)^{2k}=G_{2k}$,
\item[3)] of the Jacobians $((f,f)^{2k},f)=H_{2k}$.
\end{enumerate} The number of these forms $f$, $G_{2k}$,
$H_{2k}$, $k=1,2\dots n$ is indeed equal to the number of associated
forms $u_0u_1\dots u_n$;\footnote{Translator's note: The range should be \ensuremath{1\le k\le\lfloor n/2\rfloor} for \ensuremath{G_{2k}} and \ensuremath{1\le k\le\lfloor(n-1)/2\rfloor} for \ensuremath{H_{2k}}. The first transvectant defining \ensuremath{H_{2k}} requires \ensuremath{G_{2k}} to have positive order. These ranges give \ensuremath{n} forms including \ensuremath{f}, not the number of indices in the list that includes both \ensuremath{u_0} and \ensuremath{u_1}.}
it remains only to establish recurrence formulas relating the forms
$f$, $G_{2k}$, $H_{2k}$ on the one hand to the forms $u_\varrho$ on the
other. If the assertion just made is confirmed, we may state the following theorem:
\begin{quote}
``Every covariant and invariant of $f$ is a rational fractional function
of the $(n+1)$ forms $f$, $G_{2k}$, $H_{2k}$, whose denominator is a
power of $f$.''\footnote{Translator's note: The number of forms here should be \ensuremath{n}, by the ranges just given. The assertion about denominators is unaffected.}
\end{quote}

\Art{337}{337}{337. Recurrence formulas for G2k and H2k}\textit{Recurrence formulas for $G_{2k}$ and $H_{2k}$.} To establish the
required relations, we proceed exactly according to the general method given
at the beginning of this section. In the forms
\footnote{Translator's note: The large parenthesis opened in the penultimate line should close after the second summand. Both summands belong to the normalized first transvectant on the preceding line.}
\[
\begin{aligned}
G_{2k} &= (ab)^{2k}a_x^{n-2k}b_x^{n-2k}\\
H_{2k} &= (ab)^{2k}(a_x^{n-2k}b_x^{n-2k},\,c_x^n)\\
&= \frac{1}{2}(ab)^{2k}\big(b_x^{n-2k}a_x^{n-2k-1}c_x^{n-1}(ac)+a_x^{n-2k}b_x^{n-2k-1}(bc)c_x^{n-1}\\
&= (ab)^{2k}(ac)a_x^{n-2k-1}b_x^{n-2k}c_x^{n-1}
\end{aligned}
\]
we replace the bracket factor $(ab)$ by $\dfrac{b_x(af)-a_x(bf)}{f}$, and the quantity
$(ac)c_x^{n-1}$ by $(af)$. This gives
\[
\begin{aligned}
G_{2k}\cdot f^{2k} &= a_x^{n-2k}b_x^{n-2k}\big((af)\,b_x-(bf)\,a_x\big)^{2k}\\
H_{2k}\cdot f^{2k} &= a_x^{n-2k-1}b_x^{n-2k}(af)\big((af)\,b_x-(bf)\,a_x\big)^{2k}.
\end{aligned}
\]
Expanding the right-hand sides by the binomial theorem and at once replacing
$(af)^\varrho a_x^{n-\varrho}$ by $f\cdot u_\varrho$, we obtain:
\begin{gather*}
\begin{aligned}
G_{2k}\cdot f^{2k} &= u_{2k}\cdot f^2 - \binom{2k}{1}u_{2k-1}\cdot u_1f^2+\binom{2k}{2}u_{2k-2}\cdot u_2\cdot f^2\\
&\quad -\cdots(-1)^k\binom{2k}{k}u_k^2\cdot f^2\cdots-\binom{2k}{1}u_1\cdot u_{2k-1}\cdot f^2+u_{2k}\cdot f^2;
\end{aligned}\\
\FolioM{360}\begin{aligned}
H_{2k}\cdot f^{2k} &= u_{2k+1}\cdot f^2 - \binom{2k}{1}u_{2k}\cdot u_1\cdot f^2+\binom{2k}{2}u_{2k-1}u_2\cdot f^2\\
&\quad -\cdots(-1)^k\binom{2k}{k}u_{k+1}\cdot u_k\cdot f^2\cdots-\binom{2k}{1}u_{2k-1}\cdot u_2\cdot f^2+u_{2k}u_1\cdot f^2.
\end{aligned}
\end{gather*}
If one divides the two equations by $f^2$, then introduces into them the
values $u_0=1$, $u_1=0$, and finally combines like terms in pairs, one obtains:
\footnote{Translator's note: The final coefficient should be \ensuremath{(-1)^k\bigl[\binom{2k}{k}-\binom{2k}{k-1}\bigr]}. The terms of indices \ensuremath{k} and \ensuremath{k+1} in the binomial expansion have the same product of associated forms and opposite signs.}
\[
\begin{aligned}
G_{2k}\cdot f^{2k-2} &= 2\left\{u_{2k}u_0+\binom{2k}{2}u_{2k-2}u_2-\binom{2k}{3}u_{2k-3}u_3-\cdots\frac{1}{2}(-1)^k\binom{2k}{k}u_k^2\right\}\\
H_{2k}\cdot f^{2k-2} &= u_{2k+1}u_0 + \frac{2k(2k-3)}{2!}u_{2k-1}u_2\\
&\qquad -\frac{2k(2k-1)(2k-5)}{3!}u_{2k-2}u_3\cdots(-1)^k\binom{2k}{k}u_{k+1}u_k.
\end{aligned}
\]
These are the two recurrence formulas from which each associated form
$u_\varrho$ can be calculated in succession as a rational integral function of the $G_\varrho$ and
$H_\varrho$. Thus, for example, we obtain\footnote{Translator's note: In the line for \ensuremath{H_4} read \ensuremath{((f,f)^4,f)}, by the definition of \ensuremath{H_{2k}}.}
\[
\begin{aligned}
G_2 &= (f,f)^2 = 2u_2,\\
G_4\cdot f^2 &= (f,f)^4\cdot f^2 = 2\{u_4+3u_2^{\,2}\},\\
G_6\cdot f^4 &= (f,f)^6\cdot f^4 = 2\{u_6+15u_4u_2-10u_3^{\,2}\};\\
H_2 &= ((f,f)^2,f) = u_3,\\
H_4\cdot f^2 &= ((f,f)^2,f)\cdot f^2 = u_5+2u_2u_3,\\
H_6\cdot f^4 &= ((f,f)^6,f)\cdot f^4 = u_7+9u_2u_5-5u_3u_4,\quad \text{and so on.}
\end{aligned}
\]
If one determines from these the values of $u_2, u_3, u_4\dots u_7$, one obtains
precisely the same functions of $H$ and $G$ as we previously found by
another method. An independent expression for the associated form
$u_\varrho$ has not yet been given.

\GOrnament

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. The line below the terms gives the printed page of the example and a \Go{sources}{work in English} where the concept or the usage is explained; if that work uses another word, it stands in parentheses.

Some words need a remark. \emph{Grad} and \emph{Ordnung} are both used for the degree of a form in its variables; the translation has \emph{order} for it and keeps \emph{degree} for the degree in the coefficients and for equations. \emph{Faltung}, convolution, is the step that puts the bracket factor \((ab)\) in the place of \(a_xb_x\) (\Go{de-f-10}{p.~10}). A \emph{Reducent} is a bracket factor, or a product of such factors, that makes every symbolic product containing it vanish or reduce to simpler forms (\Go{de-f-168}{p.~168}). \emph{Modul} is the determinant of a substitution, and in a relatively complete system the bracket factor up to which the system is complete (\Go{de-f-227}{p.~227}). \emph{Reihe} is a set of variables or a series. \emph{Differentialquotient} is a derivative.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{German}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[7]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{5pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{ngerman}{\Go{de-example-#1}{\bfseries\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent S.~#4\enspace\textcolor{Hairline}{/}\enspace\Go{ref-#5}{[#5] #6}, #7\strut\par\endgroup
\vskip 5pt\Rule\end{minipage}\par\penalty0}

\vfill
\TermRow{1}{absolute Invariante}{absolute invariant}{202}{2}{Elliott}{art.~29, p.~40}
\vfill
\TermRow{2}{Anfangsglied}{leading term}{358}{1}{Grace and Young}{\S\,32, p.~28 (leading coefficient of a covariant)}
\vfill
\TermRow{3}{Apolarität}{apolarity}{301}{1}{Grace and Young}{\S\,177, p.~213}
\vfill
\TermRow{4}{Aronhold'scher Process}{Aronhold's process}{60}{1}{Grace and Young}{\S\,35, pp.~31–32 (Aronhold operator)}
\vfill
\TermRow{5}{associirte Form}{associated form}{358}{1}{Grace and Young}{\S\,131, p.~148}
\vfill
\TermRow{6}{asyzygetisch}{asyzygetic}{93}{2}{Elliott}{art.~133, p.~165}
\vfill
\TermRow{7}{benachbartes Glied}{adjacent term}{12}{1}{Grace and Young}{\S\,46, p.~44}
\vfill
\TermRow{8}{binäre Form}{binary form}{1}{1}{Grace and Young}{\S\,4, p.~3}
\vfill
\TermRow{9}{biquadratische Form}{quartic form}{182}{1}{Grace and Young}{\S\,89, p.~91}
\vfill
\TermRow{10}{Büschel von Formen}{pencil of forms}{157}{6}{Bôcher}{art.~57, p.~165}
\vfill
\TermRow{11}{cogrediente Veränderliche}{cogredient variables}{4}{1}{Grace and Young}{\S\,38, p.~36}
\clearpage\TermHeading
\vfill
\TermRow{12}{Combinante}{combinant}{70}{1}{Grace and Young}{\S\,250, p.~314}
\vfill
\TermRow{13}{conjugirte quadratische Formen}{conjugate quadratic forms}{156}{1}{Grace and Young}{\S\,161, p.~192 (harmonic pairs of points)}
\vfill
\TermRow{14}{Contragredienz}{contragredience}{4}{1}{Grace and Young}{\S\,38, p.~36}
\vfill
\TermRow{15}{Covariante}{covariant}{6}{1}{Grace and Young}{\S\,11, p.~8}
\vfill
\TermRow{16}{cubische Form}{cubic form}{167}{1}{Grace and Young}{\S\,88, p.~89}
\vfill
\TermRow{17}{cubische Resolvente}{cubic resolvent}{189}{5}{Burnside and Panton}{art.~61, p.~120 (reducing cubic)}
\vfill
\TermRow{18}{Discriminante}{discriminant}{138}{1}{Grace and Young}{\S\,85, p.~86}
\vfill
\TermRow{19}{Doppelverhältniss}{cross-ratio}{203}{1}{Grace and Young}{\S\,157, p.~186}
\vfill
\TermRow{20}{Elementarcovariante}{elementary covariant}{80}{1}{Grace and Young}{\S\,52, p.~53 (the transvectants in Gordan's series)}
\vfill
\TermRow{21}{elliptisches Integral}{elliptic integral}{318}{8}{Cayley}{ch.~I, arts.~1–11, pp.~1–5}
\vfill
\TermRow{22}{Endlichkeit des Formensystems}{finiteness of the system of forms}{231}{1}{Grace and Young}{\S\,108, p.~118 (Gordan's theorem)}
\vfill
\TermRow{23}{Evectante}{evectant}{127}{3}{Salmon}{art.~134, p.~122}
\vfill
\TermRow{24}{Factor erster Art, zweiter Art}{factor of the first kind, of the second kind}{6}{1}{Grace and Young}{\S\,20, p.~17 (factors of the types \(\alpha_x\) and \((\alpha\beta)\))}
\vfill
\TermRow{25}{Faltung}{convolution}{10}{1}{Grace and Young}{\S\,42, p.~40}
\vfill
\TermRow{26}{Form geraden Charakters}{form of even character}{9}{2}{Elliott}{art.~95, p.~117 (invariants of even weight)}
\vfill
\TermRow{27}{Formensystem}{system of forms}{173}{1}{Grace and Young}{\S\,83, p.~85 (complete systems)}
\clearpage\TermHeading
\vfill
\TermRow{28}{Functionaldeterminante}{Jacobian}{50}{1}{Grace and Young}{\S\,77, p.~77}
\vfill
\TermRow{29}{Fundamentalcombinante}{fundamental combinant}{72}{1}{Grace and Young}{\S\,250, pp.~314–315}
\vfill
\TermRow{30}{Fundamentalinvariante}{fundamental invariant}{191}{1}{Grace and Young}{\S\,83, p.~85 (irreducible invariants)}
\vfill
\TermRow{31}{ganze Function}{integral function}{8}{6}{Bôcher}{ch.~I, art.~1, p.~1}
\vfill
\TermRow{32}{gebrochene Function}{fractional function}{355}{1}{Grace and Young}{\S\,131, p.~150 (associated forms)}
\vfill
\TermRow{33}{Gewicht}{weight}{6}{1}{Grace and Young}{\S\,31, p.~28}
\vfill
\TermRow{34}{Glied einer Polare}{term of a polar}{25}{1}{Grace and Young}{\S\,45, p.~43}
\vfill
\TermRow{35}{Glied einer Ueberschiebung}{term of a transvectant}{40}{1}{Grace and Young}{\S\,49, p.~47}
\vfill
\TermRow{36}{Grad}{degree}{9}{1}{Grace and Young}{\S\,12, p.~9}
\vfill
\TermRow{37}{Grundform}{ground form}{129}{1}{Grace and Young}{\S\,58, p.~61}
\vfill
\TermRow{38}{harmonisch}{harmonic}{307}{1}{Grace and Young}{\S\,161, p.~192}
\vfill
\TermRow{39}{Hesse'sche Covariante}{Hessian covariant}{58}{1}{Grace and Young}{\S\,3, p.~3; \S\,20, p.~16}
\vfill
\TermRow{40}{homogen}{homogeneous}{6}{2}{Elliott}{art.~22, p.~32}
\vfill
\TermRow{41}{Identitätssatz}{identity theorem}{13}{1}{Grace and Young}{\S\,22, p.~19 (fundamental identities)}
\vfill
\TermRow{42}{Ikosaederform}{icosahedral form}{212}{4}{Klein}{part~I, ch.~II, \S\,13, p.~60}
\vfill
\TermRow{43}{Invariante}{invariant}{5}{1}{Grace and Young}{\S\,9, p.~7}
\clearpage\TermHeading
\vfill
\TermRow{44}{Invariante, schiefe}{skew invariant}{9}{2}{Elliott}{art.~95, p.~117}
\vfill
\TermRow{45}{Involution}{involution}{307}{1}{Grace and Young}{\S\,161, p.~192}
\vfill
\TermRow{46}{Irrationalität des Octaeders}{octahedral irrationality}{214}{4}{Klein}{part~I, ch.~IV, \S\,16, p.~122 (ikosahedral irrationality)}
\vfill
\TermRow{47}{isobar}{isobaric}{6}{2}{Elliott}{art.~26, p.~37}
\vfill
\TermRow{48}{kanonische Form}{canonical form}{307}{2}{Elliott}{art.~195, p.~260}
\vfill
\TermRow{49}{Klammerfactor}{bracket factor}{6}{1}{Grace and Young}{\S\,17, p.~14 (factors of the type \((\alpha\beta)\))}
\vfill
\TermRow{50}{lineare Transformation}{linear transformation}{3}{1}{Grace and Young}{\S\,5, p.~4}
\vfill
\TermRow{51}{mehrfache Wurzel}{multiple root}{209}{5}{Burnside and Panton}{art.~17, p.~25}
\vfill
\TermRow{52}{Minor}{minor}{353}{7}{Scott}{\S\,1, p.~28}
\vfill
\TermRow{53}{Modul der Transformation}{modulus of the transformation}{201}{2}{Elliott}{art.~4, p.~5}
\vfill
\TermRow{54}{Modul eines relativ vollständigen Systemes}{modulus of a relatively complete system}{227}{1}{Grace and Young}{\S\,100, p.~109}
\vfill
\TermRow{55}{Modulargleichung}{modular equation}{318}{8}{Cayley}{ch.~VIII, arts.~274–281, pp.~195–200}
\vfill
\TermRow{56}{Multiplicatorgleichung}{multiplier equation}{319}{4}{Klein}{part~II, ch.~I, \S\,3, p.~161}
\vfill
\TermRow{57}{Normalform}{normal form}{198}{2}{Elliott}{art.~195, p.~260 (canonical form)}
\vfill
\TermRow{58}{normirt}{normalized}{103}{1}{Grace and Young}{\S\,15, p.~12 (the numerical factor of the polar)}
\vfill
\TermRow{59}{Octaederform}{octahedral form}{210}{4}{Klein}{part~I, ch.~II, \S\,12, p.~58}
\clearpage\TermHeading
\vfill
\TermRow{60}{Omegaprocess}{Omega process}{22}{1}{Grace and Young}{\S\S\,26–27, pp.~23–24 (operator \(\Omega\))}
\vfill
\TermRow{61}{Ordnung}{order}{54}{1}{Grace and Young}{\S\,4, p.~3; \S\,12, p.~9}
\vfill
\TermRow{62}{partielle Differentialgleichung}{partial differential equation}{119}{2}{Elliott}{art.~90, p.~112 (annihilators)}
\vfill
\TermRow{63}{Polare}{polar}{17}{1}{Grace and Young}{\S\,15, p.~12}
\vfill
\TermRow{64}{Polare, gemischte}{mixed polar}{32}{1}{Grace and Young}{\S\,282, p.~357 (polarizing with several sets of variables)}
\vfill
\TermRow{65}{Polarenbildung, Polarenprocess}{polarization}{17}{1}{Grace and Young}{\S\,43, p.~41 (polars)}
\vfill
\TermRow{66}{Product, symbolisches}{symbolic product}{6}{1}{Grace and Young}{\S\,18, p.~14}
\vfill
\TermRow{67}{Productsatz}{product theorem}{12}{1}{Grace and Young}{\S\,22, pp.~19–20 (squared identity)}
\vfill
\TermRow{68}{quadratische Form}{quadratic form}{136}{1}{Grace and Young}{\S\,85, p.~86}
\vfill
\TermRow{69}{Reciprocitätssatz}{law of reciprocity}{97}{2}{Elliott}{art.~131, p.~160}
\vfill
\TermRow{70}{Reducent}{reducent}{168}{1}{Grace and Young}{\S\,97, p.~103 (reducibility)}
\vfill
\TermRow{71}{reducibel}{reducible}{168}{1}{Grace and Young}{\S\,83, p.~85}
\vfill
\TermRow{72}{Reihe von Veränderlichen}{set of variables}{32}{1}{Grace and Young}{\S\,38, p.~36}
\vfill
\TermRow{73}{Reihenentwicklung}{series expansion}{82}{1}{Grace and Young}{\S\,52, p.~53 (Gordan's series)}
\vfill
\TermRow{74}{relativ vollständiges System}{relatively complete system}{227}{1}{Grace and Young}{\S\,100, p.~109}
\vfill
\TermRow{75}{Resolvente}{resolvent}{189}{4}{Klein}{part~I, ch.~IV, \S\,3, p.~93}
\clearpage\TermHeading
\vfill
\TermRow{76}{Resultante}{resultant}{7}{5}{Burnside and Panton}{art.~140, p.~318}
\vfill
\TermRow{77}{Schwesterform}{associated form}{357}{1}{Grace and Young}{\S\,131, p.~148}
\vfill
\TermRow{78}{simultane Covariante}{simultaneous covariant}{7}{1}{Grace and Young}{\S\,41, p.~40}
\vfill
\TermRow{79}{simultanes System}{simultaneous system}{138}{1}{Grace and Young}{ch.~VII, \S\,135, p.~158}
\vfill
\TermRow{80}{Symbolik, symbolische Darstellung}{symbolic representation}{1}{1}{Grace and Young}{\S\,13, p.~9}
\vfill
\TermRow{81}{ternäre Form}{ternary form}{105}{1}{Grace and Young}{\S\,4, p.~3}
\vfill
\TermRow{82}{Tetraederform}{tetrahedral form}{210}{4}{Klein}{part~I, ch.~II, \S\,11, p.~55}
\vfill
\TermRow{83}{typische Darstellung}{typical representation}{253}{1}{Grace and Young}{\S\,129, p.~145}
\vfill
\TermRow{84}{Ueberschiebung}{transvectant}{33}{1}{Grace and Young}{\S\,48, p.~46}
\vfill
\TermRow{85}{Ueberschiebung von Systemen}{transvection of systems}{221}{1}{Grace and Young}{\S\,98, p.~107}
\vfill
\TermRow{86}{Umkehrung der Reihe}{inversion of the series}{89}{1}{Grace and Young}{\S\,57, p.~59}
\vfill
\TermRow{87}{unsymbolisch}{non-symbolic}{3}{1}{Grace and Young}{\S\,13, pp.~9–10}
\vfill
\TermRow{88}{vollständiges Quadrat}{perfect square}{196}{2}{Elliott}{art.~214, p.~283}
\vfill
\TermRow{89}{vollständiges System, volles System}{complete system}{224}{1}{Grace and Young}{\S\,83, p.~85}
\vfill
\TermRow{90}{zerfallendes Glied}{decomposable term}{322}{1}{Grace and Young}{\S\,83, p.~85 (reducible)}
\vfill
\vfill\clearpage
\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{References for the glossary}
\noindent The numbers after each reference lead back to the entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize Entries\enspace #3\strut}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{John Hilton Grace and Alfred Young, The Algebra of Invariants, Cambridge University Press, 1903.\enspace\href{https://archive.org/details/algebraofinvaria00graciala}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2},\hskip.5em plus.15em\relax \Go{g-3}{3},\hskip.5em plus.15em\relax \Go{g-4}{4},\hskip.5em plus.15em\relax \Go{g-5}{5},\hskip.5em plus.15em\relax \Go{g-7}{7},\hskip.5em plus.15em\relax \Go{g-8}{8},\hskip.5em plus.15em\relax \Go{g-9}{9},\hskip.5em plus.15em\relax \Go{g-11}{11},\hskip.5em plus.15em\relax \Go{g-12}{12},\hskip.5em plus.15em\relax \Go{g-13}{13},\hskip.5em plus.15em\relax \Go{g-14}{14},\hskip.5em plus.15em\relax \Go{g-15}{15},\hskip.5em plus.15em\relax \Go{g-16}{16},\hskip.5em plus.15em\relax \Go{g-18}{18},\hskip.5em plus.15em\relax \Go{g-19}{19},\hskip.5em plus.15em\relax \Go{g-20}{20},\hskip.5em plus.15em\relax \Go{g-22}{22},\hskip.5em plus.15em\relax \Go{g-24}{24},\hskip.5em plus.15em\relax \Go{g-25}{25},\hskip.5em plus.15em\relax \Go{g-27}{27},\hskip.5em plus.15em\relax \Go{g-28}{28},\hskip.5em plus.15em\relax \Go{g-29}{29},\hskip.5em plus.15em\relax \Go{g-30}{30},\hskip.5em plus.15em\relax \Go{g-32}{32},\hskip.5em plus.15em\relax \Go{g-33}{33},\hskip.5em plus.15em\relax \Go{g-34}{34},\hskip.5em plus.15em\relax \Go{g-35}{35},\hskip.5em plus.15em\relax \Go{g-36}{36},\hskip.5em plus.15em\relax \Go{g-37}{37},\hskip.5em plus.15em\relax \Go{g-38}{38},\hskip.5em plus.15em\relax \Go{g-39}{39},\hskip.5em plus.15em\relax \Go{g-41}{41},\hskip.5em plus.15em\relax \Go{g-43}{43},\hskip.5em plus.15em\relax \Go{g-45}{45},\hskip.5em plus.15em\relax \Go{g-49}{49},\hskip.5em plus.15em\relax \Go{g-50}{50},\hskip.5em plus.15em\relax \Go{g-54}{54},\hskip.5em plus.15em\relax \Go{g-58}{58},\hskip.5em plus.15em\relax \Go{g-60}{60},\hskip.5em plus.15em\relax \Go{g-61}{61},\hskip.5em plus.15em\relax \Go{g-63}{63},\hskip.5em plus.15em\relax \Go{g-64}{64},\hskip.5em plus.15em\relax \Go{g-65}{65},\hskip.5em plus.15em\relax \Go{g-66}{66},\hskip.5em plus.15em\relax \Go{g-67}{67},\hskip.5em plus.15em\relax \Go{g-68}{68},\hskip.5em plus.15em\relax \Go{g-70}{70},\hskip.5em plus.15em\relax \Go{g-71}{71},\hskip.5em plus.15em\relax \Go{g-72}{72},\hskip.5em plus.15em\relax \Go{g-73}{73},\hskip.5em plus.15em\relax \Go{g-74}{74},\hskip.5em plus.15em\relax \Go{g-77}{77},\hskip.5em plus.15em\relax \Go{g-78}{78},\hskip.5em plus.15em\relax \Go{g-79}{79},\hskip.5em plus.15em\relax \Go{g-80}{80},\hskip.5em plus.15em\relax \Go{g-81}{81},\hskip.5em plus.15em\relax \Go{g-83}{83},\hskip.5em plus.15em\relax \Go{g-84}{84},\hskip.5em plus.15em\relax \Go{g-85}{85},\hskip.5em plus.15em\relax \Go{g-86}{86},\hskip.5em plus.15em\relax \Go{g-87}{87},\hskip.5em plus.15em\relax \Go{g-89}{89},\hskip.5em plus.15em\relax \Go{g-90}{90}}
\GRef{2}{Edwin Bailey Elliott, An Introduction to the Algebra of Quantics, Clarendon Press, Oxford, 1895.\enspace\href{https://archive.org/details/introductiontoal00elliuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1},\hskip.5em plus.15em\relax \Go{g-6}{6},\hskip.5em plus.15em\relax \Go{g-26}{26},\hskip.5em plus.15em\relax \Go{g-40}{40},\hskip.5em plus.15em\relax \Go{g-44}{44},\hskip.5em plus.15em\relax \Go{g-47}{47},\hskip.5em plus.15em\relax \Go{g-48}{48},\hskip.5em plus.15em\relax \Go{g-53}{53},\hskip.5em plus.15em\relax \Go{g-57}{57},\hskip.5em plus.15em\relax \Go{g-62}{62},\hskip.5em plus.15em\relax \Go{g-69}{69},\hskip.5em plus.15em\relax \Go{g-88}{88}}
\GRef{3}{George Salmon, Lessons Introductory to the Modern Higher Algebra, fourth edition, Hodges, Figgis and Co., Dublin, 1885.\enspace\href{https://archive.org/details/salmonalgebra00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-23}{23}}
\GRef{4}{Felix Klein, Lectures on the Ikosahedron and the Solution of Equations of the Fifth Degree, translated by George Gavin Morrice, Trübner and Co., London, 1888.\enspace\href{https://archive.org/details/cu31924059413439}{\sffamily\footnotesize [Online]}}{\Go{g-42}{42},\hskip.5em plus.15em\relax \Go{g-46}{46},\hskip.5em plus.15em\relax \Go{g-56}{56},\hskip.5em plus.15em\relax \Go{g-59}{59},\hskip.5em plus.15em\relax \Go{g-75}{75},\hskip.5em plus.15em\relax \Go{g-82}{82}}
\GRef{5}{William Snow Burnside and Arthur William Panton, The Theory of Equations, with an Introduction to the Theory of Binary Algebraic Forms, second edition, Dublin University Press Series, 1886.\enspace\href{https://archive.org/details/theoryofequat2ed00burnuoft}{\sffamily\footnotesize [Online]}}{\Go{g-17}{17},\hskip.5em plus.15em\relax \Go{g-51}{51},\hskip.5em plus.15em\relax \Go{g-76}{76}}
\GRef{6}{Maxime Bôcher, Introduction to Higher Algebra, prepared with the co-operation of E.~P.~R. Duval, Macmillan, New York, 1907 (page numbers of the printing of 1915).\enspace\href{https://archive.org/details/introductiontohi00bc}{\sffamily\footnotesize [Online]}}{\Go{g-10}{10},\hskip.5em plus.15em\relax \Go{g-31}{31}}
\GRef{7}{Robert Forsyth Scott, The Theory of Determinants and their Applications, second edition, revised by G.~B. Mathews, Cambridge University Press, 1904.\enspace\href{https://archive.org/details/theoryofdetermin00scotuoft}{\sffamily\footnotesize [Online]}}{\Go{g-52}{52}}
\GRef{8}{Arthur Cayley, An Elementary Treatise on Elliptic Functions, second edition, George Bell and Sons, London, 1895.\enspace\href{https://archive.org/details/anelementarytre00caylgoog}{\sffamily\footnotesize [Online]}}{\Go{g-21}{21},\hskip.5em plus.15em\relax \Go{g-55}{55}}
\clearpage
\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent The signs below have the meanings given at the places named. The two links beside each open the printed page in the German and in the English text.
\newcommand{\UseSymbol}[3]{\par\addvspace{7pt}\noindent\begin{minipage}{\linewidth}
\raggedright\noindent{\color{Ink}\large #2}\hfill{\sffamily\small\Go{de-f-#1}{German #1}\quad\Go{en-f-#1}{English #1}}\par\smallskip
#3\par\vskip 6pt\Rule\end{minipage}\par}

\UseSymbol{1}{\(f=a_x^n=(a_1x_1+a_2x_2)^n\)}{A binary form of order \(n\) in symbols. The letters \(a_1,a_2\) have a meaning only in products of \(n\) factors; \(a_1^{n-k}a_2^k\) stands for the coefficient \(\bar a_k\).}
\UseSymbol{1}{\(\bar a_0,\ \bar a_1,\ \ldots\ \bar a_n\)}{The coefficients themselves, without the binomial numbers. The bar tells them from the symbols \(a_1,a_2\).}
\UseSymbol{2}{\(a_x^n=b_x^n=c_x^n\)}{Equivalent symbols of one and the same form. An expression of degree \(k\) in the coefficients needs \(k\) of them.}
\UseSymbol{6}{\((ab)=a_1b_2-a_2b_1\)}{A bracket factor, also called a factor of the second kind; \(a_x\) is a factor of the first kind.}
\UseSymbol{17}{\(f_y,\quad f_{y^k}=a_x^{n-k}a_y^k\)}{The first and the \(k\)-th polar of \(f\). The index gives the new variable and its exponent.}
\UseSymbol{22}{\(\Omega\)}{The Omega process, applied to a product with two sets of variables.}
\UseSymbol{33}{\((f,\varphi)^k\)}{The \(k\)-th transvectant of \(f\) and \(\varphi\). The exponent belongs to the process and is not a power; \((f,\varphi)\) is the first transvectant, the Jacobian.}
\UseSymbol{58}{\(H=(f,f)^2\)}{The Hessian of \(f\). For forms of the third and fourth orders it is called \(\Delta\).}
\UseSymbol{61}{\(\delta^k i\)}{The result of applying Aronhold's process \(k\) times to \(i\), divided by the factorial of \(k\).}
\UseSymbol{80}{\((\overline{rs})^k\)}{The \(k\)-th elementary covariant of a form with two sets of variables, written \(r_x^ms_y^n\).}
\UseSymbol{107}{\(\equiv0\ \mathrm{mod.}\ (ab)^{2\mu+2}\)}{Equal up to terms that have the bracket factor \((ab)^{2\mu+2}\).}
\UseSymbol{139}{\(A_{ff},\ A_{f\varphi}\)}{The second transvectants of quadratic forms with themselves and with one another. The indices name the forms.}
\UseSymbol{179}{\(i,\ j,\ \Delta,\ t\)}{The two invariants of a form \(f\) of the fourth order, its Hessian and the Jacobian of \(f\) and \(\Delta\).}
\UseSymbol{227}{\(\overline U\equiv F(A_i)\ \mathrm{mod.}\ G\)}{\(\overline U\) is an integral function of the forms \(A_i\), up to symbolic products that contain one of the bracket factors \(G\), the moduli of the system.}
\UseSymbol{232}{\((A^{(k)}),\ (B^{(k)})\)}{The systems from which the complete system of a form is built up step by step.}
\UseSymbol{247}{\(\alpha,\ \beta,\ \gamma,\ \delta\)}{The four linear covariants of the form of the fifth order. Greek letters are used as symbols of a second form elsewhere.}
\UseSymbol{270}{\(M\gtrless0\)}{\(M\) is different from zero. The print also has \(\lessgtr\).}
\UseSymbol{285}{\(l,\ m,\ n\)}{Three quadratic covariants of the form of the sixth order, on which its typical representation rests.}
\UseSymbol{302}{\(R_{\varphi,\psi},\ R_{lmn}\)}{The resultant of two forms, and the determinant of the coefficients of three quadratic forms.}
\UseSymbol{321}{\(\varphi,\ \Delta,\ Q,\ R=A_{\Delta\Delta}\)}{The system of a form \(\varphi\) of the third order.}
\UseSymbol{330}{\(\nabla,\ K\)}{For a second cubic form \(\varphi\) what \(\Delta\) and \(Q\) are for the first: \(\nabla=(\varphi,\varphi)^2\), \(K=(\varphi,\nabla)\). On \Go{de-f-335}{pp.~335} and \Go{de-f-353}{353} \(V\) is another letter, the name of a matrix.}
\UseSymbol{331}{\(J=(f,\varphi)^3,\ \Theta=(f,\varphi)^2,\ \vartheta=(f,\varphi)\)}{The three transvectants of two cubic forms.}
\UseSymbol{333}{\(p,\ \pi\)}{Two linear covariants of two cubic forms: \(\pi=(f,\nabla)^2\), \(p=(\varphi,\Delta)^2\).}
\UseSymbol{344}{\(U_{ik}\)}{The minors of the determinant for \(2\Omega^2\). Here \(\Omega\) is an invariant and not the process.}
\UseSymbol{357}{\(u_k\)}{The associated forms (Schwesterformen) of \(f\).}
\UseSymbol{359}{\(G_{2k}=(f,f)^{2k},\quad H_{2k}=(G_{2k},f)\)}{The covariants from which the associated forms are calculated.}
\Subhead{Signs of this edition}
\noindent The numbers of formulas stand at the left, also where the print has them at the right. Low and centred dots, letter-spaced words, italics and bold letters follow the print. One letter can have different meanings in different sections. Each sign above is given with the place where its meaning holds.
\clearpage
\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The German text keeps the readings of the print, and the English text its formulas. This list gives the misprints and slips of the pen that were found, with the reading that the context requires. The page number opens the German text. In the English text a translator's note explains most of them where they occur.\par\medskip
\newcommand{\Mis}[4]{\par\noindent\hangindent=2.6em\hangafter=1\makebox[2.6em][l]{\sffamily\Go{de-f-#1}{#1}}\ifstrempty{#2}{}{{\color{Ink}#2:\ }}#3\enspace\textcolor{Ochre}{\(\rightarrow\)}\enspace#4\par\vskip 1.8pt}
\begingroup\footnotesize\setlength\columnsep{20pt}\begin{multicols}{2}\raggedright\relpenalty=50\binoppenalty=100

\Mis{VIII}{no.~179}{$+x_2^2$}{$+x_2^4$}
\Mis{X}{no.~228}{\foreignlanguage{ngerman}{Ueberschiebnngen}}{\foreignlanguage{ngerman}{Ueberschiebungen}}
\Mis{XII}{no.~334}{$a_x^{n-k}(af)$}{$a_x^{n-k}(af)^k$}
\Mis{1}{(2), first coefficient}{$a_0$}{$\bar a_0$}
\Mis{2}{first display}{$b_3$; $c_2$}{$b_2^3$; $c_2^2$}
\Mis{3}{$\varphi(y)$, first line}{$2a_1$}{$2\bar a_1$}
\Mis{3}{(II), middle line}{$\bar a_0\xi_1y_1$}{$\bar a_0\xi_1\eta_1$}
\Mis{4}{}{$\bar A_2$}{$\bar A_k$}
\Mis{6}{exponent of $\Delta$}{$\mu+\nu+\varrho$}{$\mu+\nu+\varrho+\cdots$}
\Mis{6}{after the power of $\Delta$}{two points}{one point}
\Mis{8}{$\Pi$, second factor, last term}{$a_2b_2x_2$}{$a_2b_2x_2{}^2$}
\Mis{8}{$\Pi$, coefficient of $x_1x_2$, second term}{$-2a_1{}^2a^2b_1b_2{}^2$}{$-2a_1{}^2a_2b_1b_2{}^2$}
\Mis{8}{$\Pi$, coefficient of $x_2{}^2$, last term}{$a_1{}^2a_2b_1{}^2b_2$}{$a_2{}^3b_1{}^2b_2$}
\Mis{8}{$f$}{$a_0x^4$; $a_4$}{$a_0x_1{}^4$; $a_4x_2{}^4$}
\Mis{8}{$\Pi_1$, last term}{$a_2b_1{}^4$}{$a_2{}^4b_1{}^4$}
\Mis{14}{(1), second line}{$(\alpha d)(bc)$}{$(ad)(bc)$}
\Mis{14}{(1), second line, left-hand side}{$G_\mu-G_\lambda$}{$G_\lambda-G_\mu$}
\Mis{16}{$-G_2'$, last factor}{$a_x^2$}{$\alpha_x^2$}
\Mis{16}{right-hand sides for $2F(G_i)$ and $F(G_i)$}{sign}{$-$}
\Mis{17}{variations of $n$ elements}{\foreignlanguage{ngerman}{$k^{\mathrm{ten}}$ Klasse}}{\foreignlanguage{ngerman}{$\mu^{\mathrm{ten}}$ Klasse}}
\Mis{17}{}{$a_x^{n-\mu}a_\mu^y$}{$a_x^{n-\mu}a_y^\mu$}
\Mis{17}{next display, left-hand side}{$f_{y^{n-\mu}}$}{$f_{y^\mu}$}
\Mis{17}{next display, before the sum}{$\binom{n}{\mu}\mu!\cdot\sum$}{$\frac{1}{\binom{n}{\mu}\mu!}\sum$}
\Mis{19}{(8), factor}{$\frac{(m-k)!}{k!}$}{$\frac{(n-k)!}{n!}$}
\Mis{19}{derivative after (3)}{$\frac{\partial f}{\partial x_2}$}{$\frac{\partial f}{\partial x_1}$}
\Mis{20}{last term of the expansion}{$+a_y^n$}{$+\lambda^na_y^n$}
\Mis{20}{first theorem}{closing quotation mark missing}{\foreignlanguage{ngerman}{it belongs after \textit{dividirt.}}}
\Mis{21}{}{$\varkappa$}{$k$}
\Mis{21}{$\frac{\partial U}{\partial x_2}$}{$a_ya_2$}{$a_y^\lambda a_2$}
\Mis{22}{mixed derivatives of $U$}{without the factor $\lambda$}{$(n-\lambda)\lambda\ldots$}
\Mis{22}{mixed derivatives (also p.~23)}{$\partial P$}{$\partial^2P$}
\Mis{23}{$\Omega^2(P)$}{$\frac{1}{m-1\cdot n-1}$; $\partial\Omega(P)$}{$\frac{1}{(m-1)\cdot(n-1)}$; $\partial^2\Omega(P)$}
\Mis{23}{before the sum}{$(n+1)\sum$}{$\sum$}
\Mis{23}{$(n+1)P$, first term}{$a_x^mb_y+$}{$a_x^mb_y^n+$}
\Mis{23}{difference in the braces}{$P-\sum$}{$P-\frac{1}{n+1}\sum$}
\Mis{24}{(I)}{$\frac{C}{k!\binom{\lambda}{k}}$}{$\frac{1}{k!\binom{\lambda}{k}}$}
\Mis{24}{the three rows}{\foreignlanguage{ngerman}{durch $a_x$, $b_x$, $c_x$}}{\foreignlanguage{ngerman}{durch $a_y$, $b_y$, $c_y$}}
\Mis{24}{last elements of rows 2 and 3}{$r_{\sigma y}$; $r_{\tau y}$}{$r_{\varrho+\sigma,\,y}$; $r_{\varrho+\sigma+\tau,\,y}$}
\Mis{25}{second expansion, from the second term on}{$a$}{$b$}
\Mis{25}{last term}{$b_x^m$}{$b_x^n$}
\Mis{25}{$G_1$}{$b_y^{n-k-1}$}{$b_x^{n-k+1}b_y^{k-1}$}
\Mis{25}{}{$F_{yk}$}{$F_{y^k}$}
\Mis{26}{number of factors}{$\varrho$}{$k$}
\Mis{27}{last term, index of $K$}{$y^{k-1}$}{$y^{k-2}$}
\Mis{28}{$F_{y^2}$, first line, last term}{$a_y^2b_ya_x^2b_x^2$}{$a_yb_ya_x^2b_x^2$}
\Mis{28}{second line, second term (also in $\Phi_y$)}{sign $+$}{sign $-$}
\Mis{29}{right-hand side}{$F_{y^2}-\frac{2}{5}(xy)\Phi_y$}{$F_{y^2}-\frac{1}{5}(ab)^2(xy)^2a_xb_x$}
\Mis{29}{last term of the first display}{$b_x^4$}{$b_y^4$}
\Mis{29}{$G_4-G_2$ (also p.~30)}{$b_y^3a_x^5b_x$; $a_yb_y^2a_x^2b_x$}{$b_y^3a_x^5$; $a_yb_y^2a_x^4b_x$}
\Mis{30}{parenthesis after $-15$, second term}{$b_x$}{$b_x^3$}
\Mis{30}{third power}{exponent $n$}{exponent $p$}
\Mis{30}{last binomial coefficient}{$i_k$}{$i_\tau$}
\Mis{31}{square, middle term}{$\lambda b_x^2b_y$}{$\lambda b_xb_y$}
\Mis{31}{third polar, in the braces}{$a_x^2a_x$; $c_x$}{$a_xa_y^2$; $c_y$}
\Mis{31}{third polar and list of products}{one term missing}{$\binom{1}{1}\binom{2}{0}\binom{3}{2}$}
\Mis{31}{last factor of the denominator of $\Phi$}{$1-x^\varrho z$}{$1-x^pz$}
\Mis{34}{}{$\binom{n}{m}$}{$\binom{n}{k}$}
\Mis{34}{last denominator}{$s_{k_1x}$}{$s_{l_1x}$}
\Mis{34}{symbolic product}{$b_x^k$}{$b_x^{n-k}$}
\Mis{36}{}{$r_i$,}{$\bar r_i$,}
\Mis{36}{third terms}{$r_2^{k-2}\cdot r_2^2$; $s_2^{k-2}\cdot s_2^2$}{$r_1^{k-2}\cdot r_2^2$; $s_1^{k-2}\cdot s_2^2$}
\Mis{36}{}{in (I)}{in (II)}
\Mis{37}{two displays}{$\bar a_3x_3$}{$\bar a_3x_2$}
\Mis{37}{}{$b_1^2,\ b_2$}{$b_1^2b_2$}
\Mis{38}{(3), last sign in the parenthesis}{$+\bar a_3\bar b_0$}{$-\bar a_3\bar b_0$}
\Mis{38}{$(ab)^3$, last term}{$\bar a_3a_0$}{$\bar a_3\bar a_0$}
\Mis{38}{$\Delta_2\Delta_x$}{$\Delta_1$; $2\bar a_2x_2$}{$\bar\Delta_1$; $2\bar a_2x_1x_2$}
\Mis{38}{$\bar\Delta_2$}{$a_2^2$}{$\bar a_2^2$}
\Mis{39}{(6)}{$6a_0a_1a_2a_3$ etc.}{$6\bar a_0\bar a_1\bar a_2\bar a_3$ etc.}
\Mis{41}{$i$}{square of the sum, divided by $4!$}{sum of the three squares, divided by 12}
\Mis{42}{$L_s$, last factor (also p.~43)}{$(b\beta)^{\nu_4}$}{$(b\alpha)^{\nu_4}$}
\Mis{42}{$F_{y^k}$; $\Phi_{y^k}$ (p.~43)}{without divisor}{divided by $\binom{m+n}{k}$; by $\binom{\mu+\nu}{k}$}
\Mis{43}{$\Phi_{y^k}$, second term}{$\beta_y$}{$\beta_y^{k-1}$}
\Mis{43}{exponents of $\alpha_x$, $\beta_x$}{$\mu-(\nu_1+\nu_3)$; $\nu-(\nu_2+\nu_4)$}{$\mu-(\nu_1+\nu_4)$; $\nu-(\nu_2+\nu_3)$}
\Mis{44}{first display}{$a_x(ab)$}{$-\alpha_x(ab)$}
\Mis{45}{$A_i$ and the choice of factors}{$n-\mu$}{$n-2\mu$}
\Mis{45}{last expression}{$G_i(aa_1)b_x$}{$-G_i(aa_1)b_x$}
\Mis{47}{}{\foreignlanguage{ngerman}{links in den Differenzen}}{\foreignlanguage{ngerman}{rechts in den Differenzen}}
\Mis{47}{(I)}{one factor $(ab)^{\varepsilon_1}(\alpha\beta)^{\varepsilon_2}$ before the sum}{see the note in the English text}
\Mis{49}{last term, twice}{$+\frac{2}{5}(\beta_x^4\ldots$}{see the notes in the English text}
\Mis{51}{first determinant, last element}{$x_2^2$}{$x_1^2$}
\Mis{51}{$2(f,\varphi)$, last row}{$x_2^2,+2x_1x_2,x_1^2$}{$x_1^2,+2x_1x_2,x_2^2$}
\Mis{52}{last rows of the factors, twice}{$x_1^2,-x_1x_2,x_2^2$; $x_2^2,2x_1x_2,x_1^2$}{$x_2^2,-x_1x_2,x_1^2$; $x_1^2,2x_1x_2,x_2^2$}
\Mis{52}{}{Nr.~45, III}{Nr.~35, III}
\Mis{54}{(I), (II), last rows}{$x_1{}^2,-x_1x_2,x_2{}^2,0$; $x_2{}^2,+2x_1x_2,x_1{}^2,0$}{$x_2{}^2,-x_1x_2,x_1{}^2,0$; $x_1{}^2,+2x_1x_2,x_2{}^2,0$}
\Mis{55}{left-hand side}{$G_1-G_2$}{$G_0-G_1$}
\Mis{57}{factor before (1)}{$r_x^{n-1}$}{$r_x^{p-1}$}
\Mis{57}{product theorem}{$(ar)_x^2$}{$(ar)^2$}
\Mis{57}{value to be substituted}{$(\alpha a)(ar)\alpha_xr_x$}{$(a\alpha)(ar)\alpha_xr_x$}
\Mis{57}{$((f,\varphi),\psi)$, last term in the braces}{$(ar)^2\alpha_x^{m-2}$}{$(\alpha r)^2\alpha_x^{n-2}$}
\Mis{58}{$H$}{$a_1\bar a_2$}{$\bar a_1\bar a_2$}
\Mis{59}{exponent of the power}{$n$}{$m$}
\Mis{59}{second line, first term}{$a_x{}^2b_x{}^2$}{$a_x{}^2b_y{}^2$}
\Mis{59}{}{$b_x^{n-2}$}{$b_x^{m-2}$}
\Mis{59}{(5), last factor}{$\psi_y$}{$\psi_y{}^2$}
\Mis{60}{note}{$\varphi_{yk}$}{$\varphi_{y^k}$}
\Mis{60}{$\varphi$, first and third term}{$\bar\alpha_0x^n$; $\bar\alpha_2x_1^{n-2}x_2$}{$\bar\alpha_0x_1^n$; $\bar\alpha_2x_1^{n-2}x_2{}^2$}
\Mis{61}{}{$\delta_i^k$}{$\delta^ki$}
\Mis{62}{$k$-th polar}{$\bar a_j$ as increments}{$\bar\alpha_j$}
\Mis{62}{rule for $\delta^ki$}{sum}{sum divided by $k$}
\Mis{62}{}{$(f,\,f)^2$}{$\frac{1}{2}(f,f)^2$}
\Mis{62}{coefficient of $\lambda$, last term}{$a_2\alpha_0$}{$\bar a_2\bar\alpha_0$}
\Mis{63}{also in the coefficient of $\lambda^2$}{$(\varphi,\varphi)^2$}{$\frac{1}{2}(\varphi,\varphi)^2$}
\Mis{63}{$j$}{$-a_2^3$}{$-\bar a_2^3$}
\Mis{63}{third polar, last expression}{without a factor}{factor $\frac{1}{6}$}
\Mis{64}{$J$}{two normalizations}{see the note in the English text}
\Mis{64}{$J$, coefficient of $\lambda$, first term}{$\{(\bar a_0\bar\alpha_2\bar a_4)$}{$\{(\bar\alpha_0\bar a_2\bar a_4)$}
\Mis{64}{(1)}{$\bar a_4)\}$}{$\bar a_4\}$}
\Mis{64}{third row; right of the brace}{$4c_1$; $r_i$}{$4\bar c_1$; $\bar r_i$}
\Mis{65}{$\bar j$ is linear in}{$\bar\alpha_i$}{$\bar a_i$}
\Mis{65}{$\delta j$}{$\varphi))^4$}{$\varphi)^4$}
\Mis{65}{$\delta j$, middle transvectant}{without a factor}{factor 3}
\Mis{65}{$\delta^2j$}{$=((\varphi,\varphi)^2,f)^4$}{$=3((\varphi,\varphi)^2,f)^4$}
\Mis{66}{third sum, last product}{$(\alpha\beta)^2(\alpha a)^2(\beta b)^2$}{$(\alpha\beta)^2(\alpha a)^2(\beta a)^2$}
\Mis{66}{double sum over the indices}{$=2\sum$}{$=\sum$}
\Mis{66}{$\delta^2j$, last transvectant}{without a factor}{factor 3}
\Mis{66}{$\delta^3j$}{$\frac{1}{3\cdot2}\sum$; $\gamma_x^4)$}{$\sum$; $\gamma_x^4)^4$}
\Mis{66}{$J$, last term}{without $\lambda^3$}{factor $\lambda^3$}
\Mis{66}{$\delta^\varrho i$}{indices $1,2,3\ldots\varrho$}{independent summation indices}
\Mis{67}{mixed derivative after $\bar a_0,\bar a_2$}{factor $\bar\alpha_1\bar\alpha_2$}{factor $\bar\alpha_0\bar\alpha_2$}
\Mis{67}{$\delta\{\delta i\}$, inner sum}{$\frac{\partial\bar\alpha_i}{\partial\bar a_k}\bar\alpha_k$}{$\frac{\partial\bar\alpha_k}{\partial\bar a_\sigma}\bar\alpha_\sigma$}
\Mis{67}{}{$\delta\alpha_i$}{$\delta\bar\alpha_i$}
\Mis{67}{the three sums}{$\partial i$; upper limit $u$}{$\partial^2i$, $\partial^3i$, $\partial^{k-1}i$; $n$}
\Mis{68}{(2)}{$=(f,Q)^2$}{$=2(f,Q)^2$}
\Mis{68}{(3), last term}{$+(Q,\Delta)$}{$+((f,\Delta),\Delta)$}
\Mis{68}{(4)}{$2(\Delta,(f,Q)^2)$}{$4(\Delta,(f,Q)^2)^2$}
\Mis{69}{}{$\partial Q$; $\delta\bar Q_k$}{$\partial^2Q$; $\delta\bar Q_i$}
\Mis{70}{Euler's identity}{$a_i$}{$\bar a_i$}
\Mis{70}{}{$f+\lambda\varphi$ und $f$}{$f+\lambda\varphi$ und $\varphi$}
\Mis{72}{sum for $P$}{$\binom{n}{1}$; $x_x^{n-k}$; $y_x^{n-i}$}{$\binom{n}{i}$; $x_1^{n-i}$; $y_1^{n-k}$}
\Mis{72}{last line}{$(ab)(ac)(bc)\cdot(xy)(xy)(yz)$}{$2(ab)(ac)(bc)\cdot(xy)(xz)(yz)$}
\Mis{73}{last factor of the determinant}{$^{(n)}$}{$^{(p)}$}
\Mis{75}{sum in $\delta^ki$}{$\partial i$}{$\partial^{k-1}i$}
\Mis{75}{next display}{$\partial i$}{$\partial^{k-2}i$}
\Mis{75}{(II)}{$\delta i^k$}{$\delta^ki$}
\Mis{75}{last line; $\delta^3\varphi$ on p.~76}{$\delta^2M$}{$\delta(\delta M)$}
\Mis{76}{}{$H$}{$M$}
\Mis{76}{}{$\partial i=0$}{$\delta i=0$}
\Mis{77}{denominator with $\lambda_2$}{$\lambda_2\bar\alpha_2$}{$\lambda_2\bar\alpha_1$}
\Mis{78}{$A$, $B$}{$\frac{1}{\varrho}$}{$\frac{1}{\varrho+1}$}
\Mis{79}{terms of the general function}{$(n+1)$}{$(m+1)$}
\Mis{79}{third factor}{$s_1^{(2)n-\lambda}$}{$s_1^{(3)n-\lambda}$}
\Mis{80}{}{$k=l=0$}{$h=l=0$}
\Mis{80}{}{\foreignlanguage{ngerman}{die $n$ Formen}}{\foreignlanguage{ngerman}{die $n+1$ Formen}}
\Mis{81}{}{$r=k=0$}{$h=k=0$}
\Mis{83}{(2), second term}{$\frac{\partial\varphi}{\partial y_2}\frac{\partial\psi}{\partial x_1}+\frac{\partial\psi}{\partial y_1}$}{$\frac{\partial\varphi}{\partial y_1}\frac{\partial\psi}{\partial x_2}+\frac{\partial\psi}{\partial y_1}$}
\Mis{84}{orders $\varrho$, $\sigma$}{$m-\lambda$, $n-\lambda$}{$m-k$, $n-k$}
\Mis{85}{(V)}{$\sum_{\lambda+1,\,k}$}{$\sum C_{\lambda+1,\,k}$}
\Mis{85}{third line}{$C_{\lambda-3,\,k}$}{$C_{k-3,\,k}$}
\Mis{86}{(VIII)}{$r_y^ms_y^n$}{$r_x^ms_y^n$}
\Mis{87}{}{$s_y^m$}{$s_y^n$}
\Mis{87}{second factor}{$m-k+1$}{$m-k-1$}
\Mis{90}{}{aus (2); 0 bis $k$}{aus (3); 0 bis $k-1$}
\Mis{90}{first equation}{$m\cdot n$}{$-m\cdot n$}
\Mis{91}{second term}{$(ab)^3a_xb_x$}{$[(ab)^2(ba)a_xb_x]_{y^2}$}
\Mis{92}{sum}{$(\overline{ab})_{y^{3-k}}$}{$(\overline{ab})^k_{y^{3-k}}$}
\Mis{94}{}{$\mu>\varkappa$}{$\mu\geqq\varkappa$}
\Mis{95}{three times}{$k$}{$\varkappa$}
\Mis{95}{$P_4$, in the braces}{$c_x(ab)$}{$(bc)a_x$}
\Mis{96}{$P_{10}$}{$P_{11}$}{$P_8$; see the note in the English text}
\Mis{97}{$P_{13}$, last expression}{$(i,f)$}{$(i,f)^2$}
\Mis{97}{half-sum for $P_{13}$}{sign $+$ of the last expression}{sign $-$}
\Mis{97}{the six covariants}{$f\cdot i.$}{$f\cdot i,$}
\Mis{97}{theorem}{closing quotation mark missing}{it belongs at the end of the theorem}
\Mis{98}{}{$\mu!$}{$m!$}
\Mis{98}{third root}{$\alpha^{(3)}-$}{$\alpha^{(3)}=$}
\Mis{100}{index of the polar}{$_{y2}$}{$_{y^2}$}
\Mis{100}{}{$p_x^2\alpha_x$}{$p_x^2\alpha_{1x}$}
\Mis{101}{coefficient of the second term (also in the next display)}{$\frac{1}{2}$}{$\frac{1}{3}$}
\Mis{101}{exponents of the linear factors}{$\alpha_{ix}^{\lambda_1}\alpha_{kx}^{\lambda_2}\alpha_{\mu x}^{\lambda_3}$}{$\alpha_{ix}^{\nu_1}\alpha_{kx}^{\nu_2}\alpha_{\mu x}^{\nu_3}$}
\Mis{103}{}{$b^{n-\mu}$}{$b_x^{n-\mu}$}
\Mis{104}{first line}{$b_y\alpha_{1y}$}{$b_y^\mu\alpha_{1y}$}
\Mis{104}{$N_1$}{$(a\alpha)^{k-1}$; $\alpha_y$}{$(a\alpha_1)^{k-1}$; $\alpha_{1y}$}
\Mis{104}{series; replacement; (1)}{$a_{1x}$; $n-k+3$; $n-k$}{$\alpha_{1x}$; $n-k+2$; $n-k+2$}
\Mis{104}{(1), (2)}{signs and letters}{see the notes in the English text}
\Mis{106}{starting product for (II)}{$a_y^{n-2\mu+1}$}{$a_y^{2\mu+1}a_x^\lambda$}
\Mis{106}{left-hand side of the congruence (p.~107)}{$(ac)^{2\mu+\lambda+1}$}{$(ac)^{2\mu+1}a_x^\lambda$}
\Mis{107}{after $\equiv$}{0 missing}{0}
\Mis{107}{exponent of $b_x$ in $P$}{$2\mu-1-\varrho$}{$2\mu+1-\varrho$}
\Mis{108}{(3)}{$\lambda\alpha^2$}{$\lambda\alpha_x^2$}
\Mis{108}{}{$(a\alpha)^{n-1}\,a_x^2$; $(a\alpha)^{n-1}\alpha_x$}{$(a\alpha)^{n-2}\,a_x^2$; $(a\alpha)^{n-1}a_x$}
\Mis{109}{}{$\frac{c_1}{c_0}$; $\frac{c_2}{c_0}$}{$\frac{\bar c_1}{\bar c_0}$; $\frac{\bar c_2}{\bar c_0}$}
\Mis{109}{second numerator}{$\bigl(\frac{n-1}{3}\bigr)^2$}{$\binom{n-1}{3}^2$}
\Mis{109}{last transvectant}{$\sigma$}{6}
\Mis{110}{$F$, third term}{$y_1^{n-2}y_2$}{$y_1^{n-2}y_2^2$}
\Mis{111}{}{$\chi(a)$}{$\chi(\bar a)$}
\Mis{111}{}{$r_\xi t_\xi$}{$r_\xi,\ t_\xi$}
\Mis{111}{(1), last factor}{$s_\eta\ldots$}{$s_\eta^\nu\ldots$}
\Mis{111}{}{$\bar G_k=m^\varrho_{k,\xi}$}{$\bar G_k=\lambda_km^\varrho_{k,\xi}$}
\Mis{112}{(2a), second parenthesis}{$\nu_2n_\eta^{(2)}\cdots\nu_s$}{$\nu_2n_\eta^{(2)}+\cdots+\nu_s$}
\Mis{112}{}{$\varrho-1$ ersten Glieder}{$\varrho$ ersten Glieder}
\Mis{113}{}{$\varrho^2i\Omega$}{$i\Omega$}
\Mis{114}{}{$\varrho^2\cdot\Omega$}{$\Omega$}
\Mis{114}{}{$(pq)^2$; $(p\varrho)^\varrho$}{$(pq)^\varrho$; $(pq)^\varrho$}
\Mis{114}{$F$, linear expression}{without exponent}{exponent $n$}
\Mis{116}{(2), second term}{$+\varphi\cdot\Delta^{\varrho-1}$}{$+\varrho\cdot\Delta^{\varrho-1}$}
\Mis{117}{}{$\eta$ und $\tau$}{$\lambda$ und $\tau$}
\Mis{122}{}{\foreignlanguage{ngerman}{auf die rechte Seite}}{\foreignlanguage{ngerman}{auf die linke Seite}}
\Mis{122}{$A_1$}{$-2i$}{$-2mi$ for the $m$-th power}
\Mis{123}{sum of the terms}{$-2iA_2+2A_2$}{see the note in the English text}
\Mis{124}{coefficients; (IV), third row}{$a$ without a bar}{$\bar a$}
\Mis{124}{(IV)}{$n$}{$n_\lambda$}
\Mis{125}{(V)}{$n_s$}{$n_\lambda$}
\Mis{125}{first sum}{$\mu_i\nu_i$}{$\mu_in_i$}
\Mis{126}{three times}{(I)}{(II)}
\Mis{126}{$J$, last row, second derivative}{$\frac{\partial J}{\partial\eta_1}$}{$\frac{\partial J}{\partial\eta_2}$}
\Mis{127}{}{$\eta_2=0$}{$\eta_1=0$}
\Mis{127}{$\mu i$, second term}{$\frac{\partial i}{\partial a_1}$}{$\frac{\partial i}{\partial\bar a_1}$}
\Mis{128}{discriminant, last term}{$a_2^2$}{$\bar a_2^2$}
\Mis{128}{$p_x^3$}{bars missing; $+4(ab)^2(cb)$}{$\bar a$ throughout; $-4(ab)^2(cb)$}
\Mis{129}{(VI) and the first row below}{$(pa)$}{$(ap)$; see the notes in the English text}
\Mis{129}{(2)}{$=(pa)^n=0$}{$=(qa)^n=0$}
\Mis{130}{}{$(-1)^k$}{see the note in the English text}
\Mis{130}{}{$\varphi(\xi)$}{$\varphi(\xi_2,-\xi_1)$}
\Mis{134}{twice}{$P_y^\mu$}{$P_y^n$}
\Mis{137}{(I)}{$a_0x_1+a_1x_2$}{$\bar a_0x_1+\bar a_1x_2$}
\Mis{143}{product of the two equations, first term}{$a_x^2\alpha_x^2$}{$a_x^2\alpha_y^2$}
\Mis{145}{second row}{$\alpha_1$; $\alpha_2$}{$\bar\alpha_1$; $\bar\alpha_2$}
\Mis{146}{first line}{$\lambda_2s_x^3$}{$\lambda_2s_x^2$}
\Mis{146}{}{Nr.~126 (2)}{Nr.~127 (2)}
\Mis{152}{$f$, last term}{$a_2x_2^2$}{$\bar a_2x_2^2$}
\Mis{153}{minor, last row, first element}{$y_1{}^2$}{$y_2{}^2$}
\Mis{153}{}{$(=-b_1)$}{$(=b_1)$}
\Mis{154}{first determinant, last element}{$x_2{}^2-x_1x_2x_2{}^2$}{$x_2{}^2-x_1x_2x_1{}^2$}
\Mis{154}{border}{$x_1{}^2$, $-x_1x_2$, $x_2{}^2$}{$x_2{}^2$, $-x_1x_2$, $x_1{}^2$}
\Mis{156}{}{$\vartheta_1=(f_0,f_2)$}{$\vartheta_1=(f_2,f_0)$}
\Mis{157}{}{$\alpha_1=0$}{$\bar\alpha_1=0$}
\Mis{157}{}{$=\alpha_0\bar\alpha_2'$}{$=\bar\alpha_0\bar\alpha_2'$}
\Mis{158}{last row; last constant}{$-i\ 0\ i$; $-2c_3$}{$i\ 0\ i$; $-2c_2$}
\Mis{158}{}{$=i$}{$=-i$}
\Mis{160}{determinant, row 3, column 4}{$-1$}{0}
\Mis{160}{first four equations}{$A_{f_1f_1}$ etc.}{$\frac{1}{2}A_{f_1f_1}$ etc.}
\Mis{161}{middle term}{$-8x^3y^3$}{$-7x^3y^3$}
\Mis{162}{the parameter in (I)}{$C$}{$c$}
\Mis{162}{roots of the resolvent}{$\varphi_{ik}$}{$\varphi_{ik}^2$}
\Mis{166}{factored equation}{$(x^5$}{$(x_1^5$}
\Mis{166}{equation of the icosahedron}{$11\,x_1x_2$}{$11\,x_1^5x_2^5$}
\Mis{166}{(3), (4)}{numerical coefficients}{see the note in the English text}
\Mis{166}{equation in $z$; (5)}{cubic term missing}{see the note in the English text}
\Mis{167}{five equations for $\Theta$}{$f_{0y}$}{$\frac{1}{2}f_{0y}$; see the note in the English text}
\Mis{167}{$f$}{$3\bar a_1x_1x_2$; $c_x^5$}{$3\bar a_1x_1^2x_2$; $c_x^3$}
\Mis{169}{}{$\pi$}{$\Pi$}
\Mis{170}{first polar of}{$\Delta_x$}{$\Delta_x^2$}
\Mis{171}{}{$(aQ)^2\{a_xQ_y+Q_xa_y\}$}{$\frac{1}{2}(aQ)^2\{a_xQ_y+Q_xa_y\}$}
\Mis{172}{}{$(Q,Q')$}{$(QQ')$}
\Mis{174}{$f_1$}{$a_x^3$}{$a_x^2$}
\Mis{174}{after the interchange of $a$ and $b$}{$b_2a_1$}{$b_1a_2$}
\Mis{176}{}{Factor $\frac{1}{2}$}{$\sqrt[3]{\frac{1}{2}}$}
\Mis{177}{cubic form}{$3bx_1x_2^2$}{$3bx_1^2x_2$}
\Mis{177}{}{$\frac{1}{\mu_1}(x_1\mu_1-x_2\lambda_1)$}{$\frac{ac-b^2}{\mu_1\mu_2}(x_1\mu_1-x_2\lambda_1)$}
\Mis{180}{(1), right-hand side}{signs $+$}{signs $-$}
\Mis{181}{(2)}{$\frac{1}{2}j\cdot f$}{$-\frac{1}{2}j\cdot f$}
\Mis{183}{middle element}{$\frac{j}{6}f$}{$\frac{j}{3}f$}
\Mis{184}{(1)}{$(ab)_x^2$}{$(ab)^2$}
\Mis{184}{}{\foreignlanguage{ngerman}{$y_1$ durch $\Delta'$, $y_2$ durch $\Delta_2'$}}{\foreignlanguage{ngerman}{$y_1$ durch $\Delta_2'$, $y_2$ durch $-\Delta_1'$}}
\Mis{184}{}{$3(t,t')^2t_x^4t_x'^4$}{$3(tt')^2t_x^4t_x'^4$}
\Mis{185}{summand}{$(f,\Delta)^k_{y^{3-k+1}}(xy)^k$}{$(f,\Delta)^{k+1}_{y^{3-k+1}}(yx)^k$}
\Mis{185}{}{$3(t,t')^4$}{$3(tt')^4$}
\Mis{185}{(12)}{$(\Delta t)^4$; $(t,t)^4=0$}{$(\Delta,t)^4=0$}
\Mis{185}{}{habeu}{haben}
\Mis{186}{$(t,t)^6$}{$-\frac{1}{4}\big((i\Delta$; $\frac{1}{4}(j^2-\frac{i^3}{6})$}{$+\frac{1}{4}((i\Delta$; $\frac{1}{4}(\frac{i^3}{6}-j^2)$}
\Mis{187}{(4)}{$i\cdot(f,f)$}{$\frac{i}{3}\cdot(f,f)$}
\Mis{187}{}{$(\Delta,\Delta)^4$}{$(\Delta,\Delta)^2$}
\Mis{190}{two displays}{$\frac{i\lambda}{6}$}{$\frac{i^2\lambda}{6}$}
\Mis{193}{}{\foreignlanguage{ngerman}{der Gleichung (I)}}{\foreignlanguage{ngerman}{der Gleichung (1)}}
\Mis{194}{}{\foreignlanguage{ngerman}{uns analog}}{\foreignlanguage{ngerman}{und analog}}
\Mis{195}{}{$y=0$}{$y_1=0$}
\Mis{197}{relations of the coefficients}{$\bar a_i=\varrho\bar\Delta_i$}{$\bar\Delta_i=\varrho\bar a_i$}
\Mis{197}{$f_y$}{$y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}$}{$\frac{1}{4}(y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2})$}
\Mis{198}{}{$6m(1-m)^2$}{$6m(1-m^2)$}
\Mis{199}{(1)}{$\psi=r_x^2-s_x^2$; $\chi=r_x^2+s_x^2$}{$c_2(r_x^2-s_x^2)$; $c_3(r_x^2+s_x^2)$}
\Mis{200}{}{\foreignlanguage{ngerman}{Auflöung}}{\foreignlanguage{ngerman}{Auflösung}}
\Mis{202}{first line}{$\frac{i}{3}f^3$}{$\frac{j}{3}f^3$}
\Mis{202}{last radicand}{$4\bar a_1x_1^3x_2\cdots\bar a_4x_2^4$}{$4\bar a_1x_1^3x_2+\cdots+\bar a_4x_2^4$}
\Mis{203}{$\varrho$, last fraction}{$(k+\frac{1}{k})^2:(k-\frac{1}{k})^2$}{$(k+\frac{1}{k}+2):(k+\frac{1}{k}-2)$}
\Mis{204}{substitution and (2)}{$\lambda=\frac{\varrho}{3(\varrho-1)}$}{$\lambda=\frac{(\varrho+1)^2}{3(\varrho-1)^2}$; see the notes in the English text}
\Mis{206}{(II)}{$-C_{\lambda+1}C_{2\nu-\lambda-1}$}{$-4C_{\lambda+1}C_{2\nu-\lambda-1}$}
\Mis{207}{factor of $\binom{m}{\lambda+2}$}{$\binom{m}{\lambda}$}{$\binom{m}{\lambda+1}$}
\Mis{208}{}{$-3(n-4)(n-2)$}{$(n-4)(n-2)$}
\Mis{209}{}{$C_{2n-5+\lambda}$}{$C_{2n-5-\lambda}$}
\Mis{209}{}{$k>\nu$}{see the note in the English text}
\Mis{212}{$\varrho=6$, coefficient of $C_1C_9$}{$344$}{$336$}
\Mis{212}{$f$; next formula}{$7C_6{}^2x^6y^6$; $49C_6{}^2xy^{10}$}{$7C_6x^6y^6$; $49C_6{}^2y^{10}$}
\Mis{212}{radicands}{$\sqrt[5]{7C_0}$}{$\sqrt[5]{7C_6}$}
\Mis{213}{note, (II)}{$\varrho_iH^\lambda$}{$\varrho_1H^\lambda$}
\Mis{214}{}{\foreignlanguage{ngerman}{sechsten beziehungsweise achten}}{\foreignlanguage{ngerman}{sechsten beziehungsweise vierten}}
\Mis{214}{$H$ and the denominators}{$x^8+14\,x^4y^4+y^8$}{$x^8-14\,x^4y^4+y^8$}
\Mis{214}{}{$\varrho=\tfrac{x}{y}$}{$\xi=\tfrac{x}{y}$}
\Mis{215}{(I) to (III)}{$\eta-14$}{$\eta+14$; see the note in the English text}
\Mis{215}{fourth roots}{$\pm\sqrt{\pm i}$}{$\pm\sqrt{\pm1}$}
\Mis{215}{}{$i\sqrt{3}$,}{$-i\sqrt{3}$,}
\Mis{217}{first equation}{$f'(\eta+\lambda\beta)$}{$f'^4(\eta+\lambda\beta)$}
\Mis{219}{}{$j_{\Delta+\lambda_1f}:(\lambda_1-\lambda_2)\lambda_1$}{$j_{\Delta+\lambda_1f}:[\lambda_1(\lambda_1-\lambda_2)]^3$}
\Mis{219}{}{$\vartheta(\varphi(0))$; $\vartheta(\varphi(C))$}{$\vartheta(\varphi(\alpha))$; $\vartheta(C)$}
\Mis{219}{denominator}{$\lambda_2(f\xi)$}{$\lambda_2f(\xi)$}
\Mis{222}{(2), last term}{$b_r\beta_r$}{$b_s\beta_s$}
\Mis{224}{}{$a_i^{(1)}$}{$\alpha_i^{(1)}$}
\Mis{226}{(also pp.~228, 230)}{$\varrho\leqq\nu$}{$\varrho\leqq\nu+q$; see the note in the English text}
\Mis{226}{}{$(\Gamma,\ \Gamma)^\nu$}{$(\Gamma,\ \Gamma')^\nu$}
\Mis{229}{$H$}{$(ab)^2a_x^2b_x^2$}{$(ab)^2a_x^4b_x^4$}
\Mis{229}{$B_5$}{$B_5=((k,\ k)^2,\ k)^2$}{$B_5=((k,\ k)^2,\ k)^4$}
\Mis{231}{number of classes}{$g$}{$g+1$}
\Mis{235}{second correction term}{$\sum(ab)^{2k+4}(aa_1)^{2k+4}$}{$\sum(ab)^{2k+2}(aa_1)^{2k+2}$}
\Mis{238}{}{$(ce)$}{$(ec)$}
\Mis{238}{twice}{$(ci)(ce)i_xc_x$; $(ci)^2e_x$}{$(ci)(ce)i_xe_x$; $(ci)^2e_x^2$}
\Mis{240}{}{$(f,i^2)^5$}{$(f,i^3)^5$}
\Mis{242}{(2)}{$f,\ (f,\ f),$}{$f,\ (f,\ f)^2,$}
\Mis{245}{}{$(f^3,\ i)^5$}{$(f,\ i^3)^5$}
\Mis{245}{}{$\gamma=(ab)^2(ac)$}{$\gamma=(ab)^2(ca)$}
\Mis{246}{$\beta_x$; next display}{$(i_3c^2)$; $(ia^2)$}{$(i_3c)^2$; $(ia)^2$}
\Mis{250}{}{\foreignlanguage{ngerman}{der zweite Term zerfällt}}{\foreignlanguage{ngerman}{der dritte Term zerfällt}}
\Mis{251}{}{Gleichnng}{Gleichung}
\Mis{254}{first term}{$6p_x^2i_x(p\,i)(p\alpha)i_x$}{$6p_x^2(p\,i)(p\alpha)i_x$}
\Mis{255}{(3)}{$(aj)$}{$(aj)^2$}
\Mis{255}{}{$(f,\ a^2)^2$}{$(f,\ \alpha^2)^2$}
\Mis{255}{$(f,\alpha^3\beta^2)^5$; $(f,\beta^5)^5$}{$(j,\alpha)^3$; sign $+$}{$(j,\alpha^3)^3$; sign $-$}
\Mis{256}{third term}{$\alpha_x\delta_x-(j\alpha)^3$}{$\alpha_x\delta_x^2-(j\alpha)^3$}
\Mis{257}{(3), third line}{$m_3^3$}{$m_3^2$}
\Mis{257}{(3)}{factors 5 and 10}{omit}
\Mis{259}{(6a), second line; (10), second line}{$5c_2(\delta\alpha)^4(\varrho\delta)$; $\frac{15}{2}B\cdot c_2$}{$c_2(\delta\alpha)^4(\varrho\delta)$; $\frac{3}{2}B\cdot c_2$}
\Mis{259}{last line}{$(\vartheta,\alpha)^2$}{$(\vartheta,\alpha^2)^2$}
\Mis{260}{$Z$}{$-4A^2$}{$4A^2$}
\Mis{261}{first display}{$((j,\,i),\,r)$}{$((j,\,i)^2,\,r)$}
\Mis{261}{second display, last factor}{$(jr)$}{$(j'r)$}
\Mis{261}{last three expressions}{sign $+$}{sign $-$}
\Mis{262}{suppressed factor}{$-\tfrac{3}{2}\cdot$}{$-\tfrac{1}{3}\cdot$}
\Mis{264}{second term}{$(ai)(ji)a_x^2$}{$\tau_x^2\cdot(ai)(aj)^2(ji)a_x^2$}
\Mis{265}{first determinant, rows of $\tau$ and $i$}{$\tau_1^{2},-\tau_1\tau_2,\tau_2^{2}$}{$\tau_2^{2},-\tau_1\tau_2,\tau_1^{2}$}
\Mis{266}{}{$(\tau^2,\alpha^3\gamma)$; $(\tau^2,\gamma^4)$}{$(\tau^2,\alpha^3\gamma)^4$; $(\tau^2,\gamma^4)^4$}
\Mis{266}{}{$((f,\gamma),\alpha\gamma)^4$}{$((f,\gamma),\alpha\gamma^3)^4$}
\Mis{266}{last summand in the braces}{$(\tau'\alpha)(\tau\gamma)$; parenthesis}{$(\tau'\alpha)^2(\tau\gamma)^2$}
\Mis{266}{last term}{$-\frac{2}{3}A^2R\gamma^5$}{$+\frac{2}{3}A^2R\gamma^5$}
\Mis{266}{equation in $\xi$}{factor of $f$; constant term}{see the note in the English text}
\Mis{267}{two derivatives}{$\partial f$}{$\partial(6R^4f)$}
\Mis{270}{first transvectants}{$(f,\alpha)^5$; $(f,\gamma)^5$}{$(f,\alpha^5)^5$; $(f,\gamma^5)^5$}
\Mis{271}{inner transvectant, four times}{$(f,\alpha^2)$}{$(f,\alpha^2)^2$}
\Mis{272}{last line, both terms}{$+\frac{1}{2}\,a_x^4$}{$-\frac{1}{2}\,a_x^4$}
\Mis{272}{}{$(f,\tau)+c_1\tau(j,\tau)=0$}{$(f,\tau)-c_1\tau(j,\tau)=0$}
\Mis{275}{multiplier}{$(b\varrho)a_x$}{$a_xb_x$}
\Mis{276}{middle expression}{$k_x^3$}{$k_x$}
\Mis{280}{}{$(\alpha l)^2$}{$(al)^2$}
\Mis{281}{third line}{$(ab)^2(ac)(bc)a_x^2b_x^3c_x^4$; $c_x^2$}{$(ab)^2(ac)(bc)a_x^3b_x^3c_x^4$; $c_x^4$}
\Mis{282}{}{$(ab)^4$}{$(ak)^4$}
\Mis{282}{second line}{$(al_1)l_xa_x^2$}{$(al_1)l_{1x}a_x^2$}
\Mis{283}{first line}{$(ak)(al)k_xl_x$}{$2(ak)(al)k_xl_x$}
\Mis{283}{last term}{$(f,l)^2\cdot(k,l)^2$}{$f\cdot(k,l)^2$}
\Mis{283}{}{comma missing after $(k,l^2)^3$}{$(k,l^2)^3,$}
\Mis{285}{both lines}{$l_x$}{$l_{1x}$; $l_{2x}$}
\Mis{287}{}{$\big((\Delta$}{$\big(\Delta$}
\Mis{288}{(4)}{six coefficients}{see the note in the English text}
\Mis{288}{second line for $\tfrac{l^2}{2}$}{closing brace at the end}{omit}
\Mis{289}{(II)}{$l_xl_y\cdot l_xl_y$}{$l_x^2\,l_{1y}^2$}
\Mis{289}{}{in (6)}{in the last equation of p.~288}
\Mis{289}{twice}{$(l^2,\,n)$}{$(l^2,\,n)^2$}
\Mis{289}{(also p.~290)}{$(f,\,n^2)^2$}{$(f,\,n^2)^4$}
\Mis{290}{last transvectant}{$l$}{$m$}
\Mis{292}{}{$(a\alpha)^4a_x$}{$(a\alpha)^5a_x$}
\Mis{294}{}{$(\Delta\alpha)^2$, $(k\alpha)^2$}{$(\Delta\alpha)^4$, $(k\alpha)^4$}
\Mis{296}{(I)}{lower transvectants}{see the note in the English text}
\Mis{297}{}{$90\,a_x^6$}{$90\,a_x^2$}
\Mis{297}{}{$p_x^2)^3$}{$p_x^2)^2$}
\Mis{298}{first line}{$p_x^2)=$}{$p_x^2)^2=$}
\Mis{301}{last factor}{$\Phi_y(yx)$}{$\Phi_y(yx)^3$}
\Mis{303}{last determinant}{$m_x^2\ n_y^2$; $A_{nm}$}{$m_x^2\ m_y^2$; $A_{nn}$}
\Mis{303}{}{\foreignlanguage{ngerman}{Coefficient von $2(yx)^2$}}{\foreignlanguage{ngerman}{Coefficient von $-2(yx)^2$}}
\Mis{303}{number of the formula}{(I), used a second time}{see no.~281}
\Mis{304}{(II), third row}{$l_{ln}$; $l_{mn}$}{$A_{ln}$; $A_{mn}$}
\Mis{304}{last determinant}{$l_{lm}$}{$A_{lm}$}
\Mis{305}{product of the last line}{$(l_ia)^2 \  (l_ia)^2$}{$(l_ia)^2 \  (m_ia)^2$}
\Mis{305}{(IV)}{$-2\,\nu^2$}{$+2\,\nu^2$}
\Mis{306}{last term}{$\frac{1}{3}A_{lm}$}{$\frac{1}{3}AA_{lm}$}
\Mis{306}{}{\foreignlanguage{ngerman}{niedrigerern}}{\foreignlanguage{ngerman}{niedrigeren}}
\Mis{308}{coefficient of $n$}{$c_2n$}{$c_3n$}
\Mis{308}{note}{$\alpha_x(\alpha\beta)=(\alpha\beta)\alpha_x$}{$a_x(\alpha\beta)=(a\beta)\alpha_x$}
\Mis{309}{first display}{factors $r_x$, $s_x$ missing after the third sign of equality}{$r_x(n\alpha)^2-s_x(m\alpha)^2=0$}
\Mis{312}{}{$\varrho(k,\alpha\beta)^2$}{$(k,\alpha\beta)^2$}
\Mis{312}{($2_{\mathrm b}$)}{$(\Delta,\alpha^3\beta)$; $(\Delta,\alpha\beta^3)$}{$(\Delta,\alpha^3\beta)^4$; $(\Delta,\alpha\beta^3)^4$}
\Mis{312}{in the braces}{$(b\alpha)(b\beta)\}^4$}{$(b\alpha)(a\beta)\}^4$}
\Mis{313}{}{$(a\alpha)^4$, ab,}{$(a\alpha)^4$ ab,}
\Mis{313}{middle term}{$(a\alpha)^5(a\alpha)a_x\beta_x$}{$(a\alpha)^5(a\beta)\alpha_x\beta_x$}
\Mis{313}{}{\foreignlanguage{ngerman}{zu dem nämlichen Resultaten}}{\foreignlanguage{ngerman}{zu den nämlichen Resultaten}}
\Mis{314}{}{$2(ab)^4$}{$(ab)^4$}
\Mis{315}{second term}{$20(\alpha\beta)^3$}{$20(a\beta)^3$}
\Mis{316}{}{$\frac{B}{6}\,f+$}{$\frac{B}{6}\,k+$}
\Mis{317}{in the braces}{$(\alpha a)\beta_x$}{$(a\alpha)\beta_x$}
\Mis{317}{identity for $a_x^6$}{$\{(\alpha\beta)\alpha_x$}{$\{(a\beta)\alpha_x$}
\Mis{317}{binomial equation}{$a_x^6(a\beta)^6$; $-(a\alpha)^6\beta_x^6$}{$a_x^6(\alpha\beta)^6$; $+(a\alpha)^6\beta_x^6$}
\Mis{318}{first line}{$\alpha_x\beta_x^2$}{$a_xb_x^2$}
\Mis{321}{}{\foreignlanguage{ngerman}{Operationsymbol}}{\foreignlanguage{ngerman}{Operationssymbol}}
\Mis{321}{}{$\Delta^\lambda\cdot Q)^\alpha$}{$\Delta^\lambda\cdot Q^\mu)^\alpha$, $\mu=0,1$}
\Mis{323}{}{$(f^2,\Theta)^3$}{$(f^2,Q)^3$}
\Mis{324}{row 1)}{$a_x^3$; $a_x^2\Delta_x$}{$\alpha_x^3$; $\alpha_x^2\Delta_x$}
\Mis{325}{}{$p_x\,(ab)$}{$-p_x\,(ab)$}
\Mis{325}{$(f,s)$}{$((f,\ (\Theta,\ p))=$}{$(f,\ (\Theta,\ p))=$}
\Mis{326}{(VI), last line}{$(rs)$}{$(sr)$}
\Mis{326}{}{$(\alpha\beta)\beta_x$ das}{$(\alpha\beta)\beta_x^2$ das}
\Mis{327}{(IX), $-r$}{$(\beta p)\alpha_x^2$; $(\beta p)\beta_x)^2$}{$(\beta p)\alpha_x$; $(\beta p)\beta_x^2)^2$}
\Mis{327}{(IX), $L$}{$(\beta p)\beta_x^2)=$}{$(\beta p)\beta_x^2)^2=$}
\Mis{327}{$(\Theta,f)$, first line}{$((\alpha p)\alpha_x,$}{$((\alpha p)\alpha_x^2,$}
\Mis{327}{}{\foreignlanguage{ngerman}{linearen Invarianten}}{\foreignlanguage{ngerman}{linearen Covarianten}}
\Mis{327}{$F^2\cdot f$; $F\cdot f$}{$2\,(f,\ pq)\,p_x$; $A_{ff}\,p_x+$}{$2\,(f,\ pq)^2\,p_x$; $A_{ff}\,p_x^2+$}
\Mis{328}{}{$(Ap)$}{$(\Delta p)$}
\Mis{329}{last term}{$(\lambda\nu^2)$}{$(\lambda\nu)^2$}
\Mis{330}{}{$(\lambda\nu,\ \mu\nu)=$}{$(\lambda\nu,\ \mu\nu)^2=$}
\Mis{330}{}{§ 38}{§ 20}
\Mis{331}{last of the six forms}{$(\varphi,\nabla^2)^3$}{$(\varphi,\Delta^2)^3$}
\Mis{331}{twice}{$(Q,\Delta)$}{$(K,\Delta)$}
\Mis{332}{$G$, second time}{$\alpha_x\alpha_x$}{$a_x\alpha_x$}
\Mis{332}{third transvectants}{$(Q,f)^3$; $(K,\nabla^2)^3$}{$(K,f)^3$; $(K,\Delta^2)^3$}
\Mis{332}{second term}{$(\nabla\Delta)(\alpha\Delta).$}{$(\nabla\Delta)(\alpha\Delta)\Delta_{1x}.$}
\Mis{332}{}{\foreignlanguage{ngerman}{des Factors $(b\Delta)^2$}}{\foreignlanguage{ngerman}{der Factoren $(b\Delta)^2$, $(a\Delta)^2$}}
\Mis{333}{second product}{$(f,(f,\varphi))^2$}{$(f,(f,\varphi)^2)^2$}
\Mis{333}{last invariant}{$(Q,f)^3$}{$(K,f)^3$}
\Mis{334}{second line}{$\alpha_x(a\Delta\}$; $\{a_x(a\Delta)$}{$\alpha_x(a\Delta)\}$; $\{a_x(\alpha\Delta)$}
\Mis{334}{(1)}{$((a\alpha))^2$}{$((a\alpha)^2$}
\Mis{337}{}{$(a\Delta)^2(ab)^2$ auf}{$(\alpha\Delta)^2(ab)^2$ auf}
\Mis{337}{}{Nr.~310, (1)}{Nr.~311, (1)}
\Mis{338}{}{Nr.~310, (5)}{Nr.~311, (5)}
\Mis{341}{fourth covariant}{$(\varphi, p^2),$}{$(\varphi, p^2)^2,$}
\Mis{342}{first display}{$\{a_x(p\alpha)$; $+(a\alpha)^2(p\alpha)a_x$}{$\{-a_x(p\alpha)$; $-(a\alpha)^2(p\alpha)a_x$}
\Mis{342}{next result; (5); (6)}{$Jp+(\Delta,\pi)$; $+J(\Delta,\pi)$; $-J(\nabla,p)$}{$Jp-(\Delta,\pi)$; $-J(\Delta,\pi)$; $+J(\nabla,p)$}
\Mis{342}{twice}{$((f,\pi),p)^2$; $((\varphi,p),\pi)^2$}{$((f,\pi),p)$; $((\varphi,p),\pi)$}
\Mis{343}{(3), second line}{$b_x\beta_x)+$}{$b_x\beta_x)^2+$}
\Mis{343}{last line}{$(a\beta\}$}{$(a\beta)\}$}
\Mis{346}{(V), last terms}{$+J(\Delta,\pi)$; $-J(\nabla,p)$}{$-J(\Delta,\pi)$; $+J(\nabla,p)$}
\Mis{347}{last term}{$(\Delta p)^2\pi$}{$(\Delta p)^2\pi^2$}
\Mis{348}{middle term}{$3Cp^2\pi^2$}{$6Cp^2\pi^2$}
\Mis{349}{$j_F$}{$(\vartheta,fp)^4$; $(\vartheta,\varphi),p$}{$(\vartheta,\varphi p)^4$; $(\vartheta,\varphi)^3,p$}
\Mis{349}{}{\foreignlanguage{ngerman}{der Invariante $(p\pi)$}}{\foreignlanguage{ngerman}{dem Quadrat der Invariante $(p\pi)$}}
\Mis{350}{}{$(p\pi)^3R_{F_1,F_2}=$}{$-(p\pi)^3R_{F_1,F_2}=$}
\Mis{350}{reference to volume I}{Nr.~256}{(the volume ends with no.~189)}
\Mis{350}{$R$; $R_{f,\varphi}$}{$-64\Omega^3\cdot J^3$; $27\Omega-2J^3$}{$+64\Omega^3\cdot J^3$; $27\Omega+2J^3$}
\Mis{350}{}{$\Omega=(p\pi)$}{$2\Omega=(p\pi)$}
\Mis{351}{}{$\lambda\cdot(\varphi,p)$}{$\lambda\cdot(\varphi,\pi)$}
\Mis{351}{(1); (2)}{$p=r(\nabla r)^2$; $\lambda\pi=$}{$\pi=r(\nabla r)^2$; $\lambda p=$}
\Mis{351}{comparison}{$p=\lambda\cdot$}{$\pi=\lambda\cdot\ldots\cdot p$}
\Mis{352}{first display, last two lines}{without a factor}{factor 2}
\Mis{352}{}{$(\Delta,\Theta)=(f,p)=a_x^2(ap)$}{$(\Delta,\Theta)=\frac{1}{2}(f,p)=\frac{1}{2}a_x^2(ap)$}
\Mis{353}{determinant, second row}{$\Delta_1\ -\Delta_2$}{$\Delta_2\ -\Delta_1$}
\Mis{354}{}{\foreignlanguage{ngerman}{lineare Function $f$}}{\foreignlanguage{ngerman}{lineare Function von $f$}}
\Mis{355}{$f_2$}{$a_x^{n-2}a_2$}{$a_x^{n-1}a_2$}
\Mis{356}{$\psi_0$}{$f\cdot u,$}{$f\cdot u_0,$}
\Mis{356}{first term on the right}{$nf_y$}{$nf_yU_\varrho$}
\Mis{357}{}{\foreignlanguage{ngerman}{$y$ durch $f_2$}}{\foreignlanguage{ngerman}{$y_1$ durch $f_2$}}
\Mis{357}{$u_5$}{$(f,f)^4\cdot f^3-(f,f)^2\cdot((f,f),f)$}{$((f,f)^4,f)\cdot f^2-(f,f)^2\cdot((f,f)^2,f)$}
\Mis{358}{odd powers of $\eta$, two displays}{sign $+$}{sign $-$}
\Mis{358}{}{\foreignlanguage{ngerman}{Ueberschiebnngen}}{\foreignlanguage{ngerman}{Ueberschiebungen}}
\Mis{359}{}{$k=1,2\dots n$; $(n+1)$}{see the notes in the English text}
\Mis{359}{$H_{2k}$, second line}{parenthesis missing at the end}{$)$}
\Mis{360}{last coefficient}{$(-1)^k\binom{2k}{k}u_{k+1}u_k.$}{$(-1)^k\bigl[\binom{2k}{k}-\binom{2k}{k-1}\bigr]u_{k+1}u_k.$}
\Mis{360}{$H_4$}{$((f,f)^2,f)\cdot f^2$}{$((f,f)^4,f)\cdot f^2$}
\end{multicols}\endgroup
\clearpage
\Drop{edition}{0}{Texts, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Texts, sources and credits}
\noindent Paul Gordan's lectures on the theory of invariants were edited by Georg Kerschensteiner in two volumes, \emph{Determinanten} (Leipzig: B.\,G. Teubner, 1885) and \emph{Binäre Formen} (1887). This reader contains the whole of the second volume, from the title page to p.~360. The publisher's lists of books, bound in before the title page and after p.~360, are left out.

\Subhead{Reading the two texts}
The \Go{list-1}{contents} give the pages of every section in both languages. The table of contents of the print, at the beginning of each text, lists all articles and leads to them. The numbers in the outer margin are the pages of the print. Each opens the same printed page in the other language, as does the name of the language at the head of a page. The number of a part, a section or an article opens the same place in the other language. References from one article of this volume to another are links as well. References to the first volume (“Bd.~I”, “vol.~I”) are not. The number 142 stands twice in the print (\Go{de-142}{p.~161} and \Go{de-142b}{p.~163}); references lead to the first.

\Subhead{The German text}
The German text is an AI transcription of the print, made from the copy of the Göttingen State and University Library (\href{https://gdz.sub.uni-goettingen.de/id/PPN588632678}{Göttinger Digitalisierungszentrum, PPN~588632678}). Readers of this copy have corrected some formulas in ink. In doubtful places a \href{https://archive.org/details/drpaulgordansvo01gordgoog}{second copy} at the Internet Archive, which holds both volumes, was therefore compared, and the text gives the reading of the print. Spelling, italics, bold and letter-spaced words and paragraphs follow the print. Lines and pages are set anew, and a formula that runs over the end of a printed page stands whole at the place where it begins. The \Go{misprints}{misprints of the print} are kept in the text. The printer's mark of the title page is not reproduced.

\Subhead{The English text}
The English text is an AI translation of the whole volume. Its formulas are those of the German text. The notes marked *) are the author's or the editor's own. Footnotes that begin with “Translator's note” belong to the translation. The \Go{glossary}{glossary} gives the terms used, with a reference to a work in English for each.

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent Anthropic Claude Sonnet~5 (max) transcribed the volume, except the title page, the preface and the contents, which OpenAI models in ChatGPT (reasoning effort ultra) transcribed. OpenAI GPT-6.2 Sol (max) translated it. Anthropic Claude Opus~5.5 (max) assembled the volume and made the first checks. Anthropic Claude Opus~5.6 (max) read the whole German text against the print and the whole English text against the German, corrected both, checked the formulas of the two languages against each other by script, compiled the glossary, the notation and the list of misprints, and prepared this reader.\par\smallskip
\noindent The lectures of Paul Gordan (1837–1912) and the work of their editor Georg Kerschensteiner (1854–1932) are in the public domain. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The source files are also in the \href{https://github.com/KokunoYumeto/paul-gordan}{project's repository}.\par\endgroup

\end{document}